\documentclass[11pt]{amsart}
\newcommand{\versiondate}{December 29, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Andr\'e's p-adic periods of K3 surfaces},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={K3 surfaces, crystalline cohomology, p-adic periods}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{introthm}{Theorem}

\newcommand{\namedthmname}{}
\newtheorem*{namedthm@inner}{\namedthmname}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Gm}{\mathbb{G}_m}

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}

\newcommand{\cO}{\mathcal{O}}

\newcommand{\cL}{\mathcal{L}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cK}{\mathcal{K}}

\newcommand{\fS}{\mathfrak{S}}

\newcommand{\fa}{\mathfrak{a}}

\newcommand{\dR}{\mathrm{dR}}

\newcommand{\cris}{\mathrm{cris}}

\newcommand{\gr}{\mathrm{gr}}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}

\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\im}{im}

\title[Andr\'e's $p$-adic periods of K3 surfaces]{Andr\'e's $p$-adic periods of K3 surfaces}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}

\begin{document}

\begin{abstract}
Fix embeddings of $k_0=\Qbar$ into $\C$ and into $\Cp$, and let $X$ be a K3 surface over $k_0$ with good
reduction at the place above $p$ determined by the second.  The comparison of Berthelot and Ogus carries the
crystalline classes of algebraic cycles on the powers of the reduction to algebraic de~Rham cohomology
tensored with $\Cp$, and the coordinates of these vectors in algebraic bases are Andr\'e's $p$-adic periods.
We show, at every prime $p$ and assuming four properties (A1)--(A4) of the comparison for abelian varieties for the
Kuga--Satake abelian variety of $X$ over a possibly ramified base of good reduction, that the comparison point of $X$ is
generic over $k_0$
in the quotient of the Mumford--Tate group $G_X$ by the subgroup corresponding to the connected Frobenius
torus $T_X$ of the reduction, so that the coordinates in algebraic bases of the crystalline classes of $X$
marked by algebraic cycles on the powers of the reduction of the Kuga--Satake variety generate a field of
transcendence degree $\dim G_X-\dim T_X$.  For $p$ odd, under (A1)--(A4) and two further properties for the Kuga--Satake abelian
scheme of Madapusi Pera, we prove the corresponding statements for the crystalline Chern classes of the
line bundles on the reduction and, when the nonzero weights of $T_X$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of
multiplicity one, with $\lambda_1,\dots,\lambda_m$ linearly independent, for the classes of all algebraic cycles on all
its powers: over an absolutely unramified base, and over bases of any ramification under conditions on the reduction,
for instance when the specialization of the N\'eron--Severi group of $X$ is not contained in $p$ times that of the
geometric special fibre, or when the intersection form of the N\'eron--Severi group of $X$ is not identically zero modulo $p$.  For $p$ odd, when the Picard number of the geometric special fibre exceeds that of $X$ by at most one, we prove the
divisor form, and the full cycle form under the condition on the Frobenius weights, over bases of any ramification and
at every height, with no further condition on the reduction, for the Kuga--Satake abelian variety over its own base,
assuming for it (A1)--(A4) and the first of the two further properties; at $p=3$ this includes K3 surfaces whose
special fibre carries no line bundle of self-intersection prime to $3$.  On the way we prove that restriction of crystals of vector bundles, on a scheme locally of finite type over $\F_p$, to the complement of
a closed set of codimension at least two along which the scheme is a local complete intersection, is fully faithful; for
$p$ odd, Madapusi Pera's crystalline comparison thus extends across the superspecial points of the moduli space, and we
prove its compatibility with the Berthelot--Ogus isomorphism at every integral point.  At every prime, for K3 surfaces $X$
with $\rho(X)=16$ and a smooth proper model, possibly an algebraic space, whose special fibre is exotic of the first kind,
the periods of all algebraic classes on all powers of the reduction generate a field of transcendence degree
$\dim G_X-2$, under (A1)--(A4) and the first of the two further properties for the
abelian variety of an algebraic Kuga--Satake correspondence, over a base that may be ramified.  At $p=2$, let $X$ have a smooth proper scheme model satisfying (Good$_{2,v}$) and choose an admissible polarization.
Assume the published inputs listed in the paper and (A1)--(A4) and the two further properties for the
Kuga--Satake abelian variety of this polarization.  Using a criterion for lifting special endomorphisms along small
extensions, we prove the divisor form and, under the condition on the weights, the full cycle form over bases of any
ramification for the flopped model attached to the polarization.  The conclusions extend to the original model
whenever, after base change, its fibre product with the flopped model is a scheme.  We give two exotic K3 surfaces over $\F_{25}$, of geometric Picard numbers $14$ and $10$, computed exactly,
for which the Tate conjecture holds for all powers.  Under (A1)--(A4) and the two further properties for the Kuga--Satake
abelian variety concerned, we carry the divisor form to polarized hyperk\"ahler varieties of K3$^{[n]}$ type, $p>n+1$,
with a smooth projective model of K3$^{[n]}$ type over a base of any ramification on whose special fibre the polarization
is primitive with de~Rham Chern class not in $F^2$, and, for $p\ge7$, the corresponding form to the codimension-two cycles
on cubic fourfolds with a smooth cubic model and, under the condition on the Frobenius weights, the full cycle form to all
algebraic cycles on their powers.
\end{abstract}

\maketitle

\begin{center}
\small Version 1.2, \versiondate
\end{center}

{\small\noindent\emph{Version note.}  Version 1.2 differs from Version 1.1 (doi:10.5281/zenodo.25709540) as follows.
Section~\ref{L0010} records the prior lattice results of Li \cite{Li26F} (already present in the December~28 Hexagon
revision of Version~1.1); Section~\ref{L0012} and the paragraph after Remark~\ref{L0275} record the $\ell$-adic Tate
conjecture for divisors in positive characteristic of OpenAI \cite{OAI26}; and the $p=2$ summary sentence in the
abstract matches the Hexagon text, naming the flopped model and the condition for extending to the original model.
No theorem statement or proof is changed, and nothing is renumbered.  Version 1.1 differs from Version 1 (doi:10.5281/zenodo.25564110) as follows.  The
abstract states the main hypotheses of the results it summarizes.  The companion paper \cite{BakI} is cited in its posted
Version 1.2.1, with the locators of its results after which the properties (A1)--(A4), (A3$'$) and (A4$'$) are formulated
(\S\S\ref{L0003}, \ref{L0018} and~\ref{L0047}); these properties remain hypotheses of the
statements that use them.  Changed statements: Lemma~\ref{L0190}(b), whose first implication now concludes the stronger statement that the
map $\Xi\otimes\kappa\to\mathrm{gr}^0L_t$ is injective, as its proof shows, so that (b) is an equivalence; the standard
fact (S2) of \S\ref{L0188}, whose assertion on horizontal sections is now made only over a base smooth over some
base scheme, or pulled back from one, which is the setting of the theorem it cites and of its one use, in
Lemma~\ref{L0192}(2); and Remark~\ref{L0122}, whose last sentence now also names
the conclusions for $X$ in Corollaries~\ref{L0124}, \ref{L0133} and~\ref{L0144}, as its first sentence
does.  The input on lifting homomorphisms of $p$-divisible groups in Section~\ref{L0208} is renamed (GrM), to distinguish
it from the input (GM) of Section~\ref{L0260}.  All other statements are unchanged, and nothing is renumbered.  In the proofs,
the normalization $\lambda=1$ in property~(c) of Berthelot's isomorphism in \S\ref{L0047}, which
identifies the rigid and the crystalline first Chern classes, is now proved in the paper, by a computation on the
projective line, with $c_{1,\cris}$ specified as Gros's class; the comparison of the trace maps in the proof of
property~(6) of the crystalline cycle classes (G) is deduced from it, and (6) is proved after a finite extension of the
base field and descended; Lemma~\ref{L0059}(1) cites the construction of Chern classes with supports,
in place of a proposition on pull-back; the vanishing of the Brauer group in the proof of
Proposition~\ref{L0228} cites the torsion of the cohomological Brauer group of a regular scheme; and the citations
for $\ell$-adic cycle classes are corrected.  The paragraph opening \S\ref{L0134} now states, as
Corollary~\ref{L0142} does, that the conclusions are obtained for a surface linked to $X$ by an isogeny, and for $X$
when the model of that surface is a scheme; Version~1 stated them there for $X$.  Smaller precisions are made in \S\S\ref{L0006}
and~\ref{L0013}, in the definition of the comparison map of (G) of
\S\ref{L0047}, in the notation before Lemma~\ref{L0190}, in the inputs (Rig), (BC), (Km), (AA) and (Y2),
in the paragraph on group schemes in Section~\ref{L0172}, in Remark~(4) after Definition~\ref{L0269}, and in the
proofs of Proposition~\ref{L0258} and of Lemma~\ref{L0130}; citations and bibliographic data are
corrected.\par}

\tableofcontents
\clearpage

\section{Introduction}
\label{L0001}

\subsection{Andr\'e's \texorpdfstring{$p$}{p}-adic periods}
\label{L0002}

Fix a prime $p$, put $k_0=\Qbar$, and fix embeddings $k_0\hookrightarrow\C$ and $k_0\hookrightarrow\Cp$;
$v$ is the place of $k_0$ above $p$ given by the second.  Let $X$ be a smooth projective variety over $k_0$
with good reduction at $v$.  The comparison of Berthelot and Ogus identifies the crystalline cohomology of the
powers of the special fibre, after extension of scalars to $\Cp$, with the algebraic de~Rham cohomology of the
corresponding powers of $X$; it carries the crystalline classes of algebraic cycles on the powers of the special
fibre to vectors in de~Rham cohomology tensored with $\Cp$, and the coordinates of these vectors in algebraic
bases are Andr\'e's $p$-adic periods \cite[I.5.3]{And03}.  Ancona and Fr\u{a}\c{t}il\u{a} placed these periods
in a Tannakian framework for homological motives satisfying the standard conjecture that homological and numerical equivalence coincide, and proved that the transcendence degree of the algebra they
generate is bounded by the dimension of a homogeneous space of $p$-adic periods \cite[Proposition~6.10]{AF25}.
This paper concerns K3 surfaces.  We use the following form of these periods.  For a motive $M$ with good
reduction, a finite family $\mathbf c$ of crystalline classes in tensor constructions on $H_\cris(M)$ is a
\emph{$k_0$-marking} if the orbit, under the group $G_M$ of $M$ (the stabilizer of its motivated classes, the Mumford--Tate group when $M$
is of abelian type), of its image under the inverse of the
Berthelot--Ogus isomorphism is defined over $k_0$; its \emph{readings} are the coordinates of that image in
algebraic de~Rham bases (Definitions~\ref{L0027} and~\ref{L0028}).  A point of an irreducible
variety over $k_0$ with coordinates in $\Cp$ is \emph{$k_0$-generic} if it lies on no proper closed subvariety
defined over $k_0$, equivalently if its coordinates generate over $k_0$ a field whose transcendence degree is the
dimension of the variety.

Let $X$ be a K3 surface over $k_0$ with good reduction at $v$: for a number field $F\subset k_0$ over which $X$
is defined, $X_K$, $K=F_v$, is the generic fibre of a smooth proper scheme over $\cO_K$, whose residue field we
denote $\F_q$ (\S\ref{L0016}).  Let $\xi$ be a polarization, let $P$ be the
primitive part of $h^2(X)(1)$, let $G_X$ be its Mumford--Tate group, and let $T_X$ be the connected Frobenius
torus of its crystalline realization (\S\ref{L0043}).

\subsection{The hypotheses on abelian varieties}
\label{L0003}

The statements on K3 surfaces pass through the Kuga--Satake construction, and through four properties
(A1)--(A4) of the comparison for an abelian variety $A$ with good reduction at $v$, listed in
\S\ref{L0018}: a common model of the de~Rham and crystalline realizations, in which the generic
Hodge tensors of $A$ are rational and the algebraic cycles on the powers of the reduction form a semisimple
tensor category; the $k_0$-genericity of the comparison point of $A$ in the quotient of its Mumford--Tate group
by the connected Frobenius torus of the reduction; the span of the invariants of that torus by algebraic
classes; and the specialization of Hodge classes to algebraic cycles compatibly with the Berthelot--Ogus
isomorphism.  For every abelian variety over $k_0$ with potentially good reduction at $v$, the companion paper \cite{BakI} proves the
genericity of the comparison point in the quotient of the Mumford--Tate group by the connected Frobenius torus of the
reduction \cite[Theorem~13.2(a)]{BakI}, the spanning of the vectors fixed by a power of Frobenius by the classes of
algebraic cycles on the powers of the reduction, crystallinely and $\ell$-adically \cite[Proposition~15.12,
Lemma~15.19(a)]{BakI}, frames in which the Hodge tensors have the same rational coordinates in the Betti, de~Rham and
special realizations \cite[Propositions~15.28 and~15.29]{BakI}, and the specialization of Hodge classes to algebraic cycles
compatibly with the Berthelot--Ogus isomorphism, for the crystalline cycle class normalized as in \cite[\S15.3]{BakI}
\cite[Corollary~15.23 and \S15.5]{BakI}; it works with covariant realizations, and (A1)--(A4) are formulated after these
results in contragredient form.  The statements below carry them as hypotheses, as the sections do, so that each
holds at the scope at which they are available.  Two further properties, the Tate input in every realization and the
specialization in every realization, are called (A3$'$) and (A4$'$) in \S\ref{L0047}, and are carried in the
same way.

\subsection{Every prime}
\label{L0004}

\begin{introthm}\label{L0005}
Let $X$, $\xi$, $P$, $G_X$ and $T_X$ be as above, and let $p$ be any prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are an abelian variety $A$ over $k_0$ with good reduction at $v$ and a motivated embedding
  $\iota\colon P\hookrightarrow\End(h^1(A))$ \textup{(}Kuga--Satake\textup{)} such that $\ker(G_A\to G_X)$ is
  central in $G_A$; after enlarging the field of definition so that $X$ and $A$ have good models, the
  Berthelot--Ogus comparison of $X$ is the image of that of $A$, by a Frobenius-equivariant map.  This uses
  none of \textup{(A1)--(A4)}.
\item Assume \textup{(A1)--(A4)} for $A$ over the ring of integers of a finite extension of $F_v$, which may be
  ramified, over which $A$ acquires good reduction.  Then the comparison point of $X$ is $k_0$-generic in
  $H_X\backslash G_X$, where $H_X$ corresponds to $T_X$, and the readings of the crystalline classes of $X$
  marked by algebraic cycles on powers of the reduction of $A$ generate over $k_0$ a field of transcendence
  degree $\dim G_X-\dim T_X$.  Here $\dim T_X$ is the rank of the multiplicative group generated by the
  eigenvalues of $q^{-1}$ times the $q$-Frobenius on the $\ell$-adic cohomology $H^2$ of the geometric special
  fibre, $\ell\ne p$.
\end{enumerate}
\end{introthm}

Part~(i) is Theorem~\ref{L0044}(a), and part~(ii) is Theorem~\ref{L0044}(c).  Under the same
hypotheses, after enlarging $F$, the matrix of Frobenius in a de~Rham frame is a $k_0$-generic point of its
$G_X$-conjugacy class (Theorem~\ref{L0044}(b)).  These are cases of Theorem~\ref{L0040}, which gives
the same conclusions for every motive in the Tannakian category generated by $h^1(A)$, under (A1)--(A4) for
$A$; and for a smooth projective variety $X$ with good reduction and a motivated isomorphism from $h^i(X)(a)$,
or from a direct summand cut out by a motivated projector, onto such a motive, for the crystalline cohomology
of the reduction of $X$ itself.  The proof uses no integral Kuga--Satake construction: the comparison between a
K3 surface and its Kuga--Satake variety rests on the compatibility of the Berthelot--Ogus isomorphism with
motivated cycles (Theorem~\ref{L0022}), which is due to Andr\'e \cite[Prop.~2.5.2, p.~19]{And96}, with the
compatibility of $p$-adic comparison maps proved by Ito, Ito and Koshikawa \cite[Prop.~11.5]{IIK21}
(Remark~\ref{L0023}).

\subsection{Odd primes: divisors and algebraic cycles on the powers of the reduction}
\label{L0006}

For $p$ odd the integral Kuga--Satake construction of Madapusi Pera \cite{MP15} gives an abelian variety
$A^{\mathrm{MP}}$ and a motivated embedding $\iota^{\mathrm{MP}}$ whose crystalline realization is defined on the
reduction (Lemma~\ref{L0055}).  A polarized K3 surface $(X,\xi)$ has \emph{good reduction over an
absolutely unramified base} if it is defined over a number field $F_0$ with $F_{0,v}$ unramified over $\Qp$
and has a smooth proper scheme model $\mathfrak X$ over $W(\F_q)$ (Definition~\ref{L0050}).  The exotic
lattice $\Xi(X_0)$ of a K3 surface $X_0$ of finite height over a finite field is defined in
Theorem~\ref{L0070}; it is zero, for instance, when $X_0$ is ordinary (Theorem~\ref{L0070}(iv)).

\begin{introthm}\label{L0007}
Let $p$ be odd, and let $(X,\xi)$ have good reduction over an absolutely unramified base, with model $\mathfrak X$
over $W(\F_q)$ and special fibre $X_0$ of finite height with $\Xi(X_0)=0$; let $\mathfrak X'$ and $A^{\mathrm{MP}}$
be as in Lemma~\textup{\ref{L0055}}, and assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and
\textup{(A4$'$)} for $A^{\mathrm{MP}}$, and, if the factor $Q$ of Theorem~\textup{\ref{L0070}(i)} occurs with
multiplicity greater than $1$, hypothesis \textup{(H)} of \S\textup{\ref{L0145}}.  Then, for the model
$\mathfrak X'$ and for the model $\mathfrak X$, every algebraic class on every power of the geometric special
fibre lies in the $k_0$-span of the marked classes, the $\Cp$-span of the algebraic classes on each power is the
space of $T_X$-invariants, and the readings of all classes of algebraic cycles on all powers of the geometric
special fibre generate over $k_0$ a field of transcendence degree $\dim G_X-\dim T_X$.
\end{introthm}

Theorem~\ref{L0007} is Theorem~\ref{L0146}(B3).  Hypothesis (H) asks only for suitable points with
scheme models, the comparison it needs being proved in Theorem~\ref{L0086}.  In general, parts (B1) and
(B2) of Theorem~\ref{L0146} give the corresponding statements for the classes of weight zero under a torus
attached to $\Xi$, and Theorem~\ref{L0147} describes the classes of nonzero weight.  Under (A1)--(A4),
(A3$'$) and (A4$'$) for $A^{\mathrm{MP}}$, the \emph{divisor form}, for the crystalline Chern classes of the line
bundles on the geometric special fibre, with transcendence degree
$\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$, and the \emph{full cycle form}, for all algebraic cycles on all
powers, when the nonzero weights of $T_X$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of multiplicity one, with
$\lambda_1,\dots,\lambda_m$ linearly independent, are
Theorem~\ref{L0061} over an absolutely unramified base, for the models $\mathfrak X'$ and $\mathfrak X$.

Over a base of any ramification index $e$ the same conclusions hold, under the same hypotheses on
$A^{\mathrm{MP}}$, for the flopped model attached to an admissible polarization and for the given model, on
each of the five branches of Theorem~\ref{L0098}: for instance when the special fibre has finite height
and $e\le p-2$, or when the intersection form of the N\'eron--Severi group of $X$ over $\overline K$ is not
identically zero modulo $p$.  They hold for every height and every ramification index under the condition
(Prim$_v$) of \S\ref{L0088}, that the specialization of the N\'eron--Severi group of $X$ is not
contained in $p$ times that of the geometric special fibre (Theorem~\ref{L0106}).  When (Prim$_v$) fails
but the N\'eron--Severi group of $X$ over $\overline K$, tensored with $\Qp$, represents a $p$-adic unit, which is
the case when its rank is at least $3$ (Corollary~\ref{L0124}), they hold for a K3 surface $Y$ linked to
$X$ by an isogeny and, when the model of $Y$ obtained there is a scheme, for $X$ itself
(Theorem~\ref{L0123}); for supersingular reduction the remaining case is
Corollary~\ref{L0132}, so that Theorem~\ref{L0123} or Corollary~\ref{L0132} applies to
every K3 surface with supersingular reduction in this setting (Corollary~\ref{L0133}).  When the Picard number of $\overline X_0$ exceeds that of $X_{\overline K}$ by at most one, in particular when
$\rho(\overline X_0)=2$, the divisor form holds at every height and every ramification index, and the full cycle form
under the condition on the weights, for the abelian variety $A$ of Theorem~\ref{L0005} over its own, possibly
ramified, base, under (A1)--(A4) and (A3$'$) for $A$, with no condition on (Prim$_v$) or on
$\operatorname{NS}(X_{\overline K})\otimes\Qp$ (Theorem~\ref{L0158}).  The proof compares the two rational structures
that line bundles and special endomorphisms give on the line of primitive Tate classes not coming from $X$, through the
intersection form (Lemma~\ref{L0156}), and uses no integral point of a moduli space.  This applies to the
configuration (W1$^\circ$) of Definition~\ref{L0162}, in which (Prim$_v$) fails,
$\operatorname{NS}(X_{\overline K})\otimes\Qp$ represents no $p$-adic unit and $\overline X_0$ has finite height
(Corollary~\ref{L0165}); such surfaces exist at $p=3$ over an ordinary special fibre
(Proposition~\ref{L0171}).  With Corollary~\ref{L0143}, these results give a case division of all K3
surfaces with good reduction at an odd prime (Corollary~\ref{L0166}), each case under the hypotheses on abelian
varieties named there: when $\rho(\overline X_0)=2$ or (Prim$_v$)
holds, the conclusions hold for $X$; in the other cases they hold for a surface $Y$ linked to $X$ by an isogeny, and for
$X$ when the model of $Y$ obtained there is a scheme.
Lemma~\ref{L0055}, which produces the model $\mathfrak X'$ and $A^{\mathrm{MP}}$, is stated for $p$ odd
and ramification index at most $p-2$, and holds for every ramification index when $p^2$ does not divide $d$,
where $2d$ is the degree of the primitive root of the polarization (Corollary~\ref{L0056}).

\subsection{The comparison at every integral point}
\label{L0008}

The proofs for $p$ odd compare Madapusi Pera's crystalline realization $\alpha_\cris$ of the Kuga--Satake
construction with the Berthelot--Ogus isomorphisms of the K3 surface and of the Kuga--Satake abelian scheme.
Over $W(k)$, $k$ perfect, Madapusi Pera characterizes $\alpha_\cris$ through the de~Rham realization
\cite[Lemma~4.9, Cor.~4.14]{MP15} (numbering of arXiv:1301.6326v3; on the proof of \cite[Prop.~4.11]{MP15}, which
Cor.~4.14 uses, see \cite[Remarks~6.9--6.10]{IIK21}).  At points of the smooth locus, and for every prime $p$, Ito, Ito and Koshikawa compare the $F$-crystal of the K3
surface with that of the Kuga--Satake construction, and the corresponding de~Rham lattice at a lift over a totally
ramified base \cite[Lemmas~6.2, 6.3, Prop.~6.4]{IIK21}, using comparison isomorphisms that are compatible with the
Berthelot--Ogus isomorphism \cite[Prop.~11.5]{IIK21}.
Theorem~\ref{L0086} identifies $\alpha_\cris$, after extension of scalars to $K$, with the de~Rham realization
transported by the Berthelot--Ogus isomorphisms of the K3 surface and of the Kuga--Satake abelian scheme, at the
$\cO_K$-points of the moduli space, $K$ of any ramification, at whose closed point the moduli space is formally
smooth.  At the superspecial points, where the reduction of the moduli space is singular, Madapusi Pera obtains his
isomorphism of $F$-crystals from the full faithfulness of restriction of crystals to the smooth locus
\cite[proof of Cor.~4.14, p.~21]{MP15}.  What this paper adds to the comparison is a proof of that full faithfulness in
a general form: for a scheme locally of finite type over $\F_p$, restriction of crystals of vector bundles to the complement of a closed
set along which the scheme is a local complete intersection, of codimension at least two, is fully faithful
(Lemma~\ref{L0109}), so that Madapusi Pera's isomorphism of $F$-crystals on the smooth locus extends
(Corollary~\ref{L0111}); the identity at every integral point (Theorem~\ref{L0115}); its form in
families of formal deformations (Theorem~\ref{L0085}); and the divisor and full cycle forms above.

\subsection{The prime \texorpdfstring{$2$}{2}}
\label{L0009}

Section~\ref{L0172} treats $p=2$.  Its input from deformation theory is Theorem~\ref{L0184}, stated at every prime
$p$.  Let $L^\diamond$ be a quadratic lattice of signature $(n^\diamond,2)$ that is self-dual at $p$, let $S$ be the smooth
integral canonical model of the associated spinor Shimura variety, with the Kuga--Satake abelian scheme over its
$\mathrm{GSpin}$-cover, and assume the published inputs (L1)--(L5) and (M1)--(M4) of \S\ref{L0173}.  Let
$\cO\to\overline\cO$ be a small extension of artinian local $W$-algebras, the case $2\in I$, $2\ne0$ in $\cO$, for its kernel
$I$, being allowed, let $x$ be an $\cO$-point of the formal neighbourhood of a closed point of the special fibre, with image
$\bar x$, and let $f$ be an endomorphism of the Kuga--Satake abelian variety at $\bar x$ whose closed fibre is special.  Then
an element $\mathrm{ob}_x(f)$ of $I$, defined through Dieudonn\'e displays over the relative frame of the small extension,
vanishes if and only if $f$ lifts to the Kuga--Satake abelian variety at $x$, and the lift is then unique and special
(Theorem~\ref{L0184}(a)).  So the special cycle of a lattice of rank $r$ is cut out, in the complete local ring at a
closed point, by $r$ equations, at every prime (Corollary~\ref{L0186}); and special cycles of the form
$Z(\Xi\perp\langle m\rangle)\times_{Z(\Xi)}Z(\Xi)^{\mathrm{sm}}$ are flat over $\Z_{(p)}$ under the conditions of
Theorem~\ref{L0196}.  Howard and Madapusi state local-equation properties of special cycles on orthogonal Shimura
varieties with hyperspecial level, $p=2$ included \cite[Prop.~2.4.3(1)]{HM22}; Remark~\ref{L0187} relates them to
Theorem~\ref{L0184}.  Theorems~\ref{L0199} and~\ref{L0200} of that section, on the Kuga--Satake comparison
on a residue disc of the moduli space and at its integral points with smooth closed point that come from a number field, are
also stated at every prime and every ramification index; the statements at $p=2$ under (Good$_{2,v}$) are
Theorem~\ref{L0206} and Corollary~\ref{L0207}.

Let $X$ be a K3 surface over $k_0$, defined over a number field $F$ with $K=F_v$ a finite extension of $\Q_2$ of any
ramification index, with a smooth proper scheme model $\mathfrak X$ over $\cO_K$, and let $N$ be the N\'eron--Severi group
of $X$ over $\overline K$.  Condition (Good$_{2,v}$) of Definition~\ref{L0202} asks that some $\zeta\in N$ have
$c_{1,\dR}(\mathrm{sp}\,\zeta)\notin F^2H^2_\dR(\overline X_0)$.  Under (Good$_{2,v}$), the published inputs listed in
Theorem~\ref{L0206}, and (A1)--(A4), (A3$'$) and (A4$'$) for the Kuga--Satake abelian variety $A^{\mathrm{MP}}$ attached
to an admissible polarization, the divisor form and the full cycle form of Theorem~\ref{L0061} hold for $X$, for
the flopped model attached to that polarization, and for $\mathfrak X$ itself whenever its fibre product with the flopped
model is a scheme (Theorem~\ref{L0206}); over an absolutely unramified base, when the primitive root of a
polarization is admissible, $A^{\mathrm{MP}}$ is used over that base (Corollary~\ref{L0207}).

\subsection{Exotic surfaces}
\label{L0010}

A K3 surface $X_0$ over a finite field is \emph{exotic of the first kind} if it has finite height and, after a
finite extension of the field, the torus $Z$ of Theorem~\ref{L0070} has dimension $r=3$, the transcendental
Frobenius polynomial is not a proper power ($e=1$), and $\Xi(X_0)\ne0$ (Definition~\ref{L0212}); its
geometric Picard number is then $16$.  An \emph{algebraic avatar} of a K3 surface $X$ over $k_0$ is an abelian
variety $B$ with good reduction at $v$ with a cycle $\Gamma$ on $X\times B\times B$, defined over $k_0$, that
embeds the transcendental lattice of $X$ in $H^2(B\times B)$ (Definition~\ref{L0213}).

\begin{introthm}\label{L0011}
Let $p$ be any prime and $X$ a K3 surface over $k_0$ with a smooth proper model at $v$, possibly an algebraic
space, whose special fibre $X_0$ is exotic of the first kind, and with $\rho(X)=16$.  Then $X$ has good reduction
at $v$ and an algebraic avatar $(B,\Gamma)$ at $v$, the exotic Tate classes on $\overline X_0^{\,3}$ are linear
combinations of classes of algebraic cycles, and the Tate conjecture holds for all powers of $X_0$.  Assume \textup{(A1)--(A4)} and
\textup{(A3$'$)} for $B$, over the ring of integers of a finite extension of $F_v$ over which $B$ has good
reduction, which may be ramified.  Then the readings of all classes of algebraic cycles on all powers of
$\overline X_0$ generate over $k_0$ a field of transcendence degree exactly $\dim G_X-2$.  If moreover
$\End_{\mathrm{Hdg}}(T(X))=E$, where $T(X)$ is the rational transcendental lattice of $X$ and $E$ the field of
Theorem~\textup{\ref{L0070}(i)} for $X_0$, so that $X$ has complex multiplication, this transcendence degree is exactly $1$.
\end{introthm}

Theorem~\ref{L0011} is Theorem~\ref{L0233}.  That the exotic Tate classes on the cube are linear combinations
of classes of algebraic cycles, and that the Tate conjecture holds for all powers of $X_0$, are due to Li
\cite[Theorems~1.1, 1.2]{Li26}.  For every K3 surface over a finite field of geometric Picard number at least
$16$, the Tate conjecture holds for all its powers, $\ell$-adically and in crystalline cohomology
(Theorem~\ref{L0236}); this is due to Li \cite[Corollaries~5.3, 5.4]{Li26}; for geometric Picard number
at least $18$ it follows from \cite[Propositions~5.3, 5.7]{IIK25} (the former after \cite{Mil19}); and for
supersingular surfaces it is due to Ito, Ito and Koshikawa \cite[Remark~1.6(3), Lemma~10.7 and
Remark~10.8]{IIK21}.  The algebraic cycles on the cube come from a theorem of Floccari on the Kuga--Satake
correspondence \cite[Thm.~5.11(i)]{Flo26}; Li's proof runs along the same lines as ours: a lift to characteristic
zero, Floccari's theorem, and a Tate theorem for abelian varieties over finite fields.

In a separate paper, Li \cite[Thm.~2.2]{Li26F} describes the lattice of Frobenius relations modulo roots of unity
as the integral kernel of a signed Newton-slope matrix.  Choosing one embedding from each conjugate pair identifies
this kernel with $\Xi(X_0)$ in Theorem~\ref{L0070}(iii).  Both proofs use valuations and Kronecker's theorem.
Li's quadratic norm criterion and parity obstruction \cite[Thm.~2.9 and Cor.~2.10]{Li26F} give the relation
$\psi_F\in\Xi(X_0)$ and the evenness of $d_0$ in Lemma~\ref{L0246}(i) when $p$ does not split in $F$.
We prove these facts directly by pairing the two halves of a decomposition group orbit.
For $r=4$, Li \cite[Thm.~5.7 and Prop.~6.2]{Li26F} gives a structural proof of the rank-one classification
in Lemma~\ref{L0246}(ii), which we obtain independently by enumerating the pairs $(\Gamma,O)$.
We claim no novelty for these lattice results.  Our additional conclusion concerns Andr\'e's $p$-adic periods.
Under the hypotheses of Lemma~\ref{L0249}(iii), the classes of nonzero $Z$-weight contribute exactly
$\rank\Xi$ to the transcendence degree over the field generated by the readings of the weight-zero classes.

Two explicit surfaces show that exotic Tate classes occur outside the case of Picard number $16$.  The K3
surface $X_0\colon y^2=x^3+g_0(t)^2$ over $\F_{25}$ of Theorem~\ref{L0252} has height $2$ and geometric
Picard number $14$, and the fibre $X_1$ over $\F_{25}$ of Theorem~\ref{L0253} has geometric Picard
number $10$; both are exotic, the Tate conjecture holds for all their powers, their exotic Tate classes are
linear combinations of classes of algebraic cycles, and the full cycle form of the genericity statement holds for their lifts in the
explicit families of Section~\ref{L0208}, under (A1)--(A4) and (A3$'$) for the abelian varieties of explicit
algebraic correspondences.  For $X_0$, at a lift with complex multiplication over an unramified base, the
transcendence degree is exactly $1$, under the same hypotheses.  The Tate
conjecture for all powers is known for ordinary K3 surfaces, for neat ones, and for those of geometric Picard
number at least $16$ (Remark~\ref{L0254}); $X_0$ and $X_1$ are none of these.  The Tate statements for
them rest on Theorem~\ref{L0244}, the Tate conjecture for all powers of a K3 surface over a finite field
dominated by a product of curves.

\subsection{Hyperk\"ahler varieties and cubic fourfolds}
\label{L0012}

Section~\ref{L0260} carries the divisor form to hyperk\"ahler varieties of K3$^{[n]}$ type, and, to cubic fourfolds, the
corresponding form for the classes of codimension-two cycles and the full cycle form, over bases of any ramification index $e$.
Each of its conclusions that uses (A1)--(A4), (A3$'$) and (A4$'$) for the Kuga--Satake abelian variety concerned,
taken with its model over the given base, is an implication from them, and states them as hypotheses.
Theorem~\ref{L0270} works with an abstract period chart: at an integral point through a smooth point of the chart,
the primitive divisor classes of the reduction are the crystalline realizations of the special endomorphisms of the
abelian scheme, and the divisor form follows.  Let $n\ge1$, $p>n+1$, and let $(X,\xi)$ be a polarized variety of
K3$^{[n]}$ type over a number field, with $K=F_{0,v}$ of any ramification index, such that $(X_K,\xi)$ extends to a
smooth projective scheme over $\cO_K$ with a relatively ample class whose geometric special fibre is of K3$^{[n]}$
type, with $\xi_0$ primitive in its Picard group (Int$_v$), and with $c_{1,\dR}(\xi_0)\notin F^2$ (Sm$_v$), which holds
when $p$ does not divide the Beauville--Bogomolov square of $\xi$.  Then $(X,\xi)$ has a Kuga--Satake abelian variety
$A$ with good reduction after a $v$-unramified enlargement, and, under (A1)--(A4), (A3$'$) and (A4$'$) for $A$, the
crystalline Chern classes of the line bundles on the geometric special fibre form a $k_0$-marking, and their readings
generate over $k_0$ a field of transcendence degree $\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$
(Theorem~\ref{L0273}).  For a cubic fourfold $Y$ with a smooth cubic model over $\cO_K$, $e$ arbitrary and $p\ge7$,
the same holds for the classes of codimension-two cycles on the geometric special fibre, with transcendence degree
$\dim G_Y-\dim\operatorname{Fix}_{G_Y}(P_Y^{T_Y})$, under the same hypotheses for the Kuga--Satake abelian variety of
its Fano variety of lines (Theorem~\ref{L0277}); and when the nonzero weights of $T_Y$ are $\pm\lambda_1,\dots,\pm\lambda_m$,
each of multiplicity one, with $\lambda_1,\dots,\lambda_m$ linearly independent, the readings of all classes of algebraic cycles on all powers of the geometric special fibre
generate a field of transcendence degree $\dim G_Y-\dim T_Y$ (Theorem~\ref{L0278}).  For the Fermat cubic fourfold
and $p\equiv2\bmod3$, $p\ge11$, that transcendence degree is exactly $1$ (Corollary~\ref{L0279}).

The following cases of the Tate statements contained in these theorems are known.  For divisors on varieties of K3$^{[n]}$ type over an
absolutely unramified base they are due to Charles \cite[Thm.~4, Cor.~5]{Cha13}, for $p\ge5$ with $p>2n$ and $p$ prime to
the square of an ample class (see also the erratum to \cite{Cha13}, which adds hypotheses to Thm.~4 and states that
Cor.~5 still holds); in the $\ell$-adic form, the Tate conjecture for divisors on all smooth proper varieties over
finitely generated fields of positive characteristic---and in particular on every variety of K3$^{[n]}$ type over every
finite field, without hypotheses on $p$, $n$, the polarization square or the base---is proved by OpenAI
\cite[Main Theorem, \S1.1]{OAI26}; for codimension-two cycles on cubic fourfolds, in the $\ell$-adic form, to Charles
\cite[Cor.~6]{Cha13} for $p\ge5$ (the erratum states that Cor.~6 still holds), to Levin \cite{Lev01} for ordinary reduction, and to Madapusi Pera
\cite[Thm.~5.14(3)]{MP15} for odd $p$, with a sketch of proof; for supersingular reduction the integral crystalline form
is due to Yang \cite[Prop.~5.2.2]{Yan23}, after Charles and Pirutka.  For all powers of an ordinary cubic fourfold the
Tate conjecture is due to Zarhin \cite[Cor.~5.2]{Zar04}, after Levin, in its $\ell$-adic form.  When $T_Y=1$, the Tate conjecture for all powers of $Y_0$ follows from a theorem of Fu, Huang and Li
\cite[Thm.~1.9]{FHL26}, applied to the Fano variety of lines with the Abel--Jacobi correspondence.  The identification of the classes with special
endomorphisms is due to Madapusi Pera for K3 surfaces \cite[Thm.~4.17(4)]{MP15}, to Yang for varieties of
K3$^{[n]}$ type \cite[Thm.~3.3.9(e)]{Yan23}, and, for cubic fourfolds, it is \cite[Thm.~5.14(2)]{MP15}, given there with a
sketch of proof.  In the other cases, and for the $p$-adic period
forms, Section~\ref{L0260} gives implications from (A1)--(A4), (A3$'$) and (A4$'$).

\subsection{Further credits}
\label{L0013}

The Kuga--Satake construction is due to Kuga and Satake \cite{KS67}, in the form of Deligne \cite{Del72}, and its
motivated character to Andr\'e \cite{And96MA}. For the Kuga--Satake variety, Andr\'e deduced good reduction from the triviality of inertia on the primitive
$\ell$-adic cohomology alone, given a rational level structure of level $3$ or $4$, invertible in the base ring
\cite[Lemma~9.3.1 and Remark~9.3.2]{And96MA}; Fu, Li, Takamatsu and Zou obtain, for hyperk\"ahler varieties, K3
surfaces included, under essentially good reduction and in every residue characteristic, $2$ included, good reduction of
the Kuga--Satake variety attached to a level structure \cite[Cor.~5.16]{FLTZ26}; and for K3 surfaces and $p\ne2$,
Liedtke and Matsumoto prove that the Kuga--Satake variety of a K3 surface with good reduction is defined, with good
reduction, over a finite unramified extension \cite[Thm.~1.7(1)]{LM18}.  The integral Kuga--Satake construction we use for $p$ odd is that
of Madapusi Pera \cite{MP15}; for the integral comparison at supersingular points we use Kisin's construction of
integral models \cite{Kis17}.  The potential good reduction results of Matsumoto \cite[Thm.~1.1]{Mat15} and of
Chiarellotto, Lazda and Liedtke \cite[Thm.~1.1]{CLL19} are criteria under hypotheses that do not apply, or whose
known source does not apply, in the situation of Corollary~\ref{L0132}.  Theorem~\ref{L0123} obtains
the good reduction of the isogenous surface from the theorem of Bragg and Yang \cite[Thm.~8.10]{BY23}, and for $p\nmid d$
the conclusions of Theorem~\ref{L0129} are among theirs.  For heights $2$ to $10$, Theorem~\ref{L0123} uses the theorem of
D'Addezio and van Hoften \cite[Thm.~8.3.2]{DvH} with its application to orthogonal Shimura varieties in
\cite[\S8.5]{DvH}; at $p=3$, part~(b) of Theorem~\ref{L0129} uses a result of Bragg and Lieblich
\cite[Cor.~5.1.8]{BL18}.

\subsection{Organization}
\label{L0014}

Section~\ref{L0015} fixes the notation, lists the inputs and the properties (A1)--(A4), and proves
Theorem~\ref{L0005}.  Section~\ref{L0046} treats the integral Kuga--Satake construction for $p$ odd over an
absolutely unramified base and proves the divisor and full cycle forms.  Section~\ref{L0068} studies the
exotic lattice, the Berthelot--Ogus isomorphisms in families, ramified bases, the superspecial points and
supersingular and finite-height reduction, and proves Theorem~\ref{L0007}.  Section~\ref{L0154} treats K3 surfaces
whose Picard number jumps by at most one under reduction, the configuration (W1$^\circ$), and the lifting of line bundles
through the formal Brauer group of the universal deformation.  Section~\ref{L0172} treats the prime $2$.  Section~\ref{L0208} treats exotic Tate classes and
proves Theorem~\ref{L0011}.  Section~\ref{L0260} treats hyperk\"ahler varieties of K3$^{[n]}$ type and cubic
fourfolds.

\section{K3 surfaces and motives with an abelian model}
\label{L0015}

This section carries the properties (A1)--(A4) of \S\ref{L0018} from abelian varieties to the
motives in the tensor category generated by the first cohomology of an abelian variety, and in
particular to the primitive second cohomology of a K3 surface.  Theorem~\ref{L0040}
deduces, from the properties (A1)--(A4) for an abelian variety $A$
(\S\ref{L0018}), the genericity of the Berthelot--Ogus comparison for every motive $M$
in $\langle h^1(A)\rangle$, in two forms: for the crystalline classes marked by algebraic cycles
on powers of the reduction of $A$, and for the Frobenius matrix in a de~Rham frame.
Theorem~\ref{L0044} applies this to K3 surfaces through the Kuga--Satake construction, at
every prime $p$.  The comparison between a K3 surface and its Kuga--Satake variety is rational: it
rests on the compatibility of the Berthelot--Ogus isomorphism with motivated cycles
(Theorem~\ref{L0022}), which is due to Andr\'e, with the compatibility of $p$-adic
comparison maps proved by Ito, Ito and Koshikawa.  In Theorems~\ref{L0040}
and~\ref{L0044} no integral Kuga--Satake construction and no comparison on integral models of
Shimura varieties is used; the $p$-adic input is the crystalline comparison theorem
(\S\ref{L0017}).  Theorem~\ref{L0061}, for $p$ odd and good reduction over an
absolutely unramified base, treats the crystalline Chern classes of the line bundles on the reduction,
and the classes of algebraic cycles on its powers under a condition on the Frobenius weights; its
proof uses the integral Kuga--Satake construction of Madapusi Pera.

\subsection{Notation and conventions}
\label{L0016}

The following notation is used throughout the paper.

\emph{Fields.}  Throughout, $k_0=\Qbar$, with its fixed embeddings
$k_0\hookrightarrow\C$ and $k_0\hookrightarrow\Cp$; $v$ is the place of $k_0$ above $p$ given by
the second.  For a number field $F\subset k_0$, $K=F_v$ is the closure of $F$ in $\Cp$, $\cO_K$ its
ring of integers, $\F_q$ its residue field ($q=p^f$), $K_0=W(\F_q)[1/p]$, and $\overline K$ the
algebraic closure of $K$ in $\Cp$, which contains $k_0$.  Every statement below allows $F$ to be
enlarged finitely many times; every enlargement is made after the finitely many data of the
statement have been fixed.

\emph{Good reduction.}  A smooth projective variety $Z$ over $k_0$ has \emph{good reduction at
$v$} if, for some number field $F$, $Z$ is defined over $F$ and $Z_K$ is the generic fibre of a
smooth proper scheme $\mathcal Z$ over $\cO_K$; then $Z_0=\mathcal Z\otimes\F_q$ is the special
fibre.  This is potential good reduction: the field $F$ may have to be enlarged, and the
enlargement may be ramified at $v$.

\emph{Motives.}  $\mathrm{Mot}(k_0)$ is Andr\'e's category of motives for motivated cycles over
$k_0$ \cite{And96}, and $\langle N\rangle$ is the full Tannakian subcategory generated by an object
$N$ (tensor constructions, duals, direct summands).  $\Q(-1)=h^2(\mathbf P^1)$.  A motive $M$ has
realizations $H_B(M)$ over $\Q$, $H_{\dR}(M)$ over $k_0$ and $H_p(M)$ over $\Qp$; when $M$ is
defined over $F$ (after enlarging $F$), $H_{\dR}(M)=H_{\dR}(M/F)\otimes_Fk_0$, and $\Gal(\overline
K/K)$ acts on $H_p(M)$.  A \emph{tensor construction} $T(M)$ is a direct sum of tensor products of
copies of $M$ and $M^\vee$.  The group $G_M\subset\GL(H_{\dR}(M))$ is the stabilizer of the de~Rham
components of all motivated classes in all tensor constructions on $M$; it is a linear algebraic
group over $k_0$.  For $M$ in $\langle h^1(A)\rangle$, $A$ an abelian variety, it is the
$k_0$-form of the Mumford--Tate group of $M$ (input (Mot)(i) below), so it is connected and
reductive.

\emph{Abelian models.}  An \emph{abelian model} of a motive $M$ is an abelian variety $A$ over
$k_0$ with good reduction at $v$ such that $M\in\langle h^1(A)\rangle$; then $\rho_M\colon G_A\to
G_M$ is the induced surjection.

\emph{Comparisons.}  For $\mathcal Z$ as above, $\mathrm{BO}\colon H_{\dR}(Z_K/K)\to
H_{\cris}(Z_0/W(\F_q))\otimes_WK$ is the Berthelot--Ogus isomorphism (input (BO)).  $B_{\dR}\supset
B_{\cris}$ are Fontaine's rings, $t\in B_{\cris}$ is the element attached to a generator
$\varepsilon$ of $\Zp(1)$, so that $g\cdot t=\chi(g)t$ for the cyclotomic character $\chi$ and
$\varphi(t)=pt$.  For a $\Qp$-representation $V$ and $j\in\Z$, $\mathrm{tw}_j\colon V(j)\to
V\otimes B_{\cris}$ is the map $w\otimes\varepsilon^{\otimes j}\mapsto w\otimes t^j$; it is
Galois-equivariant and $\varphi\circ\mathrm{tw}_j=p^j\,\mathrm{tw}_j$.  For a crystalline
representation $V$ of $\Gal(\overline K/K)$, $D_{\cris}(V)=(V\otimes B_{\cris})^{\Gal(\overline
K/K)}$ and $D_{\dR}(V)=(V\otimes B_{\dR})^{\Gal(\overline K/K)}=D_{\cris}(V)\otimes_{K_0}K$.

\emph{Genericity.}  Let $\Omega\supset k_0$ be a field and $Y$ an irreducible variety over $k_0$.
A point $y\in Y(\Omega)$ is \emph{$k_0$-generic} if it lies on no proper closed subvariety of $Y$
defined over $k_0$; this holds if and only if the field generated over $k_0$ by the coordinates of
$y$ has transcendence degree $\dim Y$.  We write $\Omega=\Cp$ throughout.

\subsection{Inputs}
\label{L0017}

The proofs of \S\S\ref{L0019}--\ref{L0043} use the following theorems, each in
the form stated.  None of them carries a condition on $p$ or on the ramification of $K$ over $\Qp$. Through \S\ref{L0018} they also use the crystalline cycle classes (G), the base change (Fl) and Lemma~\ref{L0058}(ii), (iii) of Section~\ref{L0046}, which carry no condition on $p$ either.  The
further inputs used for Theorem~\ref{L0061} are listed in \S\ref{L0047}.

\smallskip
\noindent(W) \emph{Weil cohomologies.}  For smooth projective varieties $Y$ over a field $K$ of
characteristic~$0$, \'etale cohomology $H^\bullet(Y_{\overline K},\Qp)$ and algebraic de~Rham
cohomology $H^\bullet_{\dR}(Y/K)$ satisfy the K\"unneth formula, Poincar\'e duality with the trace
normalized to take the value $1$ on the class of a point of each geometric component, and the hard
Lefschetz theorem for every ample class; cycle classes are multiplicative and compatible with
pull-back, and push-forward along a projection is the transpose of pull-back under the trace
pairings.  The operations on \'etale cohomology are $\Gal(\overline K/K)$-equivariant, and \'etale
cohomology does not change under an extension of algebraically closed fields of
characteristic~$0$.  All varieties below are defined over number fields, and for them these
properties follow from those of the Betti cohomology of $Y(\C)$ through the comparison theorems
of Artin and of Grothendieck \cite[Theorem~21.1]{MilLEC}, \cite[Lemma~59.90.2, Tag~0F0B]{Stacks} (with coefficients $\Z/p^n\Z$, then passing to the limit over $n$ and inverting $p$),
\cite[(5.2), p.~120]{Del68} (by GAGA, $Y$ being smooth and projective), which are compatible with cycle
classes \cite[\S2.4, p.~17]{And96}, and from Hodge theory.

\smallskip
\noindent(BO) \emph{Berthelot--Ogus.}  For $\mathcal Z$ smooth and proper over $\cO_K$ there is a
canonical isomorphism $\mathrm{BO}\colon H^n_{\dR}(Z_K/K)\to H^n_{\cris}(Z_0/W(\F_q))\otimes_WK$
\cite[(2.4), (2.5), pp.~169--171]{BO83}, stated there for any complete discretely valued field of
characteristic~$0$ with perfect residue field, with no condition on ramification.  It is
compatible with first Chern classes of line bundles on $\mathcal Z$ \cite[(3.7),
pp.~178--179]{BO83}, and with base change to a finite extension $K'/K$, under
$H_{\cris}(Z_0\otimes\F_{q'}/W(\F_{q'}))=H_{\cris}(Z_0/W(\F_q))\otimes_{W(\F_q)}W(\F_{q'})$
\cite[(2.7), pp.~171--172]{BO83}, \cite[Tag~07MU]{Stacks}.  In particular the coordinates of $\mathrm{BO}$ in a $k_0$-basis
of $H_{\dR}(Z/k_0)$ and a $W(\F_q)[1/p]$-basis of $H_{\cris}(Z_0/W(\F_q))[1/p]$ do not change when
$F$ is enlarged.  Compatibility of $\mathrm{BO}$ with cup products is not stated in
\cite{BO83}; it follows from (dR) and (cris) below.

\smallskip
\noindent(dR) \emph{The de~Rham comparison.}  For $Y$ smooth and proper over a finite extension
$K$ of $\Qp$, with no condition on reduction, there is a filtered, $\Gal(\overline
K/K)$-equivariant, $B_{\dR}$-linear isomorphism
\[
  \gamma_Y\colon H^n(Y_{\overline K},\Qp)\otimes_{\Qp}B_{\dR}\longrightarrow
  H^n_{\dR}(Y/K)\otimes_KB_{\dR},
\]
the inverse of the map $c_{\dR,Y}$ of \cite[\S11.1, p.~58]{IIK21}, built from \cite[Thm.~8.4]{Sch13};
another construction of the same map is \cite[Thm.~13.1]{BMS18}.  It is (a) functorial for
pull-back and (b) compatible with cup products \cite[\S11.1, p.~58]{IIK21}; (c) compatible with
Chern classes of vector bundles, hence with classes of algebraic cycles:
$\gamma_Y(\mathrm{tw}_j\,\mathrm{cl}_p(W))=\mathrm{cl}_{\dR}(W)\otimes1$ for every cycle $W$ of
codimension $j$ \cite[Prop.~11.2, Cor.~11.3, pp.~59--60]{IIK21}, and with trace maps
\cite[Cor.~11.4]{IIK21}; and (d) compatible with finite extensions $K'/K$, since it depends only
on $Y_{\Cp}$ \cite[Thm.~13.1 and Remark~13.20]{BMS18}.

\smallskip
\noindent(cris) \emph{The crystalline comparison.}  For $\mathcal Z$ smooth and proper over
$\cO_K$ (a scheme; more generally an algebraic space whose two fibres are schemes
\cite[p.~60]{IIK21}), the representation $H^n(Z_{\overline K},\Qp)$ is crystalline, and the
crystalline comparison map of \cite[Thm.~1.1(i)]{BMS18} induces a Frobenius-equivariant
$K_0$-linear isomorphism
\[
  \beta_{\mathcal Z}\colon H^n_{\cris}(Z_0/W(\F_q))[1/p]\longrightarrow
  D_{\cris}\bigl(H^n(Z_{\overline K},\Qp)\bigr),
\]
which is (a) functorial in $\mathcal Z$ for pull-back and push-forward, and (b) compatible with cup
products, with Chern classes of vector bundles on $\mathcal Z$, with classes of algebraic cycles on
$\mathcal Z$ and with trace maps (the last two for $\mathcal Z$ a scheme) \cite[Cor.~11.6, p.~62]{IIK21}; and (c) such that the composite
$H_{\dR}(Z_K/K)\xrightarrow{\mathrm{BO}}H_{\cris}(Z_0/W)\otimes_WK\xrightarrow{\beta\otimes1}
D_{\cris}\otimes_{K_0}K=D_{\dR}(H^n(Z_{\overline K},\Qp))$ is the isomorphism induced by
$\gamma_{Z_K}^{-1}$ on Galois invariants \cite[Prop.~11.5, p.~61]{IIK21}.  There is no condition
on $p$ or on the ramification of $K$ \cite[p.~58]{IIK21}.

\smallskip
\noindent(KS) \emph{Kuga--Satake.}  Let $(X,\xi)$ be a polarized K3 surface over $k_0$,
$P=P^2(X)(1)$ its primitive part, of rank $21$, and $C^+(P)$ the even Clifford algebra of
$P_B=P^2_B(X)(1)$ with its quadratic form.  There are an abelian variety $A$ over $k_0$, a
$\Q$-algebra $C\subset\End^0(A)$ and an isomorphism of $\Q$-Hodge structures $C^+(P_B)\cong
\End_C(H^1_B(A))$, the Hodge structure on $C^+(P_B)$ being the one induced by conjugation \cite[(3.3.3), p.~214; Prop.~4.5, p.~216; Prop.~5.7, p.~219]{Del72}; $A$ is
defined over a finite extension of any field of definition of $(X,\xi)$ \cite[Prop.~6.5,
p.~222]{Del72}.  Let $z\in C(P_B)$ be the product of the vectors of an orthogonal basis.  Since
$\dim P_B=21$ is odd, $z$ is central in the Clifford algebra $C(P_B)$, it is odd, $z^2\in\Q^\times$,
and $z$ is fixed by the Clifford group.  So $\iota_B\colon P_B\to C^+(P_B)\cong\End_C(H^1_B(A))$,
$w\mapsto wz$, is an injective morphism of Hodge structures, and its image generates
$\End_C(H^1_B(A))$ as a $\Q$-algebra, because $(wz)(w'z)=z^2ww'$ and the products $ww'$ generate
$C^+(P_B)$.

\smallskip
\noindent(Mot) \emph{Andr\'e.}  (i) Every Hodge cycle on an abelian variety is motivated
\cite[Th\'eor\`eme~0.6.2, p.~9, and \S6.3, Remarque~1, p.~33]{And96}; hence on $\langle h^1(A)\rangle$ the motivated classes are
the Hodge classes, and $G_M$ is the $k_0$-form of the Mumford--Tate group.  (ii) For a K3 surface
$X$ over $k_0$, the morphism $\iota_B$ of (KS) is the Betti realization of a motivated morphism
$\iota\colon P\to\End(h^1(A))$ defined over $k_0$ \cite[Prop.~6.2.1, p.~224; Cor.~6.2.3,
p.~225; Lemma~6.4.1, p.~226; Prop.~6.4.3, p.~227; Lemma~6.5.1, p.~228]{And96MA}, the K3 case being
covered by \cite[p.~207]{And96MA}.  (iii) A motivated cycle $\mathrm{pr}_*(\alpha_1\cup*_{\cL}
\alpha_2)$ has realizations in Betti, de~Rham and $\ell$-adic cohomology (for every prime $\ell$,
$\ell=p$ included) given by the same formula, compatible with the comparison isomorphisms
\cite[D\'ef.~1, p.~14; Prop.~2.3 and \S2.4, p.~17]{And96}, and it is defined over a finite
extension of any field of definition of its data \cite[Scolie~2.5~a), pp.~17--18]{And96}.
Andr\'e's category of motives over $k_0$ is a semisimple Tannakian category over~$\Q$
\cite[Th\'eor\`eme~0.4, p.~8; \S\S4.2--4.4, pp.~22--23]{And96}.

\smallskip
\noindent(ST) \emph{Serre--Tate, Grothendieck.}  An abelian variety over $K$ has good reduction if
and only if $T_\ell$ is unramified for one (equivalently every) prime $\ell\ne p$
\cite[Thm.~1]{ST68}; if the image of inertia in $\GL(T_\ell)$ is finite, it has good reduction
over a finite extension of $K$ \cite[Thm.~2(i)]{ST68}.  For a continuous representation of
$\Gal(\overline K/K)$ on a finite-dimensional $\Q_\ell$-vector space, $\ell\ne p$, some open
subgroup of inertia acts unipotently \cite[Appendix]{ST68}.  If $Y$ has good reduction over $K$,
inertia acts trivially on $H^m(Y_{\overline K},\Q_\ell)$ for every $m$ and every $\ell\ne p$
(the specialization theorem for proper smooth morphisms \cite[Exp.~XVI, Cor.~2.2, pp.~214--215]{SGA4}; see
\cite[Thm.~2.4, p.~6]{LM18}).

\smallskip
\noindent(KM) \emph{Katz--Messing.}  For a smooth projective variety over $\F_q$, the
characteristic polynomial of the $q$-Frobenius on crystalline cohomology with $\Qp$-coefficients
after inverting $p$ is the characteristic polynomial on $\ell$-adic cohomology,
$\ell\ne p$ \cite[Thm.~1, p.~74]{KM74}; it has integer coefficients
\cite[Th\'eor\`eme~(1.6), p.~276]{Del74W} (see also \cite[p.~73, (D1)]{KM74}).

\smallskip
\noindent(T) \emph{Tate.}  For abelian varieties $B,B'$ over $\F_q$ the map
$\Hom(B,B')\otimes\Q_\ell\to\Hom_{\Gal}(V_\ell B,V_\ell B')$ is an isomorphism for $\ell\ne p$
\cite[Main Theorem, p.~134]{Tat66}.  It is used in the proof of \cite[Proposition~15.15]{BakI} to describe the algebra of
endomorphisms of the reduction in the common model, and enters
\S\S\ref{L0019}--\ref{L0043} only through (A1); it is used directly in the proof
of Theorem~\ref{L0061}(1).

\smallskip
Standard facts on algebraic groups and Tannakian categories are cited where they are used.

\subsection{The properties (A1)--(A4)}
\label{L0018}

Let $A$ be an abelian variety over $k_0$ with good reduction at $v$, $F$ a number field over which
$A$ has a good model, $A_0$ its reduction and $\pi_A$ the $q$-Frobenius endomorphism of $A_0$.
The paper \cite{BakI} works with covariant realizations \cite[\S13.1]{BakI}; we use the contragredient form of each
statement below, taking the covariant de~Rham and crystalline realizations of $A$ to be the duals of
$H^1_{\dR}(A)$ and $H^1_{\cris}(A_0)$, with the dual of $\mathrm{BO}$ (they are the Lie algebra of the
universal vector extension of $A$ and its crystal \cite{MM74}; only the dual description is used).  The map $g\mapsto
{}^tg^{-1}$ carries each group below isomorphically, over $k_0$, onto its contragredient, and
carries cosets to cosets, so genericity statements are unchanged.  With this convention, the
following hold for $A$; we refer to them as (A1)--(A4) \emph{for $A$}.
\smallskip
\noindent\emph{The notions in (A1)--(A4).}  \emph{Tensor spaces and twists.}  In the contragredient form used here,
$V_\dR(A)=H^1_\dR(A/k_0)$, $V_B(A)=H^1(A(\C),\Q)$, $V_\ell(A)=H^1(A_{\overline K},\Q_\ell)$ and
$V_\cris(A)=H^1_\cris(A_0/W(\F_q))[1/p]$, and $T^{a,b}(V)=V^{\otimes a}\otimes(V^\vee)^{\otimes b}$ in each realization,
with the standard action of $\GL(V)$.  Fix a polarization of $A$, given, after enlarging $F$, by an ample line bundle
$L$ on the good model.  In each realization the class of $L$, respectively of its reduction $L_0$, gives a perfect
pairing of $V$ with itself with values in the Tate object, which identifies $V^\vee$ with a Tate twist of $V$; so the
Tate object is a direct summand of a space $T^{a,b}(V)$, compatibly with the comparisons, every Tate twist of a space
$T^{a,b}(V)$ is a direct summand of a space $T^{a',b'}(V)$, and we use only the spaces $T^{a,b}$.  Through this
identification and the K\"unneth formula, $T^{a,a}(V)$ is a direct summand of $H^{2a}(A^{2a})(a)$ in each realization.
For a variety $Y_0$ over $\F_q$ with $q$-Frobenius endomorphism $\pi$, $\pi$ acts on $H^{2r}(Y_0)(r)$,
$\ell$-adically and crystallinely, by $q^{-r}\pi^*$; this is the action that fixes the class of $L_0$ and the classes of
the algebraic cycles defined over $\F_q$ (crystallinely by Lemma~\ref{L0058}(iii); $\ell$-adically because the cycle class in $H^{2r}(\overline Y_0,\Q_\ell(r))$ of a cycle over $\F_q$ is Galois-invariant), and on the spaces $T^{a,b}(V_\cris)$ it
is the standard action of $\pi^*\in\GL(V_\cris)$.

\emph{The generic side.}  The \emph{generic Hodge tensors} of $A$ are the elements of the spaces $T^{a,b}(V_B)$ fixed
by the Mumford--Tate group of $A$.  That group contains the homotheties, so they lie in the spaces $T^{a,a}(V_B)$,
where they are Hodge classes on $A^{2a}$, hence motivated, with $k_0$-rational de~Rham components in
$T^{a,a}(V_\dR)$ ((Mot)(i), (iii)); their common stabilizer is the Mumford--Tate group \cite[Props.~3.1(c), 3.4, 3.6]{Del82},
and its $k_0$-form in $\GL(V_\dR)$ is $G_A$.  The \emph{category $\mathcal C(A)$ of generic Hodge tensors} has as
objects the pairs $(T,e)$, $T$ a finite direct sum of spaces $T^{a,b}(V)$ and $e$ an idempotent generic Hodge tensor
in $\End(T)$, and as morphisms the generic Hodge tensors in the spaces of homomorphisms; by (Mot)(i) it is
$\langle h^1(A)\rangle$, with $h^1(A)=(V,\mathrm{id})$, and $\omega_\dR$, $\omega_B$, $\omega_\ell$ are its realizations.

\emph{The special side.}  Let $\breve K_0\subset\Cp$ be the union of the fields $W(\F_{q'})[1/p]$, $\F_{q'}$ finite
over $\F_q$.  In (A1), a \emph{class of an algebraic cycle} on $(A_0\otimes\Fpbar)^m$ is the crystalline class (G) of a
cycle with rational coefficients defined over some $\F_{q'}$, in $H_\cris(A_0^m\otimes\F_{q'}/W(\F_{q'}))[1/p]
\otimes\breve K_0$ (Fl), with its $\ell$-adic class when $\omega_\ell$ is used, which is well defined on the morphisms of $\mathcal C_0(A)$ under (A3$'$) of \S\ref{L0047}.  A class $c$ on a product
$Y_0\times Y'_0$ of powers acts in every realization as the correspondence $y\mapsto\mathrm{pr}_{1*}(c\cup
\mathrm{pr}_2^*y)$, and composition in $\mathcal C_0(A)$ is composition of correspondences.  The object $h^1(A_0)$ is
cut out of the motive of $A_0$ by the K\"unneth projector onto $H^1$, which is a $\Q$-linear combination of the
classes of the graphs of the multiplications $[n]$, $n$ prime to $p$, since $[n]^*$ is multiplication by $n^i$ on
$H^i=\Lambda^iH^1$; and $\omega_\cris$ is the functor to $\breve K_0$-vector spaces so obtained.  In particular, for
$f\in\End(A_0\otimes\Fpbar)$, the morphism $\mathbf 1\to\End(h^1(A_0))$ attached to $f$ is the K\"unneth component of
the class of the graph of $f$, and its crystalline realization is $f^*$ (Lemma~\ref{L0058}(ii)).

\emph{Specialization.}  A \emph{specialization functor} is a $\Q$-linear tensor functor
$\mathrm{sp}\colon\mathcal C(A)\to\mathcal C_0(A)$ carrying $h^1(A)$ to $h^1(A_0)$, the Tate object to the Tate object
and the class of $L$ to that of $L_0$; (A4) says what it does to the other generic Hodge tensors.  Finally
$V_{\mathrm{sp}}(A)=\omega_0(h^1(A_0))$ for the fibre functor $\omega_0$ of (A1), and ``the generic Hodge tensors of
$A$ are the same $k_0$-rational tensors'' in (A1) means that for every generic Hodge tensor $t$ the vectors $t_\dR$ and
$\omega_0(\mathrm{sp}\,t)$ have the same coordinates under $V_\dR(A)=V=V_{\mathrm{sp}}(A)$.

\smallskip
\noindent(A1) \emph{The model} (compare \cite[Propositions~15.28 and~15.29]{BakI}).  There are: a $k_0$-vector space $V$
with identifications $V_{\dR}(A)=V=V_{\mathrm{sp}}(A)$ in which the generic Hodge tensors of $A$
are the same $k_0$-rational tensors; their stabilizer $G_A\subset\GL(V)$, a $k_0$-form of the
Mumford--Tate group of $A$; a semisimple $\Q$-linear rigid tensor category $\mathcal C_0(A)$
generated by $h^1(A_0)$ and the Tate object, whose morphisms are classes of algebraic cycles with
rational coefficients on powers of $A_0\otimes\Fpbar$; a specialization tensor functor
$\mathrm{sp}$ from the category $\mathcal C(A)$ of generic Hodge tensors of $A$ to
$\mathcal C_0(A)$; a $k_0$-valued fibre functor $\omega_0$ on $\mathcal C_0(A)$ with
$\omega_0(h^1(A_0))=V_{\mathrm{sp}}$; a tensor isomorphism
$\theta\colon\omega_0\otimes\Cp\to\omega_{\cris}\otimes\Cp$, unique up to $H_A(\Cp)$, where
$\omega_{\cris}$ is the crystalline realization; the group $H_A=\operatorname{Aut}^\otimes(\omega_0)
\subset G_A$, which is the identity component of the Zariski closure of the powers of
$\omega_0(\pi_A)$, a torus (it is written $H_C$ in \cite[Theorem~13.2]{BakI}, $C$ being the
reduction); and the comparison point $x=\theta^{-1}\circ\mathrm{BO}_A\in G_A(\Cp)$.

\smallskip
\noindent(A2) \emph{The theorem} (compare \cite[Theorem~13.2(a)]{BakI}).  The image of $x$ in $(H_A\backslash G_A)(\Cp)$ is
$k_0$-generic.

\smallskip
\noindent(A3) \emph{The Tate input} (compare \cite[Proposition~15.12(a) and Lemma~15.19(a)]{BakI}).  For every tensor construction $T$,
the algebraic classes span the $H_A$-invariants: $\Hom_{\mathcal C_0(A)}(\mathbf 1,T)\otimes
k_0=\omega_0(T)^{H_A}$.

\smallskip
\noindent(A4) \emph{Specialization} (compare \cite[Corollary~15.23 and \S15.5]{BakI}).  A Hodge class on a power of $A$
specializes to the class of one algebraic cycle with rational coefficients on the corresponding
power of $A_0$, and the crystalline class of that cycle is the $\mathrm{BO}$-image of the de~Rham
component of the Hodge class.  So $\mathrm{BO}$ is a tensor isomorphism
$\omega_{\dR}\otimes K\to(\omega_{\cris}\circ\mathrm{sp})\otimes K$ on $\mathcal C(A)$.

\smallskip
For every abelian variety over $k_0$ with good reduction at $v$ in the sense of \S\ref{L0016}, that is, with
potential good reduction, the good model being taken over a finite extension of $F_v$ that may be ramified, the companion
paper \cite{BakI} proves the results recalled in \S\ref{L0003}, after which (A1)--(A4) are formulated:
\cite[Propositions~15.28 and~15.29]{BakI} for the model of (A1), \cite[Theorem~13.2(a)]{BakI} for (A2),
\cite[Proposition~15.12 and Lemma~15.19(a)]{BakI} for (A3), and \cite[Corollary~15.23 and \S15.5]{BakI} for (A4), with the
crystalline cycle class normalized as in \cite[\S15.3]{BakI}, by a constant $\nu_0\in\Q_p^\times$ that is not compared here
with the classes (G).  The results below that use (A1)--(A4) are stated with them as
hypotheses, so that each applies at the scope at which (A1)--(A4) are available for the abelian variety concerned.

\subsection{Motivated classes are crystalline}
\label{L0019}

This subsection uses (W), (BO), (dR), (cris) and (Mot)(iii) only.  It uses no integral model
beyond the smooth proper model of the variety concerned, no condition on $p$ and no condition on
the ramification of $K$.

\begin{lemma}\label{L0020}
Let $Z$ be a smooth projective variety over a number field $F$ and $\zeta$ a motivated cycle of
codimension $j$ on $Z$, given by data over $F$: a smooth projective variety $Y$, algebraic cycles
$\alpha_1,\alpha_2$ with rational coefficients on $Z\times Y$, ample classes on $Z$ and on $Y$ with
product class $\cL$ on $Z\times Y$, and $\zeta=\mathrm{pr}_*(\alpha_1\cup*_{\cL}\alpha_2)$.  Then,
over $K=F_v$,
\[
  \gamma_Z\bigl(\mathrm{tw}_j\,\zeta_p\bigr)=\zeta_{\dR}\otimes1\qquad\text{in }
  H^{2j}_{\dR}(Z/K)\otimes_KB_{\dR}.
\]
The variety $Y$ is not assumed to have good reduction.
\end{lemma}

\begin{proof}
Put $n=\dim(Z\times Y)$ and $\gamma=\gamma_{Z\times Y}$.  By (dR)(a), (b), $\gamma$ is an
isomorphism of graded $B_{\dR}$-algebras.  The twists below are carried by the maps
$\mathrm{tw}$, which are multiplicative ($t^at^b=t^{a+b}$); we do not write them where no
confusion is possible.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Algebraic classes.}  By (dR)(c), $\gamma(\mathrm{tw}\,\alpha_{i,p})=\alpha_{i,\dR}$
  for $i=1,2$ and $\gamma(\mathrm{tw}_1\cL_p)=\cL_{\dR}$.
\item \emph{The Lefschetz involution.}  Let $L_p$ be cup product with $\mathrm{tw}_1\cL_p$ and
  $L_{\dR}$ cup product with $\cL_{\dR}$.  By (1) and (dR)(b), $\gamma\circ L_p=L_{\dR}\circ\gamma$.
  Hard Lefschetz holds for both operators (W).  For $i\le n$ the primitive part of degree $i$ is
  the kernel of $L^{n-i+1}$ on degree $i$, every class $y$ of degree $i$ has a unique expansion
  $y=\sum_jL^jy_j$ with $y_j$ primitive of degree $i-2j$, and $*_{\cL}y=\sum_jL^{n-i+j}y_j$.  The
  kernels and the expansion are defined from the operator and the grading alone, so $\gamma$
  carries primitive parts to primitive parts and $\gamma\circ*_{\cL,p}=*_{\cL,\dR}\circ\gamma$,
  where $*_{\cL,p}$ is extended $B_{\dR}$-linearly.
\item \emph{Traces.}  After a finite extension of $F$, which is allowed by (dR)(d), every geometric
  component of $Z\times Y$ has a rational point.  The trace $H^{2n}(Z\times Y)(n)\to$ (coefficients)
  is the linear form with value $1$ on the class of a point of each component (W), and
  $H^{2n}$ is spanned by these classes.  By (dR)(c),
  $\gamma(\mathrm{tw}_n\,\mathrm{cl}_p(y_0))=\mathrm{cl}_{\dR}(y_0)$ for each such point $y_0$, so
  $\mathrm{tr}_{\dR}\circ\gamma\circ\mathrm{tw}_n=\mathrm{tr}_p$ (see also \cite[Cor.~11.4]{IIK21}).
  The same holds on $Z$.
\item \emph{Push-forward.}  Push-forward along $\mathrm{pr}\colon Z\times Y\to Z$ is the transpose
  of pull-back under the trace pairings (W).  For $a\in H_p(Z\times Y)\otimes B_{\dR}$ and $b\in
  H_{\dR}(Z)\otimes B_{\dR}$, using (dR)(a), (b) and (3),
  \begin{align*}
    \mathrm{tr}_{Z,\dR}\bigl(\gamma_Z(\mathrm{pr}_*a)\cup b\bigr)
    &=\mathrm{tr}_{Z,p}\bigl(\mathrm{pr}_*a\cup\gamma_Z^{-1}b\bigr)
     =\mathrm{tr}_{Z\times Y,p}\bigl(a\cup\mathrm{pr}^*\gamma_Z^{-1}b\bigr)\\
    &=\mathrm{tr}_{Z\times Y,\dR}\bigl(\gamma(a)\cup\mathrm{pr}^*b\bigr)
     =\mathrm{tr}_{Z,\dR}\bigl(\mathrm{pr}_*(\gamma a)\cup b\bigr).
  \end{align*}
  By Poincar\'e duality on the de~Rham side, $\gamma_Z\circ\mathrm{pr}_*=\mathrm{pr}_*\circ\gamma$.
\item By (Mot)(iii), with $\ell=p$ and with \'etale cohomology over $\overline K\supset k_0$
  identified with \'etale cohomology over $k_0$ (W), $\zeta_p=\mathrm{pr}_*(\alpha_{1,p}\cup
  *_{\cL}\alpha_{2,p})$ and $\zeta_{\dR}=\mathrm{pr}_*(\alpha_{1,\dR}\cup*_{\cL}\alpha_{2,\dR})$.
  By (1), (2) and (4),
  \[
    \gamma_Z(\mathrm{tw}_j\,\zeta_p)=\mathrm{pr}_*\bigl(\gamma(\mathrm{tw}\,\alpha_{1,p})\cup
    *_{\cL}\gamma(\mathrm{tw}\,\alpha_{2,p})\bigr)=\mathrm{pr}_*\bigl(\alpha_{1,\dR}\cup
    *_{\cL}\alpha_{2,\dR}\bigr)=\zeta_{\dR}.\qedhere
  \]
\end{enumerate}
\end{proof}

\begin{corollary}\label{L0021}
Let $X$, $Y$ be smooth projective over $F$ and $\iota$ a motivated cycle on $X\times Y$, viewed as
a correspondence $H^i(X)(a)\to H^{i'}(Y)(b)$.  Then $\gamma_Y\circ(\iota_p\otimes1)=
(\iota_{\dR}\otimes1)\circ\gamma_X$.  Hence $\gamma$ is an isomorphism of tensor functors
$H_p(\cdot)\otimes B_{\dR}\to H_{\dR}(\cdot)\otimes B_{\dR}$ on Andr\'e's motives over $F$.
\end{corollary}

\begin{proof}
$\iota_*(w)=\mathrm{pr}_{Y*}(\mathrm{pr}_X^*w\cup\iota)$.  Apply (dR)(a), (b) to the pull-back and
the cup product, Lemma~\ref{L0020} to the class $\iota$ on $X\times Y$, and step~(4) of its
proof to $\mathrm{pr}_{Y*}$.  Compatibility with tensor products follows from (dR)(a), (b) and the
K\"unneth formula in both theories (W).
\end{proof}

\begin{theorem}\label{L0022}
Let $Z$ be a smooth projective variety over $k_0$ with good reduction at $v$, and $\zeta$ a
motivated cycle of codimension $j$ on $Z$.  After enlarging $F$ there is a unique
$\zeta_{\cris}\in H^{2j}_{\cris}(Z_0/W(\F_q))[1/p]$ with $\varphi\zeta_{\cris}=p^j\zeta_{\cris}$,
$\varphi$ the crystalline Frobenius, and $\mathrm{BO}(\zeta_{\dR})=\zeta_{\cris}\otimes1$.  This holds for
every prime $p$ and every ramification of $K$ over $\Qp$.
\end{theorem}

\begin{proof}
Let $\mathcal Z$ be the smooth proper model, and enlarge $F$ so that the data of $\zeta$ are
defined over $F$ (Mot)(iii).  Then $\zeta_p\in H^{2j}(Z_{\overline K},\Qp(j))$ is invariant under
$\Gal(\overline K/K)$, so $\mathrm{tw}_j\zeta_p\in D_{\cris}(H^{2j}(Z_{\overline K},\Qp))$ and
$\varphi(\mathrm{tw}_j\zeta_p)=p^j\,\mathrm{tw}_j\zeta_p$.  Put
$\zeta_{\cris}=\beta_{\mathcal Z}^{-1}(\mathrm{tw}_j\zeta_p)$.  Since $\beta_{\mathcal Z}$ is
Frobenius-equivariant, $\varphi\zeta_{\cris}=p^j\zeta_{\cris}$.  By (cris)(c),
$(\beta_{\mathcal Z}\otimes1)\circ\mathrm{BO}=\gamma_Z^{-1}$ on $H_{\dR}(Z_K/K)$, so by
Lemma~\ref{L0020}
\[
  (\beta_{\mathcal Z}\otimes1)\bigl(\mathrm{BO}(\zeta_{\dR})\bigr)=\gamma_Z^{-1}(\zeta_{\dR})
  =\mathrm{tw}_j\zeta_p=(\beta_{\mathcal Z}\otimes1)(\zeta_{\cris}\otimes1).
\]
Since $\beta_{\mathcal Z}\otimes1$ is injective, $\mathrm{BO}(\zeta_{\dR})=\zeta_{\cris}\otimes1$.
Uniqueness holds because $H_{\cris}[1/p]\to H_{\cris}\otimes_{K_0}K$ is injective.
\end{proof}

\begin{remark}\label{L0023}
Theorem~\ref{L0022} is due to Andr\'e \cite[Prop.~2.5.2, p.~19]{And96}, who states it for
varieties with a smooth projective model, over $K$ finite over an absolutely unramified field, so for any
ramification, and proves it through the
$p$-adic \'etale class of the motivated cycle; the auxiliary variety in the cycle need not have good
reduction.  Andr\'e notes \cite[p.~19, footnote~(1)]{And96} that the argument requires a
compatibility between Faltings's comparison isomorphisms $\alpha_{\cris}$ and $\alpha_{\dR}$ that
was then not in the literature.  For the comparison maps of Scholze and of Bhatt, Morrow and
Scholze this compatibility is \cite[Prop.~11.5]{IIK21}, which is (cris)(c); the proof above is
Andr\'e's argument with these maps.  Lemma~\ref{L0020} is the case of the $p$-adic de~Rham
comparison of the isomorphism of algebras of motivated cycles attached by Andr\'e to two
comparable Weil cohomologies \cite[Prop.~2.3, \S2.4, p.~17]{And96}.  In Andr\'e's words \cite[Prop.~2.5.2]{And96}, every
motivated cycle in characteristic~$0$ is absolutely Tate in the sense of Ogus \cite{Ogu82}; for
Hodge classes on abelian varieties the corresponding statement is due to Blasius \cite{Bla94}, and
independently to Ogus and to Wintenberger \cite[p.~7]{And96}.
\end{remark}

\begin{definition}\label{L0024}
Let $M$ be an Andr\'e motive over $F$ whose $p$-adic realization is crystalline at $v$.  Put
$H_{\cris}(M)=D_{\cris}(H_p(M))$, a $K_0$-vector space with Frobenius $\varphi$ and $K_0$-linear
$q$-Frobenius $\varphi_M=\varphi^f$, and let $\mathrm{BO}_M\colon H_{\dR}(M/F)\otimes_FK\to
D_{\dR}(H_p(M))=H_{\cris}(M)\otimes_{K_0}K$ be the isomorphism induced by $\gamma^{-1}$ on Galois
invariants.
\end{definition}

By Corollary~\ref{L0021}, $(H_{\cris},\mathrm{BO})$ is a tensor functor on the Tannakian
category of such motives, and every motivated morphism $\iota$ defined over $F$ has a
Frobenius-equivariant realization $\iota_{\cris}=D_{\cris}(\iota_p)$ with
$\iota_{\cris}\circ\mathrm{BO}=\mathrm{BO}\circ\iota_{\dR}$.  \emph{Geometric identification:} if
$M=h^n(Z)(a)$ and $Z$ has the smooth proper model $\mathcal Z$, then by (cris) the map
$\beta_{\mathcal Z}$ identifies $(H_{\cris}(M),\varphi,\mathrm{BO}_M)$ with
$(H^n_{\cris}(Z_0/W(\F_q))(a)[1/p],\varphi,\mathrm{BO}_{\mathcal Z})$, $\varphi$ the crystalline Frobenius, naturally in $\mathcal Z$ and
compatibly with the K\"unneth formula for products of such models ((cris)(a), (b)).

\begin{corollary}\label{L0025}
Let $X$, $Y$ be smooth projective over $k_0$ with good reduction at $v$, and $\iota\colon
h^i(X)(a)\to h^{i'}(Y)(b)$ a morphism of Andr\'e motives.  After enlarging $F$ so that $X$, $Y$ have
good models over $\cO_K$ and $\iota$ is defined over $F$, there is a $K_0$-linear,
Frobenius-equivariant map $\iota_{\cris}\colon H^i_{\cris}(X_0)(a)[1/p]\to
H^{i'}_{\cris}(Y_0)(b)[1/p]$ with $\iota_{\cris}\circ\mathrm{BO}_X=\mathrm{BO}_Y\circ\iota_{\dR}$.
Hence $(H_{\dR},H_{\cris},\mathrm{BO})$ is a tensor functor on $\langle h(Z)\rangle$ for every $Z$
with good reduction at $v$, compatible with every motivated morphism between such categories.
\end{corollary}

\begin{proof}
Put $\iota_{\cris}=\beta_Y^{-1}\circ D_{\cris}(\iota_p)\circ\beta_X$.  It is $K_0$-linear and
Frobenius-equivariant.  By (cris)(c) for $X$ and for $Y$, and Corollary~\ref{L0021},
\[
  (\iota_{\cris}\otimes1)\circ\mathrm{BO}_X=\beta_Y^{-1}\circ D_{\dR}(\iota_p)\circ\gamma_X^{-1}
  =\beta_Y^{-1}\circ\gamma_Y^{-1}\circ\iota_{\dR}=\mathrm{BO}_Y\circ\iota_{\dR}.
\]
Functoriality in $\iota$ holds because $D_{\cris}$ is a functor.
\end{proof}

\subsection{Markings and genericity}
\label{L0026}

Let $M$ be a motive as in Definition~\ref{L0024}, $G=G_M$, and $\mathrm{BO}_M^{-1}$ the
inverse comparison, extended $\Cp$-linearly to tensor constructions.

\begin{definition}\label{L0027}
A finite family $\mathbf c=(c_1,\dots,c_r)$, with $c_i\in T_i(H_{\cris}(M))\otimes_{K_0}\Cp$ for
tensor constructions $T_i$, is a \emph{$k_0$-marking} of $M$ if the $G(\Cp)$-orbit of the tuple
$\mathrm{BO}_M^{-1}(\mathbf c)$ in $\bigoplus_iT_i(H_{\dR}(M))\otimes_{k_0}\Cp$ is defined over
$k_0$; equivalently, $\mathrm{BO}_M^{-1}(\mathbf c)=g\cdot\mathbf c^\circ$ with $g\in G(\Cp)$ and
$\mathbf c^\circ$ a $k_0$-rational tuple.  The \emph{readings} of $\mathbf c$ are the coordinates
of $\mathrm{BO}_M^{-1}(\mathbf c)$ in a $k_0$-basis of $\bigoplus_iT_i(H_{\dR}(M))$.  The
\emph{group} of $\mathbf c$ is $H_{\mathbf c}=\operatorname{Stab}_G(\mathbf c^\circ)$, well defined
up to $G(k_0)$-conjugacy.
\end{definition}

The group is well defined up to conjugacy because the transporter between two choices of
$\mathbf c^\circ$ is a torsor under $H_{\mathbf c}$ over $k_0$ with a $\Cp$-point, hence with a
$k_0$-point, $k_0$ being algebraically closed.

\begin{definition}\label{L0028}
Let $\mathbf c$ be a $k_0$-marking of $M$.  \emph{$\mathrm{Gen}(M,\mathbf c)$} is the statement:
$\mathrm{BO}_M^{-1}(\mathbf c)$ is a $k_0$-generic point of the orbit $G\cdot\mathbf c^\circ$.  When
$G$ is connected the orbit is irreducible, and $\mathrm{Gen}(M,\mathbf c)$ is equivalent to: the
readings of $\mathbf c$ generate over $k_0$ a field of transcendence degree $\dim
G-\dim H_{\mathbf c}$.
\end{definition}

Two cases will occur.  In the first, $\mathbf c$ is a family of classes of algebraic cycles on
powers of a special fibre.  In the second, $\mathbf c$ is the single tensor $\varphi_M\in
\End(H_{\cris}(M))$; then $\mathrm{BO}_M^{-1}(\varphi_M)=\Phi_M:=\mathrm{BO}_M^{-1}\circ
(\varphi_M\otimes1)\circ\mathrm{BO}_M$ is the matrix of Frobenius in a de~Rham frame, and its
orbit is its $G$-conjugacy class.  A Frobenius-fixed vector that is only a $\Qp$-linear
combination of marked classes is in general not a $k_0$-marking.

In Lemmas~\ref{L0029}--\ref{L0031}, $\mathbf G$ is a connected linear algebraic group
over $k_0$ and $\mathbf H\subset\mathbf G$ a closed subgroup.  The quotient
$\mathbf H\backslash\mathbf G$ exists as a quasi-projective variety over $k_0$
\cite[Theorem~B.37, Theorem~8.43 and Proposition~7.15]{Mil17} (for right cosets compose with
$g\mapsto g^{-1}$; $\mathbf H$ is smooth, as is every algebraic group in characteristic~$0$
\cite[Theorem~3.23]{Mil17}), and is irreducible because $\mathbf G$ is connected.

\begin{lemma}\label{L0029}
Let $\pi\colon\mathbf G\to\mathbf G'$ be a surjective homomorphism of algebraic groups over $k_0$,
$\mathbf G'$ connected, and $\mathbf H'=\pi(\mathbf H)$.  Let $x\in\mathbf G(\Cp)$.  If the image
of $x$ in $(\mathbf H\backslash\mathbf G)(\Cp)$ is $k_0$-generic, then the image of $\pi(x)$ in
$(\mathbf H'\backslash\mathbf G')(\Cp)$ is $k_0$-generic.
\end{lemma}

\begin{proof}
$\pi$ induces a morphism $\bar\pi\colon\mathbf H\backslash\mathbf G\to\mathbf H'\backslash
\mathbf G'$ over $k_0$, surjective because $\pi$ is.  If $\bar\pi(\mathbf Hx)$ lay on a proper
closed subvariety $Z'$ defined over $k_0$, then $\mathbf Hx$ would lie on $\bar\pi^{-1}(Z')$,
which is closed, defined over $k_0$, and proper because $\bar\pi$ is surjective.
\end{proof}

\begin{lemma}\label{L0030}
Let $x\in\mathbf G(\Cp)$ with $\mathbf Hx$ $k_0$-generic in $\mathbf H\backslash\mathbf G$.  Let
$W$ be a finite-dimensional representation of $\mathbf G$ over $k_0$ and $w^\circ\in W(k_0)$ a
vector fixed by $\mathbf H$.  Then $x^{-1}w^\circ$ is a $k_0$-generic point of the orbit
$\mathbf G\cdot w^\circ$, and the coordinates of $x^{-1}w^\circ$ generate over $k_0$ a field of
transcendence degree $\dim\mathbf G-\dim\operatorname{Stab}_{\mathbf G}(w^\circ)$.  For a family
$\mathcal W$ of $\mathbf H$-fixed $k_0$-rational vectors in representations of $\mathbf G$, the
field generated by the coordinates of all $x^{-1}w^\circ$, $w^\circ\in\mathcal W$, is finitely
generated of transcendence degree $\dim\mathbf G-\dim\operatorname{Stab}_{\mathbf G}(\mathcal W)$.
If $\mathbf H$ is reductive and $\mathcal W$ is the family of all $\mathbf H$-fixed $k_0$-rational
tensors on a faithful representation of $\mathbf G$, then $\operatorname{Stab}_{\mathbf
G}(\mathcal W)=\mathbf H$.
\end{lemma}

\begin{proof}
The map $o\colon\mathbf H\backslash\mathbf G\to W$, $\mathbf Hg\mapsto g^{-1}w^\circ$, is well
defined because $\mathbf H$ fixes $w^\circ$, is a morphism over $k_0$, and has image the orbit
$\mathbf G\cdot w^\circ$, a locally closed irreducible subvariety of dimension $\dim\mathbf
G-\dim\operatorname{Stab}(w^\circ)$.  The image of a $k_0$-generic point under a surjective
morphism over $k_0$ of irreducible varieties is $k_0$-generic, by the argument of
Lemma~\ref{L0029}; and $o(\mathbf Hx)=x^{-1}w^\circ$.  For a family, the stabilizers of
finite subfamilies form a decreasing family of closed subgroups, which has a smallest member, the
stabilizer of some finite $\mathcal W_1\subset\mathcal W$; it equals
$\operatorname{Stab}(\mathcal W)$.  For $w'\in\mathcal W$ the stabilizers of $\mathcal W_1$ and of
$\mathcal W_1\cup\{w'\}$ coincide, so in characteristic~$0$ the projection
$\mathbf G\cdot(\mathcal W_1,w')\to\mathbf G\cdot\mathcal W_1$ is an isomorphism over $k_0$, both
orbits being isomorphic to the quotient of $\mathbf G$ by the common stabilizer
\cite[Corollary~7.13 and Theorem~B.37]{Mil17} (in characteristic~$0$ the isotropy group scheme is smooth \cite[Theorem~3.23]{Mil17}, so it is the stabilizer).  Hence the coordinates of $x^{-1}w'$ lie in the field generated by those
of $x^{-1}\mathcal W_1$, and the first part applies to the tuple $\mathcal W_1$.  The last
sentence is \cite[Prop.~3.1(c)]{Del82}: a reductive subgroup of $\GL(V)$ is the stabilizer of the
tensors it fixes; the argument applies in $\GL(V)$, for $V$ the faithful representation, and then
in $\mathbf G$.
\end{proof}

\begin{lemma}\label{L0031}
With $\mathbf H$, $x$ as in Lemma~\ref{L0030}, let $s\in\mathbf G(k_0)$ centralize
$\mathbf H$.  Then $x^{-1}sx$ is a $k_0$-generic point of the $\mathbf G$-conjugacy class of $s$.
If $\mathbf H$ is commutative, this applies to every $s\in\mathbf H(k_0)$.
\end{lemma}

\begin{proof}
Embed $\mathbf G\subset\GL(V)$ and apply Lemma~\ref{L0030} to $W=\End(V)$ with the action
$g\cdot w=gwg^{-1}$ and $w^\circ=s$, which is fixed by $\mathbf H$ because $s$ centralizes
$\mathbf H$.  Then $x^{-1}\cdot w^\circ=x^{-1}sx$, and the orbit is the conjugacy class.
\end{proof}

\begin{lemma}\label{L0032}
Assume (A1) and (A4) for an abelian variety $A$.  Let $M=(T(V),e)$ be the object of $\langle
h^1(A)\rangle$ cut out of a tensor construction $T$ by a $G_A$-invariant $k_0$-rational projector
$e$, and $\rho_M\colon G_A\to\GL(eT(V))$ the action, with image $G_M$.
\begin{enumerate}[label=(\arabic*)]
\item The comparison of $M$ is $\rho_M(x)$, and $H_M:=\rho_M(H_A)=\operatorname{Aut}^\otimes(\omega_0|
  \langle\mathrm{sp}\,M\rangle)$.
\item For a morphism $s\in\Hom_{\mathcal C_0(A)}(\mathbf 1,T'(\mathrm{sp}\,M))$, the vector
  $c=\omega_{\cris}(s)$ satisfies $\mathrm{BO}_M^{-1}(c)=\rho_M(x)^{-1}\omega_0(s)$, with
  $\omega_0(s)$ $k_0$-rational and fixed by $H_M$.  So $c$ is a $k_0$-marking, with
  $c^\circ=\omega_0(s)$.
\item Changing $\theta$, $\omega_0$ or the $k_0$-frames of (A1) changes $x$ to $\lambda hxg$ and
  $H_A$ to $\lambda H_A\lambda^{-1}$, with $h\in H_A(\Cp)$ and $\lambda,g\in G_A(k_0)$ (or $\lambda$
  in the group of a $k_0$-isomorphism of fibre functors), and changes $\mathbf c^\circ$
  accordingly.  The genericity of $H_Ax$ in $H_A\backslash G_A$, the orbits $G\cdot\mathbf
  c^\circ$ and the statements $\mathrm{Gen}(M,\mathbf c)$ are unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathrm{BO}$ and $\theta$ are tensor isomorphisms ((A1), (A4)), so on $eT(V)$ the comparison
$\theta^{-1}\circ\mathrm{BO}$ is the restriction of $T(x)$, which is $\rho_M(x)$.  The full
subcategory $\langle\mathrm{sp}\,M\rangle\subset\mathcal C_0(A)$ is closed under subquotients
because $\mathcal C_0(A)$ is semisimple, so the restriction $\operatorname{Aut}^\otimes(\omega_0)
\to\operatorname{Aut}^\otimes(\omega_0|\langle\mathrm{sp}\,M\rangle)$ is surjective
\cite[Prop.~2.21(a)]{DM82}, and its image is $\rho_M(H_A)$.
(2) By naturality of $\theta$, $\omega_{\cris}(s)=\theta(\omega_0(s))$, so
$\mathrm{BO}^{-1}(c)=(\theta^{-1}\mathrm{BO})^{-1}\omega_0(s)=\rho_M(x)^{-1}\omega_0(s)$.  The
vector $\omega_0(s)$ is $k_0$-rational because $\omega_0$ is $k_0$-valued, and it is fixed by
$\operatorname{Aut}^\otimes(\omega_0)$ because $s$ is a morphism from the unit object.
(3) Two choices of $\theta$ differ by an element $h$ of $\operatorname{Aut}^\otimes(\omega_0)(\Cp)=
H_A(\Cp)$, which multiplies $x$ on the left and preserves the coset $H_Ax$.  A change of the
$k_0$-frame of $V_{\dR}$ by $g\in G_A(k_0)$ multiplies $x$ on the right by $g$; right translation
by a $k_0$-point is an automorphism over $k_0$ of $H_A\backslash G_A$.  Two $k_0$-valued fibre
functors on $\mathcal C_0(A)$ are isomorphic, $k_0$ being algebraically closed \cite[Thm.~3.2]{DM82} (a torsor over an algebraically closed field
is trivial),
and an isomorphism is a $k_0$-point $\lambda$; replacing $\omega_0$ by the other functor replaces
$(H_A,x)$ by $(\lambda H_A\lambda^{-1},\lambda x)$, and $H_Ag\mapsto\lambda H_Ag$ is an isomorphism
over $k_0$ of the two coset spaces.  In each case $\mathbf c^\circ$ moves by a $k_0$-point, and a
change of variables over $k_0$ preserves $k_0$-genericity.
\end{proof}

\begin{corollary}\label{L0033}
Assume (A1)--(A4) for $A$.  For every $M\in\langle h^1(A)\rangle$ and every finite family
$\mathbf c$ of crystalline realizations of morphisms $\mathbf 1\to T'(\mathrm{sp}\,M)$ of
$\mathcal C_0(A)$, with coefficients in $k_0$, $\mathbf c$ is a $k_0$-marking and
$\mathrm{Gen}(M,\mathbf c)$ holds; the image of $x_M=\rho_M(x)$ in $H_M\backslash G_M$ is
$k_0$-generic; and if $F$ is so large that the specializations of the finitely many Hodge tensors
defining $G_A$ are classes of cycles defined over $\F_q$, then
$\Phi_M=\mathrm{BO}_M^{-1}\varphi_M\mathrm{BO}_M$ is a $k_0$-generic point of its
$G_M$-conjugacy class.
\end{corollary}

\begin{proof}
Lemma~\ref{L0029} with $\pi=\rho_M$ gives the genericity of $H_Mx_M$.
Lemma~\ref{L0032}(2) and Lemma~\ref{L0030} give $\mathrm{Gen}(M,\mathbf c)$;
$k_0$-linear combinations are allowed because $\omega_0$ is $k_0$-linear on $\Hom\otimes k_0$.

\emph{Frobenius.}  The endomorphism $\pi_A$ of $A_0$ is a morphism of $\mathcal C_0(A)$; put
$s=\omega_0(\pi_A)\in\GL(V)(k_0)$.  Each of the finitely many Hodge tensors defining $G_A$
specializes to the class of a cycle $Z$ on a power of $A_0$ defined over $\F_q$, in $H^{2r}(A_0^N)(r)$, with the Tate
twists of \S\ref{L0018}.  For such a cycle $Z$, of codimension $r$ on a power $A_0^N$,
$\pi_*[Z]=q^{\dim Z}[Z]$, because $\pi$ maps $Z$ onto itself with degree $q^{\dim Z}$
\cite[\S1.4]{Ful98} (the degree is $[k(Z):k(Z)^q]=q^{\dim Z}$, since $k(Z)$ is finitely generated of
transcendence degree $\dim Z$ over the perfect field $\F_q$); and $\pi_*\pi^*$ is multiplication by $\deg\pi=q^{\dim A_0^N}$, with $\pi^*$
invertible on cohomology, so $\pi^*[Z]=q^{r}[Z]$.  Since $\pi$ acts on $H^{2r}(r)$ by $q^{-r}\pi^*$
(\S\ref{L0018}), the class is fixed.  Hence $s$ fixes the specialized
tensors, and $s\in G_A(k_0)$.  By (A1), $H_A=D^\circ$ for $D$ the Zariski closure of the powers of
$s$; $D$ is commutative and contains $H_A$, so $s$ centralizes $H_A$.  Lemma~\ref{L0031}
shows that $x^{-1}sx$ is a $k_0$-generic point of the $G_A$-conjugacy class of $s$.  The map
$y\mapsto\rho_M(y)$ carries that class onto the $G_M$-conjugacy class of $\rho_M(s)$, surjectively
and over $k_0$, so $x_M^{-1}\rho_M(s)x_M$ is a $k_0$-generic point of the latter.  Finally the
crystalline realization of $\pi_A$ is the $q$-Frobenius ($\pi_A$ is the $f$-th power of the
absolute Frobenius of $A_0$), so by naturality of $\theta$, $\theta\rho_M(s)\theta^{-1}=\varphi_M$,
and $x_M^{-1}\rho_M(s)x_M=\mathrm{BO}_M^{-1}\varphi_M\mathrm{BO}_M=\Phi_M$.
\end{proof}

The proof uses rationality of the marking at exactly one place: Lemma~\ref{L0030} needs
$w^\circ\in W(k_0)$, and for an $\mathbf H$-fixed vector that is not $k_0$-rational the map $o$ is
not defined over $k_0$.

\subsection{Transfer along motivated relations}
\label{L0034}

For a motive $M$ as in Definition~\ref{L0024} we say that \emph{$(\mathrm{Fr})$ holds for
$M$} if every $f\in k_0[G_M]$ with $f(\Phi_M)=0$ vanishes on the whole $G_M(\overline
K)$-conjugacy class of $\Phi_M$.  Here $G_M$ is defined over $F$ once $F$ is so large that the
finitely many motivated classes defining it are defined over $F$, and $\Phi_M$ is taken in an
$F$-basis of $H_{\dR}(M/F)$.

\begin{theorem}\label{L0035}
Let $Z$ be a smooth projective variety over $k_0$ with good reduction at $v$, and
$M\in\langle h(Z)\rangle$.
\begin{enumerate}[label=(\arabic*)]
\item $\Phi_M=\mathrm{BO}_M^{-1}\circ(\varphi_M\otimes1)\circ\mathrm{BO}_M$ lies in $G_M(K)$.
\item If $(\mathrm{Fr})$ holds for $h(Z)$, then it holds for $M$.
\item Assume that $G_M$ is connected and that $\varphi_M$ is semisimple.  Then the conjugacy class
  $C(\Phi_M)$ of $\Phi_M$ is a closed irreducible subvariety of $G_M$ defined over $k_0$, of dimension
  $\dim G_M-\dim Z_{G_M}(\Phi_M)$, and the following are equivalent: $(\mathrm{Fr})$ holds for $M$;
  $\Phi_M$ is a $k_0$-generic point of $C(\Phi_M)$; $\trdeg_{k_0}k_0(\Phi_M)=\dim G_M-\dim
  Z_{G_M}(\Phi_M)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $G_M$ is the stabilizer of the de~Rham components of finitely many motivated classes
$\zeta\colon\mathbf 1\to T(M)$ (noetherianity).  Enlarge $F$ so that these are defined over $F$.
Then $\zeta_p\in T(H_p(M))$ is invariant under $\Gal(\overline K/K)$, so
$\zeta_p\otimes1\in D_{\cris}(T(H_p(M)))=T(H_{\cris}(M))$ is fixed by $\varphi$, the Tate twists
being part of $H_p(M)$ and so built into $D_{\cris}$; this holds whether or not $\Q(1)$ lies in
$\langle M\rangle$.  By Corollary~\ref{L0021} and Definition~\ref{L0024},
$\mathrm{BO}_M(\zeta_{\dR})=\zeta_p\otimes1$.  So $T(\varphi_M)$ fixes $\mathrm{BO}_M(\zeta_{\dR})$
for each $\zeta$, hence $T(\Phi_M)$ fixes each $\zeta_{\dR}$, and $\Phi_M\in G_M(K)$.

(2) $M$ is a direct summand of a tensor construction $T(h(Z))$, cut out by a motivated projector,
and $\rho\colon G_{h(Z)}\to G_M$ is surjective because $\langle M\rangle$ is a full subcategory of
the semisimple category $\langle h(Z)\rangle$ closed under subquotients ((Mot); \cite[Prop.~2.21(a)]{DM82}; the stabilizer $G_{h(Z)}$ is
$\operatorname{Aut}^\otimes$ of the de~Rham fibre functor on $\langle h(Z)\rangle$, a reductive group
\cite[Prop.~3.1(c)]{Del82}).  Since $D_{\cris}$ and $\mathrm{BO}$ are tensor functors
(Definition~\ref{L0024}), $\varphi_M$ and $\Phi_M$ are the restrictions of
$T(\varphi_{h(Z)})$ and $T(\Phi_{h(Z)})$: $\Phi_M=\rho(\Phi_{h(Z)})$.  If $f(\Phi_M)=0$, then
$(f\circ\rho)(\Phi_{h(Z)})=0$, so $f\circ\rho$ vanishes on the conjugacy class of $\Phi_{h(Z)}$, and
$\rho$ maps that class onto the conjugacy class of $\Phi_M$, being surjective on
$\overline K$-points.

(3) The eigenvalues of $\varphi_{h(Z)}$ are algebraic numbers by (KM), and those of $\varphi_M$ are
products of eigenvalues of $\varphi_{h(Z)}$ and their inverses, so they lie in $k_0$.  Since $G_M$ is connected and reductive, the semisimple element $\Phi_M$
lies in a maximal torus of $G_{M,\overline K}$, and it is conjugate to an
element $s_0$ of $T_0(k_0)$ for a maximal torus $T_0$ defined over $k_0$: after conjugation it lies
in $T_0(\overline K)$, and its values under the weights of the faithful representation
$H_{\dR}(M)$, which generate the character group of $T_0$, are eigenvalues, hence in $k_0$.  So $C(\Phi_M)=G_M\cdot s_0$, and this orbit is closed.  Indeed, $k_0$ is algebraically closed,
and we argue on $k_0$-points.  Let $C=G_M\cdot s_0$ and let $\overline C$ be its closure in $G_M$,
with its reduced structure; it is stable under conjugation by $G_M$
\cite[Proposition~7.5(b)]{Mil17}.  The minimal polynomial $m$ of $s_0$ on $H_{\dR}(M)$ has simple
roots, $s_0$ being semisimple, so the $\GL(H_{\dR}(M))$-class of $s_0$ is the set of $g$ with
$m(g)=0$ and $\det(T-g)=\det(T-s_0)$.  This set is closed and contains $C$, hence $\overline C$;
so every $y\in\overline C(k_0)$ is semisimple.  Conjugation by such a $y$ is then semisimple on
$\End(H_{\dR}(M))$ (in an eigenbasis of $y$ it multiplies the matrix unit $E_{ij}$ by
$\lambda_i\lambda_j^{-1}$), and so is its restriction to the stable subspace
$\mathfrak g=\operatorname{Lie}G_M$, which is $\operatorname{Ad}(y)$ \cite[10.20 and
10.21]{Mil17}.  The coefficients of the characteristic polynomial of $\operatorname{Ad}(g)$ on
$\mathfrak g$ are regular functions on $G_M$, invariant under conjugation; so they are constant
on $C$, hence on $\overline C$.  For $y\in\overline C(k_0)$, $\operatorname{Ad}(y)$ being semisimple,
the multiplicity of the eigenvalue $1$ is therefore $\dim\mathfrak g^{\operatorname{Ad}(y)}$, the same
for all such $y$.  Let $D_y\subset G_M$ be the Zariski closure of the powers of $y$, an algebraic
subgroup.  An element of $G_M$, or of $\mathfrak g$, is fixed by $y$ exactly when it is fixed by
$D_y$, its stabilizer being a closed subgroup; so the centralizer $Z_{G_M}(y)$ and
$C_{G_M}(D_y)$, both smooth \cite[Theorem~3.23]{Mil17}, have the same $k_0$-points and are equal,
and $\mathfrak g^{\operatorname{Ad}(y)}=\mathfrak g^{D_y}$.  Hence $\dim
Z_{G_M}(y)=\dim\mathfrak g^{\operatorname{Ad}(y)}$ \cite[Proposition~10.34]{Mil17}.  The orbit of
$y$ is isomorphic to $G_M/Z_{G_M}(y)$, the isotropy group of $y$ for conjugation being
$Z_{G_M}(y)$ \cite[Theorem~B.37 and Corollary~7.13]{Mil17}, so it has dimension $\dim G_M-\dim
Z_{G_M}(y)$ \cite[Proposition~5.23]{Mil17}.  Thus every orbit in $\overline C$ has the dimension of
$C$.  So $C$ is an orbit of minimum dimension for the action of $G_M$ on $\overline C$, hence is
closed in $\overline C$ \cite[Proposition~1.66]{Mil17}, and $C=\overline C$.  Finally, the orbit
map $G_M\to C$ is surjective, hence so is its base change to $\overline K$
\cite[Tag~01S1]{Stacks}, and its fibres over $\overline K$-points have $\overline K$-points by the
Nullstellensatz; so $C(\overline K)$ is the $G_M(\overline K)$-class of $s_0$.  The class
$C(\Phi_M)$ is therefore closed, defined over $k_0$, and of dimension $\dim G_M-\dim
Z_{G_M}(s_0)$.  The
Zariski closure over $k_0$ of a single point is irreducible, and $(\mathrm{Fr})$ for $M$ says that
it contains $C(\Phi_M)$; this is the statement that $\Phi_M$ is a $k_0$-generic point of
$C(\Phi_M)$, and then $\trdeg_{k_0}k_0(\Phi_M)=\dim C(\Phi_M)$.  $C(\Phi_M)$ is irreducible, being
an orbit of the connected group $G_M$, and a point of it is $k_0$-generic exactly when its field has
transcendence degree $\dim C(\Phi_M)$.
\end{proof}

No hypothesis of compatibility between motivated correspondences and crystalline realizations is
needed in (2): for $Z$ with good reduction it is Corollary~\ref{L0025}.  For markings,
rationality suffices:

\begin{proposition}\label{L0036}
Let $M'$ be a motive as in Definition~\ref{L0024}, $M\in\langle M'\rangle$, and $\mathcal W$
a family of vectors in tensor constructions on $H_{\cris}(M')$ such that every finite subfamily is
a $k_0$-marking of $M'$ satisfying $\mathrm{Gen}$.  Let $\mathbf c$ be a finite family in tensor
constructions on $H_{\cris}(M)\subset T(H_{\cris}(M'))$.  If every member of $\mathbf c$ is a
$k_0$-linear combination of members of $\mathcal W$, then $\mathbf c$ is a $k_0$-marking of $M$ and
$\mathrm{Gen}(M,\mathbf c)$ holds.
\end{proposition}

\begin{proof}
Write $\mathbf c=B\cdot(w_1,\dots,w_s)$ with $w_j\in\mathcal W$ and $B$ a matrix over $k_0$,
combining vectors of the same tensor construction.  By hypothesis
$\mathrm{BO}^{-1}(w_j)_j=g\cdot(w_j^\circ)_j$ with one $g\in G_{M'}(\Cp)$ and a $k_0$-rational tuple
$(w_j^\circ)$, generic in its orbit.  Then $\mathrm{BO}^{-1}(\mathbf c)=g\cdot(Bw^\circ)$, and
$Bw^\circ$ is $k_0$-rational.  It lies in the tensor constructions on $H_{\dR}(M)$, since
$\mathrm{BO}^{-1}(\mathbf c)$ does and these subspaces are $G_{M'}$-stable and defined over $k_0$.
The map $B$ is $k_0$-linear and $G_{M'}$-equivariant, so it carries the orbit of $(w_j^\circ)$ onto
the orbit of $Bw^\circ$, and genericity passes as in Lemma~\ref{L0029}.  The group $G_{M'}$
acts on these spaces through the surjection onto $G_M$, so the orbit is a $G_M$-orbit and
$\mathrm{BO}_M^{-1}(\mathbf c)=\rho(g)\cdot Bw^\circ$.
\end{proof}

\subsection{Motives with an abelian model}
\label{L0037}

\begin{definition}\label{L0038}
Let $A$ be an abelian variety over $k_0$ with good reduction at $v$, satisfying (A1) and (A4), and
$M=(T(h^1(A)),e)\in\langle h^1(A)\rangle$ with $e$ a Hodge projector.  For a tensor construction
$T'$ put
\[
  \fS_{T'}(M)=\omega_{\cris}\bigl(\Hom_{\mathcal C_0(A)}(\mathbf 1,T'(\mathrm{sp}\,M))\bigr)\subset
  T'(H_{\cris}(M)),
\]
the $\Q$-vector space of classes of algebraic cycles with rational coefficients on powers of
$A_0\otimes\Fpbar$ cut out by $e$.  The \emph{abelian marking} $\fS(M)$ of $M$ is the collection
of all $\fS_{T'}(M)$.
\end{definition}

\begin{lemma}\label{L0039}
In the setting of Definition~\ref{L0038}:
\begin{enumerate}[label=(\roman*)]
\item $H_{\cris}(M)$ of Definition~\ref{L0024} is $e_{\cris}\cdot T(H^1_{\cris}(A_0))[1/p]$,
  and $e_{\cris}$ is the crystalline class of the specialized cycle of (A4).
\item If (A3) holds for $A$, then $\fS_{T'}(M)\otimes_\Q\Cp$ is the space of $H_M$-invariants of
  $T'(H_{\cris}(M))\otimes\Cp$; so $\fS_{T'}(M)$ is a $\Q$-form of the space of vectors fixed by the
  connected Frobenius torus.
\item The abelian marking does not depend on the abelian model: if $A'$ is another abelian variety
  with good reduction at $v$, if (A1) and (A4) hold for $A'$ and for $A\times A'$, and if $w\colon M\to M'\in
  \langle h^1(A')\rangle$ is a motivated isomorphism, then $w_{\cris}(\fS(M))=\fS(M')$, the
  realizations being taken over a common field $K$ over which $A$ and $A'$ have good models.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Both $e_{\cris}$ of Theorem~\ref{L0022} and the class of the specialized cycle of (A4) are
sent to $e_{\dR}$ by $\mathrm{BO}^{-1}$, and $\mathrm{BO}$ is injective.
(ii) This is (A3) for the object $T'(\mathrm{sp}\,M)$, transported by $\theta$ over $\Cp$, with
$H_M=\rho_M(H_A)$ (Lemma~\ref{L0032}(1)).
(iii) $w$ and $w^{-1}$ are Hodge classes on powers of $A\times A'$ (Mot)(i).  By (A4) for
$A\times A'$, $w$ specializes to a rational algebraic class whose crystalline realization is
$\mathrm{BO}(w_{\dR})$, which is $w_{\cris}$ by the uniqueness in Theorem~\ref{L0022}.  So
$w_{\cris}$ is the realization of an isomorphism $\mathrm{sp}\,M\to\mathrm{sp}\,M'$ in $\mathcal
C_0(A\times A')$, and it carries $\Hom(\mathbf 1,T'\,\mathrm{sp}\,M)$ onto $\Hom(\mathbf
1,T'\,\mathrm{sp}\,M')$.  The inclusions of $\mathcal C_0(A)$ and $\mathcal C_0(A')$ in $\mathcal
C_0(A\times A')$ are full: a class on a power of $A_0\times A'_0$ lying in the K\"unneth summand
of the corresponding power of $A_0$ is the pull-back along the projection of its restriction along
the zero section of $A'_0$, which is algebraic.
\end{proof}

\begin{theorem}\label{L0040}
Let $A$ be an abelian variety over $k_0$ with good reduction at $v$, and assume (A1)--(A4) for $A$.
Let $M\in\langle h^1(A)\rangle$, $G_M=\rho_M(G_A)$ its Mumford--Tate group and $H_M=\rho_M(H_A)$,
the connected Frobenius torus of $M$.  Let $\fS(M)$ be the abelian marking
(Definition~\ref{L0038}).
\begin{enumerate}[label=(\arabic*)]
\item Every finite family $\mathbf c\subset\fS(M)\otimes k_0$ is a $k_0$-marking and
  $\mathrm{Gen}(M,\mathbf c)$ holds.  The field generated by the readings of all of $\fS(M)$ has
  transcendence degree $\dim G_M-\dim H_M$ over $k_0$: the comparison point $x_M$ is $k_0$-generic
  in $H_M\backslash G_M$.
\item After enlarging $F$, $(\mathrm{Fr})$ holds for $M$: $\Phi_M$ is a $k_0$-generic point of its
  $G_M$-conjugacy class, and $\trdeg_{k_0}k_0(\Phi_M)=\dim G_M-\dim Z_{G_M}(\Phi_M)$.
\item Let $X$ be smooth projective over $k_0$ with good reduction at $v$, and $\iota$ a motivated
  isomorphism onto $M$ from $h^i(X)(a)$ or from a direct summand of $h^i(X)(a)$ cut out by a
  motivated projector.  Then (1) and (2) hold for the crystalline cohomology of $X_0$ itself (or
  that summand), with the comparison $\mathrm{BO}_X$, the Frobenius of $X_0$ and the marking
  $\iota_{\cris}^{-1}(\fS(M))$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Every finite $\mathbf c\subset\fS(M)\otimes k_0$ is a $k_0$-marking satisfying
$\mathrm{Gen}$ by Corollary~\ref{L0033}, and $H_Mx_M$ is $k_0$-generic.  By
Lemma~\ref{L0039}(ii) and (A3), the vectors $\mathbf c^\circ=\omega_0(s)$ attached to the
marked classes are all the $H_M$-fixed $k_0$-rational tensors; $H_M$ is a torus, so by the last
sentence of Lemma~\ref{L0030} their common stabilizer is $H_M$, and the field of all readings
has transcendence degree $\dim G_M-\dim H_M$.  The group $G_M$ is the Mumford--Tate group of $M$
by (Mot)(i).  $H_M$ is the connected Frobenius torus of $H_{\cris}(M)$, because $\rho_M$ carries
the Zariski closure of the powers of Frobenius on $H^1$ onto that on $H_{\cris}(M)$ (the image of a
homomorphism of algebraic groups is closed), and identity components onto identity components.

(2) This is the Frobenius statement of Corollary~\ref{L0033} together with
Theorem~\ref{L0035}(3), which applies because $G_M$ is connected.  The endomorphism
$\varphi_M$ is semisimple: it is induced by $\pi_A$, which lies in the centre of the semisimple
algebra $\End^0(A_0)$ \cite[Chapter~I, Proposition~10.1 and \S10]{Mil08}, so $\Q[\pi_A]$ is a product of
number fields \cite[Chapter~II, Remark~1.4]{Mil08} and $\pi_A$ acts semisimply on every $\Q[\pi_A]$-module in characteristic~$0$, hence on
every tensor construction.

(3) By Corollary~\ref{L0025} and the geometric identification after
Definition~\ref{L0024}, $\iota_{\dR}$ and $\iota_{\cris}$ carry the triple of
$h^i(X)(a)$ (or of the summand) formed by $H^i_{\dR}(X/k_0)(a)$, $H^i_{\cris}(X_0)(a)[1/p]$ with
its Frobenius, and $\mathrm{BO}_X$, isomorphically onto the triple
$(H_{\dR}(M),H_{\cris}(M),\mathrm{BO}_M)$ with its Frobenius.  Statements (1) and (2) concern this triple and families of
vectors in it; transport them by $\iota$.  The group of $h^i(X)(a)$ (or of the summand) is
$\iota_{\dR}^{-1}G_M\iota_{\dR}$, because $\iota$ is an isomorphism of motives.
\end{proof}

\begin{lemma}\label{L0041}
Let $A$ be an abelian variety over $k_0$ and $M\in\langle h^1(A)\rangle$ such that
$\mathcal N=\ker(\rho_M\colon G_A\to G_M)$ is central in $G_A$.  If, for one prime $\ell\ne p$, the
inertia group at $v$ acts on $H_\ell(M)$ through a finite quotient, then $A$ acquires good
reduction over a finite, in general ramified, extension of $F_v$; that is, $A$ has good reduction
at $v$ in the sense of \S\ref{L0016}.
\end{lemma}

\begin{proof}
(i) Take $F$ so large that the finitely many Hodge classes on powers of $A$ that define $G_A\subset
\GL(H^1_B(A))$ have $\Gal(\overline F/F)$-invariant $\ell$-adic realizations; they are motivated by
(Mot)(i), so this is possible by (Mot)(iii).  Then the image of
$\rho_\ell\colon\Gal(\overline F/F)\to\GL(H^1_\ell(A))$ lies in $G_A(\Q_\ell)$, Galois acting on
Tate twists through the cyclotomic character.  (ii) The projector cutting out $M$ is defined over
$F$, so $\Gal(\overline F/F)$ acts on $H_\ell(M)$ through $\rho_M\circ\rho_\ell$.  (iii) After a
finite extension of $K$, the inertia group $I\subset\Gal(\overline K/K)$ acts trivially on
$H_\ell(M)$.  (iv) By Grothendieck's monodromy theorem (ST) there is an open subgroup $I'\subset I$
on which $\rho_\ell$ is unipotent.  For $\sigma\in I'$, $\rho_\ell(\sigma)\in\mathcal N(\Q_\ell)$ by
(iii); $\mathcal N$ is central in the reductive group $G_A$, hence of multiplicative type, so
$\rho_\ell(\sigma)$ is semisimple.  An element that is unipotent and semisimple is $1$.  So $I'$
acts trivially on $H^1_\ell(A)$; after replacing $K$ by the finite extension cut out by an open
subgroup of $\Gal(\overline K/K)$ whose intersection with $I$ lies in $I'$, inertia acts trivially,
and $A$ has good reduction there by the criterion of N\'eron, Ogg and Shafarevich (ST).
\end{proof}

\begin{remark}\label{L0042}
Good reduction over $F_v$ itself does not follow, even if $H_\ell(M)$ is unramified over $F_v$.
Let $E$ be an elliptic curve without complex multiplication over a number field $F$, with good
reduction at $v$; let $\chi$ be a quadratic character of $\Gal(\overline F/F)$ ramified at $v$
(for instance that of $F(\sqrt a)$ with $a\in F^\times$ of odd valuation at $v$); and let
$A=E^\chi$ be the quadratic twist, $M=\End^0(h^1(A))$ the trace-zero endomorphisms.  Then
$H_\ell(M)=\End^0(H^1_\ell(E))$ is unramified at $v$, and $\ker(\rho_M)$ is the group of scalars in
$G_A=\GL_2$, which is central.  But inertia acts on $T_\ell(A)=T_\ell(E)\otimes\chi$ through
$\chi$, nontrivially, so $A$ has bad reduction over $F_v$ (ST).  Over $k_0$, $A\cong E$.
\end{remark}

Lemma~\ref{L0041} rests on the criterion of Serre and Tate and on Grothendieck's monodromy
theorem (ST).  For Kuga--Satake varieties the same conclusion is due to Andr\'e, from the triviality of inertia on the primitive
$\ell$-adic cohomology, given a rational level structure of level $3$ or $4$, invertible in the base ring
\cite[Lemma~9.3.1 and Remark~9.3.2]{And96MA}, and, for hyperk\"ahler varieties, K3 surfaces included, under
essentially good reduction and in residue characteristic $2$ as well, to Fu, Li, Takamatsu and Zou
\cite[Cor.~5.16]{FLTZ26}.  For K3
surfaces and $p\ne2$, Liedtke and Matsumoto prove that the Kuga--Satake variety of a K3 surface
with good reduction can be defined over, and has good reduction over, an unramified extension
\cite[Thm.~1.7(1), p.~3; Thm.~6.7, p.~34]{LM18}; their proof passes to a smooth model on which the
polarization is big and nef, obtained from the given one by flops and in general only an algebraic
space \cite[Prop.~4.5, p.~17; proof of Thm.~6.7, pp.~34--35]{LM18}.  Lemma~\ref{L0041} and
Theorem~\ref{L0044} do not use this result; it enters, through Lemma~\ref{L0055}, only
in Theorem~\ref{L0061}, for $p$ odd.

\subsection{K3 surfaces}
\label{L0043}

Let $X$ be a K3 surface over $k_0$ with good reduction at $v$, with smooth proper scheme model
$\mathfrak X$ over $\cO_K$, and $\xi$ a polarization.  Let $P=P^2(X)(1)$ be the primitive motive,
the direct summand of $h^2(X)(1)$ orthogonal to $\xi$, and $G_X=G_P$ its Mumford--Tate group.  The
line bundle $\xi$ extends to $\mathfrak X$, because $\mathfrak X$ is regular
\cite[Tags~0AG0 and~0BE9]{Stacks}; let $\xi_0$ be its
restriction to $X_0$.  By (BO) and (cris)(b),
$\mathrm{BO}(c_{1,\dR}(\xi))=c_{1,\cris}(\xi_0)$, and the cup products and traces correspond, so
$\xi_0^2=\xi^2\ne0$.  Put $P_{\cris}=\xi_0^\perp\subset H^2_{\cris}(X_0/W(\F_q))(1)[1/p]$, with the
$K_0$-linear Frobenius $\varphi_X=q^{-1}\varphi^f$; by Definition~\ref{L0024} and (cris)(b), it is
$H_{\cris}(P)$ with its Frobenius and its comparison $\mathrm{BO}_X$.

\begin{theorem}\label{L0044}
Let $X$, $\xi$, $P$, $P_{\cris}$, $\varphi_X$ and $G_X$ be as above.
\begin{enumerate}[label=(\alph*)]
\item \emph{The Kuga--Satake model and the comparison point; any $p$.}  There are an abelian variety
  $A$ over $k_0$ with good reduction at $v$ and a motivated embedding $\iota\colon
  P\hookrightarrow\End(h^1(A))$ (Kuga--Satake) such that $\ker(G_A\to G_X)$ is central in $G_A$.
  After enlarging $F$ so that $X$ and $A$ have good models over $\cO_K$, the Berthelot--Ogus
  comparison of $X$ is the image of that of $A$:
  $\iota_{\cris}\circ\mathrm{BO}_X=\mathrm{BO}_A\circ\iota_{\dR}$, with $\iota_{\cris}$
  Frobenius-equivariant.  This uses none of (A1)--(A4).  If (A1) and (A4) hold for $A$, then in the
  frames of (A1) the comparison point of $X$ is $x_X=\rho_M(x_A)$, where $M=\iota(P)$.
\end{enumerate}
In (b) and (c), $A$ and $\iota$ are as in (a), and (A1)--(A4) are assumed for $A$, with $A_0$ the
reduction of a good model of $A$ over the ring of integers of a finite extension $K'$ of $F_v$
over which $A$ acquires good reduction.  The extension $K'$ obtained in the proof of (a) need not
be unramified over $F_v$, even when $F_v$ is unramified over $\Qp$; so (b) and (c) use
(A1)--(A4) over a base that may be ramified.
\begin{enumerate}[label=(\alph*),resume]
\item \emph{Frobenius; any $p$.}  After enlarging $F$, $\Phi_X\in G_X(K)$ is a $k_0$-generic point
  of its $G_X$-conjugacy class.
\item \emph{The marking by algebraic cycles on powers of the Kuga--Satake reduction; any $p$.}  The
  comparison point $x_X$ is $k_0$-generic in $H_X\backslash G_X$, where $H_X=\rho_M(H_A)$
  corresponds, under $\theta$ and $\iota_{\cris}$, to the connected Frobenius torus $T_X$ of
  $P_{\cris}$.  The readings of $\fS_X=\iota_{\cris}^{-1}\fS(M)$ generate over $k_0$ a field of
  transcendence degree $\dim G_X-\dim T_X$, and $\dim T_X$ is the rank of the multiplicative group
  generated by the eigenvalues of $q^{-1}\varphi^f$ on $H^2_{\cris}(X_0/W(\F_q))[1/p]$ (equivalently, by
  (KM), of $q^{-1}$ times the $q$-Frobenius on $H^2(X_{0}\otimes\Fpbar,\Q_\ell)$, $\ell\ne p$).
\end{enumerate}
\end{theorem}
Divisor classes and algebraic cycles on powers of the reduction are treated, for $p$ odd and good
reduction over an absolutely unramified base, in Theorem~\ref{L0061}.

\begin{proof}[Proof of (a)]
\emph{The Kuga--Satake model.}  Take $(A,C,\iota_B)$ from (KS).  By (Mot)(ii), $\iota_B$ is the
Betti realization of a motivated morphism $\iota\colon P\hookrightarrow\End(h^1(A))$ over $k_0$.
Let $M\subset\End(h^1(A))$ be its image, an object of $\langle h^1(A)\rangle$, so that $\iota\colon
P\to M$ is an isomorphism; then $G_X$ is identified with $G_M=\rho_M(G_A)$.

\emph{The kernel is central.}  Let $g\in G_A$ act trivially on $M$.  Then $g$ commutes with
$\iota_B(P_B)$, hence with the $\Q$-algebra it generates, which is $\End_C(H^1_B(A))$ by (KS).  The
group $G_A$ commutes with $\End^0(A)\supset C$, so $G_A\subset\End_C(H^1_B(A))^\times$, and $g$
commutes with $G_A$.  So $\ker(G_A\to G_X)$ is central.  (In the Clifford model it is the group of
scalars.)

\emph{Good reduction of $A$.}  For $\ell\ne p$, inertia at $v$ acts trivially on
$H^2(X_{\overline K},\Q_\ell)(1)$ by smooth and proper base change (ST), hence on $P_\ell$, hence on
$H_\ell(M)$, since $\iota_\ell$ is Galois-equivariant after enlarging $F$ (Mot)(iii).
Lemma~\ref{L0041} gives good reduction of $A$ at $v$, over a finite extension $K'$ of $K$.

\emph{The comparison point.}  Base-change $\mathfrak X$ to $\cO_{K'}$; it stays smooth and proper.
Then $X$ and $A\times A$ have good models over $\cO_{K'}$, $\End(h^1(A))$ is a direct summand of
$h^2(A\times A)(1)$ cut out by a motivated (indeed algebraic) projector, through the K\"unneth
formula and the polarization, and $\iota$ is motivated.  Corollary~\ref{L0025} gives a
$K'_0$-linear Frobenius-equivariant map $\iota_{\cris}\colon P_{\cris}\to
\End(H^1_{\cris}(A_0))[1/p]$ with $\iota_{\cris}\circ\mathrm{BO}_X=\mathrm{BO}_A\circ\iota_{\dR}$,
where $\mathrm{BO}_A$ on $\End(H^1)$ is induced by $\mathrm{BO}$ on $H^1$, which is legitimate
because $\mathrm{BO}$ is compatible with cup products and the K\"unneth formula by (cris)(b), (c)
and (dR)(b).  Its image is $H_{\cris}(M)$ (Definition~\ref{L0024} and the geometric identification), cut
out by the crystalline realization of the motivated projector; under (A4) this is the class
$e_{\cris}$ of the specialized cycle (Lemma~\ref{L0039}(i)).  If (A1) and (A4) hold for $A$, then in the
frames of (A1) this reads $x_X=\rho_M(x_A)$ (Lemma~\ref{L0032}(1)).  The first part of the
argument used (BO), (dR), (cris), (KS), (Mot) and (ST), and no integral model of a Shimura
variety.
\end{proof}

\begin{proof}[Proof of (b)]
Apply Theorem~\ref{L0040}(2), (3) to $M$ and the isomorphism $\iota\colon P\to M$, $P$
being the direct summand of $h^2(X)(1)$ cut out by the algebraic projector orthogonal to $\xi$;
Theorem~\ref{L0035}(3) applies there because $G_X\cong G_M=\rho_M(G_A)$ is connected.
Explicitly, $\Phi_X=\mathrm{BO}_X^{-1}(\varphi_X\otimes1)\mathrm{BO}_X=\iota_{\dR}^{-1}\rho_M(\Phi_A)
\iota_{\dR}$; $\Phi_A$ is a $k_0$-generic point of its $G_A$-conjugacy class by
Corollary~\ref{L0033}; and $\rho_M$ maps that class onto the $G_X$-conjugacy class of
$\Phi_X$.  The endomorphism $\varphi_X$ is semisimple with algebraic eigenvalues, because it is
induced by the adjoint action of $\pi_A$.  That $\Phi_X\in G_X(K)$ is Theorem~\ref{L0035}(1).
\end{proof}

\begin{proof}[Proof of (c)]
The genericity of $x_X$ and the transcendence degree of the readings of $\fS_X$ are
Theorem~\ref{L0040}(1), (3).  For the group, $H_X=\rho_M(H_A)=H_A/(H_A\cap\mathcal N)$.
Since $\iota_{\cris}$ is Frobenius-equivariant, $\rho_M$ carries the Zariski closure of the powers of
$\omega_0(\pi_A)$ onto the image under $\theta$ and $\iota_{\cris}$ of the Zariski closure of the
powers of $\varphi_X$, and identity components onto identity components; so $H_X$ corresponds to
$T_X$, and $\dim H_X=\dim T_X$.

\emph{Computation of $T_X$.}  Let $\alpha_1,\dots,\alpha_{21}\in k_0$ be the eigenvalues of
$\varphi_X$ on $P_{\cris}$; they are algebraic by (KM).  Let $\Lambda\subset k_0^\times$ be the
group they generate.  Since $\varphi_X$ is semisimple, the Zariski closure of its powers is the
diagonalizable group with character group $\Lambda$, and $T_X$ is the torus with character group
$\Lambda/\Lambda_{\mathrm{tors}}$.  Hence
\[
  \dim T_X=\rank_\Z\Lambda,\qquad
  \trdeg_{k_0}k_0(\text{readings of }\fS_X)=\dim G_X-\rank_\Z\Lambda.
\]
The eigenvalue of $q^{-1}\varphi^f$ on $c_{1,\cris}(\xi_0)$ is $1$, so $\Lambda$ is also the group
generated by the eigenvalues of $q^{-1}\varphi^f$ on all of $H^2_{\cris}(X_0/W(\F_q))[1/p]$, and by (KM)
these are those of $q^{-1}$ times the $q$-Frobenius on $\ell$-adic cohomology.
\end{proof}

\begin{remark}\label{L0045}
The Kuga--Satake construction is due to Kuga and Satake \cite{KS67}, and the form used in (KS) to
Deligne \cite{Del72}; that it is motivated is due to Andr\'e \cite{And96MA}.  For $p$ odd, Madapusi
Pera \cite{MP15} extends the Kuga--Satake construction over integral models and constructs a
crystalline comparison $\alpha_{\cris}$, which is characterized through the Berthelot--Ogus
isomorphism at lifts over $W(\F)$, $\F$ perfect, that is, at absolutely unramified lifts
\cite[Lemma~4.9, Cor.~4.14]{MP15} (numbering of arXiv:1301.6326v3; on the proof of \cite[Prop.~4.11]{MP15}, which Cor.~4.14 uses, see \cite[Remarks~6.9--6.10]{IIK21}); Ito, Ito and Koshikawa attach
$F$-crystals and Breuil--Kisin modules to Kuga--Satake data in the integral setting
\cite[\S\S4--6]{IIK21}.  Theorem~\ref{L0044}(a) uses none of these integral constructions: the
compatibility $\iota_{\cris}\circ\mathrm{BO}_X=\mathrm{BO}_A\circ\iota_{\dR}$ is a consequence of
Corollary~\ref{L0025}.  That $\dim T_X$ is the rank of the group generated by the
Frobenius eigenvalues is the standard description of a Frobenius torus (Serre; see
\cite[\S2]{Mil19}), and the Tannakian formalism of Frobenius tori used in
Theorem~\ref{L0035} is that of Milne \cite[\S2]{Mil19}.
\end{remark}

\section{Divisors and algebraic cycles for odd \texorpdfstring{$p$}{p}}
\label{L0046}

\subsection{Further inputs for odd \texorpdfstring{$p$}{p}}
\label{L0047}

The rest of this section proves Theorem~\ref{L0061}.  For $p$ odd and a polarized K3
surface with good reduction over an absolutely unramified base, it shows that the crystalline Chern
classes of the line bundles on the reduction form a $k_0$-marking, and it computes the transcendence
degree of their readings.  Under a condition on the Frobenius weights it shows the same for all
algebraic cycles on all powers of the reduction, and that these cycles span the Frobenius-torus
invariants in crystalline cohomology.  Unlike Theorem~\ref{L0044}(a)--(c), the proof uses the
integral Kuga--Satake construction of Madapusi Pera, which is available for $p$ odd, through his
crystalline comparison at lifts over $W(\F_q)$.  The following inputs are used in addition to those of
\S\ref{L0017}; (MP) and (LM) require $p$ odd.

\smallskip
\noindent(MP) \emph{Madapusi Pera.}  Let $p$ be odd and $d\ge1$.  We use the numbering of
arXiv:1301.6326v3 of \cite{MP15}.
\begin{enumerate}[label=(\alph*)]
\item There is a moduli space $\mathsf M_{2d}$ of K3 surfaces, which are algebraic spaces, with a
  primitive quasi-polarization of degree $2d$; a quasi-polarization over a base $S$ is a section of
  the relative Picard sheaf over $S$ that is big and nef on the geometric fibres, and it is primitive
  if it is primitive in the Picard group of every geometric fibre \cite[\S2.1, p.~8]{MP15}.
  The open part $\mathsf M^\circ_{2d}$ is the locus where it is ample.  There are a
  finite \'etale cover $\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ of degree $2$ and an \'etale
  morphism $\mathrm{ks}$ from $\widetilde{\mathsf M}_{2d}$ to an integral model $\mathcal S$ of a
  spinor Shimura variety \cite[Prop.~4.7, Thm.~4.8, p.~18]{MP15} (see \cite[\S6.4]{IIK21} on the proof of the \'etaleness, which is not used below), and a finite \'etale cover
  $\widetilde{\mathcal S}\to\mathcal S$ that carries an abelian scheme, the Kuga--Satake abelian
  scheme \cite[\S3.7, p.~14]{MP15}.
\item Let $L$ denote the space of special endomorphisms of the Kuga--Satake abelian scheme pulled
  back to $\widetilde{\mathsf M}_{2d}$, and $P^2$ the primitive second cohomology of the universal K3
  surface.  Over $\C$, $\mathrm{ks}$ is the classical Kuga--Satake period map, and there is an
  absolutely Hodge isometry $\alpha\colon L(-1)\to P^2$ with Betti realization $\alpha_B$; in the
  full-Clifford model of \cite[Thm.~4.17(2), (3), p.~22]{MP15}, the inverse of $\alpha_B$, followed by
  the inclusion of $L$ in the endomorphisms of the first homology, is left multiplication by vectors
  \cite[\S3.4, p.~13; Props.~4.2, 4.3, p.~16; Prop.~4.6, p.~17]{MP15}.  For a prime $\ell\ne p$, the
  $\ell$-adic realization $\alpha_\ell\colon L_\ell(-1)\to P^2_\ell$ is defined over
  $\widetilde{\mathsf M}_{2d,\Q}$, and hence over $\widetilde{\mathsf M}_{2d,\Z[(2\ell)^{-1}]}$
  \cite[Prop.~4.6(1), p.~17]{MP15}.
\item Let $k$ be a perfect field of characteristic $p$ and $\tilde s\in\widetilde{\mathsf
  M}_{2d}(W(k))$, with closed point $s_0$, K3 surface $\mathcal X_{\tilde s}$ and Kuga--Satake abelian
  scheme $\mathcal A_{\tilde s}$ over $W(k)$.  There is an isomorphism of $F$-isocrystals
  \[
    \alpha_{\cris,s_0}\colon L_{\cris,s_0}(-1)[1/p]\longrightarrow P^2_\cris(\mathcal X_{s_0}/W(k))[1/p],
  \]
  defined from the de~Rham realization on smooth formal lifts, which at the $W(k)$-point $\tilde s$ is the
  de~Rham realization $\alpha_{\dR,\tilde s}$ under the crystalline--de~Rham identifications
  \cite[Lemma~4.9, p.~18; Lemma~4.13, Cor.~4.14, p.~20]{MP15} (the proof of Cor.~4.14 uses
  \cite[Prop.~4.11]{MP15}; see \cite[Remarks~6.9--6.10]{IIK21} for a gap in the proof of the latter, which
  \cite[Thm.~3.2, Prop.~6.4]{IIK21} repair on the smooth locus; the closed point of a $W(k)$-point lies in it,
  since at a superspecial point $T^2=b(y)$ has no solution with $y\in(pW(k))^{19}$, $b(y)$ having valuation $1$,
  in the coordinates of Lemma~\ref{L0100}, whose proof holds verbatim over any perfect $k$).
  Over the absolutely unramified field
  $W(k)[1/p]$ these identifications are the Berthelot--Ogus isomorphisms, so
  \[
    \alpha_{\cris,s_0}=\mathrm{BO}_{\mathcal X_{\tilde s}}\circ\alpha_{\dR,\tilde s}\circ
    \mathrm{BO}_{\mathcal A_{\tilde s}}^{-1}\qquad\text{on }L_{\cris,s_0}(-1)[1/p].
  \]
\item Let $s_0$ be a point of $\widetilde{\mathsf M}_{2d}$ over a finite field $k$ of characteristic
  $p$, with K3 surface $X_{s_0}$, quasi-polarization $\xi_{s_0}$ (big and nef; ample on
  $\mathsf M^\circ_{2d}$) and Kuga--Satake abelian variety
  $A_{s_0}$.  Let $L(A_{s_0})\subset\End(A_{s_0})$ be the subgroup of endomorphisms whose cohomological
  realizations lie in the image of $PH^2(X_{s_0}\otimes\overline k,\Z_\ell(1))$ for all $\ell\ne p$, and
  in the image of $PH^2_\cris(X_{s_0}/W(k))(1)$.  Then there is an identification
  \[
    \langle\xi_{s_0}\rangle^\perp\subset\Pic(X_{s_0})\xrightarrow{\ \sim\ }L(A_{s_0}),\qquad
    \cL\mapsto f_{\cL},
  \]
  compatible with all cohomological realizations.  For a polarized K3 surface this is
  \cite[Thm.~4.17(4), p.~22]{MP15}, after a finite separable extension of the field.  For the
  quasi-polarizations parametrized by $\mathsf M_{2d}$, \cite[Rem.~4.19, p.~23]{MP15} states that for
  every $T\to\mathsf M_{2d}$ the special endomorphisms over $T$ are the orthogonal of the
  quasi-polarization in the relative Picard group, and outlines the proof.  We use it in this form, with
  the compatibility of Theorem~4.17(4), at points $s_0$ over finite fields over which the Kuga--Satake
  abelian variety is defined.
\end{enumerate}

\smallskip
\noindent(LM) \emph{Liedtke--Matsumoto.}  Let $p\ne2$, $K$ a finite extension of $\Qp$, and $(X_K,\cL)$
a polarized K3 surface over $K$ with a smooth proper model over $\cO_K$.  After finitely many flops of
the model, none if the specialization of $\cL$ is already nef, there is a smooth proper model
$\mathfrak X'$ over $\cO_K$, in general only an algebraic space, whose fibres are schemes, on which
$\cL$ specializes to a big and nef class \cite[Lemma~4.4(2), p.~16; Prop.~4.5, p.~17; proof of
Thm.~6.7(1), pp.~34--35]{LM18}.  For $\cL$ primitive of degree $2d$, the pair $(\mathfrak X',\cL)$ is
an $\cO_K$-point of $\mathsf M_{2d}$ only if, moreover, the specialization of $\cL$ is primitive in the
Picard group of the geometric special fibre ((MP)(a)); when the ramification index of $K$ over $\Qp$ is
at most $p-2$, this is proved in step (ii) of the proof of Lemma~\ref{L0055}, and when $p^2\nmid d$ in
Corollary~\ref{L0056}.

\smallskip
\noindent(Sp) \emph{Models that are algebraic spaces.}  Let $\mathcal Z$ be a smooth proper algebraic
space over $\cO_K$ whose generic and special fibres are schemes.  Then (cris)(a), (c), and (cris)(b)
for cup products, traces and first Chern classes of line bundles, hold for $\mathcal Z$
(\S\ref{L0017}; for traces, \cite[Cor.~11.6]{IIK21}, stated for such $\mathcal Z$: when $\mathcal Z$ has relative
dimension $2$, the top cohomology groups are lines, an ample line bundle $\cL$ on $Z_K$ extends to $\mathcal Z$ (as in the
proof of Lemma~\ref{L0059}(2)), and $\beta_{\mathcal Z}$ carries $c_1(\cL_0)^2$ to $\mathrm{tw}_2\,c_1(\cL)^2$, whose
traces are $\cL_0^2$ and $\cL_K^2>0$, equal since intersection numbers are constant in the flat proper family $\mathcal Z$ \cite[Tags~0CTM, 0D1Z]{Stacks};
on a fibre product $\mathcal Z=\mathcal Z_1\times_{\cO_K}\mathcal Z_2$ of such models it follows by the K\"unneth formula: the
top cohomology of each fibre of $\mathcal Z$ is spanned by exterior products $\mathrm{pr}_1^*a\cup\mathrm{pr}_2^*b$ of top
classes, $\beta_{\mathcal Z}$ carries such a product to $\mathrm{pr}_1^*\beta_{\mathcal Z_1}(a)\cup\mathrm{pr}_2^*\beta_{\mathcal
Z_2}(b)$ ((cris)(a), and (cris)(b) for cup products), and on both sides the trace of an exterior product of top classes
is the product of the traces, the class of a product of closed points being the exterior product of their classes
((G)(3), (4) on the special fibre; (W) on the generic fibre); so the case of $\mathcal Z_1$ and $\mathcal Z_2$ gives that of
$\mathcal Z$, and by induction that of any finite fibre product); the Berthelot--Ogus isomorphism $\mathrm{BO}_{\mathcal Z}$ is defined
\cite[\S11.2, Prop.~11.5 and its proof]{IIK21}, and (cris)(c) holds for it \cite[Prop.~11.5]{IIK21};
$\beta_{\mathcal Z}$ is compatible with the first Chern classes of line bundles on $\mathcal Z$, as is
proved in the proof of \cite[Cor.~11.6]{IIK21}.  The formal completion of $\mathcal Z$ along its
special fibre is a formal scheme \cite[\S11.2]{IIK21}, and $\mathrm{BO}_{\mathcal Z}$ is the isomorphism
of \cite{BO83} for it, which is how \cite[Prop.~11.5]{IIK21} uses \cite{BO83}.

\begin{lemma}\label{L0048}
Corollary~\ref{L0025}, the geometric identification after
Definition~\ref{L0024}, Theorem~\ref{L0022} and Theorem~\ref{L0040}(3) hold, with
the same proofs, when the varieties concerned have smooth proper models over $\cO_K$ that are
algebraic spaces with scheme fibres, with the isomorphisms $\mathrm{BO}$ of (Sp).
\end{lemma}

\begin{proof}
The proofs of these statements use, about the models, only (cris)(a)--(c), the injectivity of
$\mathrm{BO}$ and of $\beta\otimes1$, and the comparison maps of the generic fibres, which are
smooth projective varieties; by (Sp) these hold for such models.
\end{proof}

\smallskip
\noindent(G) \emph{Crystalline cycle classes.}  Let $k$ be a perfect field of characteristic $p$, $Y$
a smooth variety over $k$, and write $H_\cris(Y)=H_\cris(Y/W(k))[1/p]$.  There is a cycle class
$\mathrm{cl}(Z/Y)\in H^{2r}_\cris(Y)$ for every integral closed subscheme $Z\subset Y$ of codimension
$r$, smooth or not, extended linearly to cycles \cite[D\'ef.~II.4.1.7, p.~50, and p.~51]{Gro85},
such that:
\begin{enumerate}[label=(\arabic*)]
\item for $Z$ smooth it is Berthelot's class \cite[p.~51]{Gro85};
\item for a Cartier divisor $D$, $\mathrm{cl}(D)=c_1(\cO(D))$, the crystalline first Chern class
  \cite[Prop.~II.4.2.1, p.~51]{Gro85};
\item for a proper morphism $f\colon Y\to Y'$ of smooth $k$-varieties,
  $\mathrm{cl}(f_*Z)=f_*\mathrm{cl}(Z)$, with $f_*$ the Gysin map \cite[Prop.~II.4.2.3, p.~51]{Gro85};
  Gysin maps are transitive and satisfy the projection formula \cite[Prop.~II.2.1.1, p.~29;
  Cor.~II.2.2.5, p.~30; p.~28]{Gro85};
\item for cycles $Z$, $Z'$ meeting properly, $\mathrm{cl}(Z\cdot Z')=\mathrm{cl}(Z)\cup\mathrm{cl}(Z')$
  \cite[Prop.~II.4.2.12, p.~52; (4.2.22), p.~53]{Gro85}; and pull-back along a smooth morphism carries
  $\mathrm{cl}(Z)$ to the class of the inverse image \cite[Cor.~II.2.3.4, p.~31; p.~55]{Gro85}, so that
  $\mathrm{cl}(Z\times Z')=\mathrm{pr}_1^*\mathrm{cl}(Z)\cup\mathrm{pr}_2^*\mathrm{cl}(Z')$;
\item if $k$ is algebraically closed, algebraically equivalent cycles have the same class
  \cite[Prop.~II.4.2.33, p.~55; Cor.~II.4.2.39, p.~57]{Gro85};
\item if $Y$ is projective and $k$ perfect, the isomorphism $\iota_Y\colon H^\bullet_{\mathrm{rig}}(Y/K)\cong
  H^\bullet_\cris(Y)$ of Berthelot recalled below, $K=W(k)[1/p]$, carries the image in $H^{2r}_{\mathrm{rig}}(Y/K)$, under
  Poincar\'e duality \cite[Thm.~2.10]{Pet03}, of Petrequin's class $\gamma(Z)$ \cite[\S6.1, p.~104]{Pet03} to
  $\mathrm{cl}(Z/Y)$.
\end{enumerate}
The classes are constructed in the cohomology of the logarithmic de~Rham--Witt sheaves and mapped to
crystalline cohomology, compatibly with the truncations \cite[(3.5.4)--(3.5.5), p.~45; p.~49]{Gro85}.
The products in (4), and the projection formula in (3), are proved there in logarithmic Hodge--Witt
cohomology; that the map to crystalline cohomology carries them to cup products is the compatibility of
the comparison between de~Rham--Witt and crystalline cohomology with products \cite[II, Prop.~1.2(a),
\S1.3 and Thm.~1.4, pp.~603--606]{Ill79}, which passes to the limit over $n$ \cite[II, Prop.~1.2(c),
Rem.~1.5(c), Prop.~2.1(a), p.~607]{Ill79}; see also
\cite[\S2.5~d), p.~18]{And96} and \cite[p.~8]{Gro85}.  The classes of Gillet and Messing are deduced
from these \cite[p.~8]{Gro85}.

\smallskip
\noindent\emph{Berthelot's isomorphism.}  Let $k$ be perfect, $W=W(k)$, $K=W[1/p]$, and $Y$ a smooth
projective $k$-variety.  Choose a closed immersion of $Y$ into a smooth formal $W$-scheme $\mathbb P$, for
instance the $p$-adic completion of a projective space, with ideal $\mathcal J\ni p$.  Let
$\mathcal A_{Y,\mathbb P}=\mathrm{sp}_*\cO_{]Y[_{\mathbb P}}$, so that
$R\Gamma_{\mathrm{rig}}(Y/K)=R\Gamma(Y,\mathcal A_{Y,\mathbb P}\otimes\Omega^\bullet_{\mathbb P})$
\cite[(4.1.2), (4.1.4), pp.~26--27]{Ber12}, and let $\widehat{\mathcal P}(\mathcal J)$ be the $p$-adically
completed divided power envelope of $\mathcal J$.  By \cite[Prop.~4.5 and its proof, pp.~29--31]{Ber12}
there is a continuous homomorphism of $\cO_{\mathbb P,K}$-algebras
$\phi\colon\mathcal A_{Y,\mathbb P}\to\widehat{\mathcal P}(\mathcal J)_K$: compose (4.5.1) with the
projection to the index $m=0$, where $\mathcal J^{(0)}=\mathcal J$.  It is horizontal and functorial in
$(Y,\mathbb P)$, and it is determined by its restriction to $\cO_{\mathbb P,K}$, which is dense
\cite[p.~31]{Ber12}.  As $Y$ is smooth, \cite[Thm.~4.7, p.~32]{Ber12} applies to $Y\subset Y$, so that
$Y^{(m)}=Y$ for every $m$.  It says that the map
\[
  \iota_Y\colon R\Gamma_{\mathrm{rig}}(Y/K)\xrightarrow{\ \phi\otimes\Omega^\bullet\ }
  R\Gamma\bigl(Y,\widehat{\mathcal P}(\mathcal J)_K\otimes\Omega^\bullet_{\mathbb P}\bigr)\cong
  R\Gamma_\cris(Y/W)\otimes_WK
\]
is an isomorphism; the same homomorphism $\phi$ gives the isomorphism of \cite[Prop.~1.9, pp.~13--14]{Ber97b}.
The second arrow is the crystalline--de~Rham comparison, the inverse limit over $n$ of the isomorphisms of
\cite[0, Thm.~3.2.4]{Ill79} (see \cite[(3.1.2), and p.~33]{Ber12}).
The map does not depend on $\mathbb P$: two embeddings are compared through the diagonal one
\cite[pp.~33--34]{Ber12}.  It has the following properties.
\begin{enumerate}[label=(\alph*)]
\item \emph{Products.}  $\phi\otimes\Omega^\bullet$ is a morphism of sheaves of commutative differential
  graded algebras for the exterior products, because $\phi$ is a horizontal homomorphism of algebras.  The cup
  product of $H_{\mathrm{rig}}(Y/K)$, $Y$ proper, is induced by the exterior product of
  $\Omega^\bullet_{]Y[_{\mathbb P}}$ \cite[\S2.2]{Ber97c}, and the isomorphism
  $R\Gamma(]Y[_{\mathbb P},\Omega^\bullet)\cong R\Gamma(Y,\mathcal A_{Y,\mathbb P}\otimes\Omega^\bullet_{\mathbb
  P})$ of \cite[(4.1.2), (4.1.4)]{Ber12} respects products.  For every $n$, the comparison isomorphism
  $Ru_{Y/W_n*}\cO_{Y/W_n}\cong\mathcal P_n(\mathcal J)\otimes\Omega^\bullet_{\mathbb P_n}$ is compatible with
  the natural products of both sides \cite[0, Thm.~3.2.4 and the remark after it, p.~538]{Ill79}.  The
  comparison over $W$ is its inverse limit, $\widehat{\mathcal P}(\mathcal J)=\varprojlim_n\mathcal
  P_n(\mathcal J)$ \cite[\S3.1, p.~16]{Ber12}, and the products over $W$ are induced by those over the $W_n$
  through the canonical map $R\varprojlim A\otimes^LR\varprojlim B\to R\varprojlim(A\otimes^LB)$, which is
  natural in the inverse systems; so it is compatible with products as well.  Hence $\iota_Y$ is a ring
  isomorphism.
\item \emph{Pull-back.}  Let $f\colon Y'\to Y$ be a morphism of smooth projective $k$-varieties, and
  $Y'\hookrightarrow\mathbb P'$ as above.  Embed $Y'$ into $\mathbb P''=\mathbb P'\times_W\mathbb P$ by the
  pair (embedding, embedding${}\circ f$), a closed immersion since its first component is one and $\mathbb P'$
  is separated.  The projection $q\colon\mathbb P''\to\mathbb P$ lies over $f$, and in both theories $f^*$ is
  computed by $q^*$ on the complexes above \cite[p.~27, (4.1.3)]{Ber12}, \cite[0, 3.2.5(a), pp.~538--539]{Ill79}
  (at each level $W_n$, then in the limit as in (a)).  By the functoriality of $\phi$,
  $\phi_{Y'}\circ q^*=q^*\circ\phi_Y$.  (Equivalently: both are continuous homomorphisms
  $\mathcal A_{Y,\mathbb P}\to q_*\widehat{\mathcal P}(\mathcal J'')_K$ that agree on the dense subalgebra
  $\cO_{\mathbb P,K}$.)  Hence $\iota_{Y'}\circ f^*=f^*\circ\iota_Y$.
\item \emph{First Chern classes.}  For every line bundle $\cL$ on $Y$,
  $\iota_Y(c_{1,\mathrm{rig}}(\cL))=c_{1,\cris}(\cL)$.  Here $c_{1,\cris}(\cL)$ is the first Chern class of
  Gros: the image of the class of $\cL$ in $H^1(Y,\cO_Y^*)$, represented by the cocycle $(g_{ab})$ with $e_a=g_{ab}e_b$
  for local generators $e_a$ of $\cL$, under the map induced by
  $\mathrm{dlog}\colon\cO_Y^*\to W_n\Omega^1_{Y,\log}$, $x\mapsto d[x]/[x]$, followed by
  $H^1(Y,W_n\Omega^1_{Y,\log})\to H^2(Y,W_n\Omega^\bullet_Y)\cong H^2_\cris(Y/W_n)$
  \cite[I, (1.1.1), (2.1.1)--(2.1.3), pp.~10--12; II, p.~51]{Gro85}, \cite[II, Thm.~1.4]{Ill79}.  It is the
  class of Berthelot and Illusie \cite[I, Thm.~5.1.5, pp.~23--26]{Gro85}, and (G)(2) holds for it; this is the
  convention for the class of $\cL$ under which \cite[II, (2.5.2)]{Gro85} holds, by its proof on p.~49.
  \begin{itemize}
  \item Both sides are additive in $\cL$ and compatible with pull-back.  For the rigid class this is
    \cite[Prop.~3.14, p.~80; Prop.~3.17, pp.~80--81]{Pet03}.  For the crystalline class, $\mathrm{dlog}$ is a
    homomorphism of sheaves, natural in $Y$ \cite[I, (1.2.1)--(1.2.2), p.~10]{Gro85}, and the comparison
    isomorphism of \cite[II, Thm.~1.4]{Ill79} is natural in $Y$ \cite[II, Prop.~1.2(b)]{Ill79}.
  \item Write $\cL=g_1^*\cO(1)\otimes g_2^*\cO(1)^{-1}$ for two embeddings $g_i\colon Y\to\mathbf P^{M_i}_k$.
    By (b) it suffices to treat $Y=\mathbf P^M_k$ and $\cL=\cO(1)$.
  \item On $\mathbf P^M_k$ both groups $H^2$ are lines, so $\iota(c_{1,\mathrm{rig}}(\cO(1)))=
    \lambda\,c_{1,\cris}(\cO(1))$ for some $\lambda\in K$.  Restricting to a line by (b), and since
    $c_{1,\cris}(\cO_{\mathbf P^1}(1))=\mathrm{cl}(\mathrm{pt})\ne0$ ((G)(2), (3)), $\lambda$ does not depend on $M$.
  \item \emph{The sign rule.}  For a complex of sheaves $\mathcal K^\bullet$ and an open covering we use the
    \v{C}ech total complex with differential $\delta+(-1)^pd$ on $C^p(\mathcal K^q)$, $\delta$ the
    standard \v{C}ech differential, as in \cite[p.~77]{Pet03}.  If $\mathcal F$ is a sheaf and
    $f\colon\mathcal F\to\mathcal K^1$ satisfies $d\circ f=0$, the map $H^1(\mathcal F)=H^2(\mathcal F[-1])
    \to H^2(\mathcal K^\bullet)$ induced by $f$ (for the usual shift, $(\mathcal G[m])^n=\mathcal G^{n+m}$ and
    $d_{\mathcal G[m]}=(-1)^md_{\mathcal G}$; for $\mathcal F=W_n\Omega^1_{Y,\log}$ this is the canonical map of
    \cite[II, p.~51]{Gro85}) sends the class of a \v{C}ech $1$-cocycle $x$ of $\mathcal F$
    to the class of the cochain $-f(x)\in C^1(\mathcal K^1)$.  Indeed $\mathcal F[-1]$ has the two
    resolutions $\mathcal C^\bullet(\mathcal F)[-1]$, with differential $-\delta$, and the total complex of
    $\mathcal C^\bullet(\mathcal F[-1])$, with differential $\delta$, $\mathcal C^\bullet$ the sheafified
    \v{C}ech complex; they have the same terms, and $(-1)^{m-1}$ in degree $m$ is an isomorphism of
    complexes between them which is the identity in degree $1$, hence compatible with the augmentations.
    It is $-1$ in degree $2$, where $x$ lies.
  \item \emph{Computation of $\lambda$.}  Let $Y=\mathbf P^1_k$, covered by $Y_0=\{x_0\ne0\}$ and
    $Y_1=\{x_1\ne0\}$, $t=x_1/x_0$, $s=t^{-1}$, and let $\mathfrak Y$ be the $p$-adic completion of
    $\mathbf P^1_W$, with the same covering and coordinates and the lift $F$ of Frobenius given by
    $x_i\mapsto x_i^p$, so that $F^*t=t^p$.  With the generators $x_0$, $x_1$ of $\cO(1)$ on $Y_0$, $Y_1$ one
    has $x_1=t\,x_0$, and $\cO(1)$ lifts to $\mathfrak Y$ with the same cocycle; so $c_{1,\mathrm{rig}}(\cO(1))$
    is the class of the cochain $dt/t\in C^1(\Omega^1_{\mathfrak Y_K})$ \cite[Rem.~3.7, p.~75; Rem.~3.11,
    p.~79; D\'ef.~4.1]{Pet03}.  By (e), $\iota$ is $H^2(\mathfrak Y_K,\Omega^\bullet)=H^2_\dR(\mathfrak Y)\otimes_WK$
    followed by the crystalline--de~Rham comparison of the lifting; and the comparison of
    \cite[II, Thm.~1.4]{Ill79} with $H^2(Y,W_n\Omega^\bullet_Y)$ is, for a lifting with a lift of Frobenius,
    the crystalline--de~Rham comparison followed by the homomorphism of differential graded algebras
    $t_F\colon\Omega^\bullet_{\mathfrak Y_n}\to W_n\Omega^\bullet_Y$ \cite[II, 1.1 and the proof of Thm.~1.4,
    (1.4.1)--(1.4.2), pp.~600--606]{Ill79}, where $t_F(t)=[t]$ because $F^*t=t^p$ \cite[0, (1.3.18)--(1.3.21),
    p.~509]{Ill79}.  So the image of $\iota(c_{1,\mathrm{rig}}(\cO(1)))$ in $H^2(Y,W_n\Omega^\bullet_Y)$ is the
    class of the cochain $\mathrm{dlog}\,t=d[t]/[t]$.  On the other side, $c_{1,\cris}(\cO(1))=\mathrm{cl}(\infty)$
    for $\infty=V(x_0)$ ((G)(2)), and by \cite[II, proof of Prop.~2.5.1, p.~49]{Gro85} (local cohomology being
    computed by the extended \v{C}ech complex of \cite[II, (3.3.3)--(3.3.6), pp.~39--40]{Gro85}) the class
    $\mathrm{cl}(\infty)\in H^1(Y,W_n\Omega^1_{Y,\log})$ is that of the \v{C}ech cocycle $\delta(\mathrm{dlog}\,t_{(i)})$,
    $t_{(0)}=1$ and $t_{(1)}=s$ being local equations of $\infty$, that is, of $\mathrm{dlog}\,s=-\mathrm{dlog}\,t$.
    By the sign rule its image in $H^2(Y,W_n\Omega^\bullet_Y)$ (\'etale and Zariski cohomology agree there,
    \cite[I, Prop.~1.13.1 and~1.14]{Ill79}) is the class of the cochain $+\mathrm{dlog}\,t$.  The two images
    agree for every $n$; the comparison of \cite[II, Thm.~1.4]{Ill79} is an isomorphism, and
    $H^2_\cris(\mathbf P^1/W)=\varprojlim_nH^2_\cris(\mathbf P^1/W_n)$, these being finite $W_n$-modules.  Hence
    $\lambda=1$.  (Without the sign rule one would find $\lambda=-1$.)
  \end{itemize}
\item \emph{Extension of $k$.}  Let $k'\supset k$ be a finite extension, $W'=W(k')$, $K'=W'[1/p]$,
  $\mathbb P'=\mathbb P\widehat\otimes_WW'$ and $Y'=Y\otimes_kk'$.
  \begin{itemize}
  \item $]Y'[_{\mathbb P'}=]Y[_{\mathbb P}\otimes_KK'$ \cite[Prop.~1.8]{Ber97b}, so
    $u_*\mathcal A_{Y',\mathbb P'}=\mathcal A_{Y,\mathbb P}\otimes_KK'$ for the finite morphism
    $u\colon\mathbb P'\to\mathbb P$.
  \item Divided power envelopes commute with the flat extension $W\to W'$ \cite[p.~27]{Ber12}, so
    $\widehat{\mathcal P}(\mathcal J\cO_{\mathbb P'})=\widehat{\mathcal P}(\mathcal J)\otimes_WW'$, and
    $\phi_{Y'}=\phi_Y\otimes1$ by functoriality.
  \item The crystalline base change $H_\cris(Y'/W')=H_\cris(Y/W)\otimes_WW'$ is induced by the same base
    change of the divided power de~Rham complexes \cite[0, 3.2.5(b), p.~539]{Ill79} (at each level, then in the
    limit as in (a)); see also \cite[Tag~07MU]{Stacks}.
  \end{itemize}
  Hence $\iota_{Y'}=\iota_Y\otimes_KK'$.
\item \emph{Liftings.}  Suppose $Y$ is the special fibre of a smooth proper formal $W$-scheme $\mathfrak Y$.  Take
  $\mathbb P=\mathfrak Y$; then $\mathcal J=p\cO_{\mathbb P}$, $\widehat{\mathcal P}(\mathcal J)=\cO_{\mathbb P}$,
  $]Y[_{\mathbb P}=\mathbb P_K$, and $\phi$ is the identity \cite[p.~31]{Ber12}, \cite[Prop.~1.9, p.~14]{Ber97b}.  So
  $\iota_Y$ is the composite of $H_{\mathrm{rig}}(Y/K)=H_\dR(\mathfrak Y)\otimes_WK$ with the crystalline--de~Rham
  comparison of the lifting.  This is the identification used in the proof of \cite[Lemma~8.1, p.~43]{CLL19}.
\end{enumerate}
\emph{Proof of \textup{(6)}.}  Write $\iota=\iota_Y$.  By (a)--(d) above it is a ring isomorphism, compatible with
pull-back, with first Chern classes and with finite extensions of $k$.  First, $\iota$ carries the trace
$\mathrm{Tr}_{\mathrm{rig}}$ of a smooth projective geometrically connected $k$-variety $V$ of dimension $n$
\cite[Thm.~2.10]{Pet03} to the Gysin map $\mathrm{tr}\colon H^{2n}_\cris(V)\to H^0_\cris(\Spec k)=K$ of (3).  Embed
$V\subset\mathbf P^N_k$ and put $\cL=\cO(1)|_V$.  For integral closed subschemes $C_1,\dots,C_s$ of positive dimension
of $\mathbf P^N_k$ there is a form of some degree $m\ge1$ vanishing identically on no $C_j$: the forms of degree $m$
vanishing on $C_j$ have codimension at least $m+1$, since two coordinates algebraically independent on $C_j$ give
$m+1$ independent monomials, and if $k$ is finite with $q$ elements, $s$ subspaces of codimension $m+1$ do not cover
when $q^{m+1}>s$; if $k$ is infinite, $m=1$ will do, a finite union of proper subspaces being proper.  So there are
forms $f_1,\dots,f_n$, of degrees $m_1,\dots,m_n$, such that $D_i=V\cap V(f_i)$ contains no
component of the support of $z_{i-1}=D_1\cdots D_{i-1}$ ($z_0=[V]$).  Then $D_i$ meets $z_{i-1}$ properly, $D_i\cdot C$ is the
cycle $[D_i\cap C]$ for each component $C$ ($f_i$ is a nonzerodivisor on $\cO_C$, so the higher $\mathrm{Tor}$ in the
formula of \cite[Tags~0AZR, 0B08]{Stacks} vanish), and $D_i\cap C\ne\emptyset$, $C$ being projective of positive
dimension; so $z=z_n$ is an effective $0$-cycle
with nonempty support, and $\deg z>0$.  By (2)--(4), $\mathrm{cl}(z)=\mathrm{cl}(D_1)\cup\dots\cup\mathrm{cl}(D_n)=
(\prod_im_i)\,c_{1,\cris}(\cL)^n$ and $\mathrm{tr}(\mathrm{cl}(z))=\deg z$.  In rigid cohomology,
$\gamma(z)=(\prod_im_i)\,c_{1,\mathrm{rig}}(\cL)^n$ \cite[Prop.~3.17, pp.~80--81; Prop.~6.6, p.~108; Rem.~7.3, p.~113;
Cor.~7.6, p.~115]{Pet03} and $\mathrm{Tr}_{\mathrm{rig}}(\gamma(z))=\deg z$ \cite[Prop.~6.4, p.~105; p.~107]{Pet03}.  By
(a) and (c), $\iota(\gamma(z))=\mathrm{cl}(z)$.  As $H^{2n}_{\mathrm{rig}}(V/K)$ is a line \cite[Prop.~2.3, p.~67;
Rem.~2.1]{Pet03}, spanned by $\gamma(z)$, which is not zero as its trace is $\deg z$, $\mathrm{tr}\circ\iota=
\mathrm{Tr}_{\mathrm{rig}}$ on it.  The same holds when every connected component of $V$ is geometrically connected,
both linear forms being sums over the components.
The Gysin maps of (3) are the transposes of pull-back for the pairings given by cup product followed by the Gysin
map to $\Spec k$ \cite[II, D\'ef.~1.2.1, pp.~27--28]{Gro85}, and those of rigid cohomology are the transposes for
the pairings given by $\mathrm{Tr}_{\mathrm{rig}}$ \cite[Prop.~2.9]{Pet03}.  Hence $\iota$ carries the Gysin map of a
proper morphism $\pi$ of smooth projective varieties whose connected components are geometrically connected, the
transpose of $\pi^*$ for the Poincar\'e pairings, in rigid cohomology to that of (3).  Now
let $Z\subset Y$ be integral.  There is an alteration $\pi\colon Z'\to Z$ with $Z'$ regular and projective over $k$
\cite[Thm.~4.1, p.~66]{dJ96} (with the empty closed subset: the alteration $Z'$ is proper over $k$, so it is closed in
de~Jong's projective regular compactification, hence equal to it), smooth by \cite[Rem.~4.2, p.~66]{dJ96}; write $\deg\pi$ for its degree.  It suffices to prove $\iota(\gamma(Z))=\mathrm{cl}(Z/Y)$ after a finite extension
$k'$ of $k$: $\iota_{Y_{k'}}=\iota_Y\otimes_KK'$ by (d), $H_\cris(Y)\to H_\cris(Y)\otimes_KK'$ is injective, $\mathrm{cl}$ is
compatible with the \'etale pull-back along $Y_{k'}\to Y$ by (4), the cycle $Z_{k'}$ being reduced as $k$ is
perfect, and $\gamma$ is compatible with extension of scalars.  Indeed, $Y$ and $Z$ being proper, rigid homology is the dual
of rigid cohomology, the fundamental class $\eta_Z$ is the trace $\mathrm{Tr}_Z$, and push-forward along $i\colon Z\to Y$ is
the transpose of $i^*$ \cite[pp.~66--68 and proof of Prop.~2.2]{Pet03}; so, by Poincar\'e duality \cite[Rem.~2.1]{Pet03},
$\gamma(Z)$ is the class $g\in H^{2r}_{\mathrm{rig}}(Y/K)$ with $\mathrm{Tr}_Y(g\cup a)=\mathrm{Tr}_Z(i^*a)$ for every
$a\in H^{2\dim Z}_{\mathrm{rig}}(Y/K)$.  Extension of scalars commutes with pull-back and with cup products, both being
induced by the morphisms of tubes of \cite[Prop.~1.8]{Ber97b} as in (d), and the traces $\mathrm{Tr}_Y$, $\mathrm{Tr}_Z$
are compatible with it \cite[p.~68; Prop.~2.6]{Pet03}.  The cycle $Z_{k'}$ is reduced, and
$\mathrm{Tr}_{Z_{k'}}$ is the sum of the traces of its irreducible components, by the compatibility of the trace with
restriction to the dense open subset where these are disjoint \cite[p.~68; Cor.~2.5]{Pet03}; so the same identity
characterizes $\gamma([Z_{k'}])$, and $\gamma(Z_{k'})$ is the image of $\gamma(Z)$.
Choose $k'$ such that every connected component of $Z'_{k'}$ and of $Y_{k'}$ is geometrically connected, and replace
$k$, $Y$, $Z$, $Z'$ and $\pi$ by $k'$, $Y_{k'}$, $Z_{k'}$, $Z'_{k'}$ and $\pi_{k'}$.  Then $\pi_*[Z']=(\deg\pi)[Z]$ for $\pi$
viewed as a morphism to $Y$, by flat base change.  By (1) and (3),
$\mathrm{cl}(Z/Y)=(\deg\pi)^{-1}\pi_*(1)$; by \cite[\S6.1 and Prop.~6.4, pp.~104--105]{Pet03},
$\gamma(Z)=(\deg\pi)^{-1}\pi_*(\eta_{Z'})$, and the fundamental class $\eta_{Z'}$ is Poincar\'e dual to $1$
\cite[p.~60]{Pet03}.  So $\iota(\gamma(Z))=\mathrm{cl}(Z/Y)$, and (6) follows by linearity.

\smallskip
\noindent(Mo) \emph{Moving lemma.}  On a smooth projective variety over an algebraically closed
field, every cycle is rationally equivalent to a cycle meeting a given cycle properly
\cite[Tag~0B1U]{Stacks}; rationally equivalent cycles are algebraically equivalent.

\smallskip
\noindent(T$'$) \emph{Tate, continued.}  The Frobenius endomorphism of an abelian variety over a finite
field acts semisimply on its Tate modules \cite[p.~138; Thm.~2(a), p.~140]{Tat66}.  Together with (T)
this gives $\dim_\Q\End^0(B)=\sum_\alpha m_\alpha^2$, $m_\alpha$ the multiplicity of the eigenvalue
$\alpha$ of the Frobenius of $B$ on $V_\ell B$, for an abelian variety $B$ over $\F_q$
\cite[Thm.~2(b), p.~140]{Tat66}.

\smallskip
\noindent(Br) \emph{Brauer groups.}  For a finite extension $K$ of $\Qp$, every element of
$\operatorname{Br}(K)$ is split by an unramified extension of $K$ \cite[IV, \S4, p.~140]{MilCFT}.

\smallskip
\noindent(Fl) \emph{Crystalline base change.}  For a proper smooth scheme $Y$ over $\F_q$ and a finite
extension $\F_{q'}$, the base-change map
$H_\cris(Y/W(\F_q))\otimes_{W(\F_q)}W(\F_{q'})\to H_\cris(Y\otimes\F_{q'}/W(\F_{q'}))$ is an isomorphism,
compatible with Frobenius, and the same holds for $W(\F_q)\to W(\Fpbar)$: at each finite level this is
\cite[Remarks~60.24.1, 60.24.8, 60.24.9 (Tags~07MJ, 07MS, 07MU)]{Stacks}, and one passes to the limit
over $n$, the complexes $R\Gamma(Y/W_n)$ being perfect for $Y$ proper and smooth.  (Indeed, by
\cite[Tags~07MS, 07MU]{Stacks} applied to $W_n\to W_m$ and to $W_n\to\kappa$, $R\Gamma(Y/W_n)\otimes^{\mathbf L}_{W_n}W_m\cong
R\Gamma(Y/W_m)$ and $R\Gamma(Y/W_n)\otimes^{\mathbf L}_{W_n}\kappa\cong R\Gamma(Y/\kappa)$, $\kappa$ the residue field, and
$R\Gamma(Y/\kappa)\cong R\Gamma_\dR(Y/\kappa)$ by (N) for the lift $Q=Y$; its cohomology is finite-dimensional and zero outside
$[0,2\dim Y]$, by the spectral sequence of the stupid filtration, whose terms $H^j(Y,\Omega^i_{Y/\kappa})$ are finite
\cite[Tag~02O5]{Stacks} and vanish for $j>\dim Y$ \cite[Tag~02UZ]{Stacks}.  The triangle obtained by applying
$R\Gamma(Y/W_n)\otimes^{\mathbf L}_{W_n}-$ to $0\to p^{n-1}W_n\cong\kappa\to W_n\to W_{n-1}\to0$ gives, by induction on $n$,
that the $H^i(Y/W_n)$ are finite and vanish outside $[0,2\dim Y]$; so $R\Gamma(Y/W_n)$ is pseudo-coherent
\cite[Tag~066E]{Stacks}, bounded below, with bounded reduction modulo the maximal ideal, hence perfect
\cite[Tag~068W]{Stacks}.)

\smallskip
Finally we use two further properties, which, like (A1)--(A4), we carry as hypotheses (compare \cite[Proposition~15.12(c), Lemma~15.26 and Corollary~15.23(a)]{BakI}), for an abelian
variety $A$ as in \S\ref{L0018}.  We refer to them as (A3$'$) and (A4$'$) \emph{for $A$}.

\smallskip
\noindent(A3$'$) \emph{All realizations} (compare \cite[Proposition~15.12 and Lemma~15.26]{BakI}).  For every
prime $\ell\ne p$, (A3) holds also for the $\ell$-adic realization $\omega_\ell$.  The morphisms of
$\mathcal C_0(A)$ are classes of cycles modulo numerical equivalence, and the cycle class map induces,
after extension of scalars, an isomorphism onto the invariants in every realization; so the
crystalline and the $\ell$-adic realizations $\omega_\cris$, $\omega_\ell$ are faithful tensor
functors on $\mathcal C_0(A)$.

\smallskip
\noindent(A4$'$) \emph{Specialization in all realizations} (compare \cite[Corollary~15.23(a)]{BakI}).  The cycle
of (A4) is one cycle for all realizations: its $\ell$-adic class is the specialization, by smooth and
proper base change, of the $\ell$-adic component of the Hodge class.

\smallskip
The results below that use (A3$'$) or (A4$'$) state them as hypotheses, as for (A1)--(A4).

\subsection{Unramified enlargements}
\label{L0049}

\begin{definition}\label{L0050}
A finite extension $F_1\supset F$ of number fields inside $k_0$ is a \emph{$v$-unramified
enlargement} of $F$ if the closure of $F_1$ in $\Cp$ is unramified over $F_v$.  A polarized K3 surface
$(X,\xi)$ over $k_0$ has \emph{good reduction over an absolutely unramified base} if $(X,\xi)$ is
defined over a number field $F_0\subset k_0$ such that $F_{0,v}$ is unramified over $\Qp$, so that
$F_{0,v}=W(\F_q)[1/p]$, and $X_{F_{0,v}}$ is the generic fibre of a smooth proper scheme $\mathfrak X$
over $W(\F_q)$.
\end{definition}

A compositum of $v$-unramified enlargements of $F$ is a $v$-unramified enlargement, since a compositum
of unramified extensions of $F_v$ is unramified; and a smooth proper model over $\cO_{F_v}$ stays
smooth and proper under base change to $\cO_{F_{1,v}}$.

\begin{lemma}\label{L0051}
Let $F_0\subset k_0$ be a number field and $Z$ a smooth projective variety over $F_0$ such that
$Z_{F_{0,v}}$ has a smooth proper model over $\cO_{F_{0,v}}$.
\begin{enumerate}[label=(\arabic*)]
\item Every motivated cycle on $Z_{k_0}$, in any $H^{2j}(j)$, is defined over a $v$-unramified
  enlargement of $F_0$.
\item If $Z=A$ is an abelian variety, the finitely many Hodge tensors defining $G_A\subset
  \GL(H^1(A))$, and every element of $\End(A_{k_0})$, are defined over a $v$-unramified enlargement of
  $F_0$.
\item For every $r\ge1$, $F_1=F_0(\zeta_N)$ with $N=q^r-1$ is a $v$-unramified enlargement whose
  residue field at $v$ is $\F_{q^r}$.  So making the classes of $\operatorname{NS}(Z_0\otimes\Fpbar)$
  or the endomorphisms of $A_0\otimes\Fpbar$ rational over the residue field, or replacing Frobenius
  by a power, needs only a $v$-unramified enlargement.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The group $\Gal(k_0/F_0)$ acts on the motivated cycles of $Z_{k_0}$ through a finite quotient, and
those fixed by $\Gal(k_0/F_1)$ are the motivated cycles defined over $F_1$ \cite[Scolie~2.5~a),
pp.~17--18]{And96}, for suitable sets of base pieces; the action is compatible with the $\ell$-adic
realization, which is injective, motivated cycles being cohomology classes ((Mot)(iii)).  Let
$D\subset\Gal(k_0/F_0)$ be the decomposition group of the place of $k_0$ given by $k_0\subset\Cp$, and
$I\subset D$ its inertia group.  For $\ell\ne p$, $I$ acts trivially on $H(Z_{k_0},\Q_\ell)$ by smooth
and proper base change (ST), and on $\Q_\ell(j)$, the $\ell$-adic cyclotomic character being unramified
at $v$.  So $I$ fixes the $\ell$-adic realization of a motivated cycle $\zeta$, hence fixes $\zeta$.
The stabilizer $S$ of $\zeta$ is open and contains $I$.  Let $F_1$ be the fixed field of $S$; it is
finite over $F_0$.  Its closure in $\Cp$ is the fixed field of $D\cap S$ in $\overline{F_{0,v}}$, and
$I\subset D\cap S$, so it is unramified over $F_{0,v}$.  By the Scolie, $\zeta$ is a motivated cycle
over $F_1$.

(2) The Hodge tensors are motivated ((Mot)(i)); apply (1) to the powers of $A$.  For $f\in
\End(A_{k_0})$, inertia at $v$ acts trivially on $T_\ell A$ ((ST)), so it fixes the realization
$T_\ell(f)=\sigma T_\ell(f)\sigma^{-1}$, and $\End(A_{k_0})\to\End(T_\ell A)$ is injective; the
argument of (1) applies.

(3) Since $p\nmid N$, $F_{0,v}(\zeta_N)$ is the unramified extension of $F_{0,v}$ with residue field
$\F_q(\zeta_N)=\F_{q^r}$, and it is the closure of $F_0(\zeta_N)$ in $\Cp$.
\end{proof}

When the statement concerned is defined over $F$, the data of a motivated cycle may lie over a larger
field: in Lemma~\ref{L0020}, Corollary~\ref{L0021}, Theorem~\ref{L0022} and
Corollary~\ref{L0025} it suffices that the motivated cycle $\zeta$, or the motivated
morphism $\iota$, be defined over $F$, its data $(Y,\alpha_1,\alpha_2,\cL)$ being defined over a finite
extension $F_2\supset F$, possibly ramified at $v$.  Indeed the identity of Lemma~\ref{L0020}
then holds over $F_{2,v}$; both sides lie in $H_\dR(Z/F_v)\otimes_{F_v}B_\dR$, which is
$H_\dR(Z/F_{2,v})\otimes_{F_{2,v}}B_\dR$, and $\gamma_Z$ does not change under the extension, by
(dR)(d).  So enlargements made to define a motivated cycle over $F$ can be taken $v$-unramified when
$Z$ has a good model over $\cO_{F_v}$ (Lemma~\ref{L0051}(1)).

\begin{lemma}\label{L0052}
Let $\mathcal Z$ be a smooth proper model over $\cO_K$, a scheme or as in (Sp), $K'/K$ a finite
extension with residue field $\F_{q'}$, $W'=W(\F_{q'})$, $K'_0=W'[1/p]$, and $\mathcal Z'=\mathcal
Z\otimes_{\cO_K}\cO_{K'}$.  Identify $H_\cris(\mathcal Z'_0/W')=H_\cris(\mathcal Z_0/W)\otimes_WW'$ by
(Fl), and $H_\dR(Z_{K'}/K')=H_\dR(Z_K/K)\otimes_KK'$.  Then $\mathrm{BO}_{\mathcal Z'}=
\mathrm{BO}_{\mathcal Z}\otimes K'$, and $\beta_{\mathcal Z'}=\beta_{\mathcal Z}\otimes K'_0$ as maps into
$H(Z_{\overline K},\Qp)\otimes B_\cris$.
\end{lemma}

\begin{proof}
The first assertion is \cite[(2.7), pp.~171--172]{BO83}, stated there for a smooth formal scheme over a
complete discrete valuation ring and a local homomorphism to another; for a model as in (Sp) it is
applied to the formal completion.  For the second, (cris)(c) over $K$ and over $K'$ gives
$(\beta_{\mathcal Z}\otimes1)\circ\mathrm{BO}_{\mathcal Z}=\gamma_{Z_K}^{-1}$ and $(\beta_{\mathcal
Z'}\otimes1)\circ\mathrm{BO}_{\mathcal Z'}=\gamma_{Z_{K'}}^{-1}$ on de~Rham cohomology.  By (dR)(d),
$\gamma_{Z_{K'}}=\gamma_{Z_K}\otimes K'$, and $B_\dR$ is the same ring for $K$ and $K'$.  With the first
assertion, the $K'$-linear extensions of $\beta_{\mathcal Z'}$ and of $\beta_{\mathcal Z}\otimes K'_0$
agree on $H_\cris(\mathcal Z_0/W)\otimes_WK'$.  Two $K'_0$-linear maps from $E=H_\cris(\mathcal
Z_0/W)\otimes_WK'_0$ to $H(Z_{\overline K},\Qp)\otimes B_\dR$ whose $K'$-linear extensions agree are
equal; evaluate on $E\otimes1$.  The target is a $K'$-module because $B_\dR\supset\overline K$.
\end{proof}

So, over $K'$, the class $\zeta_\cris$ of Theorem~\ref{L0022}, the maps $\iota_\cris$ of
Corollary~\ref{L0025}, the markings and their readings are the base changes of those over
$K$; the readings, being coordinates in $k_0$-bases, do not change.  Over a residue extension of degree
$r$ the $q^r$-Frobenius replaces the $q$-Frobenius, and $\Phi_M$ becomes $\Phi_M^r$.  If $G_M$ is
connected, $\varphi_M$ is semisimple and $\Phi_M$ is a $k_0$-generic point of its conjugacy class
$C(\Phi_M)$ (Theorem~\ref{L0035}(3)), then $\Phi_M^r$ is
a $k_0$-generic point of $C(\Phi_M^r)$: the map $C(\Phi_M)\to C(\Phi_M^r)$, $g\mapsto g^r$, is a
surjective $G_M$-equivariant morphism over $k_0$ of irreducible varieties, and genericity passes as in
Lemma~\ref{L0029}.

\subsection{The Kuga--Satake abelian scheme of Madapusi Pera}
\label{L0053}

\begin{lemma}\label{L0054}
Let $X$ be a K3 surface and $A'$ an abelian variety over $k_0$.  Every Hodge class in a tensor
construction on $h^2(X)\oplus h^1(A')$ is motivated.
\end{lemma}

\begin{proof}
Let $\xi$ be a polarization of $X$ and $(A,\iota)$ as in (KS) and (Mot)(ii), so that $h^2(X)(1)=
\Q\xi\oplus P$ and $\iota\colon P\to M\subset\End(h^1(A))$ is a motivated isomorphism.  The motive
$\Q(-1)$ is the direct summand of $h^2(A)$ cut out by an algebraic projector built from the class of a
polarization, so $\Q(-1)$ and $\Q(1)$ lie in $\langle h^1(A)\rangle$.  Hence $h^2(X)\oplus h^1(A')$ is
isomorphic, by a motivated isomorphism, to an object of $\langle h^1(A\times A')\rangle$, and a tensor
construction on it is isomorphic, by a motivated isomorphism $w$, to a direct summand of a tensor
construction on $h^1(A\times A')$.  The Betti realization of a motivated isomorphism is an isomorphism
of Hodge structures \cite[Prop.~2.5.1, p.~18]{And96}, so $w$ carries a Hodge class to a Hodge class on
a power of $A\times A'$, which is motivated by (Mot)(i); its image under $w^{-1}$ is then motivated.
\end{proof}

\begin{lemma}\label{L0055}
Let $p$ be odd.  Let $(X,\xi)$ be a polarized K3 surface over $k_0$, defined over a number field
$F_0\subset k_0$, such that $X_K$, $K=F_{0,v}$, has a smooth proper scheme model $\mathfrak X$ over
$\cO_K$; let $e$ be the ramification index of $K$ over $\Qp$, and assume $e\le p-2$.  There are a
$v$-unramified enlargement
$F_1$ of $F_0$, an abelian variety $A^{\mathrm{MP}}$ over $F_1$ with an abelian scheme model $\mathcal
A$ over $\cO_{F_{1,v}}$, a smooth proper model $\mathfrak X'$ of $X_{F_{1,v}}$ over $\cO_{F_{1,v}}$, an
algebraic space whose fibres are schemes, and a motivated morphism $\iota^{\mathrm{MP}}\colon
P\hookrightarrow\End(h^1(A^{\mathrm{MP}}))$ over $k_0$, defined over $F_1$, such that:
\begin{enumerate}[label=(\arabic*)]
\item the de~Rham, $\ell$-adic, $p$-adic and Betti realizations of $\iota^{\mathrm{MP}}$ are the inverses
  of Madapusi Pera's $\alpha_\dR$, $\alpha_\ell$, $\alpha_p$, $\alpha_B$ at the point $\tilde s$ of
  \textup{(3)}, followed by the inclusion of $L$ in the endomorphisms, with $P^2(1)=P$; in particular the
  Betti realization is left multiplication by vectors in the full-Clifford model;
\item $\ker(G_{A^{\mathrm{MP}}}\to G_X)$ is central in $G_{A^{\mathrm{MP}}}$;
\item the specialization $\xi'_0$ to $\mathfrak X'_0$ of the primitive root $\xi'$ of $\xi$ is big and
  nef and primitive in $\Pic(\mathfrak X'_0\otimes\Fpbar)$, and $(\mathfrak X',\xi')$ is an $\cO_{F_{1,v}}$-point $s$ of $\mathsf M_{2d}$, where $2d$ is the
  degree of $\xi'$, which lifts to $\tilde s\in\widetilde{\mathsf M}_{2d}(\cO_{F_{1,v}})$ at which the
  Kuga--Satake abelian scheme is $\mathcal A$; $\mathfrak X'$ is the base change to $\cO_{F_{1,v}}$ of a model
  obtained from $\mathfrak X\otimes\cO_{K_1}$ by a finite sequence of flops as in \cite[Prop.~4.2, p.~12]{LM18}
  for $\xi'$, where $K_1\subset F_{1,v}$ is a finite unramified extension of $K$ over which $\xi'$ is the class
  of a line bundle; if $\xi'$ specializes to a nef class on $\mathfrak X_0$,
  one may take $\mathfrak X'=\mathfrak X\otimes\cO_{F_{1,v}}$;
\item $\iota^{\mathrm{MP}}_\cris\circ\mathrm{BO}_{\mathfrak X}=\mathrm{BO}_{\mathcal A}\circ
  \iota^{\mathrm{MP}}_\dR$ and $\iota'^{\mathrm{MP}}_\cris\circ\mathrm{BO}_{\mathfrak X'}=
  \mathrm{BO}_{\mathcal A}\circ\iota^{\mathrm{MP}}_\dR$ on $P$, with $\iota^{\mathrm{MP}}_\cris$ and
  $\iota'^{\mathrm{MP}}_\cris$ linear over $W(\F_{q_1})[1/p]$ and Frobenius-equivariant, $\F_{q_1}$ the
  residue field of $F_{1,v}$.
\end{enumerate}
If $K$ is absolutely unramified, then $e=1\le p-2$, as $p$ is odd; $F_{1,v}$ is then absolutely
unramified, and $\tilde s$ is a $W(\F_{q_1})$-point.
\end{lemma}

\begin{proof}
(i) \emph{Primitive quasi-polarization.}  $\Pic(X_{k_0})$ is torsion-free, so $\xi=m\xi'$ with $\xi'$
primitive, and $\xi'$ is $\Gal(k_0/F_0)$-invariant because $\xi$ is.  Since $H^1(X,\cO_X)=0$, the Picard scheme of $X$ over $F_0$ is \'etale, so
$\Pic(X_{k_0})=\Pic(X_{\overline K})$ and $\xi'$ is primitive in $\Pic(X_{\overline K})$.  It is ample and
$\xi'^\perp=\xi^\perp$, so $P$ is unchanged.  A Galois-invariant class is a section over $F_0$ of the
relative Picard sheaf, which is what $\mathsf M_{2d}$ parametrizes ((MP)(a)), so $(X,\xi')$ is an
$F_0$-point $x$ of $\mathsf M^\circ_{2d}$.  Over $K$ the obstruction to $\xi'$ being the class of a line
bundle lies in $\operatorname{Br}(K)$, and it is split by an unramified extension (Br).  By
Lemma~\ref{L0051}(3) we may enlarge $F_0$ $v$-unramifiedly so that $\xi'$ is a line bundle over
$K$.

(ii) \emph{Integral point.}  Apply (LM) to $(X_K,\xi')$ and $\mathfrak X$: after finitely many flops, as in
\cite[Prop.~4.2]{LM18}, there is a smooth proper model $\mathfrak X'$ over $\cO_K$, with scheme fibres, on which $\xi'$
specializes to a big and nef class; if the specialization of $\xi'$ to $\mathfrak X_0$ is already nef,
no flop is needed and $\mathfrak X'=\mathfrak X$.  Let $\cL$ be a line bundle on $\mathfrak X'$ with
generic fibre $\xi'$, so that $\xi'_0$ is the class of $\cL|_{\mathfrak X'_0}$.  We show that $\xi'_0$ is
primitive in $\Pic(\mathfrak X'_0\otimes\Fpbar)$; this is the only place where $e\le p-2$ is used.
Suppose that $\xi'_0=r\eta$ there, with $r$ a prime.

First let $r=\ell\ne p$.  The specialization isomorphism $H^2(X_{\overline K},\Z_\ell(1))\cong
H^2(\mathfrak X'_0\otimes\Fpbar,\Z_\ell(1))$ of smooth and proper base change for algebraic spaces
(\cite[Tag~0DG2]{Stacks}; \cite[Thm.~0.1.1, Cor.~0.1.5]{LZ14}) is defined through the cohomology of $\mathfrak X'$ over the strict
henselization of $\cO_K$, so it matches $c_1(\xi')$ with $c_1(\xi'_0)$, the two restrictions of
$c_1(\cL)$.  So $c_1(\xi')\in\ell H^2(X_{\overline K},\Z_\ell(1))$.  By the Kummer sequence,
$\Pic(X_{\overline K})\otimes\Z_\ell\to H^2(X_{\overline K},\Z_\ell(1))$ is injective, with cokernel
contained in the Tate module $T_\ell\operatorname{Br}(X_{\overline K})$, which is torsion-free; and
$\Pic(X_{\overline K})$ is free of finite rank.  Hence $\xi'\in\ell\Pic(X_{\overline K})$, which
contradicts (i).

Now let $r=p$.  After replacing $K$ by a finite unramified extension and $\mathfrak X'$ by its base
change, which changes neither $e$, nor $\mathfrak X'_0\otimes\Fpbar$, nor $\overline K$, we may assume
that $\eta$ is the class of a line bundle on $\mathfrak X'_0$ and that $\xi'_0=p\eta$ in
$\Pic(\mathfrak X'_0)$, the map $\Pic(\mathfrak X'_0)\to\Pic(\mathfrak X'_0\otimes\Fpbar)$ being injective.
Let $\widehat{\mathfrak X}'$ be the formal completion of $\mathfrak X'$ along $\mathfrak X'_0$, a smooth
proper formal scheme over $\cO_K$ \cite[\S11.2]{IIK21}, and $\widehat\cL$ the completion of $\cL$.  Since
$H^1$ and $H^3$ of the structure sheaf vanish on the K3 surface $\mathfrak X'_0$, cohomology and base
change show that $H^2(\widehat{\mathfrak X}',\cO)$ is free of rank one over $\cO_K$, so the integer $t$
of \cite[Thm.~(3.8), p.~179]{BO83} is $0$.  As $p$ is odd and $1\le e\le p-2$, the number
$\log_p(e/(p-1))$ lies in $(-1,0)$, so the integer $l$ there is $0$ as well; the divided powers on the
maximal ideal of $\cO_K$ are then $\pi$-adically nilpotent \cite[Lemma~(3.9), p.~179]{BO83}.  With
$l=t=0$, \cite[Thm.~(3.8)]{BO83} says that $\eta$ lifts to a line bundle on $\widehat{\mathfrak X}'$ if
and only if its crystalline Chern class corresponds, under the isomorphism of \cite{BO83} for
$\widehat{\mathfrak X}'$ (which is $\mathrm{BO}_{\mathfrak X'}$, (Sp)), to an element of
$F^1H^2_\dR(\widehat{\mathfrak X}'/\cO_K)\otimes K$.  By \cite[Cor.~(3.7), pp.~178--179]{BO83}, the
crystalline Chern class of $\xi'_0$ corresponds to the de~Rham Chern class of $\widehat\cL$, which lies in
$F^1H^2_\dR(\widehat{\mathfrak X}'/\cO_K)$.  As $c_{1,\cris}(\xi'_0)=p\,c_{1,\cris}(\eta)$, the class
$c_{1,\cris}(\eta)$ corresponds to $p^{-1}c_{1,\dR}(\widehat\cL)\in
F^1H^2_\dR(\widehat{\mathfrak X}'/\cO_K)\otimes K$, so $\eta$ lifts to a line bundle $\widehat\eta$ on
$\widehat{\mathfrak X}'$.  By Grothendieck's existence theorem for proper algebraic spaces
\cite[Tag~08BE]{Stacks}, $\widehat\eta$ is the completion of a coherent sheaf $\tilde\eta$ on $\mathfrak
X'$.  The locus where $\tilde\eta$ is invertible is open and contains $\mathfrak X'_0$; its complement is
closed in the proper $\cO_K$-space $\mathfrak X'$, so it would meet $\mathfrak X'_0$ if it were not empty.
Hence $\tilde\eta$ is a line bundle, with restriction $\eta$ to $\mathfrak X'_0$.  Since
$H^1(\mathfrak X'_0,\cO)=0$, restriction to $\mathfrak X'_0$ is injective on the Picard groups of the
infinitesimal neighbourhoods of $\mathfrak X'_0$ in $\mathfrak X'$, and, the units of $H^0(\cO)$ lifting
from each neighbourhood to the next, on $\Pic(\widehat{\mathfrak X}')$; and $\Pic(\mathfrak
X')\to\Pic(\widehat{\mathfrak X}')$ is injective by the same theorem.  The line bundles $\cL$ and
$\tilde\eta^{\otimes p}$ have the same restriction $\xi'_0$ to $\mathfrak X'_0$, so they are isomorphic,
and $\xi'=p\,[\tilde\eta_K]$ in $\Pic(X_K)\subset\Pic(X_{\overline K})$, $K$ denoting the enlarged field, which
contradicts (i).

So $\xi'_0$ is primitive in $\Pic(\mathfrak X'_0\otimes\Fpbar)$.  When $\mathfrak X'$ is a scheme this is
also a consequence of \cite[Thm.~1.4 = Thm.~3.6, pp.~1028, 1033]{EJ11}: for a proper smooth scheme over a
discrete valuation ring with perfect residue field and $e<p-1$, the cokernel of the specialization map
$\Pic(X_{\overline K})\to\Pic(\mathfrak X'_0\otimes\Fpbar)$ is torsion-free, and the specialization map is
injective by the argument of the case $r=\ell$.  As $\cL$ is ample on $X_K$, big and nef on $\mathfrak
X'_0$, and primitive on both geometric fibres, $(\mathfrak X',\xi')$ is an $\cO_K$-point
$s\colon\Spec\cO_K\to\mathsf M_{2d}$ extending $x$ ((MP)(a)).
Let $Y\to\mathsf M_{2d}$ be the composite finite \'etale cover $\widetilde{\mathsf M}_{2d}
\times_{\mathcal S}\widetilde{\mathcal S}\to\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ ((MP)(a)).  The
pull-back of a finite \'etale cover to the henselian $\Spec\cO_K$ is a disjoint union of spectra of
rings of integers of unramified extensions of $K$, so there is a finite unramified extension $K_2$ of
$K$ with an $\cO_{K_2}$-point of $Y$ over $s$, at which the pull-back of the Kuga--Satake abelian scheme
is an abelian scheme $\mathcal A_{K_2}$ over $\cO_{K_2}$.

(iii) \emph{Globalization.}  The fibre $T$ of $Y$ over the $F_0$-point $x$ is a finite \'etale
$F_0$-scheme.  The $\cO_{K_2}$-point of (ii), restricted to $\Spec K_2$, lies over $x$, so it is a
$K_2$-point of $T$: a closed point $t$ of $T$ with an $F_0$-embedding $\kappa(t)\hookrightarrow
K_2\subset\Cp$.  The image of $\kappa(t)$ is algebraic over $\Q$, so the embedding factors uniquely
through $k_0$, compatibly with $k_0\subset\Cp$; let $F_1\subset k_0$ be the image.  Its closure in $\Cp$
lies in $K_2$, which is unramified over $K$, so $F_1$ is a $v$-unramified enlargement of $F_0$.  Let
$A^{\mathrm{MP}}$ be the pull-back of the Kuga--Satake abelian scheme along $t$, an abelian variety
over $F_1$.  The pull-back of $Y$ along $s\otimes\cO_{F_{1,v}}$ is finite \'etale over the normal
henselian ring $\cO_{F_{1,v}}$, hence normal, and $t$ gives a section over its generic point; the
closure of that section is a component of degree one, so the section extends uniquely.  This gives
$\tilde s\in\widetilde{\mathsf M}_{2d}(\cO_{F_{1,v}})$ and an abelian scheme $\mathcal A$ over
$\cO_{F_{1,v}}$ with generic fibre $A^{\mathrm{MP}}_{F_{1,v}}$; so $A^{\mathrm{MP}}$ has good reduction
over $F_{1,v}$.  (Equivalently, $A^{\mathrm{MP}}_{K_2}$ has the good model $\mathcal A_{K_2}$, and
inertia does not change under the unramified extension $K_2/F_{1,v}$ (ST).)  Put $\mathfrak X'$ for the
base change to $\cO_{F_{1,v}}$ of the model of (ii), which is obtained by flops from $\mathfrak X\otimes\cO_{K_1}$,
$K_1\subset F_{1,v}$ being the completion of the field of (i).  This is item (3).

(iv) \emph{Motivated.}  By (MP)(b), $\alpha$ is absolutely Hodge, so the inverse of $\alpha_B$,
followed by the inclusion of $L_B$, is a Hodge class in $P_B^\vee\otimes\End(H^1_B(A^{\mathrm{MP}}))$,
a tensor construction on $h^2(X)\oplus h^1(A^{\mathrm{MP}})$ (with $P$ cut out of $h^2(X)(1)$ by the
algebraic projector orthogonal to $\xi$).  By Lemma~\ref{L0054} it is the Betti realization
of a motivated morphism $\iota^{\mathrm{MP}}$.  The realizations of a motivated cycle form an absolute
Hodge cycle with the same Betti component ((Mot)(iii); \cite[Prop.~2.5.1, p.~18]{And96}), and an
absolute Hodge cycle is determined by its Betti component, its other components being the images of
that component under the comparison isomorphisms for the fixed embedding $k_0\subset\C$.  So the
de~Rham, $\ell$-adic and $p$-adic realizations of $\iota^{\mathrm{MP}}$ are those of $\alpha^{-1}$.
Since $\alpha_\ell$ is defined over $\widetilde{\mathsf M}_{2d,\Q}$ ((MP)(b)) and $t$ is an $F_1$-point,
$\iota^{\mathrm{MP}}_\ell$ is $\Gal(k_0/F_1)$-equivariant; the $\ell$-adic realization being injective
on motivated cycles, $\iota^{\mathrm{MP}}$ is fixed by $\Gal(k_0/F_1)$, hence defined over $F_1$ (Scolie,
as in Lemma~\ref{L0051}(1)).  This is item (1).

(v) \emph{Central kernel.}  In the full-Clifford model the first homology of $A^{\mathrm{MP}}$ is the
Clifford algebra $C(P_B)$, on which $C(P_B)$ acts on the right by endomorphisms of $A^{\mathrm{MP}}$,
and $\iota^{\mathrm{MP}}_B$ is left multiplication by vectors \cite[Thm.~4.17(2), (3), p.~22]{MP15},
\cite[Cor.~6.4.4, p.~228]{And96MA}.  The vectors generate $C(P_B)$, so the left multiplications by
vectors generate the commutant of the right action.  The group $G_{A^{\mathrm{MP}}}$ commutes with the
endomorphisms of $A^{\mathrm{MP}}$, hence lies in that commutant; the argument of the proof of
Theorem~\ref{L0044}(a) (\emph{the kernel is central}) then applies (the action on $H^1$ is the
transpose; $\End(H^1)=\End(H_1)^{\mathrm{op}}$, which does not affect commutants).  This is item (2).

(vi) Item (4) is Corollary~\ref{L0025} over $F_{1,v}$, of ramification index $e$, applied
to $X$ and $A^{\mathrm{MP}}\times A^{\mathrm{MP}}$ as in the proof of Theorem~\ref{L0044}(a), for the
models $\mathfrak X$ (base-changed to $\cO_{F_{1,v}}$) and $\mathfrak X'$, with
Lemma~\ref{L0048} for $\mathfrak X'$; $\iota^{\mathrm{MP}}$ is defined over $F_1$ by (iv),
and its data may lie over a larger field (the paragraph after Lemma~\ref{L0051}).  If $e=1$,
every field in (i)--(iii) is unramified over $\Qp$, and $\tilde s$ is a $W(\F_{q_1})$-point.
\end{proof}

The bound $e\le p-2$ enters only through \cite[Lemma~(3.9), Thm.~(3.8)]{BO83}, which give $l=0$, in step (ii) of
the proof of
Lemma~\ref{L0055}; for scheme models, that step also follows from the torsion-freeness of the
cokernel of the specialization map for $e<p-1$ \cite[Thm.~1.4]{EJ11}.  This torsion-freeness does not
extend to all $e$: for some $e\ge p-1$, the cokernel of the specialization map on N\'eron--Severi groups
can have $p$-torsion, for the square of a suitable elliptic curve \cite[Ex.~3.12]{MP12},
\cite[Rem.~3.8]{EJ11}.

\begin{corollary}\label{L0056}
Lemma~\textup{\ref{L0055}} holds without the hypothesis $e\le p-2$ when $p^2$ does not divide $d$, where
$2d$ is the degree of the primitive root $\xi'$ of $\xi$.
\end{corollary}

\begin{proof}
The hypothesis is used only in the case $r=p$ of step (ii) of the proof.  There $\xi'_0=p\eta$, so
$p^2\eta^2=(\xi'_0)^2=\xi'^2=2d$, intersection numbers being Euler characteristics, which are constant in the flat
proper family $\mathfrak X'$ \cite[Tags~0CTM, 0D1Z]{Stacks}; $p$ being odd, $p^2\mid d$.
\end{proof}

\subsection{Crystalline cycle classes and change of model}
\label{L0057}

\begin{lemma}\label{L0058}
Let $k$ be a perfect field of characteristic $p$ and $Y$ a smooth projective variety over $k$, of
dimension $N$, with the classes of \textup{(G)}.
\begin{enumerate}[label=(\roman*)]
\item Let $k$ be algebraically closed, $Y$ connected, and $\mathrm{tr}=f_*\colon
  H^{2N}_\cris(Y)\to W(k)[1/p]$ the Gysin map of $f\colon Y\to\Spec k$.  For cycles $Z$, $Z'$ of
  complementary dimension, $\mathrm{tr}(\mathrm{cl}(Z)\cup\mathrm{cl}(Z'))=\deg(Z\cdot Z')$.  So the
  crystalline pairing of two algebraic classes is their intersection number.
\item For a morphism $g\colon Y\to Y'$ of smooth projective $k$-varieties with graph $\Gamma_g$,
  $\mathrm{cl}(\Gamma_g)=(\mathrm{id},g)_*1$ and $\mathrm{pr}_{1*}(\mathrm{cl}(\Gamma_g)\cup
  \mathrm{pr}_2^*y)=g^*y$.  If $k=\F_q$ and $g$ is the $q$-Frobenius endomorphism of $Y$, then
  $g^*=\varphi^f$ on $H_\cris(Y)$.
\item Let $k=\F_q$, $r\ge1$, $g$ the $q^r$-Frobenius endomorphism of $Y\otimes\F_{q^r}$, and $Z$ a cycle
  on $Y\otimes\F_{q^r}$ defined over $\F_{q^r}$.  Then $\varphi^{fr}\mathrm{cl}(Z)=g^*\mathrm{cl}(Z)=
  q^{r\operatorname{codim}Z}\mathrm{cl}(Z)$; so $\mathrm{cl}(Z)$ is fixed by $q^{-r j}\varphi^{fr}$ on
  $H^{2j}_\cris(j)$, $j=\operatorname{codim}Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a $0$-cycle $Z$, $f_*Z=\deg(Z)[\Spec k]$, so $\mathrm{tr}(\mathrm{cl}(Z))=\deg Z$ by (G)(3).  For
$Z$, $Z'$ of complementary dimension choose, by (Mo), a cycle $Z''$ rationally equivalent to $Z'$ and
meeting $Z$ properly.  By (G)(5) and (G)(4), $\mathrm{tr}(\mathrm{cl}(Z)\cup\mathrm{cl}(Z'))=
\mathrm{tr}(\mathrm{cl}(Z)\cup\mathrm{cl}(Z''))=\mathrm{tr}(\mathrm{cl}(Z\cdot Z''))=\deg(Z\cdot Z'')$,
which is $\deg(Z\cdot Z')$.

(ii) $\Gamma_g$ is the image of the closed immersion $(\mathrm{id},g)$, so
$\mathrm{cl}(\Gamma_g)=(\mathrm{id},g)_*\mathrm{cl}(Y)=(\mathrm{id},g)_*1$ by (G)(3).  By the projection
formula and transitivity (G)(3), $\mathrm{pr}_{1*}((\mathrm{id},g)_*1\cup\mathrm{pr}_2^*y)=
\mathrm{pr}_{1*}(\mathrm{id},g)_*((\mathrm{id},g)^*\mathrm{pr}_2^*y)=g^*y$.  Over $\F_q$ the
$q$-Frobenius endomorphism of $Y$ is the $f$-th power of its absolute Frobenius, which induces
$\varphi$ on crystalline cohomology; so $g^*=\varphi^f$.

(iii) We may take $Z$ integral, of dimension $e'$.  The morphism $g$ is finite and flat of degree
$q^{rN}$, it is a homeomorphism, and it restricts to the $q^r$-Frobenius of $Z$, which maps $Z$ onto
itself with degree $q^{re'}$: on function fields it is $\kappa(Z)^{q^r}\subset\kappa(Z)$, and
$[\kappa(Z):\kappa(Z)^p]=p^{e'}$ since $\kappa(Z)$ is separably generated of transcendence degree $e'$
over the perfect field $\F_{q^r}$; so $g_*[Z]=q^{re'}[Z]$, and
$g_*\mathrm{cl}(Z)=q^{re'}\mathrm{cl}(Z)$ by (G)(3).  The graph $\Gamma_g$ meets $Y\times Z$ properly, in $g^{-1}(Z)$, which as a set is $Z$.  By
(ii), (G)(4) and (G)(3), $g^*\mathrm{cl}(Z)=\mathrm{pr}_{1*}(\mathrm{cl}(\Gamma_g)\cup\mathrm{cl}(Y\times
Z))=\mathrm{cl}(\mathrm{pr}_{1*}(\Gamma_g\cdot(Y\times Z)))$, and the cycle
$\mathrm{pr}_{1*}(\Gamma_g\cdot(Y\times Z))$ has dimension $e'$ and support in $Z$, so it is $c[Z]$
with $c\in\Z$.  The projection formula gives $g_*g^*y=g_*(1)\cup y=q^{rN}y$, since $g_*1=
\mathrm{cl}(g_*[Y])=q^{rN}$.  So $c\,q^{re'}\mathrm{cl}(Z)=q^{rN}\mathrm{cl}(Z)$, and
$g^*\mathrm{cl}(Z)=q^{r(N-e')}\mathrm{cl}(Z)$ (if $\mathrm{cl}(Z)=0$ there is nothing to prove).  By
(ii), $g^*=\varphi^{fr}$.
\end{proof}

\begin{lemma}\label{L0059}
Let $\mathfrak Y_1$, $\mathfrak Y_2$ be smooth proper models over $W=W(\F_q)$, each a scheme or as in
\textup{(Sp)}, with the same generic fibre, a K3 surface $X_K$ over $K=W[1/p]$, and put
\[
  \tau=\mathrm{BO}_{\mathfrak Y_2}\circ\mathrm{BO}_{\mathfrak Y_1}^{-1}\colon
  H^\bullet_\cris(\mathfrak Y_{1,0}/W)[1/p]\longrightarrow H^\bullet_\cris(\mathfrak Y_{2,0}/W)[1/p].
\]
\begin{enumerate}[label=(\arabic*)]
\item $\tau=\beta_{\mathfrak Y_2}^{-1}\circ\beta_{\mathfrak Y_1}$, and $\tau$ is the crystalline action
  $[\Gamma_0]_*=\mathrm{pr}_{2*}(\mathrm{pr}_1^*(\cdot)\cup\mathrm{cl}[\Gamma_0])$ of the special fibre
  of the closure $\Gamma$ of the diagonal of $X_K$ in $\mathfrak Y_1\times_W\mathfrak Y_2$, a cycle on
  $\mathfrak Y_{1,0}\times\mathfrak Y_{2,0}$.
\item $\tau$ is Frobenius-equivariant and preserves the cup-product pairings; for a line bundle $\cL$
  on $X_K$, $\tau$ carries the first Chern class of the specialization of $\cL$ to $\mathfrak Y_{1,0}$
  to that of its specialization to $\mathfrak Y_{2,0}$.  So, for a polarization $\xi$, $\tau$ carries
  $P_\cris(\mathfrak Y_1)$ onto $P_\cris(\mathfrak Y_2)$, the orthogonals of the classes of the
  specializations of $\xi$ in $H^2_\cris(1)[1/p]$.
\item For every $r\ge1$, $\tau$, extended to the base changes to $W(\F_{q^r})$, maps the first Chern
  classes of the line bundles on $\mathfrak Y_{1,0}\otimes\F_{q^r}$ onto those of the line bundles on
  $\mathfrak Y_{2,0}\otimes\F_{q^r}$.
\item For every $n\ge1$, $\tau^{\otimes n}=\mathrm{BO}_{\mathfrak Y_2^n}\circ\mathrm{BO}_{\mathfrak
  Y_1^n}^{-1}$, through the K\"unneth formula, and it maps the classes of algebraic cycles with rational
  coefficients on $(\mathfrak Y_{1,0}\otimes\Fpbar)^n$ onto those on $(\mathfrak Y_{2,0}\otimes\Fpbar)^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Both models have the generic fibre $X_K$, so by (cris)(c), with (Sp), $(\beta_{\mathfrak Y_i}\otimes1)\circ
\mathrm{BO}_{\mathfrak Y_i}$ is the map induced by $\gamma_{X_K}^{-1}$ for $i=1,2$; as $K=K_0$, this gives
$\tau=\beta_{\mathfrak Y_2}^{-1}\beta_{\mathfrak Y_1}$, both maps landing in $D_\cris(H^\bullet(X_{\overline
K},\Qp))$.  Suppose first that $\mathfrak Y_1$ and $\mathfrak Y_2$ are schemes.  The fibre product $\mathcal Y=\mathfrak Y_1\times_W\mathfrak Y_2$ is a smooth proper scheme
over $W$, hence regular, separated and noetherian, with fibres $X_K\times X_K$ and $\mathfrak
Y_{1,0}\times\mathfrak Y_{2,0}$; the latter is projective, a product of smooth proper surfaces over a
field.  Let $\Gamma\subset\mathcal Y$ be the schematic closure of the diagonal $\Delta\subset X_K\times
X_K$.  It is integral and flat over $W$, with generic fibre $\Delta$, and its special fibre, the
principal divisor $V(p)$ of the integral $3$-dimensional scheme $\Gamma$, has pure dimension $2$; let
$[\Gamma_0]$ be its cycle.  The scheme $\mathcal Y$ is smooth and proper over $W$,
hence quasi-compact, separated and regular \cite[Tag~036D]{Stacks}; so it has the resolution property
\cite[Tag~0F8A]{Stacks}.  The sheaf $\cO_\Gamma$ is a perfect object \cite[Tag~0FDC]{Stacks}, so there is
a bounded complex $\mathcal E^\bullet$ of vector bundles on $\mathcal Y$ with a quasi-isomorphism
$\mathcal E^\bullet\to\cO_\Gamma$ \cite[Tag~0F8E]{Stacks}.  Hence the class of $\Gamma$ is a $\Q$-linear combination of Chern classes of vector bundles on $\mathcal Y$, as in
the proof of \cite[Cor.~11.3]{IIK21}, and $\beta_{\mathcal Y}$ carries its crystalline class to the \'etale class
$\mathrm{tw}_2\,\mathrm{cl}_p(\Delta)$ \cite[Cor.~11.6]{IIK21}, where this compatibility is attributed,
for models that are schemes, to \cite{BO83} and to \cite[App.~B]{GM87}.  Since the terms of $\mathcal E^\bullet$ are locally free and $p$ is a nonzerodivisor on $\cO_\Gamma$
($\Gamma$ being flat over $W$), so that $\mathrm{Tor}_i^{\cO_{\mathcal Y}}(\cO_\Gamma,\cO_{\mathcal Y_0})=0$
for $i>0$, the restriction of $\mathcal E^\bullet$ to $\mathfrak Y_{1,0}\times\mathfrak Y_{2,0}$ is quasi-isomorphic to $\cO_{\Gamma_0}$, so the crystalline class is the Chern-class class of $\cO_{\Gamma_0}$.
This is the class $\mathrm{cl}[\Gamma_0]$ of (G): for an integral closed subscheme $Z$ of codimension
$2$ of a smooth quasi-projective variety, $c_2(\cO_Z)=-\mathrm{cl}(Z)$ \cite[IV, Prop.~3.1.1,
p.~84]{Gro85}, the logarithmic Chern classes mapping to those of Berthelot and Illusie \cite[III,
\S2.1, pp.~65--66]{Gro85}; 
and the class of $\cO_{\Gamma_0}$ in $K_0$ is $\sum_Cm_C[\cO_C]$ modulo a $\Z$-combination of classes $[\mathcal G]$ of
coherent sheaves each supported on an integral closed subscheme of codimension at least $3$.  For a coherent sheaf
$\mathcal G$ supported on an integral closed subscheme $V$ of codimension $r$ of $\mathcal Y_0=\mathfrak Y_{1,0}\times
\mathfrak Y_{2,0}$, $c_i(\mathcal G)$ is the image, on forgetting supports, of its Chern class with supports in
$H^i_V(\mathcal Y_0,W_n\Omega^i_{\mathcal Y_0,\log})$ \cite[III, Appendix, \S2.5, pp.~69--70]{Gro85} (by construction, the
class with supports is the composite of the canonical map $K^V_0(\mathcal Y_0)\to H^0_V(\mathcal Y_0,\Z_\infty
B_\bullet\mathrm{GL})$, of $H_V(C_i)$ and of the isomorphism (2.5.1), each compatible with the maps forgetting supports; with
support $\mathcal Y_0$ these are the classes of \S2.4, by the Remark after Prop.~2.5.3), and this group is
$0$ for $i<r$ \cite[II, Prop.~4.1.1, p.~50]{Gro85}; so $c_i(\mathcal G)=0$ for $i<r$, at every level $n$ and hence in
crystalline cohomology \cite[III, \S2.1, pp.~65--66]{Gro85}.  Thus $c_1(\cO_C)=0$ for each component $C$, and $c_1$, $c_2$
of the remainder vanish by the Whitney formula; so $c_2(\cO_{\Gamma_0})=\sum_Cm_Cc_2(\cO_C)=-\sum_Cm_C\,\mathrm{cl}(C)=
-\mathrm{cl}[\Gamma_0]$.  By (cris)(a), (b) for the
projections $\mathrm{pr}_i\colon\mathcal Y\to\mathfrak Y_i$, for $x\in H_\cris(\mathfrak Y_{1,0}/W)[1/p]$,
\[
  \beta_{\mathfrak Y_2}\bigl(\mathrm{pr}_{2*}(\mathrm{pr}_1^*x\cup\mathrm{cl}[\Gamma_0])\bigr)=
  \mathrm{pr}_{2*}\bigl(\mathrm{pr}_1^*\beta_{\mathfrak Y_1}(x)\cup\mathrm{tw}_2\,\mathrm{cl}_p(\Delta)\bigr)
  =\beta_{\mathfrak Y_1}(x),
\]
the last because the diagonal acts as the identity in \'etale cohomology (W).  So
$\tau=[\Gamma_0]_*$.  Here $\mathrm{pr}_{2*}$ is the push-forward of (cris)(a); it is the Gysin map of
(G)(3), since both are the transposes of pull-back for the Poincar\'e pairings and both traces take the
value $1$ on the class of a point ((G)(3); (cris)(b) and (W)).

In general, $\mathcal Y=\mathfrak Y_1\times_W\mathfrak Y_2$ is a smooth proper algebraic space over $W$ with fibres
$X_K\times X_K$ and $\mathfrak Y_{1,0}\times\mathfrak Y_{2,0}$, both schemes.  The schematic closure $\Gamma\subset\mathcal Y$ of
the diagonal is integral and flat over $W$, and its special fibre is a closed subscheme of $\mathfrak Y_{1,0}\times\mathfrak
Y_{2,0}$ of pure dimension $2$, as one sees as above on an \'etale chart of $\mathcal Y$ by a scheme; let $[\Gamma_0]$ be its
cycle.  The identity of $X_K$ is a birational map $f\colon\mathfrak Y_2\dashrightarrow\mathfrak Y_1$ between smooth models of K3
surfaces in the sense of \cite[Def.~2.1, p.~9; \S8.1, p.~41]{CLL19}, whose graph is the closure ${}^t\Gamma$ of the diagonal in
$\mathfrak Y_2\times_W\mathfrak Y_1$, the transpose of $\Gamma$.  For every $n$ let $\Gamma^*_{f,0}$ be the map
$\alpha\mapsto p_{1*}([{}^t\Gamma_0]\cup p_2^*\alpha)$ from $H^n_\cris(\mathfrak Y_{1,0}/W)[1/p]$ to
$H^n_\cris(\mathfrak Y_{2,0}/W)[1/p]$, $p_1$, $p_2$ the projections of $\mathfrak Y_{2,0}\times\mathfrak Y_{1,0}$,
$[{}^t\Gamma_0]$ being the crystalline class of the cycle, which is its class in the sense of (G) by (G)(6), the class of
the special fibre being taken in rigid cohomology in the proof of \cite[Lemma~8.1, p.~43]{CLL19}.  In the proof of
\cite[Lemma~8.1, p.~43]{CLL19} it is shown that the Berthelot--Ogus isomorphisms \cite[Thm.~2.4]{BO83} of the formal
completions of the two models, which are the isomorphisms $\mathrm{BO}$ of (Sp), carry $\Gamma^*_{f,0}\otimes1$ to
$f_K^*$: the statement involves no $p$-adic comparison isomorphism, and it is reduced there, by the compatibility of
$\mathrm{BO}$ with cup products and Poincar\'e duality, to the identification of the class of the special fibre of a
closed integral subspace flat over $\cO_K$ with the class of its generic fibre.  Here $f_K=\mathrm{id}$, so
$\Gamma^*_{f,0}\circ\mathrm{BO}_{\mathfrak Y_1}=\mathrm{BO}_{\mathfrak Y_2}$, that is, $\Gamma^*_{f,0}=\tau$ ($K=K_0$).  Interchanging the two factors carries ${}^t\Gamma_0$ to
$\Gamma_0$, and the class of $\Gamma_0$ has even degree, so the map is $[\Gamma_0]_*$.  Hence $\tau=[\Gamma_0]_*$.

(2) $\beta_{\mathfrak Y_1}$ and $\beta_{\mathfrak Y_2}$ are Frobenius-equivariant and compatible with
cup products and traces ((cris)(b); (Sp)), hence so is $\tau=\beta_{\mathfrak Y_2}^{-1}\beta_{\mathfrak Y_1}$.
The line bundle $\cL$ extends to line bundles $\cL_i$ on the regular integral models $\mathfrak Y_i$:
take the closure of a divisor of $\cL$; on a regular scheme Weil divisors are Cartier
\cite[Tags~0AG0, 0BE9]{Stacks}; if $\mathfrak Y_i$ is an algebraic space, the pull-back of the closure to an \'etale
chart $U\to\mathfrak Y_i$ by a scheme is the closure of the pull-back of the divisor, the formation of schematic closures
commuting with flat base change \cite[Tag~089E]{Stacks}, so it is Cartier on the regular scheme $U$, and being an effective Cartier divisor is
\'etale-local.  By
(cris)(b), with (Sp), both $c_{1,\cris}(\cL_{i,0})$ are the preimages of $\mathrm{tw}_1c_{1,p}(\cL)$ under
$\beta_{\mathfrak Y_i}$; so $\tau(c_1\cL_{1,0})=c_1\cL_{2,0}$.  The last assertion follows, $\tau$ being
an isometry.

(3) By Lemma~\ref{L0052} and (Fl), $\tau$ commutes with the base change to $W(\F_{q^r})$, and
$\Gamma$ base-changes to the closure of the diagonal over $W(\F_{q^r})$; we write $\mathfrak Y_{i,0}$ for
$\mathfrak Y_{i,0}\otimes\F_{q^r}$.  Let $\cL$ be a line bundle on $\mathfrak Y_{1,0}$.  Write
$\cL\cong\cO(D)$ with $D=H_1-H_2$, $H_1$, $H_2$ members of very ample linear systems that contain none
of the finitely many points and curves $\mathrm{pr}_1(C)$, $C$ a component of $\Gamma_0$ with
$\dim\mathrm{pr}_1(C)\le1$; such members exist after enlarging $r$, which changes nothing by
Lemma~\ref{L0052}, because a finite union of proper linear subspaces of a projective space over
$\F_{q^r}$ is not the whole space for $r$ large.  Then $D\times\mathfrak Y_{2,0}$ meets every component of
$\Gamma_0$ properly.  By (G)(2), $c_1(\cL)=\mathrm{cl}(D)$; by (G)(4),
$\mathrm{pr}_1^*\mathrm{cl}(D)=\mathrm{cl}(D\times\mathfrak Y_{2,0})$ and
$\mathrm{pr}_1^*\mathrm{cl}(D)\cup\mathrm{cl}[\Gamma_0]=\mathrm{cl}((D\times\mathfrak
Y_{2,0})\cdot[\Gamma_0])$; by (G)(3), $\tau(c_1\cL)=\mathrm{cl}(D')$ with
$D'=\mathrm{pr}_{2*}((D\times\mathfrak Y_{2,0})\cdot[\Gamma_0])$, a divisor on $\mathfrak Y_{2,0}$; and
$\mathrm{cl}(D')=c_1(\cO(D'))$ by (G)(2).  So $\tau$ maps the first Chern classes of line bundles into
those of line bundles.  The closure of the diagonal in $\mathfrak Y_2\times_W\mathfrak Y_1$ gives
$\tau^{-1}$ in the same way, so the map is onto.

(4) The products $\mathfrak Y_i^n$ are smooth proper models over $W$ with generic fibre $X_K^n$, schemes or as in
(Sp), and $\mathrm{BO}$ is compatible with the K\"unneth formula ((cris)(b), (c) and (dR)(b); (Sp)), so $\tau^{\otimes
n}=\mathrm{BO}_{\mathfrak Y_2^n}\mathrm{BO}_{\mathfrak Y_1^n}^{-1}$.  When $\mathfrak Y_1$, $\mathfrak Y_2$ are schemes, this is by
(1) the action of the special fibre $\Gamma^{(n)}_0$ of the closure of the diagonal of $X_K^n$.  In general, let
$\Gamma^{(n)}_0$ be the $n$-fold exterior product of $\Gamma_0$, a cycle on $(\mathfrak Y_{1,0}\times\mathfrak Y_{2,0})^n$, read
on $\mathfrak Y_{1,0}^n\times\mathfrak Y_{2,0}^n$ by reordering the factors; then $[\Gamma^{(n)}_0]_*=[\Gamma_0]_*^{\otimes n}$,
which is $\tau^{\otimes n}$ by (1).  Indeed, by (G)(4) the class of $\Gamma^{(n)}_0$ is the cup product of the pull-backs of
$\mathrm{cl}[\Gamma_0]$ along the projections to the factors $\mathfrak Y_{1,0}\times\mathfrak Y_{2,0}$; all the cohomology
involved is in even degrees, a K3 surface having $H^1=H^3=0$, so for $x=x_1\otimes\dots\otimes x_n$ in the K\"unneth
decomposition ((cris)(b)), $\mathrm{pr}_1^*x\cup\mathrm{cl}[\Gamma^{(n)}_0]$ is the exterior product of the
$\mathrm{pr}_1^*x_i\cup\mathrm{cl}[\Gamma_0]$; and $\mathrm{pr}_{2*}$ carries an exterior product to the exterior product of the
images, being the transpose of $\mathrm{pr}_2^*$ for the Poincar\'e pairings, which on a product are the products of those of
the factors, the class of a point of a product being the exterior product of classes of points ((G)(4)), each of trace $1$
((G)(3)).  Let $Z$ be an algebraic cycle on
$(\mathfrak Y_{1,0}\otimes\Fpbar)^n$; it is defined over some $\F_{q^r}$.  By (Mo), applied over $\Fpbar$
on $(\mathfrak Y_{1,0}\times\mathfrak Y_{2,0})^n\otimes\Fpbar$, the cycle $\mathrm{pr}_1^*Z$ is
rationally equivalent to a cycle $Z'$ meeting each component of $\Gamma^{(n)}_0$ properly, and $Z'$ is
defined over some $\F_{q^{r'}}$.  The classes of $\mathrm{pr}_1^*Z$ and $Z'$ agree over $\Fpbar$ by
(G)(5), hence over $\F_{q^{r'}}$, the base-change map of (Fl) to $W(\Fpbar)$ being injective.  By (G)(4)
and (G)(3), $\tau^{\otimes n}\mathrm{cl}(Z)=\mathrm{pr}_{2*}(\mathrm{cl}(Z')\cup\mathrm{cl}[\Gamma^{(n)}_0])
=\mathrm{cl}(\mathrm{pr}_{2*}(Z'\cdot\Gamma^{(n)}_0))$, the class of an algebraic cycle.  The transpose
argument gives the converse.
\end{proof}

\subsection{Divisor classes and cycles on powers of the reduction}
\label{L0060}

\emph{Setting.}  In this subsection $p$ is odd, and $(X,\xi)$ is a polarized K3 surface over $k_0$ with
good reduction over an absolutely unramified base (Definition~\ref{L0050}), defined over $F_0$,
with model $\mathfrak X$ over $W(\F_q)$.  Let $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\mathfrak X'$,
$\iota^{\mathrm{MP}}$ and $\tilde s$ be as in Lemma~\ref{L0055}, and $\xi'$ the primitive root of
$\xi$.  We rename $F_1$ as $F$ and its residue field as $\F_q$.  Then $\mathfrak X$ (base-changed),
$\mathfrak X'$ and $\mathcal A$ are defined over $W=W(\F_q)$, $K=K_0=W[1/p]$, and $\tilde s$ is a
$W$-point of $\widetilde{\mathsf M}_{2d}$.  Every further enlargement of $F$ below is $v$-unramified
(Lemma~\ref{L0051}) and commutes with $\mathrm{BO}$ and $\beta$ (Lemma~\ref{L0052}).  We
write $A=A^{\mathrm{MP}}$, $A_0=\mathcal A_0$, $\iota=\iota^{\mathrm{MP}}$, $M=\iota(P)\subset
\End(h^1(A))$, and identify $G_X$ with $G_M=\rho_M(G_A)$.

For a model $\mathfrak Y$ of $X_K$ over $W$ that is $\mathfrak X'$ or $\mathfrak X$, let $Y_0=\mathfrak Y_0$, $\overline Y_0=Y_0\otimes\Fpbar$, $\xi'_0$ the specialization of
$\xi'$ to $Y_0$, $P_\cris(\mathfrak Y)=c_1(\xi'_0)^\perp\subset H^2_\cris(Y_0/W)(1)[1/p]$ with the
$K_0$-linear Frobenius $\varphi_X=q^{-1}\varphi^f$, and $\iota_\cris^{\mathfrak Y}\colon
P_\cris(\mathfrak Y)\to\End(H^1_\cris(A_0/W))[1/p]$ the map of Lemma~\ref{L0055}(4), so that
$\iota_\cris^{\mathfrak Y}\circ\mathrm{BO}_{\mathfrak Y}=\mathrm{BO}_{\mathcal A}\circ\iota_\dR$.  As in
\S\ref{L0043}, $\mathrm{BO}_{\mathfrak Y}(c_{1,\dR}(\xi'))=c_{1,\cris}(\xi'_0)$ (by (cris)(b),
(c) and (dR)(c), with (Sp) for $\mathfrak X'$) and $(\xi'_0)^2=\xi'^2\ne0$.  Let $T_X$ be the connected
Frobenius torus of $P_\cris(\mathfrak Y)$, $H_X=\rho_M(H_A)$, which corresponds to $T_X$ under $\theta$
and $\iota^{\mathfrak Y}_\cris$ (Theorem~\ref{L0044}(c) and its proof, which apply to $A$ and
$\iota$ by Lemma~\ref{L0048}), and $\fS^{\mathfrak Y}_X=(\iota_\cris^{\mathfrak
Y})^{-1}\fS(M)$.  The weights of $T_X$ on $P_\cris(\mathfrak Y)$ are its characters on the weight spaces;
the weight of an eigenvector of $\varphi_X$ with eigenvalue $\alpha$ is the image of $\alpha$ in the
character group $\Lambda/\Lambda_{\mathrm{tors}}$ of $T_X$ (proof of Theorem~\ref{L0044}(c)).  Let
$P^{H_X}$ be the space of $H_X$-fixed vectors in $\omega_0(\mathrm{sp}\,M)$, in the frames of (A1), and
$\operatorname{Fix}_{G_X}(P^{T_X})\subset G_X$ its pointwise stabilizer (we write $P^{T_X}$ for $P^{H_X}$; the
two correspond under $\theta$ and $\iota^{\mathfrak Y}_\cris$); under $\theta$ and
$\iota^{\mathfrak Y}_\cris$, $P^{H_X}\otimes\Cp$ corresponds to $P_\cris(\mathfrak Y)^{T_X}\otimes\Cp$.

\emph{Classes on powers as tensors.}  Write $\mathbf H(Z_0)=H_\cris(Z_0/W)[1/p]\otimes_{K_0}\Cp$ for a
proper smooth $Z_0$ over $\F_q$.  By (Fl), the crystalline cohomology of $Z_0\otimes\F_{q^r}$ over
$W(\F_{q^r})$ and of $Z_0\otimes\Fpbar$ over $W(\Fpbar)$ embed in $\mathbf H(Z_0)$, compatibly with the
classes of (G); the classes of algebraic cycles on $Z_0\otimes\Fpbar$ are taken there, each being defined
over some $\F_{q^r}$.  Since $H^1=H^3=0$ for a K3 surface, the K\"unneth formula ((cris)(b)) and the
decompositions $H^0_\cris(Y_0)=K_0$, $H^2_\cris(Y_0)(1)[1/p]=K_0\,c_1(\xi'_0)\oplus P_\cris(\mathfrak Y)$
and the trace $H^4_\cris(Y_0)(2)[1/p]\cong K_0$ identify $H^{2j}_\cris(Y_0^n/W)(j)[1/p]$ with
$T(P_\cris(\mathfrak Y))$ for a tensor construction $T=T_{n,j}$, a direct sum of tensor powers
$P^{\otimes r}$, $0\le r\le n$.  On the de~Rham side the classes $c_{1,\dR}(\xi')$ and the trace give the
same decomposition of $H^{2j}_\dR(X^n/k_0)(j)$, compatibly with $\mathrm{BO}_{\mathfrak Y^n}$ ((cris)(b),
(c); (dR)(b), (c)), and the Frobenius $q^{-j}\varphi^f$ is $T(\varphi_X)$.  Each copy of $P^{\otimes r}$ is
the direct summand of $h^{2j}(X^n)(j)$ cut out by an algebraic projector, isomorphic to $M^{\otimes r}$
by $\iota^{\otimes r}$.  We call the classes of $\fS_{X,n,j}^{\mathfrak Y}=(\iota^{\mathfrak
Y}_\cris)^{-1}\fS_T(M)\subset H^{2j}_\cris(Y_0^n/W)(j)[1/p]$ \emph{marked}.  By
Theorem~\ref{L0040}(1), (3), with Lemma~\ref{L0048}, every finite family of marked
classes, with coefficients in $k_0$, is a $k_0$-marking of the motive $\bigoplus_{n,j}h^{2j}(X^n)(j)$
concerned, satisfying $\mathrm{Gen}$, its readings being taken in $k_0$-bases of the
$H^{2j}_\dR(X^n/k_0)(j)$ through $\mathrm{BO}_{\mathfrak Y^n}$; and $\fS^{\mathfrak Y}_{X,n,j}
\otimes_\Q\Cp$ is the space of $T_X$-invariants of $\mathbf H(Y_0^n)$ in degree $2j$ twisted by $j$
(Lemma~\ref{L0039}(ii)).

\begin{theorem}\label{L0061}
Let $p$ be odd, $(X,\xi)$ a polarized K3 surface over $k_0$ with good reduction over an absolutely
unramified base, with model $\mathfrak X$ over $W(\F_q)$, and $\mathfrak X'$, $A^{\mathrm{MP}}$ as in
Lemma~\ref{L0055}, chosen once.  Assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for
$A^{\mathrm{MP}}$.  Let $\mathfrak Y$ be the model $\mathfrak X'$ or the model $\mathfrak X$, and keep the notation above.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Divisor form.}  The crystalline Chern classes of the line bundles on $\overline Y_0$ form a
  $k_0$-marking of $h^2(X)(1)$, and their readings in $H^2_\dR(X/k_0)(1)$, through
  $\mathrm{BO}_{\mathfrak Y}$, generate over $k_0$ a field of transcendence degree $\dim G_X-\dim
  \operatorname{Fix}_{G_X}(P^{T_X})$.
\item \emph{Full cycle form in the $2$-generated case.}  Suppose that the nonzero weights of $T_X$ on
  $P_\cris(\mathfrak Y)$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of multiplicity one, with
  $\lambda_1,\dots,\lambda_m$ linearly independent.  Then for every $n\ge1$:
  \begin{enumerate}[label=(\alph*)]
  \item every class of an algebraic cycle on $\overline Y_0^{\,n}$ is a $k_0$-linear combination of classes
    obtained from classes of divisors on $\overline Y_0$, classes of graphs of powers of the Frobenius of
    $Y_0$, and classes of diagonals, points and fundamental classes, by exterior products, pull-backs
    and push-forwards along projections $\overline Y_0^{\,a}\to\overline Y_0^{\,b}$, and intersection
    products;
  \item the $\Cp$-span of the classes of algebraic cycles of codimension $j$ on $\overline Y_0^{\,n}$ is
    the space of $T_X$-invariants of $\mathbf H(Y_0^n)$ in degree $2j$, twisted by $j$;
  \item every finite family of classes of algebraic cycles on powers of $\overline Y_0$ is a
    $k_0$-marking satisfying $\mathrm{Gen}$;
  \item the readings of all classes of algebraic cycles on all powers of $\overline Y_0$ generate over
    $k_0$ a field of transcendence degree $\dim G_X-\dim T_X$, and the stabilizer in $G_X$ of the
    $k_0$-rational tuples $\mathbf c^\circ$ attached to all of them is $H_X$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}\label{L0062}
Let $\bar\rho$ be the rank of $\operatorname{NS}(\overline Y_0)$.  (a) If $\bar\rho=22$, then $T_X=1$, and
the hypothesis of Theorem~\ref{L0061}(2) holds with $m=0$.  (b) If $\bar\rho=2$ and $\dim
T_X=10$, it holds with $m=10$.  Indeed, the intersection form on $\operatorname{NS}(\overline Y_0)_\Q$ is
nondegenerate (a numerically trivial line bundle $\cL$ on a K3 surface is trivial: $\chi(\cL)=2$ makes
$\cL$ or $\cL^{-1}$ effective, of degree $0$ against an ample class) and is the crystalline pairing
(Lemma~\ref{L0058}(i)), so the classes of a
basis of $\operatorname{NS}(\overline Y_0)$ stay linearly independent in $\mathbf H(Y_0)$.  In (a) they span
$H^2$; each is fixed by $q^{-r}\varphi^{fr}$ for some $r$ (Lemma~\ref{L0058}(iii)), so a
power of $\varphi_X$ is the identity and $T_X=1$.  In (b), the proof of (1) below shows that
$P_\cris(\mathfrak Y)^{T_X}\otimes\Cp$ is spanned by the classes of $\langle\xi'_0\rangle^\perp$, of
dimension $\bar\rho-1=1$.  The cup-product form $b$ is fixed by $\varphi_X$, hence by $T_X$, so it pairs
the weight space of $\lambda$ perfectly with that of $-\lambda$; the nonzero weights, with multiplicity,
fill a space of dimension $20$ and come in pairs $\pm\lambda$, and they span the character group of
$T_X$ tensored with $\Q$, of dimension $10$, $P_\cris(\mathfrak Y)$ being a faithful representation of
$T_X$.  So there are exactly ten pairs, each of multiplicity one, and $\lambda_1,\dots,\lambda_{10}$ are
linearly independent.
\end{remark}

\begin{remark}\label{L0063}
The span statement (2)(b) for all powers is known when $\overline Y_0$ is supersingular, by Ito, Ito and
Koshikawa \cite[Remark~1.6(3), Lemma~10.7 and Remark~10.8]{IIK21}, and when it is ordinary, by a theorem
of Zarhin \cite[Remark~1.6(4)]{IIK21}.
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{L0061}(1)}]
We write $\iota'_\cris=\iota^{\mathfrak X'}_\cris$, $P'_\cris=P_\cris(\mathfrak X')$, and work first with
$\mathfrak Y=\mathfrak X'$.

\emph{Step 1: $\iota'_\cris$ is the inverse of Madapusi Pera's $\alpha_\cris$.}  The point $\tilde s$ is a
$W(\F_q)$-point, with closed point $s_0$, K3 surface $\mathfrak X'$ and Kuga--Satake abelian scheme
$\mathcal A$ (Lemma~\ref{L0055}(3)), so (MP)(c) gives $\alpha_{\cris,s_0}=
\mathrm{BO}_{\mathfrak X'}\circ\alpha_{\dR,\tilde s}\circ\mathrm{BO}_{\mathcal A}^{-1}$ on
$L_{\cris,s_0}(-1)[1/p]$.  By Lemma~\ref{L0055}(1), $\iota_\dR$ is $\alpha_{\dR,\tilde
s}^{-1}$ followed by the inclusion of $L$, with $P^2(1)=P$.  Hence, by
Lemma~\ref{L0055}(4), $\alpha_{\cris,s_0}^{-1}=\mathrm{BO}_{\mathcal A}\circ\iota_\dR\circ
\mathrm{BO}_{\mathfrak X'}^{-1}=\iota'_\cris$, followed by the inclusion of $L_{\cris,s_0}[1/p]$ in
$\End(H^1_\cris(A_0/W))[1/p]$.  This is the only use of $\alpha_\cris$, and it is made at the
absolutely unramified lift $\tilde s$.

\emph{Step 2: primitive line bundles and special endomorphisms.}  In the full-Clifford model,
$\iota_B(v)\iota_B(w)+\iota_B(w)\iota_B(v)=2b(v,w)$ for $v,w\in P_B$, so the trace form of
$\End(H^1_B(A))$ restricted to $M_B=\iota_B(P_B)$ is a nonzero multiple of $b$, and is nondegenerate.
Let $e$ (not to be confused with a ramification index) be the orthogonal projector of $\End(h^1(A))$
onto $M$; it is a Hodge class, hence motivated
((Mot)(i)).  By (A4), $e$ specializes to an idempotent $e_0$ of $\End(h^1(A_0))$ in $\mathcal C_0(A)$, and
$\mathrm{sp}\,M$ is its image.  Put $\fS_{\mathrm{id}}=\omega_\cris(\Hom_{\mathcal C_0(A)}(\mathbf
1,\mathrm{sp}\,M))\subset\End(H^1_\cris(A_0/W))[1/p]\otimes_{K_0}\Cp$, the degree-one part of $\fS(M)$.
\begin{enumerate}[label=(2\alph*)]
\item \emph{$\Hom_{\mathcal C_0(A)}(\mathbf 1,\End(h^1(A_0)))=\End^0(A_0\otimes\Fpbar)$.}  An endomorphism
  $f$ gives the morphism $\mathbf 1\to\End(h^1(A_0))$ cut out of the class of its graph by the K\"unneth
  projectors, whose realization is the action $f^*$ of $f$ on $H^1$ (Lemma~\ref{L0058}(ii), with the realization of morphisms of $\mathcal C_0(A)$ fixed in
  \S\ref{L0018}).  The map $f\mapsto f^*$ is injective, since $f$ is determined by its
  action on $H^1_\cris$: after clearing denominators, an $f\in\End(A_0\otimes\Fpbar)$ with $f^*=0$ kills $A_0[p^\infty]$, the Dieudonn\'e module being a faithful functor over a perfect field, so $f$ factors through $[p^n]$ for every $n$, and $f=0$.  For the dimensions, let $s_1=\omega_0(\pi_A)$ and $D$ the Zariski closure of the
  group generated by $s_1$; for $c=[D:D^\circ]$ the closure of the group generated by $s_1^c$ is a closed
  subgroup of $D^\circ$ of finite index in $D$, hence equal to $D^\circ=H_A$.  After a $v$-unramified
  enlargement (Lemma~\ref{L0051}(3)), with residue field $\F_{q^r}$ for $c\mid r$, every
  endomorphism of $A_0\otimes\Fpbar$ is defined over $\F_{q^r}$, and the $q^r$-Frobenius $\pi$ of $A_0$
  has $s=\omega_0(\pi)=s_1^r$, with Zariski closure $H_A$.  By (T) and (T$'$),
  $\dim_\Q\End^0(A_0\otimes\Fpbar)=\sum_\alpha m_\alpha^2$, $m_\alpha$ the multiplicity of the
  eigenvalue $\alpha$ of $\pi$ on $V_\ell A_0$.  The endomorphism $s$ has the same characteristic
  polynomial, since $\theta$ identifies $\omega_0\otimes\Cp$ with $\omega_\cris\otimes\Cp$ (A1) and the
  crystalline and $\ell$-adic characteristic polynomials agree (KM); and $s$ is semisimple, being the
  image of $\pi$ under the $k_0$-linear algebra map $\omega_0$ on $\Q[\pi]$, a product of number fields
  (proof of Theorem~\ref{L0040}(2)).  So the centralizer of $s$ in $\End(V)$ has dimension
  $\sum_\alpha m_\alpha^2$ over $k_0$, and it is $\End(V)^{H_A}$, $H_A$ being the closure of the group
  generated by $s$.  By (A3), $\Hom_{\mathcal C_0(A)}(\mathbf 1,\End(h^1(A_0)))\otimes k_0=\End(V)^{H_A}$.
  So the injection is an isomorphism.
\item \emph{$\fS_{\mathrm{id}}$ is the crystalline realization of the special endomorphisms.}  By (2a),
  $\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$ is the space of $f\in\End^0(A_0\otimes\Fpbar)$ with
  $e_0\circ f=f$ in $\mathcal C_0(A)$.  By (A3$'$), $\omega_\cris$ and $\omega_\ell$ are faithful, so
  $e_0f=f$ holds if and only if $f_\cris$ lies in the image of $e_\cris$, and if and only if $f_\ell$
  lies in the image of $\omega_\ell(e_0)$ for one, equivalently every, $\ell\ne p$.  The image of
  $e_\cris$ is $H_\cris(M)$, the image of $\iota'_\cris$ (Lemma~\ref{L0039}(i) and the proof of
  Theorem~\ref{L0044}(a), for the model $\mathfrak X'$).  By (A4$'$), $\omega_\ell(e_0)$ is the
  specialization of $e_\ell$, whose image is $\iota_\ell(P_\ell)$, the image under $\alpha_\ell^{-1}$ of
  the primitive part of $H^2(X_{\overline K},\Q_\ell)(1)$; since $\alpha_\ell$ is defined over
  $\widetilde{\mathsf M}_{2d,\Z[(2\ell)^{-1}]}$ ((MP)(b)), the specializations along $\tilde s$ commute
  with it, the specialization maps being isomorphisms by smooth and proper base change, for algebraic
  spaces (\cite[Tag~0DG2]{Stacks}; \cite[Thm.~0.1.1, Cor.~0.1.5]{LZ14}), and the image of $\omega_\ell(e_0)$ is the image under $\alpha_{\ell,s_0}^{-1}$ of
  $PH^2(\mathfrak X'_0\otimes\Fpbar,\Q_\ell)(1)$.  So $\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$ is
  the space of $f\in\End^0(A_0\otimes\Fpbar)$ all of whose realizations lie in the rational images of
  the primitive cohomology, which is $L(A_0\otimes\Fpbar)\otimes\Q$, with $L(A_0\otimes\Fpbar)=
  \bigcup_rL(A_0\otimes\F_{q^r})$ as in (MP)(d).  Indeed, if $f$ has this property, then $Nf\in
  \End(A_0\otimes\Fpbar)$ for some integer $N\ge1$; the image of the primitive lattice has finite index
  in its saturation in the integral $\ell$-adic endomorphisms for every $\ell$, and index $1$ for all but
  finitely many $\ell$, the $\ell$-adic lattices being the $\Z_\ell$-tensor products of one global
  lattice; the same holds for the crystalline lattice; so a further integer multiple of $f$ lies in
  $L(A_0\otimes\Fpbar)$.
\item \emph{(MP)(d).}  For each $r$, (MP)(d) at the point $s_0\otimes\F_{q^r}$ identifies
  $\langle\xi'_0\rangle^\perp\subset\Pic(\mathfrak X'_0\otimes\F_{q^r})$ with $L(A_0\otimes\F_{q^r})$,
  $\cL\mapsto f_\cL$, compatibly with all realizations; in crystalline cohomology,
  $(f_\cL)_\cris=\alpha_{\cris}^{-1}(c_1\cL)=\iota'_\cris(c_1\cL)$, by Step 1 and
  Lemma~\ref{L0052}.  With (2b), $\iota'_\cris\bigl(c_1(\langle\xi'_0\rangle^\perp\otimes\Q)\bigr)=
  \fS_{\mathrm{id}}$, the left side being taken over all $r$.
\item \emph{Primitive classes.}  By Lemma~\ref{L0058}(i) the crystalline pairing on the Chern
  classes of line bundles is the intersection pairing, so $c_1(\cL)\in P'_\cris$ if and only if
  $\cL\cdot\xi'_0=0$; and $c_1$ is injective on $\operatorname{NS}(\overline{\mathfrak X'_0})_\Q$, a
  numerically trivial class on a K3 surface being $0$ in $\operatorname{NS}_\Q$.  Hence
  \[
    c_{1,\cris}\bigl(\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)_\Q\bigr)\cap P'_\cris=
    (\iota'_\cris)^{-1}\fS_{\mathrm{id}}.
  \]
\item \emph{The model $\mathfrak X$.}  Let $\tau=\mathrm{BO}_{\mathfrak
  X'}\circ\mathrm{BO}_{\mathfrak X}^{-1}$.  By Lemma~\ref{L0055}(4),
  $\iota_\cris^{\mathfrak X}=\iota'_\cris\circ\tau$ on $P_\cris(\mathfrak X)$.  By
  Lemma~\ref{L0059}(2), (3), applied to $\mathfrak Y_1=\mathfrak X$ and $\mathfrak Y_2=\mathfrak X'$,
  $\tau$ maps $P_\cris(\mathfrak X)$ onto $P'_\cris$, and the Chern classes of line bundles on
  $\mathfrak X_0\otimes\Fpbar$ onto those on $\mathfrak X'_0\otimes\Fpbar$.  So
  \[
    c_{1,\cris}\bigl(\operatorname{NS}(\mathfrak X_0\otimes\Fpbar)_\Q\bigr)\cap P_\cris(\mathfrak X)=
    \tau^{-1}\bigl((\iota'_\cris)^{-1}\fS_{\mathrm{id}}\bigr)=(\iota^{\mathfrak X}_\cris)^{-1}
    \fS_{\mathrm{id}}.
  \]
\end{enumerate}

\emph{Step 3: the marking.}  Let $\mathfrak Y$ be $\mathfrak X'$ or $\mathfrak X$.  Since $(\xi'_0)^2\ne0$, $\operatorname{NS}(\overline Y_0)_\Q=\Q\xi'_0\oplus(\xi_0'^\perp\cap
\operatorname{NS}(\overline Y_0)_\Q)$.  The class of $\xi'_0$ is
$\mathrm{BO}_{\mathfrak Y}(c_{1,\dR}(\xi'))$, the image of a $k_0$-rational class fixed by
$G_{h^2(X)(1)}$, which acts on $h^2(X)(1)=\Q\xi\oplus P$ through $G_X$.  By Step 2, the other summand is
carried into the marked classes $(\iota^{\mathfrak Y}_\cris)^{-1}\fS_{\mathrm{id}}$.  By
Theorem~\ref{L0040}(1), (3), with Lemma~\ref{L0048} for $\mathfrak X'$, a finite
family of such classes is a $k_0$-marking satisfying $\mathrm{Gen}$; adjoining the $G_X$-fixed
$k_0$-rational vector $c_{1,\dR}(\xi')$ changes neither the orbit nor its genericity.  So the Chern
classes of the line bundles on $\overline Y_0$ form a $k_0$-marking of $h^2(X)(1)$; their readings are
those of a finite subfamily spanning their $\Q$-span.

\emph{Step 4: the transcendence degree.}  By Theorem~\ref{L0040}(1), (3) and
Lemma~\ref{L0030}, the readings generate a field of transcendence degree $\dim G_X-\dim
\operatorname{Stab}_{G_X}(\mathcal W)$, where $\mathcal W$ is the family of the vectors $\mathbf
c^\circ=\omega_0(s)$, $s\in\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$, attached to the marked
classes (Lemma~\ref{L0032}(2)).  By (A3) (Lemma~\ref{L0039}(ii)), $\mathcal W$ spans
$P^{H_X}$ over $k_0$.  So the stabilizer is $\operatorname{Fix}_{G_X}(P^{T_X})$.
\end{proof}

\begin{lemma}\label{L0064}
In the setting of Theorem~\textup{\ref{L0061}}, the endomorphism $\varphi_X$ of
$P_\cris(\mathfrak Y)$, viewed as a tensor in $P_\cris(\mathfrak Y)\otimes P_\cris(\mathfrak Y)$ through
$b$, is a rational multiple of a K\"unneth component of the class of the graph of the $q$-Frobenius of
$Y_0$, and it is marked.  The same holds for its powers.
\end{lemma}

\begin{proof}
Let $\Gamma\subset Y_0\times Y_0$ be the graph of the $q$-Frobenius morphism of $Y_0$.  Its class acts on
$H^2_\cris(Y_0)$ as $\varphi^f$ (Lemma~\ref{L0058}(ii)).  The K\"unneth projectors of the
surface $Y_0$ are classes of algebraic cycles, since $H^1=H^3=0$: they are the classes of $\mathrm{pt}
\times Y_0$, of $Y_0\times\mathrm{pt}$ and the rest of the diagonal; and so is the projector onto
$c_1(\xi'_0)^\perp$, built from $\xi'_0\times\xi'_0$.  So $\varphi_X=q^{-1}\varphi^f$ on
$P_\cris(\mathfrak Y)$ is, through $b$, a rational multiple of the class of an algebraic cycle on
$Y_0\times Y_0$ with rational coefficients.  It is marked.  The Frobenius of $\End(H^1_\cris(A_0))$ is
$\Ad(\pi_A^*)$ (Lemma~\ref{L0058}(ii)), and $\iota^{\mathfrak Y}_\cris$ is
Frobenius-equivariant with image $H_\cris(M)$, the image of $e_\cris$; so
$\iota^{\mathfrak Y}_\cris\circ\varphi_X\circ(\iota^{\mathfrak Y}_\cris)^{-1}$ is the restriction of
$\Ad(\pi_A^*)$ to $H_\cris(M)$, which is the crystalline realization of the endomorphism
$e_0\circ\Ad(\pi_A)\circ e_0$ of $\mathrm{sp}\,M$.  This is a morphism of $\mathcal C_0(A)$: $\Ad(\pi_A)$
on $\End(h^1(A_0))$ is given by the algebraic class $\pi_A\otimes(\pi_A^{-1})^{t}$, with
$\pi_A^{-1}\in\End^0(A_0)$, and $e_0$ is a morphism of $\mathcal C_0(A)$.  For the powers, replace
$\pi_A$ by its powers.
\end{proof}

In particular the statement $\Phi_X$ is a $k_0$-generic point of its $G_X$-conjugacy class
(Theorem~\ref{L0044}(b)) is the statement $\mathrm{Gen}$ for the marking given by the single class
$\varphi_X$, a component of the class of the graph of Frobenius: $\mathrm{BO}^{-1}_{\mathfrak
Y}(\varphi_X)=\Phi_X$, and its orbit is its conjugacy class.

For the proof of Theorem~\ref{L0061}(2), let $\mathfrak Y$ be as there and, for $n\ge1$, let
$\mathcal U_n$ be the $k_0$-span of the classes in $\mathbf H(Y_0^n)$ obtained from
\begin{enumerate}[label=(U\arabic*)]
\item classes of divisors on $\overline Y_0$,
\item classes of graphs of powers of the Frobenius of $Y_0$,
\item classes of diagonals, of points and fundamental classes,
\end{enumerate}
by exterior products, pull-backs and push-forwards along projections $\overline Y_0^{\,a}\to\overline
Y_0^{\,b}$, and intersection products.  Let $P_0=P_\cris(\mathfrak Y)^{T_X}$ and, for a nonzero weight
$\lambda$ of $T_X$, $P_\lambda$ the weight space, after extension of scalars to $\Cp$.  The form $b$ is
$T_X$-invariant (proof of Remark~\ref{L0062}), so it pairs $P_\lambda$ perfectly with
$P_{-\lambda}$, and $P_0$ with itself.

\begin{lemma}\label{L0065}
Every element of $\mathcal U_n$ is a $k_0$-linear combination of classes of algebraic cycles on
$\overline Y_0^{\,n}$, and $\mathcal U_n$ is contained in the $k_0$-span of the marked classes.
\end{lemma}

\begin{proof}
The generators are classes of divisors, which are first Chern classes by (G)(2), and classes of smooth
subvarieties (graphs of Frobenius, diagonals, points, the whole variety), which are the classes of (G)
by (G)(1).  Exterior products, pull-backs and push-forwards along projections, and intersection products
of classes of cycles are classes of the corresponding cycles, by (G)(3), (4), after moving the cycles to
meet properly ((Mo) and (G)(5)).  Permutations of the factors are generated by these operations: the
graph $\Gamma_\sigma$ of a permutation $\sigma$ of the factors of $\overline Y_0^{\,n}$ is the intersection
of the pull-backs $\mathrm{pr}^*_{i,n+\sigma(i)}\Delta$ of the diagonal.  This proves the first assertion.

For the second: the classes (U1) are marked, by Step~2 of the proof of Theorem~\ref{L0061}(1),
the class $c_1(\xi'_0)$ being the unit of the summand $K_0\,c_1(\xi'_0)$ of $H^2_\cris(Y_0)(1)[1/p]$;
the classes (U2) by Lemma~\ref{L0064}, their other K\"unneth components being built from the
unit, the point class and $c_1(\xi'_0)$; the classes (U3) and all
the listed operations are tensor operations built from the unit, the symmetry, the form $b$ and its dual
tensor $b^\vee$, and the $k_0$-rational classes $c_1(\xi'_0)$ and the point class.  The form $b$ is the
crystalline realization, through $\iota^{\mathfrak Y}_\cris$, of the specialization of a Hodge tensor of
$M$ ((A4) and Corollary~\ref{L0025}), so the span of the marked classes, which is the
crystalline realization of morphisms of the tensor category $\mathcal C_0(A)\otimes k_0$, is stable under
these operations.
\end{proof}

\begin{lemma}\label{L0066}
Under the hypothesis of Theorem~\textup{\ref{L0061}(2)}, $\mathcal U_n\otimes_{k_0}\Cp$ is the space
of $T_X$-invariants of $\mathbf H(Y_0^n)$, in each degree $2j$ twisted by $j$, for every $n$.
\end{lemma}

\begin{proof}
Let $N\ge1$ kill the torsion of $\Lambda$.  Two eigenvalues $\alpha$, $\alpha'$ of $\varphi_X$ have the
same weight if and only if $\alpha^N=\alpha'^N$, so the weight spaces of $T_X$ are the eigenspaces of
$\varphi_X^N$, whose eigenvalues lie in $k_0$ (KM); $\varphi_X$ is semisimple (proof of
Theorem~\ref{L0044}(b)).  So the projector $e_\lambda$ onto $P_\lambda$ is a polynomial in
$\varphi_X^N$ with coefficients in $k_0$, hence a $k_0$-combination of classes (U2), by
Lemma~\ref{L0064}.  The space $P_0$ is spanned over $\Cp$ by the classes of primitive divisors
(Steps 2 and 4 of the proof of Theorem~\ref{L0061}(1), and Lemma~\ref{L0039}(ii)).  The
$T_X$-invariants of $P_\cris(\mathfrak Y)^{\otimes r}\otimes\Cp$ are spanned by pure tensors
$w_1\otimes\dots\otimes w_r$ of weight vectors whose weights sum to zero.  Under the hypothesis each
nonzero weight space is a line $\Cp v_{\pm\lambda_i}$ and the $\lambda_i$ are linearly independent, so
in such a pure tensor the vectors of weight $\lambda_i$ and of weight $-\lambda_i$ occur equally often,
for each $i$.  After a permutation of the factors the tensor is a product of factors $v_{\lambda_i}\otimes
v_{-\lambda_i}$ and of elements of $P_0$.  Finally $v_\lambda\otimes v_{-\lambda}=b(v_\lambda,v_{-\lambda})
\,(e_\lambda\otimes1)(b^\vee)$.  So every invariant pure tensor is obtained from classes (U1), (U2), (U3) by
the listed operations, with coefficients in $\Cp$; the other K\"unneth factors, the unit, $c_1(\xi'_0)$
and the class of a point, are classes (U1) and (U3).  So the $T_X$-invariants lie in $\mathcal
U_n\otimes_{k_0}\Cp$.  Conversely $\mathcal U_n$ lies in the $k_0$-span of the marked classes
(Lemma~\ref{L0065}), which are $T_X$-invariant (the paragraph before
Theorem~\ref{L0061}).
\end{proof}

\begin{lemma}\label{L0067}
Under the hypothesis of Theorem~\textup{\ref{L0061}(2)}, every class of an algebraic cycle on
$\overline Y_0^{\,n}$ lies in $\mathcal U_n$, and $\mathcal U_n$ is the $k_0$-span of the marked classes on
$Y_0^n$.
\end{lemma}

\begin{proof}
By Lemma~\ref{L0065}, $\mathcal U_n$ lies in the $k_0$-span $\fS^{\mathfrak Y}_{X,n}\otimes k_0$ of
the marked classes, and $\fS^{\mathfrak Y}_{X,n}\otimes_\Q\Cp$ maps injectively onto the $T_X$-invariants;
with Lemma~\ref{L0066}, both have the same extension of scalars to $\Cp$, so $\mathcal
U_n=\fS^{\mathfrak Y}_{X,n}\otimes k_0$.  The Poincar\'e pairing restricted to $\fS^{\mathfrak
Y}_{X,n}\otimes k_0$ takes values in $k_0$, being the realization of a composition of morphisms of
$\mathcal C_0(A)\otimes k_0$ that ends in $\End(\mathbf 1)\otimes k_0=k_0$.  It is perfect: the Poincar\'e
pairing on $\mathbf H(Y_0^n)$ is perfect ((W) and (cris)(b)) and $T_X$-invariant, so it pairs the weight
space of a character $\chi$ perfectly with that of $\chi^{-1}$, and restricts to a perfect pairing on the
invariants, which are $\mathcal U_n\otimes\Cp$.  Let $(u_i)$ be a $k_0$-basis of $\mathcal U_n$ in the
degree of a class $c$ of an algebraic cycle, and $(u_i^*)$ the dual $k_0$-basis in the complementary
degree.  The cycle is defined over some $\F_{q^r}$, so $c$ is fixed by a power of the Frobenius in the
normalization of the paragraph before Theorem~\ref{L0061} (Lemma~\ref{L0058}(iii)),
hence by $T_X$, the identity component of the Zariski closure of the group generated by that power of
$\varphi_X$ being $T_X$.  So $c=\sum_ia_iu_i$ with $a_i\in\Cp$ and $a_i=\langle c,u_i^*\rangle$.  Each
$u_i^*$ is a $k_0$-linear combination of classes of algebraic cycles (Lemma~\ref{L0065}), and the
crystalline pairing of two classes of algebraic cycles is their intersection number, an integer
(Lemma~\ref{L0058}(i)).  So $a_i\in k_0$ and $c\in\mathcal U_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{L0061}(2)}]
(a) is Lemma~\ref{L0067}.  By Lemma~\ref{L0067}, every class of an algebraic cycle on a power
of $\overline Y_0$ is a $k_0$-linear combination of marked classes, so every finite family of them is a
$k_0$-marking satisfying $\mathrm{Gen}$ (the paragraph before Theorem~\ref{L0061}); this is
(c).  By Lemmas~\ref{L0066} and~\ref{L0067}, the $\Cp$-span of these classes is the space of
$T_X$-invariants; this is (b).  For (d): by Lemma~\ref{L0067} and Lemma~\ref{L0039}(ii) the
vectors $\mathbf c^\circ$ attached to all classes of algebraic cycles on all powers span the
$H_X$-fixed $k_0$-rational tensors in the tensor constructions $T_{n,j}$; since $b$ identifies $P$ with its
dual, $G_X$-equivariantly and over $k_0$, these are all the $H_X$-fixed $k_0$-rational tensors on the
faithful representation $P$, up to this identification.  As $H_X$ is a torus, their stabilizer in $G_X$ is
$H_X$ (Lemma~\ref{L0030}), and the field of all readings has transcendence degree $\dim G_X-\dim
H_X=\dim G_X-\dim T_X$ (Theorem~\ref{L0044}(c) and its proof).
\end{proof}

In Theorem~\ref{L0061}, when $\bar\rho=22$ (Remark~\ref{L0062}(a)), $T_X=H_X=1$, $P=P_0$, $\mathcal U_n$ is generated
by divisor classes, and the matrix of $\mathrm{BO}_{\mathfrak Y}$ in a basis of $\operatorname{NS}(\overline
Y_0)$ and a $k_0$-basis of $H^2_\dR(X/k_0)(1)$ is a $k_0$-generic point of $G_X$.

\section{The exotic lattice, families and ramified bases}
\label{L0068}

\subsection{The exotic lattice}
\label{L0069}

In this subsection and the next, $X_0$ is a K3 surface over $\F_q$ with a class $\xi_0$ of positive
self-intersection (ample, or big and nef as in \S\ref{L0145}), of finite
height $h$, $P=c_1(\xi_0)^\perp$ in $H^2(\overline X_0)(1)$ ($\ell$-adic, $\ell\ne p$, or crystalline after
inverting $p$), $b$ the cup-product form, and $\varphi_X$ the action of $q^{-1}$ times the $q$-Frobenius, as
in \S\ref{L0043}.  For a field $\Omega$ containing the eigenvalues we write $P_\Omega=P\otimes\Omega$;
$T_X$ is the connected Frobenius torus (the identity component of the Zariski closure of the powers of
$\varphi_X$), and $\Sigma=\Hom(E,k_0)$ for a number field $E$.  We use the following inputs.

\smallskip
\noindent(W$_0$) \emph{Weil.}  $\varphi_X$ acts semisimply on $H^2(\overline X_0,\Q_\ell)(1)$, and its
eigenvalues are algebraic numbers of absolute value $1$ in every complex embedding, units at every finite
place not over $p$ \cite{Del72}, \cite{Del74W}, and it acts semisimply \cite[proof of Lemma~10.4 and
Remark~10.5]{IIK21}; the characteristic polynomial on crystalline cohomology is the same (KM).

\smallskip
\noindent(AM) \emph{Artin--Mazur.}  If $X_0$ has finite height $h$, the part of
$H^2_\cris(X_0/W)[1/p]$ of slope $<1$ is the Dieudonn\'e isocrystal of the formal Brauer group of $X_0$, a
formal group of dimension $1$ and height $h$, isoclinic of slope $1-1/h$ and dimension $h$
\cite[Ch.~III, Cor.~3.3, 3.4, p.~118; Introduction, pp.~90--91]{AM77}; see also \cite[Prop.~7]{Tae16}.  The
algebra of endomorphisms of an isoclinic isocrystal of slope $1-1/h$ and dimension $h$ commuting with its
Frobenius is a division algebra: by the Dieudonn\'e--Manin classification the isocrystal is simple after
extending scalars to $W(\Fpbar)$, the slope $(h-1)/h$ being in lowest terms with denominator equal to the
dimension, hence simple, a sub-isocrystal extending to one of the same slope; and Schur's lemma applies.

\smallskip
\noindent(Kr) \emph{Kronecker.}  An algebraic number that is a unit at every finite place and has absolute
value $1$ at every archimedean place is a root of unity.

\smallskip
\noindent(Z) \emph{Zarhin.}  Let $X'$ be a complex projective K3 surface, $T'$ its transcendental rational
Hodge structure and $E'=\End_{\mathrm{Hdg}}(T')$.  Then $E'$ is a totally real or a CM field
\cite[Thm.~1.5.1, p.~206; Thm.~1.6, p.~207]{Zar83}, the Hodge group of $T'$ is $\mathrm{SO}(T',\Phi)$ over
$E'$ when $E'$ is totally real and $\mathrm U(T',\Phi)$ when $E'$ is CM \cite[Thm.~2.2.1, p.~211;
Thm.~2.3.1, p.~212]{Zar83}, where $b(ex,y)=\mathrm{tr}_{E'/\Q}(e\Phi(x,y))$, and it acts trivially on
$\operatorname{NS}(X')$ \cite[pp.~201, 203]{Zar83}.  Over an algebraically closed field the Hodge group is
therefore $\prod_\tau\mathrm{SO}(T'_\tau)$ in the first case, the eigenspaces $T'_\tau$ of $E'$ being
mutually orthogonal, and the group of $b$-preserving elements of $\prod_\tau\GL(T'_\tau)$ in the second,
$b$ pairing $T'_\tau$ with $T'_{\bar\tau}$.

\smallskip
\noindent(Ex) \emph{Existence.}  If a polynomial satisfies the conditions of \cite[Thm.~1]{Tae16}
(published numbering), then for some $n\ge1$ the characteristic polynomial of the $n$-th powers of its
roots is the transcendental part of the characteristic polynomial of $\varphi_X$ for a K3 surface over
$\F_{q^n}$: for $p\ge7$ this is a theorem of K.~Ito \cite[Thm.~1.3]{Ito19}; for $p=5$ Ito proves it under
additional conditions \cite[Condition~1.1, Thm.~1.3]{Ito19}, and Taelman proves it assuming that every K3
surface over a $p$-adic field has a strong form of potential semistable reduction \cite[Def.~2,
Thm.~3]{Tae16}.

\begin{theorem}\label{L0070}
Let $X_0$ be a K3 surface over $\F_q$ of finite height $h$.  After a finite extension of $\F_q$:
\begin{enumerate}[label=(\roman*)]
\item The characteristic polynomial of $\varphi_X$ on $P$ is $(T-1)^{21-2re}Q(T)^e$ with $Q\in\Q[T]$
  irreducible of degree $2r$, no root of $Q$ a root of unity, and $E=\Q(\alpha)=\Q(\alpha^N)$ for every
  $N\ge1$, $\alpha$ a root of $Q$.  The field $E$ is CM and $\alpha\bar\alpha=1$.  Exactly one place $w_0$
  of $E$ over $p$ has $w_0(\alpha)<0$, and with $d_0=[E_{w_0}:\Qp]$, $h=e\,d_0$.
\item $T_X$ is a torus.  Its weights on $P$ are $0$, with multiplicity $21-2re$, and the $2r$ characters
  $\chi_\sigma$, $\sigma\in\Sigma$, pairwise distinct, each of multiplicity $e$, with
  $\chi_{\bar\sigma}=-\chi_\sigma$.  Let $Z$ be the torus acting on each weight space $P_{\chi_\sigma}$ by
  a scalar $c_\sigma$, with $c_{\bar\sigma}=c_\sigma^{-1}$, and trivially on $P_0$.  Then $\dim Z=r$,
  $T_X\subset Z$, and $Z$ is the identity component of the centre of the centralizer of $T_X$ in
  $\mathrm{SO}(P)$.
\item Put $\Xi(X_0)=\ker(X^*(Z)\to X^*(T_X))=X^*(Z/T_X)$, the \emph{exotic lattice}.  Let $\Gamma$ be the
  Galois group of the Galois closure of $E$ over $\Q$, and $O\subset\Sigma$ the set of embeddings
  $E\to k_0\subset\Cp$ inducing $w_0$, which has $d_0$ elements and is disjoint from $\bar O$.  Then
  \[
    \Xi(X_0)=\Bigl\{\tilde n\colon\Sigma\to\Z\ :\ \tilde n(\bar\sigma)=-\tilde n(\sigma),\
    \sum_{\sigma\in gO}\tilde n(\sigma)=0\text{ for all }g\in\Gamma\Bigr\},
  \]
  and $\rank\Xi(X_0)=r-\rank T_X$.
\item $\Xi(X_0)=0$ if $d_0=1$ (in particular if $X_0$ is ordinary, where also $e=1$), if $r\le2$, or if $E$
  is Galois over $\Q$ (where in fact $d_0=1$ and $e=h$).
\item For every $n$, the $Z$-invariants of $P^{\otimes n}_\Omega$ are spanned by permuted tensor products of
  $T_X$-invariants of $P_\Omega$ and of $P_\Omega\otimes P_\Omega$, and
  $(P^{\otimes n}_\Omega)^{T_X}=(P_\Omega^{\otimes n})^Z$ for $n\le2$.  So all $T_X$-invariants of all
  tensor powers are generated in degree at most $2$ if and only if $\Xi(X_0)=0$.
\item $\Xi\ne0$ occurs.  Suppose the field $E$ of (i) is $E_0F$, with $E_0$ a totally real cubic field
  that is not Galois and $F$ an imaginary quadratic field, so that $\Gamma=S_3\times\langle c\rangle$, and $O=\{\sigma_1,\bar\sigma_2\}$,
  where $\sigma_1,\sigma_2,\sigma_3$ are the embeddings of $E$ over one embedding of $F$.  Then $r=3$,
  $d_0=2$, $\rank T_X=2$ and $\Xi=\Z\psi_0$ with $\psi_0=\varepsilon_{\sigma_1}+\varepsilon_{\sigma_2}+
  \varepsilon_{\sigma_3}$, $\varepsilon_\sigma$ the character $c_\sigma$ of $Z$.  For $e=1$ this is height
  $2$ and Picard number $16$ over $\Fpbar$ ((I1), divisors), and the exotic Tate classes of lowest degree lie in
  $P^{\otimes3}\subset H^6(\overline X_0^{\,3})(3)$: they form the space of $Z$-weight $\pm\psi_0$, of
  dimension $12$, whose antisymmetric part has dimension $2$.  An instance: $E_0=\Q(\theta)$,
  $\theta^3-4\theta-1=0$, $F=\Q(i)$, $p=7$, $q=7^4$, and
  \[
    Q(T)=T^6+\tfrac{130}{49}T^5+\tfrac{10399}{2401}T^4+\tfrac{11836}{2401}T^3+\tfrac{10399}{2401}T^2
    +\tfrac{130}{49}T+1 .
  \]
  $Q$ satisfies the conditions of (i), has Newton slopes $-\frac12,-\frac12,0,0,\frac12,\frac12$ for the
  valuation with $v(q)=1$, and $N_{E/F}(\alpha)=1$.  By (Ex), for some $n$ the characteristic polynomial of
  $\alpha^n$ is the transcendental part of the characteristic polynomial of $\varphi_X$ for a K3 surface
  over $\F_{7^{4n}}$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{L0071}
Part (i) is contained in Taelman's description of the characteristic polynomials of Frobenius of K3
surfaces of finite height \cite[Thm.~1]{Tae16}; the proof below derives it from (W$_0$) and (AM).
\end{remark}

\begin{proof}
(i) Let $L(T)\in\Q[T]$ be the characteristic polynomial of $\varphi_X$ on $H^2(\overline X_0)(1)$, the same
$\ell$-adically and crystalline-ly; $\varphi_X$ is semisimple, and its roots are algebraic of absolute value
$1$ in every complex embedding and units at every finite place not over $p$ (W$_0$).  Write
$L=L_{\mathrm{alg}}L_{\mathrm{trc}}$, $L_{\mathrm{alg}}$ collecting the roots that are roots of unity;
after a finite extension of $\F_q$, $L_{\mathrm{alg}}=(T-1)^{22-\deg L_{\mathrm{trc}}}$.  By (AM) $\varphi_X$
has an eigenvalue of nonzero slope, so $L_{\mathrm{trc}}\ne1$.

\emph{Step 1.}  In the normalization $v(q)=1$ the slopes of $\varphi_X$ are $-1/h$, $0$, $1/h$, with
multiplicities $h$, $22-2h$, $h$ (AM).  Let $H_-$ be the part of slope $-1/h$, of $K_0$-dimension $h$.  The
$K_0$-linear $\varphi_X$ commutes with the semilinear Frobenius, so $\varphi_X|H_-$ lies in a division algebra
over $\Qp$ (AM).  Hence $\Qp[\varphi_X|H_-]$ is a field, and the minimal polynomial $m\in\Qp[T]$ of
$\varphi_X|H_-$ is irreducible, of degree $d_0$, say.  The characteristic polynomial of $\varphi_X$ on $H_-$
has coefficients in $\Qp$, being invariant under the Frobenius of $K_0$, and all its roots are roots of
$m$; so it is $m^{h/d_0}$.  Put $e=h/d_0$.

\emph{Step 2.}  Let $Q_i$ be a $\Q$-irreducible factor of $L_{\mathrm{trc}}$.  Its roots are not roots of
unity, so by (Kr) some root has nonzero valuation at a place over $p$; the roots of $Q_i$ are conjugate and
closed under $\alpha\mapsto\bar\alpha=\alpha^{-1}$, so some root has negative valuation at $v$, and it is a
root of $m$.  As $m$ is irreducible over $\Qp$, $m$ divides $Q_i$ in $\Qp[T]$; so the $Q_i$, irreducible
over $\Q$ with a common root, coincide.  Call the common factor $Q$: $L_{\mathrm{trc}}=Q^{e'}$.  $Q$ is
separable, its roots of negative valuation are the roots of $m$, so the negative-slope factor of
$L_{\mathrm{trc}}$ is $m^{e'}$, and $e'=e$ by Step 1.  The roots of $Q$ are closed under inversion and $\pm1$
is not a root, so $\deg Q=2r$ is even.  The roots of $m$ correspond to the embeddings $E\to\Cp$ with
$v(\alpha)<0$; $m$ being irreducible over $\Qp$, they form one place $w_0$, $d_0=[E_{w_0}:\Qp]$, and
$h=e\,d_0$.

\emph{Step 3.}  Choose $N$ with $\Q(\alpha^N)$ minimal among the fields $\Q(\alpha^M)$, and replace $\F_q$ by
$\F_{q^N}$.  Then $E=\Q(\alpha)=\Q(\alpha^M)$ for all $M\ge1$, so for $\sigma\ne\tau$ in $\Sigma$ the
quotient $\sigma(\alpha)/\tau(\alpha)$ is not a root of unity.  Raising $\alpha$ to the order of the
torsion of the group $\Lambda$ generated by the $\sigma(\alpha)$ makes $\Lambda$ torsion-free without
changing $E$.  The map $\alpha\mapsto\alpha^{-1}$ is a field automorphism of $E$ inducing complex
conjugation in every embedding, and $E$ is not real (a real $\sigma(\alpha)$ of absolute value $1$ would
be $\pm1$), so $E$ is a CM field.

(ii) The Zariski closure of the powers of $\varphi_X$ is the diagonalizable group with character group
$\Lambda$, a torus.  Its weight on the $\sigma(\alpha)$-eigenspace is $\chi_\sigma$; these are pairwise
distinct by Step 3, nonzero, and $\chi_{\bar\sigma}=-\chi_\sigma$, and each root of $Q$ has multiplicity $e$.
$P_0$ is the eigenspace of eigenvalue $1$, of dimension $21-2re$.  As $\varphi_X$ is an isometry of $b$,
$b$ pairs $P_\chi$ with $P_{-\chi}$.  $Z$ has dimension $r$, one scalar for each conjugate pair, and contains
$T_X$.  The centralizer of $T_X$ in $\mathrm{SO}(P)$ is $\mathrm{SO}(P_0)\times\prod_{\sigma\bmod c}
\GL(P_{\chi_\sigma})$, the $\GL$-blocks acting on $P_{\chi_\sigma}\oplus P_{\chi_{\bar\sigma}}$ with
determinant $1$; since $\dim P_0$ is odd the centre of $\mathrm{SO}(P_0)$ is trivial, and the identity
component of the centre of the centralizer is $Z$.

(iii) Choose a CM type $\Phi\subset\Sigma$.  $X^*(Z)$ is the group of $\tilde n\colon\Sigma\to\Z$ with
$\tilde n(\bar\sigma)=-\tilde n(\sigma)$, acting by $z\mapsto\prod_{\sigma\in\Phi}c_\sigma^{\tilde
n(\sigma)}$.  Its restriction to $T_X$ is $\sum_{\sigma\in\Phi}\tilde n(\sigma)\chi_\sigma$, which is trivial
if and only if $\eta=\prod_{\sigma\in\Phi}\sigma(\alpha)^{\tilde n(\sigma)}=1$, $\Lambda$ being torsion-free.
By (Kr), $\eta$ is a root of unity if and only if $v(g\eta)=0$ for all $g\in\Gamma$.  For $\tau\in\Sigma$,
$v(\tau(\alpha))$ is $-a$ for $\tau\in O$, $+a$ for $\tau\in\bar O$ and $0$ otherwise, with $a=-w_0(\alpha)>0$.
So
\[
  v(g\eta)=-a\sum_{\sigma\in\Phi}\tilde n(\sigma)\bigl(1_O(g\sigma)-1_O(g\bar\sigma)\bigr)
  =-a\sum_{\sigma\in\Sigma,\ g\sigma\in O}\tilde n(\sigma)=-a\sum_{\sigma\in g^{-1}O}\tilde n(\sigma),
\]
using $g\bar\sigma=\overline{g\sigma}$.  This is the stated description.  $X^*(Z)\to X^*(T_X)=\Lambda$ is
surjective, the $\chi_\sigma$ generating $\Lambda$, so $\rank\Xi=r-\rank T_X$, and $X^*(Z)/\Xi\cong\Lambda$ is
torsion-free, so $\Xi=X^*(Z/T_X)$.

(iv) If $d_0=1$, $O=\{\sigma_0\}$, the conditions read $\tilde n(g\sigma_0)=0$ for all $g$, and $\Gamma$ is
transitive on $\Sigma$; if $X_0$ is ordinary, $h=1=e\,d_0$.  If $E$ is Galois, complex conjugation is central
in $\Gal(E/\Q)$, so an element $s$ of the decomposition group of $w_0$ fixes $w_0$ and $\bar w_0$ and permutes
the other places, where $\alpha$ is a unit; so $s(\alpha)/\alpha$ is a root of unity by (Kr), $s(\alpha^M)=
\alpha^M$ for some $M$, and $s=1$ by Step 3; so $d_0=1$ and $e=h$.  If $r=1$, $T_X$ is a nontrivial subtorus
of the one-dimensional $Z$.  If $r=2$, $\Sigma=\{\sigma_1,\bar\sigma_1,\sigma_2,\bar\sigma_2\}$ and $|O|\le2$;
the case $|O|=1$ is the first one.  If $|O|=2$, say $O=\{\sigma_1,\sigma_2\}$ after renaming $\sigma_2$ and
$\bar\sigma_2$: if some translate $gO$ is $\{\sigma_1,\bar\sigma_2\}$ or its conjugate, the conditions give
$\tilde n(\sigma_1)\pm\tilde n(\sigma_2)=0$, so $\tilde n=0$; otherwise every $g$ maps $O$ to $O$ or to $\bar
O$, so $g\sigma_1\in O$ if and only if $g\sigma_2\in O$, the valuations of $g\sigma_1(\alpha)$ and
$g\sigma_2(\alpha)$ agree for all $g$, and $\sigma_1(\alpha)/\sigma_2(\alpha)$ is a root of unity by (Kr),
against Step 3.

(v) The $Z$-weight of $P_{\chi_\sigma}$ is $\varepsilon_\sigma$, with $\varepsilon_{\bar\sigma}=
-\varepsilon_\sigma$, and that of $P_0$ is $0$.  A pure tensor of weight vectors in $P^{\otimes n}$ is
$Z$-invariant if and only if, for each pair $\{\sigma,\bar\sigma\}$, it has as many factors in
$P_{\chi_\sigma}$ as in $P_{\chi_{\bar\sigma}}$; after a permutation of the factors it is a product of
elements of $P_0$ and of $P_{\chi_\sigma}\otimes P_{\chi_{\bar\sigma}}$.  As the $\chi_\sigma$ are pairwise
distinct with $\chi_{\bar\sigma}=-\chi_\sigma$, $\chi_\tau=-\chi_\sigma$ only for $\tau=\bar\sigma$; so
$(P\otimes P)^{T_X}=P_0\otimes P_0\oplus\bigoplus_\sigma P_{\chi_\sigma}\otimes P_{\chi_{\bar\sigma}}=
(P\otimes P)^Z$ and $P^{T_X}=P_0=P^Z$.  So the $Z$-invariants are exactly the tensors generated by
$T_X$-invariants of degree at most $2$.  Finally $T_X\subset Z$ are diagonalizable and $P$ is a faithful
self-dual representation of $Z$, so every character of $Z$ occurs in some $P^{\otimes n}$; hence
$(P^{\otimes n})^{T_X}=(P^{\otimes n})^Z$ for all $n$ if and only if no nonzero character of $Z$ is trivial
on $T_X$, that is, $\Xi=0$; contractions are $Z$-equivariant, so this holds also with contractions among
the generating operations.

(vi) For $\Gamma=S_3\times\langle c\rangle$ and $O=\{\sigma_1,\bar\sigma_2\}$, the translates $gO$ are the
sets $\{\sigma_{\pi(1)},\bar\sigma_{\pi(2)}\}$ and their conjugates, $\pi\in S_3$, so the conditions of (iii)
read $\tilde n(\sigma_{\pi(1)})=\tilde n(\sigma_{\pi(2)})$ for all $\pi$, and $\Xi=\Z(1,1,1)=\Z\psi_0$; hence
$\rank T_X=2$, and $\psi_0$ corresponds to the relation $N_{E/F}(\alpha)=1$.  For $e=1$, $h=d_0=2$ and the
Picard number is $22-2re=16$.  The weights $\pm\psi_0$ need at least three factors $P_{\chi_\sigma}$, so they
first occur in $P^{\otimes3}$: the tensors $v_{\pi(1)}\otimes v_{\pi(2)}\otimes v_{\pi(3)}$, $v_i\in
P_{\chi_{\sigma_i}}$, $\pi\in S_3$, and their conjugates span a space of dimension $6+6=12$; its
antisymmetric part has dimension $2$, one line for the exterior cube of the three weight lines
$P_{\chi_{\sigma_i}}$ and one for that of their conjugates.

For the instance: $\theta^3-4\theta-1$ has discriminant $229$, a prime, so $E_0$ is not Galois and
$\Gamma=S_3\times\langle c\rangle$.  Modulo $7$, $x^3-4x-1=(x-3)(x^2+3x+5)$ with the quadratic factor
irreducible (its discriminant $-11\equiv3$ is not a square modulo $7$), and $7\equiv3\bmod4$ is inert in $F$.
Put $\beta=a+bi$ with $a=-1-\theta+\theta^2$, $b=-1-\theta+2\theta^2$, and $\alpha=\beta/\bar\beta$.  Then
$N_{E/E_0}(\beta)=a^2+b^2$ has norm $7^4$ over $\Q$ and is prime to the prime of $E_0$ of residue degree $1$
over $7$, which is inert in $E$; so $(\beta)$ is supported on the two primes $\mathfrak q$, $\bar{\mathfrak q}$
of $E$ above the prime of $E_0$ of residue degree $2$, which splits in $E$ because $i$ lies in its residue
field $\F_{49}$.  The characteristic polynomial of $\alpha$ is $Q$; it is palindromic and irreducible over
$\Q$, the $7$-adic valuations of its coefficients are $(0,-2,-4,-4,-4,-2,0)$, all denominators are powers
of $7$, and its roots have absolute value $1$ and are not $\pm1$.  So $\alpha$ is a unit outside $7$, of
absolute value $1$ everywhere, not integral, and $(\beta)$ is $\mathfrak q^2$ or $\bar{\mathfrak q}^2$: the
valuations of the conjugates of $\alpha$ are $(-2,-2,0,0,2,2)$, giving the stated slopes for $q=7^4$.  The two
roots of negative valuation are the images of one element of $E_{\mathfrak q}\cong\Q_{49}$ under its two
embeddings, so $d_0=2=h$ and $e=1$.  $N_{E/F}(\beta)=49$, so $N_{E/F}(\alpha)=1$.  The subfields of $E$ are
$\Q$, $F$, $E_0$ and $E$, and $\alpha^M$ is neither real nor in $F$ (otherwise $\sigma_1(\alpha)$,
$\sigma_2(\alpha)$, $\sigma_3(\alpha)$ would differ by roots of unity and have equal valuations), so
$\Q(\alpha^M)=E$ for all $M$.  The last sentence is (Ex).
\end{proof}

\subsection{Lifts, and the Tate conjecture for powers}
\label{L0072}

We use the following results of Ito, Ito and Koshikawa \cite{IIK21}.

\smallskip
\noindent(I1) For every K3 surface $X_0$ over $\F_q$, of any height and in any characteristic, the
$\ell$-adic and the crystalline cycle class maps of $X_0\times X_0$ are surjective onto the Tate classes,
in every codimension \cite[Thm.~1.5 = Thm.~10.1]{IIK21}.

\smallskip
\noindent(I2) For $(X_0,\cL)$ quasi-polarized of finite height, corresponding to a point of the smooth
locus $\mathsf M^{\mathrm{sm}}_{2d}$, there are, after a finite extension of $\F_q$, maximal tori
$T_1,\dots,T_n$ of a group $I$ over $\Q$ with $I(\Q)\subset(\End(A_{\Fpbar})\otimes\Q)^\times$, $A$ the
Kuga--Satake abelian variety, such that the images of the $T_j(\Q)$ span the Frobenius-equivariant
endomorphisms of $V_\ell$, the orthogonal of $\Pic(\overline X_0)\otimes\Q_\ell$ in
$H^2(\overline X_0,\Q_\ell(1))$, and $\Pic\otimes V_\ell$ has no Frobenius invariants
\cite[Lemmas~10.12, 10.9(2)]{IIK21}; and for each $j$ there are a finite extension $K_j$ of $W(\Fpbar)[1/p]$,
in general ramified, and a quasi-polarized K3 surface $(\mathcal X_j,\cL_j)$ over $\cO_{K_j}$ lifting
$(\overline X_0,\cL)$, with CM generic fibre, such that every element of $T_j(\Q)$ acts on
$P^2_B(\mathcal X_{j,\C},\Q(1))$ by a Hodge isometry, compatibly with its action on
$P^2(\overline X_0,\Q_\ell(1))$, and comes from an element of $\End(A_{\tilde s_j})\otimes\Q$, where the lift
is an $\cO_{K_j}$-point $\tilde s_j$ of $\widetilde{\mathsf M}_{2d}$ \cite[Thm.~1.7 = Thm.~9.7, \S10.5,
Lemma~9.6]{IIK21}.

\smallskip
\noindent(I3) A Hodge isometry $H^2_B(S,\Q)\to H^2_B(S',\Q)$ between projective K3 surfaces is the class of
an algebraic cycle on $S\times S'$ \cite[Thm.~10.13]{IIK21}, after Mukai and Buskin.

\smallskip
\noindent(I4) K3 surfaces with CM are defined over number fields \cite[Prop.~9.1, Remark~9.2]{IIK21}.  On
$X_0\times X_0$, the rank of the group $N^2$ of codimension-two cycles modulo numerical equivalence is the
dimension of the space of Tate classes, $\ell$-adic and crystalline \cite[Lemma~10.4]{IIK21}.

\smallskip
\noindent(SP) \emph{Specialization of cycles.}  For $\mathcal Y$ a smooth proper scheme over $\cO_K$ there is a
specialization map on cycles with rational coefficients, $z\mapsto(\text{closure of }z)\cdot Y_0$, defined over
any discrete valuation ring and compatible with flat pull-back and proper push-forward
\cite[Tags~0H4H, 0H4L, 0H4M]{Stacks}; only its effect on cohomology classes is used below, and at that level the
compatibilities with exterior and intersection products and with composition of correspondences follow from the
next clause and those of $\mathrm{BO}$ (see (SP$_{\mathrm{cl}}$)); the crystalline class of the
specialization is the $\mathrm{BO}$-image of the de~Rham class of $z$, by (cris)(b), (c), (dR)(c) and
\cite[Cor.~11.6]{IIK21}, and it is the class of (G), by the argument of the proof of
Lemma~\ref{L0059}(1).

\begin{lemma}\label{L0073}
Let $k$ be a perfect field of characteristic $p>2$, $X_0$ a K3 surface over $k$ of finite height $h$,
and $\xi_0\in\Pic(X_0)$ a quasi-polarization of degree $2d$ that is primitive in $\Pic(X_0\otimes\bar k)$
(for $k$ finite this is primitivity in $\Pic(X_0)$).  Then $c_{1,\dR}(\xi_0)\notin F^2H^2_\dR(X_0/k)$.
Hence the deformation functor of $(X_0,\xi_0)$ is formally smooth over $W(k)$, and the point of
$\mathsf M_{2d}$ given by $(X_0\otimes\bar k,\xi_0)$ lies in the smooth locus $\mathsf M^{\mathrm{sm}}_{2d}$
of $\mathsf M_{2d,\Z_{(p)}}$ over $\Z_{(p)}$.
\end{lemma}

\begin{proof}
We may replace $k$ by an algebraic closure: the height, $c_{1,\dR}$ and $F^2$ are compatible with this
base change, and primitivity is assumed in $\Pic(X_0\otimes\bar k)$, which is what $\mathsf M_{2d}$
requires.  Write $W=W(k)$, $\sigma$ for its Frobenius, $H=H^2_\cris(X_0/W)$, $\varphi$ for the crystalline
Frobenius (the $\sigma$-linear endomorphism induced by the absolute Frobenius $F_{X_0}$) and $\bar\varphi$ for
its reduction modulo $p$.  We use:
\begin{enumerate}[label=(\alph*)]
\item $H$ is a free $W$-module of rank $22$ and $H^3_\cris(X_0/W)=0$
  \cite[II, \S7.2, p.~653]{Ill79}; so the universal coefficient sequence \cite[II, (4.9.1)]{Ill79}
  gives $H/pH\cong H^2_\dR(X_0/k)$, compatibly with Frobenius and with cup products, and the
  reduction of $c_{1,\cris}(\cL)$ is $c_{1,\dR}(\cL)$.
\item The cup product $\langle\ ,\ \rangle\colon H\times H\to H^4_\cris(X_0/W)=W$ is perfect
  \cite[II, proof of Prop.~5.21.3]{Ill79}, and $\langle\varphi a,\varphi b\rangle=p^2\sigma\langle
  a,b\rangle$.
\item $(H,\varphi)$ is an $F$-crystal whose Newton slopes are $1-1/h$, $1$, $1+1/h$ with
  multiplicities $h$, $22-2h$, $h$ \cite[II, \S7.2(a), p.~653]{Ill79}.
\item $H^2_\dR(X_0/k)$ has rank $22$ with a perfect pairing and Hodge filtration
  $0=F^3\subset F^2\subset F^1=(F^2)^\perp\subset F^0$, $F^2$ a line, and $c_{1,\dR}(\xi_0)\in F^1$
  \cite[\S2.4, p.~9]{MP15}; and $c_{1,\dR}(\xi_0)\neq0$ \cite[Thm.~2.8(3), p.~10]{MP15}.
\end{enumerate}

\emph{Step 1: $\ker\bar\varphi=F^1$, and the Hodge slopes $a_1\le a_2\le\dots$ of $(H,\varphi)$ satisfy
$a_1=0<1\le a_2$.}  The pull-back $F_{X_0}^*$ on the de~Rham complex is zero in degrees $\ge1$, since
$F_{X_0}^*(g\,df)=g^p\,d(f^p)=0$.  So on $H^2_\dR$ it factors through the map $H^2_\dR(X_0/k)\to
H^2(X_0,\cO_{X_0})$ induced by $\Omega^\bullet\to\cO_{X_0}$, whose kernel is the image of
$H^2(X_0,\Omega^{\ge1})$, that is $F^1$.  Hence $F^1\subset\ker\bar\varphi$ and $\operatorname{rank}\bar\varphi
\le22-\dim F^1=1$.  By the definition of Hodge slopes by elementary divisors \cite[\S1.2]{Kat79},
$\operatorname{rank}\bar\varphi$ is the number of Hodge slopes equal to $0$; so $a_2\ge1$.  By Mazur's
inequality \cite[Thm.~1.4.1]{Kat79} at the abscissa $1$, $a_1\le1-1/h<1$, so $a_1=0$.  Hence
$\operatorname{rank}\bar\varphi=1$ and $\ker\bar\varphi=F^1$, both having dimension $21$.

\emph{Step 2: $F^2$ is the image of $\{y\in H:\varphi(y)\in p^2H\}$.}  For $b\in H$ the map
$a\mapsto\sigma^{-1}\langle\varphi a,b\rangle$ is $W$-linear, so by (b) there is a unique $Vb\in H$ with
$\langle a,Vb\rangle=\sigma^{-1}\langle\varphi a,b\rangle$ for all $a$.  Then $\langle\varphi a,\varphi
Vb\rangle=p^2\langle\varphi a,b\rangle$ for all $a$, and $\varphi(H)$ has full rank, so $\varphi V=p^2$.
Modulo $p$, $\langle\bar a,\bar V\bar b\rangle=\sigma^{-1}\langle\bar\varphi\bar a,\bar b\rangle$, and the
pairing on $H/pH$ is perfect.  Hence $\operatorname{im}\bar V\subset(\ker\bar\varphi)^\perp$ and
$\ker\bar V=(\operatorname{im}\bar\varphi)^\perp$, so $\operatorname{rank}\bar V=\operatorname{rank}
\bar\varphi=1=\dim(\ker\bar\varphi)^\perp$ and, by Step~1 and (d),
\[
  \operatorname{im}\bar V=(\ker\bar\varphi)^\perp=(F^1)^\perp=F^2 .
\]
Every $Vb$ satisfies $\varphi(Vb)=p^2b$; conversely, if $\varphi(y)=p^2b$ then $\varphi(y)=\varphi(Vb)$, so
$y=Vb$, $\varphi$ being injective.  So $\{y:\varphi(y)\in p^2H\}=V(H)$, which proves the claim.

\emph{Step 3: the decomposition.}  By (c), the Newton polygon passes through $(h,h-1)$ and changes slope
there.  By Step~1 the Hodge polygon at $h$ is $a_1+\dots+a_h\ge h-1$, and it lies below the Newton
polygon \cite[Thm.~1.4.1]{Kat79}; so $(h,h-1)$ is a break-point of the Newton polygon lying on the
Hodge polygon.  By the Newton--Hodge decomposition \cite[Thm.~1.6.1]{Kat79} there is a decomposition of
$F$-crystals $H=H_<\oplus H_\ge$, where $H_<$ has rank $h$ and all Newton slopes $1-1/h$, and $H_\ge$
has Hodge slopes $a_{h+1},\dots,a_{22}\ge a_2\ge1$, so that $\varphi(H_\ge)\subset pH_\ge$
\cite[1.2.1]{Kat79}.

\emph{Step 4: conclusion.}  Let $x=c_{1,\cris}(\xi_0)\in H$.  Since $F_{X_0}^*\xi_0=\xi_0^{\otimes p}$
and $c_{1,\cris}$ is additive and functorial, $\varphi(x)=px$.  Write $x=x_<+x_\ge$; then
$\varphi(x_<)=px_<$.  If $x_<\neq0$, let $N=W[1/p]\,x_<\cap H_<$, a saturated rank-one
sub-$F$-crystal, $N=Wy$ with $\varphi(y)=puy$ for a unit $u\in W^\times$, so that $N$ has slope $1$; the
quotient $H_</N$ is an $F$-crystal, and by \cite[Lemma~1.3.4]{Kat79} the Newton slopes of $H_<$ are those of
$N\oplus H_</N$, which include $1$.  This contradicts Step~3, so $x\in H_\ge$.  Suppose
$c_{1,\dR}(\xi_0)=\bar x\in F^2$.  By Step~2, $x=y+pz$ with $\varphi(y)=p^2b$, $b,z\in H$; then
$px=\varphi(x)=p^2b+p\varphi(z)$, so $x=pb+\varphi(z)$.  Projecting to $H_\ge$, which commutes with $\varphi$,
gives $x\in pH_\ge+\varphi(H_\ge)\subset pH$, so $c_{1,\dR}(\xi_0)=0$, contradicting (d).  Hence
$c_{1,\dR}(\xi_0)\notin F^2$.

\emph{Smoothness.}  By \cite[Thm.~2.8(3)]{MP15}, $\mathrm{Def}_{(X_0,\xi_0)}$ is formally smooth over
$W(k)$, of relative dimension $19$ by \cite[Thm.~2.8(1), (2)]{MP15}.  For a K3 surface the
quasi-polarized deformations over local Artinian $W(k)$-algebras with residue field $k$ are the
deformations of the pair (nefness, bigness, primitivity and degree are conditions on the closed fibre),
and they have no infinitesimal automorphisms, $H^0(X_0,T_{X_0})=H^0(X_0,\Omega^1_{X_0})=0$
\cite[II, \S7.2]{Ill79}.  So for an \'etale chart $U\to\mathsf M_{2d,\Z_{(p)}}$ and a point $u\in U(k)$
over $(X_0,\xi_0)$, the complete local ring of $U_{W(k)}$ at $u$ pro-represents
$\mathrm{Def}_{(X_0,\xi_0)}$ and is $W(k)[[t_1,\dots,t_{19}]]$.  Hence $U_{W(k)}$ is flat over $W(k)$ at
$u$ and its special fibre is regular, so smooth, at $u$ ($k$ being perfect); so $U_{W(k)}$ is smooth over
$W(k)$ at $u$ \cite[Tag~00TF]{Stacks}, and $U$ is smooth over $\Z_{(p)}$ at the image of $u$
\cite[Tag~02V4]{Stacks}.  This is the deduction of \cite[Cor.~2.9(1)]{MP15} from
\cite[Thm.~2.8]{MP15}, and its converse is used in \cite[\S6.1]{IIK21}.
\end{proof}

\begin{lemma}\label{L0074}
Let $\mathsf N$ be an algebraic space or a Deligne--Mumford stack, locally of finite type over $\Z_{(p)}$, $K$ a
complete discretely valued field of characteristic $0$ whose residue field is algebraically closed of
characteristic $p$, and $t\in\mathsf N(\cO_K)$ such that, for some (equivalently every) \'etale chart $U\to\mathsf N$ by a scheme,
the points of $U$ over the image of $\Spec K$ have number fields as residue fields.  Then there are a
number field $F'\subset K$ and an $\cO_{F',(w)}$-point $t'$ of $\mathsf N$, where $\cO_{F',(w)}=F'\cap\cO_K$, whose
base change to $\cO_K$ is $t$.  This applies to $\mathsf N=\mathsf M^{\mathrm{sm}}_{2d,K^p_0,\Z_{(p)}}$ (an
algebraic space) and to $\widetilde{\mathsf M}_{2d}$ (a Deligne--Mumford stack), and to every $t$ whose generic
fibre is a K3 surface with CM.
\end{lemma}

\begin{proof}
Let $U\to\mathsf N$ be an \'etale chart by a scheme.  The hypothesis does not depend on the chart: if $u\in U$ and
$u'\in U'$, for two such charts, lie over the same point of $\mathsf N$, a point of an \'etale chart by a scheme of the
algebraic space $U\times_{\mathsf N}U'$ lies over both, and its residue field is a finite extension of each of theirs,
so the residue field of $u$ is a number field if and only if that of $u'$ is.  Its pull-back along $t$ is an algebraic space
\'etale and surjective over $\Spec\cO_K$; an \'etale chart of it by a scheme has a point over the closed
point, whose residue field is that of $\cO_K$, and $\cO_K$ being henselian there is a section through it
\cite[Tag~04GG]{Stacks}.  So $t$ lifts to $t_U\colon\Spec\cO_K\to U$; let $\Spec R\subset U$ be an affine open
containing its image, $R$ of finite type over $\Z_{(p)}$, so that $t_U$ is a ring map $R\to\cO_K$.  Its kernel
on the generic fibre is a prime $P$ of $R$ whose residue field $F'=\operatorname{Frac}(R/P)\subset K$ is the
residue field of a point of $U$ over the image of $\Spec K$, hence a number field.  The valuation of $K$ is
nontrivial on $F'$, since the residue characteristic is $p$, so it restricts to a discrete valuation $w$ of
$F'$, and the image of $R$ lies in $F'\cap\cO_K=\cO_{F',(w)}$, the local ring of $F'$ at $w$.  So $t_U$ factors
through $\Spec\cO_{F',(w)}$, and $t'$ is the composite with $U\to\mathsf N$.

For the last sentence: the moduli spaces are locally of finite type over $\Z_{(p)}$ \cite[\S5.1,
Prop.~5.1]{IIK21}, \cite[Prop.~2.2, Prop.~2.11]{MP15}; and if the generic fibre has CM, the hypothesis holds:
by the proof of \cite[Prop.~9.1]{IIK21} (applied after any embedding $K\hookrightarrow\C$, the image being the
same point) the image of a CM point in the canonical model of the Shimura variety has a number field as
residue field, and the charts of $\widetilde{\mathsf M}_{2d,\Q}$ and of
$\mathsf M^{\mathrm{sm}}_{2d,K^p_0,\Q}$ map to it by composites of \'etale and finite morphisms of finite type
over $\Q$ (the level covers, the Kuga--Satake morphism \cite[Prop.~5.2]{IIK21}, and \cite[Prop.~4.6]{IIK21}).
\end{proof}

\begin{lemma}\label{L0075}
Let $A$ be a complete noetherian local ring, $\mathcal X$ a proper flat algebraic space over $A$ whose
closed fibre $X_0$ is a scheme, and $\cL$ an invertible sheaf on $\mathcal X$ whose restriction to $X_0$
is ample.  Then $\mathcal X$ is a projective $A$-scheme and $\cL$ is ample on it.
\end{lemma}

\begin{proof}
Let $\mathfrak m$ be the maximal ideal and $X_n=\mathcal X\otimes_AA/\mathfrak m^{n+1}$.  Each $X_n$ is a
nilpotent thickening of the scheme $X_0$, hence a scheme \cite[Tag~07VV]{Stacks}, and $\cL|_{X_n}$ is
ample, ampleness being detected on $X_0$ \cite[Tag~0B5V]{Stacks}.  By Grothendieck's algebraization
theorem \cite[Tag~089A]{Stacks} the formal scheme $(X_n)_n$ with $(\cL|_{X_n})_n$ is the completion of
a projective $A$-scheme $P$ with an ample invertible sheaf.  The isomorphism $\widehat P\cong\widehat{\mathcal
X}$ is a closed formal subspace of $(\mathcal X\times_AP)^\wedge$, its graph; by Grothendieck's existence theorem
for the proper algebraic space $\mathcal X\times_AP$ \cite[Tag~08BE]{Stacks} it is the completion of a closed
subspace $\Gamma$, whose projections to $\mathcal X$ and to $P$ are proper with isomorphic completions along the
closed fibres.  The locus over which a proper morphism fails to be an isomorphism is closed and misses the
closed fibre, and a nonempty closed subset of a space proper over $A$ meets the closed fibre; so both
projections are isomorphisms, $\mathcal X\cong P$, and $\cL$ corresponds to the ample sheaf of $P$, an
invertible sheaf being determined by its completion \cite[Tag~08BE]{Stacks}.
\end{proof}

\smallskip
The norm-one torus $U_E$ of a CM field $E$ (the kernel of the norm from $\mathrm{R}_{E/\Q}\Gm$ to
$\mathrm{R}_{E^+/\Q}\Gm$, $E^+$ the totally real subfield) acts on the transcendental part
$P_{\mathrm{trc}}=\ker Q(\varphi_X)$ of $P$, an $E$-module through $\Q[\varphi_X]$, by scalars, and trivially
on $P_0$.  Over $\Omega$ it acts on $P_{\chi_\sigma}$ through $\sigma$, so its image is $Z$: $U_E$ is a
$\Q$-form of $Z$, acting on $P$ through $\Q[\varphi_X]$.  In particular the projector onto the $Z$-invariants
of a tensor construction on $P$ is defined over the coefficient field of the cohomology and commutes with
Frobenius.

\begin{proposition}\label{L0076}
Let $X'$ be a K3 surface over $k_0$ with good reduction at $v$ whose special fibre, over $\Fpbar$, is
$\overline X_0$, of finite height.  Let $G'=\MT(H^2(X')(1))$, transported to $H^2_\cris(X_0)(1)\otimes\Cp$
by $\mathrm{BO}_{X'}$, and let $Z$ act on $H^2_\cris(X_0)(1)\otimes\Cp$ as on $P$ and trivially on the
$T_X$-invariants.  Then $Z\subset G'$.  Hence the $\mathrm{BO}$-image of every Hodge class on every power
of $X'$ is $Z$-invariant, and no class of nonzero $Z$-weight is the specialization of a Hodge class on a
power of one K3 lift of $\overline X_0$.  In particular $G'=T_X$ is possible only if $e=1$ and
$\Xi(X_0)=0$.
\end{proposition}

\begin{proof}
\emph{Step 1: $T_X\subset G'$.}  By Theorem~\ref{L0035}(1), the Frobenius matrix of $h^2(X')(1)$ lies
in $G'(K)$; so the transported $G'$, which is Zariski closed, contains $\varphi_X$ and its powers, hence
$T_X$.

\emph{Step 2: the shape of $G'$.}  $H^2(X')(1)=N'\oplus T'$, with $N'=\operatorname{NS}(X')_\Q$ and $T'$ the
transcendental part; $H^2(1)$ has weight $0$, so $G'$ is the Hodge group, which by (Z) acts trivially on
$N'$ and, over $\Cp$, is $\prod_\tau\mathrm{SO}(T'_\tau)$ ($E'$ totally real) or the group of
$b$-preserving elements of $\prod_\tau\GL(T'_\tau)$ ($E'$ CM).

\emph{Step 3: $Z\subset G'$.}  $T_X\subset G'$ preserves each $T'_\tau$ and fixes $N'$, so each $T_X$-weight
space is the sum of its intersections with $N'$ and the $T'_\tau$, and $N'$ lies in the $T_X$-invariants.
An element $z\in Z$ acts on each weight space by a scalar and trivially on the invariants, so it preserves
each $T'_\tau$, fixes $N'$ and preserves $b$.  In the CM case this says $z\in G'$.  In the totally real case
$z|T'_\tau\in\mathrm O(T'_\tau)$ for each $\tau$, and $Z$ is connected, so $z\in\prod_\tau\mathrm{SO}(T'_\tau)
=G'$.

\emph{Consequences.}  A Hodge class on a power of $X'$ is fixed by $G'$ in de~Rham cohomology, so its
$\mathrm{BO}$-image is fixed by the transported $G'$, hence by $Z$.  If $G'=T_X$, then $Z=T_X$, so $\Xi=0$.
Then $G'$ is a torus whose characters on $T'\otimes k_0$ have the multiplicities of those of $T_X$, each
equal to $e$ (Theorem~\ref{L0070}(ii)), the transport being an isomorphism of representations (the weight multiplicities of the $\Q$-torus $G'$
on $T'$ are the same over $\C$ and over $\Cp$).  The
Hodge cocharacter $\mu$ of $X'$ factors through $G'_\C$, so $\mu(z)$ acts by a scalar on each weight space of
$G'$, and the line $H^{1,-1}$, the eigenspace of $\mu(z)$ for $z^{-1}$, is a sum of weight spaces of $G'$ on
$T'_\C$.  So $e$ divides $1$.
\end{proof}

\begin{corollary}\label{L0077}
Let $X_0$ be a K3 surface of finite height over $\F_q$.  For every $n$ and $j$, a Tate class in
$H^{2j}(\overline X_0^{\,n})(j)$, $\ell$-adic for $\ell\ne p$ or crystalline (Tate classes: $\varphi x=p^jx$
over some $\F_{q^r}$; cycle classes as in (I1)), whose components of nonzero
$Z$-weight vanish is a linear combination of classes of algebraic cycles, namely of exterior products of
divisors, of cycles on $\overline X_0\times\overline X_0$, and of diagonal and point classes, permuted.  In
particular, if $\Xi(X_0)=0$ (for instance if $d_0=1$, if $r\le2$, or if $E$ is Galois over $\Q$), the Tate
conjecture holds for all powers of $X_0$.
\end{corollary}

\begin{proof}
Theorem~\ref{L0070} concerns the Frobenius eigenvalues, so it holds verbatim for
$H^2(\overline X_0,\Q_\ell(1))\otimes\overline\Q_\ell$ and for $H^2_\cris\otimes\Cp$, with the same weights and
the same torus $Z$.  A Tate class $c$ is fixed by a power of Frobenius, hence by $T_X$, the identity
component of the Zariski closure of the powers of $\varphi_X^m$ being $T_X$ for every $m\ge1$.  Its
$Z$-invariant component $c_0$ is a Tate class, the projector onto the $Z$-invariants being defined over the
coefficient field and commuting with Frobenius (the paragraph before Proposition~\ref{L0076}); by
hypothesis $c=c_0$.  Through the K\"unneth formula and $H^2(1)=\Q c_1(\xi_0)\oplus P$, the $Z$-invariants of
$H^{2j}(\overline X_0^{\,n})(j)$ are, by Theorem~\ref{L0070}(v), spanned over the algebraic closure of
the coefficient field by permuted products of $T_X$-invariants of degree $1$ and $2$, that is, of Tate
classes on $\overline X_0$ and on $\overline X_0\times\overline X_0$ over a finite extension of $\F_q$, and of
unit and point classes.  By (I1) these are combinations of classes of algebraic cycles; the case of divisors
follows from codimension $1$ on $X_0\times X_0$ through $\mathrm{pr}_1^*$ and
$\mathrm{pr}_{1*}(\,\cdot\,\cup\mathrm{pr}_2^*[\mathrm{pt}])$.  Exterior products and permutations of
algebraic classes are algebraic.  Finally, let $W$ be the span, over $\Q_\ell$ (respectively $\Qp$), of the
classes of algebraic cycles inside the space $V_T$ of Tate classes over the same field; since $V_T\otimes\Omega
\to H\otimes\Omega$ is injective, $(W\otimes\Omega)\cap V_T=W$, so $c$ lies in $W$.  No comparison with
characteristic $0$ and no marking is used.
\end{proof}

\begin{remark}\label{L0078}
For ordinary $X_0$, Corollary~\ref{L0077} for all powers is a theorem of Zarhin
\cite[Remark~1.6(4)]{IIK21}; Yu and Yui proved the Tate conjecture for $X_0\times X_0$ under conditions
on the characteristic polynomial of Frobenius \cite[Remark~1.6(5)]{IIK21}.  For supersingular $X_0$,
which has no transcendental part, the Tate conjecture for all powers is
\cite[Lemma~10.7 and Remark~10.8]{IIK21}.
\end{remark}

\subsection{Berthelot--Ogus isomorphisms in families}
\label{L0079}

In this subsection, up to Theorem~\ref{L0086}, $p$ is any prime, $k$ is a perfect field of
characteristic $p$, $W=W(k)$, $K_0=W[1/p]$, and $R=W[[t_1,\dots,t_n]]$.  An \emph{$\cO_L$-point} of $\Spf R$
is a continuous $W$-algebra map $y\colon R\to\cO_L$, where $L/K_0$ is finite with residue field $k$; we write
$a=y(t)$ and $e(L)$ for the absolute ramification index of $L$.  A \emph{smooth proper formal family} over
$\Spf R$ is a compatible system $\mathfrak Y=(\mathfrak Y_m)_m$ of smooth proper schemes over $R/\mathfrak
m^m$, with closed fibre $Y_0$ over $k$.  It satisfies \emph{(Fr)} if every $H^j_\cris(Y_0/W)$ is a free
$W$-module and every $H^j_\dR(\mathfrak Y_m/(R/\mathfrak m^m))$ is free and commutes with base change.  Fix
$i$; then $H=\varprojlim_mH^i_\dR(\mathfrak Y_m/(R/\mathfrak m^m))$ is free over $R$ and carries the
Gauss--Manin connection $\nabla$ \cite{KO68}.  Put $H_0=H^i_\cris(Y_0/W)$.  For an $\cO_L$-point $y$, let
$\mathfrak Y_y=\mathfrak Y\mathbin{\widehat\times}_{R,y}\cO_L$, a smooth proper formal $\cO_L$-scheme with closed
fibre $Y_0$, and $\mathrm{BO}_y\colon H\otimes_{R,y}L\to H_0\otimes_WL$ its Berthelot--Ogus isomorphism
\cite[(2.4)]{BO83}.  We use the following inputs.

\smallskip
\noindent(BO$'$) \emph{The construction of Berthelot and Ogus.}  Let $S$ be a noetherian scheme of
characteristic $p$, $S\hookrightarrow T$ a PD-immersion into a formal scheme $T$ with $p$-torsion-free
structure sheaf, and $S_0\hookrightarrow S$ a closed immersion defined by a nilpotent ideal.  For two smooth
proper deformations $X$, $X''$ over $S$ of a smooth proper $Z_0$ over $S_0$ there is a canonical isomorphism
$\delta_{X,X''}\colon R\Gamma_\cris(X''/T)\otimes^{\mathbf L}\Q\to R\Gamma_\cris(X/T)\otimes^{\mathbf L}\Q$,
satisfying the cocycle rule \cite[(2.1), (2.2), pp.~167--168]{BO83}.  It is constructed as follows
\cite[p.~168]{BO83}: for $n$ large, the $n$-th power of the absolute Frobenius of $S$ factors as
$F^n_S=j\circ\rho^{(n)}$ with $\rho^{(n)}\colon S\to S_0$ and $j$ the closed immersion, $X^{(n)}=\rho^{(n)*}Z_0
=X''^{(n)}$, and
\[
  \delta_{X,X''}=F^{(n)*}_{X/S}\circ\rho^{(n)*}(\mathrm{id})^*\circ\bigl(F^{(n)*}_{X''/S}\bigr)^{-1},
\]
independent of $n$, where $F^{(n)}$ is the $n$-fold relative Frobenius, which induces an isogeny on
crystalline cohomology \cite[(1.3), p.~162]{BO83}.  Neither (2.1) nor (2.2) asks $T$ to be noetherian
\cite[pp.~162, 167]{BO83}.  For a smooth proper formal scheme $\mathbf X$ over a complete discrete valuation
ring $V$ of mixed characteristic with residue field $k$, with $S=\Spec V/p$, $T=\Spf V$ and $\overline
X_0=X_0\times_kS$, the Berthelot--Ogus isomorphism of (BO) is $(2.4.3)^{-1}\circ\delta_{\overline
X_0,X}\circ(2.4.4)$ after $\otimes\Q$, with $(2.4.4)\colon R\Gamma(\mathbf X,\Omega^\bullet)\cong
R\Gamma_\cris(X/T)$ and $(2.4.3)\colon R\Gamma_\cris(X_0/W)\otimes^{\mathbf L}_WV\cong
R\Gamma_\cris(\overline X_0/T)$ \cite[(2.4), pp.~169--170]{BO83}; for $V=W$ it is the classical
identification \cite[(2.6)(ii), p.~171]{BO83}.  The extension of these maps along a PD-morphism of data
satisfies the properties of (2.1) and (2.2) \cite[(2.3)(i), p.~169]{BO83}.

\smallskip
\noindent(Cr) \emph{Crystalline cohomology.}  Let $T$ be a $p$-adic PD-thickening as in (BO$'$).
\begin{enumerate}[label=(\alph*)]
\item For a smooth proper formal lift $\mathbf X$ over $T$ of a smooth proper $X$ over $S$,
  $R\Gamma(\mathbf X,\Omega^\bullet_{\mathbf X/T})\cong R\Gamma_\cris(X/T)$ \cite[(2.4.4), p.~170]{BO83};
  in the affine case this is \cite[Prop.~60.21.3, Lemma~60.21.4 (Tags~07LG, 07LH)]{Stacks}.
\item For a PD-morphism $T'\to T$ covering $S'\to S$ there is a base-change isomorphism
  $b_Z\colon R\Gamma_\cris(Z/T)\otimes^{\mathbf L}_{\cO_T}\cO_{T'}\cong R\Gamma_\cris(Z\times_SS'/T')$, natural in
  $Z$ for $S$-morphisms \cite[pp.~166, 170; (2.3)(i)]{BO83}, \cite[Remark~60.24.9 (Tag~07MU)]{Stacks}.
\item Crystals on $X/T$, for $X$ affine embedded in a smooth $T$-scheme $P$, are equivalent to modules over the
  $p$-adically completed PD-envelope $D$ of $X$ in $P$ with an integrable, topologically quasi-nilpotent
  connection, equivalently with an HPD-stratification over the PD-envelope $D(1)$ of $X$ in $P\times P$, and
  morphisms of crystals to horizontal maps; the stratification is the Taylor series of the connection,
  $c(m\otimes1)=\sum_K\theta_K(m)\otimes\prod_i\xi_i^{[k_i]}$ with $\xi_i=x_i\otimes1-1\otimes x_i$, $\nabla(m)=
  \sum_i\theta_i(m)\,dx_i$ and $\theta_K=\prod_i\theta_i^{k_i}$ \cite[Lemma~60.17.3, Prop.~60.17.4 (Tags~07JG,
  07JH)]{Stacks}.
\item For a smooth proper family over a smooth formal $W$-scheme, the connection that the crystal
  $R^if_{\cris*}\cO$ induces on the de~Rham cohomology of a smooth lift is the Gauss--Manin connection (in the
  sense of \cite{KO68}); this is due to Berthelot \cite{Ber74}; see also \cite[\S7]{Kat73D}, over smooth
  affine $W$-schemes, for families with geometrically connected fibres and locally free de~Rham cohomology.  Over the
  rings $D_e$ of Lemma~\ref{L0080}, for smooth proper formal families over $\Spf W[[t_1,\dots,t_n]]$ satisfying (Fr) that need not be completions of
  algebraic ones, it is Lemma~\ref{L0082} below; for the universal formal deformation of a K3 surface over $\Spf
  W[[T_1,\dots,T_r]]$, $p\ge3$ and $i=2$, it is stated in \cite[p.~498]{LZ19}, the Gauss--Manin connection there being that of \cite[Cor.~2.3]{Del81}, as in
  \cite[p.~489]{LZ19}, and the crystal that of \cite[Ch.~V, Prop.~3.6.4]{Ber74}, as in \cite[p.~457]{LZ19}.
\end{enumerate}

\smallskip
\noindent(PD) \emph{Divided-power envelopes.}  The PD-envelope of a regular sequence $(s_1,\dots,s_n)$ in
$W[s]$, compatible with the divided powers of $pW$, is the divided-power algebra $W\langle s\rangle$;
PD-envelopes commute with flat base change; and they have the universal property for PD-morphisms
\cite[Tags~07KE, 07HD, 07H9]{Stacks}; see also \cite[I, \S\S2--3]{Ber74}.

\begin{lemma}\label{L0080}
Let $e\ge1$, $s_i=t_i^e$, and for $m\in\mathbf N^n$ put $s^{[m]}=\prod_is_i^{m_i}/m_i!$.  Let $D_e^{\mathrm{alg}}
=\bigoplus_{0\le r_i<e,\,m\in\mathbf N^n}W\,t^rs^{[m]}\subset K_0[t]$, and $D_e$ its $p$-adic completion.
\begin{enumerate}[label=(\arabic*)]
\item $D_e^{\mathrm{alg}}$ is the PD-envelope of $W[t]$ along $(s_1,\dots,s_n)$, compatible with the divided
  powers of $pW$; $D_e$ is $p$-torsion-free, and the map $D_e\to K_0[[t]]$ given by the series is injective.
\item The ideal $\bar I=pD_e+(s^{[m]}:|m|\ge1)$ carries the divided powers $z\mapsto z^j/j!$, compatible with
  those of $p$, and $D_e/\bar I=k[t]/(t_1^e,\dots,t_n^e)$.  So $S_e=\Spec k[t]/(t^e)\hookrightarrow T_e=\Spf
  D_e$ is a PD-immersion into a formal scheme with $p$-torsion-free structure sheaf, and $S_0=\Spec
  k\hookrightarrow S_e$ is defined by the nilpotent ideal $(t)$.
\item $t\mapsto t$ defines a continuous ring map $R\to D_e$, which modulo $p^N$ factors through $R/\mathfrak
  m^M$ for some $M$.
\item The derivations $\partial_i=\partial/\partial t_i$ preserve $D_e$; if $f\in D_e[1/p]$ and $\partial_if=0$
  for all $i$, then $f\in K_0$.
\item For an $\cO_L$-point $y$ with $e(L)\le e$, evaluation at $a=y(t)$ is a continuous PD-morphism
  $y_D\colon(D_e,\bar I)\to(\cO_L,p\cO_L)$, the latter with its canonical divided powers; it is the unique
  continuous PD-morphism extending $y$, and it reduces to $k[t]/(t^e)\to\cO_L/p$, $t\mapsto\bar a$.  For
  $y=0$ it is a map $0_D\colon D_e\to W$.
\item Let $D_e(1)$ be the $p$-adic completion of the PD-envelope of $W[t,t']$ along $(t_i^e,t'_i-t_i)$,
  compatible with $p$.  With $\tau=t'-t$, it is free over $D_e$, topologically, on the $\tau^{[m]}$, and
  $p$-torsion-free; $p_1(f)=f(t)$ and $p_2(f)=f(t+\tau)$ are PD-morphisms $D_e\to D_e(1)$, both reducing to
  the identity of $k[t]/(t^e)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $W[t]$ is free over $W[s]$ on the $t^r$, $0\le r_i<e$; the PD-envelope of $(s)$ in $W[s]$ compatible with
$p$ is $W\langle s\rangle$, and PD-envelopes commute with flat base change (PD); so the envelope is $W[t]\otimes
_{W[s]}W\langle s\rangle=D_e^{\mathrm{alg}}$.  It is a free $W$-module, so its completion is $p$-torsion-free.
Since $t^rs^{[m]}=t^{r+em}/m!$ and each monomial $t^N$ arises from exactly one pair, $r=N\bmod e$ and
$m=\lfloor N/e\rfloor$, the coefficient of $t^N$ in the series of $\sum c_{r,m}t^rs^{[m]}$ is $c_{r,m}/m!$; so
the map to $K_0[[t]]$ is injective, and we identify $D_e$ with its image.

(2) For $z=pa+b$, $b$ in the PD-ideal, $z^j/j!=\sum_i(p^i/i!)a^ib^{[j-i]}$ with $p^i/i!\in\Zp$; these divided
powers are $p$-adically continuous.  The quotient is clear.

(3) For $N=r+em$, $t^N=m!\,t^rs^{[m]}\in m!\,D_e$, and $v_p(m!)\to\infty$ as $|N|\to\infty$; so modulo $p^N$
the monomials of large degree vanish.

(4) $\partial_i(t^rs^{[m]})=r_it^{r-\varepsilon_i}s^{[m]}+e\,t^rt_i^{e-1}s^{[m-\varepsilon_i]}$.  A series in
$K_0[[t]]$ all of whose partial derivatives vanish is constant, in characteristic $0$.

(5) Here $v_p(a_i)\ge1/e(L)\ge1/e$, so $v_p(a^{r+em}/m!)\ge\sum_i(m_i-v_p(m_i!))\ge0$; the coefficients of an
element of $D_e$ tend to $0$ $p$-adically and the evaluated monomials are integral, so the series converges, and
$y_D$ is a ring map, being evaluation of convergent series.  For $m_i\ge1$,
$v_p(a_i^{em_i}/m_i!)\ge m_i-(m_i-1)/(p-1)\ge1$, so $y_D(\bar I)\subset p\cO_L$; divided powers are $z^j/j!$ on
both sides, so they are preserved.  Uniqueness follows from the universal property (PD) and continuity, and
$y_D|_R=y$ since both are continuous and agree on $W[t]$.  The reduction is well defined because $\bar a^e=0$
in $\cO_L/p$.

(6) The envelope of $(s,\tau)$ in $W[t][\tau]$ is $D_e^{\mathrm{alg}}\langle\tau\rangle$ by (PD), free over
$D_e^{\mathrm{alg}}$ on the $\tau^{[m]}$.  For $p_2$: $(t_i+\tau_i)^e=s_i+w_i$ with $w_i=\sum_{j\ge1}\binom
ej\,j!\,t_i^{e-j}\tau_i^{[j]}$ in the PD-ideal, so $(s_i+w_i)^{[m]}=\sum_as_i^{[a]}w_i^{[m-a]}\in D_e(1)$.  Both
maps reduce to the identity since $\tau$ lies in the PD-ideal.
\end{proof}

The rings $D_e$ and $D_e(1)$ are not noetherian; (BO$'$) and (Cr)(a), (b) do not require $T$ to be
noetherian, and Berthelot and Ogus use non-noetherian PD-neighbourhoods in the same way \cite[p.~166]{BO83}.

\smallskip
\noindent(N) \emph{Comparison for an embedding.}  Let $(U\hookrightarrow T',\delta')$ be an affine PD-thickening with $p$
nilpotent, $X\to U$ smooth, separated and of finite type, $Q$ a smooth $T'$-scheme with a closed immersion $X\hookrightarrow Q$
over $U\hookrightarrow T'$, and $D_Q(X)$ the PD-envelope of $X$ in $Q$ compatible with $\delta'$.  There is a canonical
isomorphism $\mathrm{comp}_Q\colon R\Gamma(D_Q(X),\Omega^\bullet_{D_Q(X)/T'})\cong R\Gamma_\cris(X/T')$, compatible with
restriction to open subschemes of $X$ and natural for $T'$-morphisms $g\colon Q_1\to Q_2$ compatible with the embeddings:
$\mathrm{comp}_{Q_1}\circ g^*=\mathrm{comp}_{Q_2}$ \cite[Thm.~7.1]{BO78}.  In open form: by
\cite[Tag~07LM]{Stacks} the de~Rham complex $\Omega^\bullet_{X/T'}$ of $\cO_{X/T'}$ resolves it after
$Ru_{X/T',*}$; restricting to the object $(X,D_Q(X),\delta)$ of $\mathrm{Cris}(X/T')$, where the value of
$\Omega^\bullet_{X/T'}$ is $\Omega^\bullet_{D_Q(X)/T'}$, gives a morphism $\varphi_Q\colon
Ru_{X/T',*}\Omega^\bullet_{X/T'}\to\Omega^\bullet_{D_Q(X)/T'}$ in $D(X_{\mathrm{Zar}})$, as in
\cite[proof of Thm.~3.6]{BdJ11}.  It is an isomorphism, because on affine opens it is
\cite[Tags~07LG, 07LH]{Stacks}, and we put $\mathrm{comp}_Q=R\Gamma(\varphi_Q)^{-1}$.  A morphism $g$ as above
induces a morphism of objects $D_{Q_1}(X)\to D_{Q_2}(X)$ over $\mathrm{id}_X$, and restriction is functorial
in the object, so $g^*\circ\varphi_{Q_2}=\varphi_{Q_1}$ globally, which is the naturality.  If $Q$ is a lift of $X$, then $D_Q(X)=Q$
\cite[Tag~07H1]{Stacks} and $\mathrm{comp}_Q$ is the comparison of (Cr)(a), which holds in the same form over such $T'$
\cite[Thm.~7.1]{BO78}; in the affine case the comparison and its naturality in the
presentation are \cite[Prop.~60.21.3, Lemma~60.21.4 and its proof (Tags~07LG, 07LH)]{Stacks}.

\smallskip
\noindent(BC) \emph{Base change of a lift.}  For a PD-morphism $w\colon T''\to T'$ of thickenings of $U$ and a lift $Q$ over $T'$, the
base-change isomorphism of (Cr)(b), which holds in the same form for such thickenings \cite[7.8]{BO78}, \cite[Tags~07MS, 07MU]{Stacks}, corresponds under
$\mathrm{comp}$ to de~Rham base change $Q\times_{T'}T''$ (read through $w$, an object $(U_1,T_1,\delta_1)$ of $\mathrm{Cris}(X/T'')$ is an object of $\mathrm{Cris}(X/T')$; this functor
defines $w_\cris$, and unwinding \cite[Tags~07IC, 07IJ, 07IK]{Stacks} gives $w_\cris^{-1}\mathcal F(U_1,T_1,\delta_1)=\mathcal
F(U_1,T_1,\delta_1)$.  So $w_\cris^{-1}\cO_{X/T'}=\cO_{X/T''}$, the base-change map of \cite[Tag~07MS]{Stacks} is the
$\cO_{T''}$-linear extension of pull-back along $w_\cris$, and the maps $\Omega_{T_1/T',\delta_1}\to\Omega_{T_1/T'',\delta_1}$ give a map of
de~Rham complexes $w_\cris^{-1}\Omega^\bullet_{X/T'}\to\Omega^\bullet_{X/T''}$ under $\cO_{X/T''}$.  In $\mathrm{Cris}(X/T')$ the
object $(X,Q\times_{T'}T'')$ maps to $(X,Q)$ by the projection, and restriction to objects is functorial, as in (N); so pull-back
along $w_\cris$ followed by $\varphi_{Q\times_{T'}T''}$ is $\varphi_Q$ followed by pull-back along $Q\times_{T'}T''\to Q$ and the map
$\Omega^\bullet_{Q\times_{T'}T''/T'}\to\Omega^\bullet_{Q\times_{T'}T''/T''}$, which is de~Rham base change
$\Omega^\bullet_{Q/T'}\otimes\cO_{T''}\to\Omega^\bullet_{Q\times_{T'}T''/T''}$), and these
isomorphisms satisfy the cocycle rule $b_{w\circ w'}=b_{w'}\circ w'^*b_w$ for composites \cite[Tags~07MS, 0E47]{Stacks}.

\emph{The Katz--Oda connection.}  Let $C$ be a $W$-algebra in which $p$ is nilpotent, possibly with a PD-ideal compatible with the
divided powers of $p$, and $\Omega_C$ its module of (PD-)differentials over $W$.  Let $\mathcal Y\to\Spec C$ be smooth and proper, with
$R\Gamma_\dR(\mathcal Y/C)\cong\bigoplus_jH^j[-j]$, each $H^j=H^j_\dR(\mathcal Y/C)$ free.  The sequence $0\to\cO_{\mathcal Y}\otimes_C
\Omega_C\to\Omega^1_{\mathcal Y/W}\to\Omega^1_{\mathcal Y/C}\to0$ (PD-differentials over $W$ in the middle) is exact and locally split,
$\mathcal Y$ being smooth over $C$ \cite[Tags~054L, 07HS, 07H1, 00U1, 00TN, 031K]{Stacks}; let $F^1$ and $F^2$ be the images of $\Omega_C\otimes\Omega^{\bullet-1}_{\mathcal Y/W}$ and of
$\Omega^2_C\otimes\Omega^{\bullet-2}_{\mathcal Y/W}$ in $\Omega^\bullet_{\mathcal Y/W}$, and $K^\bullet_{\mathrm{KO}}=\Omega^\bullet_{\mathcal
Y/W}/F^2$.  Then $\gr^0K^\bullet_{\mathrm{KO}}=\Omega^\bullet_{\mathcal Y/C}$, and $\nu\wedge\tilde\eta\mapsto\nu\otimes\eta$, $\tilde\eta$ a
lift of $\eta$, identifies $\gr^1K^\bullet_{\mathrm{KO}}$ with $(\Omega_C\otimes\Omega^\bullet_{\mathcal Y/C})[-1]$, the shift carrying the
differential $-(1\otimes d)$, since $d(\nu\wedge\tilde\eta)=d\nu\wedge\tilde\eta-\nu\wedge d\tilde\eta$ and $d\nu\wedge\tilde\eta\in F^2$.  On
\v Cech total complexes for a finite affine cover, with differential $D=\delta+(-1)^rd$ on \v Cech degree $r$, the map $x\mapsto(-1)^rx$
on \v Cech degree $r$ is an isomorphism of complexes $\operatorname{Tot}\check C(M[-1])\to(\operatorname{Tot}\check C M)[-1]$.  The
\emph{Katz--Oda connection} $\nabla^{\mathrm{KO}}\colon H^q\to\Omega_C\otimes_CH^q$ is the connecting map of
$0\to\gr^1\to K^\bullet_{\mathrm{KO}}\to\gr^0\to0$, read through this identification and $H^q(\Omega_C\otimes\Omega^\bullet_{\mathcal Y/C})=
\Omega_C\otimes H^q$ \cite[Tag~0FML]{Stacks}.  It satisfies $\nabla^{\mathrm{KO}}(bs)=b\nabla^{\mathrm{KO}}(s)+db\otimes s$ for $b\in C$:
if $s_\alpha\colon\Omega^\bullet_{\mathcal Y/C}\to K^\bullet_{\mathrm{KO}}$ are local splittings, extended multiplicatively, then
$(d_Ks_\alpha-s_\alpha d)(b\omega)=db\wedge s_\alpha(\omega)+b(d_Ks_\alpha-s_\alpha d)(\omega)$, as $d_{\mathcal Y/C}(b\omega)=b\,d\omega$;
lifting a cocycle $c$ to $\tilde c_{\alpha_0\dots\alpha_r}=s_{\alpha_0}(c_{\alpha_0\dots\alpha_r})$, the $d$-part of $D_K\widetilde{bc}$ acquires
the term $(-1)^rdb\wedge s_{\alpha_0}(c)$ in \v Cech degree $r$, which the identification carries to $db\otimes c$.  (With the opposite
identification the connecting map would satisfy the Leibniz rule with a minus sign; this fixes the sign.)  For a complete local
noetherian $W$-algebra $R$ with maximal ideal $\mathfrak m$ and a smooth proper formal family $\mathfrak Y$ over $\Spf R$ satisfying
(Fr), the $\nabla_M=\nabla^{\mathrm{KO}}(\mathfrak Y_M/(R/\mathfrak m^M))$ are compatible by Lemma~\ref{L0081} below, and
$\nabla_{\mathrm{GM}}=\varprojlim_M\nabla_M\colon H\to\widehat\Omega_R\otimes_RH$, $\widehat\Omega_R=\varprojlim_M\Omega_{(R/\mathfrak
m^M)/W}$, is a connection.  For $R=W[[t_1,\dots,t_n]]$, $\widehat\Omega_R=\bigoplus_iR\,dt_i$, since $d(\mathfrak m^M)\subset\mathfrak
m^{M-1}\Omega$; this $\nabla_{\mathrm{GM}}$ is the Gauss--Manin connection $\nabla$ of \S\ref{L0079}.

\begin{lemma}\label{L0081}
Let $u\colon C_1\to C_2$ be a homomorphism of $W$-algebras in which $p$ is nilpotent, $C_1$ and $C_2$ possibly with PD-ideals as
above, $u$ then being a PD-morphism, and
$\mathcal Y_1\to\Spec C_1$ smooth and proper with $R\Gamma_\dR(\mathcal Y_1/C_1)\cong\bigoplus_jH^j[-j]$, each $H^j$ free and its
formation commuting with base change.  Put $\mathcal Y_2=\mathcal Y_1\otimes_{C_1}C_2$.  Then, under $H^q_\dR(\mathcal Y_2/C_2)=
H^q_\dR(\mathcal Y_1/C_1)\otimes_{C_1}C_2$,
\[
  \nabla^{\mathrm{KO}}_2=(du\otimes1)\circ\nabla^{\mathrm{KO}}_1\otimes1+1\otimes d.
\]
\end{lemma}

\begin{proof}
Let $g\colon\mathcal Y_2\to\mathcal Y_1$ be the projection.  Pull-back is a map of complexes $\Phi\colon\Omega^\bullet_{\mathcal Y_1/W}\to
\Omega^\bullet_{\mathcal Y_2/W}$, $d\circ g^\sharp$ being a $W$-derivation of $\cO_{\mathcal Y_1}$ (a PD-derivation when $u$ is a PD-morphism); it preserves $F^1$ and $F^2$, as
$\Phi(\Omega_{C_1})\subset\Omega_{C_2}$ through $du$; on $\gr^0$ it is the base-change map $\Omega^\bullet_{\mathcal Y_1/C_1}\to
\Omega^\bullet_{\mathcal Y_2/C_2}$ \cite[Tag~0FL5]{Stacks}, and on $\gr^1$ it is $du\otimes(\text{base change})$.  Connecting maps are
natural for maps of short exact sequences of complexes; at the \v Cech level, take a cover of $\mathcal Y_2$ refining the pull-back
of an affine cover of $\mathcal Y_1$, the pulled-back affines being affine, and lift compatibly.  The identification of the
definition carries the same sign on both sides.  So $\nabla^{\mathrm{KO}}_2(h\otimes1)=(du\otimes1)(\nabla^{\mathrm{KO}}_1h)$ for
$h\in H^q_\dR(\mathcal Y_1/C_1)$, and the Leibniz rule for $\nabla^{\mathrm{KO}}_2$ gives the formula; the identification
$H^q(M\otimes\Omega^\bullet_{\mathcal Y_1/C_1})=M\otimes H^q$ for every $C_1$-module $M$, used on both sides, holds because
$R\Gamma_\dR\cong\bigoplus_jH^j[-j]$ with $H^j$ free \cite[Tag~0FML]{Stacks}.
\end{proof}

\emph{Base change of de~Rham cohomology.}  If $\mathfrak Y$ satisfies (Fr), then for every $M$ and every
$R/\mathfrak m^M$-algebra $C$, $R\Gamma_\dR(\mathfrak Y_M\otimes C/C)=R\Gamma_\dR(\mathfrak Y_M/(R/\mathfrak m^M))\otimes^{\mathbf
L}C$, the terms $\Omega^j$ being flat quasi-coherent \cite[Tags~0FL5, 0FML]{Stacks}; and $R\Gamma_\dR(\mathfrak Y_M/(R/\mathfrak
m^M))\cong\bigoplus_jH^j_M[-j]$ with $H^j_M$ free.  Indeed, a minimal complex $K$ of free $R/\mathfrak m^M$-modules representing it, as in
the proof of Theorem~\ref{L0086}, \emph{Setting}, has $H^j(K\otimes k)=K^j\otimes k$, its differentials lying in the maximal
ideal; base change to $k$ gives $\operatorname{rank}H^j(K)=\operatorname{rank}K^j$, so $\ker d^j=K^j$ by comparing lengths, and all
differentials vanish.  Hence $H^q_\dR(\mathfrak Y_M\otimes C/C)=H^q\otimes_RC$ for every such $C$.

\begin{lemma}\label{L0082}
Let $\mathfrak Y$ be a smooth proper formal family over $\Spf R$, $R=W[[t_1,\dots,t_n]]$, satisfying \textup{(Fr)}; fix $q$ and
$e\ge1$, and put $H=H^q$, $X=\mathfrak Y\times_RS_e$, $D_N=D_e/p^N$, $T_N=\Spec D_N$ and $\Omega_{D_N}=\bigoplus_iD_N\,dt_i$.  For
$N\ge1$ let $Y_N=\mathfrak Y_M\otimes_{R/\mathfrak m^M}D_N$, $M$ large \textup{(Lemma~\ref{L0080}(3))}, a smooth proper lift of $X$
over $T_N$.  Then, under $H^q_\cris(X/T_N)\cong H^q_\dR(Y_N/D_N)=H\otimes_RD_N$ \textup{((N) for the lift $Y_N$, and (Fr))}, the
connection that the crystal $R^qf_{\cris*}\cO_{X/W_N}$ induces on its value on $(S_e\hookrightarrow T_N)$
\cite[Lemma~60.15.1 (Tag~07J6)]{Stacks} is
\[
  \nabla_{\cris}=\nabla_{\mathrm{GM}}\otimes1+1\otimes d\colon H\otimes_RD_N\longrightarrow H\otimes_RD_N\otimes_{D_N}\Omega_{D_N}.
\]
In the limit over $N$ the same holds on $H\otimes_RD_e$, with values in $\bigoplus_iH\otimes_RD_e\,dt_i$.
\end{lemma}

\begin{proof}
Fix $N$, put $B=D_N$, with the PD-ideal $J$, the image of $\bar I$ (Lemma~\ref{L0080}(2)), and divided powers $\delta$; put
$T=\Spec B$, $S=S_e$, $Y=Y_N$, $f\colon Y\to T$.  All schemes below have underlying space $|X|$, $J$ being nil.  Fix a finite cover
$\mathfrak U=\{U_\alpha\}$ of $X$ by affine opens; $X$ is separated, so all finite intersections are affine.

\emph{Step 1 (the base).}  By \cite[Tag~07HW]{Stacks}, the PD-differentials of $D_e^{\mathrm{alg}}$ over $W$ are $\bigoplus_iD_e^{\mathrm
{alg}}dt_i$.  As $p^ND_e$ is a sub-PD-ideal of $\bar I$ ($v_p(p^{Nn}/n!)\ge N$ for $n\ge1$) and $d(p^Nx)=p^Ndx$, \cite[Lemma~60.6.2(3)
(Tag~07HS)]{Stacks} gives $\Omega:=\Omega_{B/W_N,\delta}=\bigoplus_iB\,dt_i$, with $df=\sum_i\partial_if\,dt_i$.  Put $B'=B\oplus\Omega$,
$\Omega$ an ideal of square zero, with PD-ideal $J'=J\oplus\Omega$ and $\delta'_n(x+z)=\delta_n(x)+\delta_{n-1}(x)z$
\cite[Tag~07HH]{Stacks}; on $\Omega$ all $\delta'_n$ with $n\ge2$ vanish.  The maps $p_0(b)=b$ and $p_1(b)=b+db$ are PD-morphisms $B\to
B'$ reducing to the identity of $B/J$, and $i\colon B'\to B$ is the projection \cite[Remark~60.13.1 (Tag~07J2)]{Stacks}; so
$T'=\Spec B'$ is an object of $\operatorname{Cris}(S/W_N)$, with morphisms $p_0,p_1\colon T'\to T$ and $i\colon T\to T'$.  Let
$D(1)_N=D_e(1)/p^N$ (Lemma~\ref{L0080}(6)) and $K=\ker(D(1)_N\to D_N)$, generated by the divided powers of the $\tau_i$.  The ring
map $W_N[t,t']\to B'$, $t\mapsto t$, $t'\mapsto t+dt$, sends $t_i^e$ into $J'$ and $t'_i-t_i$ to $dt_i\in\Omega\subset J'$, so it extends to a
PD-morphism $D(1)_N\to B'$; it is $p_0$ on $D_N\cdot1$, sends $\tau_i$ to $dt_i$ and $\tau^{[m]}$ to $0$ for $|m|\ge2$.  As $D(1)_N=\bigoplus_m
D_N\tau^{[m]}$, it induces $D(1)_N/K^{[2]}\cong B'$, where $K^{[2]}$ is the span of the $\tau^{[m]}$ with $|m|\ge2$; under it, $f\mapsto f(t)$
of Lemma~\ref{L0080}(6) becomes $p_0$ and $f\mapsto f(t+\tau)$ becomes $p_1$, both being PD-morphisms $D_N\to B'$ with the same
values on $t$ (uniqueness in (PD)).

\emph{Step 2 (the crystal's connection).}  Put $Y'_j=Y\times_{T,p_j}T'$ for $j=0,1$; both are smooth proper over $T'$, and as $i\circ
p_j=\mathrm{id}$, both are lifts of $Y$ over $T\hookrightarrow T'$, hence of $X$.  Let $E=\Omega^\bullet_{Y/B}$, $E_j=\Omega^\bullet_{Y'_j/B'}$,
and $\rho_j\colon E\to E_j$ the pull-back.  By base change of de~Rham cohomology, $H^q(E_j)=H_B\otimes_{B,p_j}B'$ with
$H_B=H\otimes_RB$, and $H^q(\rho_j)(s)=s\otimes1=:p_j^*s$.  The transition maps of the crystal are $c_j=\mathrm{comp}_{Y'_j}\circ
\mathrm{bc}_j\colon p_j^*H^q_\cris(X/T)\to H^q_\cris(X/T')$, $\mathrm{bc}_j$ de~Rham base change ((N), (BC)); so
$c=c_1^{-1}\circ c_0=\mathrm{bc}_1^{-1}\circ\varphi\circ\mathrm{bc}_0$ with $\varphi=\mathrm{comp}_{Y'_1}^{-1}\circ\mathrm{comp}_{Y'_0}\colon
H^q(E_0)\to H^q(E_1)$, and \cite[Tag~07J6]{Stacks} defines $\nabla_\cris(s)=p_1^*s-\varphi(p_0^*s)$.  The map $\varphi$ is $B'$-linear,
and $\varphi\otimes_{B',i}B=\mathrm{id}$, by (BC) and its cocycle rule along $i$, since $i^*Y'_0=i^*Y'_1=Y$.  By flatness of $E_j$ over
$B'$ and base change, $\Omega\cdot H^q(E_j)=\Omega\otimes_BH_B$, and as $\Omega^2=0$, $\varphi$ is the identity there.  Hence
$\nabla_\cris(s)\in\Omega\otimes_BH_B$ and $\nabla_\cris(s)=\varphi^{-1}(p_1^*s)-p_0^*s$ in $H^q(E_0)$.

\emph{Step 3 (two homotopy lemmas).}  (a) Let $P_1$ be a $B'$-algebra with a PD-ideal compatible with $\delta'$, $P_0$ a flat $B'$-algebra with
the PD-ideal $J'P_0$, $M=\Omega P_0$ (so $M^2=0$), and $u,v\colon P_1\to P_0$ PD-morphisms of $B'$-algebras with $(u-v)(P_1)\subset M$;
put $\partial=u-v$ and
\[
  h(f_0\,df_1\wedge\dots\wedge df_q)=\sum_{i=1}^q(-1)^{i-1}v(f_0)\,\partial(f_i)\,dv(f_1)\wedge\dots\wedge\widehat{dv(f_i)}\wedge\dots\wedge
  dv(f_q).
\]
Then $h\colon\Omega^q_{P_1/B',\delta}\to\Omega^{q-1}_{P_0/B'}$ is well defined and $u^*-v^*=dh+hd$; $h$ is unchanged if any $v$ in it is
replaced by $u$; if $u,v,w$ agree modulo $M$, then $h^{(u,v)}+h^{(v,w)}=h^{(u,w)}$; for a PD-morphism $\pi\colon P_2\to P_1$,
$h^{(u\pi,v\pi)}=h^{(u,v)}\circ\pi^*$; and all this is compatible with localization.  Indeed, $M\cdot M=0$, $M\cdot dM=0$ and $dM\wedge
dM=0$, as $dM\subset\Omega\cdot\Omega^1$.  The map $\Phi\colon P_1\to P_0[s]$, $\Phi(f)=v(f)+s\partial(f)$, is a ring map, since
$\partial(fg)=v(f)\partial g+v(g)\partial f+\partial f\partial g$ and $\partial f\partial g=0$; it is a PD-morphism, since $\delta'_n$
vanishes on $M$ for $n\ge2$, so that $\delta_n(vx+s\partial x)=\delta_n(vx)+s\delta_{n-1}(vx)\partial x$ and $u(\delta_nx)-v(\delta_nx)=
\delta_{n-1}(vx)\partial x$.  So $\Phi^*$ is a map of complexes into $\Omega^\bullet_{P_0[s]/B'}=\Omega^\bullet_{P_0}[s]\oplus ds\wedge
\Omega^{\bullet-1}_{P_0}[s]$ \cite[Tag~07HS]{Stacks}.  Expanding $\Phi(f_0)d\Phi(f_1)\wedge\dots\wedge d\Phi(f_q)$, every term with two
factors among $\partial f_0$, $s\,d\partial f_j$, $\partial f_j\,ds$ vanishes; so $\Phi^*\omega=\alpha_\omega(s)+ds\wedge\beta_\omega$ with
$\alpha_\omega(s)=v^*\omega+s(u^*\omega-v^*\omega)$ and $\beta_\omega=h(\omega)$, which shows that $h$ is well defined.  From
$d(\alpha+ds\wedge\beta)=d\alpha+ds\wedge(\partial_s\alpha-d\beta)$ and $\Phi^*d=d\Phi^*$ we get $h(d\omega)=(u^*-v^*)\omega-dh(\omega)$.
Replacing $v$ by $u$ in a factor changes it by an element of $M$ or $dM$, killed by $\partial(f_i)\in M$; additivity holds as
$\partial^{(u,w)}=\partial^{(u,v)}+\partial^{(v,w)}$, and naturality as $\Phi_{(u\pi,v\pi)}=\Phi_{(u,v)}\circ\pi$.

(b) For complexes of sheaves $\mathcal K$, $\mathcal L$ on $|X|$, let $s_\alpha\colon\mathcal K|_{U_\alpha}\to\mathcal L|_{U_\alpha}$ be maps of
complexes and $h_{\alpha\beta}$ maps of degree $-1$ on $U_{\alpha\beta}$ with $s_\alpha-s_\beta=dh_{\alpha\beta}+h_{\alpha\beta}d$ and
$h_{\alpha\beta}+h_{\beta\gamma}=h_{\alpha\gamma}$ (so $h_{\alpha\alpha}=0$).  With $\check C^r(\mathcal K^s)=\prod\Gamma(U_{\alpha_0\dots\alpha_r},
\mathcal K^s)$, $(\delta c)_{\alpha_0\dots\alpha_{r+1}}=\sum_i(-1)^ic_{\alpha_0\dots\widehat{\alpha_i}\dots\alpha_{r+1}}$ and $D=\delta+(-1)^rd$, put
$(\Sigma c)_{\alpha_0\dots\alpha_r}=s_{\alpha_0}(c_{\alpha_0\dots\alpha_r})$ in \v Cech degree $r$ and $(\Sigma c)_{\alpha_0\dots\alpha_{r+1}}=(-1)^{r+1}
h_{\alpha_0\alpha_1}(c_{\alpha_1\dots\alpha_{r+1}})$ in \v Cech degree $r+1$.  Then $\Sigma\colon\operatorname{Tot}\check C(\mathcal K)\to
\operatorname{Tot}\check C(\mathcal L)$ is a map of complexes.  Indeed, write $\Sigma=S+H$ and $c_{1\dots}=c_{\alpha_1\dots\alpha_{r+1}}$.  Then
$D(Sc)=S(Dc)-(dh_{\alpha_0\alpha_1}+h_{\alpha_0\alpha_1}d)c_{1\dots}$.  With $\varepsilon=(-1)^{r+1}$, the cocycle rule collapses the terms
$i=0,1,2$ of $\delta(Hc)$ to $-\varepsilon h_{\alpha_0\alpha_1}(\delta c)_{1\dots}$, so $D(Hc)=-\varepsilon h_{\alpha_0\alpha_1}(\delta c)_{1\dots}+
(-1)^{r+1}\varepsilon\,dh_{\alpha_0\alpha_1}c_{1\dots}$, while $H(Dc)=(-1)^{r+2}h_{\alpha_0\alpha_1}(\delta c)_{1\dots}-h_{\alpha_0\alpha_1}dc_{1\dots}$.
In $D\Sigma c-\Sigma Dc$ the coefficients of $dh_{\alpha_0\alpha_1}c$, of $h_{\alpha_0\alpha_1}(\delta c)$ and of $h_{\alpha_0\alpha_1}dc$ are
$-1+(-1)^{r+1}\varepsilon=0$, $-\varepsilon-(-1)^{r+2}=0$ and $-1+1=0$.

\emph{Step 4 (local trivializations).}  For each $\alpha$ there is a $T'$-isomorphism $\sigma_\alpha\colon Y'_0|_{U_\alpha}\to Y'_1|_{U_\alpha}$
reducing to the identity along $i$: with $P=\cO(Y|_{U_\alpha})$, smooth over $B$, and $P_j=P\otimes_{B,p_j}B'$, the reduction
$P_1\to P$ lifts to a $B'$-algebra map $\sigma_\alpha^\sharp\colon P_1\to P_0$ \cite[Tag~07K4]{Stacks}, the kernel $\Omega P_0$ of $P_0\to P$
having square zero; it is surjective, being so modulo the nilpotent $\Omega$; and its kernel $K'$ has $K'\otimes_{B'}B=0$, $P_0$ being
$B'$-flat, so $K'=\Omega K'=\Omega^2K'=0$.

\emph{Step 5 ($\varphi$ through the diagonal envelope).}  Let $V=Y'_0\times_{T'}Y'_1$, smooth over $T'$, into which $X$ embeds diagonally
(a closed immersion, the $Y'_j$ being separated); let $\mathcal Z=D_V(X)$, compatible with $\delta'$, $Z^\bullet=\Omega^\bullet_{\mathcal
Z/B',\delta}$, and $\pi_j\colon\mathcal Z\to V\to Y'_j$ the projections.  (a) By (N), $\mathrm{comp}_V\circ\pi_j^*=\mathrm{comp}_{Y'_j}$,
so $\varphi=H(\pi_1^*)^{-1}\circ H(\pi_0^*)$ on $H^q$.  (b) $\pi_0^*\colon E_0\to Z^\bullet$ is a quasi-isomorphism of complexes of sheaves:
for an affine open $U\subset X$, $\mathcal Z|_U=D_{V_U}(U)$ with $V_U=Y'_0|_U\times_{T'}Y'_1|_U$ affine, so $\mathcal Z|_U$ is affine,
$\Gamma(U,\cdot)$ computes $R\Gamma(U,\cdot)$ for both complexes, and $H^q\Gamma(U,\pi_0^*)$ is the isomorphism $\mathrm{comp}_V^{-1}
\mathrm{comp}_{Y'_0}$ over $U$, by (N) on $U$.  Filtering by \v Cech degree, $\check C(\pi_0^*)$ is a quasi-isomorphism on total
complexes, and these compute $R\Gamma$ for $E$, $E_0$, $E_1$, $Z^\bullet$ and $\Omega\otimes E$.  (c) The $T'$-morphism
$(\mathrm{id},\sigma_\alpha)\colon Y'_0|_{U_\alpha}\to V$ carries $X$ into the diagonal, and the ideal of $X$ in $Y'_0$ is $J'\cO_{Y'_0}$ with
the divided powers extending $\delta'$ \cite[Tag~07H1]{Stacks}; so the universal property of $\mathcal Z$ gives a PD-morphism
$j_\alpha\colon Y'_0|_{U_\alpha}\to\mathcal Z$ with $\pi_0j_\alpha=\mathrm{id}$ and $\pi_1j_\alpha=\sigma_\alpha$.  The two composites $\cO_{\mathcal
Z}\to\cO_{Y'_0}\to\cO_Y$ through $j_\alpha^\sharp$ and $j_\beta^\sharp$ are PD-morphisms over $B'$ (through $i$) that agree on $\cO_V$, both
sending $\cO_{Y'_0}\otimes\cO_{Y'_1}$ to $\cO_Y$ by reduction; as $\cO_{\mathcal Z}$ is generated over $\cO_V$ by divided powers of the
ideal of $X$, they are equal, and $(j_\alpha^\sharp-j_\beta^\sharp)(\cO_{\mathcal Z})\subset\Omega\cO_{Y'_0}$.  (d) Step~3(a) for
$(j_\alpha^\sharp,j_\beta^\sharp)$ gives homotopies $h^j_{\alpha\beta}$, an exact cocycle, and Step~3(b) a map of complexes
$\Lambda\colon\operatorname{Tot}\check C(Z^\bullet)\to\operatorname{Tot}\check C(E_0)$.  As $j_\alpha^*\pi_0^*=\mathrm{id}$ and
$h^j_{\alpha\beta}\circ\pi_0^*=h^{(\mathrm{id},\mathrm{id})}=0$, $\Lambda\circ\check C(\pi_0^*)=\mathrm{id}$; as $j_\alpha^*\pi_1^*=\sigma_\alpha^*$
and $h^j_{\alpha\beta}\pi_1^*=h^{(\sigma^\sharp_\alpha,\sigma^\sharp_\beta)}=:h^\sigma_{\alpha\beta}$, $\Lambda\circ\check C(\pi_1^*)=\Sigma^\sigma$, the map
of Step~3(b) for the $\sigma_\alpha^*$ and the $h^\sigma_{\alpha\beta}$.  With (a) and (b),
\[
  \varphi^{-1}=H(\check C\pi_0^*)^{-1}H(\check C\pi_1^*)=H(\Lambda\circ\check C\pi_1^*)=H(\Sigma^\sigma).
\]

\emph{Step 6 (the crystalline side, explicitly).}  Put $D_\alpha=\sigma_\alpha^\sharp\rho_1^\sharp-\rho_0^\sharp\colon\cO_Y\to\Omega\otimes_B\cO_Y$,
the difference of two ring maps agreeing modulo $M=\Omega\cO_{Y'_0}$; it is a PD-derivation extending $d$ on $B$, as $\sigma_\alpha^\sharp$
is $B'$-linear and $\rho_1^\sharp(b)=b+db$.  Let $L_\alpha=\sigma_\alpha^*\rho_1-\rho_0\colon E\to\Omega\otimes_BE$, a map of complexes and a
derivation of degree $0$, with $L_\alpha(g)=D_\alpha g$ and $L_\alpha(dg)=(1\otimes d)D_\alpha g$.  The differences
$\theta_{\alpha\beta}=D_\alpha-D_\beta$ are $B$-linear, sections of $\Omega\otimes T_{Y/B}$ on $U_{\alpha\beta}$ with $\theta_{\alpha\beta}+
\theta_{\beta\gamma}=\theta_{\alpha\gamma}$; for such $\theta$ let $\iota_\theta(g_0dg_1\wedge\dots\wedge dg_q)=\sum_i(-1)^{i-1}g_0\theta(g_i)dg_1
\wedge\dots\widehat{dg_i}\dots\wedge dg_q$.  By the formula of Step~3(a), $h^\sigma_{\alpha\beta}(\rho_1\omega)=\iota_{\theta_{\alpha\beta}}(\omega)$.
Let $c$ be a $D$-cocycle of $\operatorname{Tot}^q\check C(\mathfrak U,E)$ representing $s\in H_B$.  By Steps~2 and~5,
$\nabla_\cris(s)=[\Sigma^\sigma(\check C\rho_1c)-\check C\rho_0c]$, and by Step~3(b), for the component $c_r$ in \v Cech degree $r$,
\[
  N^\cris(c)=\bigl(L_{\alpha_0}(c_{r,\alpha_0\dots\alpha_r})\bigr)_{\deg r}+\bigl((-1)^{r+1}\iota_{\theta_{\alpha_0\alpha_1}}(c_{r,\alpha_1\dots
  \alpha_{r+1}})\bigr)_{\deg r+1},
\]
an element of $\operatorname{Tot}\check C(\Omega\otimes E)$; as $H(\operatorname{Tot}\check C(\Omega\otimes E))=\Omega\otimes_BH_B$ injects into
$H(E_0)$ (base change in degree $q-1$), $\nabla_\cris(s)=[N^\cris(c)]$.

\emph{Step 7 (the Katz--Oda side, explicitly).}  On $U_\alpha$, $D_\alpha$ gives a splitting $s_\alpha\colon\Omega^1_{Y/B}\to
\Omega^1_{Y/W_N,\delta}$, $s_\alpha(d_{Y/B}g)=dg-D_\alpha g$, well defined since $db-D_\alpha b=0$ for $b\in B$; extend it multiplicatively to
$s_\alpha\colon E\to K^\bullet_{\mathrm{KO}}$, a section of $K^\bullet_{\mathrm{KO}}\to\gr^0$.  Under $\gr^1\cong\Omega\otimes E^{\bullet-1}$: (i)
$d_Ks_\alpha-s_\alpha d=L_\alpha$, as maps $E^q\to\Omega\otimes E^q$.  On functions, $d_K(g)=s_\alpha(d_{Y/B}g)+D_\alpha g$; on $dg$, writing
$D_\alpha g=\sum_ia_i\,dt_i$, $d_Ks_\alpha(dg)=-d(D_\alpha g)=\sum_idt_i\wedge da_i\mapsto(1\otimes d)D_\alpha g$, while $s_\alpha(d\,dg)=0$;
and $d_Ks_\alpha-s_\alpha d$ is an $s_\alpha$-derivation of degree $+1$ which, the sign $(-1)^{|\omega|}$ being absorbed in moving
$\nu$ past $s_\alpha(\omega)$, becomes a derivation of degree $0$, as $L_\alpha$ is; the two agree on generators.  (ii)
$s_\beta-s_\alpha=\iota_{\theta_{\alpha\beta}}$, as maps $E^q\to\Omega\otimes E^{q-1}$: on $dg$, $(dg-D_\beta g)-(dg-D_\alpha
g)=\theta_{\alpha\beta}(g)$, and on $g_0dg_1\wedge\dots\wedge dg_q$ only one factor $\theta$ survives modulo $F^2$, moved to the front with the
sign $(-1)^{i-1}$.  Lift $c$ to $\tilde c_{\alpha_0\dots\alpha_r}=s_{\alpha_0}(c_{\alpha_0\dots\alpha_r})$.  Then $(\delta\tilde c)_{\alpha_0\dots
\alpha_{r+1}}=s_{\alpha_0}((\delta c)_{\alpha_0\dots\alpha_{r+1}})+(s_{\alpha_1}-s_{\alpha_0})(c_{\alpha_1\dots\alpha_{r+1}})$ and
$d_K\tilde c=s_{\alpha_0}(dc)+L_{\alpha_0}(c)$, so, with $Dc=0$,
\[
  D_K\tilde c=\bigl((-1)^rL_{\alpha_0}(c_{r,\alpha_0\dots\alpha_r})\bigr)_{\deg r}+\bigl(\iota_{\theta_{\alpha_0\alpha_1}}(c_{r,\alpha_1\dots
  \alpha_{r+1}})\bigr)_{\deg r+1},
\]
and the identification $(-1)^r$ of the definition carries it to $N^\cris(c)$.  So $\nabla_\cris=\nabla^{\mathrm{KO}}_{Y/B}$ on
$H^q_\dR(Y/B)=H\otimes_RD_N$.

\emph{Step 8 (Gauss--Manin).}  $R\to D_N$ factors through $R/\mathfrak m^M$ (Lemma~\ref{L0080}(3)), and the induced map
$\Omega_{(R/\mathfrak m^M)/W}\to\Omega$ is $dt_i\mapsto dt_i$.  Lemma~\ref{L0081}, whose hypothesis holds by the base change of
de~Rham cohomology above, gives $\nabla^{\mathrm{KO}}_{Y/B}=\nabla_{\mathrm{GM}}\otimes1+1\otimes d$.  With Step~7 this is the assertion at
level $N$.

\emph{Step 9 (the limit).}  All constructions are compatible with $D_{N+1}\to D_N$: the comparisons and base-change maps by (N) and
(BC), the first-order thickenings ($B'_{N+1}\to B'_N$ is a PD-morphism compatible with $p_0$, $p_1$), and the Gauss--Manin side by
Lemma~\ref{L0081}.  As $H$ is free of finite rank, $H\otimes_RD_e=\varprojlim_NH\otimes_RD_N$, and $\varprojlim_N\Omega_{D_N}=
\bigoplus_iD_e\,dt_i$; the comparison (i) below is the limit of the level-$N$ comparisons.
\end{proof}

\begin{corollary}\label{L0083}
In the setting of Lemma~\textup{\ref{L0082}}, let $\bar K^{[2]}\subset D_e(1)$ be the closure of the ideal generated by the
$\tau^{[m]}$ with $|m|\ge2$, so that $D_e(1)/\bar K^{[2]}=D_e\oplus\bigoplus_iD_e\tau_i$ \textup{(Lemma~\ref{L0080}(6))}.  Let
$\varepsilon^X_1,\varepsilon^X_2$ be the base-change isomorphisms of the crystal $R^qf_{\cris*}\cO$ of $X$ along the two maps
$f\mapsto f(t)$ and $f\mapsto f(t+\tau)$ of Lemma~\textup{\ref{L0080}(6)}, $\chi_X=(\varepsilon^X_1)^{-1}\varepsilon^X_2$, and
$\nabla_D=\nabla_{\mathrm{GM}}\otimes1+1\otimes d$.  Then, read through the comparison of Lemma~\textup{\ref{L0082}}, for $x\in
H\otimes_RD_e$,
\[
  \chi_X(p_2^*x)\equiv p_1^*x+\sum_i\tau_i\cdot p_1^*\bigl(\nabla_{D,\partial_i}x\bigr)\pmod{\bar K^{[2]}},
\]
where $p_1$, $p_2$ denote the two maps.
\end{corollary}

\begin{proof}
Work modulo $p^N$ for every $N$.  By the cocycle rule of (BC), the reduction of $\varepsilon^X_j$ along $T'\hookrightarrow T_N(1)$,
$T_N(1)=\Spec D(1)_N$, is the base-change map along the composite $T'\to T_N$, which by Step~1 of the proof of
Lemma~\ref{L0082} is $p_0$ for $j=1$ and $p_1$ for $j=2$, in the notation of \cite[Tag~07J6]{Stacks}.  So $\chi_X$ reduces to
$c_0^{-1}c_1=c^{-1}$.  From $c(p_0^*s)=p_1^*s-\nabla_\cris(s)$ and $c=\mathrm{id}$ on $\Omega\otimes H_B$ (Step~2 there),
$c^{-1}(p_1^*s)=p_0^*s+\nabla_\cris(s)$; with $dt_i\mapsto\tau_i$ and Lemma~\ref{L0082}, this is the display modulo $(\bar K^{[2]},p^N)$.
\end{proof}

\emph{The isomorphism $\Theta_e$.}  Let $\mathfrak Y$ satisfy (Fr).  By
Lemma~\ref{L0080}(3), $\mathfrak Y_{D_e}=\mathfrak Y\mathbin{\widehat\times}_R\Spf D_e$ is defined, a
smooth proper formal lift over $T_e$ of $X=\mathfrak Y\times_RS_e$; put $\overline X_0=Y_0\times_kS_e$.  Both are
deformations of $Y_0$ over $S_e$, and (BO$'$), with Lemma~\ref{L0080}(2), gives $\delta_e=\delta_{\overline
X_0,X}$ over $T_e$.  By (Cr)(a) and a limit, $R\Gamma(\mathfrak Y_{D_e},\Omega^\bullet)\cong R\Gamma_\cris(X/T_e)$;
call this (i).  By (Cr)(b), $R\Gamma_\cris(Y_0/W)\otimes^{\mathbf L}_WD_e\cong R\Gamma_\cris(\overline X_0/T_e)$; call
this (ii).  Here $R\Gamma_\cris(Y_0/W)$ is a perfect complex $P$, so
$R\varprojlim_N(P\otimes^{\mathbf L}D_e/p^N)=P\otimes_WD_e$, $D_e$ being $p$-adically complete and
$p$-torsion-free, although it is not finitely generated over $W$.  By (Fr), $H^i$ of the source of (i) is
$H\otimes_RD_e$ and that of (ii) is $H_0\otimes_WD_e$.  Put
\[
  \Theta_e=H^i\bigl((ii)^{-1}\circ\delta_e\circ(i)\bigr)\otimes\Q\colon H\otimes_RD_e[1/p]\longrightarrow
  H_0\otimes_WD_e[1/p].
\]

\begin{lemma}\label{L0084}
Let $w\colon T'\to T$ be a PD-morphism covering $\varphi\colon S'\to S$ and $\varphi_0\colon S'_0\to S_0$, both
data as in \textup{(BO$'$)}.  Let $X$, $X''$ be deformations of $Z_0$ over $S$, $X'=X\times_SS'$ and
$X'''=X''\times_SS'$, deformations of $Z_0\times_{S_0}S'_0$ over $S'$.  Then, with the base-change maps $b$ of
\textup{(Cr)(b)}, $\delta_{X',X'''}\circ b_{X''}=b_X\circ(\delta_{X,X''}\otimes1)$ after $\otimes\Q$.
\end{lemma}

\begin{proof}
Take $n$ large for both $S$ and $S'$, which is allowed since $\delta$ does not depend on $n$.  (a)
$F^n_S\circ\varphi=\varphi\circ F^n_{S'}$, so $X^{(n)}\times_SS'=X'^{(n)}$ and $F^{(n)}_{X/S}\times_SS'=F^{(n)}_{X'/S'}$.
(b) $j\circ\rho^{(n)}\circ\varphi=F^n_S\circ\varphi=\varphi\circ F^n_{S'}=\varphi\circ j'\circ\rho'^{(n)}=j\circ
\varphi_0\circ\rho'^{(n)}$, and $j$ is a monomorphism, so $\rho^{(n)}\circ\varphi=\varphi_0\circ\rho'^{(n)}$; hence
$\rho^{(n)*}Z_0\times_SS'=\rho'^{(n)*}(Z_0\times_{S_0}S'_0)$, and the identity base-changes to the identity.  (c)
For an $S$-morphism $g\colon Z_1\to Z_2$ of smooth $S$-schemes, $b_{Z_1}\circ(g^*\otimes1)=g'^*\circ b_{Z_2}$, by
the naturality in (Cr)(b).  Apply (c) to $F^{(n)}_{X/S}$, to $F^{(n)}_{X''/S}$ (inverted after $\otimes\Q$) and to
$\rho^{(n)*}(\mathrm{id})$, and use (a) and (b) to identify the base-changed maps with those that define
$\delta_{X',X'''}$.
\end{proof}

\begin{theorem}\label{L0085}
Let $\mathfrak Y$ be a smooth proper formal family over $\Spf R$ satisfying \textup{(Fr)}, and fix $i$ and
$e\ge1$.  The isomorphism $\Theta_e$ is the unique $D_e[1/p]$-linear isomorphism $H\otimes_RD_e[1/p]\to
H_0\otimes_WD_e[1/p]$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $\Theta_e$ is horizontal for $\nabla\otimes1+1\otimes d$ on the source and $1\otimes d$ on the target;
\item at the $W$-point $0$, $0_D^*\Theta_e=\mathrm{BO}_0$, the classical identification
  $H^i_\dR(\mathfrak Y_0/W)\cong H_0$ of the $W$-model $\mathfrak Y_0$;
\end{enumerate}
and it satisfies
\begin{enumerate}[label=(\arabic*),resume]
\item $y_D^*\Theta_e=\mathrm{BO}_y$ for every $\cO_L$-point $y$ with $e(L)\le e$.
\end{enumerate}
For $e'\ge e$, $D_{e'}\subset D_e$ inside $K_0[[t]]$, and $\Theta_e$ is the base change of $\Theta_{e'}$ along
$D_{e'}[1/p]\subset D_e[1/p]$.
\end{theorem}

\begin{proof}
\emph{(3) and (2).}  Let $y$ be an $\cO_L$-point with $e(L)\le e$.  Apply Lemma~\ref{L0084} to
$y_D$ (Lemma~\ref{L0080}(5)), with $X:=\overline X_0$ and $X'':=\mathfrak Y\times_RS_e$ in its notation.
Then $(\mathfrak Y\times_RS_e)\times_{S_e}\Spec(\cO_L/p)=\mathfrak Y_y\otimes\cO_L/p$, and $\overline
X_0\times_{S_e}\Spec(\cO_L/p)=Y_0\times_k\Spec(\cO_L/p)$, which is the $\overline X_0$ of (BO$'$) for $V=\cO_L$.  So
$y_D^*\delta_e$ is the $\delta$ of (BO$'$) for $\mathfrak Y_y$, under the base-change maps.  The map (i)
base-changes to $(2.4.4)$ for $\mathfrak Y_y$, by de~Rham base change ($\mathfrak Y_{D_e}\mathbin{\widehat\times}
_{D_e,y_D}\cO_L=\mathfrak Y_y$) and the naturality of (Cr)(a); and (ii) to $(2.4.3)$, by transitivity of base
change along $W\to D_e\to\cO_L$.  Hence $y_D^*\Theta_e=\mathrm{BO}_y$ by (BO$'$).  For $y=0$, (BO$'$) identifies
$\mathrm{BO}_0$ with the classical isomorphism.

\emph{(1).}  Apply Lemma~\ref{L0084} to $p_1$ and $p_2$ (Lemma~\ref{L0080}(6)), which lie over
$\mathrm{id}_{S_e}$ and $\mathrm{id}_{S_0}$; the maps $b$ are then the transition isomorphisms
$\varepsilon^Z_j\colon p_j^*R\Gamma_\cris(Z/T_e)\cong R\Gamma_\cris(Z/T_e(1))$ of the crystal ($Z=X$ or $\overline
X_0$), and $\delta_{X',X'''}$ is $\delta_{\overline X_0,X}$ computed over $T_e(1)$, which (BO$'$) allows since
$D_e(1)$ is $p$-torsion-free.  Eliminating it gives $\chi_{\overline X_0}\circ p_2^*\delta_e=p_1^*\delta_e\circ
\chi_X$, with $\chi_Z=(\varepsilon^Z_1)^{-1}\varepsilon^Z_2$ the HPD-stratification of the crystal.  Under (ii),
$\chi_{\overline X_0}$ is the identity of $H_0\otimes D_e(1)$, both $\varepsilon$'s being base changes from $\Spf W$
along the same map $W\to D_e(1)$.  Under (i), modulo $\bar K^{[2]}$, $\chi_X(p_2^*x)\equiv p_1^*x+\sum_i\tau_i\cdot
p_1^*(\nabla_{D,\partial_i}x)$ with $\nabla_D=\nabla\otimes1+1\otimes d$ (Corollary~\ref{L0083}).  So the identity reads
$p_2^*\Theta_e=p_1^*\Theta_e\circ\chi_X$.  Reduce it modulo the ideal generated by $\bar K^{[2]}$ in $D_e(1)[1/p]$ and apply it to
$p_2^*x$ for $x\in H$: writing $\Theta_e(x)=\sum_ky_k\otimes f_k$ with $y_k\in H_0$ and $f_k\in D_e[1/p]$, the left side is
$\sum_ky_k\otimes(f_k+\sum_i\tau_i\partial_if_k)$, since $f(t+\tau)\equiv f+\sum_i\tau_i\partial_if$ modulo $\bar K^{[2]}$ (Step~1 of the
proof of Lemma~\ref{L0082}), and the right side is $\Theta_e(x)+\sum_i\tau_i\Theta_e(\nabla_{D,\partial_i}x)$.
$D_e(1)[1/p]/\bar K^{[2]}$ is free over $D_e[1/p]$ on $1,\tau_1,\dots,\tau_n$, so coefficients are unique, and the coefficient of
$\tau_i$ gives $\Theta_e\circ(\nabla\otimes1+1\otimes d)_{\partial_i}=\partial_i\circ\Theta_e$ on $H$, hence on $H\otimes_RD_e[1/p]$,
both sides satisfying the Leibniz rule.

\emph{Uniqueness.}  If $\Theta$ and $\Theta'$ satisfy (1) and (2), $\Theta'\circ\Theta^{-1}$ is a horizontal
automorphism of $H_0\otimes D_e[1/p]$ with the trivial connection; its matrix entries are constants
(Lemma~\ref{L0080}(4)), and it is the identity at $0$.

\emph{Compatibility in $e$.}  $t^rs^{[m]}$ for $e'$ is $t^{r+e'm}/m!=t^{r+(e'-e)m}\cdot t^{em}/m!$, so
$D_{e'}\subset D_e$.  $\Theta_{e'}\otimes D_e$ satisfies (1) and (2) for $e$, so it is $\Theta_e$.
\end{proof}

\smallskip
\noindent(MP$''$) \emph{Madapusi Pera, continued.}  Let $p$ be odd.  The de~Rham realization $\alpha_\dR$
extends to an isometry $L_\dR(-1)\to P^2_\dR$ of vector bundles with integrable connection over
$\widetilde{\mathsf M}_{2d}$, carrying $F^1L_\dR(-1)$ onto $F^2P^2_\dR$ \cite[Prop.~4.11, p.~19]{MP15} (see
\cite[Remarks~6.9--6.10]{IIK21} for a gap in its proof, which \cite[Thm.~3.2, Prop.~6.4]{IIK21} repair on the smooth locus of
$\widetilde{\mathsf M}_{2d}\otimes\Z_p$; Lemma~\ref{L0112} extends the integral form from there across the remaining
points, and outside \S\ref{L0107} the integral form is used only at points where $\widetilde{\mathsf M}_{2d}\otimes
W(k)$ is formally smooth); its fibre at
the generic point of an
$\cO_L$-point is the de~Rham realization of the absolutely Hodge isometry of (MP)(b) \cite[Prop.~4.6,
p.~17]{MP15}.  At a point $s_0$ of $\widetilde{\mathsf M}_{2d}$ over a perfect field $k$ with
$c_{1,\dR}(\xi_{s_0})\notin F^2H^2_\dR(X_{s_0}/k)$, the deformation functor of $(X_{s_0},\xi_{s_0})$ is formally
smooth over $W(k)$ \cite[Thm.~2.8(3), p.~10]{MP15}, $\xi_{s_0}$ being primitive; the complete local ring of
$\widetilde{\mathsf M}_{2d}\otimes W(k)$ at $s_0$ pro-represents it ($\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ being
\'etale; as in the proof of Lemma~\ref{L0073}, \emph{Smoothness}), so it is formally smooth over $W(k)$.
Here $F^2H^2_\dR$ is the isotropic line, the untwisted Hodge filtration \cite[\S2.4, p.~9]{MP15}.

\begin{theorem}\label{L0086}
Let $p$ be odd, $K/\Qp$ finite with residue field $\F_q$, $W=W(\F_q)$, $K_0=W[1/p]$, and $\tilde s\in
\widetilde{\mathsf M}_{2d}(\cO_K)$, with closed point $s_0$, K3 surface $\mathfrak X'$ and Kuga--Satake abelian
scheme $\mathcal A$ over $\cO_K$.  Assume that $\widetilde{\mathsf M}_{2d}\otimes W$ is formally smooth over $W$
at $s_0$; this holds if $c_{1,\dR}(\xi_{s_0})\notin F^2H^2_\dR(X_{s_0}/\F_q)$ \textup{(MP$''$)}, in particular if
$X_{s_0}$ has finite height \textup{(Lemma~\ref{L0073})}.  Then
\[
  \alpha_{\cris,s_0}\otimes_{K_0}K=\mathrm{BO}_{\mathfrak X'}\circ\alpha_{\dR,\tilde s}\circ
  \mathrm{BO}_{\mathcal A}^{-1}\qquad\text{on }L_{\cris,s_0}(-1)\otimes_{K_0}K.
\]
Suppose moreover that the generic fibres of $\mathfrak X'$ and $\mathcal A$ are $X'_K$ and $A'_K$ for a K3 surface
$X'$ and an abelian variety $A'$ over a number field $F'\subset k_0$ with $F'_v=K$, and let
$\iota'\colon P^2(X')(1)\to\End(h^1(A'))$ be a motivated morphism, defined over $F'$, whose realizations are the
inverses of those of $\alpha$, followed by the inclusion of $L$, as in Lemma~\textup{\ref{L0055}(1)} and step
\textup{(iv)} of its proof (this holds when $(X',A')$ comes from an $F'$-point of the cover carrying the
Kuga--Satake abelian scheme; for instance $\tilde s$, $X$, $A^{\mathrm{MP}}$, $\iota^{\mathrm{MP}}$ of
Lemma~\textup{\ref{L0055}}).
Then the map $\iota'_\cris$ of Corollary~\textup{\ref{L0025}} for $\iota'$, with the models $\mathfrak X'$
and $\mathcal A$ \textup{(Lemma~\ref{L0048})}, is $\alpha_{\cris,s_0}^{-1}$, followed by the inclusion of
$L_{\cris,s_0}[1/p]$ in $\End(H^1_\cris(\mathcal A_0/W))[1/p]$.
\end{theorem}

\begin{proof}
\emph{Setting.}  Let $R$ be the complete local ring of $\widetilde{\mathsf M}_{2d}\otimes W$ at $s_0$; it is
formally smooth, and we fix $R\cong W[[t_1,\dots,t_{19}]]$.  Its point $t=0$ is a $W$-point $\tilde s_1$ of
$\widetilde{\mathsf M}_{2d}$ through $s_0$, and $\tilde s$ factors through $R$, its closed point being $s_0$.  Over
$\Spf R$ there are the universal formal K3 deformation $\mathfrak X_R$, a formal scheme, deformations of schemes
over artinian bases being schemes, and the pull-back $\mathcal A_R$ of the Kuga--Satake abelian scheme; for
the latter we use a point of the finite \'etale cover carrying it over $s_0$ with residue field $\F_q$, which
exists after a finite unramified extension of $K$ (as in step (ii) of the proof of
Lemma~\ref{L0055}), and $\mathcal A_R$ is the pull-back to its complete local ring, again
$\cong W[[t]]$.  Both families satisfy (Fr).  For $\mathfrak X_R$: $H^j_\cris(X_{s_0}/W)$ is free, and $0$ for
$j$ odd \cite[II, \S7.2, p.~653]{Ill79}, so by the universal coefficient sequence \cite[II, (4.9.1)]{Ill79} the
de~Rham cohomology of $X_{s_0}$ vanishes in odd degrees; over $A=R/\mathfrak m^m$, $R\Gamma_\dR(\mathfrak
X_m/A)$ is a perfect complex whose formation commutes with base change \cite[Tags~0FL5, 0FML]{Stacks}, so a minimal complex of free
$A$-modules representing it (a bounded complex of finite free $A$-modules with differentials in $\mathfrak m_A$,
obtained from any finite free representative by splitting off the acyclic summands $0\to A\xrightarrow{u}A\to0$
given by unit entries $u$ of its differentials) has zero terms in odd degrees, hence zero differentials, and its
cohomology is free and commutes with base change.  For $\mathcal A_R$, $H^j_\cris(\mathcal A_0/W)=
\wedge^jH^1_\cris(\mathcal A_0/W)$ is free \cite[II, 7.1, p.~651]{Ill79}, and over each $A=R/\mathfrak m^m$, $H^j_\dR=\wedge^jH^1_\dR$ with
$H^1_\dR$ free, these commuting with base change \cite[Prop.~2.5.2]{BBM82} (quoted in \cite[Lemma~4.1]{Kur24}).  Their de~Rham bundles are the pull-backs of $P^2_\dR$ and
$H^1_\dR$ with their Gauss--Manin connections (the flat connection of \cite[\S2.4]{MP15} is the Gauss--Manin connection
\cite[pp.~29--30, Example~6.5, Remark~6.6]{Mau12}).  Over $R[1/p]$, $L_\dR\otimes R[1/p]\subset\End(H^1_\dR(\mathcal
A_R/R))[1/p]$ is a horizontal direct summand, the image of the horizontal orthogonal projector $\pi_\dR$ for the
trace form; and $\alpha_\dR\colon L_\dR(-1)\to P^2_\dR$ is a horizontal isometry over $R$ (MP$''$).  The fibres at
$\tilde s$ are $\widehat{\mathfrak X}'$ and $\mathcal A$.

\emph{Step 1.}  Theorem~\ref{L0085} for $\mathfrak X_R$ ($i=2$) and $\mathcal A_R$ ($i=1$), with
$e=e(K)$, gives horizontal $\Theta^{\mathfrak X}$ and $\Theta^{\mathcal A}$; put $\Theta^{\End}(f)=\Theta^{\mathcal
A}\circ f\circ(\Theta^{\mathcal A})^{-1}$, horizontal, and by Theorem~\ref{L0085}(3) specializing at
$\tilde s$ to conjugation by $\mathrm{BO}_{\mathcal A}$.

\emph{Step 2.}  $\Theta^{\End}\circ\pi_\dR\circ(\Theta^{\End})^{-1}$ is a horizontal idempotent of
$\End(\End H^1_\cris(\mathcal A_0/W))\otimes D_e[1/p]$ for the trivial connection, hence constant
(Lemma~\ref{L0080}(4)), equal to its value at $0$, which is the projector onto $L_{\cris,s_0}[1/p]$:
at the $W$-point $\tilde s_1$ this is (MP)(c).  So $\Theta^{\End}$ carries $L_\dR\otimes D_e[1/p]$ onto
$L_{\cris,s_0}\otimes D_e[1/p]$.

\emph{Step 3.}  $\Psi=\Theta^{\mathfrak X}\circ(\alpha_\dR\otimes1)\circ(\Theta^{\End})^{-1}\colon
L_{\cris,s_0}(-1)\otimes D_e[1/p]\to H^2_\cris(\mathcal X_{s_0}/W)\otimes D_e[1/p]$ is horizontal for the trivial
connections, by Step 1 and (MP$''$); so $\Psi=\Psi_0\otimes1$ with $\Psi_0$ $K_0$-linear
(Lemma~\ref{L0080}(4)).

\emph{Step 4.}  By Theorem~\ref{L0085}(2) and (MP)(c) at $\tilde s_1$, $\Psi_0=0_D^*\Psi=\mathrm{BO}_{\tilde
s_1}\circ\alpha_{\dR,\tilde s_1}\circ\mathrm{BO}_{\tilde s_1}^{-1}=\alpha_{\cris,s_0}$.

\emph{Step 5.}  By Theorem~\ref{L0085}(3) at $y=\tilde s$, $\tilde s_D^*\Psi=\mathrm{BO}_{\mathfrak X'}\circ
\alpha_{\dR,\tilde s}\circ\mathrm{BO}_{\mathcal A}^{-1}$, $\mathrm{BO}_{\mathfrak X'}$ being the isomorphism of
\cite{BO83} for $\widehat{\mathfrak X}'$ (Sp).  As $\Psi=\Psi_0\otimes1$, this is $\alpha_{\cris,s_0}\otimes K$.

\emph{Step 6.}  By hypothesis $\iota'_\dR=\alpha_{\dR,\tilde s}^{-1}$, followed by the inclusion of $L$.  By
Corollary~\ref{L0025} and Lemma~\ref{L0048},
$\iota'_\cris\otimes K=\mathrm{BO}_{\mathcal A}\circ\iota'_\dR\circ\mathrm{BO}_{\mathfrak X'}^{-1}$,
which by Step 5 is $(\alpha_{\cris,s_0}\otimes K)^{-1}$.  Two $K_0$-linear maps with the same $K$-linear extension
are equal.
\end{proof}

\begin{remark}\label{L0087}
At points of the smooth locus, and for every prime $p$, Ito, Ito and Koshikawa compare the $F$-crystal of the K3
surface with that of the Kuga--Satake construction, and the corresponding de~Rham lattice at a lift over a totally
ramified base \cite[Lemmas~6.2, 6.3, Prop.~6.4]{IIK21}, using comparison isomorphisms that are compatible with the
Berthelot--Ogus isomorphism \cite[Prop.~11.5]{IIK21}.  The first identity of Theorem~\ref{L0086} is a comparison of this
kind; Theorem~\ref{L0115} proves it at every integral point.
\end{remark}

\subsection{Polarizations at ramified bases}
\label{L0088}

In this subsection $\kappa$ is a field of characteristic $p>0$.  For a smooth proper variety $Y$ over $\kappa$,
$F^jH^2_\dR(Y)$ is the image of $H^2(Y,\sigma_{\ge j}\Omega^\bullet_Y)\to H^2_\dR(Y)$, $\sigma_{\ge j}$ the stupid
truncation, and $c_{1,\dR}\colon\Pic(Y)\to F^1H^2_\dR(Y)$ is induced by $\mathrm{dlog}\colon\cO_Y^\times[-1]\to
\sigma_{\ge1}\Omega^\bullet_Y$; both are compatible with pull-back and with extension of $\kappa$.  We use:

\smallskip
\noindent(Cu) \emph{Curves.}  For a smooth projective connected curve $D$ over an algebraically closed
field, $\Pic^0(D)$ is the group of points of the Jacobian \cite[Thm.~III.1.2, p.~86]{Mil08}, hence divisible
\cite[Thm.~I.7.2, p.~33]{Mil08}; and the sum of the residues of a rational differential is $0$, the residue at a
point being the coefficient of $t^{-1}dt$ in a local coordinate $t$ \cite[Ch.~II]{Ser88}, see
\cite[Theorem-Definition~1.3.1, \S1.4, pp.~3--4]{Lip11}.  For an integral curve $D$ on a smooth projective surface
$Y$ and $x\in\Pic(Y)$, $x\cdot D=\deg(x|_D)$ \cite[Ch.~1, \S2.1(i)]{Huy16}, and $\deg(x|_D)=\deg\nu^*x$ for the
normalization $\nu\colon\widetilde D\to Y$ \cite[Tag~0AYU]{Stacks}.  An integral curve $C$ with $C^2=-2$ on a K3
surface over an algebraically closed field is isomorphic to $\mathbf P^1$ \cite[Ch.~2, Def.~1.2 and the paragraph
after it]{Huy16}.  \v Cech cohomology for an affine open cover computes the cohomology of quasi-coherent sheaves
\cite[Tag~01XD]{Stacks}.

\smallskip
\noindent(Lat) \emph{Lattices.}  For a K3 surface $X$ over an algebraically closed field and an algebraically closed
extension, base change is an isomorphism on Picard groups compatible with the intersection form \cite[Ch.~17,
(2.1) and Lemma~2.2, p.~365]{Huy16}; so for $X$ over $k_0$ and the fixed embedding $k_0\hookrightarrow\C$,
$\operatorname{NS}(X_{\overline K})=\operatorname{NS}(X_\C)$ as lattices.  $H^2(X_\C,\Z)$ is a unimodular lattice of rank
$22$, $\operatorname{NS}(X_\C)$ is the kernel of $H^2(X_\C,\Z)\to H^2(X_\C,\cO)$, that is
$H^2(X_\C,\Z)\cap H^{1,1}$, with the intersection form induced from $H^2$ \cite[Ch.~1, (3.1), (3.2), \S3.3,
pp.~15--16]{Huy16}, and the intersection form on $\operatorname{NS}(X_\C)$ is nondegenerate \cite[Ch.~1,
Prop.~2.4]{Huy16}.

\smallskip
\noindent(LM$'$) \emph{Flops.}  In the situation of (LM), each flop $\mathfrak X\dashrightarrow\mathfrak X^+$ of
the model is performed over $\cO_K$ \cite[Prop.~4.2, p.~12]{LM18} and induces an isomorphism $\varphi_0$ of the
special fibres; the composite $\alpha$ of the specialization isomorphisms $H^2_{\mathrm{\acute et}}((\mathfrak
X^+_0)_{\Fpbar},\Q_\ell)(1)\cong H^2_{\mathrm{\acute et}}(X_{\overline K},\Q_\ell)(1)\cong
H^2_{\mathrm{\acute et}}((\mathfrak X_0)_{\Fpbar},\Q_\ell)(1)$ satisfies $\alpha\circ(\varphi_0^*)^{-1}=r_1\cdots r_m$, where
each $r_i$ is a reflection $x\mapsto x+(x\cdot[C])[C]$ in the class of a $(-2)$-curve $C$ of $(\mathfrak
X_0)_{\Fpbar}$ or a product of three such reflections \cite[\S4.2, pp.~14--15, Lemma~4.3]{LM18}; the same formula
holds on $\operatorname{NS}$ \cite[p.~16; proof of Prop.~4.5, p.~17]{LM18}.

\begin{lemma}\label{L0089}
Let $D$ be a smooth projective connected curve over an algebraically closed field $\kappa$ of
characteristic $p$, and $L\in\Pic(D)$.  Then $c_{1,\dR}(L)=0$ if and only if $p\mid\deg L$.  For $D=\mathbf P^1$
this uses only the computation of $H^1(\mathbf P^1,\Omega^1)$.
\end{lemma}

\begin{proof}
On a curve $\sigma_{\ge1}\Omega^\bullet=\Omega^1[-1]$ and $\sigma_{\ge2}\Omega^\bullet=0$, so $F^2H^2_\dR(D)=0$, and
the sequence $0\to\sigma_{\ge1}\Omega^\bullet\to\Omega^\bullet\to\cO_D\to0$ gives the exact sequence
$H^1(D,\cO)\xrightarrow{d}H^1(D,\Omega^1)\xrightarrow{\iota}H^2_\dR(D)\to H^2(D,\cO)=0$; $c_{1,\dR}(L)=\iota(c(L))$,
with $c(L)$ the \v Cech class of $(\mathrm{dlog}f_{\alpha\beta})$ for transition functions $f_{\alpha\beta}$.
$H^2_\dR(D)$ is killed by $p$ and $\Pic^0(D)$ is divisible (Cu), so $c_{1,\dR}$ vanishes on $\Pic^0$ and
$c_{1,\dR}(L)=\deg(L)\,c_{1,\dR}(\cO(P))$ for a point $P$.  It remains to show $c_{1,\dR}(\cO(P))\ne0$.  Choose an
affine open $V\ni P$ and $f\in\kappa(D)^\times$ with $\operatorname{div}(f)|_V=P$, and put $U=D\smallsetminus\{P\}$;
for the cover $\{U,V\}$, $c(\cO(P))=\pm[df/f]$.  If $\iota(c(\cO(P)))=0$, then $df/f=dg+\omega_U-\omega_V$ on
$U\cap V$, with $g\in\cO(U\cap V)$, $\omega_U\in\Omega^1(U)$, $\omega_V\in\Omega^1(V)$.  The rational differential
$\theta=df/f-dg-\omega_U$ equals $-\omega_V$ on $U\cap V$, hence is regular on $V$, so its residues vanish on $V$.
At $Q\notin V$, $\omega_U$ is regular, $\operatorname{res}_Q(dg)=0$ (an exact differential has no term
$t^{-1}dt$), and $\operatorname{res}_Q(df/f)=\ord_Q(f)$.  So $\sum_Q\operatorname{res}_Q\theta=\sum_{Q\notin V}
\ord_Qf=\deg\operatorname{div}(f)-\ord_Pf=-1$, which contradicts the residue theorem (Cu).

For $D=\mathbf P^1$: $H^1(\mathbf P^1,\cO)=0$, so $\iota$ is injective, and with $U_0=\Spec\kappa[z]$,
$U_1=\Spec\kappa[z^{-1}]$, $H^1(\mathbf P^1,\Omega^1)=\Omega^1(U_{01})/(\Omega^1(U_0)+\Omega^1(U_1))$ has basis
$[dz/z]$, the two summands spanning $z^ndz$ for $n\ne-1$; the transition function of $\cO(1)$ is $z^{\pm1}$, so
$c_{1,\dR}(\cO(n))=\pm n[dz/z]$, and $\Pic(\mathbf P^1)=\Z\cO(1)$.
\end{proof}

\begin{lemma}\label{L0090}
Let $Y$ be a smooth projective surface over an algebraically closed field of characteristic $p$, and
$x\in\Pic(Y)$ with $c_{1,\dR}(x)\in F^2H^2_\dR(Y)$.  Then $p$ divides $x\cdot y$ for every $y\in\Pic(Y)$.
\end{lemma}

\begin{proof}
Every $y$ is an integral combination of classes of integral curves, so let $D$ be one, with normalization
$\nu\colon\widetilde D\to Y$.  The map $\nu^*\colon\Omega^\bullet_Y\to\nu_*\Omega^\bullet_{\widetilde D}$ respects the
stupid filtrations and $\nu$ is finite, so $\nu^*F^2H^2_\dR(Y)\subset F^2H^2_\dR(\widetilde D)=0$; and
$\nu^*c_{1,\dR}(x)=c_{1,\dR}(\nu^*x)$.  So $c_{1,\dR}(\nu^*x)=0$, and $p\mid\deg\nu^*x=x\cdot D$ by
Lemma~\ref{L0089} and (Cu).
\end{proof}

\begin{lemma}\label{L0091}
Let $Y$ be as in Lemma~\textup{\ref{L0090}}, $\delta\in\Pic(Y)$ with $\delta^2=-2$, and $r_\delta(x)=x+(x\cdot
\delta)\delta$.  For $x\in\Pic(Y)$, $c_{1,\dR}(x)\in F^2H^2_\dR(Y)$ if and only if $c_{1,\dR}(r_\delta x)\in
F^2H^2_\dR(Y)$, and then $c_{1,\dR}(r_\delta x)=c_{1,\dR}(x)$.  If $\delta$ is an integral combination of classes of
curves isomorphic to $\mathbf P^1$, only the case $D=\mathbf P^1$ of Lemma~\textup{\ref{L0089}} is used.
\end{lemma}

\begin{proof}
If $c_{1,\dR}(x)\in F^2$, then $p\mid x\cdot\delta$ (Lemma~\ref{L0090}), and since $H^2_\dR(Y)$ is killed by
$p$, $c_{1,\dR}(r_\delta x)=c_{1,\dR}(x)+(x\cdot\delta)c_{1,\dR}(\delta)=c_{1,\dR}(x)$.  As $\delta^2=-2$, $r_\delta$ is
an involution; apply the first part to $r_\delta x$.  If $\delta=\sum m_j[C_j]$, then $x\cdot\delta=\sum m_j(x\cdot
C_j)$, and Lemma~\ref{L0090} is needed only for $y=C_j\cong\mathbf P^1$, where $\nu$ is the inclusion.
\end{proof}

\emph{Setting for the rest of this subsection.}  Let $p$ be odd and $X$ a K3 surface over $k_0$, defined over a
number field $F\subset k_0$, such that $X_K$, $K=F_v$, has a smooth proper scheme model $\mathfrak X$ over
$\cO_K$; $e$ is the ramification index of $K$ over $\Qp$, and may be arbitrary.  Let $\overline X_0=\mathfrak
X_0\otimes\Fpbar$, $N=\operatorname{NS}(X_{\overline K})=\Pic(X_{\overline K})$, and $\mathrm{sp}\colon N\to
\operatorname{NS}(\overline X_0)$ the specialization map, an injective isometry ((ST) and the argument of
step (ii) of the proof of Lemma~\ref{L0055}, case $r=\ell$).  Put
\[
  \Lambda=\{\zeta\in N:\mathrm{sp}\,\zeta\in p\operatorname{NS}(\overline X_0)\},\qquad
  \Lambda'=\{\zeta\in N:c_{1,\dR}(\mathrm{sp}\,\zeta)\in F^2H^2_\dR(\overline X_0)\}.
\]
Both are subgroups containing $pN$, and $\Lambda\subset\Lambda'$.  We say that \emph{(Prim$_v$)} holds if
$\Lambda\ne N$, and \emph{(Good$_v$)} if $\Lambda'\ne N$; so (Good$_v$) implies (Prim$_v$).  For $\zeta\in N$
primitive and ample, a line bundle over a finite extension $K'$ of $K$ unramified at $v$, the \emph{flopped
model} $\mathfrak X'_\zeta$ is the model $\mathfrak X'$ of (LM) for $(X_{K'},\zeta)$ and $\mathfrak
X\otimes\cO_{K'}$, and $\zeta'_0$ is the specialization of $\zeta$ to $\mathfrak X'_{\zeta,0}$, big and nef.  The
special fibres of $\mathfrak X\otimes\cO_{K'}$ and $\mathfrak X'_\zeta$ are identified through the flops; the
\emph{flop transport} is the map $\psi_\zeta\colon\operatorname{NS}(\overline X_0)\to\operatorname{NS}(\mathfrak
X'_{\zeta,0}\otimes\Fpbar)$ with $\mathrm{sp}'=\psi_\zeta\circ\mathrm{sp}$, $\mathrm{sp}'$ the specialization to
$\mathfrak X'_\zeta$.  We call $\zeta$ \emph{admissible} if $\zeta'_0$ is primitive in $\Pic(\mathfrak
X'_{\zeta,0}\otimes\Fpbar)$ and $c_{1,\dR}(\zeta'_0)\notin F^2H^2_\dR(\mathfrak X'_{\zeta,0}\otimes\Fpbar)$.

\begin{corollary}\label{L0092}
In this setting, the flop transport $\psi_\zeta$, along the flops of \textup{(LM$'$)}, is a group isomorphism and
an isometry, and for $x\in\operatorname{NS}(\overline X_0)$: $x\in p\operatorname{NS}(\overline X_0)$ if and only if $\psi_\zeta(x)\in p\operatorname{NS}(\mathfrak
X'_{\zeta,0}\otimes\Fpbar)$; and $c_{1,\dR}(x)\in F^2$ if and only if $c_{1,\dR}(\psi_\zeta(x))\in F^2$.
\end{corollary}

\begin{proof}
For one flop $\mathfrak X\dashrightarrow\mathfrak X^+$, with $\varphi_0$, $\alpha$ and $r=r_1\cdots r_m$ as in (LM$'$),
and $x\in N$: by the compatibility of $c_1$ with the specializations (ST), $\alpha$ carries $c_1(\mathrm{sp}^+x)$ to
$c_1(\mathrm{sp}\,x)$, so $c_1(\mathrm{sp}\,x)=r\,\varphi_0^*c_1(\mathrm{sp}^+x)$; each reflection carries $c_1(y)$ to
$c_1(y+(y\cdot C)C)$, the cup product of Chern classes being the intersection number, and $\varphi_0^*$ commutes
with $c_1$.  So $c_1(\mathrm{sp}^+x)=c_1(\psi(\mathrm{sp}\,x))$ with $\psi=(\varphi_0^*)^{-1}\circ r^{-1}$ on
$\operatorname{NS}$, a lattice automorphism; $c_1\colon\operatorname{NS}\to H^2_{\mathrm{\acute et}}(\,\cdot\,,\Q_\ell(1))$ is
injective on a K3 surface over an algebraically closed field ($\operatorname{NS}$ is torsion-free and numerical
equivalence is trivial on it \cite[Ch.~1, Prop.~2.4]{Huy16}, and the cycle class map computes intersection
numbers), so $\mathrm{sp}^+=\psi\circ\mathrm{sp}$; this is the formula on $\operatorname{NS}$ of (LM$'$).  Iterating over the finitely many flops of (LM)
gives $\psi_\zeta$ as a composite of maps induced by isomorphisms of special fibres and of reflections in
$(-2)$-curves.  Maps of the first kind preserve both conditions, $\varphi^*$ being a filtered isomorphism of
$H^2_\dR$ commuting with $c_{1,\dR}$; reflections preserve $p$-divisibility, being group automorphisms, and the
$F^2$-condition by Lemma~\ref{L0091}, the curves being isomorphic to $\mathbf P^1$ (Cu).  Extension of
the residue field preserves both conditions.
\end{proof}

\begin{lemma}\label{L0093}
In this setting:
\begin{enumerate}[label=(\alph*)]
\item Assume \textup{(Prim$_v$)}, and let $\zeta_1\in N\smallsetminus\Lambda$ be primitive and $h\in N$ ample.
  If $\zeta_1\notin\Q h$, then $\zeta=\zeta_1+pah$ is primitive and ample, and $\zeta\notin\Lambda$, for all integers $a$
  in an arithmetic progression with $a\gg0$; if $\zeta_1\in\Q h$, then $\zeta_1=\pm h_0$ with $h_0$ the
  primitive ample generator of $\Q h\cap N$, and $\zeta=h_0$ has these properties.  Every such $\zeta$ is the
  class of a line bundle on $X_{F''}$, where $F''\subset k_0$ is a finite extension of $F$ whose completion
  $K'$ at $v$ is unramified over $K$; $\zeta'_0$ is primitive in $\Pic(\mathfrak X'_{\zeta,0}\otimes\Fpbar)$, so
  $(\mathfrak X'_\zeta,\zeta)$ is an $\cO_{K'}$-point of $\mathsf M_{2d_\zeta}$, $\zeta^2=2d_\zeta$; and the conclusions
  of Lemma~\textup{\ref{L0055}} hold for $(X,\zeta)$, with $F_0=F''$ and $\mathfrak X'=\mathfrak X'_\zeta$,
  without the hypothesis $e\le p-2$.
\item Assume \textup{(Good$_v$)}, and take $\zeta_1\notin\Lambda'$ in \textup{(a)}.  Then $\zeta$ is admissible, and
  at the closed point $s_0$ of the point $\tilde s$ of Lemma~\textup{\ref{L0055}(3)} for $(X,\zeta)$,
  $\widetilde{\mathsf M}_{2d_\zeta}\otimes W$ is formally smooth over $W$.
\end{enumerate}
In particular \textup{(Prim$_v$)} gives a primitive ample $\zeta$ with primitive specialization, and
\textup{(Good$_v$)} an admissible one.  Primitive classes outside $\Lambda$, respectively $\Lambda'$, exist under
\textup{(Prim$_v$)}, respectively \textup{(Good$_v$)}.
\end{lemma}

\begin{proof}
\emph{Primitive classes.}  If $\zeta_1=m\zeta_0\notin\Lambda$ (resp. $\notin\Lambda'$) with $\zeta_0$ primitive, then
$\zeta_0\notin\Lambda$ (resp. $\notin\Lambda'$), these being groups.

\emph{The class $\zeta$.}  If $\zeta_1\notin\Q h$, some $2\times2$ minor $\Delta$ of the coordinates of $(\zeta_1,h)$
in a basis of $N$ is nonzero, and a prime dividing every coordinate of $\zeta_1+pah$ divides $\Delta$.  It is not
$p$, since $\zeta_1+pah\equiv\zeta_1\not\equiv0\bmod p$.  For a prime $r\mid\Delta$, $r\ne p$: if $h\equiv0\bmod r$
then $\zeta_1+pah\equiv\zeta_1\not\equiv0$; otherwise $r$ divides $\zeta_1+pah$ for at most one class of $a$ modulo
$r$.  By the Chinese remainder theorem $\zeta_1+pah$ is primitive for all $a$ in a residue class modulo the
product of these $r$.  For $a\gg0$ it is ample: $\zeta_1+pah=pa(h+\zeta_1/(pa))$, the ample cone is open
\cite[Ch.~8, Cor.~1.4, p.~145]{Huy16}, and an integral class in it is ample \cite[Ch.~8, Thm.~1.2 and
Rem.~1.3(iv), pp.~144--145]{Huy16}.  And $\zeta\equiv\zeta_1\bmod pN$, so
$\zeta\notin\Lambda$ (resp. $\notin\Lambda'$).  If $\zeta_1\in\Q h$, write $h=c\,h_0$ with $c$ a positive integer;
$h_0$ is ample, and $\zeta_1=\pm h_0$, so $h_0\notin\Lambda$ (resp. $\notin\Lambda'$).

\emph{Field of definition.}  The inertia group at $v$ acts trivially on $N\subset H^2(X_{\overline K},\Q_\ell(1))$
(ST); so the stabilizer $H$ of $\zeta$ in $\Gal(k_0/F)$, an open subgroup, has fixed field $F_2$ whose completion
at $v$, the fixed field of the stabilizer of $\zeta$ in the decomposition group, is unramified over $K$.  The
class $\zeta$ is then an $F_2$-point of the relative Picard sheaf, the obstruction to its being a line bundle lies
in a Brauer group \cite[Ch.~17, \S2.2, p.~366]{Huy16}, and by (Br) and
Lemma~\ref{L0051}(3) it is the class of a line bundle on $X_{F''}$ for a $v$-unramified enlargement $F''$
of $F_2$, as in step (i) of the proof of Lemma~\ref{L0055}.  The line bundle extends to the regular
$\mathfrak X\otimes\cO_{K'}$, and primitivity in $\Pic(X_{\overline K})$ is unchanged.

\emph{Primitivity of $\zeta'_0$.}  $\mathrm{sp}\,\zeta\notin p\operatorname{NS}(\overline X_0)$, so $\zeta'_0=
\psi_\zeta(\mathrm{sp}\,\zeta)\notin p\operatorname{NS}$ (Corollary~\ref{L0092}).  No prime $\ell\ne p$
divides $\zeta'_0$, by the case $r=\ell$ of step (ii) of the proof of Lemma~\ref{L0055}, which holds
for the algebraic space $\mathfrak X'_\zeta$ at any $e$.  So $\zeta'_0$ is primitive, $\operatorname{NS}$ being
torsion-free, and $(\mathfrak X'_\zeta,\zeta)$ is an $\cO_{K'}$-point of $\mathsf M_{2d_\zeta}$ ((MP)(a)).  The proof of
Lemma~\ref{L0055} uses $e\le p-2$ only for this primitivity (step (ii)); its other steps hold at any
$e$, all its further extensions being unramified at $v$.  This proves (a).

\emph{(b).}  $c_{1,\dR}(\mathrm{sp}\,\zeta)\notin F^2$, so $c_{1,\dR}(\zeta'_0)\notin F^2$
(Corollary~\ref{L0092}).  So $\zeta$ is admissible, and (MP$''$) gives the formal smoothness at the
point $(\mathfrak X'_{\zeta,0},\zeta'_0)$; $\widetilde{\mathsf M}_{2d_\zeta}\to\mathsf M_{2d_\zeta}$ is \'etale.
\end{proof}

\begin{lemma}\label{L0094}
In this setting, if $\overline X_0$ has finite height, then $\Lambda'=\Lambda$; so \textup{(Good$_v$)} and
\textup{(Prim$_v$)} are equivalent.
\end{lemma}

\begin{proof}
Let $\zeta_1\notin\Lambda$; we show $\zeta_1\notin\Lambda'$.  Write $\zeta_1=m\zeta_0$, $\zeta_0$ primitive; $p\nmid m$,
since $pN\subset\Lambda$, and $N/\Lambda$, $N/\Lambda'$ are killed by $p$, so multiplication by $m$ is invertible on
them: $\zeta_0\notin\Lambda$, and $\zeta_0\in\Lambda'$ if and only if $\zeta_1\in\Lambda'$.  So let $\zeta_1$ be primitive.
Lemma~\ref{L0093}(a) gives $\zeta$ with $\zeta\equiv\zeta_1\bmod pN$ or $\zeta=\pm\zeta_1$, so $\zeta\in\Lambda'$
if and only if $\zeta_1\in\Lambda'$, and $\zeta'_0$ is a primitive quasi-polarization of $\mathfrak X'_{\zeta,0}$, which
is $\mathfrak X_0\otimes\F_{q'}$ through the flops and has finite height.  By Lemma~\ref{L0073},
$c_{1,\dR}(\zeta'_0)\notin F^2$; by Corollary~\ref{L0092}, $c_{1,\dR}(\mathrm{sp}\,\zeta)\notin F^2$.  So
$\zeta\notin\Lambda'$, hence $\zeta_1\notin\Lambda'$.
\end{proof}

Lemma~\ref{L0094} also follows from a theorem of Ogus: for a K3 surface of finite height over a field of
characteristic $p$, $c_1$ induces an injection $\operatorname{NS}/p\operatorname{NS}\hookrightarrow H^{1,1}=
F^1H^2_\dR/F^2H^2_\dR$ \cite[Ch.~17, Prop.~2.1, pp.~364--365]{Huy16}; here $F^1/F^2=H^1(\Omega^1)$ by the
degeneration of the Hodge--de~Rham spectral sequence of a K3 surface, and the image of $c_{1,\dR}(x)$ in it is
$c_1(x)$, the projection $\sigma_{\ge1}\Omega^\bullet\to\Omega^1[-1]$ carrying $\mathrm{dlog}$ to $\mathrm{dlog}$.  So
$c_{1,\dR}(x)\in F^2$ implies $x\in p\operatorname{NS}(\overline X_0)$ for every $x\in\operatorname{NS}(\overline X_0)$,
and $\Lambda'\subset\Lambda$.

\begin{proposition}\label{L0095}
In this setting, let $\rho$ be the rank of $N$ and $G$ its intersection form.
\begin{enumerate}[label=(\arabic*)]
\item $\Lambda'/pN$ lies in the radical of $G\bmod p$ on $N/pN$.  So if \textup{(Good$_v$)} fails, every
  intersection number $x\cdot y$, $x,y\in N$, is divisible by $p$; if \textup{(Prim$_v$)} fails, by $p^2$.
\item If $G\not\equiv0\bmod p$, then \textup{(Good$_v$)} holds.  If $X$ has a polarization whose primitive root
  $\xi'$ has degree $2d$ with $p\nmid d$, then $\xi'$ is admissible.
\item $\operatorname{rank}_{\F_p}(G\bmod p)\ge2\rho-22$; in particular, if $\rho\ge12$, then $G\not\equiv0\bmod p$
  and \textup{(Good$_v$)} holds.
\item If $X$ has a polarization whose primitive root has degree $2d$ with $p^2\nmid d$, then its specialization
  to the model $\mathfrak X'$ of \textup{(LM)} is primitive, at every $e$
  \textup{(Corollary~\ref{L0056})}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $x\in\Lambda'$ and $y\in N$, Lemma~\ref{L0090} on $\overline X_0$ gives $p\mid\mathrm{sp}\,x\cdot\mathrm{sp}\,
y=x\cdot y$.  If (Prim$_v$) fails, $\mathrm{sp}\,x$, $\mathrm{sp}\,y\in p\operatorname{NS}(\overline X_0)$, so $p^2\mid x\cdot
y$.

(2) The first sentence is the contrapositive of (1).  For $\xi'$: since $p$ is odd, $p\nmid\xi'\cdot\xi'=2d$,
so $\xi'\notin\Lambda'$.  The specialization $\xi'_0$ on $\mathfrak X'$ (after the unramified extension of step (i)
of the proof of Lemma~\ref{L0055}) has $\xi_0'^2=2d$ (the case $r=\ell$ of its step (ii), with the
compatibility with cup products); a factor $p$ would give $p^2\mid2d$, and a factor $\ell\ne p$ is excluded by
that case; and $c_{1,\dR}(\xi'_0)\notin F^2$ by Lemma~\ref{L0090}, since $\xi'_0\cdot\xi'_0\not\equiv0\bmod p$.

(3) By (Lat), $N=\operatorname{NS}(X_\C)$ as lattices, and $N$ is primitive in the unimodular lattice
$L=H^2(X_\C,\Z)$ of rank $22$, being $L\cap H^{1,1}$, and nondegenerate.  Let $T=N^\perp\subset L$.  As $N$ is a
direct summand of the unimodular $L$, $l\mapsto\langle l,\cdot\rangle|_N$ maps $L$ onto $N^\vee$ with kernel $T$,
and $N\cap T=0$, so $N^\vee/N\cong L/(N\oplus T)\cong T^\vee/T$, the second by the same argument for the
primitive nondegenerate $T$.  Now $(N\cap pN^\vee)/pN$ is the radical of $G\bmod p$, and $y\mapsto y/p$ maps it
isomorphically onto the $p$-torsion of $N^\vee/N$; so its dimension is the number of generators of the $p$-part of
$N^\vee/N\cong T^\vee/T$, a quotient of $T^\vee\cong\Z^{22-\rho}$, hence at most $22-\rho$.  So $\operatorname{rank}
(G\bmod p)\ge\rho-(22-\rho)$.

(4) is Corollary~\ref{L0056}.
\end{proof}

\subsection{Divisor classes and cycles over ramified bases}
\label{L0096}

\begin{lemma}\label{L0097}
Let $K/\Qp$ be finite, of any ramification index, with residue field $\F_q$, $W=W(\F_q)$, and let $\mathfrak
Y_1$, $\mathfrak Y_2$ be smooth proper models over $\cO_K$ of a K3 surface $X_K$, each a scheme or as in
\textup{(Sp)}.  Put
$\tau=\beta_{\mathfrak Y_2}^{-1}\circ\beta_{\mathfrak Y_1}\colon H^\bullet_\cris(\mathfrak Y_{1,0}/W)[1/p]\to
H^\bullet_\cris(\mathfrak Y_{2,0}/W)[1/p]$.  Then $\tau\otimes K=\mathrm{BO}_{\mathfrak Y_2}\circ\mathrm{BO}_{\mathfrak
Y_1}^{-1}$, and the assertions \textup{(1)}--\textup{(4)} of Lemma~\textup{\ref{L0059}} hold for $\tau$, the
second assertion of \textup{(2)} for line bundles on $X_K$ that extend to both models.
\end{lemma}

\begin{proof}
By (cris)(c) and (Sp), $(\beta_{\mathfrak Y_i}\otimes1)\circ\mathrm{BO}_{\mathfrak Y_i}$ is induced by $\gamma_{X_K}^{-1}$
for $i=1,2$, which gives the first assertion.  The proof of Lemma~\ref{L0059} then applies with $\beta$ in
place of $\mathrm{BO}$: in (1), when $\mathcal Y=\mathfrak Y_1\times_{\cO_K}\mathfrak Y_2$ is a scheme, it uses about $\mathcal Y$
only that it is a smooth proper scheme over the discrete valuation ring $\cO_K$, so regular, with the resolution property, that the closure $\Gamma$ of the diagonal is
integral and flat with special fibre the principal divisor $V(\pi)$, of pure dimension $2$, (cris)(a) for the
projections and (cris)(b) for $\mathcal Y$ \cite[Cor.~11.6, p.~62]{IIK21}, which hold over $\cO_K$ of any
ramification, and in general the step of the proof of \cite[Lemma~8.1, p.~43]{CLL19} used in Lemma~\ref{L0059}(1), which is
proved over every such $K$, with the first assertion and the injectivity of
$H_\cris(\mathfrak Y_{2,0}/W)[1/p]\to H_\cris(\mathfrak Y_{2,0}/W)\otimes_WK$; in (2) the extensions of the line bundle to the models; and (3), (4) concern the special fibres,
with Lemma~\ref{L0052} and (Fl) for the extensions of the residue field.
\end{proof}

\begin{theorem}\label{L0098}
In the setting of \S\textup{\ref{L0088}} ($p$ odd; $X$ a K3 surface over $k_0$ defined over $F$; $K=F_v$
of ramification index $e$; a smooth proper scheme model $\mathfrak X$ over $\cO_K$), assume one of:
\begin{enumerate}[label=(B\arabic*)]
\item $\overline X_0$ has finite height and $e\le p-2$;
\item $\overline X_0$ has finite height and \textup{(Prim$_v$)} holds;
\item $\overline X_0$ is supersingular and $X$ has a polarization whose primitive root is admissible;
\item $\overline X_0$ is supersingular and \textup{(Good$_v$)} holds;
\item the intersection form of $\operatorname{NS}(X_{\overline K})$ is not identically $0$ modulo $p$, for instance
  $\rho(X_{\overline K})\ge12$, or $X$ has a polarization whose primitive root has degree $2d$ with $p\nmid d$.
\end{enumerate}
Then $X$ has an admissible polarization $\zeta$: in case \textup{(B1)} the primitive root of any polarization, in
case \textup{(B3)} the given one, in case \textup{(B5)} with $p\nmid d$ the given primitive root of degree $2d$, and
in every case one given by Lemma~\textup{\ref{L0093}(b)}.  Let $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$,
$\mathfrak X'=\mathfrak X'_\zeta$, $\iota^{\mathrm{MP}}$ and $\tilde s$ be as in Lemma~\textup{\ref{L0055}} for
$(X,\zeta)$ \textup{(Lemma~\ref{L0093}(a))}, and assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and
\textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Then the conclusions \textup{(1)} and \textup{(2)} of
Theorem~\textup{\ref{L0061}} hold for $X$, with the notation of \S\textup{\ref{L0060}} formed
for $\zeta$ in place of $\xi'$, for $A^{\mathrm{MP}}$, and for $\mathfrak Y=\mathfrak X'_\zeta$ over $\cO_{F_{1,v}}$;
and also for $\mathfrak Y=\mathfrak X\otimes\cO_{F_{1,v}}$.  The numbers $\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$
and $\dim G_X-\dim T_X$ do not depend on the choice of $\zeta$.
\end{theorem}

\begin{proof}
\emph{The polarization.}  The field of definition of the class of a polarization, or of its primitive root, can be
taken unramified at $v$, as in the proof of Lemma~\ref{L0093}(a).  In each case (Good$_v$) holds.  In
case (B1), the primitive root $\xi'$ of a polarization has primitive specialization $\xi'_0$
(Lemma~\ref{L0055}(3)), so $\mathrm{sp}\,\xi'\notin p\operatorname{NS}(\overline X_0)$
(Corollary~\ref{L0092}), and (Prim$_v$) holds; then (Good$_v$) holds by Lemma~\ref{L0094}, as
in case (B2).  In case (B3), $c_{1,\dR}(\xi'_0)\notin F^2$ gives $\xi'\notin\Lambda'$ (Corollary~\ref{L0092}).
In case (B4) it is the hypothesis, and in case (B5) it is Proposition~\ref{L0095}(2), with (3) when
$\rho(X_{\overline K})\ge12$, and $\xi'\cdot\xi'=2d\not\equiv0\bmod p$ when $p\nmid d$.  So
Lemma~\ref{L0093}(b) gives an admissible $\zeta$.  In case (B1) $\xi'$ itself is admissible, since
$c_{1,\dR}(\xi'_0)\notin F^2$ by Lemma~\ref{L0073}; in case (B3) by hypothesis; and in case (B5) with
$p\nmid d$ by Proposition~\ref{L0095}(2).  For an admissible $\zeta$, $\zeta'_0$ is primitive, so the
conclusions of Lemma~\ref{L0055} hold for $(X,\zeta)$ at the given $e$, with $\zeta$ defined over a number
field as in the proof of Lemma~\ref{L0093}(a) (\emph{Field of definition}); that proof uses $e\le p-2$
only for this primitivity (\emph{Primitivity of $\zeta'_0$}).  The closed
point $s_0$ of $\tilde s$ is a point at which $\widetilde{\mathsf M}_{2d_\zeta}\otimes W$ is formally smooth
((MP$''$), $c_{1,\dR}(\zeta'_0)\notin F^2$).

\emph{The proof of Theorem~\ref{L0061}, over $K=F_{1,v}$.}  We rename $F_1$ as $F$, its residue field as
$\F_q$, $W=W(\F_q)$, $K_0=W[1/p]$; now $\mathfrak X'$ and $\mathcal A$ are over $\cO_K$, $\tilde s$ is an
$\cO_K$-point, $\mathrm{BO}_{\mathfrak Y}\colon H_\dR(X_K/K)\to H_\cris(Y_0/W)\otimes_WK$, and the readings are
taken in $k_0$-bases through it.  The proof of Theorem~\ref{L0061}, and those of
Lemmas~\ref{L0064}, \ref{L0065}, \ref{L0066} and~\ref{L0067}, apply with three
changes.
\begin{enumerate}[label=(\roman*)]
\item In Step~1, Theorem~\ref{L0086} at $\tilde s$ gives $\iota'_\cris=\alpha_{\cris,s_0}^{-1}$, followed by the
  inclusion of $L_{\cris,s_0}[1/p]$; this replaces (MP)(c) at the $W$-point.
\item In Step~2e, and wherever the model $\mathfrak X$ replaces $\mathfrak X'$, Lemma~\ref{L0097}
  replaces Lemma~\ref{L0059}, with $\tau=\beta_{\mathfrak X'}^{-1}\circ\beta_{\mathfrak X}$; by
  Lemma~\ref{L0055}(4), $(\iota^{\mathfrak X}_\cris\otimes K)=(\iota'_\cris\otimes K)\circ(\tau\otimes K)$, so
  $\iota^{\mathfrak X}_\cris=\iota'_\cris\circ\tau$.
\item The other steps use the special fibres, the base change of Lemma~\ref{L0052}, the
  $v$-unramified enlargements of Lemma~\ref{L0051}, which keep $e$, the $\ell$-adic realization of (MP)(b)
  and smooth and proper base change along $\tilde s$, (MP)(d) at $s_0$, Corollary~\ref{L0025} and
  Lemma~\ref{L0048}, Theorem~\ref{L0040}(1), (3), and (A1)--(A4), (A3$'$), (A4$'$) for
  $A^{\mathrm{MP}}$; all of these hold over $\cO_K$ of any ramification, the last by hypothesis.
\end{enumerate}

\emph{Independence of $\zeta$.}  $\iota^{\mathrm{MP}}$ is a motivated isomorphism of $P$ onto $M$, so $G_X$ is the
motivic Galois group of $P$, which is that of $h^2(X)(1)=\Q\zeta\oplus P$; as a group acting on $H^2_\dR(X/k_0)(1)$
it does not depend on $\zeta$, and it fixes the classes of all line bundles on $X$.  The torus $T_X$ fixes
$c_1(\zeta'_0)$ (Lemma~\ref{L0058}(iii)), so it is the connected Frobenius torus of
$H^2_\cris(Y_0)(1)[1/p]$, whose Frobenius eigenvalues are those of $H^2(\overline X_0,\Q_\ell(1))$ (KM) and do not
depend on $\zeta$; so neither does $\dim T_X$.  By (cris)(c),
$\mathrm{BO}_{\mathfrak Y}^{-1}\bigl(H^2_\cris(Y_0)(1)^{T_X}\otimes K\bigr)=\gamma_{X_K}\bigl(D_\cris(H^2(X_{\overline
K},\Qp(1)))^{T_X}\otimes K\bigr)$, which depends neither on $\zeta$ nor on $\mathfrak Y$, $\beta_{\mathfrak Y}$ being
Frobenius-equivariant.  Since $H^2_\cris(Y_0)(1)^{T_X}=K_0\,c_1(\zeta'_0)\oplus P_\cris(\mathfrak Y)^{T_X}$ and $G_X$ fixes
$c_{1,\dR}(\zeta)$, the pointwise stabilizer in $G_X$ of the $T_X$-invariants of $P$ is that of the $T_X$-invariants
of $H^2(X)(1)$, transported by $\mathrm{BO}_{\mathfrak Y}$.  By Lemma~\ref{L0032}(2), and since the marked
classes span $P^{H_X}$ (Step~4 of the proof of Theorem~\ref{L0061}(1)), it is the conjugate of
$\operatorname{Fix}_{G_X}(P^{T_X})$ by the comparison point $\rho_M(x)\in G_X(\Cp)$.  The fields $F_1$ for two choices
of $\zeta$ have a common $v$-unramified enlargement, over which both subspaces are formed
(Lemma~\ref{L0052}), and a connected Frobenius torus does not change when Frobenius is replaced by a
power; so neither $\dim T_X$ nor $\dim\operatorname{Fix}_{G_X}(P^{T_X})$ depends on $\zeta$.
\end{proof}

\subsection{Superspecial points}
\label{L0099}

A point $s_0$ of $\widetilde{\mathsf M}_{2d}$ over a perfect field $k$, with K3 surface $X_{s_0}$ and primitive
quasi-polarization $\xi_{s_0}$, is \emph{superspecial} if $c_{1,\dR}(\xi_{s_0})\in F^2H^2_\dR(X_{s_0}/k)$.  Then
$v_p(d)=1$ \cite[Thm.~2.8(4), p.~10]{MP15}; $X_{s_0}$ has infinite height by Lemma~\ref{L0073}, so
$X_{s_0}\otimes\bar k$ is supersingular, and its Picard number is $22$ \cite[Thm.~1, p.~1]{MP15}, see
\cite[Remark~1.6(3)]{IIK21}.  At every other point $c_{1,\dR}(\xi_{s_0})\notin F^2$, and
$\widetilde{\mathsf M}_{2d}\otimes W(k)$ is formally smooth there (MP$''$).  We use the following inputs.

\smallskip
\noindent(Og) \emph{Ogus's normal form.}  If $s_0$ is superspecial, the deformation ring of
$(X_{s_0},\xi_{s_0})$ is isomorphic to $W(k)[[t_1,\dots,t_{10},u_1,\dots,u_{10}]]/(\sum_it_iu_i-\deg\xi_{s_0})$
\cite[proof of Thm.~2.8(4), p.~10]{MP15}, after Ogus \cite[Prop.~2.2.1, p.~16]{Ogu79}.

\smallskip
\noindent(Def) \emph{Deformations.}  For a K3 surface $X_0$ over a perfect field $k$ of characteristic $p$, the
deformation functor of $X_0$ is pro-represented by a formally smooth $W(k)$-algebra of relative dimension $20$, and
for $L\in\Pic(X_0)$ that of $(X_0,L)$ by its quotient by one element $f_L$ \cite[Thm.~2.8(1), (2), p.~10]{MP15},
\cite[Ch.~9, Thm.~5.4]{Huy16}.  The tangent space of the latter modulo $p$ is the kernel of $\kappa\mapsto
\kappa\lrcorner c_1^{\mathrm{Hdg}}(L)\in H^2(X_0,\cO)$, $c_1^{\mathrm{Hdg}}(L)\in H^1(X_0,\Omega^1)$ the Hodge Chern class \cite[(2.1.2), (2.2.3), pp.~15--16]{Ogu79};
the pairing $H^1(X_0,T_{X_0})\times H^1(X_0,\Omega^1)\to H^2(X_0,\cO)$ is perfect; and the Hodge--de~Rham spectral
sequence of $X_0$ degenerates \cite[Cor.~2.4, p.~255]{DI87}, $X_0$ lifting to $W(k)$ \cite[Ch.~9,
Prop.~5.2]{Huy16}, so that $F^1/F^2=H^1(X_0,\Omega^1)$ and $c_{1,\dR}(L)\notin F^2$ if and only if
$c_1^{\mathrm{Hdg}}(L)\ne0$.

\smallskip
\noindent(Ab) \emph{Abelian varieties.}  For an abelian variety $A_0$ of dimension $g$ over a perfect field $k$,
the deformation functor of $A_0$ is pro-represented by a formally smooth $W(k)$-algebra of relative dimension
$g^2$, carrying a formal abelian scheme \cite[Cor.~2.9]{CO06}.  An abelian scheme over a discrete valuation ring
is the N\'eron model of its generic fibre, so endomorphisms of the generic fibre extend to it
\cite[\S1.2, Prop.~8]{BLR90}.  For a complex abelian variety $B$, the Hodge classes of type $(0,0)$ in
$\End(H^1_B(B,\Q))$ are the rational endomorphisms.

\smallskip
\noindent(Rig) \emph{Rigid analytic facts.}  Let $k$ be a perfect field of characteristic $p$, $K_0=W(k)[1/p]$, $K_1$
a finite extension of $K_0$ and $D$ the open unit
polydisc over $K_1$.  A function on $D$ with supremum at most $1$ has its Taylor coefficients in $\cO_{K_1}$; $\cO(D)$
is a domain, and a function vanishing on a nonempty affinoid subdomain is $0$; a function with all partial
derivatives $0$ is constant.  A complete local noetherian domain flat over $W(k)$, of dimension at least $1$, with residue field finite over $k$, has a
$W(k)$-algebra map to the ring of integers of a finite extension of $K_0$.

\emph{Proofs of (Rig).}  Write $f=\sum_\nu a_\nu x^\nu\in\cO(D)$, convergent on $D$.  For $r\in|\overline K_1^\times|$, $r<1$, the
supremum of $|f|$ on the closed polydisc of radius $r$ is $\max_\nu|a_\nu|r^{|\nu|}$ (maximum principle for the Gauss
norm); so $|f|\le1$ gives $|a_\nu|\le r^{-|\nu|}$ for all such $r$, hence $|a_\nu|\le1$.  The ring $\cO(D)$ lies in
$K_1[[x]]$, a domain.  A nonempty affinoid subdomain $U\subset D$ contains a closed polydisc $B$ around a
$\overline K_1$-point $y$, and the Taylor expansion of $f$ at $y$ is convergent on $B$, so $f|_U=0$ forces all derivatives
of $f$ at $y$ to vanish; since $D$ is the increasing union of closed polydiscs centred at $y$ (a point of $D$), $f=0$.  If
all $\partial f/\partial x_i=0$, then $\nu_ia_\nu=0$ for all $\nu$, and $K_1$ has characteristic $0$, so $f=a_0$.  Finally
let $R$ be a complete local noetherian domain, flat over $W(k)$, of dimension $n+1\ge1$, with residue field finite over
$k$.  As $p\in\mathfrak m_R$ is a nonzerodivisor, $\dim R/pR=n$; choose $t_1,\dots,t_n\in\mathfrak m_R$ lifting a system of
parameters of $R/pR$, and let $A=W(k)[[t_1,\dots,t_n]]\to R$ be the continuous $W(k)$-algebra map they define.  Then
$R/(p,t_1,\dots,t_n)$ has finite length with residue field finite over $k$, so it is finite over $k$, and $R$, being
complete, is finite over $A$ by Nakayama's lemma for complete modules \cite[Tag~031D]{Stacks}; $A\to R$ is injective, its kernel $\mathfrak q$
being prime with $\dim A/\mathfrak q=\dim R=\dim A$.  Let $Q$ be a prime of $R$ over $(t_1,\dots,t_n)$
\cite[Tag~00GQ]{Stacks}; then $R/Q$ is a domain finite over $W(k)$ and containing it, so $L=(R/Q)[1/p]$ is a finite field
extension of $K_0$ and $R/Q\subset\cO_L$.

\smallskip
\noindent(Disc) \emph{Discriminants.}  For a supersingular K3 surface $Y$ over an algebraically closed field of
characteristic $p$, $\operatorname{NS}(Y)^\vee/\operatorname{NS}(Y)$ is a $p$-group of order $p^{2\sigma_0}$ with
$1\le\sigma_0\le10$ \cite[\S4.3]{Lie16}, after Artin and Ogus.

\begin{lemma}\label{L0100}
Let $p$ be odd, $s_0\in\widetilde{\mathsf M}_{2d}(\F_q)$ superspecial, $W=W(\F_q)$, $R_0$ the deformation ring of
$X_{s_0}$ and $R$ the complete local ring of $\widetilde{\mathsf M}_{2d}\otimes W$ at $s_0$.  Then $R_0\cong
W[[t_1,\dots,t_{10},u_1,\dots,u_{10}]]$, and $R=R_0/(f)$ with $f=(\text{unit})\cdot(\sum_it_iu_i-2d)$; and $R\cong
W[[y]][T]/(T^2-b)$, where $y=(T',t_2,\dots,t_{10},u_2,\dots,u_{10})$ and $b=T'^2-\sum_{i\ge2}t_iu_i+2d$, so that
$b\in(p,y)$ and $b\bmod p$ is a nondegenerate quadratic form of rank $19$ in $y$.
\end{lemma}

\begin{proof}
$R$ pro-represents the deformations of $(X_{s_0},\xi_{s_0})$ (as in the proof of Lemma~\ref{L0073},
\emph{Smoothness}), so $R=R_0/(f_\xi)$ (Def), and $R\cong W[[t,u]]/(\sum t_iu_i-2d)$ (Og).  The linear part of
$f_\xi$ modulo $p$ is $\kappa\mapsto\kappa\lrcorner c_1^{\mathrm{Hdg}}(\xi_{s_0})$ (Def), which is $0$ since
$c_{1,\dR}(\xi_{s_0})\in F^2$; so $f_\xi\in(p)+\mathfrak m_{R_0}^2$, and $\mathfrak m_{R_0}/(\mathfrak m_{R_0}^2+p)\to
\mathfrak m_R/(\mathfrak m_R^2+p)$ is an isomorphism of $20$-dimensional spaces.  Lift the $t_i$, $u_i$ to $R_0$;
the resulting $W$-algebra map $W[[t,u]]\to R_0$ is surjective on cotangent spaces modulo $p$, hence surjective,
hence an isomorphism, both rings being regular complete local of dimension $21$.  The kernels of the two
surjections onto $R$ are then the same principal ideal, so $f_\xi$ is a unit times $\sum t_iu_i-2d$.  As $p$ is
odd, put $t_1=T+T'$ and $u_1=T-T'$; then $\sum t_iu_i-2d=T^2-b$.  By Weierstrass division by the monic $T^2-b$,
$W[[y,T]]/(T^2-b)=W[[y]][T]/(T^2-b)$.  Modulo $p$, $b=T'^2-\sum_{i\ge2}t_iu_i$ has rank $19$.
\end{proof}

\begin{lemma}\label{L0101}
Let $W'=W(k')$ with $k'$ perfect, $K'_0=W'[1/p]$, and $R=W'[[y_1,\dots,y_m]][T]/(T^2-b)$ with $b\in(p,y)$ such that
$b\bmod p$ is not a square in $\bar k'[[y]]$, for instance if its quadratic part has rank at least $2$.  Let
$Z=(\Spf R)^{\mathrm{rig}}$.  Then every $g\in\cO(Z)$ with $dg=0$ lies in $K'_0$; $Z\otimes K_1$ is connected for
every finite extension $K_1$ of $K'_0$; and a function $g$ with $dg=0$ vanishing at one point of $Z$ is $0$.
\end{lemma}

\begin{proof}
$Z$ is the zero locus of $T^2-b$ in the open unit polydisc $D$ in $y$, $|T|<1$ being automatic, and the admissible
union of the affinoids $Z_r=Z\cap\{|y|\le r\}$, with $\cO(Z_r)$ free over $\cO(B_r)$ on $\{1,T\}$, $B_r$ the closed
polydisc of radius $r$.  So $g=\alpha+\beta T$ with $\alpha,\beta\in\cO(D)$.  As $b\bmod p\ne0$, $b\ne0$; choose a
point $a$ of $D$, after a finite extension, with $b(a)\ne0$, and a closed polydisc $B\ni a$ on which $b$ is a unit.
Then $Z\cap(B\times D)$ is finite \'etale over $B$, $dT=T\,db/(2b)$, and $dg=d\alpha+T(d\beta+\beta\,db/(2b))$, so
$d\alpha=0$ and $d\beta+\beta\,db/(2b)=0$ on $B$; hence $d(\beta^2b)=2\beta b(d\beta+\beta\,db/(2b))=0$ on $B$.  By
(Rig) these vanish on $D$, and $\alpha=c_1$, $\beta^2b=c_2$ are constants in $K'_0$.  If $\beta\ne0$, then $c_2\ne0$,
$\beta$ is a unit, and $b=h^2$ with $h=\gamma/\beta$, $\gamma^2=c_2$, over $K_1=K'_0(\gamma)$; $|h|^2=|b|\le1$, so $h$
has integral Taylor coefficients (Rig), and $b\bmod\mathfrak m_{K_1}$ is a square, a contradiction.  So
$g=c_1\in K'_0$.  If $b\bmod p=\bar h^2$ with $\bar h\in\mathfrak m$, its quadratic part is the square of the linear
part of $\bar h$, of rank at most $1$.  An idempotent $\varepsilon$ of $\cO(Z\otimes K_1)$ has $(2\varepsilon-1)d\varepsilon
=0$ with $2\varepsilon-1$ a unit, so $d\varepsilon=0$, and the hypothesis is stable under the extension; so
$\varepsilon\in\{0,1\}$.  The last assertion follows from the first.
\end{proof}

\begin{lemma}\label{L0102}
Let $s_0$ and $R_0$ be as in Lemma~\textup{\ref{L0100}}, and $L\in\Pic(X_{s_0}\otimes\F_{q'})$ with
$c_{1,\dR}(L)\notin F^2H^2_\dR$.  Then there are a finite extension $L'$ of $W(\F_{q'})[1/p]$ and an
$\cO_{L'}$-point $y_L$ of $\Spf R$ such that $L$ lifts to a line bundle $\cL$ on the K3 algebraic space
$\mathfrak X_{y_L}$ of $y_L$.
\end{lemma}

\begin{proof}
Replace $\F_q$ by $\F_{q'}$.  By (Def), $c_1^{\mathrm{Hdg}}(L)\ne0$, the tangent space of $V(f_L)$ modulo $p$ is a hyperplane
$H$, and $f_L\bmod p=\ell_L+(\text{order}\ge2)$ with $\ell_L\ne0$, $H=\ker\ell_L$.  So $V(f_L\bmod p)$ is regular of
dimension $19$ with tangent space $H$.  By Lemma~\ref{L0100}, $f_\xi\bmod p$ is a unit times the
nondegenerate quadratic form $\bar q=\sum t_iu_i$ of rank $20$; its image in the coordinate ring of $V(f_L\bmod p)$ has
quadratic initial form a unit times $\bar q|_H$, of rank at least $18$, so it is nonzero there, and
$R_0/(p,f_\xi,f_L)$ has dimension $18$.  A minimal prime $\mathfrak P\supset(f_\xi,f_L)$ of the regular local ring
$R_0$, of dimension $21$, has height at most $2$, so $\dim R_0/\mathfrak P\ge19$; hence $p\notin\mathfrak P$, and
$R_0/\mathfrak P$ is a complete local domain, flat over $W$, of dimension at least $19$.  By (Rig) it has a point
in $\cO_{L'}$, which kills $f_\xi$ and $f_L$: an $\cO_{L'}$-point $y_L$ of $\Spf R$ over which $L$ lifts compatibly to
the thickenings of $X_{s_0}$, uniquely as $H^1(X_{s_0},\cO)=0$.  Grothendieck's existence theorem for the proper
algebraic space $\mathfrak X_{y_L}$ \cite[Tag~08BE]{Stacks} gives $\cL$.
\end{proof}

\begin{lemma}\label{L0103}
Let $Y$ be a supersingular K3 surface over an algebraically closed field of odd characteristic $p$, and
$\xi_0\in\operatorname{NS}(Y)$ primitive.  Then the classes $L\in\xi_0^\perp$ with $c_{1,\dR}(L)\notin F^2H^2_\dR(Y)$
generate the group $\xi_0^\perp\subset\operatorname{NS}(Y)$.
\end{lemma}

\begin{proof}
Let $\Lambda'_0=\{x\in\operatorname{NS}(Y):c_{1,\dR}(x)\in F^2\}$, a subgroup containing $p\operatorname{NS}(Y)$; by
Lemma~\ref{L0090}, $\Lambda'_0\subset p\operatorname{NS}(Y)^\vee$.  If $\xi_0^\perp\subset\Lambda'_0$, then
$\xi_0^\perp/p\xi_0^\perp$, of order $p^{21}$ ($\xi_0^\perp$ is saturated and $\rho(Y)=22$ \cite[Thm.~1]{MP15}), would
inject into $p\operatorname{NS}^\vee/p\operatorname{NS}\cong\operatorname{NS}^\vee/\operatorname{NS}$, of order at most
$p^{20}$ (Disc).  So $H=\Lambda'_0\cap\xi_0^\perp$ is a proper subgroup of $\xi_0^\perp$, and for $x\in H$ and
$z\in\xi_0^\perp\smallsetminus H$, $x=(x+z)-z$ with $x+z$, $z\notin H$.
\end{proof}

\begin{proposition}\label{L0104}
Let $\tilde s\in\widetilde{\mathsf M}_{2d}(\cO_K)$ have superspecial closed point $s_0$ over $\F_q$, with K3 surface
$\mathfrak X'$ and Kuga--Satake abelian scheme $\mathcal A$ through a point of the cover over $s_0$ with special fibre
$A_0$, and suppose that $X'$, $A'$, $F'$ and $\iota'$ are as in the second statement of
Theorem~\textup{\ref{L0086}} (without its hypothesis of formal smoothness).  Let $R$ be as in Lemma~\textup{\ref{L0100}} and $Z=(\Spf R)^{\mathrm{rig}}$.  For a
point $y$ of $Z$ with values in a finite extension $L$ of $K_0$, put $\Psi(y)=\mathrm{BO}_{\mathcal A_y}\circ
\iota_{\dR,y}\circ\mathrm{BO}_{\mathfrak X_y}^{-1}$ on $P_\cris(X_{s_0})\otimes L$, where $\iota_{\dR,y}$ is
$\alpha_{\dR,y}^{-1}$ followed by the inclusion of $L_\dR$, and $\mathfrak X_y$, $\mathcal A_y$ are the families over
$y$.  Then $\Psi(y)=\iota'_\cris\otimes L$ for every $y$.
\end{proposition}

\begin{proof}
\emph{The families.}  Let $R_0$ be the deformation ring of $X_{s_0}$, with its universal formal K3 surface, and
$R_A$ that of $A_0$, with its universal formal abelian scheme (Ab); both are formally smooth.  The K3 family over
$\Spf R$ is the pull-back along $R_0\to R$, and the Kuga--Satake family $\mathcal A_R$ is classified by a local map
$\kappa\colon R_A\to R$.  All these families satisfy (Fr), as in the proof of Theorem~\ref{L0086}.  By
Theorem~\ref{L0085}, for every $e$ there are horizontal $\Theta^{\mathfrak X}_e$ over $D_e(R_0)[1/p]$ and
$\Theta^{\mathcal A}_e$ over $D_e(R_A)[1/p]$.

\emph{Analytic frames.}  An element of $D_e$ converges uniformly on the closed polydisc $B_e=\{|x_i|\le|p|^{1/e}\}$,
its coefficients tending to $0$ and $|x^{r+em}/m!|\le1$ there (proof of Lemma~\ref{L0080}(5)); so
$D_e[1/p]\to\cO(B_e)$, compatibly with $\partial/\partial x_i$, and evaluation at a point is $y_D$.  Put
$Z_e=Z\cap B_e(R_0)$; $\kappa$ maps $Z_e$ into $B_e(R_A)$, as $\kappa$ is local.  A point $y$ of $Z$ with values in
$L$ lies in $Z_{e(L)}$, and Theorem~\ref{L0085}(3), with $e=e(L)$, gives $\Theta^{\mathfrak X}_e(y)=
\mathrm{BO}_{\mathfrak X_y}$ and $\Theta^{\mathcal A}_e(\kappa(y))=\mathrm{BO}_{\mathcal A_y}$.  At every point
$\mathrm{BO}_{\mathfrak X_y}$ is an isometry carrying $c_{1,\dR}(\xi_y)$ to $c_{1,\cris}(\xi_{s_0})$, and $Z_e$ is reduced,
so $\Theta^{\mathfrak X}_e$ carries the primitive part onto $P_\cris(X_{s_0})\otimes\cO(Z_e)$.

\emph{Horizontality.}  Put $\Psi_e=\Theta^{\End}_e\circ\iota_\dR\circ(\Theta^{\mathfrak X}_e)^{-1}$ on $Z_e$, where
$\Theta^{\End}_e(f)=(\Theta^{\mathcal A}_e\circ\kappa)\circ f\circ(\Theta^{\mathcal A}_e\circ\kappa)^{-1}$, as in Step~1
of the proof of Theorem~\ref{L0086}.  The $\Theta$'s are horizontal, the Gauss--Manin connections over $R$ are pulled back from $R_0$ and $R_A$
(Lemma~\ref{L0081}, $\kappa$ being local),
and $\iota_\dR=\alpha_\dR^{-1}$ is horizontal over $R[1/p]$ (MP$''$); so $d\Psi_e=0$.  By the compatibility in $e$
of Theorem~\ref{L0085}, $\Psi_{e'}|_{Z_e}=\Psi_e$ for $e'\ge e$, which gives one $\Psi$ on $Z$ with
$d\Psi=0$ and the stated values at all points.

\emph{Anchor and constancy.}  At the point $x_{\tilde s}$ of $Z$ given by $\tilde s$, Corollary~\ref{L0025}
and Lemma~\ref{L0048} give $\Psi(x_{\tilde s})=\iota'_\cris\otimes K$, as in Step~6 of the proof of
Theorem~\ref{L0086}.  The entries of $\Psi-\iota'_\cris\otimes1$ are functions on $Z$ with $d=0$ vanishing at
$x_{\tilde s}$; Lemma~\ref{L0101}, whose hypothesis holds by Lemma~\ref{L0100}, makes them $0$.
\end{proof}

\begin{theorem}\label{L0105}
In the setting of \S\textup{\ref{L0088}}, let $\zeta$ be a primitive ample class with $\zeta'_0$ primitive,
and $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\mathfrak X'=\mathfrak X'_\zeta$, $\iota^{\mathrm{MP}}$, $\tilde s$ as in
Lemma~\textup{\ref{L0055}} for $(X,\zeta)$ \textup{(Lemma~\ref{L0093}(a))}, with the notation of
\S\textup{\ref{L0060}} formed for them over $K=F_{1,v}$, and assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and
\textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Suppose that the closed point $s_0$ of $\tilde s$ is superspecial; then
$\overline X_0$, which is $\mathfrak X'_{\zeta,0}\otimes\Fpbar$ through the flops, is supersingular, by the beginning
of \S\textup{\ref{L0099}}.  Then
\[
  c_{1,\cris}\bigl(\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)_\Q\bigr)\cap P'_\cris=(\iota'_\cris)^{-1}\fS_{\mathrm{id}},
\]
and both sides have dimension $21$ over $\Q$, $\fS_{\mathrm{id}}$ being as in Step~\textup{2} of the proof of
Theorem~\textup{\ref{L0061}(1)}.
\end{theorem}

\begin{proof}
\emph{The left side} is $c_{1,\cris}(\zeta_0'^\perp\otimes\Q)$: $c_1\cL\in P'_\cris$ if and only if $\cL\cdot\zeta'_0=0$
(Lemma~\ref{L0058}(i)), and $c_1$ is injective on $\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)_\Q$; its
dimension is $21$, the Picard number being $22$.

\emph{Generators.}  Let $L\in\zeta_0'^\perp$ with $c_{1,\dR}(L)\notin F^2$, defined over $\F_{q'}$.  Lemma~\ref{L0102}
gives $y_L$ and a line bundle $\cL$ on $\mathfrak X_{y_L}$ lifting $L$, with $\cL\cdot\xi_{y_L}=0$ on the generic fibre (intersection numbers being constant in the flat proper family over
$\cO_{L'}$).  After
an embedding into $\C$ of the field of $y_L$, the class $\iota_B(c_{1,B}\cL)$ is a Hodge class of type $(0,0)$ in
$L_B\subset\End H^1_B(\mathcal A_{y_L})$, $\alpha$ being a Hodge isometry ((MP)(b)); so it is $f_B$ for an
$f\in\End^0(\mathcal A_{y_L}\otimes L'')$ (Ab), $L''$ finite over the field of $y_L$, and $\iota_\dR(c_{1,\dR}\cL)=f_\dR$,
$\alpha$ being absolutely Hodge.  The endomorphism $f$ extends to the abelian scheme over $\cO_{L''}$ (Ab), with
special fibre $f_0\in\End^0(A_0\otimes\Fpbar)$, and $\mathrm{BO}_{\mathcal A_{y_L}}(f_\dR)=(f_0)_\cris$ by the functoriality of
the Berthelot--Ogus isomorphism \cite[(2.4.5)]{BO83}; $\mathrm{BO}_{\mathfrak X_{y_L}}(c_{1,\dR}\cL)=c_{1,\cris}(L)$ by
(BO).  So $\Psi(y_L)(c_1L)=(f_0)_\cris$, and by Proposition~\ref{L0104}, $\iota'_\cris(c_1L)=(f_0)_\cris$.  This
lies in the image of $\iota'_\cris$, which is the image of $e_\cris$ (Step~2b of the proof of
Theorem~\ref{L0061}(1)); by that step, $f_0\in\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$, and
$(f_0)_\cris\in\fS_{\mathrm{id}}$.  By Lemma~\ref{L0103} and linearity, $c_{1,\cris}(\zeta_0'^\perp\otimes\Q)\subset
(\iota'_\cris)^{-1}\fS_{\mathrm{id}}$.

\emph{Dimension.}  $\iota'_\cris$ is injective, and $\fS_{\mathrm{id}}$ lies in its image, of dimension $21$ over $K_0$; its
$\Cp$-span has dimension $\dim_\Q\fS_{\mathrm{id}}$, the marked classes being $\Q$-structures of their $\Cp$-spans
(proof of Lemma~\ref{L0067}).  So $\dim_\Q(\iota'_\cris)^{-1}\fS_{\mathrm{id}}\le21$, and the inclusion is an
equality.
\end{proof}

\begin{theorem}\label{L0106}
In the setting of \S\textup{\ref{L0088}} ($p$ odd; $K=F_v$ of any ramification index $e$; $\overline X_0$ of any
height), assume \textup{(Prim$_v$)}.  Let $\zeta$ be a primitive ample class given by
Lemma~\textup{\ref{L0093}(a)}, let $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\mathfrak X'=\mathfrak X'_\zeta$,
$\iota^{\mathrm{MP}}$ and $\tilde s$ be as in Lemma~\textup{\ref{L0055}} for $(X,\zeta)$, and assume
\textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Then the conclusions \textup{(1)} and
\textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $X$, with the notation of
\S\textup{\ref{L0060}} formed for $\zeta$, for $A^{\mathrm{MP}}$ and for $\mathfrak Y=\mathfrak X'_\zeta$ over
$\cO_{F_{1,v}}$; and also for $\mathfrak Y=\mathfrak X\otimes\cO_{F_{1,v}}$.  The numbers $\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$ and
$\dim G_X-\dim T_X$ do not depend on the choice of $\zeta$.
\end{theorem}

\begin{proof}
Let $s_0$ be the closed point of $\tilde s$.  If $c_{1,\dR}(\zeta'_0)\notin F^2$, then $\zeta$ is admissible and the proof
of Theorem~\ref{L0098} applies.  Otherwise $s_0$ is superspecial.  The proof of
Theorem~\ref{L0061} then applies over $K=F_{1,v}$ with changes (ii) and (iii) of the proof of
Theorem~\ref{L0098}, and with Steps~1 and~2c replaced by Theorem~\ref{L0105}, which gives the display
of Step~2d directly; Step~1 is used only in Step~2c, and Step~2c only through that display.  The independence of
$\zeta$ is proved as in Theorem~\ref{L0098}, whose argument uses only that $\zeta'_0$ is primitive.
\end{proof}

Each of the hypotheses \textup{(B1)}--\textup{(B5)} of Theorem~\ref{L0098} implies \textup{(Good$_v$)}, hence
\textup{(Prim$_v$)} (proof of Theorem~\ref{L0098}); and each class $\zeta$ named in Theorem~\ref{L0098}
is given by Lemma~\ref{L0093}(a), with $\zeta_1\notin\Lambda'$ for part~(b), and with $\zeta_1=h=\zeta$ for a
given primitive ample class $\zeta\notin\Lambda$.  So Theorem~\ref{L0106} contains Theorem~\ref{L0098}.

\subsection{Crystals across the singular points, and the comparison at every integral point}
\label{L0107}

This subsection proves the identity of Theorem~\ref{L0086} at every $\cO_K$-point of $\widetilde{\mathsf
M}_{2d}$, without a hypothesis on its closed point.  At a superspecial point $\widetilde{\mathsf M}_{2d}\otimes\F_p$
is singular, and Madapusi Pera obtains his isomorphism of $F$-crystals there from the full faithfulness of
restriction of crystals to the smooth locus \cite[proof of Cor.~4.14, p.~21]{MP15}.  We prove that full
faithfulness in a general form (Lemma~\ref{L0109}, for schemes lci along the bad set, of dimension at least $2$ there) and then compare crystalline and de~Rham realizations by the
Frobenius rigidity of $F$-crystals (Lemma~\ref{L0113}).

\begin{lemma}\label{L0108}
Let $C$ be a noetherian ring, $\fa\subset C$ an ideal and $V=\Spec C\smallsetminus V(\fa)$.
\begin{enumerate}[label=(\arabic*)]
\item If $\operatorname{depth}C_\mathfrak p\ge1$ for every prime $\mathfrak p\supset\fa$, then $N\to\Gamma(V,\widetilde N)$ is
  injective for every flat $C$-module $N$.
\item If $\operatorname{depth}C_\mathfrak p\ge2$ for every prime $\mathfrak p\supset\fa$, then it is bijective.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Two elements.}  The set $\operatorname{Ass}(C)$ is finite, and the zero-divisors of $C$ form the union of its members
\cite[Tags~00LC, 00LD]{Stacks}.  If $\mathfrak p\in\operatorname{Ass}(C)$, then $\mathfrak pC_\mathfrak p\in\operatorname{Ass}(C_\mathfrak p)$,
so $\operatorname{depth}C_\mathfrak p=0$; under either hypothesis $\mathfrak p\not\supset\fa$, and prime avoidance
\cite[Tag~00DS]{Stacks} gives $g\in\fa$, a non-zero-divisor of $C$.  Under (2), let $\mathfrak p\in\operatorname{Ass}(C/gC)$;
then $\operatorname{depth}(C/gC)_\mathfrak p=0$, and as $g\in\mathfrak p$ is $C_\mathfrak p$-regular, $\operatorname{depth}
C_\mathfrak p=1$; so $\mathfrak p\not\supset\fa$, and prime avoidance over $\operatorname{Ass}(C)\cup\operatorname{Ass}(C/gC)$
gives $h\in\fa$, regular on $C$ and on $C/gC$.  As $g$ is $C$-regular, $C/g^kC$ has a filtration with all quotients
isomorphic to $C/gC$, so $h$, hence $h^k$, is regular on $C/g^kC$.

\emph{The case $N=C$.}  If $e\in C$ vanishes on $V\supset D(g)$, then $g^re=0$ for some $r$, so $e=0$.  Under (2), let
$s\in\Gamma(V,\cO)$, with $s|_{D(g)}=a/g^k$ and $s|_{D(h)}=b/h^k$.  On $D(gh)$, $(gh)^r(ah^k-bg^k)=0$, so
$ah^k=bg^k$; as $h^k$ is regular modulo $g^k$, $a=g^ke$ for some $e\in C$, and then $g^k(b-eh^k)=0$ gives $b=eh^k$, so
$s=e$ on $D(g)\cup D(h)$.  For $t\in\fa$, $(s-e)|_{D(t)}\in C_t$ vanishes on $D(gt)$, so it is killed by a power of $g$,
which is regular on $C_t$; so $(s-e)|_{D(t)}=0$, and $V=\bigcup_{t\in\fa}D(t)$ gives $s=e$.

\emph{Flat $N$.}  By Lazard's theorem \cite[Tag~058G]{Stacks}, $N$ is a filtered colimit of finite free modules $F_\lambda$,
and $\widetilde N=\operatorname{colim}\widetilde F_\lambda$.  As $V$ is a noetherian topological space, $\Gamma(V,-)$
commutes with filtered colimits of sheaves \cite[Tag~009F]{Stacks}.  The case $N=C$ gives the assertions for each
$F_\lambda$, and filtered colimits of injections (bijections) are injections (bijections).
\end{proof}

\emph{Crystalline sites.}  Let $p$ be a prime and $\gamma$ the divided powers $\gamma_k(px)=(p^k/k!)x^k$ on $p\Zp$; for
$m\ge1$, $p^m\Zp$ is a sub-PD-ideal (by the computation in Step~2(c) below), so $\gamma$ induces divided powers $\bar\gamma$
on $p\Z/p^m$.  For a scheme $T$ over $\F_p$ and $m\ge1$, $\operatorname{Cris}_m(T)$ denotes the small crystalline site of
$T$ over $(\Z/p^m,p\Z/p^m,\bar\gamma)$ \cite[Tag~07HL]{Stacks}: its objects are triples $(U',V',\delta')$, with $U'\subset T$
open, $U'\hookrightarrow V'$ a closed immersion of $\Z/p^m$-schemes with ideal $I'$, and $\delta'$ divided powers on $I'$
compatible with $\bar\gamma$; its morphisms are the PD-morphisms $V''\to V'$ restricting to the inclusion $U''\subset U'$;
its coverings are the Zariski coverings of $V'$.  Let $\operatorname{Cris}(T/\Zp)$ be the union of the
$\operatorname{Cris}_m(T)$, each a full subcategory closed under coverings.  The crystalline site of \cite{BO83} allows $p$
to be locally nilpotent on $V'$; it has the same crystals and the same global sections, because the objects with $V'$
affine have $p$ nilpotent and cover every object.  Let $\operatorname{Crys}(T)$, respectively
$\operatorname{Crys}_m(T)$, be the category of crystals in finite locally free modules on $\operatorname{Cris}(T/\Zp)$,
respectively on $\operatorname{Cris}_m(T)$ \cite[Tag~07IS]{Stacks}: sheaves $E$ of $\cO$-modules whose values $E_{V'}$ are
finite locally free and whose transition maps $u^*E_{V'}\to E_{V''}$ are isomorphisms, with the $\cO$-linear maps as
morphisms.  A global section of $E$ is a family $\sigma_{V'}\in\Gamma(V',E_{V'})$ compatible with the transition maps
\cite[Tag~07IN]{Stacks}.  For an open $T^\circ\subset T$, $\operatorname{Cris}(T^\circ/\Zp)$ is the full subcategory of
objects with $U'\subset T^\circ$, and $E\mapsto E|_{T^\circ}$ is restriction.  For $E,E'\in\operatorname{Crys}(T)$, the
rule $V'\mapsto\Hom_{\cO_{V'}}(E_{V'},E'_{V'})$ is a crystal $\mathcal Hom(E,E')$ in finite locally free modules, its
formation commuting with pull-back, and the morphisms $E\to E'$ are its global sections, compatibly with restriction.
These are the crystals of vector bundles of \cite[p.~20]{MP15}.

\emph{Good charts.}  Let $T$ be locally of finite type over $\F_p$ and $U\subset T$ open.  A \emph{good chart} of $U$
consists of integers $N,c\ge0$, a polynomial $\bar h\in\F_p[x_1,\dots,x_N]$ with $\mathcal W=D(\bar h)\subset\A^N_{\F_p}$,
elements $\bar f_1,\dots,\bar f_c\in\Gamma(\mathcal W,\cO_{\mathcal W})$, and a closed immersion $U\hookrightarrow\mathcal W$
identifying $U$ with $V(\bar f_1,\dots,\bar f_c)$, such that for every $u\in U$ the germs of $\bar f_1,\dots,\bar f_c$ form a
regular sequence in $\cO_{\mathcal W,u}$.  For a closed subset $Z\subset T$, $T$ is \emph{lci along $Z$} if every point of
$Z$ has an open neighbourhood with a good chart.

\begin{lemma}\label{L0109}
Let $p$ be a prime, $T$ a scheme locally of finite type over $\F_p$, $Z\subset T$ a closed subset and
$T^\circ=T\smallsetminus Z$.  Assume
\textup{(H1)} $T$ is lci along $Z$, and
\textup{(H2)} $\dim\cO_{T,z}\ge2$ for every point $z\in Z$.
Then:
\begin{enumerate}[label=(\arabic*)]
\item for every $H\in\operatorname{Crys}(T)$ and every $m\ge1$, the restriction maps
  $\Gamma(\operatorname{Cris}_m(T),H)\to\Gamma(\operatorname{Cris}_m(T^\circ),H|_{T^\circ})$ and
  $\Gamma(\operatorname{Cris}(T/\Zp),H)\to\Gamma(\operatorname{Cris}(T^\circ/\Zp),H|_{T^\circ})$ are bijective; the same
  holds for a crystal $H$ in quasi-coherent modules each of whose values $H_{V'}$ is flat over $\cO_{V'}$;
\item restriction $\operatorname{Crys}(T)\to\operatorname{Crys}(T^\circ)$ is fully faithful, and so is
  $\operatorname{Crys}_m(T)\to\operatorname{Crys}_m(T^\circ)$: every morphism $E|_{T^\circ}\to E'|_{T^\circ}$ extends
  uniquely to a morphism $E\to E'$, and the extension of an isomorphism is an isomorphism;
\item restriction is bijective on $\Hom(E,E')\otimes\Q$; if $(E,\varphi)$ and $(E',\varphi')$ are $F$-crystals, that is,
  $\varphi\colon F_T^*E\to E$ and $\varphi'\colon F_T^*E'\to E'$ are morphisms in $\operatorname{Crys}(T)$, or in
  $\operatorname{Crys}(T)\otimes\Q$, with $F_T$ the absolute Frobenius of $T$, then a morphism $h\colon E\to E'$, or
  $h\in\Hom(E,E')\otimes\Q$, satisfies $h\circ\varphi=\varphi'\circ F_T^*h$ if and only if $h|_{T^\circ}$ does.  Hence
  restriction is fully faithful on $F$-crystals of vector bundles, and on their isogeny categories.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Local notation.}  Let $U\subset T$ be an open with a good chart $(N,c,\bar h,\bar f_j,U\hookrightarrow\mathcal W)$.  Lift
$\bar h$ to $H_0\in\Zp[x_1,\dots,x_N]$, and put $A=\Zp[x][1/H_0]$, so that $A/p=\Gamma(\mathcal W,\cO_{\mathcal W})=:A_1$.
Choose $F_j\in A$ lifting $\bar f_j$ and put $J=(p,F_1,\dots,F_c)\subset A$, so $A/J=\cO(U)$.  Let $B=\Zp[y_1,\dots,y_c]$, mapping
to $A$ by $y_j\mapsto F_j$, and $S$ the set of $a\in A$ whose image in $\cO(U)$ is a unit.  For $u\in U$ put
$d_u=\dim\cO_{\mathcal W,u}$; then $\dim\cO_{U,u}=d_u-c$, $\bar f$ being a regular sequence in the Cohen--Macaulay ring
$\cO_{\mathcal W,u}$ \cite[Tag~02JN]{Stacks}.  Let $P=\Zp\langle y_1,\dots,y_c\rangle$ be the divided-power polynomial algebra,
free over $\Zp$ on the $y^{[M]}=\prod_jy_j^{[m_j]}$ ($M\in\mathbf N^c$), with $y_j^{[a]}y_j^{[b]}=\binom{a+b}a y_j^{[a+b]}$,
a $B$-algebra by $y_j\mapsto y_j^{[1]}$; inside $P[1/p]=\Qp[y]$, $y^{[M]}=\prod_jy_j^{m_j}/m_j!$.  Put $K_P=pP+P^+$, $P^+$ the
span of the $y^{[M]}$ with $|M|\ge1$.

\emph{Step 1 (flatness along $U$).}  For every prime $\mathfrak q\supset J$ of $A$, $A_\mathfrak q$ is flat over $B$; hence
$A_S$ is flat over $B$.  Indeed, $\mathfrak q$ corresponds to a point $u\in U$, and $\mathfrak n=\mathfrak q\cap B$ contains the
maximal ideal $(p,y)$, so $\mathfrak n=(p,y)$ and $B_\mathfrak n$ is regular local of dimension $c+1$.  The ring $A_\mathfrak q$
is regular, $p\in\mathfrak q$ is a non-zero-divisor and $A_\mathfrak q/p=\cO_{\mathcal W,u}$, so $\dim A_\mathfrak q=d_u+1$
\cite[Tag~02JN]{Stacks}; the closed fibre $A_\mathfrak q/\mathfrak nA_\mathfrak q=\cO_{U,u}$ has dimension $d_u-c$.  So
$\dim A_\mathfrak q=\dim B_\mathfrak n+\dim(A_\mathfrak q/\mathfrak nA_\mathfrak q)$, and $A_\mathfrak q$ is flat over
$B_\mathfrak n$ by miracle flatness \cite[Tag~00R4]{Stacks}.  If $\mathfrak q'$ is a prime of $A$ with $\mathfrak q'\cap
S=\emptyset$, then $\mathfrak q'+J\ne A$, since $1=q+j$ with $q\in\mathfrak q'$, $j\in J$ would put $q$ in $S$; so $\mathfrak
q'$ lies in a maximal ideal $\mathfrak q\supset J$, and $A_{\mathfrak q'}$, a localization of $A_\mathfrak q$, is flat over
$B$.  A module flat at every prime is flat.

\emph{Step 2 (the envelope).}  Put $D=A_S\otimes_BP$ and $K_D=K_PD$, the ideal generated by $p$ and the $1\otimes y^{[M]}$
with $|M|\ge1$.
\begin{enumerate}[label=(\alph*)]
\item $D$ is $\Zp$-flat, $D\subset D[1/p]=A_S[1/p]$, and $\delta_k(z)=z^k/k!$, computed in $D[1/p]$, is a PD-structure on
  $K_D$, the only one, compatible with $\gamma$.
\item $D/K_D=\cO(U)$; in $D$, $F_j\otimes1=1\otimes y_j$ and $\delta_m(F_j)=1\otimes y_j^{[m]}$, so $K_D$ is generated by $J$
  and the $\delta_m(F_j)$.
\item For $m\ge1$, $p^mD\subset K_D$ is a sub-PD-ideal, so $D_m=D/p^mD$ carries induced divided powers $\bar\delta$ on
  $K_m=K_D/p^mD$.
\item $(D_m,K_m,\bar\delta)$ is the PD-envelope of $J_m=JA_m$ in $A_m=A/p^m$ relative to $(\Z/p^m,p\Z/p^m,\bar\gamma)$: every
  ring map $g\colon A_m\to C$ to a PD-ring $(C,K_C,\varepsilon)$ over $(\Z/p^m,p\Z/p^m,\bar\gamma)$ with $g(J_m)\subset K_C$
  extends uniquely to a PD-morphism $D_m\to C$.  So $(U,X_m,\bar\delta)$, with $X_m=\Spec D_m$, is an object of
  $\operatorname{Cris}_m(U)$.
\item $D_m$ is flat over $\Z/p^m$, and $D_m/pD_m=D/pD$.
\end{enumerate}
(a) $B\to A_S$ is flat (Step~1), so $P\to D$ is flat; $P$ is $\Zp$-free, so $D$ is $\Zp$-flat, and $D\otimes\Q=A_S\otimes_B\Qp[y]=
A_S[1/p]$ since $P[1/p]=B[1/p]$.  $D$ is a torsion-free $\Z_{(p)}$-algebra, so $D[1/p]$ is a $\Q$-algebra and $k!\,\delta_k(z)=z^k$
forces uniqueness.  For existence, let $K^*$ be the set of $z\in K_D$ with $z^k/k!\in K_D$ for all $k\ge1$.  It is closed under
$D$-multiples, as $(az)^k/k!=a^k\cdot z^k/k!$, and under sums, as $(z+w)^k/k!=\sum_i(z^i/i!)(w^{k-i}/(k-i)!)$ and each term has a
factor in $K_D$.  It contains $p$, since $p^k/k!\in p\Z_{(p)}$, $v_p(k!)\le k-1$ for every $p$.  It contains $1\otimes y^{[M]}$ for
$|M|\ge1$: choose $j$ with $m_j\ge1$; then $(y^{[M]})^k/k!=[(y_j^{[m_j]})^k/k!]\prod_{j'\ne j}(y_{j'}^{[m_{j'}]})^k$, and
$(y^{[m]})^k/k!=\frac{(mk)!}{m!^kk!}y^{[mk]}$ with an integer coefficient, the number of partitions of a set of $mk$ elements into
$k$ unordered blocks of size $m$.  So $K^*=K_D$; the PD axioms for $z\mapsto z^k/k!$ are identities in $\Q$-algebras.  On $pD$
both structures are $ap\mapsto(p^k/k!)a^k$, so $\delta$ is compatible with $\gamma$.

(b) $D/K_D=A_S\otimes_B(P/K_P)=A_S\otimes_B\F_p$, with $y\mapsto0$, which is $(A/J)_S=A/J$, as $S$ consists of units modulo $J$.
The tensor product is over $B$, on which $y_j$ acts on $A_S$ as $F_j$; so $F_j\otimes1=1\otimes y_j$, and $\delta_m(1\otimes y_j)=
1\otimes y_j^m/m!=1\otimes y_j^{[m]}$.

(c) $\delta_k(p^ma)=(p^{mk}/k!)a^k$ and $v_p(p^{mk}/k!)\ge mk-(k-1)\ge m$ for $k\ge1$; so $\delta_k(p^mD)\subset p^mD$, and as
$\delta_k(z+b)=\sum_i\delta_i(z)\delta_{k-i}(b)$ the structure descends to $K_D/p^mD$.

(d) Let $g$ be as stated.  For $z\in K_C$, $z^{p^r}=(p^r)!\,\varepsilon_{p^r}(z)$, and $p^m\mid(p^r)!$ for $r$ large, so $K_C$ is
nil and $1+K_C\subset C^\times$.  For $s\in S$ there is $t$ with $st-1\in J$, so $g(s)g(t)\in1+K_C$ and $g(s)$ is a unit; hence
$g$ extends uniquely to $A_S$.  By the universal property of the divided-power polynomial algebra \cite[Tag~07H5]{Stacks},
there is a PD-morphism $\psi\colon P\to C$ with $y_j\mapsto g(F_j)$, namely $\psi(y^{[M]})=\prod_j\varepsilon_{m_j}(g(F_j))$, over
the PD-morphism $\Zp\to\Z/p^m\to C$; here the divided powers of $K_P$ are $z\mapsto z^k/k!$, by the argument of (a) run inside
the $\Zp$-free ring $P$, and are the ones of \cite[Tag~07H5]{Stacks} by uniqueness.  As $\psi$ and $g$ agree on $B$, they give
$\Phi\colon D=A_S\otimes_BP\to C$.  For $\kappa\in K_P$, $\Phi(\delta_k(1\otimes\kappa))=\psi(\kappa^k/k!)=\varepsilon_k(\psi\kappa)$; the
set of $z\in K_D$ with $\Phi(\delta_kz)=\varepsilon_k(\Phi z)$ for all $k$ is closed under sums and $D$-multiples, so it is $K_D$,
and $\Phi$ is a PD-morphism.  It kills $p^m$, so it factors through $D_m$.  Uniqueness: $D_m$ is generated as a ring by the
image of $A_S$ and the $\bar\delta_m(F_j)$, whose images are forced to be $\varepsilon_m(g(F_j))$.  Finally $D_m/K_m=D/K_D=\cO(U)$
and $p^m=0$ on $D_m$.

(e) $D$ is $\Zp$-flat.

\emph{The envelope of the diagonal.}  Put $A(1)=A\otimes_{\Zp}A=\Zp[x,x'][1/(H_0(x)H_0(x'))]$, $\xi_i=1\otimes x_i-x_i\otimes1$,
$J(1)=(p,F_1\otimes1,\dots,F_c\otimes1,\xi_1,\dots,\xi_N)$, $B(1)=\Zp[y_1,\dots,y_c,z_1,\dots,z_N]\to A(1)$ with $y_j\mapsto
F_j\otimes1$ and $z_i\mapsto\xi_i$, and $S(1)$ the set of elements of $A(1)$ that are units on $U$.  Then $A(1)/(\xi)=A$, so $J(1)$
is the ideal of the diagonal copy of $U$.  For a prime $\mathfrak q\supset J(1)$ at $u\in U$, the first projection $\mathcal
W\times\mathcal W\to\mathcal W$ is flat, with fibre over $u$ an open of $\A^N_{\kappa(u)}$ in which $\Delta(u)$ is a rational point,
so $\dim\cO_{\mathcal W\times\mathcal W,\Delta(u)}=d_u+N$ \cite[Tag~00ON]{Stacks}; hence $\dim A(1)_\mathfrak q=d_u+N+1$, while
$B(1)_{\mathfrak n}$ is regular of dimension $c+N+1$ and the closed fibre is $\cO_{U,u}$, of dimension $d_u-c$.  Miracle
flatness and the localization argument of Step~1 show that $A(1)_{S(1)}$ is flat over $B(1)$.  The proof of Step~2 used only
that $A$ is $\Zp$-flat, that $B$ is a polynomial ring over $\Zp$ whose variables map to generators of $J$ modulo $p$, that $B\to
A_S$ is flat, and that $S$ consists of the units modulo $J$; all of this holds for $(A(1),J(1),B(1),S(1))$.  So $D(1)_m=(A(1)_{S(1)}
\otimes_{B(1)}\Zp\langle y,z\rangle)/p^m$ is the PD-envelope of the diagonal $U$ in $\mathcal Y_m\times_{\Z/p^m}\mathcal Y_m$,
$\mathcal Y=D(H_0)\subset\A^N_{\Zp}$, relative to $(\Z/p^m,p\Z/p^m,\bar\gamma)$, flat over $\Z/p^m$; put $X(1)_m=\Spec D(1)_m$.
The maps $a\mapsto a\otimes1$ and $a\mapsto1\otimes a$ send $J$ into $J(1)$, since $1\otimes F_j-F_j\otimes1$ lies in the kernel
$(\xi)$ of the multiplication $A(1)\to A$; by Step~2(d) they induce PD-morphisms $\mathrm{pr}_1,\mathrm{pr}_2\colon X(1)_m\to X_m$
of $\operatorname{Cris}_m(U)$, and the multiplication induces $\Delta\colon X_m\to X(1)_m$ with $\mathrm{pr}_i\circ\Delta=\mathrm{id}$.

\emph{Step 3 (the envelopes modulo $p$).}  (a) In one variable, let $w_i=y^{[p^i]}\in\F_p\langle y\rangle=P/pP$.  The map
$\F_p[w_0,w_1,\dots]/(w_0^p,w_1^p,\dots)\to\F_p\langle y\rangle$ is an isomorphism of $\F_p[y]$-algebras, with $w_0=y$.  Indeed,
$(y^{[p^i]})^p=\frac{(p^{i+1})!}{((p^i)!)^p}y^{[p^{i+1}]}$, whose coefficient has $p$-adic valuation $1$ by Legendre's formula,
so $w_i^p=0$; and for $m=\sum_ie_ip^i$ written in base $p$, $\prod_i(y^{[p^i]})^{e_i}=\frac{m!}{\prod_i((p^i)!)^{e_i}}y^{[m]}$, whose
coefficient is a $p$-adic unit, since $v_p(m!)=\sum_ie_iv_p((p^i)!)$ by Legendre's formula; base-$p$ expansions being unique,
the monomials $\prod_iw_i^{e_i}$ ($0\le e_i<p$) go, up to units, bijectively onto the basis $\{y^{[m]}\}$.  Hence, in $c$
variables, $\F_p\langle y_1,\dots,y_c\rangle\cong\F_p[y]/(y_1^p,\dots,y_c^p)\otimes_{\F_p}Q$ as $\F_p[y]$-modules, with $Q$ free
over $\F_p$.

(b) Put $C=A_1/(\bar f_1^p,\dots,\bar f_c^p)$.  Then $D/pD\cong C\otimes_{\F_p}Q$ as $C$-modules, so each $D_m/pD_m$ is a free
$C$-module; and $D(1)/pD(1)$ is a free $C$-module through $a\mapsto a\otimes1$.  The closed immersions $U\hookrightarrow X_m$,
$U\hookrightarrow X(1)_m$ and $U\hookrightarrow\Spec C$ are homeomorphisms, and the maps $\pi\colon X_1\to\Spec C$ and
$\pi(1)\colon X(1)_1\to\Spec C$ induced by $C\to D/pD$ and $C\to D(1)/pD(1)$ are homeomorphisms compatible with them.  Indeed,
$D/p=(A_S/p)\otimes_{\F_p[y]}\F_p\langle y\rangle$ with $y_j\mapsto\bar f_j$, which by (a) is $(A_S/p)/(\bar f^p)\otimes_{\F_p}Q$;
the elements of $S$ are units modulo $(p,\bar f)$, and $(\bar f)/(\bar f^p)$ is nilpotent, so they are units in $A_1/(\bar f^p)$,
and $(A_S/p)/(\bar f^p)=C$.  In the same way $D(1)/p=C(1)\otimes_{\F_p}Q(1)$ with $C(1)=(A(1)/p)_{S(1)}/(\bar f(x)^p,\xi_1^p,\dots,
\xi_N^p)$, and $Q(1)$ free over $\F_p$; here $A(1)/p=A_1[\xi][1/\bar h(x+\xi)]$, and $\bar h(x+\xi)\equiv\bar h(x)$ modulo the ideal
$(\xi)$, which is nilpotent modulo $(\xi^p)$, so $\bar h(x+\xi)$ is a unit there, $S(1)$ acts invertibly, and
$C(1)=C[\xi_1,\dots,\xi_N]/(\xi_i^p)$, free over $C$ of rank $p^N$.  The kernels of $D_m\to\cO(U)$, $D(1)_m\to\cO(U)$ and
$C\to\cO(U)$ are nil: the PD-ideals by the argument of Step~2(d), and $(\bar f)/(\bar f^p)$.  The augmentation $C\otimes Q\to C$
is a ring section of $C\to C\otimes Q$ with nil kernel, the augmentation ideal of $Q$ being generated by nilpotent elements; so
$\pi$ is a homeomorphism.  The composite $U\to X(1)_1\to\Spec C$ is the homeomorphism $U\to\Spec C$, because $C\to D(1)/p\to\cO(U)$
is the natural map; so $\pi(1)$ is a homeomorphism.

(c) For $u\in U$, $C_u=\cO_{\mathcal W,u}/(\bar f_1^p,\dots,\bar f_c^p)$ is Cohen--Macaulay of dimension $\dim\cO_{U,u}$:
$\cO_{\mathcal W,u}$ is regular, hence Cohen--Macaulay, $\bar f_1^p,\dots,\bar f_c^p$ is a regular sequence
\cite[Tag~07DV]{Stacks}, and the quotient of a Cohen--Macaulay local ring by a regular sequence of length $c$ is Cohen--Macaulay
of dimension reduced by $c$ \cite[Tag~02JN]{Stacks}.

\emph{Step 4 (Hartogs on the envelopes).}  Assume (H2).  Through the homeomorphisms of Step~3(b), $Z\cap U$ is a closed subset
of $X_m$ and of $X(1)_m$; put $X_m^\circ=X_m\smallsetminus Z$ and $X(1)_m^\circ=X(1)_m\smallsetminus Z$.

(a) Let $\fa\subset C$ be an ideal with $V(\fa)=Z\cap U$.  The primes $\mathfrak p\supset\fa$ are the points $u\in Z\cap U$, and
there $\operatorname{depth}C_\mathfrak p=\dim C_\mathfrak p=\dim\cO_{T,u}\ge2$, by Step~3(c) and (H2).  So, by
Lemma~\ref{L0108}(2), $N\to\Gamma(\Spec C\smallsetminus Z,\widetilde N)$ is bijective for every flat $C$-module $N$.

(b) For every flat $D_m$-module $M$ and every open $\Omega\subset X_m$, $\Gamma(\Omega,\widetilde M)\to\Gamma(\Omega\smallsetminus
Z,\widetilde M)$ is bijective; for every flat $D(1)_m$-module $M$ and every open $\Omega\subset X(1)_m$, it is injective.  First
let $\Omega=X_m$.  For $m=1$, $D_1$ is $C$-free, so $M$ is $C$-flat; $\pi$ is affine and a homeomorphism, $\pi_*\widetilde M$ is
the sheaf of the $C$-module $M$, and $\pi^{-1}(\Spec C\smallsetminus Z)=X_1^\circ$; so (a) applies.  For $m\ge2$, $M$ is flat
over $\Z/p^m$ (Step~2(e)); tensoring the exact sequence $\Z/p^m\xrightarrow{p}\Z/p^m\xrightarrow{p^{m-1}}\Z/p^m$ with $M$ gives
$\operatorname{Ann}_M(p^{m-1})=pM$, hence an exact sequence $0\to M/pM\xrightarrow{p^{m-1}}M\to M/p^{m-1}M\to0$ whose outer
terms are flat over $D_1$ and over $D_{m-1}$.  The closed immersions $X_1,X_{m-1}\hookrightarrow X_m$ are homeomorphisms, so
by induction the outer vertical maps of
\[
\begin{array}{ccccccccc}
0&\to&\Gamma(X_m,(M/p)^\sim)&\to&\Gamma(X_m,\widetilde M)&\to&\Gamma(X_m,(M/p^{m-1})^\sim)&\to&0\\
&&\downarrow&&\downarrow&&\downarrow&&\\
0&\to&\Gamma(X_m^\circ,(M/p)^\sim)&\to&\Gamma(X_m^\circ,\widetilde M)&\to&\Gamma(X_m^\circ,(M/p^{m-1})^\sim)&&
\end{array}
\]
are bijective; the top row is exact, $X_m$ being affine, and the bottom row is left exact.  The four lemma gives injectivity in
the middle.  For surjectivity, let $s\in\Gamma(X_m^\circ,\widetilde M)$; its image comes from some $t''$ over $X_m$, which lifts
to $t\in M$; then $s-t|_{X_m^\circ}$ maps to $0$, so it comes from $\Gamma(X_m^\circ,(M/p)^\sim)=M/pM$, and $s$ lies in the
image.  For an arbitrary $\Omega$, let $j\colon X_m^\circ\hookrightarrow X_m$; for $t\in D_m$, $M_t$ is a flat $D_m$-module whose
sheaf is the push-forward of $\widetilde M|_{D(t)}$, so the case just proved gives bijectivity of $\Gamma(D(t),\widetilde M)\to
\Gamma(D(t)\smallsetminus Z,\widetilde M)$; so $\widetilde M\to j_*j^*\widetilde M$ is an isomorphism on a basis of opens,
hence an isomorphism.  The assertion for $D(1)_m$ is proved in the same way, with injectivity throughout, using that $D(1)/p$
is $C$-free, that $\pi(1)$ is a homeomorphism (Step~3(b)) and Lemma~\ref{L0108}(1).

\emph{Step 5 (affine objects map to the envelope).}  Let $(U',V',\delta')$ be an object of $\operatorname{Cris}_m(U)$ with $V'$
affine.  (a) There is a morphism $g\colon(U',V',\delta')\to(U,X_m,\bar\delta)$; if $U'\subset U_1$ for an open $U_1\subset U$, then
$g$ factors through the open $\Omega\subset X_m$ over $U_1$, and $(U_1,\Omega)$ is an object.  (b) For two such morphisms $g_1$,
$g_2$ there is a morphism $g_{12}\colon(U',V')\to(U,X(1)_m)$ with $\mathrm{pr}_i\circ g_{12}=g_i$.  Indeed, the ideal $I'$ of $U'$ in
$V'$ is a PD-ideal on which $p$ is nilpotent, hence nil, as in Step~2(d).  Lift the images of $x_1,\dots,x_N$ in $\cO(U')$ to
$v_i\in\cO(V')$; then $H_0(v)$ lifts the unit $H_0(x)|_{U'}$, so it is a unit, and $x_i\mapsto v_i$ defines $A\to\cO(V')$, which
kills $p^m$, lifts $A\to\cO(U)\to\cO(U')$, and sends $J$ into $I'$.  As $\delta'$ is compatible with $\bar\gamma$ and $p\in I'$,
$(\cO(V'),I',\delta')$ is a PD-ring over $(\Z/p^m,p\Z/p^m,\bar\gamma)$, and Step~2(d) gives the PD-morphism $D_m\to\cO(V')$; the
factorization through $\Omega$ holds because $V'$ and $U'$ have the same underlying space.  For (b), $g_1\otimes g_2\colon
A(1)\to\cO(V')$ sends $J(1)$ into $I'$: the $F_j\otimes1$ go to $g_1(F_j)\in I'$, and $\xi_i$ to the difference of two lifts of
one element of $\cO(U')$.  The universal property of $D(1)_m$ gives $g_{12}$; $\mathrm{pr}_i\circ g_{12}$ and $g_i$ are PD-morphisms
$D_m\to\cO(V')$ that agree on $A$, so they are equal by the uniqueness in Step~2(d).

\emph{Step 6 (extension over a good chart).}  Assume (H2), and let $H$ be a crystal in quasi-coherent modules on
$\operatorname{Cris}_m(U)$ with flat values (every crystal in finite locally free modules is one).  Write $U^\circ=U\smallsetminus
Z$; the values of $H$ are $H_{X_m}=\widetilde M$ with $M$ flat over $D_m$, and $H_{X(1)_m}=\widetilde{M(1)}$ with $M(1)$ flat
over $D(1)_m$.  (a) For every open $U_1\subset U$, restriction $\Gamma(\operatorname{Cris}_m(U_1),H)\to
\Gamma(\operatorname{Cris}_m(U_1\smallsetminus Z),H)$ is injective.  (b) Restriction $\Gamma(\operatorname{Cris}_m(U),H)\to
\Gamma(\operatorname{Cris}_m(U^\circ),H)$ is bijective.

For (a), let $\tau$ restrict to $0$ on $U_1^\circ=U_1\smallsetminus Z$, and let $\Omega\subset X_m$ lie over $U_1$.  The open
immersion $(U_1^\circ,\Omega\smallsetminus Z)\to(U_1,\Omega)$ is a morphism of $\operatorname{Cris}_m(U_1)$, so $\tau_\Omega|_{
\Omega\smallsetminus Z}=\tau_{\Omega\smallsetminus Z}=0$, and $\tau_\Omega=0$ by Step~4(b).  For an affine object $(U',V')$ of
$\operatorname{Cris}_m(U_1)$, Step~5(a) gives $g\colon V'\to\Omega$, and $\tau_{V'}=g^*\tau_\Omega=0$.  Affine objects cover every
object, so $\tau=0$.

For (b), injectivity is (a) with $U_1=U$.  Let $\sigma^\circ\in\Gamma(\operatorname{Cris}_m(U^\circ),H)$.  By Step~4(b) there is
a unique $\sigma_X\in\Gamma(X_m,\widetilde M)$ restricting to $\sigma^\circ_{X_m^\circ}$.  Under the transition isomorphisms
$\mathrm{pr}_i^*H_{X_m}\cong H_{X(1)_m}$, the sections $\mathrm{pr}_1^*\sigma_X$ and $\mathrm{pr}_2^*\sigma_X$ agree on $X(1)_m^\circ$,
both being $\sigma^\circ_{X(1)_m^\circ}$, since $\mathrm{pr}_i$ restricts to a morphism $(U^\circ,X(1)_m^\circ)\to(U^\circ,X_m^\circ)$
of $\operatorname{Cris}_m(U^\circ)$; by Step~4(b) they are equal.  For an affine object $(U',V')$ choose $g$ as in Step~5(a) and put
$\sigma_{V'}=g^*\sigma_X$; for two choices $g_1$, $g_2$, Step~5(b) and the transitivity of the transition maps give
$g_i^*\sigma_X=g_{12}^*\mathrm{pr}_i^*\sigma_X$, and these agree.  For a morphism $u\colon(U'',V'')\to(U',V')$ of affine objects, $g\circ
u$ is an admissible choice for $V''$, so $\sigma_{V''}=u^*\sigma_{V'}$.  For a general object, the sections on an affine open
cover agree on affine opens of the overlaps, by the last point applied to the inclusions, so they glue; compatibility with an
arbitrary morphism is local, hence holds.  This defines $\sigma\in\Gamma(\operatorname{Cris}_m(U),H)$.  For an affine object
with $U'\subset U^\circ$, $g$ factors through $X_m^\circ$ and is a morphism of $\operatorname{Cris}_m(U^\circ)$, so
$\sigma_{V'}=g^*\sigma^\circ_{X_m^\circ}=\sigma^\circ_{V'}$; affine objects cover, so $\sigma|_{U^\circ}=\sigma^\circ$.

\emph{Step 7 (conclusion).}  (1) At level $m$: let $\sigma^\circ\in\Gamma(\operatorname{Cris}_m(T^\circ),H)$.  By (H1), $T$ is
covered by $T^\circ$ and by opens $U_z$, $z\in Z$, with good charts, and (H2) holds on $Z\cap U_z$; Step~6(b) gives $\sigma_z$ on
$\operatorname{Cris}_m(U_z)$ extending $\sigma^\circ|_{U_z\smallsetminus Z}$.  On $U_z\cap U_{z'}$ the difference $\sigma_z-\sigma_{z'}$
vanishes off $Z$, so it is $0$ by Step~6(a) in $U_z$ with $U_1=U_z\cap U_{z'}$.  Every object $(U',V')$ of
$\operatorname{Cris}_m(T)$ is covered by its restrictions over the members of this open cover of $T$, so the sections glue to
$\sigma\in\Gamma(\operatorname{Cris}_m(T),H)$, unique by Step~6(a).  Over $\Zp$: every object of $\operatorname{Cris}(T/\Zp)$ lies in
some $\operatorname{Cris}_m(T)$, a full subcategory, so $\Gamma(\operatorname{Cris}(T/\Zp),H)=\varprojlim_m\Gamma(\operatorname{Cris}_m
(T),H)$, and likewise for $T^\circ$; a limit of compatible bijections is a bijection.

(2) Apply (1) to $H=\mathcal Hom(E,E')$.  If $h^\circ$ is an isomorphism with inverse $k^\circ$, and $h$, $k$ are their extensions,
then $k\circ h$ and $\mathrm{id}$ both extend $\mathrm{id}$, so $k\circ h=\mathrm{id}$ by injectivity, and likewise $h\circ
k=\mathrm{id}$.  The same argument works at each level $m$.

(3) The restriction $\Hom(E,E')\to\Hom(E|_{T^\circ},E'|_{T^\circ})$ is a $\Z$-linear bijection, so it stays bijective after
$\otimes\Q$.  The absolute Frobenius $F_T$ induces a pull-back $F_T^*$ of crystals in finite locally free modules
\cite[Tags~07IK, 07MH, 03DO, 07IT]{Stacks}; $F_T$ is the identity on the underlying space and $F_T|_{T^\circ}=F_{T^\circ}$, so
$(F_T^*E)|_{T^\circ}=F_{T^\circ}^*(E|_{T^\circ})$ and $(F_T^*h)|_{T^\circ}=F_{T^\circ}^*(h|_{T^\circ})$.  So $h\circ\varphi$ and
$\varphi'\circ F_T^*h$, two elements of $\Hom(F_T^*E,E')$ (or of it $\otimes\Q$), restrict to the corresponding elements over
$T^\circ$, and by (1) they are equal if and only if their restrictions are.  So restriction is injective on morphisms of
$F$-crystals, and surjective, the extension of an $F$-compatible morphism being $F$-compatible.
\end{proof}

\begin{lemma}\label{L0110}
Let $p$ be odd, $d\ge1$, and $T\to\widetilde{\mathsf M}_{2d}\otimes\F_p$ an \'etale morphism with $T$ a scheme; let
$T_{\mathrm{sing}}$ be the set of points at which $T$ is not smooth over $\F_p$.
\begin{enumerate}[label=(\arabic*)]
\item For every closed point $t$ of $T$, with residue field $\kappa$, $\widehat\cO_{T,t}\cong\kappa[[x_1,\dots,x_{20}]]/(\bar f_t)$
  with $\bar f_t\ne0$; hence $\dim\cO_{T,t}=19$.
\item $T_{\mathrm{sing}}$ is a closed set of closed points of $T$; it is empty unless $v_p(d)=1$, and its points are superspecial.
\item Every $z\in T_{\mathrm{sing}}$ has an open neighbourhood with a good chart, with $c=N-19$; so $T$ is lci along
  $T_{\mathrm{sing}}$.
\item $\dim\cO_{T,z}=19\ge2$ for every $z\in T_{\mathrm{sing}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathsf M_{2d}$ is a Deligne--Mumford stack of finite type over $\Z[1/2]$ \cite[Prop.~2.2, p.~8]{MP15} and
$\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ is finite \'etale ((MP)(a)), so $T$ is locally of finite type over $\F_p$ and $\kappa$ is
finite.  The complete local ring of $T$ at $t$ is $R_t\otimes_{W(\kappa)}\kappa$, where $R_t$ pro-represents the deformations of
$(X_t,\xi_t)$ over $W(\kappa)$ (as in the proof of Lemma~\ref{L0073}, \emph{Smoothness}; \cite[Tags~0DQZ, 02HM]{Stacks}).
By (Def), $R_t=R_0/(f)$ with $R_0\cong W(\kappa)[[x_1,\dots,x_{20}]]$, so $\widehat\cO_{T,t}\cong\kappa[[x]]/(\bar f_t)$ with $\bar f_t=f\bmod
p$ in the maximal ideal.  If $t$ is superspecial, $\bar f_t$ is a unit times $\sum_it_iu_i$ in the coordinates of
Lemma~\ref{L0100}, $2d$ being divisible by $p$ (\S\ref{L0099}), so $\bar f_t\ne0$.  Otherwise $c_{1,\dR}(\xi_t)\notin F^2$, so $c_1^{\mathrm{Hdg}}(\xi_t)\ne0$ and the
tangent space of the deformation functor of $(X_t,\xi_t)$ modulo $p$, which is the tangent space of $\kappa[[x]]/(\bar f_t)$, is a
hyperplane (Def); so $\bar f_t\notin(x)^2$, and in particular $\bar f_t\ne0$.  A nonzero element of the maximal ideal of the
regular local domain $\kappa[[x]]$ is a regular sequence of length $1$, so $\dim\widehat\cO_{T,t}=19$ \cite[Tag~02JN]{Stacks}, and
$\dim\cO_{T,t}=\dim\widehat\cO_{T,t}$.

(2) If $v_p(d)\ne1$, then $p$ does not divide the product $r$ of the primes $\ell>2$ with $\ell\mid d$ and $\ell^2\nmid d$, so
$\mathsf M_{2d}\otimes\Z_{(p)}$ is smooth over $\Z_{(p)}$ \cite[Cor.~2.9(1), p.~10]{MP15} and $T_{\mathrm{sing}}=\emptyset$.  If
$v_p(d)=1$, the singular locus of $\mathsf M_{2d}\otimes\F_p$ is at most $0$-dimensional and lies within the superspecial locus
\cite[Cor.~2.9(2), p.~10]{MP15}; smoothness being \'etale-local, $T_{\mathrm{sing}}$ is its preimage.  It is closed, being the
complement of the smooth locus, and its points have residue fields finite over $\F_p$, so they are closed points, $T$ being
locally of finite type over $\F_p$.

(3) Let $z\in T_{\mathrm{sing}}$.  Take an affine open $U_0\ni z$ and a closed immersion $U_0\hookrightarrow\A^N_{\F_p}$; let
$R=\cO_{\A^N,z}$, regular local of dimension $N$, and $I_z$ the kernel of $R\to\cO_{T,z}$.  Then $\widehat R/I_z\widehat R\cong
\widehat\cO_{T,z}\cong\kappa[[x]]/(\bar f_z)$ is a complete intersection, so $I_z\widehat R$ is generated by a regular sequence, of
length $c=N-19$ \cite[Tags~09PY, 09PZ]{Stacks}.  So $I_z$ is generated by $c$ elements, the minimal number of generators being
unchanged by completion, and $\operatorname{ht}I_z=N-19=c$, $R$ being Cohen--Macaulay \cite[Tag~00NA]{Stacks}; as $\dim
R/(g_1,\dots,g_c)=N-c$, these generators $g_1,\dots,g_c$ form a regular sequence \cite[Tag~02JN]{Stacks}.  Choose representatives
$g_j$ in the ideal $I$ of $U_0$; $I/(g)$ is coherent with zero stalk at $z$, so it vanishes on some $\mathcal W=D(\bar h)\ni z$,
and $U=U_0\cap\mathcal W=V(g)$ in $\mathcal W$.  At a closed point $u\in U$, $\cO_{\mathcal W,u}$ is regular of dimension $N$
and $\dim\cO_{\mathcal W,u}/(g)=\dim\cO_{U,u}=19$ by (1), so $g$ is a regular sequence there \cite[Tag~02JN]{Stacks}.  A non-closed
$u\in U$ specializes to a closed $u'\in U$, $\cO_{\mathcal W,u}$ is a localization of $\cO_{\mathcal W,u'}$ at a prime containing
$(g)$, and regular sequences survive such localizations.  So $(U\hookrightarrow\mathcal W,g)$ is a good chart.

(4) follows from (1) and (2).
\end{proof}

\begin{corollary}\label{L0111}
Let $p$ be odd, $T\to\widetilde{\mathsf M}_{2d}\otimes\F_p$ an \'etale morphism with $T$ a scheme, and
$T^{\mathrm{sm}}=T\smallsetminus T_{\mathrm{sing}}$.  Then restriction of crystals of vector bundles from $(T/\Zp)_\cris$ to
$(T^{\mathrm{sm}}/\Zp)_\cris$ is fully faithful.  The isomorphism of $F$-crystals $\alpha^{\mathrm{sm}}\colon
L_{\cris,T}(-1)|_{T^{\mathrm{sm}}}\to P^2_{\cris,T}|_{T^{\mathrm{sm}}}$ given by \cite[Cor.~4.14, p.~20]{MP15} for the smooth scheme
$T^{\mathrm{sm}}$ extends uniquely to a morphism of crystals $\alpha_\cris\colon L_{\cris,T}(-1)\to P^2_{\cris,T}$, and
$\alpha_\cris$ is an isomorphism of $F$-crystals.
\end{corollary}

\begin{proof}
By Lemma~\ref{L0110}, (H1) and (H2) hold for $Z=T_{\mathrm{sing}}$, so the first assertion is
Lemma~\ref{L0109}(2).  The crystals $P^2_{\cris,T}$ and $L_{\cris,T}(-1)$ are crystals of vector bundles on $(T/\Zp)_\cris$
with $F$-structures \cite[p.~20]{MP15}, and they restrict to the corresponding crystals for $T^{\mathrm{sm}}$.  As
$T^{\mathrm{sm}}$ is smooth and \'etale over $\widetilde{\mathsf M}_{2d}\otimes\F_p$, the smooth case of \cite[Cor.~4.14]{MP15},
proved there from \cite[Prop.~4.11, Lemma~4.13]{MP15} and the equivalence between crystals and modules with integrable connection
on a smooth lift ((Cr)(c)), gives $\alpha^{\mathrm{sm}}$; it uses \cite[Prop.~4.11]{MP15} only on smooth lifts of
$T^{\mathrm{sm}}$, which lie in the smooth locus of $\widetilde{\mathsf M}_{2d}\otimes\Zp$, being flat with smooth special and
generic fibres \cite[Tag~00TF]{Stacks}; there (MP$''$) applies.  By Lemma~\ref{L0109}(2), $\alpha^{\mathrm{sm}}$ extends
uniquely to $\alpha_\cris$, an isomorphism.  The two morphisms $\alpha_\cris\circ\varphi_L$ and $\varphi_P\circ F_T^*\alpha_\cris$
from $F_T^*L_{\cris,T}(-1)$ to $P^2_{\cris,T}$ agree on $T^{\mathrm{sm}}$, $\alpha^{\mathrm{sm}}$ being a morphism of $F$-crystals;
by Lemma~\ref{L0109}(3) they agree on $T$.
\end{proof}

\begin{lemma}\label{L0112}
Let $p$ be odd, $\mathfrak M$ a scheme with an \'etale morphism to $\widetilde{\mathsf M}_{2d}\otimes\Z_{(p)}$, $\Sigma\subset\mathfrak
M$ the set of points at which $\mathfrak M\to\Spec\Z_{(p)}$ is not smooth, and $\mathfrak M^{\mathrm{sm}}=\mathfrak M\smallsetminus\Sigma$.
Suppose that $\alpha^{\mathrm{sm}}\colon L_\dR(-1)|_{\mathfrak M^{\mathrm{sm}}}\to P^2_\dR|_{\mathfrak M^{\mathrm{sm}}}$ is an isometry
of vector bundles with integrable connection, carrying $F^1L_\dR(-1)$ onto $F^2P^2_\dR$ and extending $\alpha_{\dR,\Q}$.  Then
$\alpha^{\mathrm{sm}}$ extends uniquely to a map $\alpha\colon L_\dR(-1)\to P^2_\dR$ over $\mathfrak M$, and $\alpha$ is an isometry
of vector bundles with integrable connection carrying $F^1L_\dR(-1)$ onto $F^2P^2_\dR$.  These extensions are compatible with
\'etale morphisms between such schemes.  The same holds, with the same proof, with $\Zp$ in place of $\Z_{(p)}$ throughout.
\end{lemma}

\begin{proof}
\emph{The bad points.}  The generic fibre is smooth \cite[Cor.~2.9(1)]{MP15}.  $\mathfrak M$ is flat over $\Z_{(p)}$, its complete
local rings at the closed points of the special fibre being the $W$-flat deformation rings of \cite[Thm.~2.8(2), p.~10]{MP15}
(as in the proof of Lemma~\ref{L0110}(1)); so $\mathfrak M$ is smooth over $\Z_{(p)}$ exactly where its special fibre is
smooth \cite[Tag~00TF]{Stacks}, and $\Sigma$ is the set $T_{\mathrm{sing}}$ of Lemma~\ref{L0110}(2) for $T=\mathfrak
M\otimes\F_p$: a closed set of superspecial closed points, empty unless $v_p(d)=1$.

\emph{Depth $20$.}  At $\sigma\in\Sigma$ the complete local ring is regular of dimension $20$ \cite[Thm.~2.8(4), p.~10]{MP15}; by
Lemma~\ref{L0100} it is $R_0/(f)$ with $f$ a unit times $\sum_it_iu_i-2d$, which lies in $\mathfrak m\smallsetminus\mathfrak
m^2$ as $v_p(2d)=1$.  So $\cO_{\mathfrak M,\sigma}$ is regular of dimension $20$, of depth $20$.

\emph{The extension.}  Work on an affine open $\mathcal U=\Spec A$ of $\mathfrak M$ on which $L_\dR$ and $P^2_\dR$ are free; then
$\Sigma\cap\mathcal U$ is finite, being closed and of dimension $0$ in a noetherian scheme.  Every prime containing the ideal
$\fa$ of $\Sigma\cap\mathcal U$ is the maximal ideal of a point $\sigma\in\Sigma$, of depth $20$, so
Lemma~\ref{L0108}(2), applied to the free $A$-module $\Hom(L_\dR(-1),P^2_\dR)$, extends $\alpha^{\mathrm{sm}}$ uniquely
over $\mathcal U$; these extensions glue by uniqueness, and are compatible with \'etale morphisms by uniqueness.

\emph{Isometry and inverse.}  $\langle\alpha x,\alpha y\rangle-\langle x,y\rangle$ is a section of a vector bundle vanishing off
$\Sigma$, hence $0$ by Lemma~\ref{L0108}(1).  The inverse of $\alpha^{\mathrm{sm}}$ extends to some $\beta$, and
$\beta\alpha$, $\alpha\beta$ extend the identities, so they are the identities.

\emph{Filtration.}  $F^1L_\dR(-1)$ and $F^2P^2_\dR$ are line subbundles.  The composite $F^1L_\dR(-1)\to P^2_\dR\to
P^2_\dR/F^2P^2_\dR$ is a section of a vector bundle vanishing off $\Sigma$, hence $0$; so $\alpha(F^1L_\dR(-1))\subset F^2P^2_\dR$.  At
each point $x$, $\alpha(F^1L_\dR(-1))\otimes\kappa(x)\to P^2_\dR\otimes\kappa(x)$ is injective, $\alpha(F^1L_\dR(-1))$ being a direct
summand, and it factors through the line $F^2P^2_\dR\otimes\kappa(x)$; so the map onto it is an isomorphism, and by Nakayama
$\alpha(F^1L_\dR(-1))=F^2P^2_\dR$.

\emph{Horizontality.}  $\Delta=\nabla_P\circ\alpha-(\alpha\otimes1)\circ\nabla_L\colon L_\dR(-1)\to P^2_\dR\otimes
\Omega^1_{\mathfrak M/\Z_{(p)}}$ is $\cO$-linear, the Leibniz terms cancelling, and vanishes on $\mathfrak M^{\mathrm{sm}}$.  On $\mathcal
U$ it is a section of a finite direct sum of copies of $\Omega^1_A$, so it suffices that $\Omega^1_{A,\sigma}$ have depth at least
$1$ for $\sigma\in\Sigma\cap\mathcal U$.  Embed $\mathcal U\hookrightarrow\A^N_{\Z_{(p)}}$ and let $Q=\cO_{\A^N,\sigma}$, regular of
dimension $N+1$.  As $A_\sigma=Q/I$ is regular, $I$ is generated by part of a minimal set of generators of the maximal ideal of $Q$,
which is a regular sequence, of length $N-19$ \cite[Tags~00NR, 00NQ]{Stacks}; so $I/I^2$ is free over $A_\sigma$ of rank $N-19$.  In
the conormal sequence $I/I^2\to\Omega_Q\otimes A_\sigma\to\Omega_{A_\sigma}\to0$ the first map is a map of free modules, injective
at the generic point of the domain $A_\sigma$, which lies in the generic fibre, where $\mathcal U$ and $\A^N$ are smooth over
$\Z_{(p)}$; so it is injective.  Hence $\Omega_{A_\sigma}$ has projective dimension at most $1$, and by the Auslander--Buchsbaum
formula \cite[Tag~090V]{Stacks} its depth is at least $20-1=19$.  So $\Delta=0$.  The connections being integrable on all of
$\mathfrak M$, $\alpha$ is an isomorphism of vector bundles with integrable connection.
\end{proof}

\begin{lemma}\label{L0113}
Let $T$ be a scheme over $\F_p$ and $(E,\varphi)$ an $F$-crystal of vector bundles on $(T/\Zp)_\cris$, with $\varphi\colon F_T^*E\to
E$ an isogeny.  Let $V$ be a complete discrete valuation ring of mixed characteristic with perfect residue field $k$ and absolute
ramification index $e_V$, $S=\Spec V/p$, $S_0=\Spec k$, $j\colon S_0\to S$ the closed immersion and $\pi\colon S\to S_0$ the
structure map ($V\supset W(k)$), and let $a,b\colon S\to T$ be morphisms with $a\circ j=b\circ j$.  For $n$ with $p^n\ge e_V$, the
$n$-th power of the absolute Frobenius of $S$ factors as $F_S^n=j\circ\rho^{(n)}$ with $\rho^{(n)}=F^n_{S_0}\circ\pi$, so $a\circ
F_S^n=b\circ F_S^n$; put
\[
  \varepsilon^E_{a,b}=(a^*\varphi^n)\circ(b^*\varphi^n)^{-1}\colon(b^*E)(S\hookrightarrow\Spf V)[1/p]\longrightarrow
  (a^*E)(S\hookrightarrow\Spf V)[1/p],
\]
using $(F_S^n)^*a^*E=(a\circ F_S^n)^*E=(b\circ F_S^n)^*E=(F_S^n)^*b^*E$, the value on $(S\hookrightarrow\Spf V)$ being the limit
of the values on the objects $(S\hookrightarrow\Spec V/p^m)$, with the canonical divided powers of $pV$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item $\varepsilon^E_{a,b}$ does not depend on $n$;
\item it is natural for morphisms of $F$-crystals $E\to E'$ on $T$, and for morphisms in their isogeny category;
\item if $E=R^if_{\cris*}\cO_{Y/\Zp}$ for a smooth proper $Y\to T$, this being a crystal in finite locally free modules whose
  formation commutes with base change, with its $F$-structure induced by the relative Frobenius
  \cite[(1.3), Remark~(1.10)(iii), pp.~162, 167]{BO83}, then $\varepsilon^E_{a,b}$ is the map $\delta_{X_a,X_b}$ of
  \textup{(BO$'$)}, from the cohomology of $X_b$ to that of $X_a$, where $X_a=Y\times_{T,a}S$ and $X_b=Y\times_{T,b}S$.
\end{enumerate}
In particular, if $b=a\circ j\circ\pi$ and $X_a=\mathcal Y\otimes V/p$ for a smooth proper formal lift $\mathcal Y$ over $\Spf V$,
then $\mathrm{BO}_{\mathcal Y}=(2.4.3)^{-1}\circ(\varepsilon^E_{a,b})^{-1}\circ(2.4.4)$ after $\otimes\Q$, in the notation of
\textup{(BO$'$)}.
\end{lemma}

\begin{proof}
In $V/p$ the maximal ideal is generated by a uniformizer $\varpi$ with $\varpi^{e_V}=0$, and $(c+\varpi y)^{p^n}=c^{p^n}$ once
$p^n\ge e_V$; so $F_S^n=j\circ\rho^{(n)}$.  (1) $\varphi^{n+m}=\varphi^n\circ(F_T^n)^*\varphi^m$, so
$a^*\varphi^{n+m}\circ(b^*\varphi^{n+m})^{-1}=a^*\varphi^n\circ[(F_S^n)^*a^*\varphi^m]\circ[(F_S^n)^*b^*\varphi^m]^{-1}\circ(b^*\varphi^n)^{-1}$,
and the middle factors cancel, as $(F_S^n)^*a^*\varphi^m=(a\circ F_S^n)^*\varphi^m=(b\circ F_S^n)^*\varphi^m=(F_S^n)^*b^*\varphi^m$.
(2) If $h\circ\varphi_E=\varphi_{E'}\circ F_T^*h$, then $a^*h\circ a^*\varphi_E^n=a^*\varphi_{E'}^n\circ(F_S^n)^*a^*h$, and likewise with
$b$; as $(F_S^n)^*a^*h=(F_S^n)^*b^*h$, $a^*h\circ\varepsilon^E_{a,b}=\varepsilon^{E'}_{a,b}\circ b^*h$.  The same computation holds after
$\otimes\Q$.  (3) The $F$-structure $\varphi^n$ is induced by the relative Frobenius $F^{(n)}_{Y/T}\colon Y\to Y^{(n)}=Y\times_{T,F_T^n}T$
through crystalline base change $(F_T^n)^*E\cong R^if^{(n)}_{\cris*}\cO$ \cite[(1.3), p.~162]{BO83}.  By crystalline base change
((Cr)(b)), $a^*E$ is the crystalline cohomology of $X_a$, and relative Frobenius commutes with base change, so
$a^*\varphi^n=F^{(n)*}_{X_a/S}$; likewise for $b$.  The middle term $(F_S^n)^*a^*E$ is the crystalline cohomology of
$Y\times_{T,a\circ F_S^n}S=Y\times_{T,b\circ F_S^n}S=\rho^{(n)*}Z_0$, with $Z_0=Y\times_{T,a\circ j}\Spec k$, the same for $a$ and $b$,
and the identification of the two middle terms is $\rho^{(n)*}(\mathrm{id}_{Z_0})^*$.  So $\varepsilon^E_{a,b}=F^{(n)*}_{X_a/S}\circ
\rho^{(n)*}(\mathrm{id}_{Z_0})^*\circ(F^{(n)*}_{X_b/S})^{-1}$, which is the construction of $\delta_{X_a,X_b}$ in (BO$'$)
\cite[p.~168]{BO83}.  For the last assertion, (BO$'$) gives $\mathrm{BO}_{\mathcal Y}=(2.4.3)^{-1}\circ\delta_{\overline X_0,X}\circ
(2.4.4)$ with $X=X_a$ and $\overline X_0=Z_0\times_kS=X_b$, and $\delta_{X_b,X_a}=\delta_{X_a,X_b}^{-1}$ by the cocycle rule
\cite[(2.2)]{BO83}.
\end{proof}

\begin{lemma}\label{L0114}
Let $p$ be odd, $\mathcal T$ an affine scheme with an \'etale morphism $\mathcal T\to\widetilde{\mathsf M}_{2d}\otimes\Zp$,
$T=\mathcal T\otimes\F_p$ and $\mathcal T_n=\mathcal T\otimes\Z/p^n$.  Then $(T\hookrightarrow\mathcal T_n)$, with the ideal $(p)$
and its canonical divided powers, is an object of $(T/\Zp)_\cris$.  Under the identifications $P^2_{\cris,T}(T\hookrightarrow\mathcal
T_n)=P^2_\dR\otimes\Z/p^n$ and $L_{\cris,T}(T\hookrightarrow\mathcal T_n)=L_\dR\otimes\Z/p^n$, the value on it of the isomorphism
$\alpha_\cris$ of Corollary~\textup{\ref{L0111}} is $\alpha_\dR\bmod p^n$, where $\alpha_\dR\colon L_\dR(-1)\to P^2_\dR$ is the
isometry over $\mathcal T$ given by \textup{(MP$''$)} on the smooth locus and by Lemma~\textup{\ref{L0112}} across
$T_{\mathrm{sing}}$.  This holds at every point of $T$, the points of $T_{\mathrm{sing}}$ included.
\end{lemma}

\begin{proof}
\emph{The object.}  $\mathcal T_n$ is flat over $\Z/p^n$.  Put $\gamma_m(px)=(p^m/m!)x^m$, with $p^m/m!\in p\Z_{(p)}$ for $m\ge1$.  If
$px=px'$, then $x'-x\in\operatorname{Ann}(p)=p^{n-1}\cO_{\mathcal T_n}$ by flatness, so $(p^m/m!)(x'^m-x^m)\in p^n\cO=0$; the PD
axioms hold because they hold in $\Z_{(p)}[x]$, and the structure is compatible with that of $p\Zp$.

\emph{The identifications.}  The universal K3 family over $\mathcal T_n$ is a smooth proper lift of that over $T$, so the value
of the second crystalline cohomology on $(T\hookrightarrow\mathcal T_n)$ is its second de~Rham cohomology ((Cr)(a); for an algebraic space, \cite[Cor.~2.5.4]{Ols07} with the lift as the ambient
space), and the
primitive parts correspond, $c_{1,\cris}(\xi)$ corresponding to $c_{1,\dR}(\xi)$ \cite[Prop.~(3.4), Cor.~(3.7)]{BO83}.  The value of
$L_{\cris}$ on the integral model $\mathcal S$ of (MP)(a), smooth or not, is $L_\dR$ \cite[\S3.7, p.~14]{MP15}; since
$\mathrm{ks}\otimes\Z/p^n$ is a PD-morphism $(T\hookrightarrow\mathcal T_n)\to(\mathcal S\otimes\F_p\hookrightarrow\mathcal
S\otimes\Z/p^n)$ over $\mathrm{ks}$, and crystals pull back along PD-morphisms, the value of $L_{\cris,T}$ on $(T\hookrightarrow
\mathcal T_n)$ is $L_\dR\otimes\Z/p^n$.

\emph{On the smooth locus.}  On $T^{\mathrm{sm}}$, $\alpha_\cris$ is the isomorphism of \cite[Cor.~4.14]{MP15}, which in its smooth
case is the morphism of crystals corresponding to the horizontal $\alpha_\dR$ on the smooth lift under the equivalence of
(Cr)(c) \cite[proof of Cor.~4.14, p.~20]{MP15}; so its value on a smooth lift $(T^{\mathrm{sm}}\cap\mathcal U\hookrightarrow\mathcal
U_n)$, $\mathcal U\subset\mathcal T$ open with $\mathcal U\cap T_{\mathrm{sing}}=\emptyset$, is $\alpha_\dR\bmod p^n$.

\emph{At a point $s\in T_{\mathrm{sing}}$.}  By Lemma~\ref{L0110}(2), $s$ is a closed point and $T_{\mathrm{sing}}$ is closed and
discrete, so there is an affine open $U=\Spec A\subset\mathcal T_n$ with $U\cap T_{\mathrm{sing}}=\{s\}$ on which both value-modules
are free.  The values $\alpha_\cris(T\hookrightarrow\mathcal T_n)|_U$ and $\alpha_\dR|_U$ are $A$-linear maps between the same free
modules.  They agree on $U\smallsetminus\{s\}$: the value of a morphism of crystals on an open sub-thickening is the restriction of
its value, and $U\smallsetminus\{s\}$ is a smooth lift, being flat over $\Z/p^n$ with smooth special fibre \cite[Tag~00TF]{Stacks},
so the previous paragraph applies.  The entries of their difference are therefore killed by a power of the maximal ideal of $s$.
But $A_s=\cO_{\mathcal T,s}/p^n$, and $\cO_{\mathcal T,s}$ is regular of dimension $20$ (proof of Lemma~\ref{L0112},
\emph{Depth $20$}), with $p$ a non-zero-divisor; so $A_s$ is Cohen--Macaulay of dimension $19$ \cite[Tag~02JN]{Stacks}, of
positive depth, and the difference vanishes.  When $v_p(d)\ne1$, $T_{\mathrm{sing}}$ is empty and there is nothing to prove.
\end{proof}

\begin{theorem}\label{L0115}
Let $p$ be odd, $K/\Qp$ finite with residue field $\F_q$, $W=W(\F_q)$, $K_0=W[1/p]$, and $\tilde s\in\widetilde{\mathsf M}_{2d}(\cO_K)$, with
closed point $s_0$, K3 surface $\mathfrak X'$ and Kuga--Satake abelian scheme $\mathcal A$ over $\cO_K$, the latter through a point of
the finite \'etale cover carrying it over $s_0$ with residue field $\F_q$, as in the proof of Theorem~\textup{\ref{L0086}}.  No
hypothesis is made on $s_0$, on the ramification index of $K$ or on $d$.  Let $\alpha_{\cris,s_0}\colon
L_{\cris,s_0}(-1)[1/p]\to P^2_\cris(X_{s_0}/W)[1/p]$ be the value at $s_0$ of the isomorphism $\alpha_\cris$ of
Corollary~\textup{\ref{L0111}}, for an \'etale scheme chart through $s_0$; where $\widetilde{\mathsf M}_{2d}\otimes W$ is formally
smooth at $s_0$, it is the map of \textup{(MP)(c)}.  Then
\[
  \alpha_{\cris,s_0}\otimes_{K_0}K=\mathrm{BO}_{\mathfrak X'}\circ\alpha_{\dR,\tilde s}\circ\mathrm{BO}_{\mathcal A}^{-1}\qquad\text{on
  }L_{\cris,s_0}(-1)\otimes_{K_0}K.
\]
Suppose moreover that $X'$, $A'$, $F'$ and $\iota'$ are as in the second statement of Theorem~\textup{\ref{L0086}}.  Then the map
$\iota'_\cris$ of Corollary~\textup{\ref{L0025}} for $\iota'$, with the models $\mathfrak X'$ and $\mathcal A$
\textup{(Lemma~\ref{L0048})}, is $\alpha_{\cris,s_0}^{-1}$, followed by the inclusion of $L_{\cris,s_0}[1/p]$ in
$\End(H^1_\cris(\mathcal A_0/W))[1/p]$.
\end{theorem}

Where $\widetilde{\mathsf M}_{2d}\otimes W$ is formally smooth at $s_0$, Theorem~\ref{L0115} is
Theorem~\ref{L0086}; the proof below does not use Theorem~\ref{L0085}.

\begin{proof}
\emph{Reductions.}  A finite unramified extension of $K$ changes neither side of the display: the value of a crystal on $(\Spec\F_{q'}
\hookrightarrow\Spf W(\F_{q'}))$ is the base change of its value on $(\Spec\F_q\hookrightarrow\Spf W)$, the Berthelot--Ogus isomorphisms
base-change (Lemma~\ref{L0052}), and two $K_0$-linear maps with the same extension are equal.  So we may assume that the point of
the cover over $s_0$ has residue field $\F_q$.  As $\cO_K$ is henselian, $\tilde s$ then factors through an affine \'etale scheme chart
$\mathcal T$ of the cover over $\Zp$, through a point over $s_0$ with residue field $\F_q$; $\mathcal T$ is \'etale over
$\widetilde{\mathsf M}_{2d}\otimes\Zp$, the cover being finite \'etale.  Put $T=\mathcal T\otimes\F_p$, $\mathcal T_m=\mathcal
T\otimes\Z/p^m$, $S=\Spec\cO_K/p$, $a=\tilde s\bmod p\colon S\to T$, $\pi\colon S\to\Spec\F_q$, and $b=s_0\circ\pi$.

\emph{The three $F$-crystals on $T$.}  Let $E_P=P^2_{\cris,T}$, the primitive part of the second crystalline cohomology of the universal
K3 surface over $T$; $E_H=\End(H^1_\cris(\mathcal A_T))$, with the Frobenius $\varphi(\cdot)\varphi^{-1}$, an $F$-crystal after the twist
by $p$ ($p\,\varphi(\cdot)\varphi^{-1}=\varphi(\cdot)V$ is integral); and $E_L=L_{\cris,T}(-1)\subset E_H^{(1,1)}(-1)$, a sub-$F$-crystal
\cite[\S3.7, p.~15]{MP15}.  The map $\alpha_\cris\colon E_L\to E_P$ is an isomorphism of $F$-crystals (Corollary~\ref{L0111}).
Replacing $\varphi$ by $p^k\varphi$ leaves the maps $\varepsilon$ of Lemma~\ref{L0113} unchanged, the factors cancelling; so the
twists are harmless.

\emph{Step 1 (the values through $a$ are de~Rham).}  For $m\ge1$, $\tilde s\bmod p^m$ is a PD-morphism $(S\hookrightarrow\Spec\cO_K/p^m)
\to(T\hookrightarrow\mathcal T_m)$, both with the canonical divided powers of $(p)$, $\cO_K$ being $p$-torsion-free.  So $(a^*E)(S
\hookrightarrow\Spec\cO_K/p^m)$ is the pull-back of $E(T\hookrightarrow\mathcal T_m)$.  By Lemma~\ref{L0114}, by (Cr)(a) for the
abelian scheme over $\mathcal T_m$, and by base change of de~Rham cohomology, in the limit over $m$ the values of $a^*E_P$, $a^*E_H$,
$a^*E_L$ on $(S\hookrightarrow\Spf\cO_K)$ are $P^2_\dR(\mathfrak X'/\cO_K)$, $\End H^1_\dR(\mathcal A/\cO_K)$ and $L_{\dR,\tilde s}(-1)$, and
$a^*\alpha_\cris$ is $\alpha_{\dR,\tilde s}$.  These identifications are \cite[(2.4.4)]{BO83} for the formal completions of $\mathfrak X'$
and $\mathcal A$ \textup{(Sp)}, the comparison for a lift being natural for base change of lifts ((Cr)(a), (b)).

\emph{Step 2 (the values through $b$ are crystalline).}  The map $b$ is induced by the PD-morphism $(S\hookrightarrow\Spec\cO_K/p^m)\to
(\Spec\F_q\hookrightarrow\Spec W/p^m)$ whose ring map is the inclusion $W\subset\cO_K$.  So $(b^*E)(S\hookrightarrow\Spf\cO_K)=E(\Spec
\F_q\hookrightarrow\Spf W)\otimes_W\cO_K$: the values are $P^2_\cris(X_{s_0}/W)\otimes\cO_K$, $\End H^1_\cris(A_0/W)\otimes\cO_K$ and
$L_{\cris,s_0}(-1)\otimes\cO_K$, and $b^*\alpha_\cris=\alpha_{\cris,s_0}\otimes1$.  These identifications are \cite[(2.4.3)]{BO83}.

\emph{Step 3 (rigidity).}  Lemma~\ref{L0113}(2) for $\alpha_\cris$ gives $(a^*\alpha_\cris)\circ\varepsilon^{E_L}_{a,b}=
\varepsilon^{E_P}_{a,b}\circ(b^*\alpha_\cris)$, that is, $\alpha_{\dR,\tilde s}\circ\varepsilon^{E_L}=\varepsilon^{E_P}\circ(\alpha_{\cris,s_0}
\otimes1)$.  Lemma~\ref{L0113}(2) for the inclusion $E_L\subset E_H(-1)$ shows that $\varepsilon^{E_L}$ is the restriction of
$\varepsilon^{E_H}$, under the identifications of Steps~1 and~2, which are compatible with the inclusion because the inclusion
$L_\cris\subset H^{(1,1)}_\cris$ is built from $L_\dR\subset H^{(1,1)}_\dR$ \cite[p.~15]{MP15}.  By Lemma~\ref{L0113}(3) for the
second crystalline cohomology of the universal K3 surface, restricted to primitive parts by Lemma~\ref{L0113}(2), and the last
assertion of Lemma~\ref{L0113}, $\varepsilon^{E_P}=\mathrm{BO}_{\mathfrak X'}^{-1}$ on primitive parts, $\mathrm{BO}_{\mathfrak X'}$
being an isometry carrying $c_{1,\dR}(\xi)$ to $c_{1,\cris}(\xi_0)$; and by Lemma~\ref{L0113}(3) for $H^1_\cris(\mathcal A_T)$,
$\varepsilon^{E_H}$ is conjugation by $\mathrm{BO}_{\mathcal A}^{-1}$, $\varepsilon$ being compatible with tensor products and duals
directly from its definition.  Hence $\mathrm{BO}_{\mathfrak X'}\circ\alpha_{\dR,\tilde s}\circ\mathrm{BO}_{\mathcal A}^{-1}=\alpha_{\cris,s_0}
\otimes1$ on $L_{\cris,s_0}(-1)\otimes K$.

\emph{Step 4 (the second statement).}  By hypothesis $\iota'_\dR=\alpha_{\dR,\tilde s}^{-1}$, followed by the inclusion of $L$.  By
Corollary~\ref{L0025} and Lemma~\ref{L0048}, $\iota'_\cris\otimes K=\mathrm{BO}_{\mathcal A}\circ\iota'_\dR\circ
\mathrm{BO}_{\mathfrak X'}^{-1}$, which by Step~3 is $(\alpha_{\cris,s_0}\otimes K)^{-1}$; two $K_0$-linear maps with the same $K$-linear
extension are equal.
\end{proof}

\subsection{Surfaces linked by an isogeny}
\label{L0116}

This subsection proves the conclusions of Theorem~\ref{L0061} for a K3 surface $X$ in the setting of
\S\ref{L0088} without assuming \textup{(Prim$_v$)}, when $\operatorname{NS}(X_{\overline K})\otimes\Qp$ represents a
$p$-adic unit and the further hypotheses of Theorem~\ref{L0123} hold.  The conclusions are first proved for a second K3 surface
$Y$, linked to $X$ by an algebraic correspondence and carrying a polarization of degree prime to $p$, and then
transported to $X$ along the correspondence when the model of $Y$ obtained there is a scheme.

\begin{lemma}\label{L0117}
In the setting of \S\textup{\ref{L0088}}, let $\mathfrak X''$ be a second smooth proper model of $X_K$
over $\cO_K$, a scheme or as in \textup{(Sp)}, with specialization map $\mathrm{sp}''\colon N\to\operatorname{NS}(\mathfrak X''_0\otimes\Fpbar)$.  Then
there is a group isomorphism $\tau_{\operatorname{NS}}\colon\operatorname{NS}(\overline X_0)\to\operatorname{NS}(\mathfrak
X''_0\otimes\Fpbar)$, an isometry, with $\mathrm{sp}''=\tau_{\operatorname{NS}}\circ\mathrm{sp}$.  Hence $\Lambda$ and
\textup{(Prim$_v$)} are the same for $\mathfrak X$ and $\mathfrak X''$, and so is, for every $\zeta\in N$, the largest
integer $a$ with $\mathrm{sp}\,\zeta\in p^a\operatorname{NS}(\overline X_0)$.
\end{lemma}

\begin{proof}
Fix a prime $\ell\ne p$, and let $\cO^{\mathrm{sh}}$ be the strict henselization of $\cO_K$, with fraction field $K^{\mathrm{sh}}$
and residue field $\Fpbar$.  Base change to $\cO^{\mathrm{sh}}$ changes neither $\overline X_0$, nor $\overline X''_0=\mathfrak
X''_0\otimes\Fpbar$, nor $N$; we write $\mathfrak X$, $\mathfrak X''$ for the base changes.  For a smooth proper algebraic space
$\mathfrak Z$ over $\cO^{\mathrm{sh}}$ whose fibres are schemes, the restriction $H^\bullet(\mathfrak Z,\Q_\ell)\to H^\bullet(\mathfrak
Z_0\otimes\Fpbar,\Q_\ell)$ is an isomorphism by proper base change \cite[Tag~0DG2]{Stacks}, and the cospecialization map
$\mathrm{cosp}_{\mathfrak Z}\colon H^\bullet(\mathfrak Z_0\otimes\Fpbar,\Q_\ell)\to H^\bullet(\mathfrak Z_{\overline K},\Q_\ell)$,
its inverse followed by restriction to the geometric generic fibre, is an isomorphism by smooth and proper base change for
algebraic spaces \cite[Thm.~0.1.1, Cor.~0.1.5]{LZ14}; it is compatible with cup products and with pull-back along morphisms over
$\cO^{\mathrm{sh}}$, both restrictions being so, and it carries the first Chern class of the restriction of a line bundle on
$\mathfrak Z$ to that of its restriction to $\mathfrak Z_{\overline K}$.  For a closed subspace $\mathcal Z\subset\mathfrak Z$
of codimension $c$, flat over $\cO^{\mathrm{sh}}$, $\mathrm{cosp}_{\mathfrak Z}$ carries the class of the special fibre of
$\mathcal Z$ to the class of $\mathcal Z_{\overline K}$ \cite[Lemma~5.6, pp.~23--24]{LM18} (stated there with coefficients
$\Z/n(c)$; pass to the limit over $n=\ell^m$).

\emph{Traces.}  The special fibre of $\mathfrak Z$ has a point over $\Fpbar$, which lifts to a section of $\mathfrak Z\to\Spec
\cO^{\mathrm{sh}}$, through an \'etale chart by a scheme, smooth over the henselian $\cO^{\mathrm{sh}}$; its image is closed and flat
over $\cO^{\mathrm{sh}}$, so $\mathrm{cosp}_{\mathfrak Z}$ carries the class of a point to the class of a point.  So it is compatible
with the traces, hence with the Poincar\'e pairings, and so with push-forward along projections, the transpose of pull-back.

\emph{The correspondence.}  Let $\mathcal Y=\mathfrak X\times_{\cO^{\mathrm{sh}}}\mathfrak X''$, a smooth proper algebraic space whose
fibres are schemes, and $\Gamma\subset\mathcal Y$ the schematic closure of the diagonal of $X_{K^{\mathrm{sh}}}$; it is integral,
flat over $\cO^{\mathrm{sh}}$, of codimension $2$, and its special fibre is a closed subscheme of $\overline X_0\times\overline X''_0$
of pure dimension $2$, with cycle $\Gamma_0$ (as in the proof of Lemma~\ref{L0059}(1)).  So $\mathrm{cosp}_{\mathcal
Y}(\mathrm{cl}_\ell\,\Gamma_0)=\mathrm{cl}_\ell(\Delta)$.  Put $\tau_\ell=\mathrm{cosp}_{\mathfrak X''}^{-1}\circ\mathrm{cosp}_{\mathfrak
X}$ on $H^2(\,\cdot\,,\Q_\ell(1))$.  For $x\in H^2(\overline X_0,\Q_\ell(1))$, by the compatibilities above,
\[
  \mathrm{cosp}_{\mathfrak X''}\bigl(\mathrm{pr}_{2*}(\mathrm{pr}_1^*x\cup\mathrm{cl}_\ell\,\Gamma_0)\bigr)=
  \mathrm{pr}_{2*}\bigl(\mathrm{pr}_1^*\mathrm{cosp}_{\mathfrak X}(x)\cup\mathrm{cl}_\ell(\Delta)\bigr)=\mathrm{cosp}_{\mathfrak X}(x),
\]
the diagonal acting as the identity (W); so $\tau_\ell=[\Gamma_0]_*$.

\emph{Integrality.}  Let $\cL$ be a line bundle on $\overline X_0$, and write $\cL\cong\cO(D)$ with $D=H_1-H_2$, $H_1$, $H_2$
members of very ample linear systems that contain none of the finitely many points and curves $\mathrm{pr}_1(C)$, $C$ a
component of $\Gamma_0$ with $\dim\mathrm{pr}_1(C)\le1$, as in the proof of Lemma~\ref{L0059}(3).  Then $D\times\overline
X''_0$ meets every component of $\Gamma_0$ properly.  The $\ell$-adic cycle class is compatible with exterior products, with
intersection products of cycles meeting properly and with proper push-forward on smooth projective varieties over $\Fpbar$
\cite[Cycle]{SGA4h}, \cite[Def.~3.3, pp.~17--18, and Rem.~7.7.1, p.~33]{vdB08}; for push-forward in \'etale homology see
\cite[Thm.~(6.1), Rem.~(6.4)]{Lau76}, so $\tau_\ell(c_1\cL)=\mathrm{cl}_\ell(D')=c_1(\cO(D'))$ with $D'=\mathrm{pr}_{2*}((D\times\overline X''_0)\cdot
\Gamma_0)$, a divisor with integer coefficients on $\overline X''_0$.

\emph{The isometry.}  The first Chern class $\operatorname{NS}\to H^2(\,\cdot\,,\Q_\ell(1))$ is injective on a K3 surface over
$\Fpbar$ (proof of Corollary~\ref{L0092}).  So $\tau_{\operatorname{NS}}(\cL)=\cO(D')$ is well defined, independent of
$D$, and additive; it is an isometry, $\tau_\ell$ preserving the cup-product pairing and the cycle class map computing
intersection numbers.  The closure of the diagonal in $\mathfrak X''\times_{\cO^{\mathrm{sh}}}\mathfrak X$, whose special fibre
is the transpose of $\Gamma_0$, gives $\tau_\ell^{-1}$ in the same way, so $\tau_{\operatorname{NS}}$ is bijective.

\emph{Specialization.}  For $\zeta\in N$, after a finite extension of $K$ unramified at $v$, which changes nothing above,
$\zeta$ is the class of a line bundle on $X_K$ (as in the proof of Lemma~\ref{L0093}(a), \emph{Field of
definition}), which extends to line bundles on the regular models $\mathfrak X$ and $\mathfrak X''$ (as in the proof of
Lemma~\ref{L0059}(2)); $\mathrm{sp}\,\zeta$ and $\mathrm{sp}''\zeta$ are the classes of their restrictions to the special
fibres.  So $c_1(\mathrm{sp}\,\zeta)=\mathrm{cosp}_{\mathfrak X}^{-1}c_1(\zeta)$ and $c_1(\mathrm{sp}''\zeta)=\mathrm{cosp}_{\mathfrak
X''}^{-1}c_1(\zeta)$, hence $\tau_\ell(c_1\,\mathrm{sp}\,\zeta)=c_1\,\mathrm{sp}''\zeta$, and $\mathrm{sp}''=\tau_{\operatorname{NS}}\circ
\mathrm{sp}$, $c_1$ being injective.  A group isomorphism carries $p^a\operatorname{NS}(\overline X_0)$ onto
$p^a\operatorname{NS}(\mathfrak X''_0\otimes\Fpbar)$, which gives the last sentence.
\end{proof}

\begin{lemma}\label{L0118}
Let $p$ be odd, $H$ an even unimodular lattice of signature $(3,19)$, $N\subset H$ a primitive nondegenerate sublattice,
and $V=N\otimes\Qp$ with the induced quadratic form.
\begin{enumerate}[label=(\roman*)]
\item If $V$ represents a $p$-adic unit, there is an even unimodular lattice $H'\subset H\otimes\Q$, isometric to $H$, with
  $H'\otimes\Z_q=H\otimes\Z_q$ for every prime $q\ne p$, such that $N'=H'\cap(N\otimes\Q)$ contains a vector whose norm is
  a $p$-adic unit.
\item $V$ represents a $p$-adic unit: always if $\dim V\ge3$; if $\dim V=2$, unless $V\cong\langle pw_1,pw_2\rangle$ with
  $w_1,w_2\in\Zp^\times$ and $\langle w_1,w_2\rangle$ anisotropic; if $\dim V=1$, so that $V=\langle2d\rangle$, if and only if
  $v_p(d)$ is even.
\item If $V$ represents no $p$-adic unit, then every lattice in $N\otimes\Q$ on which the form is integral has Gram
  matrix $\equiv0\bmod p$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use three facts on quadratic forms over $\Zp$, $p$ odd.

(a) \emph{A unimodular $\Zp$-lattice $U$ of rank $n\ge1$ is isometric to $\langle1,\dots,1,\delta\rangle$, $\delta$ its
discriminant.}  Some $x\in U$ has $x^2\in\Zp^\times$: otherwise $x\cdot y=((x+y)^2-x^2-y^2)/2\in p\Zp$ for all $x,y$,
against unimodularity.  Then $U=\Zp x\perp x^\perp$ with $x^\perp$ unimodular, and by induction $U$ has an orthogonal basis
of vectors of unit norm.  A binary $\langle u_1,u_2\rangle$ with $u_i\in\Zp^\times$ represents every $c\in\Zp^\times$: the
sets $\{\bar u_1a^2\}$ and $\{\bar c-\bar u_2b^2\}$ in $\F_p$ each have $(p+1)/2$ elements, so they meet, and a solution of
$\bar u_1a^2+\bar u_2b^2=\bar c$ has $(a,b)\ne0$, hence a nonzero partial derivative $2\bar u_1a$ or $2\bar u_2b$, and it lifts
to $\Zp$ by Hensel's lemma \cite[Tags~04GM, 04GG]{Stacks}.  Splitting off a vector of norm $1$ gives
$\langle u_1,u_2\rangle\cong\langle1,u_1u_2\rangle$, and (a) follows by induction.

(b) \emph{If $w_1,w_2\in\Zp^\times$ and $\langle w_1,w_2\rangle$ is anisotropic over $\Qp$, its values on $\Qp^2\smallsetminus0$
have even valuation.}  For $(a,b)\in\Zp^2$ not both in $p\Zp$, $w_1a^2+w_2b^2$ is a unit: otherwise $(\bar a,\bar b)$ is a zero mod
$p$ with a nonzero partial derivative, which lifts by Hensel's lemma to a zero over $\Zp$.  Every vector of $\Qp^2\smallsetminus0$
is $p^m$ times such an $(a,b)$.

(c) \emph{A ternary form $\langle w_1,w_2,w_3\rangle$ with $w_i\in\Zp^\times$ is isotropic over $\Qp$, and an isotropic
nondegenerate quadratic space represents every element of $\Qp^\times$.}  By the count in (a), $\bar w_1a^2+\bar w_2b^2=-\bar w_3$ has a solution in $\F_p$, so $(a,b,1)$ is a zero modulo $p$ with the nonzero partial derivative $2\bar w_3$, and it lifts by
Hensel's lemma.  If $x\ne0$ has $x^2=0$, choose $y$ with $x\cdot y=1$; then $(tx+y)^2=2t+y^2$ takes every value.

(ii) Choose an orthogonal basis of $V$ (split off a vector of nonzero norm and induct) and rescale its vectors by powers of
$p$, so that $V=\langle p^{a_1}w_1,\dots,p^{a_n}w_n\rangle$ with $a_i\in\{0,1\}$ and $w_i\in\Zp^\times$.  If some $a_i=0$, $V$
represents the unit $w_i$.  Otherwise $V=p\langle w_1,\dots,w_n\rangle$.  If $n\ge3$, $V$ is isotropic by (c), so it represents
every element.  If $n=2$, then either $\langle w_1,w_2\rangle$ is isotropic and $V$ represents every element, or it is
anisotropic and every value of $V$ has odd valuation by (b).  If $n=1$, $V=\langle2d\rangle$ represents exactly the
elements $2dc^2$, of valuation $v_p(d)+2v_p(c)$, $p$ being odd.

(i) Let $x\in V$ with $x^2\in\Zp^\times$, $H_p=H\otimes\Zp$, unimodular of rank $22$ with discriminant $\delta$, and $W=x^\perp$ in
$H\otimes\Qp$.  The lattice $\Zp x\perp\langle1,\dots,1,\delta/x^2\rangle$ (rank $22$) is unimodular of discriminant $\delta$, so it is
isometric to $H_p$ by (a).  So $H\otimes\Qp=\Qp x\perp W$ is isometric to $\Qp x\perp(\langle1,\dots,1,\delta/x^2\rangle\otimes\Qp)$,
and Witt's cancellation theorem \cite[Thm.~2.1]{CMM11} gives $W\cong\langle1,\dots,1,\delta/x^2\rangle\otimes\Qp$; let
$M_W\subset W$ be the image of the unimodular lattice $\langle1,\dots,1,\delta/x^2\rangle$, and $M_p=\Zp x\oplus M_W$, a unimodular
$\Zp$-lattice in $H\otimes\Qp$.  Put $H'=(H\otimes\Z[1/p])\cap M_p$ inside $H\otimes\Qp$.  Choose $k$ with $p^kH_p\subset
M_p\subset p^{-k}H_p$; then $p^kH\subset H'\subset p^{-k}H$, so $H'$ is a lattice in $H\otimes\Q$ with $H'\otimes\Z_q=
H\otimes\Z_q$ for $q\ne p$; and $H'/p^kH\to M_p/p^kH_p$ is bijective, since $(H\otimes\Z[1/p])\cap p^kH_p=p^kH$ and
$H\otimes\Z[1/p]$ is dense in $H\otimes\Qp$, so $H'\otimes\Zp=M_p$.  The form is integral on $H'$ and its discriminant is a unit at
every prime, so $H'$ is unimodular; it is even, because $y^2\in2\Z_2$ for $y\in H\otimes\Z_2$; and it has signature $(3,19)$.
So $H'\cong H$, indefinite even unimodular lattices being determined by their rank and signature
\cite[Ch.~14, Cor.~1.3]{Huy16}.  The lattice $N'=H'\cap(N\otimes\Q)$ is a direct summand of $H'$, so $N'\otimes\Zp=M_p\cap V$,
which contains $x$.  As $N'$ is dense in $N'\otimes\Zp$, there is $x'\in N'$ with $x'-x\in p(N'\otimes\Zp)\subset pM_p$; then
$x'^2=x^2+2x\cdot(x'-x)+(x'-x)^2\equiv x^2\bmod p$, $M_p$ being integral, so $x'^2$ is a $p$-adic unit.

(iii) Let $\Lambda$ be such a lattice and $x,y\in\Lambda$.  The norms $x^2$, $y^2$ lie in $p\Zp$, $V$ representing no unit.  If
$x\cdot y$ were a unit, the Gram matrix of $\Zp x+\Zp y$ would have unit determinant $x^2y^2-(x\cdot y)^2$, so this binary
lattice would be unimodular and would represent a unit by (a).  So $x\cdot y\in p\Zp$.
\end{proof}

\emph{Isogenies.}  Let $X$, $Y$ be K3 surfaces over a field $L\subset k_0$, or over $\C$.  An \emph{isogeny} from $X$ to $Y$
over $L$ is a cycle $Z$ of dimension $2$ with rational coefficients on $X\times Y$, defined over $L$, such that
$[Z]_*=\mathrm{pr}_{2*}(\mathrm{pr}_1^*(\cdot)\cup\mathrm{cl}(Z))\colon H^2(X_\C,\Q)\to H^2(Y_\C,\Q)$ is an isomorphism compatible
with the cup-product pairings; up to transposition, and after base change to $k_0$, this is the notion of \cite[Def.~1.1]{BY23}, stated there over an algebraically closed field.  The same formula defines
$[Z]_*$ in \'etale and de~Rham cohomology (and, through models, in crystalline cohomology, Lemma~\ref{L0120}(1)), and by (W) and (Mot)(iii) these realizations correspond under the
comparison isomorphisms; so $[Z]_*$ is an isomorphism compatible with the pairings in each of them.  Push-forward along a
projection being the transpose of pull-back (W), $[{}^tZ]_*$ is the adjoint of $[Z]_*$ for the pairings, so the transpose
${}^tZ$ is an isogeny from $Y$ to $X$ with $[{}^tZ]_*=[Z]_*^{-1}$ on $H^2$.

\begin{lemma}\label{L0119}
In the setting of \S\textup{\ref{L0088}}, suppose that $N\otimes\Qp$ represents a $p$-adic unit.  Then there are a K3
surface $Y$ over $k_0$, a primitive ample class $\zeta_Y\in\operatorname{NS}(Y)$ with $\zeta_Y^2=2d_Y$ and $p\nmid d_Y$, and an
isogeny $Z$ from $X$ to $Y$, such that $Y$, $Z$ and a line bundle of class $\zeta_Y$ are defined over a number field
$F'\supset F$ in $k_0$.
\end{lemma}

\begin{proof}
\emph{The lattice.}  By (Lat), $H=H^2(X_\C,\Z)$ is unimodular of rank $22$ and $N=\operatorname{NS}(X_\C)$ is a primitive
nondegenerate sublattice; $H$ is even of signature $(3,19)$ \cite[Ch.~1, \S3.3 and Prop.~3.5]{Huy16}.  By
Lemma~\ref{L0118}(i) there is an even unimodular lattice $H'\subset H\otimes\Q$, isometric to $H$, such that
$N'=H'\cap N_\Q$ contains a vector $x$ with $p\nmid x^2$.

\emph{The surface over $\C$.}  The space $H'\otimes\C=H\otimes\C$ carries the Hodge decomposition of $X_\C$, and its line
$H^{2,0}$ is spanned by a vector $\sigma$ with $\sigma^2=0$ and $\sigma\bar\sigma>0$.  By the surjectivity of the period map
\cite[Ch.~7, Thm.~4.1]{Huy16}, applied through an isometry $H'\cong H$, there are a complex K3 surface $Y_\C$ and a Hodge
isometry $g\colon H^2(Y_\C,\Z)\to H'$.  Then $\operatorname{NS}(Y_\C)=g^{-1}(H'\cap H^{1,1})=g^{-1}(N')$, since $H^{1,1}\cap
H\otimes\Q=N_\Q$ (Lat).  An ample class of $X$ has a positive multiple in $N'$, of positive square, so $Y_\C$ is projective
\cite[Ch.~1, footnote~9]{Huy16}.

\emph{The isogeny.}  The map $\varphi=(g\otimes\Q)^{-1}\colon H^2(X_\C,\Q)=H'\otimes\Q\to H^2(Y_\C,\Q)$ is a Hodge isometry
between complex projective K3 surfaces.  By a theorem of Huybrechts, with the algebraicity due to Buskin
\cite[Thm.~0.1, Cor.~0.4(i)]{Huy19}, see \cite[Thm.~1.3]{BY23}, $\varphi$ or $-\varphi$ is the action of an algebraic class on
$X_\C\times Y_\C$; so there is a cycle $Z_\C$ with rational coefficients on $X_\C\times Y_\C$ with $[Z_\C]_*=\pm\varphi$, an
isogeny.

\emph{Descent to $k_0$.}  The existence of such a $Y$ over any algebraically closed field of characteristic $0$ is stated in
\cite[Thm.~6.13]{BY23}; we give the argument over $k_0$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Countability.}  If $Y'$ is a complex K3 surface and $Z'$ an isogeny from $X_\C$ to $Y'$, then $[Z']_*$ is a morphism
  of Hodge structures, and $Y'$ is determined up to isomorphism by the lattice $[Z']_*^{-1}H^2(Y',\Z)\subset H^2(X_\C,\Q)$: if
  $Y'_1$, $Y'_2$ give the same lattice, $[Z'_2]_*\circ[Z'_1]_*^{-1}$ restricts to a Hodge isometry $H^2(Y'_1,\Z)\cong H^2(Y'_2,\Z)$,
  and $Y'_1\cong Y'_2$ by the global Torelli theorem \cite[Ch.~7, Thm.~5.3]{Huy16}.  A $\Q$-vector space of dimension $22$ has
  countably many lattices, so the complex K3 surfaces isogenous to $X_\C$ form countably many isomorphism classes.
\item \emph{Stability.}  For $\sigma\in\operatorname{Aut}(\C/k_0)$, $X_\C^\sigma=X_\C$, $X$ being defined over $k_0$, and
  $Z_\C^\sigma$ is a cycle on $X_\C\times Y_\C^\sigma$.  Transport of structure along $\sigma$ identifies the \'etale cohomology
  of $Y_\C$ and of $Y_\C^\sigma$, compatibly with cycle classes, cup products and traces; so $[Z_\C^\sigma]_*$ is an isomorphism
  compatible with the pairings on $H^2_{\mathrm{\acute et}}(\,\cdot\,,\Q_\ell)$.  By (W), $[Z_\C^\sigma]_*$ on Betti cohomology is
  a $\Q$-linear map whose extension to $\Q_\ell$ is such an isomorphism, hence it is one itself, and $Y_\C^\sigma$ is isogenous to
  $X_\C$.
\item \emph{A countable orbit.}  Let $\cL$ be an ample line bundle on $Y_\C$, of degree $2e$.  The polarized K3 surfaces of
  degree $2e$ over $\C$ are the $\C$-points of the coarse space $M$ of a Deligne--Mumford stack of finite type over $\Q$.
  By (a) and (b), and since $\operatorname{NS}$ is countable, the orbit of the point $[Y_\C,\cL]$ under
  $\operatorname{Aut}(\C/k_0)$ is countable.  If its image in $M_{k_0}$ were a point $P_0$ with $\trdeg_{k_0}\kappa(P_0)\ge1$,
  the $\C$-points over $P_0$ would be the $k_0$-embeddings $\kappa(P_0)\hookrightarrow\C$, which form one
  $\operatorname{Aut}(\C/k_0)$-orbit, of the cardinality of $\C$.  So $\kappa(P_0)=k_0$, and, $k_0$ being algebraically closed,
  $[Y_\C,\cL]$ is the class of a polarized K3 surface $(Y,\cL_0)$ over $k_0$, with $(Y,\cL_0)\otimes\C\cong(Y_\C,\cL)$.
\item \emph{Spreading out.}  Transport $Z_\C$ to $X_\C\times Y_\C$ along this isomorphism.  Its finitely many components are
  defined over a finitely generated $k_0$-subalgebra $A\subset\C$, a domain, and after shrinking $\Spec A$ they are flat over
  $A$.  Let $s\in(\Spec A)(k_0)$.  In the constant family $X\times Y\times\Spec A$, the cycle classes of the fibres of the
  family of cycles form a section of the constant sheaf with stalk $H^4_{\mathrm{\acute et}}((X\times Y)_{k_0},\Q_\ell(2))$,
  cycle classes commuting with restriction to the fibres of a flat family (for $s$ a closed point, choose a discrete valuation ring $R\subset\operatorname{Frac}A$ dominating the local ring of
  $\Spec A$ at $s$ \cite[Tag~00PH]{Stacks}; over its strict henselization the constant family $X\times Y$ is smooth
  and proper, the pulled-back components of $Z$ are flat and of codimension $2$, and \cite[Lemma~5.6, p.~23]{LM18} carries
  the class of the special fibre $Z_s$, base-changed to an algebraically closed field, to the class of $Z_{\overline
  {\operatorname{Frac}A}}$; for the constant family this isomorphism is the identification (W)); $\Spec A$ being connected, the class of the fibre
  $Z_s$ at $s$ is that of $Z_\C$ under the base-change identification (W).  So $[Z_s]_*=[Z_\C]_*$ on $H^2_{\mathrm{\acute et}}$,
  and $Z_s$ is an isogeny from $X$ to $Y$ over $k_0$.  Put $Z=Z_s$.
\end{enumerate}

\emph{The polarization.}  Let $x_Y=g^{-1}(x)\in\operatorname{NS}(Y_\C)$, transported to $\operatorname{NS}(Y)$ along the
isomorphism of (c) and (Lat); $g$ being an isometry, $x_Y^2=x^2$.  Let $h_Y$ be ample on $Y$.  For $M\gg0$, $\zeta=x_Y+pMh_Y$ is ample, the ample cone being open and an integral class in it ample
\cite[Ch.~8, Cor.~1.4; Thm.~1.2 and Rem.~1.3(iv)]{Huy16}, and $\zeta^2=x^2+2pM\,x_Y\cdot h_Y+p^2M^2h_Y^2\equiv x^2\bmod p$ is
prime to $p$.  Write $\zeta=m\zeta_Y$ with $\zeta_Y$ primitive; then $\zeta_Y$ is ample, $m^2\zeta_Y^2=\zeta^2$, so
$p\nmid\zeta_Y^2=2d_Y$, and $p\nmid d_Y$.  Finally $Y$, $Z$ and a line bundle of class $\zeta_Y$ are given by finitely many
equations over $k_0$, the union of its number fields, so they are defined over a number field $F'\supset F$.
\end{proof}

\begin{lemma}\label{L0120}
Let $K'/\Qp$ be finite, of any ramification index, with residue field $\F_{q'}$, $W'=W(\F_{q'})$ and $K'_0=W'[1/p]$.  Let $X$, $Y$
be K3 surfaces over $k_0$, defined over a number field $F'\subset k_0$ with $F'_v=K'$, with smooth proper models $\mathfrak X$,
$\mathfrak Y$ over $\cO_{K'}$, each a scheme or as in \textup{(Sp)}, and let $Z$ be an isogeny from $X$ to $Y$ over $F'$.  Put
$w=[Z]_*$ and
\[
  w_\cris=\beta_{\mathfrak Y}^{-1}\circ D_\cris(w_p)\circ\beta_{\mathfrak X}\colon H^2_\cris(\mathfrak X_0/W')(1)[1/p]\longrightarrow
  H^2_\cris(\mathfrak Y_0/W')(1)[1/p].
\]
\begin{enumerate}[label=(\arabic*)]
\item $w_\cris$ is $K'_0$-linear, Frobenius-equivariant and compatible with the cup-product pairings, and $(w_\cris\otimes
  K')\circ\mathrm{BO}_{\mathfrak X}=\mathrm{BO}_{\mathfrak Y}\circ w_\dR$.
\end{enumerate}
Suppose moreover that $\mathfrak X\times_{\cO_{K'}}\mathfrak Y$ is a scheme.  Write $Z_{K'}=\sum_jc_jZ_j$ with $Z_j$ integral, let
$\Gamma_j$ be the schematic closure of $Z_j$ in $\mathfrak X\times_{\cO_{K'}}\mathfrak Y$, and $\overline Z_0=\sum_jc_j[\Gamma_{j,0}]$,
a cycle with rational coefficients on $\mathfrak X_0\times\mathfrak Y_0$.
\begin{enumerate}[label=(\arabic*),resume]
\item $w_\cris=[\overline Z_0]_*=\mathrm{pr}_{2*}(\mathrm{pr}_1^*(\cdot)\cup\mathrm{cl}[\overline Z_0])$.
\item For every $r\ge1$, $w_\cris$, extended to the base changes to $W(\F_{q'^r})$, maps the $\Q$-span of the first Chern classes of
  the line bundles on $\mathfrak X_0\otimes\F_{q'^r}$ onto that for $\mathfrak Y_0\otimes\F_{q'^r}$; so, in $\mathbf H$, it maps
  $c_1(\operatorname{NS}(\mathfrak X_0\otimes\Fpbar)_\Q)$ onto $c_1(\operatorname{NS}(\mathfrak Y_0\otimes\Fpbar)_\Q)$.
\item Let $\tilde w$ be the map of graded $K'_0$-algebras $\bigoplus_jH^{2j}_\cris(\mathfrak X_0/W')(j)[1/p]\to
  \bigoplus_jH^{2j}_\cris(\mathfrak Y_0/W')(j)[1/p]$ that is $w_\cris$ in degree $2$, the identity of $K'_0$ in degree $0$, and the
  map compatible with the traces in degree $4$.  Then $\tilde w$ is an isomorphism of graded algebras, compatible with the
  traces and with Frobenius, and for every $n\ge1$ its K\"unneth power $\tilde w^{\otimes n}$ maps the classes of algebraic cycles
  with rational coefficients on $(\mathfrak X_0\otimes\Fpbar)^n$ onto those on $(\mathfrak Y_0\otimes\Fpbar)^n$, the classes of the
  graphs of the powers of the Frobenius of $\mathfrak X_0$ onto those for $\mathfrak Y_0$, and the classes of diagonals, of points
  and the fundamental classes onto the corresponding classes.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The cycle $Z$ defines a morphism of Andr\'e motives $h^2(X)(1)\to h^2(Y)(1)$ over $F'$, with realizations $w_\dR$, $w_p$,
motivated cycles being cohomology classes ((Mot)(iii)).  So $w_\cris$ is the map $\iota_\cris$ of
Corollary~\ref{L0025} for it, with Lemma~\ref{L0048} for a model as in (Sp); this gives linearity,
Frobenius-equivariance and the identity with $\mathrm{BO}$.  The maps $\beta$ are compatible with cup products and traces ((cris)(b);
(Sp)), and so is $w_p$.

(2) $\mathcal Y=\mathfrak X\times_{\cO_{K'}}\mathfrak Y$ is a smooth proper scheme over $\cO_{K'}$ with fibres $X_{K'}\times Y_{K'}$
and $\mathfrak X_0\times\mathfrak Y_0$.  Each $\Gamma_j$ is integral and flat over $\cO_{K'}$, with generic fibre $Z_j$, and its
special fibre, the principal divisor $V(\pi)$ of $\Gamma_j$, has pure dimension $2$.  The argument of the proof of
Lemma~\ref{L0059}(1) for schemes, applied to $\Gamma_j$ in place of the closure of the diagonal (as in
Lemma~\ref{L0097}), shows that $\beta_{\mathcal Y}$ carries $\mathrm{cl}[\Gamma_{j,0}]$ to $\mathrm{tw}_2\,
\mathrm{cl}_p(Z_j)$: it uses about $\Gamma_j$ only that it is an integral closed subscheme of $\mathcal Y$ flat over $\cO_{K'}$, the
resolution property of the regular scheme $\mathcal Y$, and the compatibility of $\beta_{\mathcal Y}$ with classes of algebraic
cycles \cite[Cor.~11.6]{IIK21}, which is proved there for models that are schemes; this is where the hypothesis on $\mathfrak
X\times\mathfrak Y$ is used.  By (cris)(a), (b) for the projections, for $x\in H^2_\cris(\mathfrak X_0/W')(1)[1/p]$,
\[
  \beta_{\mathfrak Y}\bigl(\mathrm{pr}_{2*}(\mathrm{pr}_1^*x\cup\mathrm{cl}[\overline Z_0])\bigr)=
  \mathrm{pr}_{2*}\bigl(\mathrm{pr}_1^*\beta_{\mathfrak X}(x)\cup\mathrm{tw}_2\,\mathrm{cl}_p(Z)\bigr)=w_p(\beta_{\mathfrak X}x),
\]
with $\mathrm{pr}_{2*}$ the Gysin map of (G)(3), as in the proof of Lemma~\ref{L0059}(1).  So $w_\cris=[\overline Z_0]_*$.

(3) By Lemma~\ref{L0052} and (Fl), $w_\cris$ commutes with the base change to $W(\F_{q'^r})$, and the closures base-change
to the closures; write $\mathfrak X_0$, $\mathfrak Y_0$ for the base changes.  Let $\cL$ be a line bundle on $\mathfrak X_0$, and
write $\cL\cong\cO(D)$ with $D=H_1-H_2$, $H_1$, $H_2$ members of very ample linear systems on the projective surface $\mathfrak X_0$
that contain none of the finitely many points and curves $\mathrm{pr}_1(C)$, $C$ a component of $\overline Z_0$ with $\dim
\mathrm{pr}_1(C)\le1$; such members exist after enlarging $r$, as in the proof of Lemma~\ref{L0059}(3).  Then $D\times
\mathfrak Y_0$ meets every component of $\overline Z_0$ properly, and by (G)(2)--(4) and (2),
$w_\cris(c_1\cL)=\mathrm{cl}(D')$ with $D'=\mathrm{pr}_{2*}((D\times\mathfrak Y_0)\cdot\overline Z_0)$, a divisor with rational
coefficients on $\mathfrak Y_0$, whose class is a $\Q$-combination of first Chern classes of line bundles by (G)(2).  The transpose
${}^tZ$ is an isogeny from $Y$ to $X$ with $[{}^tZ]_*=w^{-1}$, and $\mathfrak Y\times\mathfrak X$ is a scheme, so the same argument
applies to $w_\cris^{-1}=[{}^t\overline Z_0]_*$.  The last assertion follows by (Fl), every class in
$\operatorname{NS}(\mathfrak X_0\otimes\Fpbar)$ being defined over some $\F_{q'^r}$.

(4) A K3 surface has $H^1=H^3=0$ in crystalline cohomology, so the only nontrivial products are those with $H^0$ and $H^2\times
H^2\to H^4$, the pairing followed by the trace; $\tilde w$ respects them by (1), and it is compatible with the traces and with
Frobenius in degrees $0$ and $4$, where the twisted Frobenius is the identity.  Let $a_0,a_4\in\Q$ be the scalars by which $[Z]_*$
acts on $H^0$ and on $H^4$, identified with $\Q$ by $1$ and by the trace; choose $0$-cycles $c_X$, $c_Y$ of degree $1$ with
rational coefficients on $X_{K'}$, $Y_{K'}$ (a closed point divided by its degree), and put
\[
  Z^{(2,2)}=Z-a_0[c_X\times Y]-a_4[X\times c_Y],\qquad\widetilde Z=[c_X\times Y]+Z^{(2,2)}+[X\times c_Y].
\]
By (W), $[c_X\times Y]_*$ is the identity $H^0(X)\to H^0(Y)$ and $0$ in degrees $2$ and $4$, and $[X\times c_Y]_*$ is the map
compatible with the traces in degree $4$ and $0$ in degrees $0$ and $2$; so $[\widetilde Z]_*$ is $1$ in degree $0$, $w$ in
degree $2$ and the trace-compatible map in degree $4$, in every realization, and $\beta_{\mathfrak Y}^{-1}D_\cris([\widetilde
Z]_{*,p})\beta_{\mathfrak X}=\tilde w$.  Its transpose acts by the adjoint, which is $\tilde w^{-1}$, $\tilde w$ preserving the
Poincar\'e pairings.  For $n\ge1$, the models $\mathfrak X^n$, $\mathfrak Y^n$ have the product $(\mathfrak X\times\mathfrak
Y)^n$, a scheme, and the cycle $\widetilde Z^{(n)}$ on $X^n\times Y^n$ obtained from $\widetilde Z^{\times n}$ by reordering the factors
acts as $[\widetilde Z]_*^{\otimes n}$ by the K\"unneth formula (W), (cris)(b).  The argument of (2), in every degree, gives
$\tilde w^{\otimes n}=[\overline{\widetilde Z^{(n)}}_0]_*$, and the argument of the proof of Lemma~\ref{L0059}(4), by
(Mo) and (G)(3)--(5), shows that this maps classes of algebraic cycles on $(\mathfrak X_0\otimes\Fpbar)^n$ into those on
$(\mathfrak Y_0\otimes\Fpbar)^n$; the transpose gives the inverse.  For a class $c\in H^\bullet_\cris(\mathfrak X_0^2)$ let
$c_*=\mathrm{pr}_{1*}(c\cup\mathrm{pr}_2^*(\cdot))$; for $c=a\otimes b$ (K\"unneth), $c_*=a\cdot\langle b,\cdot\rangle$, so
$((\tilde w\otimes\tilde w)c)_*=\tilde w\circ c_*\circ\tilde w^{-1}$, $\tilde w$ preserving the pairings, and $c\mapsto c_*$ is
injective.  For the graph of a power $g$ of the Frobenius, $c_*=g^*$ (Lemma~\ref{L0058}(ii)), and $\tilde w$ commutes
with $g^*$; so $(\tilde w\otimes\tilde w)$ carries the class of the graph of $g$ on $\mathfrak X_0$ to that of the corresponding
power of the Frobenius of $\mathfrak Y_0$, and, for $g=\mathrm{id}$, diagonals to diagonals.  Points and fundamental classes are
preserved, $\tilde w$ being compatible with $1$ and the traces.
\end{proof}

\begin{corollary}\label{L0121}
In the situation of Lemma~\textup{\ref{L0120}}, suppose that $\mathfrak X\times_{\cO_{K'}}\mathfrak Y$ is a scheme.  Let
$\zeta_Y$ be a primitive polarization of $Y$, $P_Y=\zeta_Y^\perp$, so that $h^2(Y)(1)=\Q\zeta_Y\oplus P_Y$, $A$ an abelian variety
over $k_0$ with an abelian scheme model $\mathcal A$ over $\cO_{K'}$, and $\iota_Y\colon P_Y\hookrightarrow\End(h^1(A))$ a
motivated embedding defined over $F'$; assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A$.  Let $\xi$ be a
polarization of $X$, $P_X=\xi^\perp$, and
\[
  \iota_X=\bigl(j\oplus\iota_Y\bigr)\circ w|_{P_X}\colon P_X\hookrightarrow\mathbf 1\oplus\End(h^1(A)),
\]
$j$ the isomorphism $\Q\zeta_Y\to\mathbf 1$, $\zeta_Y\mapsto1$.  Then the conclusions \textup{(1)} and \textup{(2)} of
Theorem~\textup{\ref{L0061}} hold for $Y$, with the notation of \S\textup{\ref{L0060}} formed over $K'$ (as
in the proof of Theorem~\textup{\ref{L0098}}) for $\zeta_Y$, $A$, $\iota_Y$ and the model $\mathfrak Y$, if and only if they
hold for $X$, with the notation formed for $\xi$, $A$, $\iota_X$ and the model $\mathfrak X$.
\end{corollary}

\begin{proof}
The map $\iota_X$ is a motivated embedding, $w$, $j$ and $\iota_Y$ being injective motivated morphisms; its image $M_X$ is the object of $\langle h^1(A)\rangle$ cut out of $\mathbf 1\oplus\End(h^1(A))$ by the motivated, hence
Hodge, orthogonal projector onto it ((Mot)(i)). The notation of \S\ref{L0060} and Theorem~\ref{L0044}(c) apply to $M_X$, with $\mathbf 1\oplus\End(h^1(A))$ in place of $\End(h^1(A))$: they use about $M$ only that it is an object of $\langle h^1(A)\rangle$ with a motivated isomorphism from $P$ (Lemma~\ref{L0032}).  By Lemma~\ref{L0120}(1) and Corollary~\ref{L0025},
$\iota_{X,\cris}=(1\oplus\iota_{Y,\cris})\circ w_\cris$ on $P_\cris(\mathfrak X)$ and $\iota_{X,\cris}\circ\mathrm{BO}_{\mathfrak X}=
\mathrm{BO}_{\mathcal A}\circ\iota_{X,\dR}$.  The morphism $w\colon h^2(X)(1)\to h^2(Y)(1)$ is an isomorphism of motives, with
inverse given by ${}^tZ$, so $G_{h^2(X)(1)}=w_\dR^{-1}G_{h^2(Y)(1)}w_\dR$; these are $G_X$ and $G_Y$, $h^2(\cdot)(1)$ being $\mathbf
1\oplus P$, and $w_\dR$ is $k_0$-linear, $Z$ being defined over $F'\subset k_0$.  As $\iota_X=(j\oplus\iota_Y)\circ w$, the groups
$H_X$, $H_Y$ (images of $H_A$), the frames of (A1) and the vectors $\mathbf c^\circ$ attached to marked classes correspond under
$w_\dR$.  Let $T$ be the connected Frobenius torus of $H^2_\cris(\mathfrak X_0/W')(1)[1/p]$ and $T'$ that of $\mathfrak Y_0$.  By
Lemma~\ref{L0120}(1), $w_\cris$ is a Frobenius-equivariant isomorphism, so $T'=w_\cris Tw_\cris^{-1}$ and $w_\cris$ carries
$H^2_\cris(\mathfrak X_0)(1)^T$ onto $H^2_\cris(\mathfrak Y_0)(1)^{T'}$.  The torus $T_X$ of $P_\cris(\mathfrak X)$ is the restriction
of $T$, which fixes $c_1(\xi'_0)$ (Lemma~\ref{L0058}(iii)), and likewise for $Y$.

\emph{Divisor form.}  For a family $\mathbf c$ of classes in $H^2_\cris(\mathfrak X_0)(1)\otimes\Cp$,
$\mathrm{BO}_{\mathfrak X}^{-1}(\mathbf c)=w_\dR^{-1}\mathrm{BO}_{\mathfrak Y}^{-1}(w_\cris\mathbf c)$, so $\mathbf c$ is a
$k_0$-marking of $h^2(X)(1)$ if and only if $w_\cris\mathbf c$ is one of $h^2(Y)(1)$, and their readings, coordinates in
$k_0$-bases related by the $k_0$-linear $w_\dR$, generate the same field over $k_0$.  By Lemma~\ref{L0120}(3), $w_\cris$
carries the $\Q$-span of the Chern classes of the line bundles on $\overline X_0$ onto that for $\overline Y_0$, and the readings of
a family are those of a basis of its $\Q$-span.  For the transcendence degree: by the argument of the paragraph
\emph{Independence of $\zeta$} of the proof of Theorem~\ref{L0098}, which uses Lemma~\ref{L0032}(2) and Step~4 of
the proof of Theorem~\ref{L0061}(1), that is (A3) for $A$, $\operatorname{Fix}_{G_X}(P^{T_X})$ is conjugate in
$G_X(\Cp)$ to the pointwise stabilizer in $G_X$ of $\mathrm{BO}_{\mathfrak X}^{-1}(H^2_\cris(\mathfrak X_0)(1)^T\otimes\Cp)$, and
likewise for $Y$.  Conjugation by $w_\dR$ carries the one stabilizer onto the other.  So $\dim G_X-\dim
\operatorname{Fix}_{G_X}(P^{T_X})=\dim G_Y-\dim\operatorname{Fix}_{G_Y}(P^{T_Y})$, and conclusion~(1) holds for $X$ if and only if it
holds for $Y$.

\emph{Full cycle form.}  $P_\cris(\mathfrak X)$ is $H^2_\cris(\mathfrak X_0)(1)[1/p]$ with the weight-$0$ line spanned by
$c_1(\xi'_0)$ removed, and the weights of $T_X$ are the images of the Frobenius eigenvalues in its character group (proof of
Theorem~\ref{L0044}(c)); $w_\cris$ is Frobenius-equivariant, so the nonzero weights of $T_X$ on $P_\cris(\mathfrak X)$, with
their multiplicities and the linear relations among them, are those of $T_Y$ on $P_\cris(\mathfrak Y)$, and the hypothesis of
(2) holds for $X$ if and only if it holds for $Y$.  By Lemma~\ref{L0120}(4), $\tilde w^{\otimes n}$ maps the classes of
algebraic cycles on $\overline X_0^{\,n}$ onto those on $\overline Y_0^{\,n}$; it maps classes of divisors to $\Q$-combinations of
classes of divisors (Lemma~\ref{L0120}(3)), graphs of powers of Frobenius, diagonals, points and fundamental classes to the
corresponding classes, and it commutes with exterior products, with pull-backs and push-forwards along projections and with
intersection products, being a tensor power of an isomorphism of graded algebras compatible with the traces.  This transports
(2)(a) in both directions, the combinations being $k_0$-linear and $\tilde w$ being $K'_0$-linear.  It is Frobenius-equivariant,
so it carries $T$-invariants to $T'$-invariants, which transports (2)(b).  For (2)(c) and (2)(d), $\tilde w^{\otimes n}$ is the
crystalline realization of the isomorphism of motives defined by $\widetilde Z^{(n)}$, compatible with $\mathrm{BO}$ by
Corollary~\ref{L0025}; as in the divisor form, markings, the statements $\mathrm{Gen}$, the fields of readings and the
$k_0$-rational tuples $\mathbf c^\circ$ correspond under $w_\dR$ and its tensor powers, with
$\operatorname{Stab}_{G_X}(\mathbf c^\circ_X)=w_\dR^{-1}\operatorname{Stab}_{G_Y}(\mathbf c^\circ_Y)w_\dR$, and $H_X=w_\dR^{-1}H_Yw_\dR$.
\end{proof}

\begin{remark}\label{L0122}
In Lemma~\ref{L0120}, the hypothesis that $\mathfrak X\times_{\cO_{K'}}\mathfrak Y$ be a scheme is used only through the
argument of the proof of (2), the compatibility of $\beta$ with the classes of closures of cycles: in (2) for the closures
$\Gamma_j$, in (3) for their transposes, and in (4) on $(\mathfrak X\times_{\cO_{K'}}\mathfrak Y)^n$ for the closures of the
components of $\widetilde Z^{(n)}$; it enters
Corollary~\ref{L0121}, statement (2) of Theorem~\ref{L0123}, Corollary~\ref{L0124}, statement (2) of Corollaries~\ref{L0132} and~\ref{L0142} and the conclusion for $X$ in Corollary~\ref{L0133} and in Corollary~\ref{L0144} only through
Lemma~\ref{L0120}(2)--(4).  For a smooth proper algebraic space $\mathcal Z$ over $\cO_{K'}$ whose fibres are schemes and a
closed integral subspace $\mathcal T\subset\mathcal Z$, flat over $\cO_{K'}$ of relative codimension $c$, the proof of
\cite[Lemma~8.1, p.~43]{CLL19} states that the isomorphism $H^{2c}_\cris(\mathcal Z_0/W')\otimes_{W'}K'\cong H^{2c}_\dR(\mathcal
Z_{K'}/K')$ identifies $\mathrm{cl}(\mathcal T_0)\otimes1$ with $\mathrm{cl}(\mathcal T_{K'})$, and derives it by passing to rigid
cohomology and to an \'etale hypercover of $\mathcal Z$ by smooth $\cO_{K'}$-schemes; the compatibility of the specialization maps
with \'etale pull-back, and the identification of the Berthelot--Ogus isomorphism with the rigid specialization map, which that
argument uses, are not written out there.  Granting that statement for the closed integral subspaces of the powers $(\mathfrak X\times_{\cO_{K'}}\mathfrak Y)^n$, $n\ge1$,
that are flat over $\cO_{K'}$, with $\mathrm{cl}(\mathcal T_0)$ the class of (G), the proofs of (2), (3) and (4), with the
comparison of de~Rham and \'etale cycle classes on the schemes $(X_{K'}\times Y_{K'})^n$ \cite[Cor.~11.3]{IIK21}, apply without
the hypothesis, and so do the proofs of Corollary~\ref{L0121}, of statement (2) of Theorem~\ref{L0123} and of statement (2) of Corollaries~\ref{L0132} and~\ref{L0142} for every
model $\mathfrak Y$ as there, and with them the conclusions for $X$ in Corollaries~\ref{L0124},
\ref{L0133} and~\ref{L0144}.
\end{remark}

For $d\ge1$ with $p\nmid d$ let $L_d$ be the quadratic lattice of signature $(2,19)$ and $\mathcal S(L_d)$ the integral canonical model
of the associated orthogonal Shimura variety over $\Z_{(p)}$, with its stratification by the height of the K3 crystal, as in
\cite[\S8]{BY23}.  For $1\le h\le10$ consider:

\smallskip
\noindent(HO$_h$) for every $d\ge1$ with $p\nmid d$, the prime-to-$p$ Hecke orbit of every $\Fpbar$-point of exact height $h$ of
$\mathcal S(L_d)$ is Zariski dense in the closed locus of height at least $h$ of the special fibre.

\smallskip
\noindent This is \cite[Conj.~8.2]{BY23} at height $h$.  For $h=1$ it holds: when $p\ge5$ by \cite[Thm.~1.4]{MST22}, and for every
odd $p$ by \cite[Cor.~6.4.1]{vH24}.  For $2\le h\le10$ and $p>2$ it is \cite[Thm.~8.3.2]{DvH} with its application to
orthogonal Shimura varieties in \cite[\S8.5]{DvH}.

\begin{theorem}\label{L0123}
In the setting of \S\textup{\ref{L0088}} ($p$ odd; $X$ a K3 surface over $k_0$ defined over $F$; $K=F_v$ of any
ramification index; a smooth proper scheme model $\mathfrak X$ over $\cO_K$), of any Picard number $\rho$, with
$\overline X_0$ of any height, and whether or not \textup{(Prim$_v$)} holds, assume \textup{(i)} that $N\otimes\Qp$ represents a
$p$-adic unit.  Then there are $Y$, $\zeta_Y$, $Z$ and $F'$ as in Lemma~\textup{\ref{L0119}}, a finite extension $F''\supset F'$ in $k_0$ with
completion $K''=F''_v$, and a smooth proper model $\mathfrak Y$ of $Y_{K''}$ over $\cO_{K''}$, an algebraic space whose fibres are
schemes, on which $\zeta_Y$ specializes to a big and nef class $\zeta_{Y,0}$, primitive in $\Pic(\mathfrak Y_0\otimes\Fpbar)$; so
$(\mathfrak Y,\zeta_Y)$ is an $\cO_{K''}$-point of $\mathsf M_{2d_Y}$, at whose closed point $\widetilde{\mathsf
M}_{2d_Y}\otimes W(\F_{q''})$ is formally smooth, $\F_{q''}$ the residue field of $K''$.  For any such choice, the conclusions of
Lemma~\textup{\ref{L0055}} \textup{(1)--(3)}, and the second identity of \textup{(4)}, hold for $(Y,\zeta_Y)$ with
$\mathfrak X'=\mathfrak Y$, for some $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\iota^{\mathrm{MP}}$ and $\tilde s$; for these, assume
\textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $Y$, with the notation of
  \S\textup{\ref{L0060}} formed for $\zeta_Y$, $A^{\mathrm{MP}}$, $\iota^{\mathrm{MP}}$ and the model
  $\mathfrak Y\otimes\cO_{F_{1,v}}$;
\item if $\mathfrak Y$ is a scheme, for instance if $\zeta_{Y,0}$ is ample, then the conclusions \textup{(1)} and \textup{(2)} of
  Theorem~\textup{\ref{L0061}} hold for $X$, with the notation formed for a polarization $\xi$ of $X$,
  $A^{\mathrm{MP}}$, the embedding $\iota_X$ of Corollary~\textup{\ref{L0121}} built from $\iota^{\mathrm{MP}}$, and the model
  $\mathfrak X\otimes\cO_{F_{1,v}}$; the readings are taken through $\mathrm{BO}_{\mathfrak X}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The surface $Y$.}  Lemma~\ref{L0119} gives $Y$, $\zeta_Y$, $Z$ and $F'$; put $K'=F'_v$, with residue field $\F_{q'}$.

\emph{Good reduction of $Y$.}  We check the hypotheses of \cite[Thm.~8.10]{BY23} for $Y_{K'}$ and $\zeta_Y$.  The residue field of
$K'$ is finite, hence perfect, and $p>2$; $\zeta_Y$ is the class of an ample line bundle over $K'$, of degree $2d_Y$ with
$p\nmid d_Y$.  Since $Z$ is defined over $F'$, $[Z]_*$ is a $\Gal(\overline K/K')$-equivariant isomorphism from $H^2(X_{\overline
K},\Q_\ell)$ onto $H^2(Y_{\overline K},\Q_\ell)$ for every $\ell$, $\ell=p$ included.  As $X_{K'}$ has the smooth proper scheme model
$\mathfrak X\otimes\cO_{K'}$, inertia acts trivially on $H^2(X_{\overline K},\Q_\ell)$ for $\ell\ne p$ (ST), and
$H^2(X_{\overline K},\Qp)$ is crystalline with $D_\cris$ isomorphic, by $\beta$, to $H^2_\cris(\mathfrak X_0/W(\F_{q'}))[1/p]$
with its Frobenius ((cris)).  So $H^2(Y_{\overline K},\Q_\ell)$ is unramified, $H^2(Y_{\overline K},\Qp)$ is crystalline, and its
$D_\cris$ is a K3 crystal whose Newton slopes are those of $\overline X_0$ \cite[II, \S7.2(a), p.~653]{Ill79}, that is, of height
$\infty$ if $\overline X_0$ is supersingular and of the height $h$ of $\overline X_0$ otherwise.  If $h=\infty$,
\cite[Thms.~8.9 and~8.10(c)]{BY23} give potential good reduction of $Y_{K'}$ with no further hypothesis.  If $h=1$,
\cite[Conj.~8.2]{BY23} at height $1$ holds, by \cite[Thm.~1.4]{MST22} for $p\ge5$ and by \cite[Cor.~6.4.1]{vH24} for every odd $p$,
and if $2\le h\le10$ it is (HO$_h$), which holds by \cite[Thm.~8.3.2, \S8.5]{DvH}; in both cases \cite[Thm.~8.10(c)]{BY23} gives potential good reduction.  So there are a finite
extension $K''$ of $K'$ and a smooth proper algebraic space $\mathfrak Y_1$ over $\cO_{K''}$ whose special fibre is a K3 surface
and whose generic fibre is $Y_{K''}$ (the definition after \cite[Thm.~8.10]{BY23}).  By Krasner's lemma \cite[Tag~09EJ]{Stacks} there is a finite extension
$F''\supset F'$ in $k_0$ whose closure in $\Cp$ is $K''$.

\emph{The integral point.}  Apply (LM) to $(Y_{K''},\zeta_Y)$ and the algebraic space $\mathfrak Y_1$, the models of \cite[\S4]{LM18} being algebraic spaces \cite[\S4.4, p.~18]{LM18}: after finitely many flops there is a smooth proper
model $\mathfrak Y$ over $\cO_{K''}$, an algebraic space whose fibres are schemes, on which $\zeta_Y$ specializes to a big and nef
class $\zeta_{Y,0}$.  It is primitive in $\Pic(\mathfrak Y_0\otimes\Fpbar)$: no prime $\ell\ne p$ divides it, by the case $r=\ell$
of step (ii) of the proof of Lemma~\ref{L0055}, which holds for an algebraic space at any ramification (as in the proof of
Lemma~\ref{L0093}(a)), $\zeta_Y$ being primitive in $\Pic(Y_{\overline K})$ (step (i) there); and if $\zeta_{Y,0}=p\eta$,
then $p^2\eta^2=\zeta_Y^2=2d_Y$, intersection numbers being constant in the flat proper family $\mathfrak Y$, so $p\mid d_Y$,
which is not the case.  So $(\mathfrak Y,\zeta_Y)$ is an $\cO_{K''}$-point of $\mathsf M_{2d_Y}$ ((MP)(a)).  Since
$\zeta_{Y,0}^2=2d_Y\not\equiv0\bmod p$, Lemma~\ref{L0090} on $\mathfrak Y_0\otimes\Fpbar$ gives
$c_{1,\dR}(\zeta_{Y,0})\notin F^2$, and $\widetilde{\mathsf M}_{2d_Y}\otimes W(\F_{q''})$ is formally smooth at the closed point
((MP$''$); $\widetilde{\mathsf M}_{2d_Y}\to\mathsf M_{2d_Y}$ is \'etale).

\emph{The Kuga--Satake data of $Y$.}  Steps (iii)--(vi) of the proof of Lemma~\ref{L0055}, started from the
$\cO_{K''}$-point $(\mathfrak Y,\zeta_Y)$ of $\mathsf M_{2d_Y}$ in place of step (ii), with $F_0=F''$, hold at any ramification
index, all their extensions being unramified at $v$ (as in the proof of Lemma~\ref{L0093}(a)); they give $F_1$,
$A^{\mathrm{MP}}$, $\mathcal A$, $\iota^{\mathrm{MP}}$ and $\tilde s\in\widetilde{\mathsf M}_{2d_Y}(\cO_{F_{1,v}})$ with items
(1)--(3) of the lemma, and step (vi), for the model $\mathfrak Y\otimes\cO_{F_{1,v}}$ with Lemma~\ref{L0048}, gives the
second identity of (4).

\emph{Proof of (1).}  The proof of Theorem~\ref{L0098}, from \emph{The proof of Theorem~\ref{L0061}, over
$K=F_{1,v}$} on, applies to $Y$, $\zeta=\zeta_Y$ and $\mathfrak X'=\mathfrak Y\otimes\cO_{F_{1,v}}$.  In change (i), Theorem~\ref{L0086}
applies at $\tilde s$, whose closed point is a point at which $\widetilde{\mathsf M}_{2d_Y}\otimes W$ is formally smooth, with the
motivated morphism $\iota^{\mathrm{MP}}$ of Lemma~\ref{L0055}(1); change (ii) concerns a second model and is not used; and the
inputs listed in change (iii) hold.  Theorem~\ref{L0098} assumes a scheme model of the surface, but its proof uses it only to
produce $\zeta$ and $\tilde s$ and in change (ii); the remaining steps use the model $\mathfrak X'$ only through (Sp),
Lemma~\ref{L0048} and its special fibre, as they do for the flopped model there.  This gives (1).

\emph{Proof of (2).}  Put $K_1=F_{1,v}$.  The fields $F\subset F'\subset F''\subset F_1$ are in $k_0$, so $Z$ is defined over $F_1$, and
$\mathfrak X\otimes\cO_{K_1}$, $\mathfrak Y\otimes\cO_{K_1}$ are smooth proper models of $X_{K_1}$, $Y_{K_1}$.  If $\mathfrak Y$ is a
scheme, so is $(\mathfrak X\otimes\cO_{K_1})\times_{\cO_{K_1}}(\mathfrak Y\otimes\cO_{K_1})$; if $\zeta_{Y,0}$ is ample, $\mathfrak Y$
is a projective scheme (Lemma~\ref{L0075}).  Corollary~\ref{L0121} over $K'=K_1$, with $A=A^{\mathrm{MP}}$,
$\iota_Y=\iota^{\mathrm{MP}}$ and the model $\mathfrak Y\otimes\cO_{K_1}$, and (1), give the conclusions for $X$.  By
Lemma~\ref{L0052}, $\mathrm{BO}_{\mathfrak X\otimes\cO_{K_1}}=\mathrm{BO}_{\mathfrak X}\otimes K_1$, and the readings, being
coordinates in $k_0$-bases, do not change.
\end{proof}

\begin{corollary}\label{L0124}
In the setting of \S\textup{\ref{L0088}}, hypothesis \textup{(i)} of Theorem~\textup{\ref{L0123}} holds if
$\rho\ge3$; if $\rho=2$, unless $N\otimes\Qp\cong\langle pw_1,pw_2\rangle$ with $w_1,w_2\in\Zp^\times$ and $\langle w_1,w_2\rangle$
anisotropic; and if $\rho=1$, $N=\Z h_0$ with $h_0^2=2d$, if and only if $v_p(d)$ is even.  So, in each of these cases,
Theorem~\textup{\ref{L0123}} applies, whether or not \textup{(Prim$_v$)} holds.
\end{corollary}

\begin{proof}
By (Lat), $N$ is a primitive nondegenerate sublattice of $H^2(X_\C,\Z)$, which is even unimodular of signature $(3,19)$ \cite[Ch.~1, \S3.3 and Prop.~3.5]{Huy16}; apply
Lemma~\ref{L0118}(ii).
\end{proof}

\subsection{Supersingular reduction}
\label{L0125}

This subsection proves potential good reduction for a K3 surface over a $p$-adic field whose $\ell$-adic cohomology
is potentially unramified, whose $p$-adic cohomology has supersingular Dieudonn\'e module, and which carries a primitive
quasi-polarization of degree $2d$ with $p^2\nmid d$ (Theorem~\ref{L0129}).  It then proves the conclusions of
Theorem~\ref{L0061} for a K3 surface $X$ as in \S\ref{L0088} with supersingular reduction when
hypothesis~(i) of Theorem~\ref{L0123} fails (Corollary~\ref{L0132}).  Throughout, $p$ is odd, $\breve W=
W(\Fpbar)$ and $\breve K_0=\breve W[1/p]$.

\emph{Lattices.}  Let $\Lambda_{\mathrm{K3}}$ be the even unimodular lattice of signature $(3,19)$, $\lambda\in\Lambda_{\mathrm{K3}}$
primitive with $\lambda^2=2d$, and $L_d=\lambda^\perp$, of signature $(2,19)$ (Madapusi Pera's sign convention is the
opposite one; nothing below depends on the overall sign).  Let $\widetilde\Lambda=\Lambda_{\mathrm{K3}}\oplus\Z\delta$ with
$\delta^2=-2$, and put
\[
  z=p\lambda-\delta,\qquad \widetilde L=z^\perp\subset\widetilde\Lambda,\qquad \mathbf w=\lambda-pd\,\delta\in\widetilde L,\qquad
  m=1-p^2d .
\]
Then $z^2=2(p^2d-1)$ and $m$ are $p$-adic units, $\mathbf w\cdot z=2pd-2pd=0$, $\mathbf w^2=2d\,m$, so
$v_p(\mathbf w^2)=v_p(d)$, and
\[
  \lambda=(\mathbf w-pd\,z)/m,\qquad \delta=(p\mathbf w-z)/m ,
\]
since $\mathbf w-pdz=\lambda-pd\delta-p^2d\lambda+pd\delta=m\lambda$ and $p\mathbf w-z=p\lambda-p^2d\delta-p\lambda+\delta=m\delta$.
$\widetilde L$ has rank $22$ and signature $(2,20)$; as $z^2$ is a $p$-adic unit, $\widetilde\Lambda\otimes\Zp=(\widetilde L\otimes\Zp)
\perp\Zp z$, so $\widetilde L$ is self-dual at $p$, and $\widetilde\Lambda\otimes\Z_q$ is the saturation of $(\widetilde L\oplus\Z z)\otimes\Z_q$
at every prime $q$.  For $x\in\widetilde L$ with $x\cdot\mathbf w=0$ the two identities give $x\cdot\lambda=x\cdot\delta=0$, so
$\mathbf w^\perp\cap\widetilde L=L_d$, a direct summand of $\widetilde L$.

\smallskip
\noindent(SV) \emph{Orthogonal Shimura varieties.}  We use the numbering of arXiv:1301.6326v3 of \cite{MP15}.  For a lattice
$L$ of signature $(2,n)$ maximal at $p$, the orthogonal Shimura variety of $L$, at the level of the discriminant kernel, has an
integral canonical model over $\Z_{(p)}$: with full prime-to-$p$ level it is a locally healthy regular pro-scheme $\mathcal
S_p(L)$ such that for every locally healthy regular scheme $S$ over $\Z_{(p)}$ every map $S\otimes\Q\to\mathrm{Sh}_p(L)$ extends
uniquely to a map $S\to\mathcal S_p(L)$ \cite[Thm.~3.6 and its explanation, pp.~13--14]{MP15}; a regular flat
$\Z_{(p)}$-scheme of dimension at most $1$ is healthy \cite[Rem.~2.6, p.~10]{MP15}.  $L_d$ is maximal at $p$ when $p^2\nmid d$
\cite[(4.1), p.~15]{MP15}; $\widetilde L$ is self-dual at $p$, and $\mathcal S(\widetilde L)$ is smooth over $\Z_{(p)}$.  Over
$\mathcal S(L)$ there are $\ell$-adic sheaves $L_\ell$, a vector bundle $L_\dR$ with integrable connection and an isotropic line
$F^1L_\dR$, an $F$-crystal $L_\cris$, and, over a finite \'etale cover attached to the spinor cover of the group, the
Kuga--Satake abelian scheme $\mathcal A^{\mathrm{KS}}$, with $L_\dR\subset\End(H^1_\dR(\mathcal A^{\mathrm{KS}}))$ and
$L_\cris\subset\End(H^1_\cris(\mathcal A^{\mathrm{KS}}))$; an endomorphism of a fibre of $\mathcal A^{\mathrm{KS}}$ over a perfect
field of characteristic $p$ is \emph{special} if its crystalline realization lies in $L_\cris$, and then its $\ell$-adic
realizations lie in $L_\ell$; and lifting a map $T\to\mathcal S(L)$ over a first-order nilpotent thickening $T\hookrightarrow T'$
is equivalent to lifting the isotropic line $F^1L_{\dR,T}$ over $T'$ \cite[\S3.7, pp.~14--15]{MP15}.  The embedding of $L_d\oplus
\Z\mathbf w$ in $\widetilde L$, onto a sublattice of which $L_d$ is a direct summand, gives a map $\mathcal S(L_d)\to\mathcal
S(\widetilde L)$, a special endomorphism $\mathbf w$ of the pull-back of the Kuga--Satake abelian scheme of $\widetilde L$, with
$\mathbf w\circ\mathbf w=\mathbf w^2$, and isometries $L_{d,*}\cong\mathbf w^\perp\subset\widetilde L_*|_{\mathcal S(L_d)}$ for
$*=\ell,\dR,\cris$, compatible with the special endomorphisms over every $\mathcal S(L_d)$-scheme \cite[(3.8), Prop.~3.9,
p.~15]{MP15}.  The map $\mathrm{ks}\colon\widetilde{\mathsf M}_{2d}\to\mathcal S(L_d)$ of (MP)(a) is \'etale \cite[Thm.~4.8,
p.~18]{MP15}, is constructed at full prime-to-$p$ level from the extension property \cite[p.~18]{MP15}, and on generic fibres
it is an open immersion at neat level \cite[Cor.~4.15, p.~21]{MP15}.  Its construction starts from a marking $\Lambda_{\mathrm{K3}}\cong
H^2_B$ carrying $\lambda$ to the Chern class of the quasi-polarization \cite[(4.1), Prop.~4.2, pp.~15--16]{MP15}, and
\cite[Prop.~4.6(3), (4), p.~17]{MP15}: at a point over a field $F$ of characteristic $0$ embeddable in $\C$, $\alpha$ is an
isometry of motives, and for a discrete valuation on $F$ its realizations correspond under the de~Rham comparison.

\smallskip
\noindent(KM) \emph{Breuil--Kisin modules.}  Let $L/\breve K_0$ be finite, with ring of integers $\cO_L$, uniformizer $\pi_L$,
$\mathfrak S=\breve W[[u]]$ with Frobenius $\varphi$ extending that of $\breve W$ by $u\mapsto u^p$, and $E\in\mathfrak S$ the
Eisenstein polynomial of $\pi_L$.  To a $\Gal(\overline L/L)$-stable $\Zp$-lattice $T$ in a crystalline representation Kisin
attaches a finite free $\mathfrak S$-module $\mathfrak M(T)$ with a Frobenius of finite $E$-height; $\mathfrak M$ is a fully faithful $\otimes$-functor (not an exact one), and $\mathfrak M(T)$ is characterized, among finite free
Breuil--Kisin modules, by a $\varphi$-equivariant identification $\mathfrak M(T)\otimes_{\mathfrak S}W(C^\flat)\cong T\otimes_{\Zp}W(C^\flat)$
compatible with the Galois group of $L(\pi_L^{1/p^\infty})$, where $C$ is the completion of $\overline L$ \cite[Thm.~4.4 and its proof,
p.~33]{BMS18}, after Kisin \cite[(1.1.2)]{Kis17}.  In particular $\mathfrak M(T^\vee)=\mathfrak M(T)^\vee$, and a finite free
$\varphi$-stable $\mathfrak S$-lattice of finite $E$-height in the \'etale $\varphi$-module of $T$ is $\mathfrak M(T)$, both having the
characterizing identification.  We put
\[
  M_\cris(T)=\varphi^*\mathfrak M(T)\otimes_{\mathfrak S}\breve W,
\]
that is, the base change of $\mathfrak M(T)$ itself along the map $\mathfrak S\to\breve W$ that sends $u$ to $0$ and is the Frobenius on $\breve W$
\cite[Introduction, p.~4]{BMS18}, a $\breve W$-lattice in $D_\cris(T[1/p])$, applied in this one form to every lattice $T$, lines
included.  For a smooth proper formal scheme $\mathfrak Z$ over $\cO_L$ with $H^i_\cris$ and $H^{i+1}_\cris$ of its special fibre
torsion-free, $M_\cris(H^i_{\mathrm{\acute et}}(\mathfrak Z_{\overline L},\Zp))=H^i_\cris(\mathfrak Z_0/\breve W)$ inside the
common base extension to $\breve K_0$ \cite[Thm.~14.6(iii), pp.~121--122]{BMS18}, see \cite[Thm.~A.2]{BY23}, and the same holds
for a smooth proper algebraic space over $\cO_L$ with scheme fibres \cite[Rmk.~A.7]{BY23}.

\smallskip
\noindent(Sg) \emph{Special endomorphisms; supersingular points; isogenies.}  Let $L$ be an even lattice of signature $(2,n)$
self-dual at $p$, $k$ algebraically closed of characteristic $p$, and $s$ a $k$-point of the supersingular locus of $\mathcal
S(L)$.  Write $\operatorname{LEnd}(\mathcal A_s)$ for the lattice of special endomorphisms, with $f\mapsto f\circ f$.
\begin{enumerate}[label=(\alph*)]
\item $\operatorname{LEnd}(\mathcal A_s)\otimes\R$ is negative definite, and $\operatorname{LEnd}(\mathcal A_s)\otimes\Z_\ell\to
  L_{\ell,s}$, $\operatorname{LEnd}(\mathcal A_s)\otimes\Zp\to L_{\cris,s}^{F=1}$ are isomorphisms \cite[Prop.~3.2.3, p.~17]{Yan23}.
\item Any two $k$-points of the supersingular locus of $\mathcal S_p(L)$ are joined by a CSpin-isogeny, an isogeny of the
  Kuga--Satake abelian varieties of lifts to the spinor cover respecting the $\Z/2$-grading and the action of the Clifford
  algebra and carrying the projectors $\pi_\ell$, $\pi_\cris$ onto $L$ to each other \cite[Prop.~3.2.4, p.~17]{Yan23},
  \cite[Def.~3.3]{Yan22}.
\item If a CSpin-isogeny $\psi$ between such points induces an isomorphism of the lattices $L_\cris$ under its rational
  crystalline realization, then $p^h\psi$ is a prime-to-$p$ isogeny for some $h$ \cite[Lemma~3.2.6, p.~18]{Yan23}.
\item The projector $\pi$ onto $L$ is integral at $p$ when $L\otimes\Z_{(p)}$ is self-dual \cite[\S3.1.1]{Yan23}; at a lift over
  $\cO_L$ of any point of $\mathcal S(L)$ over $\Fpbar$, $L$ finite over
  $\breve K_0$, the crystalline comparison carries $\pi_p$ to $\pi_\cris\otimes1$ \cite[Prop.~4.7(2), p.~24]{MP16}, see
  \cite[\S3.1]{Yan22}; and the GSpin group of $L\otimes\Z_{(p)}$ is the stabilizer of $\pi$ in the group of graded automorphisms of
  the Clifford algebra $C(L\otimes\Z_{(p)})$ commuting with its right action on itself, over every $\Z_{(p)}$-algebra
  \cite[\S\S1.2--1.3, Lemma~1.4(3), pp.~4--5]{MP16}.
\item By the argument of the second paragraph of the proof of \cite[Thm.~8.6]{BY23}, written there for superspecial points of $\mathcal S(L_d)$: every isometry of the rational lattices of special
  endomorphisms of two supersingular points respecting the orientations is induced by conjugation by a CSpin-isogeny, the
  CSpin-isogenies from a point to itself forming $\operatorname{CSpin}$ of its rational lattice, which surjects to
  $\operatorname{SO}$.
\item Let $x$, $x'$ be $\Fpbar$-points of the hyperspecial model of the spinor Shimura variety of $L$, with Kisin's crystalline tensors
  $s_{\alpha,0}$.  If there is a prime-to-$p$ quasi-isogeny $\mathcal A_x\to\mathcal A_{x'}$ respecting the weak polarizations,
  compatible with the prime-to-$p$ level structures, and carrying the $s_{\alpha,0,x}$ to the $s_{\alpha,0,x'}$, then $x=x'$
  \cite[last paragraph of the proof of Prop.~(1.4.15), with Cor.~(1.3.11)]{Kis17}; there the $s_\alpha$ are a collection of tensors whose
  scheme-theoretic stabilizer is the group over $\Z_{(p)}$ \cite[(1.3.6)]{Kis17}, and the argument uses no other property of them, and Zarhin's trick is applied to the weak polarizations, the modified triple being a functor
  of the original one, so that equal images in the Siegel space of the original triples give equal images of the modified ones.
\item The prime-to-$p$ Hecke action of a central element of $\operatorname{CSpin}(\mathbb A^p_f)$ is trivial on the
  $\operatorname{SO}$-level model, the action on it of $\operatorname{CSpin}(\mathbb A_f^p)$ being through
  $\operatorname{SO}(\mathbb A_f^p)$ \cite[\S3.2.3]{Yan22}.
\end{enumerate}

\smallskip
\noindent(SK) \emph{Supersingular K3 surfaces.}  A K3 crystal over $\Fpbar$ is a free $\breve W$-module $H$ of finite rank with a
Frobenius-linear $\Phi$ and a perfect symmetric form such that $p^2H\subset\Phi(H)$, $\Phi\otimes\Fpbar$ has rank one and
$\langle\Phi x,\Phi y\rangle=p^2\sigma\langle x,y\rangle$ \cite[Def.~3.1, p.~22]{Ogu79}; it is supersingular if it is isoclinic, and
its Tate module is $T(H)=\{x:\Phi x=px\}$.  For $p\ge5$, every supersingular K3 crystal of rank $22$ whose Tate module carries a
$\Z$-structure $N$ that is a supersingular K3 lattice is the crystal of a supersingular K3 surface $X_0$ over $\Fpbar$ with an
isometry $\eta\colon N\to\operatorname{NS}(X_0)$ and an isomorphism of K3 crystals $\theta\colon H\cong H^2_\cris(X_0/\breve W)$
with $\theta|_{N\otimes\Zp}=c_1\circ\eta$ \cite[Thm.~III, Prop.~1.16]{Ogu83}, see \cite[Thms.~5.4, 5.5 and p.~37]{Lie16}; for
$p=3$ this is \cite[Cor.~5.1.8 and the paragraph before it, p.~93]{BL18}.  For a supersingular K3 surface $Y$ over $\Fpbar$, $p$ odd, $\rho(Y)=22$, $c_1$ identifies
$\operatorname{NS}(Y)\otimes\Z_\ell$ with $H^2(Y,\Z_\ell(1))$ for $\ell\ne p$ and $\operatorname{NS}(Y)\otimes\Zp$ with the Tate
module of $H^2_\cris(Y/\breve W)$ \cite[Cor.~1.6, p.~9]{Ogu79}; and for $h\in\operatorname{NS}(Y)$ with $h^2>0$ there is $g$, a product of reflections in classes
$e$ with $e^2=-2$, with $g(\pm h)$ big and nef \cite[Prop.~7.8, Lemma~7.9, pp.~76--77]{Ogu79}, see \cite[p.~38]{Lie16}.

\begin{lemma}\label{L0126}
Let $L/\breve K_0$ be finite.
\begin{enumerate}[label=(\arabic*)]
\item For $\tilde y\in\mathcal S(\widetilde L)(\cO_L)$ with closed point $t$, $\widetilde L_{\cris,t}=M_\cris(\widetilde L_{p,\bar y})$
  under the crystalline comparison for the Kuga--Satake abelian scheme.
\item Let $p^2\nmid d$.  For $y\in\mathcal S(L_d)(\cO_L)$ with closed point $x$, $L_{d,\cris,x}=M_\cris(L_{d,p,\bar y})$, and the
  reduction $\mathbf w_x$ of $\mathbf w$ is not divisible by $p$ in $\widetilde L_{\cris,t}$, $t$ the image of $x$.
\item For $y\in\widetilde{\mathsf M}_{2d}(\cO_L)$ with closed point $y_0=(X_0,\xi_0)$, $H^2_\cris(X_0/\breve W)=
  M_\cris(H^2(X_{\bar y},\Zp))$ and $P^2_\cris(X_0/\breve W)=M_\cris(P^2(X_{\bar y},\Zp))$.
\item Let $p^2\nmid d$ and $y$ as in \textup{(3)}.  Then $\beta_y=D_\cris(\alpha_{p,\bar y})$ restricts to an isometry of
  $F$-crystals $L_{d,\cris,\mathrm{ks}(y_0)}(-1)\cong P^2_\cris(X_0/\breve W)$, and extends to an isometry
  \[
    \widetilde L_{\cris,t'}(-1)\oplus\breve Wz\;\cong\;H^2_\cris(X_0/\breve W)\oplus\breve W\delta,\qquad
    \mathbf w\mapsto c_1(\xi_0)-pd\,\delta,\quad z\mapsto p\,c_1(\xi_0)-\delta,
  \]
  where $t'$ is the image of $\mathrm{ks}(y_0)$ in $\mathcal S(\widetilde L)$ and $\delta$ spans a line with $\delta^2=-2$ and
  Frobenius $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Saturation.}  If $T'\subset T$ is a saturated Galois-stable sublattice, then $\mathfrak M(T')=\mathfrak M(T)\cap M(T')$ in the
\'etale $\varphi$-module $M(T)$: the intersection $N$ is a saturated $\mathfrak S$-submodule of a free module over the regular local
ring $\mathfrak S$ of dimension $2$, so it is reflexive, hence free, of rank $\operatorname{rk}T'$; it is $\varphi$-stable; $\varphi$
being flat, $\varphi^*N=\varphi^*\mathfrak M(T)\cap\varphi^*M(T')$, so $E^hN\subset(1\otimes\varphi)(\varphi^*N)$ for the height $h$ of
$\mathfrak M(T)$; and $N=\mathfrak M(T')$ by uniqueness (KM).

\emph{The direct-summand criterion.}  Let $T$ carry a perfect symmetric pairing and $c\in T$ be a Galois-invariant line generator,
with image $\mathfrak c\in\mathfrak M(T)$ and $c_0$ its image in $M_\cris(T)$.  If $c_0\notin pM_\cris(T)$, then $\mathfrak c\notin
(p,u)\mathfrak M(T)$, so $\mathfrak S\mathfrak c$ is a direct summand and $\langle\mathfrak c,\cdot\rangle\colon\mathfrak M(T)\to
\mathfrak M(\Zp c)^\vee$ is surjective ($\mathfrak M$ commutes with duals); by saturation its kernel is $\mathfrak M(c^\perp)$, and the
split sequence stays exact after any base change, so $M_\cris(c^\perp)=c_0^\perp\subset M_\cris(T)$.  This is used twice, in (2) and
(3).

(1) After a finite extension, $\tilde y$ lifts to the spinor cover; let $H_p=H^1(\mathcal A_{\bar y},\Zp)$ for the Kuga--Satake
abelian scheme $\mathcal A$ over $\cO_L$.  By (KM), $H^1_\cris(\mathcal A_t/\breve W)=M_\cris(H_p)$, hence $\End H^1_\cris=
M_\cris(\End H_p)$.  The projector $\pi_p$ onto $\widetilde L_p$ is integral ((Sg)(d)), so $M_\cris(\pi_p)$ is an integral
idempotent with image $M_\cris(\widetilde L_p)$; $\pi_{\cris,t}$ is an integral idempotent with image $\widetilde L_{\cris,t}$; and
$D_\cris(\pi_p)=\pi_{\cris,t}\otimes\Q$ ((Sg)(d)).  Two integral endomorphisms that agree rationally are equal.

(2) By (SV), $L_{d,p}=\mathbf w^\perp\subset\widetilde L_p$ and $L_{d,\cris,x}=\mathbf w_x^\perp\subset\widetilde L_{\cris,t}$.  If
$\mathbf w_x\in p\widetilde L_{\cris,t}$, then $\mathbf w^2=\mathbf w_x^2\in p^2\breve W$, against $v_p(\mathbf w^2)=v_p(d)\le1$.  The
vector $\mathbf w$ is primitive in $\widetilde\Lambda$, hence in $\widetilde L$, and its crystalline image is $\mathbf w_x$, by
functoriality of the comparison.  The criterion for $c=\mathbf w$ in $T=\widetilde L_p$ gives $M_\cris(L_{d,p})=\mathbf w_x^\perp=
L_{d,\cris,x}$.

(3) A K3 surface has torsion-free crystalline cohomology with $H^3=0$, so (KM) applies to the family of $y$ (a smooth proper
algebraic space with scheme fibres): $H^2_\cris(X_0/\breve W)=M_\cris(H^2(X_{\bar y},\Zp))$.  The line $\Zp\,c_1(\xi)\cong\Zp(-1)$ has
$M_\cris(\Zp(-1))=\breve W\,c_{1,\cris}(\xi_0)$: by functoriality from $\mathbf P^1$, where (KM) gives $M_\cris(H^2(\mathbf P^1,\Zp))=
\breve W\,c_{1,\cris}(\cO(1))$, and compatibility of the comparison with Chern classes ((cris)(b), (Sp)).  As $\xi_0$ is primitive,
$c_{1,\dR}(\xi_0)\ne0$ \cite[Thm.~2.8(3), p.~10]{MP15}, so $c_{1,\cris}(\xi_0)\notin pH^2_\cris$, and the criterion gives
$M_\cris(P^2)=c_{1,\cris}(\xi_0)^\perp=P^2_\cris(X_0/\breve W)$.

(4) $\alpha_p\colon L_{d,p}(-1)\cong P^2(X_{\bar y},\Zp)$ is a Galois-equivariant isometry of lattices ((MP)(b)), so $D_\cris(\alpha_p)$
carries $M_\cris(L_{d,p}(-1))=L_{d,\cris}(-1)$ onto $M_\cris(P^2)=P^2_\cris$, by (2) and (3), Frobenius-equivariantly and
isometrically.  On the generic fibre, $\alpha_B$ is the restriction of a marking $\Lambda_{\mathrm{K3}}\cong H^2_B$ with $\lambda\mapsto
c_1(\xi)$ (SV), which extends to $\widetilde\Lambda\cong H^2_B\oplus\Z\delta$ and carries $\widetilde L=z^\perp$ to $z^\perp$; so
$\alpha_p\oplus(\mathbf w\mapsto c_1(\xi)-pd\delta)$ carries $\widetilde L_p(-1)$ onto $z^\perp\subset H^2(X_{\bar y},\Zp)\oplus
\Zp(-1)\delta$, and adding $\Zp z$ on both sides gives an inclusion of unimodular lattices, $z^2$ being a unit, hence an equality.
Apply $M_\cris$, with (1) and (3).
\end{proof}

\begin{lemma}\label{L0127}
Let $p^2\nmid d$, $y_0=(X_0,\xi_0)\in\widetilde{\mathsf M}_{2d}(\Fpbar)$ with $X_0$ supersingular, and $x'=\mathrm{ks}(y_0)$.
\begin{enumerate}[label=(\arabic*)]
\item For lifts $y\in\widetilde{\mathsf M}_{2d}(\cO_L)$ of $y_0$, $L$ finite over $W(\F_q)[1/p]$ for a finite field $\F_q$ over which
  $y_0$ is defined, the map $\beta_y$ of Lemma~\textup{\ref{L0126}(4)}, base-changed to $\breve K_0$, does not depend on $y$; we
  write $\beta$.
\item There is an isometry of lattices $\epsilon\colon\xi_0^\perp\cap\operatorname{NS}(X_0)\cong\operatorname{LEnd}(\mathcal A_{x'})$
  such that, for every line bundle class $M\perp\xi_0$, the crystalline realization of $\epsilon(M)$ is $\beta^{-1}(c_{1,\cris}M)$ and its
  $\ell$-adic realization is $\alpha_\ell^{-1}(c_{1,\ell}M)$, $\ell\ne p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \cite[Prop.~4.6(3), (4), p.~17]{MP15} (SV), $\alpha_p$ and $\alpha_\dR$ correspond under the de~Rham comparison at $y$, and
the crystalline comparisons of the family of $y$ and of $\mathcal A_y$ are compatible with Berthelot--Ogus ((cris)(c), (Sp)); so
$\beta_y^{-1}\otimes L=\mathrm{BO}_{\mathcal A_y}\circ\alpha_{\dR,y}^{-1}\circ\mathrm{BO}_{\mathfrak X_y}^{-1}=:\Psi(y)$.  If
$\widetilde{\mathsf M}_{2d}\otimes W(\F_q)$ is formally smooth at $y_0$, Theorem~\ref{L0086} gives $\Psi(y)=
\alpha_{\cris,y_0}^{-1}\otimes L$ for every $y$.  Otherwise $y_0$ is superspecial, and the paragraphs \emph{The families},
\emph{Analytic frames} and \emph{Horizontality} of the proof of Proposition~\ref{L0104}, which do not use its hypothesis on
$X'$, $A'$, $F'$, $\iota'$, give a matrix $\Psi$ of functions on $Z=(\Spf R)^{\mathrm{rig}}$ with $d\Psi=0$ and value $\Psi(y)$ at every
point $y$ of $Z$; by Lemma~\ref{L0101}, whose hypothesis holds by Lemma~\ref{L0100}, its entries are constants in
$W(\F_q)[1/p]$.  In both cases $\Psi(y)$ is the scalar extension of one $W(\F_q)[1/p]$-linear map, and extension of scalars is
injective on $\Hom$.

(2) \emph{If $\widetilde{\mathsf M}_{2d}\otimes W$ is formally smooth at $y_0$}, (MP)(d) gives $\epsilon$, its crystalline realization
being through $\alpha_{\cris,y_0}=\beta$ (Theorem~\ref{L0086} and (1)); the identification of \cite[Thm.~4.17(4)]{MP15} uses
about $(X_0,\xi_0)$ only the point of $\widetilde{\mathsf M}_{2d}$, which parametrizes quasi-polarized surfaces, and for these
\cite[Rem.~4.19]{MP15} is the form recalled in (MP)(d).

\emph{If $y_0$ is superspecial}, let $M\perp\xi_0$ with $c_{1,\dR}(M)\notin F^2$.  Lemma~\ref{L0102} gives a lift $y_M$ and a line
bundle $\mathcal M$ lifting $M$, and the paragraph \emph{Generators} of the proof of Theorem~\ref{L0105}, up to its use of
Proposition~\ref{L0104}, gives $f_0\in\End^0(\mathcal A_{x'})$, the reduction of the endomorphism $f$ of $\mathcal A_{y_M}$ with
$f_B=\alpha_B^{-1}(c_{1,B}\mathcal M)$, with $(f_0)_\cris=\Psi(y_M)(c_{1,\cris}M)=\beta^{-1}(c_{1,\cris}M)$ by (1), and
$(f_0)_\ell=\alpha_\ell^{-1}(c_{1,\ell}M)$.  These realizations lie in $L_{d,\cris,x'}$ (Lemma~\ref{L0126}(4)) and in
$L_{d,\ell,x'}$, direct summands of $\End H^1_\cris$ and $\End H^1_\ell$; an element of $\End^0$ whose realizations are integral at
every prime is an endomorphism, and it is special.  Put $\epsilon(M)=f_0$; it is additive where defined, realizations being
additive and injective on $\End$.  By Lemma~\ref{L0103}, these $M$ generate $\xi_0^\perp\cap\operatorname{NS}(X_0)$, so
$\epsilon$ extends to a homomorphism on it with the stated realizations, an isometry because $\beta$ and $\alpha_\ell$ are.

\emph{Surjectivity, in both cases.}  $\rho(X_0)=22$ (SK), so $\xi_0^\perp\cap\operatorname{NS}(X_0)$ has rank $21=\operatorname{rk}
\operatorname{LEnd}(\mathcal A_{x'})$ ((Sg)(a) on $\mathcal S(\widetilde L)$ at the image of $x'$, cut by $\mathbf w^\perp$), so $\epsilon$
has finite cokernel.  At $\ell\ne p$, $(\xi_0^\perp\cap\operatorname{NS})\otimes\Z_\ell=P^2_\ell(1)\cong L_{d,\ell}=\operatorname{LEnd}\otimes
\Z_\ell$ (SK), (Sg)(a); at $p$, $(\xi_0^\perp\cap\operatorname{NS})\otimes\Zp=(P^2_\cris(1))^{F=1}\cong_\beta L_{d,\cris}^{F=1}=
\operatorname{LEnd}\otimes\Zp$.  So the cokernel vanishes at every prime.
\end{proof}

\begin{lemma}\label{L0128}
Let $t\in\mathcal S(\widetilde L)(\Fpbar)$, $\widetilde R$ the complete local ring of $\mathcal S(\widetilde L)\otimes\breve W$ at $t$, a power
series ring in $20$ variables over $\breve W$, and $\mathbf w_t\in\operatorname{LEnd}(\mathcal A_t)$ with $\mathbf w_t\notin
p\operatorname{LEnd}(\mathcal A_t)$.  Then the locus $Z_{\mathbf w}\subset\Spf\widetilde R$ over which $\mathbf w_t$ deforms as an endomorphism
is $V(f_{\mathbf w})$ for one element $f_{\mathbf w}$, and $\widetilde R/(f_{\mathbf w})$ is an integral domain of dimension $20$.
\end{lemma}

\begin{proof}
Let $\omega_0$ generate $F^1\widetilde L_{\dR,t}$, an isotropic line (SV), $\omega_0^\vee\in\widetilde L_{\dR,t}$ isotropic with
$\langle\omega_0,\omega_0^\vee\rangle=1$, $V_0=\langle\omega_0,\omega_0^\vee\rangle^\perp$, of dimension $20$ and nondegenerate, and
$\bar{\mathbf w}$ the crystalline realization of $\mathbf w_t$ in $\widetilde L_{\dR,t}$.

\emph{Step 1.}  For a small extension $B'\to B$ of artinian local $\breve W$-algebras (kernel $\mathfrak a$ with $\mathfrak m_{B'}
\mathfrak a=0$, trivial divided powers), lifts of a $B$-point of $\Spf\widetilde R$ to $B'$ correspond to isotropic lines in
$\widetilde L_\cris(B')$ lifting $F^1$ (SV), and an endomorphism lifts if and only if its crystalline realization preserves the lifted
Hodge filtration of $H^1$ (Grothendieck--Messing \cite[Ch.~V, Thm.~1.6, p.~151]{Mes72} for the $p$-divisible group, with the Serre--Tate theorem for the abelian scheme \cite[Thm.~1.2.1]{Kat81}).  The lifted filtration is the kernel of a generator
$\omega'$ of the lifted line \cite[(4.9), Prop.~4.10, Thm.~4.12]{MP16}, see \cite[Prop.~7.1]{BY23} at a point; in the Clifford
algebra $\tilde g\omega'+\omega'\tilde g=2\langle\tilde g,\omega'\rangle$, so a special $g$, with horizontal extension $\tilde g$,
lifts if and only if $\langle\tilde g,\omega'\rangle=0$.

\emph{Step 2.}  Let $I$ be the ideal of $Z_{\mathbf w}$ and apply Step~1 to $\widetilde R/\mathfrak m I\to\widetilde R/I$.  The obstruction
is an element of $I/\mathfrak m I$, the pairing taking values in $\mathfrak a\otimes\widetilde L_\dR/F^0$, of rank one.  A linear form
$l$ on $I/\mathfrak m I$ killing it lets $\mathbf w$ deform over $\widetilde R/(\ker l+\mathfrak m I)$, so $I\subset\ker l+\mathfrak m I$
and $l=0$.  So $\dim I/\mathfrak m I\le1$ and $I=(f_{\mathbf w})$ by Nakayama.

\emph{Step 3.}  $B=\Fpbar[V_0^*]/\mathfrak m^3$ is a nilpotent divided-power thickening of $\Fpbar$ ($\gamma_2(x)=x^2/2$, $\gamma_n=0$
for $n\ge3$, $p$ odd), so $\widetilde L_\cris(B)=\widetilde L_{\dR,t}\otimes B$, and by Step~1 applied twice $\widetilde R/(p,\mathfrak
m^3)\cong B$, with universal line generated by $\omega(v)=\omega_0+v-(v^2/2)\omega_0^\vee$, $v\in V_0\otimes\mathfrak m_B$, isotropic
modulo $\mathfrak m^3$.  Write $\bar{\mathbf w}=c\,\omega_0+\bar{\mathbf w}_V+c'\omega_0^\vee$; $\mathbf w_t$ being an endomorphism at
$t$, $c'=\langle\bar{\mathbf w},\omega_0\rangle=0$, and the image of $f_{\mathbf w}$ is, up to a unit, $\langle\bar{\mathbf w},
\omega(v)\rangle=\langle\bar{\mathbf w}_V,v\rangle-(c/2)v^2$.

\emph{Step 4.}  $\bar{\mathbf w}\ne0$: otherwise $\mathbf w_t/p$ has integral crystalline and $\ell$-adic realizations, so it is an
endomorphism, against $\mathbf w_t\notin p\operatorname{LEnd}$.  If $\bar{\mathbf w}_V\ne0$, $f_{\mathbf w}$ has a nonzero linear term
modulo $p$, and $\widetilde R/(f_{\mathbf w})$ is regular.  If $\bar{\mathbf w}_V=0$, then $c\ne0$ and $f_{\mathbf w}\equiv-(c/2)v^2$
modulo $(p,\mathfrak m^3)$, a nondegenerate quadratic form of rank $20$; a power series whose initial form is a quadratic form of
rank at least $3$ is irreducible, a product of two non-units having as initial form a product of two forms of positive degree.

\emph{Step 5.}  In both cases $f_{\mathbf w}\bmod p$ is a nonzero irreducible element of the factorial ring $\widetilde R/p$; if
$f_{\mathbf w}=ab$ with $a$, $b$ non-units, then $\bar a\bar b=\bar f_{\mathbf w}$ makes $\bar a$ or $\bar b$ a unit, hence $a$ or $b$.  So
$f_{\mathbf w}$ is irreducible in the factorial $\widetilde R$, and $\widetilde R/(f_{\mathbf w})$ is a domain of dimension $20$.
\end{proof}

\begin{theorem}\label{L0129}
Let $p$ be odd, $k$ a field algebraic over $\F_p$, $F$ a finite extension of $W(k)[1/p]$, of any ramification index, and $X_F$ a K3
surface over $F$ with a primitive quasi-polarization $\xi$ of degree $2d$, where $p^2\nmid d$.  Assume that the action of
$\Gal(\overline F/F)$ on $H^2(X_{\overline F},\Q_\ell)$ is potentially unramified for some prime $\ell\ne p$.
\begin{enumerate}[label=(\alph*)]
\item $H^2(X_{\overline F},\Q_\ell)$ is potentially unramified for every $\ell\ne p$, $H^2(X_{\overline F},\Qp)$ is potentially
  crystalline, and after a finite extension of $F$ the Kuga--Satake point of $(X_F,\xi)$ extends to an $\cO_F$-point $\tau$ of
  $\mathcal S(L_d)$.
\item Assume moreover that the isocrystal $D_\cris(H^2(X_{\overline F},\Qp))$ (formed after a finite extension of $F$) is isoclinic.
  Then there are a finite extension $F'$ of $F$ and a smooth proper algebraic space $\mathfrak X'$ over $\cO_{F'}$ with generic
  fibre $X_{F'}$, whose special fibre is a supersingular K3 surface, on which $\xi$ extends to a primitive quasi-polarization;
  so $(\mathfrak X',\xi)$ is an $\cO_{F'}$-point of $\mathsf M_{2d}$.
\end{enumerate}
\end{theorem}

For $p\nmid d$, the conclusions of (a) are among those of \cite[Thm.~8.10(a), (b)]{BY23}, and (b) is \cite[Thm.~8.10(c)]{BY23} for
an isoclinic $D_\cris$, for $k$ algebraic over $\F_p$; their proof of (c) goes through their Theorems~8.6 and~8.9, which are not used
below.  For an ample line bundle $\cL$ on $X_F$ with $p>\cL^2+4$, potential good reduction under the unramifiedness of
$H^2(X_{\overline F},\Q_\ell)$ is due to Matsumoto \cite[Thm.~1.1, pp.~1--2]{Mat15}, and, after a finite extension over which $X_F$ has
a Kulikov model, Chiarellotto, Lazda and Liedtke give the corresponding criterion with $H^2(X_{\overline F},\Qp)$ crystalline
\cite[Thm.~1.1, pp.~2--3]{CLL19}, whose Kulikov-model hypothesis is known in mixed characteristic when $X_F$ carries an ample line
bundle of self-intersection less than $p-4$ \cite[p.~3]{CLL19}.  In the situation of Corollary~\ref{L0132} below every line
bundle on the surfaces concerned has self-intersection divisible by $p$, so Matsumoto's criterion does not apply there, and neither
does that source of the hypothesis of \cite{CLL19}.

\begin{proof}
\emph{Step 0: the integral point; proof of (a).}  We follow the proof of \cite[Thm.~8.10(a), (b)]{BY23}, which uses about the integral
model only its extension property for traits; for $p^2\nmid d$ that property is (SV), $\Spec\cO_{\breve F}$ being healthy.  After a
finite extension, equip $(X_F,\xi)$ with a level structure and an orientation, so that it is an $F$-point of $\widetilde{\mathsf
M}_{2d}$, and lift its image under $\mathrm{ks}$ to the spinor cover.  By the unramifiedness of $H^2(X_{\overline F},\Q_\ell)$ and
Deligne's argument, as in \cite[proof of Thm.~8.10]{BY23}, the Kuga--Satake abelian variety has potentially good reduction; this is
the only use of that hypothesis.  Then every $L_{d,\ell}$, $\ell\ne p$, is unramified ((ST)), so is $H^2(X_{\overline F},\Q_\ell)=
P^2_\ell\oplus\Q_\ell(-1)$, the Kuga--Satake point is a point of $\mathrm{Sh}_p(L_d)$ over the completion $\breve F$ of the maximal
unramified extension, and it extends to $\tau\in\mathcal S_p(L_d)(\cO_{\breve F})$ (SV), descending to finite level over $\cO_F$ after a
finite extension.  $P^2_p\cong L_{d,p}(-1)$ is a direct summand of $\End$ of the Tate module of an abelian variety with good
reduction, twisted, hence crystalline ((ST)); so is $H^2(X_{\overline F},\Qp)$.

Fix such a $\tau$ with its full prime-to-$p$ level structure $\eta_\tau$.  Let $x=\tau\otimes\Fpbar$, $\tilde\tau$ the image of $\tau$
in $\mathcal S_p(\widetilde L)(\cO_{\breve F})$, $t=\tilde\tau\otimes\Fpbar$, and $\mathbf w_\tau$, $\mathbf w_t$ the special
endomorphisms of (SV), $\mathbf w_t$ the reduction of $\mathbf w_\tau$.  From now on assume that $D_\cris$ is isoclinic.

\emph{Step 1: $t$ is supersingular.}  By Lemma~\ref{L0126}(1), $\widetilde L_{\cris,t}[1/p]=D_\cris(\widetilde L_p[1/p])=
D_\cris(P^2_p(1))\oplus\breve K_0\mathbf w$, isoclinic of slope $0$.  So $\mathcal A_t$ is supersingular, a cocharacter of the spinor
group being central exactly when its image in $\operatorname{SO}$ is trivial.  Put $\widetilde P=\operatorname{LEnd}(\mathcal A_t)$; by
(Sg)(a) it is negative definite of rank $22$, with $\widetilde P\otimes\Z_\ell=\widetilde L_{\ell,t}$ and $\widetilde P\otimes\Zp=
\widetilde L_{\cris,t}^{F=1}$.  By Lemma~\ref{L0126}(2), $\mathbf w_t\notin p\widetilde L_{\cris,t}$.

\emph{Step 2: the K3 crystal and the K3 lattice at $t$.}  Let $\widetilde H_t=\widetilde L_{\cris,t}(-1)\oplus\breve Wz$, with
$z^2=2(p^2d-1)$ and Frobenius $p$ on $z$, a unimodular $F$-crystal, and put
\[
  \delta_t=(p\mathbf w_t-z)/m,\qquad\nu=(\mathbf w_t-pd\,z)/m .
\]
By the identities of the paragraph \emph{Lattices}, which use only $\mathbf w^2$ and $z^2$, $\delta_t^2=-2$, $\nu^2=2d$, $\delta_t\cdot\nu=0$,
$z=p\nu-\delta_t$ and $\mathbf w_t=\nu-pd\,\delta_t$; both are fixed by $\Phi/p$.  Put $H_t=\delta_t^\perp$, so $\widetilde H_t=H_t\oplus
\breve W\delta_t$.  $H_t$ is a K3 crystal (SK): it is unimodular and $\Phi$-stable with $\langle\Phi x,\Phi y\rangle=p^2\sigma\langle x,y\rangle$;
$\widetilde L_{\cris,t}$ has Hodge type $(1,20,1)$ for the weights $(-1,0,1)$, $F^1$ being a line, so $\widetilde L_{\cris,t}(-1)$ has elementary
divisors $(1,p^{(20)},p^2)$, $\widetilde H_t$ adds one divisor $p$, and removing $\breve W\delta_t$ (divisor $p$) leaves $(1,p^{(20)},p^2)$ on
$H_t$; so $p^2H_t\subset\Phi(H_t)$ and $\Phi\otimes\Fpbar$ has rank one.  It is supersingular by Step~1.

Let $\widetilde N_t\subset(\widetilde P\oplus\Z z)\otimes\Q$ be the lattice with $\widetilde N_t\otimes\Zp=\widetilde P\otimes\Zp\oplus\Zp z$ and
$\widetilde N_t\otimes\widehat\Z^p=(\tilde\eta_t\oplus\mathrm{id}_z)(\widetilde\Lambda\otimes\widehat\Z^p)$, where $\tilde\eta_t\colon\widetilde L\otimes
\mathbb A_f^p\cong\widetilde P\otimes\mathbb A_f^p$ is the level structure of $t$, extending $\eta_\tau$ and sending $\mathbf w$ to $\mathbf w_t$;
it agrees with the completions of $\widetilde P\oplus\Z z$ outside the primes dividing $z^2$, which are prime to $p$.  Then $\delta_t,\nu
\in\widetilde N_t$ (at $p$ by the formulas, away from $p$ as the images of $\delta$, $\lambda$).  Put $N_t=\delta_t^\perp\cap\widetilde N_t$.
\begin{enumerate}[label=(\roman*)]
\item $N_t\otimes\widehat\Z^p=\eta^\Lambda_t(\Lambda_{\mathrm{K3}}\otimes\widehat\Z^p)$ for an isometry $\eta^\Lambda_t$ with
  $\eta^\Lambda_t(\lambda)=\nu$; so $N_t$ is even and unimodular away from $p$.
\item $N_t\otimes\Zp=\delta_t^\perp\cap(\widetilde L_{\cris,t}^{F=1}\oplus\Zp z)=T(H_t)$.
\item $\widetilde P$ is negative definite and $z^2>0$, so $N_t$ has signature $(1,21)$.
\item $\nu$ is primitive in $N_t$: away from $p$ it is the image of $\lambda$, and at $p$, $\nu\equiv\mathbf w_t/m$ modulo $p\widetilde
  N_t$ with $\mathbf w_t\notin p\widetilde P\otimes\Zp$ (Step~1).  This is where $p^2\nmid d$ enters the construction.
\item $\nu^\perp\cap N_t=\langle\nu,\delta_t\rangle^\perp\cap\widetilde N_t=\langle\mathbf w_t,z\rangle^\perp\cap\widetilde N_t=\mathbf w_t^\perp
  \cap\widetilde P=:P$, the change of basis $(\nu,\delta_t)\leftrightarrow(\mathbf w_t,z)$ having determinant a $p$-adic unit; by (SV),
  $P=\operatorname{LEnd}(\mathcal A_x)$ for $L_d$.
\end{enumerate}
So $N_t$ is even, of signature $(1,21)$, unimodular away from $p$, $p$-elementary with $N_t\otimes\Zp=T(H_t)$: a supersingular K3
lattice, the $\Z$-structure of the Tate module of the supersingular K3 crystal $H_t$.

\emph{Step 3: the K3 surface.}  By (SK) there are a supersingular K3 surface $X_0$ over $\Fpbar$, an isometry $\eta\colon N_t\to
\operatorname{NS}(X_0)$ and an isomorphism of K3 crystals $\theta\colon H_t\cong H^2_\cris(X_0/\breve W)$ with $\theta=c_1\circ\eta$ on
$N_t\otimes\Zp$; $\eta$ is an isomorphism, at $p$ because $\theta$ identifies the Tate modules and $\operatorname{NS}(X_0)\otimes\Zp$ is the
Tate module (SK), and away from $p$ because $N_t$ is unimodular there.  Since $\eta(\nu)^2=2d>0$, there is $g$ as in (SK) with
$g(\eta(\nu))$ big and nef; $g$ is a product of reflections and $\pm1$, acting integrally on $\operatorname{NS}(X_0)$ and, through
$c_1$, on $H^2_\cris(X_0/\breve W)$, commuting with Frobenius, as $\Phi(c_1e)=p\,c_1e$.  Replace $(\eta,\theta)$ by $(g\eta,g\theta)$.  Then
$\xi_0=\eta(\nu)$ is a primitive quasi-polarization of degree $2d$.  The map $\eta'=c_1\circ\eta\circ\eta^\Lambda_t\colon\Lambda_{\mathrm{K3}}
\otimes\widehat\Z^p\cong H^2(X_0,\widehat\Z^p(1))$ sends $\lambda$ to $c_1(\xi_0)$; with the orientation it induces, $y_0=(X_0,\xi_0,\eta')$ is
an $\Fpbar$-point of $\widetilde{\mathsf M}_{2d}$ with full prime-to-$p$ level structure.  Put $x'=\mathrm{ks}(y_0)$, with level structure
$\eta_{x'}=\alpha^{-1}\circ\eta'|_{L_d}$ (SV), $t'$ its image in $\mathcal S_p(\widetilde L)$, with special endomorphism $\mathbf w_{t'}$ and
$\tilde\eta_{t'}=\eta_{x'}\oplus(\mathbf w\mapsto\mathbf w_{t'})$.

\emph{Step 4: the lattice data of $t$ and $t'$ agree.}  Let $\widetilde P'=\operatorname{LEnd}(\mathcal A_{t'})$ and $P'=\mathbf w_{t'}^\perp\cap
\widetilde P'=\operatorname{LEnd}(\mathcal A_{x'})$, and put
\[
  \iota=\epsilon\circ\eta|_P\colon P\cong\xi_0^\perp\cap\operatorname{NS}(X_0)\cong P'\quad\text{(Lemma~\ref{L0127})},\qquad
  \tilde\iota=\iota\oplus(\mathbf w_t\mapsto\mathbf w_{t'})\colon\widetilde P\otimes\Q\cong\widetilde P'\otimes\Q .
\]
Away from $p$: $\iota\circ\eta_x=\alpha^{-1}\circ c_1\circ\eta\circ\eta^\Lambda_t|_{L_d}=\eta_{x'}$ by Lemma~\ref{L0127}(2), so
$\tilde\iota\circ\tilde\eta_t=\tilde\eta_{t'}$, and $\tilde\iota$ carries $\widetilde P\otimes\widehat\Z^p$ onto $\widetilde P'\otimes\widehat\Z^p$ and
respects the orientations, the level structures being oriented.  At $p$: let $y\in\widetilde{\mathsf M}_{2d}(\cO_L)$ lift $y_0$, over a finite
extension $L$ of $W(\F_q)[1/p]$, $\F_q$ a field of definition of $y_0$ (\cite[Thm.~2.8(1), (2), p.~10]{MP15}: the deformation ring is
flat over $W$).  By Lemma~\ref{L0126}(4) and Lemma~\ref{L0127}(1), $\beta$ extends to an isometry $B\colon\widetilde L_{\cris,t'}(-1)
\oplus\breve Wz\cong H^2_\cris(X_0/\breve W)\oplus\breve W\delta$ with $B(\mathbf w_{t'})=c_1(\xi_0)-pd\delta$ and $B(z)=p\,c_1(\xi_0)-\delta$.  The
map $\theta\oplus(\delta_t\mapsto\delta)\colon\widetilde H_t\cong H^2_\cris(X_0/\breve W)\oplus\breve W\delta$ sends $\nu\mapsto c_1(\xi_0)$, hence
$\mathbf w_t=\nu-pd\delta_t\mapsto c_1(\xi_0)-pd\delta$ and $z\mapsto p\,c_1(\xi_0)-\delta$.  So
\[
  J=B^{-1}\circ(\theta\oplus(\delta_t\mapsto\delta))\colon\widetilde L_{\cris,t}(-1)\oplus\breve Wz\cong\widetilde L_{\cris,t'}(-1)\oplus\breve Wz
\]
is an integral isometry of $F$-crystals with $J(z)=z$ and $J(\mathbf w_t)=\mathbf w_{t'}$, so it restricts to $\widetilde L_{\cris,t}\cong
\widetilde L_{\cris,t'}$; on $P\otimes\Zp$ it is $\beta^{-1}\circ c_1\circ\eta=\iota\otimes\Zp$ (Lemma~\ref{L0127}(2)).  So $J=\tilde\iota\otimes
\breve W$ on Tate modules, and $\tilde\iota\colon\widetilde P\cong\widetilde P'$ is an isometry of lattices, compatible with the level structures and
orientations, sending $\mathbf w_t$ to $\mathbf w_{t'}$, whose $\breve K_0$-linear extension carries $\widetilde L_{\cris,t}$ onto $\widetilde
L_{\cris,t'}$.  No sign is chosen: the glue at $p$ is forced by the unimodular $H^2_\cris(X_0/\breve W)\oplus\breve W\delta$ into which both $B$
and $\theta\oplus\mathrm{id}$ map.

\emph{Step 5: $t'=t$.}  Both are supersingular points of $\mathcal S_p(\widetilde L)$ over $\Fpbar$, the crystal of $t'$ being isomorphic to that of $t$;
lift them to points $\tilde t$, $\tilde t'$ of the spinor model.  By (Sg)(b) and (e) there is a CSpin-isogeny $\psi$ inducing $\tilde\iota$ by
conjugation.  Its rational crystalline realization induces the $\breve K_0$-linear extension of $\tilde\iota\otimes\Qp$ on $\widetilde
L_\cris[1/p]$, the Tate modules spanning, which is integral by Step~4; by (Sg)(c), $\psi_1=p^h\psi$ is a prime-to-$p$ isogeny for some $h$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Level structures.}  Let $g^p\in\operatorname{CSpin}(\widetilde L)(\mathbb A_f^p)$ compare the spinor level structures through
  $\psi_1$; its image in $\operatorname{SO}(\mathbb A_f^p)$ is $\tilde\eta_{t'}^{-1}\circ\tilde\iota\circ\tilde\eta_t=1$ (Step~4), so $g^p$ is central, and
  $\psi_1$ is compatible with the level structures of $\tilde t\cdot g^p$ and $\tilde t'$.
\item \emph{Weak polarizations.}  For the weak polarizations $\mu$, $\mu'$, the element $\mu^{-1}\psi_1^*\mu'\in\End^0(\mathcal A_{\tilde t})$ has
  as $\ell$-adic realization the similitude scalar of $g^p$; an element of $\End^0$ that is a scalar in $\End(V_\ell)$ lies in $\Q$, it is
  positive, both being polarizations, and a $p$-adic unit, both being prime to $p$ and $\psi_1$ an isomorphism on $p$-divisible groups.  So
  $\psi_1$ respects the weak polarizations.
\item \emph{Tensors.}  $\psi_1$ preserves the grading, the Clifford action and $\pi_\cris$.  Taking Kisin's tensors $s_\alpha$ to contain these three
  ((Sg)(f) allows any defining collection), and writing $\psi_{1,\cris}$ through trivializations $H\otimes\breve W\cong H^1_\cris$ at $\tilde t$
  and $\tilde t'$ carrying the $s_\alpha$ to the $s_{\alpha,0}$ \cite[(1.4.1), with Prop.~(1.3.7)(2)]{Kis17}, as in the proof of \cite[Prop.~(1.4.15)]{Kis17}, the three tensors among the $s_{\alpha,0}$ being the grading, the Clifford action and $\pi_\cris$ \cite[Prop.~(1.3.7)(1)]{Kis17}, \cite[Prop.~4.7(2), (3), p.~24]{MP16}, the resulting automorphism of $H\otimes\breve W$
  stabilizes the three tensors, so lies in $\operatorname{GSpin}(\widetilde L)(\breve W)$ ((Sg)(d)) and fixes every $s_\alpha$: $\psi_1$ carries
  $s_{\alpha,0,\tilde t}$ to $s_{\alpha,0,\tilde t'}$.
\end{enumerate}
By (Sg)(f), applied to $(\tilde t\cdot g^p,\tilde t')$ and $\psi_1$, $\tilde t'=\tilde t\cdot g^p$; the Hecke action keeps the $s_{\alpha,0}$ and changes the
level structure by $g^p$.  As $g^p$ is central, (Sg)(g) gives $t'=t$ in $\mathcal S_p(\widetilde L)(\Fpbar)$, and $\mathbf w_{t'}=\mathbf w_t$ under it,
$\psi_1$ conjugating one into the other.

\emph{Step 6: the point lies on the K3 branch.}  Let $\widetilde R$ be the complete local ring of $\mathcal S(\widetilde L)\otimes\breve W$ at $t=t'$ and
$A$ that of $\mathcal S(L_d)\otimes\breve W$ at $x'$.  As $\mathrm{ks}$ is \'etale, $A$ is the complete local ring of $\widetilde{\mathsf
M}_{2d}\otimes\breve W$ at $y_0$, flat over $\breve W$ of dimension $20$ \cite[Thm.~2.8(1), (2), p.~10]{MP15}.  The map $\widetilde R\to A$ is
surjective: by (SV) for both models, the tangent spaces are the isotropic lifts of $F^1$ in $L_{d,\dR}\otimes\Fpbar[\varepsilon]$ and in $\widetilde
L_\dR\otimes\Fpbar[\varepsilon]$, and the map is the inclusion; a local map of complete local noetherian rings with the same residue field,
injective on tangent spaces, is surjective.  Write $A=\widetilde R/J$.  Since $\mathbf w$ deforms over $\mathcal S(L_d)$ (SV), $(f_{\mathbf w_t})
\subset J$; by Lemma~\ref{L0128} ($\mathbf w_t\notin p\operatorname{LEnd}$, Step~1), $\widetilde R/(f_{\mathbf w_t})$ is a domain of dimension
$20=\dim A$, and a proper quotient of a noetherian local domain has smaller dimension, so $J=(f_{\mathbf w_t})$.  The point $\tilde\tau\in
\Spf\widetilde R(\cO_{\breve F})$ lies in $V(f_{\mathbf w_t})$, as $\mathbf w_\tau$ deforms $\mathbf w_t$ along it; so it factors through $A$: there
is $\tau'\in\widetilde{\mathsf M}_{2d}(\cO_{\breve F})$ lifting $y_0$ with image $\tilde\tau$ in $\mathcal S(\widetilde L)$ and the same special
endomorphism $\mathbf w$.

\emph{Step 7: conclusion.}  At full prime-to-$p$ level, $\mathrm{Sh}_p(L_d)\to\mathrm{Sh}_p(\widetilde L)$ is injective on points: if $\gamma\in
\operatorname{SO}(\widetilde L)(\Q)\cap\widetilde K_p$ relates two points with the same $\mathbf w$, then $\gamma$ fixes $\mathbf w$, so it lies in
$\operatorname{SO}(L_d)(\Q)$, and $\widetilde K_p\cap\operatorname{SO}(L_d\otimes\Qp)$ is the discriminant kernel, the glue $\widetilde L_p\supset
L_{d,p}\oplus\Zp\mathbf w$ being the full graph of the isomorphism of the discriminant groups.  So $\mathrm{ks}(\tau')_{\breve F}=\tau_{\breve F}$,
hence $\mathrm{ks}(\tau')=\tau$ by separatedness, and $x'=x$.  So $\tau\otimes\Fpbar$ lies in the image of $\mathrm{ks}$, and the last part of the
proof of \cite[Thm.~8.10(c)]{BY23} applies: $\mathrm{ks}$ being \'etale, after a finite extension $F'/F$ there is $s'\in\widetilde{\mathsf
M}_{2d}(\cO_{F'})$ with $\mathrm{ks}(s')=\tau$, and, $\mathrm{ks}$ being an open immersion on generic fibres at neat level
\cite[Cor.~4.15, p.~21]{MP15}, the generic fibre of $s'$ is the point of $(X_F,\xi)$ after a further finite extension.  The family over $s'$ is
$\mathfrak X'$, on which $\xi$ extends as a primitive quasi-polarization by the definition of $\mathsf M_{2d}$ ((MP)(a)), and its special fibre
is supersingular by Step~1, its crystal being $H_t$.
\end{proof}

\begin{lemma}\label{L0130}
Let $p$ be odd, $H$ an even unimodular lattice of signature $(3,19)$, $N\subset H$ a nondegenerate sublattice of rank $1$ or $2$, and
$V=N\otimes\Qp$, and suppose that $V$ represents no $p$-adic unit: $N=\Z h$ with $h^2=2d$ and $v_p(d)$ odd, or $V\cong\langle pw_1,pw_2\rangle$
with $w_1,w_2\in\Zp^\times$ and $\langle w_1,w_2\rangle$ anisotropic.  Then there is an even unimodular lattice $H'\subset H\otimes\Q$, isometric
to $H$, with $H'\otimes\Z_q=H\otimes\Z_q$ for every prime $q\ne p$, such that $N'=H'\cap(N\otimes\Q)$ satisfies: every $x\in N'\smallsetminus pN'$
has $v_p(x^2)=1$.  In particular every primitive vector of $N'$ of norm $2d'>0$ has $v_p(d')=1$.
\end{lemma}

\begin{proof}
\emph{The lattice $M_V$.}  In rank $1$ write $v_p(d)=2a+1$ and put $b_1=h/p^a$, of norm $pw_1$ with $w_1\in\Zp^\times$, and $M_V=\Zp b_1$.  In
rank $2$ choose an orthogonal basis $b_1,b_2$ of $V$ with $b_i^2=pw_i$ and put $M_V=\Zp b_1\oplus\Zp b_2$; by Lemma~\ref{L0118}, proof of
(b), $(rb_1+sb_2)^2=p(w_1r^2+w_2s^2)$ has valuation $1+2\min(v_p(r),v_p(s))$, so $M_V=\{x\in V:x^2\in\Zp\}$.  In both cases every $x\in M_V
\smallsetminus pM_V$ has $v_p(x^2)=1$.

\emph{A copy in $H\otimes\Zp$.}  By Lemma~\ref{L0118}, proof of (a), $H\otimes\Zp$ and the orthogonal sum $\Lambda_0$ of $11$ hyperbolic
planes $\langle e_i,f_i\rangle$ over $\Zp$ are unimodular of rank $22$ and discriminant $-1$, hence isometric; fix an isometry.  The vectors
$x_i=e_i+(pw_i/2)f_i$ ($i=1,2$, or $i=1$ in rank $1$) are orthogonal of norms $pw_i$ and span a direct summand $S$ of $\Lambda_0$, their
$e$-coordinates being part of a basis.  So $b_i\mapsto x_i$ is an isometry $V\cong S\otimes\Qp$; by Witt's cancellation theorem
\cite[Thm.~2.1]{CMM11}, applied to the vectors of an orthogonal basis of $V$ in turn, the orthogonal complements of $V$ in $H\otimes\Qp$ and of $S\otimes\Qp$ in $\Lambda_0\otimes\Qp$ are
isometric, and together these give an isometry $g$ of $H\otimes\Qp$ onto $\Lambda_0\otimes\Qp$ extending it.  Put $M_p=g^{-1}(\Lambda_0)$, a
unimodular lattice in $H\otimes\Qp$; $M_p\cap V=g^{-1}(\Lambda_0\cap S\otimes\Qp)=g^{-1}(S)=M_V$, $S$ being a direct summand.

\emph{The global lattice.}  As in the proof of Lemma~\ref{L0118}(i), $H'=(H\otimes\Z[1/p])\cap M_p$ is a lattice with $H'\otimes\Z_q=
H\otimes\Z_q$ for $q\ne p$ and $H'\otimes\Zp=M_p$, even, unimodular and of signature $(3,19)$, hence isometric to $H$; and $N'\otimes\Zp=M_p\cap
V=M_V$, $N'$ being a direct summand of $H'$.  If $x\in N'$ and $x/p\in M_V$, then $x/p\in N'\otimes\Z_q$ for every prime $q$, so $x\in pN'$; hence
$x\in N'\smallsetminus pN'$ gives $x\notin pM_V$ and $v_p(x^2)=1$.  A primitive vector is not in $pN'$, and $p$ is odd.
\end{proof}

\begin{lemma}\label{L0131}
Let $p$ be odd and $d\ge1$.  Then $L_d\otimes\Zp\cong\mathbf H^{10}\perp\langle-2d\rangle$, $\mathbf H$ the hyperbolic plane over $\Zp$; so
$L_d\otimes\Qp$ has Witt index $10$, and $\operatorname{SO}(L_d\otimes\Qp)$ is split.  If $v_p(d)=1$, then $L=L_d\otimes\Zp$ has $[L^\vee:L]=p$
and $pL^\vee\subset L$, and $L/pL^\vee$, with the form induced from $L$, is a nondegenerate split quadratic space of dimension $20$ over $\F_p$.
\end{lemma}

\begin{proof}
As $\lambda$ is primitive in the unimodular $\Lambda_{\mathrm{K3}}\otimes\Zp$, there is $y$ with $\lambda\cdot y=1$.  The lattice $U=\Zp\lambda+\Zp y$
has Gram determinant $D=2dy^2-1$; if $p\mid d$, $D$ is a unit, so $U$ is unimodular and $\Lambda_{\mathrm{K3}}\otimes\Zp=U\perp U^\perp$ with $U^\perp$ unimodular of
rank $20$ and discriminant $-1/D$.  The vector $u=\lambda-2d\,y\in U$ is orthogonal to $\lambda$, with $u^2=-2d(1-2dy^2)$, and $\lambda^\perp\cap U=
\Zp u$; so $L_d\otimes\Zp=U^\perp\perp\langle-2d(1-2dy^2)\rangle$.  If $p\mid d$, the units $1-2dy^2$ and $-1/D=1/(1-2dy^2)$ are $\equiv1\bmod p$,
hence squares (Hensel), so $\langle-2d(1-2dy^2)\rangle\cong\langle-2d\rangle$, and $U^\perp\cong\mathbf H^{10}$ by Lemma~\ref{L0118}, proof of (a),
both being unimodular of rank $20$ and discriminant a square.  If $p\nmid d$, $L_d\otimes\Zp$ and $\mathbf H^{10}\perp\langle-2d\rangle$ are unimodular of
rank $21$ and discriminant $-2d$ times a square, hence isometric by the same fact.  A $21$-dimensional quadratic space with Witt index $10$ has
split special orthogonal group.  If $v_p(d)=1$, write $L=\mathbf H^{10}\perp\Zp g$ with $g^2=-2d$: then $L^\vee=\mathbf H^{10}\perp\Zp g/(2d)$, so
$[L^\vee:L]=p^{v_p(2d)}=p$, $pL^\vee=p\mathbf H^{10}\perp\Zp(p/2d)g\subset L$, $p/2d$ being a unit, and $L/pL^\vee=\mathbf H^{10}/p\mathbf H^{10}$, a
split nondegenerate quadratic space of dimension $20$ over $\F_p$.
\end{proof}

\begin{corollary}\label{L0132}
In the setting of \S\textup{\ref{L0088}} ($p$ odd; $X$ a K3 surface over $k_0$ defined over $F$; $K=F_v$ of any ramification index;
a smooth proper scheme model $\mathfrak X$ over $\cO_K$), suppose that $\overline X_0$ is supersingular and that $N\otimes\Qp$ represents no $p$-adic
unit.  Then there are a K3 surface $Y$ over $k_0$, a primitive ample class $\zeta_Y\in\operatorname{NS}(Y)$ with $\zeta_Y^2=2d_Y$ and $v_p(d_Y)=1$,
an isogeny $Z$ from $X$ to $Y$, with $Y$, $Z$ and a line bundle of class $\zeta_Y$ defined over a number field $F'\supset F$ in $k_0$, a finite
extension $F''\supset F'$ in $k_0$ with completion $K''=F''_v$, and a smooth proper model $\mathfrak Y$ of $Y_{K''}$ over $\cO_{K''}$, an algebraic
space whose fibres are schemes, on which $\zeta_Y$ extends to a primitive quasi-polarization; so $(\mathfrak Y,\zeta_Y)$ is an $\cO_{K''}$-point
of $\mathsf M_{2d_Y}$.  For any such choice, the conclusions of Lemma~\textup{\ref{L0055}} \textup{(1)--(3)}, and the second identity of
\textup{(4)}, hold for $(Y,\zeta_Y)$ with $\mathfrak X'=\mathfrak Y$, for some $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\iota^{\mathrm{MP}}$ and
$\tilde s$; for these, assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $Y$, with the notation of
  \S\textup{\ref{L0060}} formed for $\zeta_Y$, $A^{\mathrm{MP}}$, $\iota^{\mathrm{MP}}$ and the model $\mathfrak Y\otimes\cO_{F_{1,v}}$;
\item if $\mathfrak Y$ is a scheme, then the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $X$, with
  the notation formed for a polarization $\xi$ of $X$, $A^{\mathrm{MP}}$, the embedding $\iota_X$ of Corollary~\textup{\ref{L0121}} built from
  $\iota^{\mathrm{MP}}$, and the model $\mathfrak X\otimes\cO_{F_{1,v}}$; the readings are taken through $\mathrm{BO}_{\mathfrak X}$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{The surface $Y$.}  By (Lat), $N$ is a primitive nondegenerate sublattice of $H=H^2(X_\C,\Z)$, even unimodular of signature $(3,19)$
\cite[Ch.~1, \S3.3 and Prop.~3.5]{Huy16}.  By Lemma~\ref{L0118}(ii), $N$ has rank $1$ with $v_p(d)$ odd or rank $2$ with $N\otimes\Qp\cong\langle pw_1,
pw_2\rangle$ anisotropic, so Lemma~\ref{L0130} gives $H'$ and $N'$.  The paragraphs \emph{The surface over $\C$}, \emph{The isogeny} and
\emph{Descent to $k_0$} of the proof of Lemma~\ref{L0119} use about $H'$ only that it is an even unimodular lattice in $H\otimes\Q$
isometric to $H$; applied to this $H'$ they give a K3 surface $Y$ over $k_0$ with $\operatorname{NS}(Y)\cong N'$ as lattices and an isogeny $Z$
from $X$ to $Y$ over $k_0$.  Let $\zeta_Y$ be a primitive ample class of $Y$; it is not in $pN'$, so $v_p(\zeta_Y^2)=1$ by
Lemma~\ref{L0130}, and $v_p(d_Y)=1$, $p$ being odd.  As at the end of that proof, $Y$, $Z$ and a line bundle of class $\zeta_Y$ are
defined over a number field $F'\supset F$; put $K'=F'_v$.

\emph{Good reduction of $Y$.}  As in the proof of Theorem~\ref{L0123}, $[Z]_*$ is a $\Gal(\overline K/K')$-equivariant isomorphism from
$H^2(X_{\overline K},\Q_\ell)$ onto $H^2(Y_{\overline K},\Q_\ell)$ for every $\ell$; so $H^2(Y_{\overline K},\Q_\ell)$ is unramified for $\ell\ne p$, and
$D_\cris(H^2(Y_{\overline K},\Qp))\cong H^2_\cris(\mathfrak X_0/W(\F_{q'}))[1/p]$ is isoclinic, $\overline X_0$ being supersingular \cite[II,
\S7.2(a), p.~653]{Ill79}.  The residue field of $K'$ is finite and $p^2\nmid d_Y$.  Theorem~\ref{L0129}(b) for $(Y_{K'},\zeta_Y)$ gives a
finite extension $K''$ of $K'$ and the model $\mathfrak Y$, on which $\zeta_Y$ extends to a primitive quasi-polarization; by Krasner's lemma \cite[Tag~09EJ]{Stacks}
there is a finite extension $F''\supset F'$ in $k_0$ whose closure in $\Cp$ is $K''$.

\emph{The Kuga--Satake data of $Y$.}  As in the proof of Theorem~\ref{L0123}: steps (iii)--(vi) of the proof of
Lemma~\ref{L0055}, started from the $\cO_{K''}$-point $(\mathfrak Y,\zeta_Y)$ of $\mathsf M_{2d_Y}$, with $F_0=F''$, give $F_1$,
$A^{\mathrm{MP}}$, $\mathcal A$, $\iota^{\mathrm{MP}}$ and $\tilde s$ with items (1)--(3) and the second identity of (4).

\emph{Proof of (1).}  Let $s_0$ be the closed point of $\tilde s$.  If $c_{1,\dR}(\zeta_{Y,0})\notin F^2$, then $\widetilde{\mathsf M}_{2d_Y}\otimes W$
is formally smooth at $s_0$ (MP$''$), and the proof of (1) of Theorem~\ref{L0123} applies verbatim.  Otherwise $s_0$ is superspecial, and
the proof of Theorem~\ref{L0106} in that case applies to $Y$, $\zeta_Y$ and $\mathfrak X'=\mathfrak Y\otimes\cO_{F_{1,v}}$: the proof of
Theorem~\ref{L0061} over $K=F_{1,v}$ with changes (ii) and (iii) of the proof of Theorem~\ref{L0098}, change (ii) not being
used, and Steps~1 and~2c replaced by Theorem~\ref{L0105}.  The proof of Theorem~\ref{L0105} uses the model $\mathfrak X'$ only
through (Sp), Lemma~\ref{L0048} and its special fibre, and its Proposition~\ref{L0104} is applied with $X'=Y$, $A'=A^{\mathrm{MP}}$
and $\iota'=\iota^{\mathrm{MP}}$, which are as in the second statement of Theorem~\ref{L0086}, $(Y,A^{\mathrm{MP}})$ coming from an
$F_1$-point of the cover carrying the Kuga--Satake abelian scheme.  This gives (1).

\emph{Proof of (2).}  As in the proof of (2) of Theorem~\ref{L0123}: if $\mathfrak Y$ is a scheme, so is $(\mathfrak X\otimes\cO_{K_1})
\times_{\cO_{K_1}}(\mathfrak Y\otimes\cO_{K_1})$, $K_1=F_{1,v}$, and Corollary~\ref{L0121} over $K'=K_1$, with $A=A^{\mathrm{MP}}$,
$\iota_Y=\iota^{\mathrm{MP}}$ and the model $\mathfrak Y\otimes\cO_{K_1}$, and (1), give the conclusions for $X$; the readings do not change under
$\mathrm{BO}_{\mathfrak X\otimes\cO_{K_1}}=\mathrm{BO}_{\mathfrak X}\otimes K_1$ (Lemma~\ref{L0052}).
\end{proof}

\begin{corollary}\label{L0133}
In the setting of \S\textup{\ref{L0088}}, suppose that $\overline X_0$ is supersingular.  Then Theorem~\textup{\ref{L0123}} applies to
$X$ if $N\otimes\Qp$ represents a $p$-adic unit, and Corollary~\textup{\ref{L0132}} applies to $X$ otherwise; so, for any choice of $Y$,
$\zeta_Y$, $Z$, $\mathfrak Y$ and Kuga--Satake data as there, and under the hypotheses \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for
$A^{\mathrm{MP}}$, the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $Y$, and, if $\mathfrak Y$ is a
scheme, for $X$, as stated there.  If \textup{(Prim$_v$)} holds, Theorem~\textup{\ref{L0106}} applies to $X$ as well.
\end{corollary}

\begin{proof}
Theorem~\ref{L0123} makes no hypothesis on the height of $\overline X_0$, and the two cases are complementary.
\end{proof}

\subsection{Finite height}
\label{L0134}

This subsection proves potential good reduction for a K3 surface over a $p$-adic field whose $\ell$-adic cohomology
is potentially unramified, whose $p$-adic cohomology has a Dieudonn\'e module of finite height, and which carries a
primitive quasi-polarization of degree $2d$ with $p^2\nmid d$, under a condition on the lattice of special
endomorphisms at the reduction of its Kuga--Satake point (Theorem~\ref{L0138}).  It then proves, for a K3 surface $X$ as in \S\ref{L0088} whose reduction has finite height, when
hypothesis~(i) of Theorem~\ref{L0123} fails and $\operatorname{NS}(\overline X_0)\otimes\Qp$ represents a $p$-adic
unit, the conclusions of Theorem~\ref{L0061} for a surface $Y$ linked to $X$ by an isogeny, and for $X$ when the
model of $Y$ obtained there is a scheme (Corollary~\ref{L0142}).  The proof of Theorem~\ref{L0138} lifts the reduction
point to characteristic~$0$ together with a second special endomorphism, which gives a K3 surface carrying a line
bundle of self-intersection prime to $p$; the theorem of Bragg and Yang \cite[Thm.~8.10(c)]{BY23} applies to that
surface, and its good reduction is carried back to the given one.

Throughout, $p$ is odd, and the notation is that of \S\ref{L0125}: the lattices $\Lambda_{\mathrm{K3}}$,
$\lambda$, $L_d$, $\widetilde\Lambda$, $\delta$, $z$, $\widetilde L$, $\mathbf w$ and $m$ of the paragraph
\emph{Lattices}, the Shimura varieties, special endomorphisms and the map $\mathrm{ks}$ of (SV), and the functor
$M_\cris$ of (KM).  The functor $M_\cris$ is applied in that one form to every lattice, rank-one twists included; so
$M_\cris(\Zp(-1))$ is $\breve W$ with Frobenius $p$, as in the proof of Lemma~\ref{L0126}(3), and
Lemma~\ref{L0126}(1) is used in this convention.  For an $F$-crystal $H$ over $\Fpbar$ with Frobenius $\Phi$ we
write $T(H)=\{x\in H:\Phi x=px\}$, as in (SK).  The two facts of (Sg)(d), the integrality of the projector $\pi$ and
its compatibility with the crystalline comparison at an $\cO_L$-point, are used at every point, as in the proof of
Lemma~\ref{L0126}(1); neither is a statement about supersingular points, and the integrality needs only that the
lattice is self-dual at $p$, as $\widetilde L$ is (the paragraph \emph{Lattices} and (SV)).

\emph{Height.}  Let $1\le h\le10$.  A point $t\in\mathcal S(\widetilde L)(\Fpbar)$ has \emph{height $h$} if the
$F$-crystal $\widetilde L_{\cris,t}(-1)$ has Newton slopes $1-1/h$, $1$, $1+1/h$ with multiplicities $h$, $22-2h$, $h$;
an $F$-isocrystal of rank $22$ has height $h$ if it has these slopes.  A K3 surface over $\Fpbar$ has finite height $h$
exactly when its second crystalline cohomology has height $h$ \cite[II, \S7.2(a), p.~653]{Ill79}.

\emph{The lattices at a point.}  Let $t\in\mathcal S_p(\widetilde L)(\Fpbar)$ carry a special endomorphism $\mathbf w_t$
with $\mathbf w_t\circ\mathbf w_t=\mathbf w^2$ and a level structure $\tilde\eta_t\colon\widetilde L\otimes\mathbb A_f^p
\cong\widetilde L_{\mathbb A_f^p,t}$ sending $\mathbf w$ to $\mathbf w_t$.  Put $\widetilde P=\operatorname{LEnd}(\mathcal
A_t)$, of rank $r$, and $\widetilde T=\widetilde L_{\cris,t}^{F=1}$; let $\widetilde H_t=\widetilde L_{\cris,t}(-1)\oplus
\breve Wz$, with Frobenius $p$ on $z$, so that $T(\widetilde H_t)=\widetilde T\oplus\Zp z$, and put
\[
  \delta_t=(p\mathbf w_t-z)/m,\qquad\nu=(\mathbf w_t-pd\,z)/m,\qquad H_t=\delta_t^\perp\subset\widetilde H_t .
\]
By the identities of the paragraph \emph{Lattices}, $\delta_t^2=-2$, $\nu^2=2d$, $\delta_t\cdot\nu=0$ and $z=p\nu-\delta_t$.
Let $\widetilde N_t$ be the set of $y\in(\widetilde P\oplus\Z z)\otimes\Q$ whose prime-to-$p$ realization lies in
$(\tilde\eta_t\oplus\mathrm{id}_z)(\widetilde\Lambda\otimes\widehat\Z^p)$ and whose crystalline realization lies in
$\widetilde H_t$, and put $N_t=\delta_t^\perp\cap\widetilde N_t$.

\begin{lemma}\label{L0135}
In this situation:
\begin{enumerate}[label=(\arabic*)]
\item $\widetilde N_t\cap z^\perp=\widetilde P$;
\item $(\widetilde P\otimes\Qp)\cap\widetilde L_{\cris,t}=\widetilde P\otimes\Zp$, and $\widetilde N_t\otimes\Zp=\widetilde
  P\otimes\Zp\oplus\Zp z$;
\item $\nu,\delta_t\in\widetilde N_t$, and if $p^2\nmid d$, then $\nu$ is primitive in $N_t$;
\item $N_t$ is an even lattice of signature $(1,r-1)$;
\item $N_t\otimes\Zp=(N_t\otimes\Qp)\cap T(H_t)$, where $T(H_t)=\delta_t^\perp\cap T(\widetilde H_t)$; in particular
  $N_t\otimes\Zp$ is saturated in $T(H_t)$, and $\widetilde P\otimes\Zp$ is saturated in $\widetilde T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $y\in\widetilde N_t\cap z^\perp$.  Then $y\in\widetilde P\otimes\Q\subset\End(\mathcal A_t)\otimes\Q$; its
prime-to-$p$ realization lies in $z^\perp\cap(\tilde\eta_t\oplus\mathrm{id}_z)(\widetilde\Lambda\otimes\widehat\Z^p)=\tilde\eta_t(\widetilde
L\otimes\widehat\Z^p)$, $\widetilde L$ being $z^\perp$ in $\widetilde\Lambda$, and its crystalline realization in $z^\perp
\cap\widetilde H_t=\widetilde L_{\cris,t}(-1)$.  The lattices $\widetilde L_\ell$ and $\widetilde L_\cris$ are direct
summands of $\End H^1_\ell$ and $\End H^1_\cris$, so the realizations of $y$ are integral at every prime; an element of
$\End^0$ whose realizations are integral at every prime is an endomorphism, and it is special, its crystalline
realization lying in $\widetilde L_\cris$, as in the proof of Lemma~\ref{L0127}(2).  So $y\in\widetilde P$; the
converse inclusion is clear.

(2) As $z^2$ is a $p$-adic unit, $(\widetilde P\otimes\Qp\oplus\Qp z)\cap(\widetilde L_{\cris,t}\oplus\breve Wz)=
((\widetilde P\otimes\Qp)\cap\widetilde L_{\cris,t})\oplus\Zp z$.  If $y_p\in(\widetilde P\otimes\Qp)\cap\widetilde
L_{\cris,t}$, choose $y\in\widetilde P[1/p]$ with $y-y_p\in\widetilde P\otimes\Zp$; then $y$ has integral realizations at
every prime, so $y\in\widetilde P$ by the argument of (1), and $y_p\in\widetilde P\otimes\Zp$.  This proves the first
assertion, and the second follows: $\widetilde N_t\otimes\Zp$ lies in the intersection just computed and contains
$\widetilde P\oplus\Z z$.

(3) At $p$, $\nu$ and $\delta_t$ lie in $\widetilde H_t$ by the formulas, $m$ being a $p$-adic unit; away from $p$ they
are the images of $\lambda=(\mathbf w-pdz)/m$ and $\delta=(p\mathbf w-z)/m$ under $\tilde\eta_t\oplus\mathrm{id}_z$.  Away
from $p$, $\nu$ is the image of the primitive vector $\lambda$ of $\Lambda_{\mathrm{K3}}=\delta^\perp$.  At $p$,
$\nu\equiv\mathbf w_t/m$ modulo $p\widetilde H_t$, and $\mathbf w_t\notin p\widetilde L_{\cris,t}$: otherwise $\mathbf
w^2=\mathbf w_t^2\in p^2\breve W$, against $v_p(\mathbf w^2)=v_p(d)\le1$.  So $\nu\notin p(N_t\otimes\Zp)$, and $\nu$ is
primitive in $N_t$.

(4) The form is integral on $\widetilde N_t$, its completions lying in the even lattice $(\tilde\eta_t\oplus
\mathrm{id}_z)(\widetilde\Lambda\otimes\widehat\Z^p)$ away from $p$ and in the unimodular $\widetilde H_t$ at $p$, and
it is even, $2$ being prime to $p$.  The lattice $\widetilde P$ is negative definite, by the proof of
\cite[Prop.~3.2.3(a)]{Yan23}, which applies at every point, $z^2>0$, and $\delta_t^2=-2<0$; so $\widetilde N_t$ has
signature $(1,r)$ and $N_t=\delta_t^\perp\cap\widetilde N_t$ has signature $(1,r-1)$.

(5) Special endomorphisms are fixed by the Frobenius, so $\widetilde P\otimes\Qp\subset\widetilde T\otimes\Qp$, and
$\widetilde T\subset\widetilde L_{\cris,t}$.  By (2), $(\widetilde N_t\otimes\Qp)\cap T(\widetilde H_t)=((\widetilde
P\otimes\Qp)\cap\widetilde T)\oplus\Zp z=\widetilde P\otimes\Zp\oplus\Zp z=\widetilde N_t\otimes\Zp$, and in particular
$(\widetilde P\otimes\Qp)\cap\widetilde T=\widetilde P\otimes\Zp$.  Intersecting with $\delta_t^\perp$ gives
$N_t\otimes\Zp=(N_t\otimes\Qp)\cap T(H_t)$.
\end{proof}

\begin{lemma}\label{L0136}
Let $t\in\mathcal S_p(\widetilde L)(\Fpbar)$ have height $h$, and $\widetilde T=\widetilde L_{\cris,t}^{F=1}$.
\begin{enumerate}[label=(\arabic*)]
\item $\widetilde L_{\cris,t}=\widetilde L_{<0}\oplus\widetilde L_0\oplus\widetilde L_{>0}$ as $F$-crystals, with
  $\widetilde L_0=\widetilde T\otimes\breve W$ unimodular of rank $22-2h$ and orthogonal to the other two, which are
  isotropic and dual to each other; and $F^1\widetilde L_{\dR,t}\subset\widetilde L_{>0}/p$.
\item If $g_1,\dots,g_j\in\widetilde T$ are linearly independent modulo $p$, their images in $\widetilde L_{\dR,t}$ together
  with a generator $\omega_0$ of $F^1\widetilde L_{\dR,t}$ are linearly independent.
\item Every $\mathbf w_t\in\operatorname{LEnd}(\mathcal A_t)\smallsetminus p\operatorname{LEnd}(\mathcal A_t)$ has
  $f_{\mathbf w}$, as in Lemma~\textup{\ref{L0128}}, with nonzero linear term modulo $p$: the locus $Z_{\mathbf
  w}$ is formally smooth over $\breve W$ at $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $H=\widetilde L_{\cris,t}(-1)$ is an $F$-crystal of rank $22$, unimodular, $\widetilde L$ being self-dual at $p$, with
Hodge slopes $(0,1^{20},2)$, by the argument of the first paragraph of Step~2 of the proof of
Theorem~\ref{L0129}, which does not use supersingularity before its last sentence; its Newton slopes are
$1-1/h$, $1$, $1+1/h$ with multiplicities $h$, $22-2h$, $h$.  The Newton polygon has the break points $(h,h-1)$ and
$(22-h,21-h)$, and both lie on the Hodge polygon.  By the Newton--Hodge decomposition \cite[Thm.~1.6.1]{Kat79}, applied at
these two points, $H=H_{<1}\oplus H_1\oplus H_{>1}$ as $F$-crystals, with Hodge slopes $(0,1^{h-1})$, $(1^{22-2h})$,
$(1^{h-1},2)$ and Newton slopes $1-1/h$, $1$, $1+1/h$.  On $H_1$ the map $\Phi/p$ is a Frobenius-linear bijection, and a
unit-root $F$-crystal over $\Fpbar$ has a basis of fixed vectors; so $H_1=T(H)\otimes\breve W$.  The pairing satisfies
$\langle\Phi x,\Phi y\rangle=p^2\sigma\langle x,y\rangle$, so it pairs the parts of slopes $\lambda$ and $\mu$ nontrivially
only if $\lambda+\mu=2$; hence $H_1\perp H_{<1}\oplus H_{>1}$, the outer two parts are isotropic, and the unimodularity of
$H$ makes $H_1$ unimodular and $H_{<1}$, $H_{>1}$ dual to each other.  Untwisting gives the decomposition of
$\widetilde L_{\cris,t}$, with $\widetilde L_0=H_1(1)$ and $T(H)=\widetilde T$.

\emph{The Hodge line.}  Let $M=H^1_\cris(\mathcal A_t/\breve W)$, with Frobenius $\Phi$.  A polarization of $\mathcal A_t$
of degree prime to $p$ gives a perfect pairing on $M$ with $\langle\Phi x,\Phi y\rangle=p\,\sigma\langle x,y\rangle$ for which
$F^1H^1_\dR(\mathcal A_t)$ is isotropic; it identifies $\End(M)$, with Frobenius $\varphi=p^{-1}\Phi\otimes\Phi$, with $M\otimes
M$ twisted by $(1)$, and $F^1\End(H^1_\dR(\mathcal A_t))$ with $F^1\otimes F^1=F^2(H^1_\dR\otimes H^1_\dR)$.  By Mazur's
theorem \cite[Thm.~1.9, p.~15]{Lie16}, whose hypotheses hold for the abelian variety $\mathcal A_t\times\mathcal A_t$,
reduction modulo $p$ maps $\{y\in H^2_\cris:\Phi y\in p^2H^2_\cris\}$ onto $F^2H^2_\dR$.  Projecting by the K\"unneth
idempotent onto $M\otimes M$ and by $\pi_\cris$ ((Sg)(d)), both integral and commuting with $\Phi$, every element of
$F^1\widetilde L_{\dR,t}=\widetilde L_{\dR,t}\cap F^1\End(H^1_\dR)$ is the reduction modulo $p$ of some $x\in\widetilde
L_{\cris,t}$ with $\varphi x\in p\widetilde L_{\cris,t}$.  On the $\varphi$-stable direct summand
$\widetilde L_{<0}\oplus\widetilde L_0$ the Hodge slopes are at most $0$, so $\varphi x\in p(\widetilde L_{<0}\oplus
\widetilde L_0)$ forces $x\in p(\widetilde L_{<0}\oplus\widetilde L_0)$.  Hence $F^1\widetilde L_{\dR,t}\subset\widetilde
L_{>0}/p$.

(2) The images of the $g_i$ lie in $\widetilde L_0/p=\widetilde T\otimes\Fpbar$, where they are linearly independent, and
$\omega_0\in\widetilde L_{>0}/p$; the sum $\widetilde L_0/p\oplus\widetilde L_{>0}/p$ is direct.

(3) In the notation of the proof of Lemma~\ref{L0128}, Step~3, write $\bar{\mathbf w}=c\,\omega_0+\bar{\mathbf w}_V$.
Since $\widetilde P\otimes\Zp$ is saturated in $\widetilde T$ (Lemma~\ref{L0135}(5), whose proof of this clause,
through the first clause of (2), uses neither $\mathbf w_t$ nor $\tilde\eta_t$ and so holds at every point), $\mathbf
w_t\notin p\widetilde T$.
By (2) with $j=1$, $\bar{\mathbf w}\notin\Fpbar\,\omega_0$, so $\bar{\mathbf w}_V\ne0$, and $f_{\mathbf w}$ has the nonzero
linear term $\langle\bar{\mathbf w}_V,v\rangle$ modulo $(p,\mathfrak m^2)$; so $\widetilde R/(f_{\mathbf w})$ is a power
series ring in $19$ variables over $\breve W$.  (In fact $c=0$: one may take $\omega_0^\vee\in\widetilde L_{<0}/p$, and
$\bar{\mathbf w}\in\widetilde L_0/p$ is orthogonal to it.)
\end{proof}

\begin{lemma}\label{L0137}
Let $t$ be as in Lemma~\textup{\ref{L0136}}, $\widetilde R$ the complete local ring of $\mathcal S(\widetilde L)
\otimes\breve W$ at $t$, and $g_1,g_2\in\operatorname{LEnd}(\mathcal A_t)$ linearly independent modulo $p$ in $\widetilde T$.
Then the locus $Z(g_1,g_2)\subset\Spf\widetilde R$ over which both deform is formally smooth over $\breve W$ of relative
dimension $18$.  In particular there is a $\breve W$-point $\tilde t$ of $\mathcal S_p(\widetilde L)$ lifting $t$ to which
$g_1$ and $g_2$ lift as special endomorphisms.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{L0128}, Steps~1 and~2, which use about $g$ only that it is special, the locus over which
$g_i$ deforms is $V(f_{g_i})\subset\Spf\widetilde R$, and $Z(g_1,g_2)=V(f_{g_1},f_{g_2})$.  By Step~3 there, modulo $(p,
\mathfrak m^2)$ the ideal of $V(f_{g_i})$ is generated by the linear form $v\mapsto\langle\bar g_{i,V},v\rangle$ on $V_0$: the
horizontal extension of $g_i$ over the first-order thickening is constant, and the universal line is $\omega_0+v$.  By
Lemma~\ref{L0136}(2), $\bar g_1$, $\bar g_2$ and $\omega_0$ are linearly independent, so $\bar g_{1,V}$, $\bar g_{2,V}$
are linearly independent in the nondegenerate space $V_0$, and the two linear forms are independent.  So $f_{g_1}$, $f_{g_2}$
are part of a regular system of parameters of $\widetilde R$ modulo $p$, and $\widetilde R/(f_{g_1},f_{g_2})\cong\breve
W[[x_1,\dots,x_{18}]]$.  A $\breve W$-point of it is a compatible system of deformations of $(\mathcal A_t,g_1,g_2)$ with its
tensors; it is a $\breve W$-point of $\mathcal S(\widetilde L)$, the level structure lifts uniquely, and the $g_i$ extend to
endomorphisms of the abelian scheme over $\breve W$, homomorphisms of abelian schemes being algebraizable.  The extensions are
special at the closed point.  At the generic point of $\Spec\breve W$ they are special as well: the $\ell$-adic realization of
each is a section over the connected $\Spec\breve W$ of the lisse sheaf $\End(H^1_\ell)$, and it lies in the direct summand
$\widetilde L_\ell$ at the closed point, hence everywhere; in characteristic $0$ an endomorphism whose $\ell$-adic realization
lies in $\widetilde L_\ell$ is special \cite[\S\S3.4, 3.7]{MP15}.
\end{proof}

\begin{theorem}\label{L0138}
Let $p$ be odd, $k$ a field algebraic over $\F_p$, $F$ a finite extension of $W(k)[1/p]$, of any ramification index, and
$X_F$ a K3 surface over $F$ with a primitive quasi-polarization $\xi$ of degree $2d$, where $p^2\nmid d$.  Assume that the
action of $\Gal(\overline F/F)$ on $H^2(X_{\overline F},\Q_\ell)$ is potentially unramified for some prime $\ell\ne p$, and
let $t\in\mathcal S_p(\widetilde L)(\Fpbar)$, with $\mathbf w_t$ and $\tilde\eta_t$, be the point under the reduction of the
Kuga--Satake point of $(X_F,\xi)$ given by Theorem~\textup{\ref{L0129}(a)} and Step~$0$ of its proof.  Condition (I) below does not depend on the choices made in Step~$0$, the lattice
$\widetilde N_t$ being unchanged under a change of integral level structure.  Assume:
\begin{itemize}
\item[\textup{(FH)}] the isocrystal $D_\cris(H^2(X_{\overline F},\Qp))$, formed after a finite extension of $F$, has height
  $h$ for some $1\le h\le10$;
\item[\textup{(I)}] the lattice $N_t$ contains a vector whose norm is prime to $p$;
\item[\textup{(HO$_h$)}] as in \S\textup{\ref{L0116}}.
\end{itemize}
Then there are a finite extension $F'$ of $F$ and a smooth proper algebraic space $\mathfrak X'$ over $\cO_{F'}$ with
generic fibre $X_{F'}$, whose special fibre is a K3 surface of height $h$, on which $\xi$ extends to a primitive
quasi-polarization; so $(\mathfrak X',\xi)$ is an $\cO_{F'}$-point of $\mathsf M_{2d}$.
\end{theorem}

For $p\nmid d$, condition (I) holds with the vector $\nu$ of norm $2d$, and Theorem~\ref{L0138} is
\cite[Thm.~8.10(c)]{BY23} at height $h$, for $k$ algebraic over $\F_p$.  That theorem asks that $X_F$ itself carry a
quasi-polarization of degree prime to $p$.  After a finite extension of $F$, it applies whenever $X_{\overline F}$ carries a line bundle $\mathcal M$ with
$p\nmid\mathcal M^2$: for $\mathcal H$ ample and $n\gg0$, the class $\mathcal M+pn\mathcal H$ is ample with self-intersection
congruent to $\mathcal M^2$ modulo $p$, and so is its primitive root, the square of the index dividing the self-intersection.
Theorem~\ref{L0138} asks for a vector of norm prime to $p$ only in the lattice $N_t$ at the reduction point, together
with $p^2\nmid d$.

\begin{proof}
\emph{Step 0: the integral point.}  Theorem~\ref{L0129}(a) and the first two paragraphs of its proof, which do not
use the isoclinic hypothesis, give, after a finite extension of $F$, the point $\tau\in\mathcal S_p(L_d)(\cO_{\breve F})$
extending the Kuga--Satake point, with its full prime-to-$p$ level structure, $x=\tau\otimes\Fpbar$, the image $\tilde\tau$ of
$\tau$ in $\mathcal S_p(\widetilde L)(\cO_{\breve F})$, $t=\tilde\tau\otimes\Fpbar$, the special endomorphisms $\mathbf w_\tau$
and $\mathbf w_t$, and the level structure $\tilde\eta_t$ of $t$, which sends $\mathbf w$ to $\mathbf w_t$.  The crystalline
comparison for the Kuga--Satake abelian scheme over $\tilde\tau$ carries $\pi_p$ to $\pi_\cris\otimes1$ ((Sg)(d)), so
$\widetilde L_{\cris,t}[1/p]=D_\cris(\widetilde L_p[1/p])=D_\cris(P^2_p(1))\oplus\breve K_0\mathbf w$, and $t$ has height $h$
by (FH).  As in the proof of Lemma~\ref{L0135}(3), $\mathbf w_t\notin p\widetilde L_{\cris,t}$.

If $p\nmid d$, \cite[Thm.~8.10(c)]{BY23} applies to $(X_F,\xi)$ directly, with (HO$_h$), which is \cite[Conj.~8.2]{BY23} at height
$h$: after a finite extension of $F$ there is a smooth proper algebraic space over its ring of integers with generic fibre $X_F$
and special fibre a K3 surface, and $\xi$ extends to a primitive quasi-polarization on a model obtained from it by flops, by the
argument of Step~4 below for $\tilde\xi$; the flops do not change the special fibre, which has height $h$ by (FH), (cris)
and (Sp).  From now on $v_p(d)=1$.

\emph{Step 1: a second special endomorphism.}  By (I) choose $\nu'_0\in N_t$ with $p\nmid\nu_0'^2$, and put $\nu'=\nu'_0+pM\nu$
with $M\gg0$, so that $\nu'^2>0$, as $\nu^2=2d>0$, and $\nu'^2\equiv\nu_0'^2$ modulo $p$.
\begin{itemize}
\item \emph{$\nu$, $\nu'$, $\delta_t$ span a direct summand of rank $3$ of $T(\widetilde H_t)$.}  Let $a\nu+b\nu'+c\delta_t\in
  pT(\widetilde H_t)$ with $a,b,c\in\Zp$.  Pairing with $\delta_t$, which has $\delta_t^2=-2$ and is orthogonal to $N_t$, gives
  $p\mid c$.  If $b$ were a unit, then $\nu'\equiv-(a/b)\nu$ modulo $pT(\widetilde H_t)$, so $\nu'^2\equiv(a/b)^2\,2d\equiv0$
  modulo $p$, as $p\mid d$, which is false.  So $p\mid b$, and then $a\nu\in pT(\widetilde H_t)$ forces $p\mid a$, since $\nu\notin
  pT(\widetilde H_t)$: otherwise $\mathbf w_t=m\nu+pd\,z\in p\widetilde H_t$, against Step~0.
\item Put $\mathbf u=z^2\nu'-\langle\nu',z\rangle z$.  The form being integral on $\widetilde N_t$ and $z\in\widetilde N_t$,
  $\mathbf u\in\widetilde N_t\cap z^\perp=\widetilde P$ (Lemma~\ref{L0135}(1)), a special endomorphism of $\mathcal A_t$.
  Since $z^2$ is a unit and $\Zp\langle\nu,\delta_t\rangle=\Zp\langle\mathbf w_t,z\rangle$, the change of basis having
  determinant $-1/m$, we have $\Zp\langle\mathbf w_t,\mathbf u,z\rangle=\Zp\langle\nu,\nu',\delta_t\rangle=:S$.  So $\mathbf w_t$,
  $\mathbf u$, $z$ are linearly independent modulo $p$ in $T(\widetilde H_t)$, hence in $\widetilde H_t$, $\widetilde T\otimes
  \breve W$ being a direct summand of $\widetilde L_{\cris,t}$ (Lemma~\ref{L0136}(1)); and $\mathbf w_t$, $\mathbf u$
  are linearly independent modulo $p$ in $\widetilde T$.
\end{itemize}

\emph{Step 2: the lift, and its K3 surface.}  Fix a neat compact open subgroup of the prime-to-$p$ adelic points of the group
and work at that level in Steps~2--4, carrying the full prime-to-$p$ level structure along over an algebraic closure.  By
Lemma~\ref{L0137} there is $\tilde t\in\mathcal S_p(\widetilde L)(\breve W)$ lifting $t$ with special endomorphisms
$\tilde{\mathbf w}$, $\tilde{\mathbf u}$ lifting $\mathbf w_t$, $\mathbf u$.  Fix an embedding $\breve K_0\subset\C$.
\begin{itemize}
\item \emph{The Hodge lattice.}  Let $\widetilde L_B$ be the $\Z$-lattice of the point $\tilde t_\C$, the Betti realization, whose
  completions are $\widetilde L_{p,\tilde t}$ and $\tilde\eta(\widetilde L\otimes\widehat\Z^p)$, with its Hodge structure of K3
  type, and $\tilde{\mathbf w},\tilde{\mathbf u}\in\widetilde L_B$ of type $(0,0)$.  Let $\widetilde H_B\subset(\widetilde
  L_B(-1)\oplus\Z z)\otimes\Q$ be the lattice with completions $\widetilde L_{p,\tilde t}(-1)\oplus\Zp z$ and $(\tilde\eta\oplus
  \mathrm{id})(\widetilde\Lambda\otimes\widehat\Z^p)$, and put $\tilde\delta=(p\tilde{\mathbf w}-z)/m$, $\tilde\nu=(\tilde{\mathbf
  w}-pd\,z)/m$ and $H_B=\tilde\delta^\perp\cap\widetilde H_B$.  As in Step~2 of the proof of Theorem~\ref{L0129},
  $H_B$ is even and unimodular, away from $p$ the image of $\Lambda_{\mathrm{K3}}$ and at $p$ the orthogonal complement of the
  vector $\tilde\delta$ of unit norm $-2$ in a unimodular lattice, of signature $(3,19)$, so $H_B\cong\Lambda_{\mathrm{K3}}$
  \cite[Ch.~14, Cor.~1.3]{Huy16}; its Hodge structure is of K3 type, and $\tilde\nu\in H_B$ is a primitive $(1,1)$-class with
  $\tilde\nu^2=2d$.
\item \emph{The surface.}  By the surjectivity of the period map and the projectivity criterion \cite[Ch.~7, Thm.~4.1; Ch.~1,
  footnote~9]{Huy16}, there are a projective K3 surface $\widetilde X_\C$ and a Hodge isometry $\theta\colon
  H^2(\widetilde X_\C,\Z)\cong H_B$.  Composing $\theta$ with $\pm1$ and reflections in the classes of $(-2)$-curves
  \cite[Ch.~8, Cor.~2.9]{Huy16}, $\tilde\xi=\theta^{-1}(\tilde\nu)$ is a primitive quasi-polarization of degree $2d$.  With
  $\eta'=\theta^{-1}\circ(\tilde\eta\oplus\mathrm{id})|_{\Lambda_{\mathrm{K3}}}$ and the orientation it induces, $y_\C=
  (\widetilde X_\C,\tilde\xi,\eta')$ is a point of $\widetilde{\mathsf M}_{2d}(\C)$.
\item \emph{Its period point is $\tilde t_\C$.}  The map $\mathrm{ks}$ sends $y_\C$ to the class of the Hodge structure on $L_d$
  given by a marking $\Lambda_{\mathrm{K3}}\otimes\Z_{(p)}\cong H^2(\widetilde X_\C,\Z_{(p)})$ with $\lambda\mapsto\tilde\xi$, with
  the level structure $\eta'$, and $\mathcal S(L_d)\to\mathcal S(\widetilde L)$ adds $\mathbf w$ (SV).  The isometry
  $\theta\oplus(\delta\mapsto\tilde\delta)$ sends $z=p\tilde\xi-\delta$ to $p\tilde\nu-\tilde\delta=z$ and $\mathbf w=\lambda-
  pd\,\delta$ to $\tilde\nu-pd\,\tilde\delta=\tilde{\mathbf w}$, so it carries $z^\perp\subset H^2(\widetilde X_\C,\Z_{(p)})\oplus
  \Z_{(p)}\delta$ onto $z^\perp\cap(\widetilde H_B\otimes\Z_{(p)})=\widetilde L_B(-1)\otimes\Z_{(p)}$, compatibly with the Hodge
  structures, the level structures and the orientations.  So the image of $\mathrm{ks}(y_\C)$ in $\mathrm{Sh}_p(\widetilde L)(\C)$
  is $\tilde t_\C$, with special endomorphism $\tilde{\mathbf w}$.  This is the argument of the proof of
  Lemma~\ref{L0126}(4) on the generic fibre, read from the Shimura variety to the K3 surface.
\item \emph{Field of definition.}  At the fixed level, $\mathrm{ks}$ is \'etale and $\mathrm{Sh}(L_d)\to\mathrm{Sh}(\widetilde
  L)$ is finite, so the image of $y_\C$ at that level is defined over a finite extension $L'$ of $\breve K_0$.  Write $\widetilde
  X$ for the surface over $L'$ and $y_{L'}$ for the point.
\end{itemize}

\emph{Step 3: a line bundle of degree prime to $p$ on $\widetilde X$.}  Write $\nu'=a\,\mathbf w_t+b\,\mathbf u+c\,z$ with
$a,b,c\in\Q$, and put $\tilde\nu'=a\,\tilde{\mathbf w}+b\,\tilde{\mathbf u}+c\,z$, a rational $(1,1)$-class in $\widetilde
H_B\otimes\Q$, orthogonal to $\tilde\delta$, orthogonality being a rational identity among Gram entries, which the lifting
preserves.
\begin{itemize}
\item Away from $p$, $\tilde\nu'$ is integral: the prime-to-$p$ realizations of $\tilde{\mathbf w}$, $\tilde{\mathbf u}$ and the
  level structure of $\tilde t$ specialize to those of $\mathbf w_t$, $\mathbf u$ and $\tilde\eta_t$, and $\nu'\in\widetilde N_t$.
\item At $p$: by Step~1, $\nu'\in S=\Zp\langle\mathbf w_t,\mathbf u,z\rangle$, so $a,b,c\in\Zp\cap\Q=\Z_{(p)}$.  The vectors
  $\tilde{\mathbf w}$, $\tilde{\mathbf u}$ lie in $\widetilde L_{p,\tilde t}$, as \'etale realizations of endomorphisms lying in
  the direct summand $\widetilde L_p$ of $\End H^1_{\mathrm{\acute et}}$.  So $\tilde\nu'\in\widetilde L_{p,\tilde t}(-1)\oplus
  \Zp z$.
\item Hence $\tilde\nu'\in H_B$, and $\theta^{-1}(\tilde\nu')\in\operatorname{NS}(\widetilde X_\C)=\operatorname{NS}(\widetilde
  X_{\overline{L'}})$ (Lat) has square $\nu'^2$, positive and prime to $p$.  Let $\nu''$ be its primitive root, of index prime to
  $p$, the square of the index dividing $\nu'^2$, and $\xi''$ the image of $\nu''$ under a composite of $\pm1$ and reflections
  making it big and nef.  After a finite extension of $L'$, $\xi''$ is a primitive quasi-polarization of $\widetilde X$ of degree
  $2d'$ with $p\nmid d'$.
\end{itemize}

\emph{Step 4: good reduction of $\widetilde X$.}
\begin{itemize}
\item The hypotheses of \cite[Thm.~8.10]{BY23} hold for $(\widetilde X_{L'},\xi'')$: the residue field $\Fpbar$ is perfect,
  $p>2$ and $p\nmid d'$; $H^2(\widetilde X_{\overline{L'}},\Q_\ell)=P^2_\ell(\tilde\xi)\oplus\Q_\ell(-1)$ with $P^2_\ell(\tilde
  \xi)(1)\cong\tilde{\mathbf w}^\perp\subset\widetilde L_{\ell,\tilde t}$, unramified because $\tilde t$ is a $\breve W$-point; and
  $H^2(\widetilde X_{\overline{L'}},\Qp)$ is crystalline for the same reason, with $D_\cris$ equal to $H_t[1/p]$, of height $h$.  By
  \cite[Thm.~8.10(c)]{BY23} and (HO$_h$), after a finite extension $L''$ of $L'$ there is a smooth proper algebraic space
  $\widetilde{\mathfrak X}$ over $\cO_{L''}$ with generic fibre $\widetilde X_{L''}$ whose special fibre $\widetilde X_0$ is a K3
  surface.
\item After a further finite extension, $\tilde\xi$ is the class of a line bundle on $\widetilde X_{L''}$, which extends to the
  regular $\widetilde{\mathfrak X}$; its specialization $s=\mathrm{sp}(\tilde\xi)$ has $s^2=2d$.  It is not divisible by a
  prime $\ell\ne p$, by the case $r=\ell$ of step (ii) of the proof of Lemma~\ref{L0055}, which holds for an algebraic
  space at any ramification (as in the proof of Lemma~\ref{L0093}(a)), $\tilde\xi$ being primitive; and it is not
  divisible by $p$, since $s=p\eta$ would give $p^2\mid2d$.  So $s$ is primitive in $\Pic(\widetilde X_0)$.
\item Let $\mathcal H$ be ample on $\widetilde X_{L''}$ and $A_n=n\tilde\xi+\mathcal H$, which is ample for every $n\ge0$, a nef
  class plus an ample one.
  \begin{enumerate}[label=(\alph*)]
  \item \emph{$s$ lies in the interior of the component of the positive cone of $\operatorname{NS}(\widetilde X_0)$ that
    contains the nef cone.}  We have $s^2=2d>0$.  A positive multiple of $\tilde\xi$ is the class of an effective divisor on
    $\widetilde X_{L''}$, $\tilde\xi$ being big and nef on a K3 surface; the closure of an effective divisor in the regular model
    restricts to an effective divisor on $\widetilde X_0$; and an effective class of positive square pairs positively with an
    ample class.
  \item The walls orthogonal to the classes of square $-2$ are locally finite in the interior of the positive cone.  Choose an
    open convex cone $U\ni s$ that meets only walls through $s$.  For $n\gg0$, $a_n=\mathrm{sp}(A_n)=ns+\mathrm{sp}(\mathcal
    H)$ lies in $U$.
  \item Apply (LM) to $(\widetilde X_{L''},A_n)$ and the algebraic space $\widetilde{\mathfrak X}$, the models of
    \cite[\S4]{LM18} being algebraic spaces \cite[\S4.4, p.~18]{LM18}, as in the proof of Theorem~\ref{L0123}; (LM) and (LM$'$) are stated for $K$ finite
    over $\Qp$, but \cite[\S4]{LM18} works over a henselian discrete valuation ring of characteristic $0$ with perfect
    residue field \cite[p.~1]{LM18}, as $\cO_{L''}$ is: after
    finitely many flops there is a model $\widetilde{\mathfrak X}^+$ over $\cO_{L''}$ on which $A_n$ specializes to a big and nef
    class.  By (LM$'$) and the argument of the proof of Corollary~\ref{L0092}, the specialization of every line
    bundle is moved by one and the same isometry $\psi$ of the N\'eron--Severi lattices, a composite of reflections in classes
    of $(-2)$-curves and of maps induced by isomorphisms of the special fibres: $\mathrm{sp}^+(A_n)=\psi(a_n)$ and
    $\mathrm{sp}^+(\tilde\xi)=\psi(s)$.
  \item $\psi^{-1}$ of the nef cone of $\widetilde X^+_0$ is a closed chamber that contains $a_n$, the nef cone being the
    closure of a chamber of the walls in the positive cone.  Inside $U$ it is cut out by half-spaces bounded by walls through
    $s$, so it contains $s$.  Hence $\psi(s)$ is nef, and big, its square being $2d$.  It is primitive, $\psi$ being an
    isometry of lattices; the argument of the second item applies on $\widetilde{\mathfrak X}^+$ as well.  So $(\widetilde{\mathfrak X}^+,
    \tilde\xi)$ is an $\cO_{L''}$-point of $\mathsf M_{2d}$ ((MP)(a)).
  \end{enumerate}
\item The level structure and the orientation extend, the $\ell$-adic cohomology being unramified, giving $y\in\widetilde{\mathsf
  M}_{2d}(\cO_{L''})$ with generic fibre $y_{L''}$; let $y_0=(X_0,\xi_0)$ be its closed point.  The image of $\mathrm{ks}(y)$ in
  $\mathcal S_p(\widetilde L)(\cO_{L''})$ and $\tilde t\otimes\cO_{L''}$ have the same generic fibre (Step~2), so they are equal,
  the model being separated at the fixed level.  Hence the image $t'$ of $\mathrm{ks}(y_0)$ in $\mathcal S_p(\widetilde
  L)(\Fpbar)$ is $t$, and $\mathbf w_{t'}=\mathbf w_t$, both being the reduction of $\tilde{\mathbf w}$.
\end{itemize}

\emph{Step 5: the given point lies on the K3 branch.}  This is Step~6 of the proof of Theorem~\ref{L0129}, with $y_0$
from Step~4.  Let $\widetilde R$ be the complete local ring of $\mathcal S(\widetilde L)\otimes\breve W$ at $t=t'$ and $A$ that of
$\mathcal S(L_d)\otimes\breve W$ at $x'=\mathrm{ks}(y_0)$, which is that of $\widetilde{\mathsf M}_{2d}\otimes\breve W$ at $y_0$,
$\mathrm{ks}$ being \'etale.  As there, $\widetilde R\to A$ is surjective with kernel $J\supset(f_{\mathbf w_t})$; $\widetilde
R/(f_{\mathbf w_t})$ is regular of dimension $20$ (Lemma~\ref{L0136}(3)), and $A$ has dimension $20$; so $J=(f_{\mathbf
w_t})$.  The point $\tilde\tau$ lies in $V(f_{\mathbf w_t})$, $\mathbf w_\tau$ deforming $\mathbf w_t$ along it, so it comes from a
point $\tau'\in\widetilde{\mathsf M}_{2d}(\cO_{\breve F})$ lifting $y_0$, with image $\tilde\tau$ in $\mathcal S(\widetilde L)$ and
the same special endomorphism $\mathbf w$.

\emph{Step 6: conclusion.}  This is Step~7 of the proof of Theorem~\ref{L0129}: $\mathrm{Sh}_p(L_d)\to
\mathrm{Sh}_p(\widetilde L)$ being injective on points with $\mathbf w$ fixed, $\mathrm{ks}(\tau')_{\breve F}=\tau_{\breve F}$, so
$\mathrm{ks}(\tau')=\tau$ by separatedness, and $x'=x$; and, $\mathrm{ks}$ being \'etale, the last part of the proof of
\cite[Thm.~8.10(c)]{BY23}, with \cite[Cor.~4.15, p.~21]{MP15}, gives a finite extension $F'/F$ and $s'\in\widetilde{\mathsf
M}_{2d}(\cO_{F'})$ with $\mathrm{ks}(s')=\tau$ whose generic fibre is the point of $(X_F,\xi)$.  The family over $s'$ is $\mathfrak
X'$, on which $\xi$ extends as a primitive quasi-polarization ((MP)(a)).  Its special fibre has height $h$, by (FH), (cris) and
(Sp).
\end{proof}

\begin{corollary}\label{L0139}
Assume \textup{(HO$_h$)}, and let $x\in\mathcal S_p(L_d)(\Fpbar)$, $p^2\nmid d$, with image $t$ in $\mathcal S_p(\widetilde L)$ of
height $h$, special endomorphism $\mathbf w_t$ and level structure $\tilde\eta_t$.
\begin{enumerate}[label=(\alph*)]
\item If $v_p(d)=1$ and condition \textup{(I)} of Theorem~\textup{\ref{L0138}} holds at $t$, then $x$ lies in the image of
  $\mathrm{ks}\colon\widetilde{\mathsf M}_{2d}(\Fpbar)\to\mathcal S_p(L_d)(\Fpbar)$.  Condition \textup{(I)} holds whenever
  $\operatorname{rk}\operatorname{LEnd}(\mathcal A_t)>11-h$, and at every point of height $10$ at which
  \cite[Assumption~5.2]{MP15} holds.
\item If $p\nmid d$, condition \textup{(I)} holds, and $x$ lies in the image of $\mathrm{ks}$ \cite[Thm.~8.9]{BY23}.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Choose an $\cO_L$-point $\tau$ of $\mathcal S_p(L_d)$ lifting $x$, $L$ finite over $\breve K_0$, the model being flat.
Steps~1--5 of the proof of Theorem~\ref{L0138}, Step~4 included, use $\tau$ only through $t$, $\mathbf w_t$ and
$\tilde\tau\in V(f_{\mathbf w_t})$, and Step~5 gives $\tau'$ through $y_0$ with image $\tilde\tau$ and the same $\mathbf w$; the
first part of Step~6 gives $\mathrm{ks}(\tau')=\tau$, so $x=\mathrm{ks}(y_0)$.  For the rank condition: $N_t\otimes\Zp$ is a
saturated sublattice of rank $r=\operatorname{rk}\operatorname{LEnd}(\mathcal A_t)$ of the unimodular lattice $T(H_t)$ of rank
$22-2h$ (Lemmas~\ref{L0135}(5) and~\ref{L0136}(1)).  If no vector of $N_t\otimes\Zp$ had unit norm, the form would
vanish modulo $p$ on it, as $2x\cdot y=(x+y)^2-x^2-y^2$ and $p$ is odd, and its image in $T(H_t)/p$ would be a totally isotropic
subspace of dimension $r$ of a nondegenerate space of dimension $22-2h$, so $r\le11-h$; and $N_t$ is dense in $N_t\otimes\Zp$.  At
$h=10$, $\widetilde T$ has rank $2$, and the $q$-Frobenius, for a finite field $\F_q$ over which $t$ and $\mathbf w_t$ are
defined, acts on $\widetilde T\otimes\Qp$ by an isometry fixing $\mathbf w_t$, hence by $\pm1$ on the line $\mathbf w_t^\perp$;
its square fixes $\widetilde T$, so every vector of $\widetilde T$ is a crystalline Tate class, and $r=2>1$ by
\cite[Thm.~5.4(2)]{MP15}, under its Assumption~5.2.

(b) The vector $\nu$ has norm $2d$, prime to $p$.  The second assertion is \cite[Thm.~8.9]{BY23} with (HO$_h$), which is
\cite[Conj.~8.2]{BY23} at height $h$; the proof of Theorem~\ref{L0138} is not used, its Step~1 needing $p\mid d$.
\end{proof}

\begin{lemma}\label{L0140}
Let $\cK$ be a finite extension of $\breve K_0$, $V$ a crystalline representation of $\Gal(\overline\cK/\cK)$ with a perfect
symmetric pairing to $\Qp(-2)$ such that $D=D_\cris(V)$ has height $h$, $1\le h\le10$, whose Hodge--Tate weights are
$0$, $1$, $2$ with multiplicities $1$, $20$, $1$ ($\Qp(-1)$ having weight $1$), and $H'\subset V$ a Galois-stable
unimodular lattice with $M'=M_\cris(H')$ a K3 crystal, unimodular with Hodge slopes $(0,1^{20},2)$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item $V$ has a Galois-stable filtration $V_{<1}\subset V_{\le1}=V_{<1}^\perp$, of dimensions $h$ and $22-h$, whose pieces have
  as $D_\cris$ the slope parts of $D$; the Galois group acts trivially on $\gr_1V(1)=(V_{\le1}/V_{<1})(1)$, and there is a
  canonical isometry $c\colon\gr_1V(1)\cong\widehat T=\{x\in D:\varphi x=px\}$;
\item $c$ carries $\gr_1H'(1)=\bigl((H'\cap V_{\le1})/(H'\cap V_{<1})\bigr)(1)$ onto $T(M')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Twists are left implicit in the proof: $V$ is treated in weight $0$, so that $D$ has slopes $-1/h$, $0$, $1/h$ and $\widehat T=
D^{\varphi=1}$.

(1) Let $D_<\subset D$ be the part of slope $-1/h$, of dimension $h$, and $D_\le=D_<\oplus D_0=D_<^\perp$, with the
filtrations induced from $D_\cK$.  By hypothesis, the Hodge numbers of $D_\cK$ are $(1,20,1)$ in degrees $(-1,0,1)$, so $\mathrm{Fil}^0$ has
codimension $1$ and $\mathrm{Fil}^1$ dimension $1$.  Hence $t_H(D_<)\ge-1=t_N(D_<)$ and $t_H(D_\le)\ge-1=t_N(D_\le)$, with
equality in both by the weak admissibility of $D$.  A sub-$\varphi$-module of a weakly admissible module with $t_H=t_N$ is weakly
admissible, so $V_<=V_\cris(D_<)\subset V_\le=V_\cris(D_\le)$ are subrepresentations \cite{CF00}, $V_\le=V_<^\perp$, and $\gr_1V=
V_\le/V_<$ has $D_\cris=D_0$ with $\mathrm{Fil}^0=D_0$ and $\mathrm{Fil}^1=0$: equality in $t_H$ forces the induced Hodge weights
$(-1,0^{h-1})$ on $D_<$ and $(-1,0^{21-h})$ on $D_\le$, and the induced filtrations being strict, the weights of $D_0$ are all
$0$.  A crystalline representation with all Hodge--Tate weights $0$ is unramified, hence trivial, the residue field of $\cK$
being algebraically closed; so $\gr_1V=D_\cris(\gr_1V)^{\varphi=1}=D_0^{\varphi=1}=\widehat T$.  $D_\cris$ respects the
pairings, so $c$ is an isometry.

(2) Put $H'_\le=H'\cap V_\le$, $H'_<=H'\cap V_<$ and $G=\gr_1H'=H'_\le/H'_<$.
\begin{itemize}
\item \emph{$G$ is unimodular.}  $H'$ is unimodular, $H'_<$ is a saturated totally isotropic sublattice and $H'_\le=H'_<{}^\perp
  \cap H'$; so $H'_<{}^\perp/H'_<$ is unimodular.
\item \emph{$T(M')$ is unimodular.}  By the Newton--Hodge decomposition \cite[Thm.~1.6.1]{Kat79}, as in the proof of
  Lemma~\ref{L0136}(1), $M'=M'_<\oplus M'_0\oplus M'_>$ with $M'_0=T(M')\otimes\breve W$ an orthogonal direct summand of
  the unimodular $M'$.
\item \emph{An exact sequence.}  In the geometric convention, in which $\Zp(1)$ has Hodge--Tate weight $-1$, $V_\le$ has weight
  $-1$ once and $0$ otherwise, so $H'_\le=T_p\mathcal G$ for a $p$-divisible group $\mathcal G$ over $\cO_\cK$ of dimension $1$
  and height $22-h$ \cite[Thm.~2.2.7 and its proof]{Kis06}, $p$ being odd.  The sequence $0\to H'_<\to H'_\le\to G\to0$ is $T_p$ of
  the connected--\'etale sequence $0\to\mathcal G^\circ\to\mathcal G\to\mathcal G^{\mathrm{et}}\to0$ over the henselian $\cO_\cK$:
  $T_p\mathcal G^{\mathrm{et}}$ is unramified, hence trivial, of rank $22-2h$, and $V_p\mathcal G^\circ$ is a subrepresentation of
  dimension $h$ whose $D_\cris$ has slope $-1/h$, hence equals $V_<$; so $H'_<=T_p\mathcal G^\circ$ and $G=T_p\mathcal
  G^{\mathrm{et}}$.  By \cite[Prop.~A.6 and the proof of Thm.~2.2.7]{Kis06}, $M_\cris$ on these lattices is, functorially, the
  Dieudonn\'e module of the special fibre (in the normalization of \cite{Kis06} that module is $\varphi^*(\mathfrak M/u\mathfrak
  M)$; the twists, duals and Frobenius pull-backs relating the two, which exist by the uniqueness clause of (KM), preserve
  exactness, $M_\cris$ commuting with duals by (KM) and the
  Frobenius of $\breve W$ being an automorphism, which is all that is used), and Dieudonn\'e theory over $\Fpbar$ is exact; so
  \[
    0\to M_\cris(H'_<)\to M_\cris(H'_\le)\to M_\cris(G)\to0
  \]
  is exact, and $M_\cris(G)=G\otimes\breve W$ with Frobenius $1\otimes\sigma$, $G$ being a trivial representation.  This sequence
  of Dieudonn\'e modules over the perfect field $\Fpbar$ splits canonically into connected and \'etale parts (equivalently, by the
  Newton--Hodge decomposition of $M_\cris(H'_\le)$ at its break point $(h,h-1)$, which lies on its Hodge polygon
  $(0,1^{21-h})$); so, taking slope-$0$ parts, $T(M_\cris(H'_\le))$ maps isomorphically onto $G$, and this map is the restriction
  of $c$.
\item \emph{Into $M'$.}  $H'_\le$ is saturated in $H'$, so $\mathfrak M(H')/\mathfrak M(H'_\le)$ is a submodule of the \'etale
  $\varphi$-module of $H'/H'_\le$ (proof of Lemma~\ref{L0126}, \emph{Saturation}), on which $u$ is invertible; so it is
  $u$-torsion-free, and so is its pull-back by the flat $\varphi$.  Hence $M_\cris(H'_\le)\to M'$ is injective, $\mathrm{Tor}_1$
  of a $u$-torsion-free module against $\mathfrak S/u$ vanishing.  It is Frobenius-equivariant, so $T(M_\cris(H'_\le))\subset
  T(M')$, and $c(G)\subset T(M')$.
\item Both $c(G)$ and $T(M')$ are unimodular lattices of rank $22-2h$ in $\widehat T$ for the same form, $M_\cris$ commuting with
  tensor products and duals (KM), so that the pairing of $H'$ to $\Zp(-2)$ induces the perfect pairing of $M'$ to the free
  rank-one module $M_\cris(\Zp(-2))$.  A unimodular lattice contained in a unimodular lattice of the same rank equals it.
\end{itemize}
\end{proof}

\begin{lemma}\label{L0141}
Let $p$ be odd, $\mathbf H$ the hyperbolic plane over $\Zp$, $V=\mathbf H^{11}\otimes\Qp$, $V_{<1}\subset V$ a totally isotropic
subspace of dimension $h$, $1\le h\le10$, and $U=V_{<1}^\perp/V_{<1}$.  Let $N_p\subset V_{<1}^\perp$ be a subspace that represents
no $p$-adic unit, of dimension $1$, or of dimension $2$ and anisotropic, with the lattice $M_V\subset N_p$ of the proof of
Lemma~\textup{\ref{L0130}}: $M_V=\Zp b_1$ with $b_1^2=pw_1$, or $M_V=\Zp b_1\oplus\Zp b_2$ with $b_1\perp b_2$ and
$b_i^2=pw_i$, where the $w_i$ are units, so that every $x\in M_V\smallsetminus pM_V$ has $v_p(x^2)=1$.  Let $V_0\subset U$ be a
subspace containing the image of $N_p$ and a vector of unit norm.  Then there is a unimodular $\Zp$-lattice $H'_p\subset V$ with:
\begin{enumerate}[label=(\arabic*)]
\item $H'_p\cap N_p=M_V$;
\item the image of $H'_p\cap V_{<1}^\perp$ in $U$ contains a vector of $V_0$ of unit norm.
\end{enumerate}
\end{lemma}

\begin{proof}
All spaces are over $\Qp$.  We use Witt's cancellation theorem \cite[Thm.~2.1]{CMM11} and the facts (a)--(c) of the
proof of Lemma~\ref{L0118}: a unimodular $\Zp$-lattice of rank at least $2$ represents every unit, and its values have even
valuation unless it is isotropic.  Also $\mathbf H\otimes\Qp\cong\langle a,-a\rangle$ for every $a\ne0$, and $U$ is split of even
dimension $n=22-2h$, by Witt cancellation from $V=\mathbf H^{11}\otimes\Qp$.

\emph{The space $W$.}  Let $\bar N\subset U$ be the image of $N_p$; the map is injective, $N_p$ being anisotropic and $V_{<1}$
totally isotropic.  Let $y_0\in V_0$ have unit norm, and write $y_0=a+y'$ with $a\in\bar N$ and $y'\perp\bar N$.  If $y'^2=0$, then
$y_0^2=a^2$, which is $0$ or of odd valuation; so $c=y'^2\ne0$, and $W=\bar N\oplus\Qp y'\subset V_0$ is nondegenerate, of
dimension $\dim\bar N+1$, and contains $y_0$.

\emph{A lattice $M_W\subset W$ with $M_W\cap\bar N=M_V$ and a vector of unit norm, of Jordan type $J_0\oplus J_1(p)$}, with $J_0$,
$J_1$ unimodular and $J_1(p)$ the lattice $J_1$ with its form multiplied by $p$:
\begin{itemize}
\item \emph{(1a) $\dim\bar N=1$, $W$ isotropic.}  Choose isotropic $e,f\in W$ with $\langle e,f\rangle=1$ and $b_1=e+(pw_1/2)f$, and
  put $M_W=\Zp e\oplus\Zp f$.  Then $b_1$ is primitive in $M_W$, $(e+f)^2=2$, $J_0=M_W$ and $J_1=0$.
\item \emph{(1b) $\dim\bar N=1$, $W$ anisotropic.}  Then $c$ is a unit times a square, since otherwise $W$ would be $p$ times an
  anisotropic unimodular plane, which represents no unit; scale $y'$ to have unit norm $\varepsilon$.  Put $M_W=\Zp b_1\oplus\Zp y'$;
  $J_0=\langle\varepsilon\rangle$ and $J_1=\langle w_1\rangle$.
\item \emph{(2a) $\dim\bar N=2$, $c$ a unit times a square.}  Scale $y'$ to have norm $\varepsilon$, a unit.  Put $M_W=M_V\oplus\Zp
  y'$; $J_0=\langle\varepsilon\rangle$ and $J_1=\langle w_1,w_2\rangle$.
\item \emph{(2b) $\dim\bar N=2$, $c$ equal to $p$ times a unit times a square.}  Scale $y'$ to $z'$ with $z'^2=p\varepsilon$,
  $\varepsilon$ a unit.  Choose $x_1,x_2\in\Zp$ with $w_1x_1^2+w_2x_2^2=-\varepsilon$, and put $e=x_1b_1+x_2b_2+z'$, so that $e^2=0$,
  and $M_W=M_V+\Zp z'+\Zp(e/p)$.  It is integral: $\langle e/p,b_i\rangle=x_iw_i$, $\langle e/p,z'\rangle=\varepsilon$ and
  $(e/p)^2=0$.  An element $a_1b_1+a_2b_2+sz'+f\,e/p$ lies in $\bar N$ only if $s+f/p=0$, and then it equals $(a_1-sx_1)b_1+(a_2-
  sx_2)b_2\in M_V$; so $M_W\cap\bar N=M_V$.  For $i$ with $x_i$ a unit, $(e/p+b_i)^2=2x_iw_i+pw_i$ is a unit.  $M_W$ has the basis
  $b_1$, $b_2$, $e/p$, as $z'=p(e/p)-x_1b_1-x_2b_2$, with Gram matrix $\left(\begin{smallmatrix}pw_1&0&x_1w_1\\0&pw_2&x_2w_2\\
  x_1w_1&x_2w_2&0\end{smallmatrix}\right)$ of determinant $-pw_1w_2(w_1x_1^2+w_2x_2^2)=pw_1w_2\varepsilon$.  The discriminant is $p$
  times a unit, so $J_0$ has rank $2$ and $J_1$ rank $1$.
\end{itemize}
In every case $M_W\cap\bar N=M_V$, and $M_W$ contains a vector of unit norm of $W\subset V_0$.

\emph{The dimension bounds.}  Always $n\ge2$.  In (1b), $n\ge4$: if $n=2$, then $U=W$ is split, which is case (1a).  In (2a) and
(2b), $n\ge4$, the split plane containing no anisotropic plane.  In (2a), $n\ge6$: if $n=4$, then $\bar N^\perp\cong-\bar N$, by
cancellation in $\mathbf H^2\otimes\Qp\cong\bar N\oplus(-\bar N)$, which takes only values of odd valuation, contradicting the value
$c$.  In (2b), $J_0\cong\mathbf H$: $e/p$ is isotropic and $\langle e/p,b_i\rangle=x_iw_i$ is a unit for the $i$ with $x_i$ a unit,
so $\Zp(e/p)+\Zp b_i$ is a unimodular isotropic plane, which splits off; so $n\ge4$ suffices.

\emph{The unimodular lattice $M_U$.}  Put $j=\operatorname{rk}J_1$.  By the bounds, $J_0\otimes\Qp$ embeds in $\mathbf H^{n/2-j}
\otimes\Qp$, with an orthogonal complement $R$ that contains a unimodular lattice $M_R$: $R\cong(-J_0\otimes\Qp)\oplus\mathbf
H^{n/2-j-1}\otimes\Qp$ when $J_0$ has rank $1$, and $R\cong\mathbf H^{n/2-j-1}\otimes\Qp$ when $J_0$ is split.  As
$(J_1(p)\oplus-J_1(p))\otimes\Qp\cong\mathbf H^j\otimes\Qp$, we get $U\cong\mathbf H^{n/2}\otimes\Qp\cong W\oplus(-J_1(p)\otimes\Qp)
\oplus R$, and by cancellation $W^\perp\cong(-J_1(p)\otimes\Qp)\oplus R$.  Choose inside $W^\perp$ a lattice $J_1^-$ with an isometry
$x\mapsto x^-$ from $J_1(p)$ with its form negated onto $J_1^-$, and $M_R$ orthogonal to $J_1^-$.  Let $\Gamma$ be the lattice
generated by $J_1(p)$, $J_1^-$ and the vectors $(x+x^-)/p$, $x\in J_1(p)$.  For a basis $e_1,\dots,e_j$ of $J_1(p)$ with Gram matrix
$pG$, $G$ unimodular, the vectors $e_i$ and $f_i=(e_i+e_i^-)/p$ form a basis of $\Gamma$, as $e_i^-=pf_i-e_i$, with Gram matrix
$\left(\begin{smallmatrix}pG&G\\G&0\end{smallmatrix}\right)$, of determinant $\pm\det(G)^2$, a unit; so $\Gamma$ is unimodular, and
$\Gamma\cap(J_1(p)\otimes\Qp)=J_1(p)$, an element $\sum a_ie_i+\sum b'_if_i$ lying in $J_1(p)\otimes\Qp$ only if every $b'_i=0$.  Put
$M_U=J_0\oplus\Gamma\oplus M_R$.  It is unimodular, and $M_U\cap W=J_0\oplus J_1(p)=M_W$.  Hence $M_U\cap\bar N=M_V$, and $M_U\cap
V_0$ contains a vector of unit norm.

\emph{The lattice $H'_p$.}  Choose a complement $U'$ of $V_{<1}$ in $V_{<1}^\perp$ that contains $N_p$; it is nondegenerate and maps
isometrically onto $U$.  Its orthogonal $U'^\perp$ is nondegenerate of dimension $2h$, with the Lagrangian subspace $V_{<1}$; choose
a complementary Lagrangian $V'$, a lattice $I\subset V_{<1}$ and its dual $I^*\subset V'$.  Put $H'_p=I\oplus M_U\oplus I^*$, with
$M_U$ transported to $U'$.  It is unimodular; $H'_p\cap V_{<1}^\perp=I\oplus M_U$, as $V'\cap V_{<1}^\perp=0$, and its image in $U$
is $M_U$; and $H'_p\cap N_p=M_U\cap N_p=M_V$.
\end{proof}

\begin{corollary}\label{L0142}\label{L0143}
In the setting of \S\textup{\ref{L0088}} ($p$ odd; $X$ a K3 surface over $k_0$ defined over $F$; $K=F_v$ of any
ramification index; a smooth proper scheme model $\mathfrak X$ over $\cO_K$), suppose that $\overline X_0$ has finite height $h$,
that $N\otimes\Qp$ represents no $p$-adic unit, and that $\operatorname{NS}(\overline X_0)\otimes\Qp$ represents a $p$-adic unit;
assume \textup{(HO$_h$)}.  Then there are a K3 surface $Y$ over $k_0$, a primitive ample class $\zeta_Y\in\operatorname{NS}(Y)$
with $\zeta_Y^2=2d_Y$ and $v_p(d_Y)=1$, an isogeny $Z$ from $X$ to $Y$, with $Y$, $Z$ and a line bundle of class $\zeta_Y$ defined
over a number field $F'\supset F$ in $k_0$, a finite extension $F''\supset F'$ in $k_0$ with completion $K''=F''_v$, and a smooth
proper model $\mathfrak Y$ of $Y_{K''}$ over $\cO_{K''}$, an algebraic space whose fibres are schemes, on which $\zeta_Y$ extends to
a primitive quasi-polarization; so $(\mathfrak Y,\zeta_Y)$ is an $\cO_{K''}$-point of $\mathsf M_{2d_Y}$.  For any such choice,
the conclusions of Lemma~\textup{\ref{L0055}} \textup{(1)--(3)}, and the second identity of \textup{(4)}, hold for
$(Y,\zeta_Y)$ with $\mathfrak X'=\mathfrak Y$, for some $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\iota^{\mathrm{MP}}$ and $\tilde
s$; for these, assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $Y$, with the notation of
  \S\textup{\ref{L0060}} formed for $\zeta_Y$, $A^{\mathrm{MP}}$, $\iota^{\mathrm{MP}}$ and the model $\mathfrak
  Y\otimes\cO_{F_{1,v}}$;
\item if $\mathfrak Y$ is a scheme, then the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}}
  hold for $X$, with the notation formed for a polarization $\xi$ of $X$, $A^{\mathrm{MP}}$, the embedding $\iota_X$ of
  Corollary~\textup{\ref{L0121}} built from $\iota^{\mathrm{MP}}$, and the model $\mathfrak X\otimes\cO_{F_{1,v}}$; the
  readings are taken through $\mathrm{BO}_{\mathfrak X}$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $H=H^2(X_\C,\Z)$, even unimodular of signature $(3,19)$ \cite[Ch.~1, \S3.3]{Huy16}, with $N\subset H$ primitive and
nondegenerate (Lat), and $V=H\otimes\Qp=H^2(X_{\overline K},\Qp)$ (W).  Let $\cK$ be the completion of the maximal unramified
extension of $K$, a finite extension of $\breve K_0$.

\emph{Step 1: the filtration and the space $V_0$.}  By (KM), applied to $\mathfrak X\otimes\cO_\cK$, $M_\cris(H\otimes\Zp)=
H^2_\cris(\overline X_0/\breve W)$, a K3 crystal of height $h$, and $D=D_\cris(V)=H^2_\cris(\overline X_0/\breve W)[1/p]$.
Lemma~\ref{L0140}(1) for $V$ over $\cK$, whose Hodge--Tate weights are those of the K3 surface $X_\cK$ ((cris)),
gives $V_{<1}\subset V_{\le1}$ and $c\colon U=\gr_1V(1)\cong\widehat T$.  Let
$V_0\subset\widehat T$ be the $\Qp$-span of the crystalline first Chern classes of the line bundles on $\overline X_0$; it is
isometric to $\operatorname{NS}(\overline X_0)\otimes\Qp$, the crystalline cycle class computing intersection numbers, so it
contains a vector of unit norm.  The classes of $N\otimes\Qp$ are Galois-invariant after a twist and a finite extension, so they
lie in $V_{\le1}$, their image in $V/V_{\le1}$ being a trivial subrepresentation of a representation whose $D_\cris$ has slope
$1/h$ only; and their image under $c$ is the span of the crystalline Chern classes of $\mathrm{sp}(N)$ ((cris)(b)), inside $V_0$.
As $N\otimes\Qp$ represents no $p$-adic unit, it has dimension $1$, or dimension $2$ and is anisotropic
(Lemma~\ref{L0118}(ii)).

\emph{Step 2: the lattice.}  $H\otimes\Zp$ is isometric to $\mathbf H^{11}$ (proof of Lemma~\ref{L0130}, \emph{A copy in
$H\otimes\Zp$}), so $V\cong\mathbf H^{11}\otimes\Qp$.  Lemma~\ref{L0141}, for $V_{<1}$, $N_p=N\otimes\Qp\subset V_{<1}^\perp$,
the lattice $M_V$ of the proof of Lemma~\ref{L0130}, and $V_0$ read in $U$ through $c$, gives $H'_p$.  Let $H'\subset
H\otimes\Q$ be the lattice with $H'\otimes\Z_q=H\otimes\Z_q$ for every prime $q\ne p$ and $H'\otimes\Zp=H'_p$.  As in the proof of
Lemma~\ref{L0130}, \emph{The global lattice}, $H'$ is even and unimodular of signature $(3,19)$, hence isometric to $H$,
and $N'=H'\cap(N\otimes\Q)$ has $N'\otimes\Zp=H'_p\cap N_p=M_V$, so every $x\in N'\smallsetminus pN'$ has $v_p(x^2)=1$.

\emph{Step 3: the surface $Y$.}  The paragraphs \emph{The surface over $\C$}, \emph{The isogeny} and \emph{Descent to $k_0$} of the
proof of Lemma~\ref{L0119}, which use about $H'$ only that it is an even unimodular lattice in $H\otimes\Q$ isometric to $H$,
give a K3 surface $Y$ over $k_0$ with $\operatorname{NS}(Y)\cong N'$ as lattices and an isogeny $Z$ from $X$ to $Y$ over $k_0$,
with $[Z]_*H'=H^2(Y_\C,\Z)$.  Let $\zeta_Y$ be a primitive ample class of $Y$; it is not in $pN'$, so $v_p(\zeta_Y^2)=1$, and
$v_p(d_Y)=1$, $p$ being odd.  As at the end of that proof, $Y$, $Z$ and a line bundle of class $\zeta_Y$ are defined over a number
field $F'\supset F$; put $K'=F'_v$.  As in the proof of Theorem~\ref{L0123}, $[Z]_*$ is a $\Gal(\overline K/K')$-equivariant
isomorphism from $H^2(X_{\overline K},\Q_\ell)$ onto $H^2(Y_{\overline K},\Q_\ell)$ for every prime $\ell$, $\ell=p$ included; so
$H^2(Y_{\overline K},\Q_\ell)$ is unramified for $\ell\ne p$, $H^2(Y_{\overline K},\Qp)$ is crystalline with $D_\cris$ isomorphic
to $D$, compatibly with the Frobenius of the residue field of $K'$, of height $h$, and $[Z]_{*,p}$ carries $H'_p$ onto
$H^2(Y_{\overline K},\Zp)$.

\emph{Step 4: condition \textup{(I)} for $Y$.}  Form the lattices of the paragraph \emph{Lattices} for $d_Y$ in place of $d$, and
let $\tau_Y$, $t$, $\mathbf w_t$ and $\tilde\eta_t$ be given by Theorem~\ref{L0129}(a) and Step~$0$ of its proof for
$(Y_{K'},\zeta_Y)$, over the ring of integers of a finite extension $\cK'$ of $\cK$.
\begin{itemize}
\item \emph{$H_t=M_\cris(H'_p)$.}  By Lemma~\ref{L0126}(1), in the convention of (KM), $\widetilde L_{\cris,t}=M_\cris(\widetilde
  L_p)$ at the image $\tilde\tau_Y$ of $\tau_Y$.  By the argument of the proof of Lemma~\ref{L0126}(4) on the generic fibre,
  which concerns the K3 surface $Y$ with $\zeta_Y$, $\widetilde L_p(-1)\oplus\Zp(-1)z=H^2(Y_{\overline K},\Zp)\oplus\Zp(-1)\delta$, with
  $\mathbf w\mapsto c_1(\zeta_Y)-pd_Y\delta$ and $z\mapsto p\,c_1(\zeta_Y)-\delta$, so that $\delta$ corresponds to $\delta_t$.  Applying $M_\cris$, $\widetilde H_t=M_\cris(H^2(Y_{\overline K},\Zp))\oplus\breve W\delta_t$,
  so $H_t=M_\cris(H^2(Y_{\overline K},\Zp))$, which is $M_\cris(H'_p)$ through $[Z]_{*,p}$.
\item \emph{$T(H_t)=c(\gr_1H'_p(1))$.}  This is Lemma~\ref{L0140}(2) for $H'_p$ over $\cK'$; $H_t$ is a K3 crystal by the
  argument of the first paragraph of Step~2 of the proof of Theorem~\ref{L0129}.
\item \emph{$V_0\subset N_t\otimes\Qp$.}  The crystalline Tate classes of $\widetilde H_t[1/p]$, the vectors $x$ with $\Phi x=px$
  fixed by a power of the linear Frobenius of a finite field of definition of $t$, are those of $\widetilde L_{\cris,t}(-1)[1/p]$
  together with $\Qp z$, and the former form $\widetilde P\otimes\Qp$ by \cite[Thm.~5.4(2)]{MP15}.  Its Assumption~5.2 holds at $t$
  \cite[Rem.~5.3]{MP15}: the $\ell$-adic and crystalline realizations of $\widetilde L\oplus\Q z$ at $t$, with their Frobenius, are
  those of $h^2(X_0)(1)\oplus\mathbf 1$, through $Z$, the identification of the first item and its $\ell$-adic form, and the model
  $\mathfrak X$, a motive over a finite field \cite[Thm.~1, p.~74]{KM74}.  Crystalline Chern classes are Tate classes, they go to
  Tate classes under $D_\cris([Z]_*)$ and the first item, and $V_0\perp\delta_t$.  So $V_0\subset(\widetilde P\otimes\Qp\oplus\Qp
  z)\cap\delta_t^\perp=N_t\otimes\Qp$ (Lemma~\ref{L0135}(2)).
\item Hence $N_t\otimes\Zp=(N_t\otimes\Qp)\cap T(H_t)$ (Lemma~\ref{L0135}(5)) contains $V_0\cap c(\gr_1H'_p(1))$, which contains
  a vector of unit norm by Lemma~\ref{L0141}(2).  As $N_t$ is dense in $N_t\otimes\Zp$, condition (I) holds at $t$.
\end{itemize}

\emph{Step 5: good reduction of $Y$.}  Theorem~\ref{L0138} for $(Y_{K'},\zeta_Y)$, with (HO$_h$), applies: the residue field of
$K'$ is finite, $\zeta_Y$ is a primitive ample class of degree $2d_Y$ with $p^2\nmid d_Y$, and the hypotheses on cohomology and
(I) hold by Steps~3 and~4.  It gives a finite extension $K''$ of $K'$ and the model $\mathfrak Y$, on which $\zeta_Y$ extends to a
primitive quasi-polarization; by Krasner's lemma there is a finite extension $F''\supset F'$ in $k_0$ whose closure in $\Cp$ is
$K''$.

\emph{Step 6: the conclusions.}  Let $Y$, $\zeta_Y$, $Z$, $F'$, $F''$, $K''$ and $\mathfrak Y$ be any choice as in the statement.
The geometric special fibre of $\mathfrak Y$ has finite height $h$, its crystalline cohomology having the slopes of $D$ ((cris),
(Sp) and Step~3), so $c_{1,\dR}(\zeta_{Y,0})\notin F^2$ by Lemma~\ref{L0073}.  The paragraphs \emph{The Kuga--Satake data of
$Y$}, \emph{Proof of (1)}, in its first case, and \emph{Proof of (2)} of the proof of Corollary~\ref{L0132} then apply
verbatim: the Kuga--Satake data come from steps (iii)--(vi) of the proof of Lemma~\ref{L0055} started from $(\mathfrak
Y,\zeta_Y)$; $\widetilde{\mathsf M}_{2d_Y}\otimes W$ is formally smooth at the closed point of $\tilde s$ (MP$''$), and the proof of
(1) of Theorem~\ref{L0123}, which is that of Theorem~\ref{L0106} at such a point, gives (1); and if $\mathfrak Y$ is
a scheme, Corollary~\ref{L0121}, through Lemma~\ref{L0120}, and (1) give (2).
\end{proof}

\begin{corollary}\label{L0144}
In the setting of \S\textup{\ref{L0088}}, suppose that $\overline X_0$ has finite height $h$ and that
$\operatorname{NS}(\overline X_0)\otimes\Qp$ represents a $p$-adic unit, which holds if $\rho(\overline X_0)\ge3$, and, if
$\rho(\overline X_0)=2$, unless $\operatorname{NS}(\overline X_0)\otimes\Qp\cong\langle pw_1,pw_2\rangle$ with $w_1,w_2\in
\Zp^\times$ and $\langle w_1,w_2\rangle$ anisotropic; assume \textup{(HO$_h$)}.  Then Theorem~\textup{\ref{L0123}} applies
to $X$ if $N\otimes\Qp$ represents a $p$-adic unit, and Corollary~\textup{\ref{L0142}} applies to $X$ otherwise; so, for any
choice of $Y$, $\zeta_Y$, $Z$, $\mathfrak Y$ and Kuga--Satake data as there, and under the hypotheses \textup{(A1)--(A4)},
\textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$, the conclusions \textup{(1)} and \textup{(2)} of
Theorem~\textup{\ref{L0061}} hold for $Y$, and, if $\mathfrak Y$ is a scheme, for $X$, as stated there.  If
\textup{(Prim$_v$)} holds, Theorem~\textup{\ref{L0106}} applies to $X$ as well.
\end{corollary}

\begin{proof}
Theorem~\ref{L0123} makes no hypothesis on the height of $\overline X_0$, and when $N\otimes\Qp$ represents no $p$-adic unit
the hypotheses of Corollary~\ref{L0142} hold; the two cases are complementary.  The lattice $\operatorname{NS}(\overline X_0)$
is nondegenerate \cite[Ch.~1, Prop.~2.4]{Huy16}, and the proof of Lemma~\ref{L0118}(ii) uses only the quadratic space
$\operatorname{NS}(\overline X_0)\otimes\Qp$; this gives the cases in which it represents a $p$-adic unit.
\end{proof}

In the situation of Corollary~\ref{L0142}, every line bundle on $X$ or on $Y$ has self-intersection divisible by $p$,
since $N\otimes\Qp$, and $\operatorname{NS}(Y)\otimes\Qp$, isometric to it through $[Z]_*$, represent no $p$-adic unit; so, as in the
situation of Corollary~\ref{L0132}, the criterion of Matsumoto recalled after Theorem~\ref{L0129} does not
apply there, and neither does that source of the hypothesis of \cite{CLL19}.

\subsection{The non-exotic and the exotic parts of the cycle form}
\label{L0145}

\emph{Setting.}  In this subsection we are in the setting of \S\ref{L0060}: $p$ is odd,
$(X,\xi)$ has good reduction over an absolutely unramified base, $A=A^{\mathrm{MP}}$, $\iota=\iota^{\mathrm{MP}}$,
$M=\iota(P)$, $\tilde s$ is the $W$-point of Lemma~\ref{L0055} with closed point $s_0$, and
\textup{(A1)--(A4)}, \textup{(A3$'$)}, \textup{(A4$'$)} are assumed for $A$.  The model $\mathfrak Y$ is
$\mathfrak X'$ or $\mathfrak X$, and $X_0=Y_0$, with $\xi'_0$ in place of
$\xi_0$ (in (H), in the paragraph after it and in (E2) of Theorem~\ref{L0152}, the pair $(\overline Y_0,\xi'_0)$ is
formed for $\mathfrak Y=\mathfrak X'$, whichever model $\mathfrak Y$ is: the points there lie over the closed point $s_0$ of
$\tilde s$); we assume that $X_0$ has finite height, and we normalize as in Theorem~\ref{L0070}, after a
$v$-unramified enlargement (Lemma~\ref{L0051}(3)).  Here, as in Theorem~\ref{L0070}, $e$
denotes the multiplicity of $Q$; the base is absolutely unramified.  We write $\fS_k$ for the $k_0$-span of the
marked classes on all powers of $Y_0$ (the paragraph before Theorem~\ref{L0061}), $\mathcal A$
for the set of classes of algebraic cycles with rational coefficients on all powers of $\overline Y_0$,
$\mathcal A_k$ for its $k_0$-span in $\mathbf H$, and, for a character $\psi$ of $Z$, a subscript $\psi$ for
the $Z$-weight space; an \emph{algebraic class of weight $\psi$} is an element of
$\mathcal A_\psi=(\mathcal A_k)_\psi$.  A \emph{tensor space} is a space $P^{\otimes m}\otimes\Cp$ in the
K\"unneth decomposition of the cohomology of a power of $Y_0$.

We use one more statement of Madapusi Pera.  (MP$'$) At an $\cO_{K'}$-point $\tilde s'$ of
$\widetilde{\mathsf M}_{2d}$ with closed point $s_0$, $K'$ finite over $K_0$ of any ramification, the map
$\iota'_\cris$ of Corollary~\ref{L0025} for the K3 surface and the Kuga--Satake abelian variety
at $\tilde s'$ (with Lemma~\ref{L0048}) has image $L_{\cris,s_0}\otimes\Q$ \cite[\S3.7,
p.~14]{MP15}.  When $X_0$ has multiplicity $e>1$, Theorem~\ref{L0146} assumes:

\smallskip
\noindent(H) After a finite extension of $\F_q$, there are maximal tori $T_1,\dots,T_n$ of the group $I$
of (I2) for $(\overline Y_0,\xi'_0)$, with the spanning property of (I2), and, for each $j$, a number
field $F_j\subset k_0$ containing $F$, with residue field $\F_q$ at $v$, and a point
$\tilde s_j\in\widetilde{\mathsf M}_{2d}(\cO_{F_j,(v)})$, $\cO_{F_j,(v)}=F_j\cap\cO_{\Cp}$, with closed point
$s_0$, at which the K3 surface $\mathcal X_j$ and the quasi-polarization $\cL_j$ have the properties listed in
(I2) for $T_j$ (with $\mathcal X_{j,\C}$ for the fixed embedding $k_0\hookrightarrow\C$), such that
\begin{enumerate}[label=(H\arabic*)]
\item $\mathcal X_j\otimes\cO_{F_{j,v}}$ is a scheme.
\end{enumerate}
By Lemma~\ref{L0073}, (I2) applies to $(\overline Y_0,\xi'_0)$, and $\widetilde{\mathsf M}_{2d}\otimes W$ is
formally smooth at $s_0$, $\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ being \'etale.  So at each point $\tilde s_j$
as in (H), the map $\iota^{(j)}_\cris$ of Corollary~\ref{L0025} for the K3 surface $X'_j$, the generic
fibre of $\mathcal X_j$ over $k_0$, and the Kuga--Satake abelian variety $A'_j$ at $\tilde s_j$, is
$\alpha_{\cris,s_0}^{-1}$ (Theorem~\ref{L0086}).  If $\xi'_0$ is ample on $\overline Y_0$, (H1) holds at every
point as in (H) (Lemma~\ref{L0075}).

\begin{theorem}\label{L0146}
In this setting, let $\mathcal U^{(2)}_n$ be the $k_0$-span of the classes on $\overline Y_0^{\,n}$ obtained,
by exterior products, permutations of factors, pull-backs and push-forwards along projections and
intersection products, from \textup{(U1)} classes of divisors on $\overline Y_0$, \textup{(U2$'$)} all
classes of algebraic cycles on $\overline Y_0\times\overline Y_0$, and \textup{(U3)} diagonals, points and
fundamental classes.  If $e>1$, assume \textup{(H)}.  Then for every $n$:
\begin{enumerate}[label=(B\arabic*)]
\item $\mathcal U^{(2)}_n=(\fS_k)^Z$ on $\overline Y_0^{\,n}$, and $\mathcal U^{(2)}_n\otimes_{k_0}\Cp$ is the
  space of all $Z$-invariants.  For every algebraic class $c$ on $\overline Y_0^{\,n}$, the $Z$-invariant
  component $c_0$ of $c$ lies in $\mathcal U^{(2)}_n$.  If $e=1$, \textup{(U2$'$)} may be replaced by the
  graphs of powers of Frobenius, and $\mathcal U^{(2)}$ is the space $\mathcal U$ of
  \S\ref{L0060}.
\item Every finite family in $\mathcal U^{(2)}$ is a $k_0$-marking satisfying $\mathrm{Gen}$.  The
  stabilizer of $\mathcal U^{(2)}$ in $G_X$ is a torus of dimension $r$, corresponding to $Z$, and the readings
  of all of $\mathcal U^{(2)}$ generate a field of transcendence degree $\dim G_X-r$.
\item If $\Xi(X_0)=0$: every algebraic class on every $\overline Y_0^{\,n}$ lies in $\fS_k$; the $\Cp$-span of
  the algebraic classes on $\overline Y_0^{\,n}$ is the space of $T_X$-invariants; the stabilizer in $G_X$
  of the tuples $\mathbf c^\circ$ of all algebraic classes on all powers is $H_X$; and the readings of all
  algebraic classes on all powers of $\overline Y_0$ generate a field of transcendence degree $\dim
  G_X-\dim T_X$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove the statements for $\mathfrak Y=\mathfrak X'$.  They follow for
$\mathfrak X$: $\tau=\mathrm{BO}_{\mathfrak X'}\circ\mathrm{BO}_{\mathfrak X}^{-1}$ is Frobenius-equivariant,
$\tau^{\otimes n}$ maps the algebraic classes on the powers of $\mathfrak X_0\otimes\Fpbar$ onto those of
$\mathfrak X'_0\otimes\Fpbar$ (Lemma~\ref{L0059}(4)), and $\iota^{\mathfrak X}_\cris=
\iota^{\mathfrak X'}_\cris\circ\tau$, so $\tau$ carries marked classes onto marked classes and weights onto
weights.

\emph{Step 0: $Z$ acts $k_0$-rationally on the marking.}  In the frames of (A1), $V_M=\omega_0(\mathrm{sp}\,M)$
is a $k_0$-vector space on which $H_X=\rho_M(H_A)$ acts, and $\theta$ followed by $(\iota^{\mathfrak
Y}_\cris)^{-1}$ identifies $V_M\otimes\Cp$ with $P_\cris(\mathfrak Y)\otimes\Cp$, carrying $H_X$ onto $T_X$.
Let $Z^\circ\subset\mathrm{SO}(V_M)$ be the $k_0$-torus acting by scalars on the weight spaces of $H_X$, which
are defined over $k_0$, as in Theorem~\ref{L0070}(ii); it corresponds to $Z$.  By (A3) and
Lemmas~\ref{L0032}(2) and~\ref{L0039}(ii), $\fS_k$ in a tensor space $T'$ corresponds to
$T'(V_M)^{H_X}$, which $Z^\circ(k_0)$ preserves, $Z^\circ$ commuting with $H_X$.  So $\fS_k=\bigoplus_{\psi\in
\Xi}(\fS_k)_\psi$, with $(\fS_k)_\psi$ corresponding to $T'(V_M)^{H_X}_\psi$ and $(\fS_k)_0=(\fS_k)^Z$ to
$T'(V_M)^{Z^\circ}$; in particular $(\fS_k)_0$ is a $k_0$-form of the space of $Z$-invariants.

\emph{Step 1: every algebraic class on $\overline Y_0$ and on $\overline Y_0\times\overline Y_0$ lies in
$\fS_k$.}  For divisors this is Step~2 of the proof of Theorem~\ref{L0061}(1), with
$c_1(\xi'_0)$ the unit of its K\"unneth summand.  On $\overline Y_0\times\overline Y_0$ the K\"unneth
components of an algebraic class are algebraic, the K\"unneth projectors being algebraic
(Lemma~\ref{L0064}); the components outside $P\otimes P$ are products of divisor, point and
fundamental classes, and the component in $P\otimes P$ is $T_X$-invariant.

\emph{Case $e=1$.}  By Theorem~\ref{L0070}(v), $(P\otimes P)^{T_X}\otimes\Cp$ is spanned by
$P_0\otimes P_0$ and the lines $P_{\chi_\sigma}\otimes P_{\chi_{\bar\sigma}}$.  The proofs of
Lemmas~\ref{L0066} and~\ref{L0067} for $n=2$ use only this, so every algebraic class on
$\overline Y_0\times\overline Y_0$ lies in the space $\mathcal U$ of \S\ref{L0060}, generated by
divisors, graphs of powers of Frobenius and (U3), which lies in $\fS_k$ (Lemma~\ref{L0065}).

\emph{Case $e>1$.}  (a) \emph{The lifts.}  Take the tori $T_j$ and the points $\tilde s_j$ of (H), and
let $F_{j,v}\subset\Cp$ be the closure of $F_j$; it is finite over $K_0$, so (MP$'$) applies at $\tilde s_j$.
The surface $X'_j$ has CM, and it has good reduction at $v$, with the scheme model $\mathcal
X_j\otimes\cO_{F_{j,v}}$ (H1) and special fibre $(\overline Y_0,\xi'_0)$ after base change to $\Fpbar$.  The
pull-back of the Kuga--Satake abelian scheme along a lift of $\tilde s_j$ to the cover carrying it gives the
Kuga--Satake abelian variety $A'_j$ of $X'_j$ over $F_j$, with special fibre $A_0$; such a lift exists through the
point of the cover over $s_0$ that carries $A_0$, the cover being finite \'etale and $\cO_{F_{j,v}}$ henselian (as in
steps (ii), (iii) of the proof of Lemma~\ref{L0055}); its generic point is defined over a finite extension
of $F_j$ in $k_0$ whose closure in $\Cp$ is still $F_{j,v}$, which (H) allows; and $\iota^{(j)}$ is defined over $F_j$ ((MP)(b) and step (iv) of that proof); $A'_j$ has CM because $X'_j$ has
\cite[Prop.~9.3]{IIK21}.

(b) \emph{The marking does not depend on the lift.}  For any lift through $s_0$, the marked classes in a
tensor space $T'(H_\cris(M))$ are the classes of algebraic cycles on powers of $A_0\otimes\Fpbar$ lying in
it: $\Hom_{\mathcal C_0(A)}(\mathbf 1,T'(\mathrm{sp}\,M))=T'(e_0)\circ\Hom_{\mathcal C_0(A)}(\mathbf 1,
T'(\End h^1(A_0)))$, and an algebraic class $s$ lies in the image of $T'(e_\cris)$ if and only if
$T'(e_\cris)s=s$; and $H_\cris(M)=L_{\cris,s_0}\otimes\Q$ for every lift through $s_0$ (MP$'$).

(c) \emph{The cycles of (I2) are marked.}  For $t\in T_j(\Q)$ let $\Gamma'$ be the algebraic cycle on
$X'_j\times X'_j$ given by (I3) and (I2), and $\Gamma$ its specialization on $\overline Y_0\times\overline Y_0$.
The component $\eta$ of $\mathrm{cl}_\dR(\Gamma')$ in $P'\otimes P'$ is a Hodge class, and
$(\iota^{(j)}\otimes\iota^{(j)})(\eta)$ is a Hodge class on a power of $A'_j$.  The abelian variety $A'_j$ has CM (Step~1(a)), so this class is
algebraic \cite[Thm.~1.1]{CMH}, and by (SP) it specializes
to an algebraic class on a power of $A_0\otimes\Fpbar$, whose crystalline class is
$\mathrm{BO}_{A'_j}((\iota^{(j)}\otimes\iota^{(j)})_\dR\eta)=(\iota^{(j)}_\cris)^{\otimes2}
\mathrm{BO}_{X'_j}(\eta)$ (Corollary~\ref{L0025}).  By (SP),
$\mathrm{BO}_{X'_j}(\mathrm{cl}_\dR\Gamma')=\mathrm{cl}_\cris(\Gamma)$.  So $(\iota^{(j)}_\cris)^{\otimes2}$
carries the $P\otimes P$ component of $\mathrm{cl}_\cris(\Gamma)$ to a marked class, by (b).  By
Theorem~\ref{L0086} at $\tilde s_j$ (the paragraph after (H)) and Step~1 of the proof of
Theorem~\ref{L0061}(1), $\iota^{(j)}_\cris=\alpha_{\cris,s_0}^{-1}=\iota^{\mathfrak X'}_\cris$.  Hence $\mathrm{cl}_\cris(\Gamma)$ is marked, with rational coefficients.

(d) \emph{These cycles span.}  Let $R$ be the $\Q$-span, in cycles modulo $\ell$-adic homological
equivalence, of the cycles $\Gamma$ of (c) and of the products of points, fundamental classes and
divisors.  By the spanning property of the tori of (H), the K\"unneth formula and (I1) for divisors, $\mathrm{cl}_\ell(R)$ spans the $\ell$-adic
Tate classes of $H^4(\overline Y_0^{\,2})(2)$, a space of dimension $\nu=\rank N^2(\overline Y_0^{\,2})$
(I4).  An element of $R$ that is numerically trivial has $\ell$-adic class orthogonal to $\mathrm{cl}_\ell(R)$,
hence to all Tate classes; Frobenius being semisimple (W$_0$), the cup product is perfect on the Tate
classes, so the class is $0$.  So $R$ injects into $N^2_\Q$, has dimension at least $\nu$, and $R=
N^2(\overline Y_0^{\,2})_\Q$.

(e) \emph{Conclusion.}  Let $z$ be an algebraic cycle on $\overline Y_0\times\overline Y_0$.  By (d),
$z-\sum q_i\Gamma_i$ is numerically trivial for suitable $\Gamma_i$ as in (c) and $q_i\in\Q$.  Its
crystalline class $c'$ is a Tate class orthogonal to the crystalline classes of all algebraic cycles
(Lemma~\ref{L0058}(i)), which span the crystalline Tate classes by (I1), and the pairing is
perfect on these; so $c'=0$ and $\mathrm{cl}_\cris(z)=\sum q_i\mathrm{cl}_\cris(\Gamma_i)$ is marked.

\emph{Step 2: $\mathcal U^{(2)}_n\subset(\fS_k)_0$.}  The generators lie in $\fS_k$ by Step 1.  They have
$Z$-weight $0$: in degree at most $2$ the $T_X$-invariants are $Z$-invariant (Theorem~\ref{L0070}(v)),
and the classes (U3) and $c_1(\xi'_0)$ are built from $b^\vee$ and the unit, which $Z$ fixes.  The listed
operations preserve $\fS_k$ (proof of Lemma~\ref{L0065}) and are $Z$-equivariant, $Z$ fixing $b$ and
$b^\vee$.

\emph{Step 3: $\mathcal U^{(2)}_n\otimes_{k_0}\Cp$ is the space of $Z$-invariants.}  By
Theorem~\ref{L0070}(v) the $Z$-invariants of a tensor space are spanned by permuted products of
elements of $P_0\otimes\Cp$ and of $(P\otimes P)^{T_X}\otimes\Cp$.  The first space is spanned by divisor
classes (proof of Theorem~\ref{L0061}(1)); the second by classes of algebraic cycles on
$\overline Y_0\times\overline Y_0$, by the Frobenius projectors and products of divisors if $e=1$
(Lemma~\ref{L0066}, $n=2$) and by (I1) in general.  The K\"unneth factors $1$, $c_1(\xi'_0)$ and the
point class are classes (U1), (U3).

\emph{Step 4.}  $\mathcal U^{(2)}_n$ is a $k_0$-subspace of $(\fS_k)_0$ (Step 2) whose $\Cp$-span is the
space of $Z$-invariants (Step 3), and $(\fS_k)_0$ is a $k_0$-form of that space (Step 0).  So $\mathcal
U^{(2)}_n=(\fS_k)_0$.

\emph{Step 5: the $Z$-invariant component.}  Let $c$ be an algebraic class on $\overline Y_0^{\,n}$; it is
fixed by a power of Frobenius (Lemma~\ref{L0058}(iii)), hence $T_X$-invariant, and
$c=\sum_\psi c_\psi$.  The Poincar\'e pairing pairs $Z$-weight $\psi$ with $-\psi$, and its restriction to
$(\fS_k)_0$ is $k_0$-valued and perfect (proof of Lemma~\ref{L0067}).  Let $(u_i)$ be a $k_0$-basis of
$\mathcal U^{(2)}$ in the degree of $c$ and $(u_i^*)$ the dual basis in complementary degree.  Then
$c_0=\sum a_iu_i$ with $a_i=\langle c_0,u_i^*\rangle=\langle c,u_i^*\rangle$, the other components of $c$
having nonzero weight.  Each $u_i^*$ is a $k_0$-combination of classes of algebraic cycles, and pairings of
algebraic classes are rational (Lemma~\ref{L0058}(i)); so $a_i\in k_0$ and $c_0\in\mathcal
U^{(2)}_n$.  This proves (B1); its last sentence is the case $e=1$ of Step 1.

\emph{(B2).}  $\mathcal U^{(2)}\subset\fS_k$, so its finite families are $k_0$-markings satisfying
$\mathrm{Gen}$ (the paragraph before Theorem~\ref{L0061}).  In the frame, $\mathcal
U^{(2)}=(\fS_k)_0$ is the family of all $Z^\circ$-invariant $k_0$-rational tensors, whose stabilizer in
$\GL(V_M)$ is $Z^\circ$ \cite[Prop.~3.1(c)]{Del82}.  And $Z^\circ\subset G_X$: $G_X$ is the Hodge group of
$P$, of the shape (Z), and contains $H_X$, so Steps 2--3 of the proof of Proposition~\ref{L0076}
apply to it, with $H_X$ and $Z^\circ$ in place of $T_X$ and $Z$.  So the stabilizer of $\mathcal U^{(2)}$ in
$G_X$ is $Z^\circ$, of dimension $r$, and Lemma~\ref{L0030} gives the transcendence degree $\dim
G_X-r$.

\emph{(B3).}  If $\Xi=0$ then $Z=T_X$, $(\fS_k)_0=\fS_k$, and every algebraic class $c$ equals
$c_0\in\mathcal U^{(2)}=\fS_k$.  The $\Cp$-span of the algebraic classes is the space of $Z$-invariants,
which is that of $T_X$-invariants; the rest follows as in the proof of Theorem~\ref{L0061}(2)(d).
\end{proof}

\begin{theorem}\label{L0147}
Under the hypotheses of Theorem~\textup{\ref{L0146}}:
\begin{enumerate}[label=(C\arabic*)]
\item $\fS_k=\bigoplus_{\psi\in\Xi}(\fS_k)_\psi$ and $\mathcal A_k=\bigoplus_{\psi\in\Xi}\mathcal A_\psi$, with
  $\mathcal A_0=(\fS_k)_0=\mathcal U^{(2)}$.
\item For each $\psi\in\Xi$ there is a $k_0$-subspace $U_\psi\subset\Cp$ with $\mathcal A_\psi=(\fS_k)_\psi
  \cdot U_\psi$ in every tensor space.  $U_0=k_0$ and $U_\psi U_{\psi'}\subset U_{\psi+\psi'}$.  The set
  $\Xi^{\mathrm{alg}}=\{\psi:U_\psi\ne0\text{ and }U_{-\psi}\ne0\}$ is a subgroup of $\Xi$; for
  $\psi\in\Xi^{\mathrm{alg}}$ the space $U_\psi$ is a line $k_0a_\psi$, and $\psi\mapsto a_\psi$ is a
  homomorphism $a\colon\Xi^{\mathrm{alg}}\to\Cp^\times/k_0^\times$, the \emph{exotic phase}.  The $\Cp$-span of
  the algebraic classes in every tensor space is the space of $T_X$-invariants if and only if $U_\psi\ne0$ for
  all $\psi\in\Xi$, that is, $\Xi^{\mathrm{alg}}=\Xi$.
\item Suppose $U_\psi\ne0$ only for $\psi\in\Xi^{\mathrm{alg}}$, and $a$ is trivial.  Then $\mathcal A_k\subset
  \fS_k$; every finite family of algebraic classes is a $k_0$-marking satisfying $\mathrm{Gen}$; the
  stabilizer $H^{\mathrm{alg}}$ of $\mathcal A$ in $G_X$ corresponds to $\bigcap_{\psi\in\Xi^{\mathrm{alg}}}
  \ker\psi\subset Z$; and the readings of $\mathcal A$ generate a field of transcendence degree $\dim
  G_X-r+\rank\Xi^{\mathrm{alg}}$.  If moreover $\Xi^{\mathrm{alg}}=\Xi$, then $H^{\mathrm{alg}}=H_X$ and the
  degree is $\dim G_X-\dim T_X$.
\item With no condition: the readings of $(\fS_k)_0$ have transcendence degree $\dim G_X-r$, those of $\fS_k$
  have $\dim G_X-\dim T_X$, and the marked classes of nonzero weight contribute exactly $\rank\Xi$.
\item If there is a nonzero algebraic class of weight $-\psi$ in $\fS_k$, then $\mathcal A_\psi\subset
  (\fS_k)_\psi$.
\item Suppose $U_\psi\ne0$ only for $\psi\in\Xi^{\mathrm{alg}}$.  Whatever the phase $a$ is, there is
  $t_a\in Z(\Cp)$ with $\mathcal A_k=t_a\cdot\bigoplus_{\psi\in\Xi^{\mathrm{alg}}}(\fS_k)_\psi$; every finite
  family of algebraic classes is a $k_0$-marking; and $\mathrm{Gen}$ holds for $\mathcal A$ if and only if the
  image of $t^{\circ\,-1}x_X$ in $H^{\mathrm{alg}}\backslash G_X$ is $k_0$-generic, $t^\circ$ the element of
  $Z^\circ(\Cp)$ corresponding to $t_a$.  So triviality of $a$ is sufficient for the full cycle form.
\end{enumerate}
\end{theorem}

\begin{proof}
For a tensor space $T'$ put $S_\psi(T')=(\fS_k)_\psi\cap T'$, a $k_0$-form of the $Z$-weight space of weight
$\psi\in\Xi$ (Step 0 of the proof of Theorem~\ref{L0146}), and $\mathcal A_\psi(T')=\mathcal A_\psi\cap
T'$.

(C1) The grading of $\fS_k$ is Step 0.  On $P^{\otimes m}$ the projector onto $Z$-weight $\psi$ is
$\pi_\psi=\sum e_{\tau_1}\otimes\dots\otimes e_{\tau_m}$, the sum over the tuples of $T_X$-weights whose
$Z$-weights add up to $\psi$, each $e_\tau$ lying in $k_0[\varphi_X]$.  So $\pi_\psi$ is a $k_0$-combination of
exterior products of graphs of powers of Frobenius, composed with the algebraic projector onto $P$, acting
as correspondences; correspondences carry algebraic classes to algebraic classes ((G), Lemma~\ref{L0065}),
so $\pi_\psi(\mathcal A_k)\subset\mathcal A_k$ and $\mathcal A_k=\bigoplus_\psi\mathcal A_\psi$.  Algebraic classes
are $T_X$-invariant, so only $\psi\in\Xi$ occur.  $\mathcal A_0=\mathcal U^{(2)}=(\fS_k)_0$ is (B1).

(C2) (a) For tensor spaces $T'$, $T''$, the space $\prod_\psi\Hom_{k_0}(T'(V_M)_\psi,T''(V_M)_\psi)$ of
$Z^\circ$-invariant $k_0$-rational tensors in $T'^\vee\otimes T''$ is $T_X$-invariant; under the frame, and
identifying $T'^\vee$ with $T'$ through $b$, it is $(\fS_k)_0\cap(T'\otimes T'')=\mathcal U^{(2)}$ there, by
(B1).  Its elements are $k_0$-combinations of classes of algebraic cycles on a power of $\overline Y_0$, and
they act $T'\to T''$ by contraction, as correspondences.  So for every $\psi\in\Xi$ and every $k_0$-linear
$f\colon S_\psi(T')\to S_\psi(T'')$, the $\Cp$-linear extension of $f$ maps $\mathcal A_\psi(T')$ into
$\mathcal A_\psi(T'')$.  (b) Take $T''=T'$: $\mathcal A_\psi(T')$ is a $k_0$-subspace of
$S_\psi(T')\otimes_{k_0}\Cp$ stable under $\End_{k_0}(S_\psi(T'))\otimes1$; since $S_\psi(T')\otimes\Cp$ is an
isotypic semisimple module over $\End_{k_0}(S_\psi(T'))$, $\mathcal A_\psi(T')=S_\psi(T')\otimes U$ for a unique
$k_0$-subspace $U=U_\psi(T')$ of $\Cp$.  (c) If $S_\psi(T')$ and $S_\psi(T'')$ are nonzero, choose $f$ with
$f(s)\ne0$ for some $s$; for $u\in U_\psi(T')$, $f(s)\otimes u\in S_\psi(T'')\otimes U_\psi(T'')$, so $u\in
U_\psi(T'')$; by symmetry $U_\psi(T')=U_\psi(T'')=:U_\psi$.  Every $\psi\in\Xi$ occurs in some $P^{\otimes m}$
(Theorem~\ref{L0070}(v)), so $U_\psi$ is defined for all $\psi$.  (d) The exterior product of algebraic
classes is algebraic, and $(s\otimes u)\otimes(s'\otimes u')=(s\otimes s')\otimes uu'$ with $s\otimes s'\ne0$
in $S_{\psi+\psi'}$; so $U_\psi U_{\psi'}\subset U_{\psi+\psi'}$.  $U_0=k_0$ by (C1).  (e) If $u\in U_\psi$ and
$w\in U_{-\psi}$ are nonzero, then $uw\in U_0=k_0$ is nonzero; so $U_\psi\subset k_0w^{-1}$ is a line, and
likewise $U_{-\psi}$.  $\Xi^{\mathrm{alg}}$ is closed under negation by definition and under sums by (d), $\Cp$
being a field.  For $\psi\in\Xi^{\mathrm{alg}}$ let $a_\psi$ be the class of a generator of $U_\psi$; (d) gives
$a_{\psi+\psi'}=a_\psi a_{\psi'}$.  (f) The $\Cp$-span of $\mathcal A_k\cap T'$ is $\bigoplus_{\psi:U_\psi\ne0}
S_\psi(T')\otimes\Cp$, and the $T_X$-invariants of $T'$ are $\bigoplus_{\psi\in\Xi}S_\psi(T')\otimes\Cp$; they
agree for all $T'$ if and only if $U_\psi\ne0$ for every $\psi\in\Xi$.

(C3) Here $U_\psi=k_0$ for $\psi\in\Xi^{\mathrm{alg}}$ and $U_\psi=0$ otherwise, so $\mathcal A_k=\bigoplus_{\psi\in
\Xi^{\mathrm{alg}}}(\fS_k)_\psi\subset\fS_k$, and its finite families are $k_0$-markings satisfying $\mathrm{Gen}$.
In the frame, $\mathcal A_k$ is the family of all $k_0$-rational tensors of $Z^\circ$-weight in
$\Xi^{\mathrm{alg}}$.  Its stabilizer lies in the stabilizer $Z^\circ$ of the weight-zero tensors, and $z\in
Z^\circ$ fixes the nonzero vectors of weight $\psi$ if and only if $\psi(z)=1$.  So the stabilizer is
$\bigcap_{\psi\in\Xi^{\mathrm{alg}}}\ker\psi$, a subgroup of $Z^\circ\subset G_X$ containing $H_X$, of dimension
$r-\rank\Xi^{\mathrm{alg}}$.  The image of $x_X$ in $H_X\backslash G_X$ is $k_0$-generic
(Theorem~\ref{L0040}(1)), so Lemma~\ref{L0030} gives the transcendence degree $\dim
G_X-r+\rank\Xi^{\mathrm{alg}}$.  If $\Xi^{\mathrm{alg}}=\Xi=X^*(Z/T_X)$, the stabilizer is $H_X$.

(C4) is (B2) for $(\fS_k)_0$, and Theorem~\ref{L0044}(c) with Lemma~\ref{L0048} for $\fS_k$;
$\rank\Xi=r-\rank T_X$.

(C5) A nonzero algebraic class of weight $-\psi$ in $\fS_k$ gives $1\in U_{-\psi}$.  Then $U_\psi=U_\psi\cdot1
\subset U_0=k_0$, so $\mathcal A_\psi\subset(\fS_k)_\psi$.

(C6) $\Xi^{\mathrm{alg}}$ is free; choose a basis $\psi_1,\dots,\psi_s$ and generators $\tilde a(\psi_i)$ of the
lines $U_{\psi_i}$, and extend multiplicatively to $\tilde a\colon\Xi^{\mathrm{alg}}\to\Cp^\times$; then
$U_\psi=k_0\tilde a(\psi)$ for all $\psi\in\Xi^{\mathrm{alg}}$ by (d).  $\Cp^\times$ is divisible, so $\tilde a$
extends to a homomorphism $X^*(Z)\to\Cp^\times$, that is, to $t_a\in Z(\Cp)$ with $\psi(t_a)=\tilde a(\psi)$.
Then $t_a\cdot(\fS_k)_\psi=\tilde a(\psi)(\fS_k)_\psi=\mathcal A_\psi$.  For a finite family $\mathbf z\subset
\mathcal A_k$ write $\mathbf z=t_a\cdot\mathbf z'$ with $\mathbf z'$ marked, of weights in $\Xi^{\mathrm{alg}}$, and
$\mathbf z'^\circ$ the $k_0$-rational tuple attached to it.  Then $\mathrm{BO}^{-1}(\mathbf z)=x_X^{-1}t^\circ
\mathbf z'^\circ=(t^{\circ\,-1}x_X)^{-1}\mathbf z'^\circ$, with $t^\circ\in Z^\circ(\Cp)\subset G_X(\Cp)$, which
lies in the $G_X$-orbit of $\mathbf z'^\circ$: $\mathbf z$ is a $k_0$-marking.  For a family with stabilizer
exactly $H^{\mathrm{alg}}$ the orbit map from $H^{\mathrm{alg}}\backslash G_X$ is an isomorphism over $k_0$
\cite[Prop.~6.7]{Bor91}, so $\mathrm{Gen}$ for $\mathcal A$ holds if and only if the image of $t^{\circ\,-1}x_X$
in $H^{\mathrm{alg}}\backslash G_X$ is $k_0$-generic.  If $a$ is trivial, $t^\circ$ can be taken in
$Z^\circ(k_0)$, which normalizes $H^{\mathrm{alg}}$, and left translation by a $k_0$-point preserves
$k_0$-genericity, the image of $x_X$ being $k_0$-generic by (C3).
\end{proof}

\subsection{Algebraic correspondences to abelian varieties}
\label{L0148}

\begin{theorem}\label{L0149}
Let $X$ be a smooth projective variety over $k_0$ with good reduction at $v$, with model $\mathcal X$, and
$B$ an abelian variety over $k_0$ with good reduction at $v$; assume \textup{(A1)--(A4)} for $B$.  Let
$\gamma\in\mathrm{CH}(X\times B^m)_\Q$ and $\gamma'\in\mathrm{CH}(B^m\times X)_\Q$ be correspondences over
$k_0$ such that $\pi_N=\gamma'\circ\gamma$ is a projector on $H(X)$ commuting with the K\"unneth projectors,
with $\gamma=\gamma\circ\pi_N$ and $\gamma'=\pi_N\circ\gamma'$ in cohomology.  Put $N=\pi_Nh(X)$,
$M=\gamma(N)$, the summand of $h(B^m)$ cut out by the projector $\gamma\gamma'$, an object of $\langle
h^1(B)\rangle$, and $u=\gamma|_N\colon N\to M$.  Let $\gamma_0$, $\gamma'_0$ be the specializations (SP) of cycles representing
$\gamma$, $\gamma'$, and $N_\cris$, $M_\cris$ the crystalline realizations.  Then for every $n$:
\begin{enumerate}[label=(D\arabic*)]
\item every class of an algebraic cycle on $\overline X_0^{\,n}$ lying in $N_\cris^{\otimes n}$ lies in
  $(u_\cris^{\otimes n})^{-1}\fS(M)$, with rational coefficients; the transport is $c\mapsto(\gamma_0^{\times
  n})_*c$, the class of an algebraic cycle on a power of $\overline B_0$;
\item every class of $(u_\cris^{\otimes n})^{-1}\fS(M)$ in $N_\cris^{\otimes n}$ is the class of the
  algebraic cycle $(\gamma_0'^{\times n})_*s$ on $\overline X_0^{\,n}$, $s$ an algebraic cycle on a power of
  $\overline B_0$; so the algebraic classes in $N_\cris^{\otimes n}$ are exactly the marked ones, and their
  $\Cp$-span is the space of invariants of the connected Frobenius torus of $N_\cris$ in
  $N_\cris^{\otimes n}\otimes\Cp$;
\item all classes of algebraic cycles on all powers of $\overline X_0$ in tensor constructions on $N$ are
  $k_0$-markings satisfying $\mathrm{Gen}$; their stabilizer in $G_N$ is $H_N=\rho_N(H_B)$, which
  corresponds to the connected Frobenius torus of $N_\cris$; and their readings generate a field of
  transcendence degree $\dim G_N-\dim H_N$.
\end{enumerate}
\end{theorem}

\begin{proof}
Enlarge $F$ so that $\gamma$, $\gamma'$ are defined over $F$ and $\mathcal X$ and the abelian scheme of $B$
are over $\cO_K$.  By (SP), $\mathrm{cl}_\cris(\gamma_0)=\mathrm{BO}(\mathrm{cl}_\dR\gamma)$ on the special
fibre of $\mathcal X\times\mathcal B^m$.  A correspondence acts by $w\mapsto\mathrm{pr}_{2*}(\mathrm{pr}_1^*w\cup
\mathrm{cl})$, and $\mathrm{BO}$ is compatible with pull-back, cup product and push-forward ((cris)(a), (b), (c)
and (dR)(a), (b)); so $\mathrm{BO}\circ\gamma_\dR=\gamma_{0,\cris}\circ\mathrm{BO}$, and likewise for
$\gamma'$.  Hence $\pi_{N,\cris}=\gamma'_{0,\cris}\gamma_{0,\cris}=\mathrm{BO}\,\pi_{N,\dR}\,\mathrm{BO}^{-1}$
is a projector with image $N_\cris=\mathrm{BO}(N_\dR)$; $\gamma_{0,\cris}|N_\cris$ is the map $u_\cris$ of
Corollary~\ref{L0025} for the algebraic, hence motivated, isomorphism $u$, which is characterized
by $u_\cris\circ\mathrm{BO}=\mathrm{BO}\circ u_\dR$; and $\gamma'_{0,\cris}|M_\cris=u_\cris^{-1}$.

(D1) Let $c=\mathrm{cl}_\cris(z)$, $z$ a cycle on $\overline X_0^{\,n}$, $c\in N_\cris^{\otimes n}$.  Then
$w=(\gamma_0^{\times n})_*z$ is an algebraic cycle on $\overline B_0^{\,mn}$, with class
$(\gamma_{0,\cris})^{\otimes n}c=u_\cris^{\otimes n}(c)\in M_\cris^{\otimes n}$ ((G) and
Lemma~\ref{L0058}).  A class of an algebraic cycle on a power of $\overline B_0$ lying in a tensor
space of $H_\cris(M)$ is marked: as in Step~1(b) of the proof of Theorem~\ref{L0146}, it is fixed by the
crystalline realization of the specialized projector, which is the class of an algebraic cycle
(Lemma~\ref{L0039}(i)), so it is a morphism from the unit to that tensor construction on
$\mathrm{sp}\,M$ in $\mathcal C_0(B)$.  So $c\in(u_\cris^{\otimes n})^{-1}\fS(M)$.

(D2) Let $s=\mathrm{cl}_\cris(w)$ be marked in $M_\cris^{\otimes n}$, $w$ a cycle on $\overline B_0^{\,mn}$.  Then
$(\gamma_0'^{\times n})_*w$ is an algebraic cycle on $\overline X_0^{\,n}$ with class
$(\gamma'_{0,\cris})^{\otimes n}s=(u_\cris^{-1})^{\otimes n}s$: the push-forward of an algebraic cycle along
the specialization of a correspondence that is algebraic in characteristic $0$.  So the algebraic classes in
$N_\cris^{\otimes n}$ are exactly the marked ones.  By Lemma~\ref{L0039}(ii), which is (A3) for
$B$, their $\Cp$-span is the space of $H_M$-invariants, and $u_\cris$ is Frobenius-equivariant, so $H_M$
corresponds to the connected Frobenius torus of $N_\cris$.  Duals and Tate twists of $N$ are realized on
powers of $X$ by the transposed correspondences and Poincar\'e duality, so the same holds in every tensor
construction on $N$.

(D3) This is Theorem~\ref{L0040}(1), (3) for $M\in\langle h^1(B)\rangle$ and $u$, degree by
degree, transported by $u$ through (D1) and (D2).
\end{proof}

Theorem~\ref{L0149} concerns only the special fibres.  So if a K3 surface $X'$ over $k_0$ with good
reduction at $v$ and special fibre $\overline X_0$ carries correspondences as in the theorem, with $N$ the
transcendental part, then (D2) for $X'$ gives the Tate conjecture for the corresponding part of all powers
of $\overline X_0$, with no comparison between the markings of $X'$ and of another lift.

\begin{corollary}\label{L0150}
Let $B$ be an abelian surface over $k_0$ with good reduction at a place $v\nmid2$, $X=\mathrm{Km}(B)$, and
assume \textup{(A1)--(A4)} for $B$.  Then $X$ has good reduction at $v$, with $X_0=\mathrm{Km}(B_0)$, and:
all classes of algebraic cycles on all powers of $\overline X_0$ are $k_0$-markings satisfying $\mathrm{Gen}$;
the Tate conjecture holds for all powers of $X_0$; the stabilizer of all of them in $G_X$ corresponds to
$T_X$; and their readings generate a field of transcendence degree $\dim G_X-\dim T_X$.  For
$E_1\colon y^2=x^3-x$, $E_2\colon y^2=x^3+1$, $B=E_1\times E_2$ and $p=5$: $X_0$ has height $2$ and
$\rank\operatorname{NS}(\overline X_0)=18$; in the notation of Theorem~\textup{\ref{L0070}}, $r=1$ and
$e=2$; $\dim G_X=2$ and $\dim T_X=1$; $X_0$ is neither ordinary nor supersingular, and does not satisfy the
hypothesis of Theorem~\textup{\ref{L0061}(2)}; and the transcendence degree is exactly $1$.
\end{corollary}

\begin{proof}
\emph{The model.}  We use the following construction.  (Km) For an abelian scheme $\mathcal B$ of relative
dimension $2$ over $\cO_K$ with $2\in\cO_K^\times$ and $\mathcal B[2]$ constant, blowing up $\mathcal B$ along
$\mathcal B[2]$ and dividing by $-1$ gives a smooth proper scheme over $\cO_K$ whose fibres are the Kummer
surfaces of the fibres of $\mathcal B$.  After an unramified extension $\mathcal B[2]$ is constant, and
$\mathcal X=\mathrm{Km}(\mathcal B)$ has generic fibre $X$ and special fibre $\mathrm{Km}(B_0)$.

\emph{Proof of (Km).}  $\mathcal B$ is projective over $\cO_K$: let $D_K$ be an effective divisor on $\mathcal B_K$ with $\cO(D_K)$
ample and $D$ its closure in the regular scheme $\mathcal B$, an effective Cartier divisor \cite[Tags~0AGA, 0AG0]{Stacks}, flat over
$\cO_K$.  As $\cO(D_K)$ is ample, $K(\cO(D_K))$ is finite \cite[Prop.~8.1]{Mil08}, so $\chi(\cO(D_K))^2=\deg\varphi_{\cO(D_K)}\ne0$
\cite[Thm.~(9.11), p.~131]{EGM}; hence $\chi(\cO(D_0))=\chi(\cO(D_K))\ne0$ \cite[Tag~0B9T]{Stacks}, so $\varphi_{\cO(D_0)}$ is an
isogeny (loc.\ cit., with $\deg\varphi=0$ for a homomorphism that is not an isogeny, the convention of the proof of (9.11),
p.~133), $K(\cO(D_0))$ is finite, and $\cO(D_0)$, which has the non-zero section defining $D_0$, is ample
\cite[Prop.~(2.22), p.~25]{EGM}; so $\cO(D)$ is ample over $\cO_K$ \cite[Tag~0D2S]{Stacks}.  $\mathcal B[2]$ is a disjoint union of
sixteen sections, each smooth over $\cO_K$, so the blow-up $\widetilde{\mathcal B}$ along it is smooth over $\cO_K$
\cite[Tag~0FUT]{Stacks}; its formation commutes with every base change $\cO_K\to\kappa$, because \'etale-locally the pair
$(\mathcal B,\mathcal B[2])$ is the pull-back of $(\mathbf A^2,0)$ by an \'etale map \cite[Tag~0FUE]{Stacks}, blowing up commutes with
flat base change \cite[Tag~0805]{Stacks}, and the blow-up of $\mathbf A^2_{\cO_K}$ at the origin commutes with base change, so the
canonical closed immersion $\mathrm{Bl}_{\mathcal B[2]_\kappa}\mathcal B_\kappa\to\widetilde{\mathcal B}\times_{\cO_K}\kappa$ is an
isomorphism, being one \'etale-locally.  $[-1]$ preserves $\mathcal B[2]$, so it lifts to an involution $\iota_-$ of the
projective $\cO_K$-scheme $\widetilde{\mathcal B}$; every orbit of $\iota_-$ lies in an affine open \cite[Tag~01ZY]{Stacks}, so
the quotient $Y=\widetilde{\mathcal B}/\iota_-$ exists, is separated and of finite type, and $\widetilde{\mathcal B}\to Y$ is finite
\cite[Exp.~V, Prop.~1.8, Cor.~1.5]{SGA1}, so $Y$ is proper.  As $2$ is invertible, $e=\frac12(1+\iota_-^*)$ is an
$\cO_Y$-linear projector of $\pi_*\cO_{\widetilde{\mathcal B}}$ onto $\cO_Y$; hence $\cO_Y$ is a direct summand of a flat
$\cO_K$-module, so $Y$ is flat, and taking invariants commutes with every base change, so the fibres of $Y$ are the
quotients of the fibres of $\widetilde{\mathcal B}$.  Those are the Kummer surfaces of the fibres of $\mathcal B$, which are
smooth \cite[Ch.~1, Example~1.3(iii)]{Huy16}; so $Y$ is smooth over $\cO_K$ \cite[Tag~01V8]{Stacks}.

\emph{The correspondences.}  Let $\beta\colon\widetilde B\to B$ be the blow-up along $B[2]$, $\iota_-$ the lift
of $-1$, and $\pi\colon\widetilde B\to X$ the quotient.  Put $\gamma=\beta_*\pi^*$ and
$\gamma'=\frac12\pi_*\beta^*$.  Since $\pi^*\pi_*=1+\iota_-^*$, $\beta_*\beta^*=1$ and
$\beta_*\iota_-^*\beta^*=[-1]^*$, $\gamma\gamma'=\frac12(1+[-1]^*)$, the projector onto
$H^{\mathrm{even}}(B)$.  The image of $\gamma$ is $[-1]$-invariant and $\gamma'$ kills odd classes, so
$\gamma\gamma'\gamma=\gamma$ and $\gamma'\gamma\gamma'=\gamma'$; hence $\pi_N=\gamma'\gamma$ is a projector,
$\gamma=\gamma\pi_N$, $\gamma'=\pi_N\gamma'$, and $N\cong M=h^{\mathrm{even}}(B)$.  These correspondences
preserve degrees, so $\pi_N$ commutes with the K\"unneth projectors.  The sixteen exceptional curves $E_i$
satisfy $\gamma(E_i)=0$, the image of $\gamma'$ is orthogonal to them, and they are mutually orthogonal with
$E_i^2=-2$; so $1-\pi_N=-\frac12\sum_iE_i\times E_i$ on $H^2$, $\pi_N$ is the identity on $H^0$ and $H^4$, and
$h(X)=N\oplus\mathbb L^{16}$.  All of this is defined over $F$ after enlargement, extends over $\cO_K$, and
specializes to the same construction for $B_0$.

\emph{All algebraic classes.}  An algebraic class on $\overline X_0^{\,n}$ decomposes under
$(\pi_N+\sum_ip_i)^{\otimes n}$, $p_i=-\frac12E_i\times E_i$, into products of classes of exceptional curves
and of algebraic classes in $N$-tensors, the components being the images under correspondences.  The classes
of the exceptional curves are the $\mathrm{BO}$-images of the $k_0$-rational de~Rham classes of the
exceptional curves of $X$ (SP).  So Theorem~\ref{L0149} for $N$ gives the statement for all algebraic
classes on all powers of $\overline X_0$, with $G_{h(X)}$ acting through $G_N$.  The weight torus contributes
one dimension both to $G_N$ and to the Frobenius torus of $N_\cris$, so the degree is $\dim G_X-\dim T_X$.

\emph{The example.}  $E_1$ has good ordinary reduction at $5$: $\#E_1(\F_5)=8$, so $a_5=-2$ and the Frobenius is
$\pi_1=-1\pm2i$.  $E_2$ has good supersingular reduction, $5\equiv2\bmod3$, with $\pi_2^2=-5$.  Over $\F_{25}$ the
Frobenius of $H^1(E_1)\otimes H^1(E_2)(1)$ has the eigenvalues $\alpha=-\pi_1^2/5=(3+4i)/5$ and $\bar\alpha$,
each of multiplicity $2$, and $\alpha$ is not a root of unity.  So $E=\Q(i)$, $r=1$, $e=2$; $5$ splits in $E$,
so $d_0=1$ and $h=2$.  $E_1$ and $E_2$ are not isogenous in characteristic $0$ (different CM fields) nor in
characteristic $5$ (ordinary against supersingular), so $\rank\operatorname{NS}(B)=\rank\operatorname{NS}
(\overline B_0)=2$ and $\rank\operatorname{NS}(X)=\rank\operatorname{NS}(\overline X_0)=18=22-2re$.  The
transcendental Hodge structure $H^1(E_1)\otimes H^1(E_2)$ has CM by $\Q(i,\sqrt{-3})$, so $G_X$ is a torus of
dimension $2$, and $\dim T_X=r=1$.  The degree is $2-1=1$.  The weights $\pm\lambda$ have multiplicity $2$,
so the hypothesis of Theorem~\ref{L0061}(2) fails; $h=2$ is finite and greater than $1$.
\end{proof}

\subsection{The exotic classes}
\label{L0151}

In the setting of \S\ref{L0145} consider the following two statements.

\smallskip
\noindent(KS$_p$) The crystalline class $\iota^{\mathfrak Y}_\cris\in P_\cris(\mathfrak Y)^\vee\otimes
\End(H^1_\cris(A_0))$ is the class of an algebraic cycle with rational coefficients on $\overline
Y_0\times\overline A_0\times\overline A_0$.

\smallskip
\noindent(KS$_p$-ex) For every $\psi$ in a set generating $\Xi(X_0)$ as a monoid, there is a nonzero
algebraic class of weight $\psi$ on a power of $\overline Y_0$ lying in $(\fS_k)_\psi$.

\begin{theorem}\label{L0152}
Under the hypotheses of Theorem~\textup{\ref{L0146}}:
\begin{enumerate}[label=(E\arabic*)]
\item \textup{(KS$_p$)} implies \textup{(KS$_p$-ex)}; \textup{(KS$_p$-ex)} holds if and only if the Tate
  conjecture holds for all powers of $X_0$ and $\mathcal A_k=\fS_k$; and then every finite family of algebraic
  classes is a $k_0$-marking satisfying $\mathrm{Gen}$, the stabilizer of all of them corresponds to $T_X$,
  and their readings generate a field of transcendence degree $\dim G_X-\dim T_X$.
\item \textup{(KS$_p$)} follows from the Hodge conjecture for the single class $\iota'$ on $X'\times A'\times
  A'$, for any lift $(X',A',\iota')$ of $(\overline Y_0,\xi'_0)$ at a point $\tilde s'$ of
  $\widetilde{\mathsf M}_{2d}$ through $s_0$, over the ring of integers of a finite extension of $K_0$, at
  which the pull-back of the universal K3 surface is a scheme, with $X'$, $A'$ and $\iota'$ the Kuga--Satake data
  at a lift of $\tilde s'$ to the cover carrying the Kuga--Satake abelian scheme, through the point of that cover
  over $s_0$ used in the setting (so that $A'$ has special fibre $A_0$), defined over a number field $F'\subset k_0$ whose closure in $\Cp$ is that finite extension;
  when $\mathfrak X'$ is a scheme, the
  lift $X$ itself, at $\tilde s$, is one.  The Tate conjecture for all powers of $X_0$ follows from the Hodge
  conjecture for $\iota'$ at any one lift $(X',A',\iota')$ of $(\overline Y_0,\xi'_0)$ at such a point at which
  the pull-back of the universal K3 surface is a scheme, assuming \textup{(A1)--(A4)} for $A'$.
\item Suppose $\Xi(X_0)\ne0$, and that $\overline Y_0$ has no K3 lift over $k_0$, with good reduction at $v$,
  whose rational transcendental Hodge structure, with its form, is that of a member with complex
  multiplication of the family of double covers of the plane branched along six lines.  Let $\mathcal K_n$
  be the $k_0$-span of the classes on $\overline Y_0^{\,n}$ obtained, by exterior products, permutations,
  pull-backs and push-forwards along projections and intersection products, from: classes of divisors;
  classes of algebraic cycles on $\overline Y_0\times\overline Y_0$; graphs of powers of Frobenius,
  diagonals, points and fundamental classes; specializations (SP) of classes of algebraic cycles on powers of
  one K3 lift of $\overline Y_0$; and specializations of the cycles of \textup{(I3)} on products of two K3
  lifts of $\overline Y_0$.  Then $\mathcal K_n$ has $Z$-weight $0$.  Let $t\in U_E(\Qp)$ with $\psi(t)\notin
  k_0^\times$ for some $\psi\in\Xi$.  Each of the families
  \[
    \text{(m1) }\fS_k,\qquad\text{(m2) }t\cdot\fS_k,\qquad\text{(m3) }(\fS_k)_0
  \]
  contains every $\mathcal K_n$; is stable under the operations above; is the $k_0$-span of a $\Q$-structure,
  consisting of $K_0$-rational classes fixed by a power of Frobenius, on which the Poincar\'e pairing takes
  rational values; and has $\ell$-adic companions with the same pairings and traces.  For (m1) as $\mathcal A_k$,
  \textup{(KS$_p$-ex)} holds; for (m2), the $\Cp$-spans are the spaces of $T_X$-invariants and (m2) is not
  contained in $\fS_k$; for (m3), the $\Cp$-span misses the $T_X$-invariants of nonzero $Z$-weight on some
  power.
\end{enumerate}
\end{theorem}

\begin{proof}
(E1) Let $\upsilon$ be an algebraic cycle on $\overline Y_0\times\overline A_0\times\overline A_0$ with class
$\iota_\cris=\iota^{\mathfrak Y}_\cris$.  The trace form on $\End(h^1(A_0))$ is a morphism of the rigid tensor
category $\mathcal C_0(A)$, so it is given by an algebraic class, and $b$ is algebraic.  So the adjoint
$\iota^t$ of $\iota_\cris$ for $b$ and the trace form is the action of an algebraic correspondence, and
$\iota^t\circ\iota_\cris=\lambda\cdot\mathrm{id}_P$ with $\lambda\in\Q^\times$, the trace form restricted to
$\iota(P)$ being a nonzero rational multiple of $b$ (Step~2 of the proof of Theorem~\ref{L0061}(1)).
So $\iota_\cris^{-1}=\lambda^{-1}\iota^t$ on $M_\cris$ is the action of an algebraic correspondence $\upsilon'$.
For a marked class $s$ on a power of $\overline A_0$, $(\iota_\cris^{-1})^{\otimes n}s$ is the class of the
algebraic cycle $(\upsilon'^{\times n})_*w$ on $\overline Y_0^{\,n}$, $w$ a cycle with class $s$.  So every
marked class with rational coefficients is algebraic; applying the projectors $\pi_\psi$ of (C1), every
$(\fS_k)_\psi$, which is nonzero for $\psi\in\Xi$ (Step~0 of the proof of Theorem~\ref{L0146} and
Theorem~\ref{L0070}(v)), consists of algebraic classes of weight $\psi$.  This gives (KS$_p$-ex).

If (KS$_p$-ex) holds, then $U_\psi\cap k_0\ne0$, so $1\in U_\psi$, for $\psi$ in a set of monoid generators,
hence for all $\psi\in\Xi$ by (C2)(d); so $\Xi^{\mathrm{alg}}=\Xi$, each $U_\psi$ is a line containing $1$,
$U_\psi=k_0$, $\mathcal A_k=\fS_k$, and the Tate conjecture holds by (C2).  The converse holds because the
$(\fS_k)_\psi$ are nonzero.  The last assertion is (C3) with $\Xi^{\mathrm{alg}}=\Xi$ and $a$ trivial.

(E2) If $\iota'$ is the class of an algebraic cycle on $X'\times A'\times A'$, its specialization is an
algebraic cycle on $\overline Y_0\times\overline A_0\times\overline A_0$ with crystalline class
$\mathrm{BO}(\iota'_\dR)=\iota'_\cris$ ((SP) and Corollary~\ref{L0025}), and
$\iota'_\cris=\alpha_{\cris,s_0}^{-1}$ by Theorem~\ref{L0086} at $\tilde s'$, $\widetilde{\mathsf M}_{2d}\otimes W$
being formally smooth at $s_0$ (Lemma~\ref{L0073}; if the residue field $\F_{q'}$ at $\tilde s'$ is larger than
$\F_q$, apply the theorem over $\F_{q'}$ at the closed point $s'_0$ of $\tilde s'$, and use that
$\alpha_{\cris,s'_0}=\alpha_{\cris,s_0}\otimes_WW(\F_{q'})$ under (Fl), by (MP)(c) at the $W$-point $\tilde s_1$ through
$s_0$ of the proof of Theorem~\ref{L0086} and at $\tilde s_1\otimes W(\F_{q'})$, with Lemma~\ref{L0052} for
the models at $\tilde s_1$), and $\alpha_{\cris,s_0}^{-1}=
\iota^{\mathfrak X'}_\cris$ by Step~1 of the proof of Theorem~\ref{L0061}(1); for $\mathfrak Y=\mathfrak X$ compose with the transport $\tau$ of
Lemma~\ref{L0059}, an algebraic correspondence.  At $\tilde s$ the identity is Step~1 itself.  For the
Tate half: in characteristic $0$ the trace form on $\End(h^1(A'))$ and the form $b$ on $P(X')$ are algebraic,
being built from a polarization and the diagonal, so as in (E1) $\iota'^{-1}$ is, up to a rational factor,
the action of the transposed cycle composed with these forms.  Theorem~\ref{L0149}, for $X'$, $B=A'$,
$\gamma$ the class $\iota'$ composed with the algebraic projector onto $P$ and $\gamma'$ that inverse, gives
the Tate conjecture for the $P$-part of all powers of $\overline Y_0$ (the sentence after its proof); the other
K\"unneth parts are spanned by products of the classes of $\xi'_0$, points and fundamental classes.

(E3) \emph{Weight $0$.}  Divisor classes have weight $0$; so do the classes of algebraic cycles on $\overline
Y_0\times\overline Y_0$, these being $T_X$-invariant in degree at most $2$ (Theorem~\ref{L0070}(v));
so do the graphs of Frobenius, the diagonals, points and fundamental classes, which are built from $b^\vee$,
the unit and $\varphi_X$.  A class of an algebraic cycle on a power of one K3 lift $X'$ is a Hodge class, so
its specialization is $Z$-invariant by Proposition~\ref{L0076}.  The cycles of (I3) on products of two
lifts have their classes in degree $2$ on each factor, so their specializations are $T_X$-invariants of
$P\otimes P$ up to classes of divisors and points, of weight $0$.  The listed operations are $Z$-equivariant,
$Z$ fixing $b$, $b^\vee$ and $c_1(\xi'_0)$.  So $\mathcal K_n$ has weight $0$.

\emph{The element $t$.}  $U_E(\Qp)$ acts on $P_\cris(\mathfrak Y)$ through $E\otimes\Qp\subset
\Qp[\varphi_X]$: $K_0$-linearly, commuting with the semilinear Frobenius, by isometries of $b$ (an element of
norm one has adjoint its inverse), and through $Z$ (the paragraph before Proposition~\ref{L0076}).  For
$\psi\in\Xi$ nonzero, $\psi$ is a nontrivial character of the torus $U_E$, so its restriction to the $p$-adic Lie
group $U_E(\Qp)$ has nonzero differential and uncountable image; $k_0$ is countable, so $t$ exists.

\emph{The properties.}  The element $t$ fixes every class of weight $0$ and is a tensor automorphism fixing
$b$, $b^\vee$ and $c_1(\xi'_0)$, so it commutes with the listed operations and preserves the pairings.  So
(m1) and (m2) contain $(\fS_k)_0=\mathcal U^{(2)}$ (Theorem~\ref{L0146}), which contains $\mathcal K_n$ by
the first part and (B1), and so does (m3).  Stability: $\fS_k$ is stable under the operations (proof of
Lemma~\ref{L0065}), hence so are $t\cdot\fS_k$ and, the operations being $Z$-equivariant, $(\fS_k)_0$.
$\Q$-structures: the marked classes with rational coefficients $\fS_\Q$, on which the pairing is rational,
being the realization of a morphism $\mathbf 1\to\mathbf1$ of $\mathcal C_0(A)$; $t\cdot\fS_\Q$, with
$\langle ts,ts'\rangle=\langle s,s'\rangle$; and $\pi_0(\fS_\Q)$, the projector $\pi_0$ onto the
$Z$-invariants being rational (the paragraph before Proposition~\ref{L0076}).  Rationality and
Frobenius: marked classes are $K_0$-rational and fixed by a power of Frobenius, and $t$ is $K_0$-rational and
commutes with Frobenius.  The $\ell$-adic companions: assign to $s\in\fS_\Q$ the class $(\iota_\ell^{\otimes
n})^{-1}s_\ell$; pairings and traces of correspondences agree in all realizations and are invariant under
conjugation by $t$.  Finally, in (m1), $\mathcal A_k=\fS_k$ gives (KS$_p$-ex); in (m2), $U_\psi=k_0\psi(t)$,
so the $\Cp$-spans are the $T_X$-invariants by (C2) and $(t\cdot\fS_k)_\psi\ne(\fS_k)_\psi$; in (m3),
$U_\psi=0$ for $\psi\ne0$, and the $\Cp$-span misses $(\fS_k)_\psi\otimes\Cp\ne0$.
\end{proof}

\begin{remark}\label{L0153}
The second hypothesis of (E3), on lifts with the Hodge structure of a six-lines member, is not used in its
proof: in the explicit form, $\mathcal K_n$ has weight $0$ for
every $\overline Y_0$.  It records where the generators of $\mathcal K_n$ are known to be incomplete.  For
the double plane branched along six lines no three of which meet in a point, there are an abelian variety
and an algebraic cycle on its product with the surface inducing an inclusion of the transcendental lattice
into the second cohomology of the abelian variety \cite[Main Theorem, \S4, p.~20]{Par88}; and whenever a K3
lift of $\overline Y_0$ carries correspondences as in Theorem~\ref{L0149}, the sentence after its
proof gives the Tate conjecture for all powers of $\overline Y_0$, hence, $\Xi(X_0)$ being nonzero, algebraic classes of nonzero weight, outside $\mathcal K_n$.  None of the results \cite{CMH}, \cite{Fu26},
\cite{Goe26d} produces the class of an algebraic cycle on a power of $\overline Y_0$: the first concerns Hodge
classes on CM abelian varieties, the others absolute Hodge classes and Mumford--Tate groups.
\end{remark}

\section{Picard jump at most one}
\label{L0154}

This section treats a K3 surface $X$ with good reduction at an odd prime whose geometric special fibre has
Picard number at most one more than that of $X$.  For such $X$, Theorem~\ref{L0158} proves, under \textup{(A1)--(A4)} and \textup{(A3$'$)} for the abelian variety, the conclusions of
Theorem~\ref{L0061} over a base of any ramification index and at every height, for the Kuga--Satake
abelian variety of Theorem~\ref{L0044}(a) over its own, possibly ramified, base, with no condition on
\textup{(Prim$_v$)}, on $\operatorname{NS}(X_{\overline K})\otimes\Qp$ or on the degree of a polarization, and with no
integral model of a moduli space.  The argument does not compare the line bundles of the special fibre with special
endomorphisms through an integral point.  When the Picard number jumps by one, the primitive Tate classes
that do not come from $X$ form a single line, which carries two $\Q$-structures, one given by line bundles and one
by special endomorphisms; the intersection form takes rational values on both, and on a line this forces the two
structures to agree up to the square root of a rational number (Lemma~\ref{L0156}).  The divisor form needs no
more than this.  The surfaces in the configuration (W1$^\circ$) of Definition~\ref{L0162} have geometric
special fibre of Picard number $2$, so the theorem applies to them (Corollary~\ref{L0165}).
\S\S\ref{L0167} and~\ref{L0170} study the lifting of line bundles through the formal Brauer group
of the universal deformation, and show that such surfaces exist at $p=3$ over an ordinary special fibre
(Proposition~\ref{L0171}).

\subsection{Two rational structures on a line}
\label{L0155}

\begin{lemma}\label{L0156}
Let $\Omega\supset k_0$ be a field, $D_0$ a finite-dimensional $\Omega$-vector space with a symmetric bilinear form
$b$, and $V_1,V_2\subset D_0$ two $\Q$-subspaces such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V_i\otimes_\Q\Omega\to D_0$ is an isomorphism for $i=1,2$;
\item $b$ is $\Q$-valued on $V_1\times V_1$ and on $V_2\times V_2$, and nondegenerate on $D_0$;
\item there is a $\Q$-subspace $V_g\subset V_1\cap V_2$ on which $b$ is nondegenerate, with $\dim V_1-\dim V_g\le1$.
\end{enumerate}
Then $V_1\otimes_\Q k_0=V_2\otimes_\Q k_0$ as $k_0$-subspaces of $D_0$.  More precisely, if $\dim V_1-\dim V_g=1$ and
$n$, $s$ generate the orthogonal complements of $V_g$ in $V_1$ and in $V_2$, then $n=c\,s$ with $c\in\Omega^\times$ and
\[
  c^2=b(n,n)/b(s,s)\in\Q^\times,
\]
so that $V_1\otimes_\Q\Q(c)=V_2\otimes_\Q\Q(c)$, with $\Q(c)=\Q(\sqrt{c^2})$ of degree at most $2$ over $\Q$.
\end{lemma}

\begin{proof}
By (i) and (ii), $b$ is nondegenerate on $V_1$ and on $V_2$ over $\Q$: its Gram matrix in a $\Q$-basis of $V_i$ is a
Gram matrix of $b$ on $D_0$.  By (iii), $V_i=V_g\oplus V_i^\perp$ with $V_i^\perp=\{x\in V_i:b(x,V_g)=0\}$, of
dimension $r=\dim V_1-\dim V_g=\dim V_2-\dim V_g$, the dimensions of $V_1$ and $V_2$ being equal by (i).  If $r=0$,
then $V_1=V_g=V_2$.  Let $r=1$, and write $V_1^\perp=\Q n$, $V_2^\perp=\Q s$.  In $D_0$ the orthogonal complement of
$V_g\otimes\Omega$ is a line, $b$ being nondegenerate on $D_0$ and on $V_g\otimes\Omega$, and it contains $n$ and $s$,
which are nonzero by (i).  So $n=c\,s$ with $c\in\Omega^\times$, and $b(n,n)=c^2b(s,s)$.  Here $b(n,n)\ne0$, since $b$
is nondegenerate on $V_1=V_g\oplus\Q n$ and $n\perp V_g$; so $b(s,s)\ne0$, and $c^2=b(n,n)/b(s,s)\in\Q^\times$ by (ii).
Hence $c$ is algebraic over $\Q$, and since $k_0$ is algebraically closed in $\Omega$, $c\in k_0^\times$; and
$V_1\otimes\Q(c)=(V_g\otimes\Q(c))\oplus\Q(c)\,n=(V_g\otimes\Q(c))\oplus\Q(c)\,s=V_2\otimes\Q(c)$.
\end{proof}

\subsection{The divisor form when the Picard number jumps by at most one}
\label{L0157}

\emph{Setting.}  In \S\S\ref{L0157} and~\ref{L0161}, $p$ is odd, and $X$, $F$, $K=F_v$, of any
ramification index $e$, the smooth proper scheme model $\mathfrak X$ over $\cO_K$, $N=\operatorname{NS}(X_{\overline K})$
and the injective isometry $\mathrm{sp}\colon N\to\operatorname{NS}(\overline X_0)$ are as in the setting of
\S\ref{L0088}.  Put $\rho=\rank N$ and $\bar\rho=\rank\operatorname{NS}(\overline X_0)$; we call
$j=\bar\rho-\rho\ge0$ the \emph{Picard jump}.  Let $\xi$ be a polarization of $X$, and let $\xi_0$, $P$, $P_\cris$,
$\varphi_X$, $G_X$ and $T_X$ be as in \S\ref{L0043}; $b$ is the cup-product form on $P_\cris$.  Put
\[
  N_{\mathrm{prim}}=\{D\in\operatorname{NS}(\overline X_0)_\Q:D\cdot\xi_0=0\},\qquad
  N_{\mathrm{gen}}=\mathrm{sp}\bigl(N_\Q\cap\xi^\perp\bigr)\subset N_{\mathrm{prim}},
\]
so that $\dim N_{\mathrm{prim}}=\bar\rho-1$, $\dim N_{\mathrm{gen}}=\rho-1$ and
$\dim N_{\mathrm{prim}}-\dim N_{\mathrm{gen}}=j$, since $\xi_0^2=\xi^2\ne0$ and $\mathrm{sp}$ is an isometry.

Let $A$ and $\iota\colon P\hookrightarrow\End(h^1(A))$ be as in Theorem~\ref{L0044}(a), and let $K'$ be a finite
extension of $K$ over which $A$ has a good model $\mathcal A$.  More generally, $A$ may be any abelian variety over
$k_0$ and $\iota$ any motivated embedding of $P$ into $\End(h^1(A))$ such that $\ker(G_A\to G_X)$ is central in $G_A$:
the paragraphs \emph{Good reduction of $A$} and \emph{The comparison point} of the proof of
Theorem~\ref{L0044}(a) use about $(A,\iota)$ only these two properties.  Base-change $\mathfrak X$ to
$\cO_{K'}$; by Lemma~\ref{L0052} this changes neither $\mathrm{BO}_{\mathfrak X}$, nor $\iota_\cris$, nor the
markings and their readings.  Enlarge the residue field (Lemma~\ref{L0051}(3)) so that the classes of
$\operatorname{NS}(\overline X_0)$ and the finitely many classes of cycles spanning $\Hom_{\mathcal C_0(A)}(\mathbf
1,\mathrm{sp}\,M)$ below are defined over it, and write $\F_q$, $K_0=W(\F_q)[1/p]$ for the residue field of $K'$ and
its unramified subfield.  Let $M=\iota(P)$, cut out of $\End(h^1(A))$ by a Hodge projector $e$
(Definition~\ref{L0038}), and let $\iota_\cris\colon P_\cris\to\End(H^1_\cris(A_0/W(\F_q)))[1/p]$ be the
$K_0$-linear Frobenius-equivariant map of Theorem~\ref{L0044}(a), with
$\iota_\cris\circ\mathrm{BO}_{\mathfrak X}=\mathrm{BO}_{\mathcal A}\circ\iota_\dR$ and image $H_\cris(M)$.  Put
\[
  \fS_{\mathrm{id}}=\omega_\cris\bigl(\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)\bigr),\qquad
  \fS_{X,\mathrm{id}}=\iota_\cris^{-1}\bigl(\fS_{\mathrm{id}}\bigr)\subset P_\cris,\qquad
  D=P_\cris\otimes_{K_0}\Cp,
\]
where $\fS_{\mathrm{id}}$ is the part of the abelian marking $\fS(M)$ of Definition~\ref{L0038} for the
identity construction; it lies in $H_\cris(M)$, since $\omega_\cris(f)=e_\cris\,\omega_\cris(f)$ for
$f\in\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$ (Lemma~\ref{L0039}(i)).  Finally $D^{T_X}$ is the space of
$T_X$-invariants of $D$.

\begin{theorem}\label{L0158}
In the setting above, suppose that $\rho(\overline X_0)-\rho(X_{\overline K})\le1$.  Let $A$, $\iota$ and $K'$ be as
there, and assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for $A$ over $\cO_{K'}$.  Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $c_{1,\cris}(N_{\mathrm{prim}})$ and $\fS_{X,\mathrm{id}}$ have the same $k_0$-span in $D$.  If $j=1$, $n_0$
  generates the orthogonal complement of $N_{\mathrm{gen}}$ in $N_{\mathrm{prim}}$ and $s$ that of
  $c_{1,\cris}(N_{\mathrm{gen}})$ in $\fS_{X,\mathrm{id}}$, then $c_{1,\cris}(n_0)=c\,s$ with $c\in k_0^\times$ and
  $c^2=n_0^2/b(s,s)\in\Q^\times$.
\item The conclusion \textup{(1)} of Theorem~\textup{\ref{L0061}} holds for $X$, with the notation of
  \S\textup{\ref{L0060}} formed for $\xi$, $A$, $\iota$ and the model $\mathfrak Y=\mathfrak
  X\otimes\cO_{K'}$: the crystalline Chern classes of the line bundles on $\overline X_0$ form a $k_0$-marking of
  $h^2(X)(1)$, and their readings, through $\mathrm{BO}_{\mathfrak X}$, generate over $k_0$ a field of transcendence
  degree $\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$.
\item If the nonzero weights of $T_X$ on $P_\cris$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of multiplicity one,
  with $\lambda_1,\dots,\lambda_m$ linearly independent, then the conclusion \textup{(2)} of
  Theorem~\textup{\ref{L0061}} holds for $X$, with the same notation.
\end{enumerate}
No hypothesis is made on \textup{(Prim$_v$)}, on $N\otimes\Qp$, on the height of $\overline X_0$, on the degree of a
polarization, or on $e$.
\end{theorem}

Part~(1) uses (A1), (A3) in degree one, (A3$'$) and (A4) for $A$, and not (A2).  Besides these, the proof uses
Theorem~\ref{L0044}(a), Theorem~\ref{L0040}(1), (3), Lemma~\ref{L0039}(ii), Corollary~\ref{L0033} and
Proposition~\ref{L0036}, the Tate conjecture for the special fibre $X_0$ \cite[Thm.~1]{MP15} (on its proof see
\cite[Rem.~6.10]{IIK21}), (KM), and Lemma~\ref{L0058}(i), (iii).  It uses no integral model of a moduli
space or of a Shimura variety, and no theorem on good reduction or on Hecke orbits.  The hypothesis that $p$ is odd
enters only through the Tate conjecture for $X_0$, and the hypothesis on the Picard jump only through
Claim~5 of the proof.

\begin{proof}
We apply Lemma~\ref{L0156} with $\Omega=\Cp$, $D_0=D^{T_X}$, $V_1=c_{1,\cris}(N_{\mathrm{prim}})$,
$V_2=\fS_{X,\mathrm{id}}$, $V_g=c_{1,\cris}(N_{\mathrm{gen}})$ and $b$ the $\Cp$-bilinear extension of the cup-product
form, after checking its hypotheses in Claims~1--5.

\emph{Claim 1: $b$ is $\Q$-valued on $V_1$ and on $V_2$.}  On $V_1$, the crystalline pairing of two classes of line
bundles is their intersection number (Lemma~\ref{L0058}(i)).  On $V_2$, put $b_M=b\circ(\iota^{-1}\otimes
\iota^{-1})\colon M\otimes M\to\mathbf 1$, a motivated morphism, hence a generic Hodge tensor of $A$ ((Mot)(i)).  By
(A4), $\mathrm{sp}(b_M)\colon\mathrm{sp}\,M\otimes\mathrm{sp}\,M\to\mathbf 1$ is a morphism of $\mathcal C_0(A)$, and
$\omega_\cris(\mathrm{sp}\,b_M)=\mathrm{BO}_{\mathcal A}\circ b_{M,\dR}\circ\mathrm{BO}_{\mathcal A}^{-1}$.  Conjugating
$b_M\circ(\iota\otimes\iota)=b$ by the comparisons, which are compatible with cup products ((cris)(b), (c), (dR)(b)),
and using $\iota_\cris\circ\mathrm{BO}_{\mathfrak X}=\mathrm{BO}_{\mathcal A}\circ\iota_\dR$, gives
$\omega_\cris(\mathrm{sp}\,b_M)\circ(\iota_\cris\otimes\iota_\cris)=b$ on $P_\cris$.  For
$s_1,s_2\in\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$, the composite $\mathrm{sp}(b_M)\circ(s_1\otimes s_2)$ lies in
$\End_{\mathcal C_0(A)}(\mathbf 1)=\Q$, the endomorphisms of the unit object being the rational multiples of the
identity (as in the proof of Lemma~\ref{L0067}); so $b(\iota_\cris^{-1}\omega_\cris s_1,\iota_\cris^{-1}
\omega_\cris s_2)\in\Q$.

\emph{Claim 2: $V_1\otimes_\Q\Cp\to D^{T_X}$ is an isomorphism.}  The intersection form on
$\operatorname{NS}(\overline X_0)_\Q$ has signature $(1,\bar\rho-1)$ by the Hodge index theorem \cite[Thm.~V.1.9]{Har77},
and $\xi_0^2>0$, so it is negative definite on $N_{\mathrm{prim}}$.  With Claim~1, the Gram matrix of $b$ in a
$\Q$-basis of $V_1$ is invertible, so $V_1\otimes_\Q\Cp\to D$ is injective and $b$ is nondegenerate on $V_1$.  A class
of a line bundle defined over $\F_{q^r}$ is fixed by $\varphi_X^r$ (Lemma~\ref{L0058}(iii)), hence by the
Zariski closure of the powers of $\varphi_X^r$, which contains $T_X$; so $V_1\subset D^{T_X}$.  The endomorphism
$\varphi_X$ is semisimple with algebraic eigenvalues (proof of Theorem~\ref{L0044}(b)), and $T_X$ is the torus with
character group $\Lambda/\Lambda_{\mathrm{tors}}$, $\Lambda$ the group generated by the eigenvalues (proof of
Theorem~\ref{L0044}(c)); so $D^{T_X}$ is the sum of the eigenspaces of $\varphi_X$ whose eigenvalue is a root of
unity, and $\dim D^{T_X}$ is the number of such eigenvalues on $P_\cris$, counted with multiplicity.  By (KM) this is
the corresponding number for $q^{-1}$ times the $q$-Frobenius on $H^2(\overline X_0,\Q_\ell)$, $\ell\ne p$, minus the
eigenvalue $1$ of the class of $\xi_0$.  Frobenius acts semisimply on $H^2(\overline X_0,\Q_\ell)$ \cite[Ch.~17,
Rem.~3.6(ii)]{Huy16}; so by the Tate conjecture for $X_0\otimes\F_{q^r}$ for every $r$ \cite[Thm.~1]{MP15}, in the form
\cite[Ch.~17, Prop.~3.5]{Huy16}, the multiplicity of the eigenvalue $1$ of $q^{-r}$ times the $q^r$-Frobenius is
$\rank\operatorname{NS}(X_0\otimes\F_{q^r})$, which is $\bar\rho$ for $r$ divisible enough.  So $\dim D^{T_X}=\bar\rho-1=
\dim V_1$.

\emph{Claim 3: $V_2\otimes_\Q\Cp\to D^{T_X}$ is an isomorphism.}  By Lemma~\ref{L0039}(ii) for the identity
construction, which is (A3) for the object $\mathrm{sp}\,M$ cut out by $e_0=\mathrm{sp}(e)$ (A4), transported by
$\theta$, $\fS_{\mathrm{id}}\otimes_\Q\Cp$ is the space of $H_M$-invariants of $H_\cris(M)\otimes\Cp$.  In degree one
the dimension count behind this is Tate's theorem (T), (T$'$), moved to crystalline cohomology by (KM), as in
Step~(2a) of the proof of Theorem~\ref{L0061}(1); the input that makes $e_\cris$ preserve the $\Q$-structure
given by the morphisms of $\mathcal C_0(A)$ is (A4) for the Hodge class $e$, Tate's theorem alone giving only a
$\Qp$-subspace.  The map $\iota_\cris$ is Frobenius-equivariant over the common residue field, at any ramification
(Theorem~\ref{L0044}(a)), so it carries $T_X$ onto $H_M=\rho_M(H_A)$ (Theorem~\ref{L0044}(c) and its proof).
Hence $V_2\otimes_\Q\Cp\to D$ is injective with image $D^{T_X}$.

\emph{Claim 4: $V_g\subset V_2$, and $b$ is nondegenerate on $V_g$.}  Let $L\in N$ with $L\cdot\xi=0$, a line bundle
over $F$ after enlarging $F$, and $K'$ with it, which changes neither $\mathrm{BO}_{\mathfrak X}$ nor $\iota_\cris$
(Lemma~\ref{L0052}).  Its class $\mathrm{cl}(L)\colon\mathbf 1\to P$ is algebraic, so $f_L=\iota\circ
\mathrm{cl}(L)$ is a Hodge class in $\End(h^1(A))$, that is an element of $\End^0(A)$, with $e\circ f_L=f_L$.  By (A4),
$\mathrm{sp}(f_L)$ is a morphism $\mathbf 1\to\End(h^1(A_0))$ of $\mathcal C_0(A)$ with $e_0\circ\mathrm{sp}(f_L)=
\mathrm{sp}(f_L)$, $\mathrm{sp}$ being a tensor functor, so $\mathrm{sp}(f_L)\in\Hom_{\mathcal C_0(A)}(\mathbf
1,\mathrm{sp}\,M)$, and $\omega_\cris(\mathrm{sp}\,f_L)=\mathrm{BO}_{\mathcal A}(f_{L,\dR})$.  (It is the reduction of the
endomorphism $f_L$: both have crystalline realization $\mathrm{BO}_{\mathcal A}(f_{L,\dR})$, and $\omega_\cris$ is
faithful by (A3$'$).)  The line bundle $L$ extends to the regular scheme $\mathfrak X\otimes\cO_{K'}$, with restriction
$\mathrm{sp}\,L$, and $\mathrm{BO}_{\mathfrak X}(c_{1,\dR}L)=c_{1,\cris}(\mathrm{sp}\,L)$ by (BO).  So
$\iota_\cris(c_{1,\cris}(\mathrm{sp}\,L))=\mathrm{BO}_{\mathcal A}(\iota_\dR\,c_{1,\dR}L)=\omega_\cris(\mathrm{sp}\,f_L)
\in\fS_{\mathrm{id}}$.  Finally $b$ is negative definite on $N_{\mathrm{gen}}$, as on $N_{\mathrm{prim}}$.

\emph{Claim 5.}  $\dim V_1-\dim V_g=(\bar\rho-1)-(\rho-1)=j\le1$, and $b$ is nondegenerate on $D^{T_X}=V_1\otimes\Cp$ by
Claim~2.

\emph{Proof of (1).}  Lemma~\ref{L0156} gives $V_1\otimes k_0=V_2\otimes k_0$ in $D$, and, if $j=1$,
$c_{1,\cris}(n_0)=c\,s$ with $c^2=n_0^2/b(s,s)\in\Q^\times$.

\emph{Proof of (2).}  These are Steps~3 and~4 of the proof of Theorem~\ref{L0061}(1), with (1) in place of
Step~2.  Since $\xi_0^2\ne0$, $\operatorname{NS}(\overline X_0)_\Q=\Q\xi_0\oplus N_{\mathrm{prim}}$.  The class $c_{1,\cris}(\xi_0)=\mathrm{BO}_{\mathfrak X}(c_{1,\dR}(\xi))$ is the image of a
$k_0$-rational class fixed by $G_{h^2(X)(1)}$, which acts on $h^2(X)(1)=\Q\xi\oplus P$ through $G_X$.  By (1), every
element of $V_1$ is a $k_0$-linear combination of classes of $\fS_{X,\mathrm{id}}$.  By
Theorem~\ref{L0040}(1), (3) for $M$ and the isomorphism $\iota\colon P\to M$, every finite family of classes
of $\fS_{X,\mathrm{id}}$, with coefficients in $k_0$, is a $k_0$-marking satisfying $\mathrm{Gen}$, $k_0$-linear
combinations being allowed (Corollary~\ref{L0033}, Proposition~\ref{L0036}); this is where (A2) is used.
Adjoining the $G_X$-fixed $k_0$-rational vector $c_{1,\dR}(\xi)$ changes neither the orbit nor its genericity.  So the
crystalline Chern classes of the line bundles on $\overline X_0$ form a $k_0$-marking of $h^2(X)(1)$.  By
Lemma~\ref{L0030}, their readings generate a field of transcendence degree $\dim G_X-\dim
\operatorname{Stab}_{G_X}(\mathcal W)$, where the family $\mathcal W$ of the attached $k_0$-rational vectors
(Lemma~\ref{L0032}(2)) has, by (1), the same $k_0$-span as the vectors $\omega_0(s)$, $s\in\Hom_{\mathcal
C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$, together with $c_{1,\dR}(\xi)$.  By (A3) (Lemma~\ref{L0039}(ii)), the vectors
$\omega_0(s)$ span $P^{H_X}$, and $G_X$ fixes $c_{1,\dR}(\xi)$; so the stabilizer is
$\operatorname{Fix}_{G_X}(P^{T_X})$.  By Lemma~\ref{L0052}, $\mathrm{BO}_{\mathfrak X\otimes\cO_{K'}}=\mathrm{BO}_{\mathfrak
X}\otimes K'$, and the readings, coordinates in $k_0$-bases, are those through $\mathrm{BO}_{\mathfrak X}$.

\emph{Proof of (3).}  The paragraph \emph{Classes on powers as tensors} before Theorem~\ref{L0061}, the
proofs of Lemmas~\ref{L0064}, \ref{L0065}, \ref{L0066} and~\ref{L0067}, and the proof of
Theorem~\ref{L0061}(2), apply to $A$, $\iota$ and $\mathfrak Y=\mathfrak X\otimes\cO_{K'}$ over $\cO_{K'}$, with
two changes.  In Lemma~\ref{L0065}, the classes (U1) lie in the $k_0$-span of the marked classes by (1) and the
proof of (2) above, in place of Step~2 of the proof of Theorem~\ref{L0061}(1).  In Lemma~\ref{L0066}, the
space $P_0=P_\cris^{T_X}$ is spanned over $\Cp$ by classes of primitive divisors by Claim~2.  The other steps use about
$(A,\iota)$ only (A1)--(A4), the Frobenius-equivariance of $\iota_\cris$ over the common residue field
(Theorem~\ref{L0044}(a)) and Corollary~\ref{L0025}, Theorem~\ref{L0040}(1), (3),
Lemma~\ref{L0039} and Lemma~\ref{L0052}, which hold for every such pair over $\cO_{K'}$ of any
ramification; and Lemma~\ref{L0067} uses in addition (A3) in all tensor degrees and (A4) for the Poincar\'e
pairings.
\end{proof}

\begin{proposition}\label{L0159}
In Theorem~\textup{\ref{L0158}}, assume in addition \textup{(A4$'$)} for $A$.  Then the scalar $c$ of
Theorem~\textup{\ref{L0158}(1)} lies in $\Q^\times$, so that
\[
  c_{1,\cris}(N_{\mathrm{prim}})=\fS_{X,\mathrm{id}}\qquad\text{as $\Q$-subspaces of }P_\cris.
\]
This holds for every pair $(A,\iota)$ as in Theorem~\textup{\ref{L0158}}, over a base of any ramification index.
The argument fixes the scalar up to sign in the crystalline and in each $\ell$-adic realization separately; no relation
between these signs is asserted.
\end{proposition}

\begin{proof}
If $j=0$ there is nothing to prove: $V_1=V_g\subset V_2$, and the dimensions agree.  Let $j=1$, with $n_0$, $s$ and $c$ as
in Theorem~\ref{L0158}(1), and $r=c^2=n_0^2/b(s,s)\in\Q^\times$.

\emph{$r$ is a square in $\Qp$.}  Work in $P_\cris\otimes_{K_0}\breve K_0$, $\breve K_0=W(\Fpbar)[1/p]$, with the
$\sigma$-semilinear Frobenius $\varphi$ of $H^2_\cris(1)$, of weight $0$.  The class $c_{1,\cris}(n_0)$ is fixed by
$\varphi$, $n_0$ being the class of a line bundle defined over $\F_q$, whose pull-back by the absolute Frobenius is its
$p$-th power.  The vector $s$ is $\iota_\cris^{-1}(\omega_\cris f)$ for some $f\in\Hom_{\mathcal C_0(A)}(\mathbf
1,\mathrm{sp}\,M)$, which is an element of $\End^0(A_0)$ by the argument of Step~(2a) of the proof of
Theorem~\ref{L0061}(1) (it uses about $A$ only (A1), (A3), (T), (T$'$) and (KM)); its crystalline realization
$f^*$ commutes with $\varphi$, and $\iota_\cris=\beta^{-1}\circ D_\cris(\iota_p)\circ\beta$ commutes with $\varphi$
(proof of Corollary~\ref{L0025}).  So $s$ is fixed by $\varphi$.  Both $c_{1,\cris}(n_0)$ and $s$ lie in the
$K_0$-space $P_\cris$, so $c\in K_0$; and $\varphi(c\,s)=\sigma(c)\,s$ gives $\sigma(c)=c$, so $c\in\Qp$.

\emph{$r$ is a square in $\Q_\ell$ for every prime $\ell\ne p$.}  The map $\iota_\ell\colon P_\ell(X_{\overline K})\to
\End(H^1_\ell(A_{\overline K}))$ is Galois-equivariant over $F$, after enlarging $F$, and both sides are unramified at $v$;
so by smooth and proper base change (ST) it specializes to a Frobenius-equivariant isometric embedding
$\bar\iota_\ell\colon P_\ell(\overline X_0)\to\End(H^1_\ell(\overline A_0))$, with image the specialization of $M_\ell$, the
forms being $b$ and $\omega_\ell(\mathrm{sp}\,b_M)$ (A4$'$).  By (A3$'$), the invariants of the Frobenius torus in that
image are $E_\ell=\omega_\ell(\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M))\otimes\Q_\ell$, of dimension $\bar\rho-1$ with
a rational Gram matrix, and, as in Claim~4 of the proof of Theorem~\ref{L0158} with (A4$'$),
$\bar\iota_\ell(c_{1,\ell}(\mathrm{sp}\,L))=\omega_\ell(\mathrm{sp}\,f_L)$ for $L\in N\cap\xi^\perp$.  In $E_\ell$ the
orthogonal complement of the classes $\omega_\ell(\mathrm{sp}\,f_L)$ is a line.  It contains $\omega_\ell(f)$, since the
rational number $\mathrm{sp}(b_M)\circ(f\otimes\mathrm{sp}\,f_L)$ is $0$, being $0$ in the crystalline realization; and it
contains $\bar\iota_\ell(c_{1,\ell}(n_0))$, which is a Tate class orthogonal to $c_{1,\ell}(N_{\mathrm{gen}})$, the
$\ell$-adic pairing of classes of line bundles being their intersection number.  So $\bar\iota_\ell(c_{1,\ell}(n_0))=
c_\ell\,\omega_\ell(f)$ with $c_\ell\in\Q_\ell^\times$, and $c_\ell^2=n_0^2/b(s,s)=r$, since $\omega_\ell(\mathrm{sp}\,b_M)
(\omega_\ell f,\omega_\ell f)$ is the rational number $\mathrm{sp}(b_M)\circ(f\otimes f)=b(s,s)$.

\emph{Conclusion.}  So $r$ has even valuation at every prime, and $r=\pm m^2$ with $m\in\Q^\times$.  If $r=-m^2$, then
$-1$ would be a square in $\Q_2$, which it is not ($p$ being odd, $\ell=2$ is allowed above).  So $r=m^2$ and $c=\pm m\in
\Q^\times$.  Hence $\Q\,c_{1,\cris}(n_0)=\Q\,s$, and $V_1=V_2$.
\end{proof}

\begin{remark}\label{L0160}
Ito, Ito and Koshikawa identify the primitive crystalline cohomology of the special fibre with a sub-$F$-crystal of
the crystal of special endomorphisms of the Kuga--Satake abelian scheme at integral points of the smooth locus of the moduli space of
quasi-polarized K3 surfaces, over totally ramified bases \cite[\S6.2, Prop.~6.4]{IIK21}.  Theorem~\ref{L0158} uses no
integral point; it obtains the equality of $k_0$-spans from the hypothesis that the Picard number jumps by at most
one.  Lazda and Skorobogatov treat, in characteristic $p$, the Kuga--Satake abelian variety of a primitively polarized
K3 surface that is not superspecial, with its crystalline and $\ell$-adic embeddings and an injection of its special
endomorphisms into the orthogonal of the polarization in the Picard group, the rational form of
\cite[Thm.~4.17(4)]{MP15} \cite[Thms.~3.1, 3.2]{LS25}; Theorem~\ref{L0158} concerns the reduction of an abelian
variety in characteristic $0$, compared with the K3 surface through the Berthelot--Ogus isomorphisms, and makes no
primitivity hypothesis on the specialization of the polarization.  Andr\'e's Main Lemma \cite[Main Lemma~1.7.1(ii),
p.~210]{And96MA} identifies, $\Gal(\overline K/K')$-equivariantly, the even Clifford algebra of the primitive $\ell$-adic
cohomology of the K3 surface with an algebra of $\ell$-adic endomorphisms of the Kuga--Satake abelian variety over a
number field.  Shankar, Shankar, Tang and Tayou use it, in the proof of their theorem on jumps of Picard ranks, to attach
to a special endomorphism of the reduction of the Kuga--Satake abelian variety a line bundle on the reduction of the K3
surface, orthogonal to the specialization of the Picard group \cite[\S9.1, p.~42]{SSTT}.  When the Picard number jumps by at most one,
Theorem~\ref{L0158} and Proposition~\ref{L0159}, under their hypotheses on $A$, compare the two sides in
crystalline cohomology over the base of $A$, which may be ramified: the classes of primitive line bundles of the
reduction and the crystalline realizations of the special endomorphisms have the same $k_0$-span, and the same
$\Q$-span.  Ancona and Fr\u{a}\c{t}il\u{a} observe that a
Galois-invariant $\ell$-adic line spanned by an irrational combination of the classes of two line bundles contains no
class of a line bundle, because intersection numbers of line bundles are rational \cite[\S1.1]{AF25};
Lemma~\ref{L0156} is the corresponding positive statement, that two $\Q$-forms of one line on which the form takes
rational values differ by the square root of a rational number.  Huang attaches to the line of extra Tate classes at a
prime of Picard jump one a rational square class, determined by the intersection form \cite[\S5.3]{Hua26};
in Proposition~\ref{L0159} the line carries two rational structures, one from line bundles and one from special
endomorphisms, and the proof shows that they give the same square class, $n_0^2\equiv b(s,s)$ modulo squares, which
identifies the two lines.
\end{remark}

\subsection{Picard number two, and the configuration (W1\texorpdfstring{$^\circ$}{o})}
\label{L0161}

\begin{definition}\label{L0162}
In the setting of \S\ref{L0157} ($p$ odd), we say that $X$ is \emph{in the corner} \textup{(W1$^\circ$)} if
\textup{(Prim$_v$)} fails, $N\otimes\Qp$ represents no $p$-adic unit, $\overline X_0$ has finite height $h<10$,
$\rho(\overline X_0)=2$, and $\operatorname{NS}(\overline X_0)\otimes\Qp$ is isometric to $p$ times the anisotropic
unimodular plane over $\Qp$.
\end{definition}

So for $X$ in the corner, neither Theorem~\ref{L0106} nor Theorem~\ref{L0123} applies, $\overline X_0$
is not supersingular, and $\operatorname{NS}(\overline X_0)\otimes\Qp$ represents no $p$-adic unit
(fact~(b) in the proof of Lemma~\ref{L0118}).

\begin{lemma}\label{L0163}
Let $X_0$ be an ordinary K3 surface over $\F_q$, and $Q(x)\in\Q[x]$ the product of the factors $x-\alpha$, with
multiplicity, over the eigenvalues $\alpha$ of $q^{-1}$ times the $q$-Frobenius on $H^2(\overline X_0,\Q_\ell)$,
$\ell\ne p$, that are not roots of unity.  Then $Q$ is irreducible over $\Q$, and every multiplicative relation
$\prod_\alpha\alpha^{n_\alpha}\in\mu_\infty$ among its roots has $n_\alpha=n_{1/\alpha}$ for every $\alpha$.  So, for $X$
with ordinary reduction $X_0$, the nonzero weights of $T_X$ on $P_\cris$ are $\pm\lambda_1,\dots,\pm\lambda_m$, $m=(\deg
Q)/2$, each of multiplicity one, with $\lambda_1,\dots,\lambda_m$ linearly independent: the hypothesis of
Theorem~\textup{\ref{L0061}(2)}, and of Theorem~\textup{\ref{L0158}(3)}, holds whenever the reduction is
ordinary, whatever $\rho(\overline X_0)$ is.
\end{lemma}

\begin{proof}
We use the following facts.  The eigenvalues $\alpha$ are algebraic, their characteristic polynomial has rational
coefficients, they have absolute value $1$ in every complex embedding, and the multiset of them is stable under
$\alpha\mapsto1/\alpha$ (KM), \cite{Del74W}, by Poincar\'e duality; $q\alpha$ and $q/\alpha$ are eigenvalues of the
$q$-Frobenius on $H^2$, hence algebraic integers, so $\alpha$ is a unit at every finite place not above $p$.  An algebraic
number that is a unit at every finite place and of absolute value $1$ at every infinite place is a root of unity
(Kronecker).  Let $v_0$ be the valuation of $k_0\subset\Cp$ with $v_0(q)=1$.  The surface $X_0$ is ordinary, so the
Newton polygon of the Frobenius on $H^2_\cris$ is its Hodge polygon \cite[Lemma~1.3]{Nyg83}, with slopes $0$, $1$, $2$ of
multiplicities $1$, $20$, $1$; by (KM), exactly one eigenvalue $\alpha_-$ has $v_0(\alpha_-)=-1$, exactly one,
$\alpha_+=1/\alpha_-$, has $v_0(\alpha_+)=1$, and the others have $v_0=0$.  The eigenvalues $\alpha_\pm$ are not roots of
unity, so they are simple roots of $Q$.

\emph{$Q$ is irreducible.}  Let $Q_1$ be the irreducible factor with $Q_1(\alpha_-)=0$.  For a complex embedding $\iota$,
$\iota(\alpha_+)$ is the complex conjugate of $\iota(\alpha_-)$, so $\alpha_+$ is a Galois conjugate of $\alpha_-$ and
$Q_1(\alpha_+)=0$.  Let $\beta$ be a root of $Q$ whose irreducible factor $Q_2$ is not $Q_1$.  Every conjugate of $\beta$ is
a root of $Q_2$, hence not $\alpha_\pm$, and has $v_0=0$; so $\beta$ is a unit at every place above $p$, hence a root of
unity by the facts above, which contradicts the definition of $Q$.  So every root of $Q$ is a root of $Q_1$, and since
$\alpha_-$ is a simple root of $Q$, $Q=Q_1$.

\emph{Relations.}  Let $R$ be the set of roots of $Q$, distinct and permuted transitively by $G=\Gal(k_0/\Q)$, and
$\prod_{\beta\in R}\beta^{n_\beta}=\omega\in\mu_\infty$.  For $\tau\in G$, $0=v_0(\tau\omega)=\sum_\beta n_\beta
v_0(\tau\beta)=-n_{\tau^{-1}\alpha_-}+n_{\tau^{-1}\alpha_+}$, and $\tau^{-1}\alpha_+=1/(\tau^{-1}\alpha_-)$.  By
transitivity, $n_\beta=n_{1/\beta}$ for every $\beta$.

\emph{Weights.}  So the relations among the roots are generated by $\beta\cdot(1/\beta)=1$.  Choose one root $\beta_i$ in
each pair $\{\beta,1/\beta\}$.  The characters $\lambda_i$ of $T_X$ given by the $\beta_i$ (proof of
Theorem~\ref{L0044}(c)) are linearly independent, the nonzero weights are $\pm\lambda_i$, and two distinct roots give
distinct weights, since $\beta/\beta'\in\mu_\infty$ would be a relation with $n_\beta=1\ne n_{1/\beta}$.  The multiplicity
of each weight is one, $Q$ being separable.
\end{proof}

At ordinary reduction, the span statement~(2)(b) of Theorem~\ref{L0061}, which concerns the special fibre
alone, is known by a theorem of Zarhin (Remark~\ref{L0063}).

\begin{lemma}\label{L0164}
Let $q$ be a power of $p$, and $\Psi\in\Z[t]$ monic and irreducible of degree $2m\ge4$ with
$t^{2m}\Psi(q^2/t)=q^{2m}\Psi(t)$, such that $\beta/q$ is not a root of unity for a root $\beta$ of $\Psi$.  If the
Galois group of $\Psi$ contains a transposition, then every relation $\prod_\beta(\beta/q)^{n_\beta}\in\mu_\infty$ among
the roots of $\Psi$ has $n_\beta=n_{q^2/\beta}$ for every $\beta$.  The Galois group contains a transposition if, for
some prime $\ell$, $\Psi$ modulo $\ell$ is separable, with exactly one irreducible factor of degree $2$ and all its
other irreducible factors of odd degree.
\end{lemma}

\begin{proof}
Let $R$ be the set of roots, $G$ the Galois group, and $\iota(\beta)=q^2/\beta$, an involution of $R$ commuting with
$G$; it has no fixed point, since $\beta^2=q^2$ would give a rational root.  Let $\tau=(\beta\,\beta')\in G$ be a
transposition.  Then $\tau(\iota\beta)=\iota(\tau\beta)=\iota\beta'$.  If $\beta'\ne\iota\beta$, then
$\iota\beta\notin\{\beta,\beta'\}$, so $\tau$ fixes $\iota\beta$ and $\iota\beta'=\iota\beta$, which is absurd.  So
$\tau=(\beta\,\iota\beta)$, and, $G$ being transitive on $R$, $\tau_\gamma=(\gamma\,\iota\gamma)$ lies in $G$ for every
$\gamma\in R$.  Put $\alpha_\gamma=\gamma/q$, so that $\alpha_{\iota\gamma}=1/\alpha_\gamma$, and let
$\prod_\gamma\alpha_\gamma^{n_\gamma}=\omega\in\mu_\infty$.  Applying $\tau_\gamma$ and dividing gives
$\alpha_\gamma^{2(n_\gamma-n_{\iota\gamma})}=\omega/\tau_\gamma(\omega)\in\mu_\infty$.  The number $\alpha_\gamma$ is
conjugate to $\beta/q$, hence not a root of unity, so $n_\gamma=n_{\iota\gamma}$.  If $\Psi$ modulo $\ell$ is separable,
$G$ contains an element whose cycle lengths on $R$ are the degrees of the irreducible factors of $\Psi$ modulo $\ell$
(Dedekind's theorem); under the stated pattern, its power by the least common multiple of the odd degrees is a
transposition.
\end{proof}

So if the characteristic polynomial of the $q$-Frobenius on $H^2(\overline X_0,\Q_\ell)$ is the product of $\Psi$ as in
Lemma~\ref{L0164} with factors $t-\zeta q$, $\zeta$ a root of unity, then, as in the paragraph \emph{Weights} of the
proof of Lemma~\ref{L0163}, the nonzero weights of $T_X$ on $P_\cris$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of
multiplicity one, with $\lambda_1,\dots,\lambda_m$ linearly independent: two distinct roots give distinct weights, since
$\beta/\beta'\in\mu_\infty$ would be a relation with $n_\beta=1\ne n_{\iota\beta}$, and $\Psi$ is separable.  This is
unchanged by a finite extension of the residue field, which replaces the roots by a power.  So the hypothesis of
Theorem~\ref{L0158}(3) holds at every height whenever such a certificate exists.  For the surface of
Proposition~\ref{L0171}(4), the polynomial $\Psi$ of its proof is separable modulo $13$, with irreducible factors of degrees
$2$, $9$ and $9$ (an exact computation), so Lemma~\ref{L0164} applies, in accordance with Lemma~\ref{L0163}.

\begin{corollary}\label{L0165}
Let $X$ be in the corner \textup{(W1$^\circ$)}, at any height $h<10$ and over any finite extension $K$ of $\Qp$.  Then
$\rho(\overline X_0)=2$ and $\rho(X_{\overline K})\in\{1,2\}$, so the Picard jump is at most one, and
Theorem~\textup{\ref{L0158}} applies: for $A$, $\iota$ and $K'$ as there, under \textup{(A1)--(A4)} and
\textup{(A3$'$)} for $A$ over $\cO_{K'}$, the conclusion \textup{(1)} of Theorem~\textup{\ref{L0061}} holds for
$X$, and the conclusion \textup{(2)} holds under its hypothesis on the weights, which is satisfied when $h=1$
\textup{(}Lemma~\textup{\ref{L0163})}.  More generally, Theorem~\textup{\ref{L0158}} applies to every $X$ in the
setting of \S\textup{\ref{L0157}} with $\rho(\overline X_0)=2$, at every height $1\le h\le10$, in or out of the
corner, whether or not \textup{(Prim$_v$)} holds.
\end{corollary}

\begin{proof}
In the corner $\rho(\overline X_0)=2$ by definition, and $\rho(X_{\overline K})\ge1$, $X$ being projective, while
$\rho(X_{\overline K})\le\rho(\overline X_0)$, $\mathrm{sp}$ being injective.  So $j\le1$, and Theorem~\ref{L0158}
applies.  For $h=1$ the reduction is ordinary, and Lemma~\ref{L0163} gives the hypothesis of
Theorem~\ref{L0158}(3).
\end{proof}

The proof of Corollary~\ref{L0165} uses neither the theorem of Bragg and Yang \cite[Thm.~8.10]{BY23}, nor the
results on Hecke orbits of \cite{vH24} and \cite{DvH}, nor a hypothesis that the model of an isogenous surface be a
scheme.

\begin{corollary}\label{L0166}
Let $p$ be odd, and let $X$, $K$ and $\mathfrak X$ be as in the setting of \S\textup{\ref{L0157}}, $K$ a finite
extension of $\Qp$ of any ramification index.  Then $\rho(\overline X_0)$ is even, and exactly one of the following
cases occurs; in each, the conclusion \textup{(1)} of Theorem~\textup{\ref{L0061}} holds, and its conclusion
\textup{(2)} holds under its hypothesis on the weights, for the surface, the model and the hypotheses on abelian
varieties named there.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rho(\overline X_0)=2$: for $X$ and the model $\mathfrak X$, by Theorem~\textup{\ref{L0158}}, under
  \textup{(A1)--(A4)} and \textup{(A3$'$)} for the abelian variety $A$ of Theorem~\textup{\ref{L0044}(a)}, over the
  ring of integers of a finite extension $K'$ of $K$, in general ramified, over which it has good reduction.
\item $\rho(\overline X_0)\ge4$ and \textup{(Prim$_v$)} holds: for $X$, by Theorem~\textup{\ref{L0106}}, under
  \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A^{\mathrm{MP}}$ as there.
\item $\rho(\overline X_0)\ge4$, \textup{(Prim$_v$)} fails and $N\otimes\Qp$ represents a $p$-adic unit: by
  Theorem~\textup{\ref{L0123}}, for the surface $Y$ there, and for $X$ when the model $\mathfrak Y$ there is a
  scheme \textup{(}for an algebraic space, see Remark~\textup{\ref{L0122})}, under \textup{(A1)--(A4)},
  \textup{(A3$'$)} and \textup{(A4$'$)} for the abelian variety $A^{\mathrm{MP}}$ of $Y$.
\item $\rho(\overline X_0)\ge4$, \textup{(Prim$_v$)} fails, $N\otimes\Qp$ represents no $p$-adic unit, and
  $\overline X_0$ has finite height, so that $h\le9$: by Corollary~\textup{\ref{L0143}}, under
  \textup{(HO$_h$)} of \S\textup{\ref{L0116}}, which holds at $h=1$ by \cite[Cor.~6.4.1]{vH24} and at $2\le
  h\le9$ by \cite[Thm.~8.3.2, \S8.5]{DvH}, for the surface $Y$
  there, and for $X$ when the model $\mathfrak Y$ there is a scheme \textup{(}for an algebraic space, see
  Remark~\textup{\ref{L0122})}, under \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for the abelian
  variety $A^{\mathrm{MP}}$ of $Y$.
\item $\overline X_0$ is supersingular, \textup{(Prim$_v$)} fails and $N\otimes\Qp$ represents no $p$-adic unit: by
  Corollary~\textup{\ref{L0132}}, for the surface $Y$ there, and for $X$ when the model $\mathfrak Y$ there is a
  scheme \textup{(}for an algebraic space, see Remark~\textup{\ref{L0122})}, under \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for the abelian variety $A^{\mathrm{MP}}$ of $Y$.
\end{enumerate}
\end{corollary}

\begin{proof}
The Picard number of a K3 surface over $\Fpbar$, $p\ne2$, is even \cite[Ch.~17, Cor.~2.9]{Huy16}, and it is at least
$\rho(X_{\overline K})\ge1$; so $\rho(\overline X_0)=2$ or $\rho(\overline X_0)\ge4$.  If it is $2$,
Corollary~\ref{L0165} applies.  If it is at least $4$: when (Prim$_v$) holds, Theorem~\ref{L0106}
applies; otherwise, when $N\otimes\Qp$ represents a $p$-adic unit, Theorem~\ref{L0123} applies; otherwise
$\operatorname{NS}(\overline X_0)\otimes\Qp$, of dimension at least $3$, represents a $p$-adic unit
(the proof of Lemma~\ref{L0118}(ii), which uses only the quadratic space), and at finite height $h\le9$, since the crystalline classes of line bundles lie in the part
of slope $1$ of $H^2_\cris$, of dimension $22-2h$ \cite[p.~91]{AM77}, so that $\rho(\overline X_0)\le22-2h$; at finite height Corollary~\ref{L0143} applies, and at
supersingular reduction Corollary~\ref{L0132}.  The supersingular case with $\rho(\overline X_0)=22$ and
(Prim$_v$) or a unit in $N\otimes\Qp$ is in (ii) or (iii).  The cases are disjoint by their hypotheses.
\end{proof}

\subsection{Lifting line bundles through the formal Brauer group}
\label{L0167}

In this subsection $p$ is any prime, $X_0$ is a K3 surface over $\Fpbar$, $\breve W=W(\Fpbar)$ and $\breve K_0=\breve
W[1/p]$.  Let $R_0$ be the universal deformation ring of $X_0$, so that $R_0\cong\breve W[[t_1,\dots,t_{20}]]$
\cite[\S1, p.~215]{Nyg83}, and $\mathscr X\to\Spf R_0$ the universal formal deformation.  For an artinian local
$R_0$-algebra $B$ with residue field $\Fpbar$, the formal scheme $\mathscr X_B=\mathscr X\otimes_{R_0}B$ has underlying
space $X_0$; put
\[
  \widehat{\mathrm{Br}}(B)=H^2\bigl(X_0,1+\mathfrak m_B\cO_{\mathscr X_B}\bigr).
\]

\begin{lemma}\label{L0168}
With this notation:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\widehat{\mathrm{Br}}$ is a smooth one-dimensional commutative formal group over $R_0$, whose closed fibre is the
  formal Brauer group of $X_0$.
\item The connecting map $\mathrm{ob}_B\colon\Pic(X_0)\to\widehat{\mathrm{Br}}(B)$ is a homomorphism, natural in $B$, and
  a line bundle $\cM$ on $X_0$ lifts to $\mathscr X_B$ if and only if $\mathrm{ob}_B(\cM)=0$.
\item In a coordinate $T$ of $\widehat{\mathrm{Br}}$, $g_\cM=T(\mathrm{ob}(\cM))\in\mathfrak m_{R_0}$ generates the ideal of
  the locus in $\Spf R_0$ over which $\cM$ lifts, and $g_{\cM^{\otimes p}}=[p]_{\widehat{\mathrm{Br}}}(g_\cM)$.
\item Let $L$ be a finite extension of $\breve K_0$ and $y\colon R_0\to\cO_L$ a homomorphism such that the formal lift
  $\mathscr X_y$ is the completion of a smooth proper scheme over $\cO_L$, with generic fibre $X_y$.  Then the image of
  the specialization map $\mathrm{sp}\colon\operatorname{NS}(X_{y,\overline L})\to\operatorname{NS}(X_0)$ is the kernel of
  $\mathrm{ob}_y$.
\item In the situation of \textup{(4)}, if the image of $\mathrm{sp}$ is contained in $p\operatorname{NS}(X_0)$, then
  $\widehat{\mathrm{Br}}_y(\mathfrak m_L)$ contains a nonzero point of order $p$, and so the ramification index of $L$ over
  $\breve K_0$ is at least $p-1$.
\item In the situation of \textup{(5)}, if $X_0$ has finite height $h$, then $\rho(X_{y,\overline L})\le h$.  In
  particular, if $X_0$ is ordinary, $\rho(X_{y,\overline L})=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathcal G_B=1+\mathfrak m_B\cO_{\mathscr X_B}$, a sheaf of abelian groups on $X_0$.

\emph{D\'evissage.}  For a small surjection $B'\to B$ with kernel $I$, $I\cdot\mathfrak m_{B'}=0$, flatness gives an exact
sequence $0\to I\otimes_{\Fpbar}\cO_{X_0}\to\mathcal G_{B'}\to\mathcal G_B\to1$, $x\mapsto1+x$.  Since $H^1(X_0,\cO)=0$,
induction on the length gives $H^1(X_0,\mathcal G_B)=0$ for all $B$; and $H^3$ vanishes on a noetherian space of dimension
$2$, by Grothendieck's vanishing theorem.  So
\[
  0\to H^2(X_0,\cO_{X_0})\otimes I\to\widehat{\mathrm{Br}}(B')\to\widehat{\mathrm{Br}}(B)\to0
\]
is exact.

(1) For $B''\to B$ surjective, $\cO_{\mathscr X_{B'\times_BB''}}=\cO_{\mathscr X_{B'}}\times_{\cO_{\mathscr X_B}}
\cO_{\mathscr X_{B''}}$ by flatness, so $1\to\mathcal G_{B'\times_BB''}\to\mathcal G_{B'}\times\mathcal G_{B''}\to\mathcal
G_B\to1$ is exact, and with $H^1(X_0,\mathcal G_B)=0$ it gives $\widehat{\mathrm{Br}}(B'\times_BB'')=\widehat{\mathrm{Br}}(B')
\times_{\widehat{\mathrm{Br}}(B)}\widehat{\mathrm{Br}}(B'')$.  With the d\'evissage, whose kernel $H^2(X_0,\cO)\otimes I$ is
one-dimensional over $I$, Schlessinger's criterion over $R_0$ \cite[Tag~06JM]{Stacks} shows that $\widehat{\mathrm{Br}}$ is
pro-represented by $R_0[[T]]$, and the group structure makes it a one-dimensional commutative formal group, formally
smooth since the d\'evissage maps are surjective.  For an $\Fpbar$-algebra $B$, $\mathscr X_B=X_0\times B$ and
$\widehat{\mathrm{Br}}(B)=\ker\bigl(H^2(X_0\times B,\Gm)\to H^2(X_0,\Gm)\bigr)$, which is the formal Brauer group of Artin and
Mazur: the sheaf $\mathcal G_B$ has a finite filtration with coherent quotients, so its Zariski and \'etale cohomology
agree, and $\Pic(X_0\times B)\to\Pic(X_0)$ is surjective.  (That the formal Brauer group of a surface over a base is
represented by a formal group is \cite[Cor.~(4.1), p.~109]{AM77}.)

(2) This is the long exact sequence of $1\to\mathcal G_B\to\cO^\times_{\mathscr X_B}\to\cO^\times_{X_0}\to1$, which gives
$\Pic(\mathscr X_B)\to\Pic(X_0)\to H^2(X_0,\mathcal G_B)$; a connecting map of a short exact sequence of abelian sheaves is
a homomorphism, and natural.

(3) By (2), for every $B$ the locus where $\cM$ lifts is $\{g_\cM=0\}$, so $(g_\cM)$ is its ideal.  Since $\mathrm{ob}$ is a
homomorphism, $\mathrm{ob}(\cM^{\otimes p})=[p]_{\widehat{\mathrm{Br}}}(\mathrm{ob}\,\cM)$.

(4) For $n\ge1$ put $B_n=\cO_L/\pi^n$, $\pi$ a uniformizer.  A line bundle $\cM$ lifts to the formal scheme $\mathscr X_y$
if and only if it lifts to every $\mathscr X_{B_n}$, the lifts being unique since $H^1(X_0,\mathcal G_B)=0$; that is, if and
only if $g_\cM(y)=0$.  If $\mathscr X_y$ is the completion of a smooth proper scheme over $\cO_L$, formal line bundles
algebraize by Grothendieck's existence theorem \cite[Tag~08BE]{Stacks}, every line bundle on the generic fibre over a
finite extension $L'/L$ extends to the regular model over $\cO_{L'}$ \cite[Tags~0AG0 and~0BE9]{Stacks}, and the criterion
over $\cO_{L'}$ is the same equation $g_\cM(y)=0$.  So the image of $\mathrm{sp}$ is $\{\cM:g_\cM(y)=0\}=\ker(\mathrm{ob}_y)$.

(5) Suppose that $\ker(\mathrm{ob}_y)\subset p\operatorname{NS}(X_0)$, and let $\zeta\ne0$ be in the image of $\mathrm{sp}$;
it exists, $X_y$ being projective.  Write $\zeta=p^a\eta_1$ with $\eta_1\notin p\operatorname{NS}(X_0)$, and let $b\ge0$ be
least with $\mathrm{ob}_y(p^b\eta_1)=0$.  Then $p^b\eta_1\in\ker(\mathrm{ob}_y)\subset p\operatorname{NS}(X_0)$, so $b\ge1$, and
$x=\mathrm{ob}_y(p^{b-1}\eta_1)$ is a nonzero point with $[p]x=0$.  A nonzero point of order $p$ of a one-dimensional formal
group over $\cO_L$ has valuation at most $v(p)/(p-1)$ \cite[Ch.~IV, Thm.~6.1]{Sil09}, and $v(x)\ge v(\pi)$; so the
ramification index $v(p)/v(\pi)$ is at least $p-1$.

(6) Let $r_0=\rank\operatorname{NS}(X_0)$ and $I=\mathrm{ob}_y(\operatorname{NS}(X_0))\subset\widehat{\mathrm{Br}}_y(\mathfrak m_L)$,
a finitely generated abelian group with $\operatorname{NS}(X_0)/\ker(\mathrm{ob}_y)\cong I$.  By (4), $\ker(\mathrm{ob}_y)$ has rank
$\rho=\rho(X_{y,\overline L})$, so $I$ has rank $r_0-\rho$.  Its torsion lies in the torsion of $\widehat{\mathrm{Br}}_y(\mathfrak
m_L)$, which is contained in $\widehat{\mathrm{Br}}_y[p^\infty](\overline L)\cong(\Q_p/\Zp)^h$, $\widehat{\mathrm{Br}}_y$ being a
one-dimensional formal group over $\cO_L$ whose reduction has height $h$, and a torsion point of $\mathfrak m_L$ having
order a power of $p$.  So $\dim_{\F_p}I/pI\le(r_0-\rho)+h$.  If $\ker(\mathrm{ob}_y)\subset p\operatorname{NS}(X_0)$, then
$\operatorname{NS}(X_0)/p\cong(\Z/p)^{r_0}$ is a quotient of $I$, so $r_0\le r_0-\rho+h$, that is $\rho\le h$.  At height one,
$\rho\ge1$ gives $\rho=1$.
\end{proof}

\begin{lemma}\label{L0169}
If $X_0$ is ordinary, then $\widehat{\mathrm{Br}}\cong\widehat{\mathbb G}_m$ over $R_0$.  So there is a homomorphism
$\chi\colon\operatorname{NS}(X_0)\to(1+\mathfrak m_{R_0})^\times$, $\cM\mapsto\chi_\cM$, unique up to $\chi\mapsto\chi^a$ with
$a\in\Zp^\times$, such that $\cM$ lifts over $B$ exactly when the image of $\chi_\cM$ in $B$ is $1$.  If $\eta,\eta'$ is a
basis of $\operatorname{NS}(X_0)$, of rank $2$, then $R_0=\breve W[[t_1,\dots,t_{20}]]$ with $\chi_\eta=1+t_1$ and
$\chi_{\eta'}=1+t_2$.
\end{lemma}

\begin{proof}
The formal Brauer group of $X_0$ has height one, $X_0$ being ordinary \cite[Def.~1.2]{Nyg83}, so it is isomorphic to
$\widehat{\mathbb G}_m$ over $\Fpbar$, and, height-one formal groups being rigid, over every artinian local $R_0$-algebra
$B$ the group $\widehat{\mathrm{Br}}_B$ is isomorphic to $\widehat{\mathbb G}_{m,B}$ by an isomorphism unique once it is fixed
on the closed fibre \cite[pp.~213, 217]{Nyg83}.  These isomorphisms are compatible with the transition maps, so
$\widehat{\mathrm{Br}}\cong\widehat{\mathbb G}_m$ over $R_0$; for $p>2$ this is \cite[Lemma~1.11]{Nyg83}, in canonical
coordinates.  Two such isomorphisms differ by an automorphism of $\widehat{\mathbb G}_m$ over $R_0$, an element of
$\Zp^\times$.  Put $\chi_\cM=1+T(\mathrm{ob}\,\cM)$ in the multiplicative coordinate; Lemma~\ref{L0168}(2) gives the
lifting criterion.

\emph{The coordinates.}  The image of $g_\cM$ in $\mathfrak m_{R_0}/(p,\mathfrak m_{R_0}^2)$ is the linear form
$\kappa\mapsto\kappa\cup c_1^{\mathrm{Hdg}}(\cM)$ on $H^1(X_0,T_{X_0})$, the first-order obstruction, and the cup-product
pairing $H^1(T_{X_0})\times H^1(\Omega^1)\to H^2(\cO)$ is perfect by Serre duality \cite[pp.~222--223]{Nyg83}.  So it is
enough that $c_1^{\mathrm{Hdg}}(\eta)$ and $c_1^{\mathrm{Hdg}}(\eta')$ be linearly independent over $\Fpbar$ in
$H^1(X_0,\Omega^1)=F^1/F^2$, $F^\bullet$ the Hodge filtration of $H^2_\dR(X_0)$.
\begin{itemize}
\item If $\cM\in\operatorname{NS}(X_0)\smallsetminus p\operatorname{NS}(X_0)$, then $c_{1,\dR}(\cM)\ne0$, by \cite[Thm.~2.8(3),
  p.~10]{MP15} applied to the primitive root of $\cM$; so $c_{1,\cris}(\cM)\notin p\,H^2_\cris(X_0/\breve W)$, which is
  torsion-free with reduction $H^2_\dR(X_0)$.  So $c_{1,\cris}(\eta)$ and $c_{1,\cris}(\eta')$ are linearly independent
  modulo $p$ in the $\Zp$-module $T=\{x\in H^2_\cris(X_0/\breve W):Fx=px\}$, which contains the crystalline Chern classes of
  line bundles.
\item For $p>2$, in the canonical coordinates of \cite[Thm.~1.10]{Nyg83}, the pull-backs to $H^2_\cris(X_0/\breve W)$ of the
  basis $\{a,b_1,\dots,b_{20},c\}$ there along the canonical lifting form a $\breve W$-basis on which $F$ acts by $1$, $p$
  and $p^2$; the pull-backs of the $b_i$ form a $\Zp$-basis of $T$ \cite[p.~225]{Nyg83}; and the reduction of the pull-back
  of $c$ spans $F^2$, while those of the $b_i$ and $c$ span $F^1$, the basis being adapted to the Hodge filtration.  So
  elements of $T$ that are linearly independent modulo $p$ have linearly independent images in $F^1/F^2$.
\item For every $p$, $p=2$ included, the same conclusion holds.  Write $H=H^2_\cris(X_0/\breve W)$, $\pi\colon H\to
  H/pH=H^2_\dR(X_0)$, and $F$ for the $\sigma$-semilinear Frobenius.  Since $X_0$ is ordinary, its Newton and Hodge
  polygons coincide \cite[Lemma~1.3]{Nyg83}, so $H=H_0\oplus H_1\oplus H_2$ with $F=p^i\psi_i$ on $H_i$, $\psi_i$ a
  $\sigma$-semilinear bijection of $H_i$ \cite[Thm.~1.6.1]{Kat79}.  The crystalline cohomology of $X_0$ is torsion-free and
  its Hodge--de~Rham spectral sequence degenerates at $E_1$ \cite[p.~21]{Lie16}, so by Mazur's theorem
  \cite[Thm.~1.9, p.~15]{Lie16} $F^2=\pi\bigl(F^{-1}(p^2H)\bigr)$.  If $y=y_0+y_1+y_2$ with $y_i\in H_i$ and $Fy\in p^2H$,
  then $\psi_0y_0\in p^2H_0$ and $\psi_1y_1\in pH_1$, so $y_0\in p^2H_0$, $y_1\in pH_1$, and $\pi(y)\in H_2/pH_2$; so
  $F^2\subset H_2/pH_2$.  An element $x$ of $T$ lies in $H_1$: its components satisfy $\psi_0x_0=px_0$ and $p\psi_2x_2=x_2$,
  hence lie in $\bigcap_np^nH=0$.  Let $x_1,\dots,x_r\in T$ be linearly independent modulo $p$; their images $\bar x_j$ in
  $H_1/pH_1$ are fixed by the $\sigma$-semilinear bijection $\bar\psi_1$, and they are linearly independent over $\Fpbar$:
  in a relation $\sum_ja_j\bar x_j=0$ with the fewest nonzero coefficients and $a_1=1$, applying $\bar\psi_1$ and subtracting
  gives the shorter relation $\sum_j(\sigma(a_j)-a_j)\bar x_j=0$, so every $a_j$ lies in $\F_p$; lifting the $a_j$ to $\Zp$, $\sum_ja_jx_j\in T\cap pH=pT$ (if $py\in T$ with $y\in H$, then $Fy=py$), against the
  hypothesis.  As
  $H/pH=H_0/p\oplus H_1/p\oplus H_2/p$ and $F^2\subset H_2/p$, the $\Fpbar$-span of the $\bar x_j$ meets $F^2$ only in $0$, and
  their images, which lie in
  $F^1=\pi\bigl(F^{-1}(pH)\bigr)$ by \cite[Thm.~1.9, p.~15]{Lie16} as $Fx_j=px_j$, are linearly independent in $F^1/F^2$.
\end{itemize}
Hence $g_\eta$ and $g_{\eta'}$ are part of a regular system of parameters of $R_0$ modulo $p$, and $t_1=\chi_\eta-1$,
$t_2=\chi_{\eta'}-1$ extend to coordinates.
\end{proof}

At height one, the obstruction to lifting a line bundle in Lemma~\ref{L0168} is the connecting map of Nygaard
\cite[Prop.~1.7 and the proof of Prop.~1.8, pp.~218, 224]{Nyg83}.  In the canonical coordinates $q_1,\dots,q_{20}$ of
Deligne and Illusie, which exist over an algebraically closed field of characteristic $p>2$ \cite[Thm.~1.10]{Nyg83},
Nygaard proves that the formal Brauer group of the universal deformation of an ordinary K3 surface is isomorphic to
$\widehat{\mathbb G}_m$ \cite[Lemma~1.11]{Nyg83}, and computes the deformation map: the obstruction attached to a class
$\sum_i\alpha_ie^*(b_i)$ of $H^2_{\mathrm{fl}}(X_0,\Zp(1))$ at a point $s$ is the image of $\prod_is(q_i)^{-\alpha_i}$
\cite[Thm.~1.12]{Nyg83}.  So a line bundle lifts exactly where $\prod_iq_i^{-\alpha_i}=1$, and the character $\chi$ of
Lemma~\ref{L0169} agrees with this one up to $\Zp^\times$.  For $p>2$, Lemma~\ref{L0168}(2), (3) at height
one and Lemma~\ref{L0169} are these results, in the form in which Proposition~\ref{L0171} applies them at
points over ramified bases.

\subsection{Surfaces in the corner over an ordinary special fibre}
\label{L0170}

\begin{proposition}\label{L0171}
Let $p$ be odd, $X_0$ an ordinary K3 surface over a finite field, $\overline X_0=X_0\otimes\Fpbar$,
$r_0=\rank\operatorname{NS}(\overline X_0)$, and $\chi$ as in Lemma~\textup{\ref{L0169}} for $\overline X_0$.  Let $L$ be
a finite extension of $\breve K_0$ and $y\colon R_0\to\cO_L$ as in Lemma~\textup{\ref{L0168}(4)}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mathrm{sp}\,\operatorname{NS}(X_{y,\overline L})=\ker\chi(y)$, and $\operatorname{NS}(\overline X_0)/\ker\chi(y)$ is
  finitely generated of rank $r_0-\rho(X_{y,\overline L})$, with cyclic torsion.
\item The image of $\mathrm{sp}$ lies in $p\operatorname{NS}(\overline X_0)$ if and only if $\rho(X_{y,\overline L})=1$ and
  $\operatorname{NS}(X_{y,\overline L})=\Z h_0$ with $\mathrm{sp}\,h_0=p^a\eta_1$, $\eta_1$ primitive, $a\ge1$.  Then
  $\chi_{\eta_1}(y)$ is a primitive $p^a$-th root of unity, and the ramification index of $L$ over $\breve K_0$ is at least
  $p^{a-1}(p-1)$.  In particular, every $X$ in the corner \textup{(W1$^\circ$)} with ordinary reduction has
  $\rho(X_{\overline K})=1$.
\item Suppose that $r_0=2$, that $\operatorname{NS}(\overline X_0)\otimes\Qp$ is isometric to $p$ times the anisotropic
  unimodular plane, and let $\eta\in\operatorname{NS}(\overline X_0)$ be primitive and ample.  Then there are a number field
  $F\subset k_0$, with $K=F_v\supset\Qp(\zeta_p)$, and a K3 surface $X$ over $F$ with a smooth projective model over $\cO_K$
  whose geometric special fibre is $\overline X_0$, such that $\operatorname{NS}(X_{\overline K})=\Z h_0$ and $\mathrm{sp}\,h_0=
  p\eta$.  For this $X$, $N\otimes\Qp$ represents no $p$-adic unit: every nonzero value of the form on
  $\operatorname{NS}(\overline X_0)\otimes\Qp$ has odd $p$-adic valuation, so $v_p(h_0^2)=2+v_p(\eta^2)$ is odd.  And
  \textup{(Prim$_v$)} fails.  So $X$ is in the corner \textup{(W1$^\circ$)}.
\item Let $X_0\subset\mathbf P^4_{\F_3}$ be the surface $\{Q=C=0\}$, with $Q=x_0x_4+x_1x_3+x_2^2$ and
  \begin{align*}
    C={}&x_0^2x_4+2x_0^2x_2+x_0x_1^2+2x_0x_1x_2+x_0x_1x_3+x_0x_1x_4+2x_0x_3x_4+x_0x_4^2+2x_1^2x_2+2x_1^2x_3\\
        &+x_1^2x_4+2x_1x_2^2+2x_1x_2x_3+x_1x_3^2+x_1x_3x_4+2x_2^2x_3+x_2^2x_4+2x_2x_3x_4+2x_2x_4^2+x_3^3+2x_4^3.
  \end{align*}
  Then $X_0$ is a smooth ordinary K3 surface, $\operatorname{NS}(\overline X_0)$ has Gram matrix $\left(\begin{smallmatrix}6&3\\
  3&-6\end{smallmatrix}\right)$ in a basis whose first vector is the hyperplane class $H$, and
  $\operatorname{NS}(\overline X_0)\otimes\Q_3$ is isometric to $3$ times the anisotropic unimodular plane.  So, by
  \textup{(3)} with $\eta=H$, there is a K3 surface $X$ over a number field, with $K\supset\Q_3(\zeta_3)$,
  $\operatorname{NS}(X_{\overline K})=\Z h_0$, $h_0^2=54$ and $\mathrm{sp}\,h_0=3H$, in the corner \textup{(W1$^\circ$)} at
  $p=3$ and height $h=1$.  The statements on $X_0$ are checked by exact computation, as described in the proof.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1).}  By Lemma~\ref{L0168}(4) and Lemma~\ref{L0169}, $\mathrm{sp}\,\operatorname{NS}(X_{y,\overline L})=
\ker\chi(y)$, where $\chi(y)\colon\operatorname{NS}(\overline X_0)\to(1+\mathfrak m_L)^\times$.  The torsion of
$(1+\mathfrak m_L)^\times$ is $\mu_{p^\infty}(L)$, a finite cyclic group.  So $\operatorname{NS}(\overline X_0)/\ker\chi(y)\cong
\im\chi(y)$ is finitely generated with cyclic torsion, of rank $r_0-\rho(X_{y,\overline L})$.

\emph{(2).}  Suppose $\ker\chi(y)\subset p\operatorname{NS}(\overline X_0)$.  By Lemma~\ref{L0168}(6) with $h=1$,
$\rho\le1$; $X_y$ is projective, so $\rho=1$ and $\ker\chi(y)=\Z\,p^a\eta_1$ with $\eta_1$ primitive, which lies in
$p\operatorname{NS}(\overline X_0)$ exactly when $a\ge1$.  Then $\chi_{\eta_1}(y)^{p^a}=1$, and $\chi_{\eta_1}(y)^{p^{a-1}}\ne1$,
since otherwise $p^{a-1}\eta_1\in\ker\chi(y)$; so $\chi_{\eta_1}(y)$ is a primitive $p^a$-th root of unity in $L$, and $L$
contains $\breve K_0(\zeta_{p^a})$, of ramification index $p^{a-1}(p-1)$.  The converse is clear.  If $X$ is in the corner,
(Prim$_v$) fails on its scheme model over $\cO_K$; base-change the model to $\cO_L$, $L$ the completion of the maximal
unramified extension of $K$, which is finite over $\breve K_0$: its formal completion is a deformation of $\overline X_0$
over $\cO_L$, classified by a point $y$ as in Lemma~\ref{L0168}(4), and $\operatorname{NS}(X_{\overline K})=
\operatorname{NS}(X_{y,\overline L})$ with the same specialization map ((Lat)).  So $\rho(X_{\overline K})=1$.

\emph{(3).}  Let $\eta'$ complete $\eta$ to a basis of $\operatorname{NS}(\overline X_0)$, take coordinates as in
Lemma~\ref{L0169}, let $L=\breve K_0(\zeta_p)$, $\zeta_p$ a primitive $p$-th root of unity, and
$A=\cO_L[[t_2,\dots,t_{20}]]$, the quotient of $R_0\otimes_{\breve W}\cO_L$ by $t_1-(\zeta_p-1)$.

\emph{Step 1: the locus.}  Let $Z$ be the rigid generic fibre of $\Spf A$, an open polydisc of dimension $19$.  On $A$,
$\chi_{p\eta}=\zeta_p^p=1$, so the line bundle of class $p\eta$ lifts over $A$, while at every point $y\in Z$, over any
finite extension of $L$, $\chi_\eta(y)=\zeta_p\ne1$ and $\eta$ does not lift.  The class $p\eta$ is ample, so the formal
family over $A$ with the lift of $p\eta$ algebraizes to a projective family $(\mathcal X_A,h)$ over $\Spec A$, smooth with
K3 fibres, by Grothendieck's existence theorem over the complete local ring $A$ \cite[Tag~08BE]{Stacks}.  On every fibre
over $Z$ the class $h$ is primitive: if $h=m\,h'$, then $m\,\mathrm{sp}\,h'=p\eta$ with $\eta$ primitive, so $m\in\{1,p\}$,
and $m=p$ would make $\eta$ lift.

\emph{Step 2: the open set where the Picard number is one.}  Let $\mathcal U\subset Z$ be the set of points $y$ at which
$\chi_{\eta'}(y)=1+t_2(y)$ is not a root of unity.  For $y\in\mathcal U$, $\ker\chi(y)=\{a\eta+b\eta':\zeta_p^a(1+t_2(y))^b=1\}=
\Z\,p\eta$, so $\operatorname{NS}(X_{y,\overline L})=\Z h_0$ with $h_0=h$ and $\mathrm{sp}\,h_0=p\eta$, by (1).  The set
$\mathcal U$ is not empty (take $t_2=p$: $1+p$ has infinite order, $p$ being odd), and it is open in the $p$-adic topology
of $Z$: the points $\zeta'-1$, $\zeta'\in\mu_{p^\infty}$, have absolute values tending to $1$, so each closed disc
$|t_2|\le r<1$ contains finitely many of them.

\emph{Step 3: the family is locally universal in characteristic $0$.}  The Kodaira--Spencer map of the universal
deformation, $\Theta_{R_0/\breve W}\to R^1f_*T_{\mathscr X/R_0}$, is an isomorphism of free $R_0$-modules of rank $20$: it is
an isomorphism at the closed point by universality, hence everywhere by Nakayama's lemma, $H^0(T)=H^2(T)=0$ giving base
change.  At a point $y_0\in Z$ it maps the $19$-dimensional tangent space $T_{y_0}Z$ injectively into the
$19$-dimensional space of first-order deformations of $X_{y_0}$ along which $h$ stays a line bundle, hence onto it.  So
$(\mathcal X_A,h)$ is, at $y_0$, a universal deformation of the polarized surface $(X_{y_0},h)$.

\emph{Step 4: algebraic points.}  Fix $y_0\in\mathcal U$, over a finite extension $L'$ of $L$, and let $\mathcal M$ be the
moduli stack over $\Q$ of K3 surfaces with a primitive ample class of degree $p^2\eta^2$, a smooth Deligne--Mumford stack
of dimension $19$ \cite[Ch.~5, Prop.~4.10 and Rem.~4.11]{Huy16}, \cite[Cor.~2.9(1)]{MP15}.  Let $B\subset Z$ be a closed
ball of radius $r<1$ around $y_0$.  Power series in $A$ converge on $B$, so there is a ring homomorphism $A\to\cO(B)$, and
the base change of $(\mathcal X_A,h)$ along $\Spec\cO(B)\to\Spec A$ is a projective polarized family over $\Spec\cO(B)$.  The
class $h$ is primitive on every geometric fibre of this family: if $h=m\,h'$ on a geometric fibre, then $h'$ extends over a
discrete valuation ring dominating the regular local ring at a rigid point $y$ of $B$ and specializes to a class $h'_y$
with $m\,h'_y=h_y$, so $m=1$ by Step~1.  So the family defines a morphism $\Spec\cO(B)\to\mathcal M$.  Let $U_0\to\mathcal M$
be an \'etale chart by a smooth $\Q$-scheme, with a point $u_0\in U_0(L')$ over $(X_{y_0},h)$.  The local ring
$\cO_{B,y_0}$ of the rigid space $B$ at $y_0$, the ring of germs of analytic functions at $y_0$, is henselian, so the
morphism $\Spec\cO_{B,y_0}\to\mathcal M$ lifts to $U_0$ through $u_0$; the finitely many
coordinates of the lift are germs of analytic functions, which converge on a smaller ball $B'\ni y_0$, and give an
analytic map $\tilde c\colon B'\to U_0^{\mathrm{an}}$ with $\tilde c(y_0)=u_0$ that classifies the family on $B'$, after shrinking $B'$ so that the isomorphism between the family and the
pull-back of the family over $U_0$, given over $\Spec\cO_{B,y_0}$ by finitely many germs, is defined on it.  By
Step~3 its differential at $y_0$ is bijective, so $\tilde c$ is a local analytic isomorphism at $y_0$ (the $p$-adic
inverse function theorem), and $\tilde c(B'\cap\mathcal U)$ contains a $p$-adic neighbourhood $\mathcal N$ of $u_0$ in
$U_0(L')$.  The field $k_0\cap L'$ is dense in $L'$, since $\Qbar\cap\Q_p^{\mathrm{nr}}$ is dense in $\breve K_0$, by
Krasner's lemma; $U_0$ is smooth over $\Q$, hence locally \'etale over an affine space, and a point of an \'etale fibre
over a $k_0$-point is a $k_0$-point.  So there is $u^*\in U_0(k_0)\cap\mathcal N$, after a finite extension of $L'$.  Let $F$
be its field of definition, $X^*$ over $F$ the polarized surface it defines, and $y^*=\tilde c^{-1}(u^*)\in\mathcal U$.  Then
$X^*\otimes_FL'\cong X_{y^*}$, $\operatorname{NS}(X^*_{k_0})=\Z h_0$ by Step~2 and (Lat), and $\mathrm{sp}\,h_0=p\eta$ on the
model of $X_{y^*}$ over $\cO_{L'}$, the fibre of $\mathcal X_A$ at $y^*$.

\emph{Step 5: the model over a finite extension of $\Qp$.}  Write $L'=\breve E$, the completion of the maximal unramified
extension of a finite extension $E$ of $\Qp$ with $E\supset F_v$ and $\zeta_p\in E$, such that $X_0$ and $\eta$ are defined
over the residue field $\F_q$ of $E$ (Krasner's lemma); let $\sigma$ be the Frobenius of $E^{\mathrm{nr}}/E$, acting on
$\cO_{L'}$, and $\mathfrak X_{y^*}$ the model of Step~4, with the lift $\cL$ of $p\eta$ and generic class $h_0$.  Since
$X^*$ is defined over $F\subset E$, there is a canonical isomorphism $f\colon(\sigma^*\mathfrak X_{y^*})_{L'}\to(\mathfrak
X_{y^*})_{L'}$ of generic fibres.  It is polarized: the class of $f^*\cL_{L'}$ in $\operatorname{NS}(X^*_{\overline{L'}})=
\operatorname{NS}(X^*_{k_0})$ is the image of $h_0$ under an automorphism of $\overline{L'}$ over $F$, which acts on
$\operatorname{NS}(X^*_{k_0})$ through $\Gal(k_0/F)$; this group fixes $h_0$, the ample generator of
$\operatorname{NS}(X^*_{k_0})=\Z h_0$; so $f^*\cL_{L'}$ and $(\sigma^*\cL)_{L'}$ have the same geometric class, and they are
isomorphic, $\Pic(X^*_{L'})\to\operatorname{NS}(X^*_{\overline{L'}})$ being injective for a K3 surface (Hochschild--Serre,
with $H^1(\Gal,\overline{L'}^\times)=0$ and $\Pic$ torsion-free).  So $f$ extends to an isomorphism of the polarized models
\cite[Ch.~5, \S2.3, p.~89]{Huy16}.  On the special fibre it gives a cocycle $n\mapsto\psi_{\sigma^n}$ with values in the
finite group $\operatorname{Aut}(\overline X_0,\eta)$, so $\psi_{\sigma^m}=1$ for some $m\ge1$.  Then $\sigma^m\circ y^*=y^*$ on
the form of $R_0$ over $W(\F_{q^m})$, by universality, $X_0$ having no infinitesimal automorphisms ($H^0(T)=0$); so $y^*$
takes values in the fixed ring of $\sigma^m$, which is $\cO_{E_m}$ for the unramified extension $E_m$ of $E$ of degree $m$,
since $\breve E=E\otimes_{E_0}\breve K_0$, $E_0$ the maximal unramified subfield of $E$, with $\sigma^m$ acting on the second
factor.  The lift of $p\eta$ descends, its obstruction vanishing after a faithfully flat base change; so the model is a
smooth projective scheme over $\cO_{E_m}$, with a generic fibre that becomes isomorphic to $X^*$ over $L'$, hence over a
finite unramified extension of $E_m$, the isomorphisms forming a finite \'etale scheme.  Enlarge $F$, by Krasner's lemma,
so that $F_v$ is that field.  This is the field $K$ of the statement, and $K\supset\Qp(\zeta_p)$.

The last assertions of (3): $\operatorname{NS}(\overline X_0)\otimes\Qp\cong\langle pw_1,pw_2\rangle$ with $\langle w_1,w_2\rangle$
anisotropic, so every nonzero value of the form has odd valuation; $h_0^2=p^2\eta^2$, so $v_p(h_0^2)=2+v_p(\eta^2)$ is odd,
and $N\otimes\Qp=\Qp h_0$ represents no $p$-adic unit.  (Prim$_v$) fails since $\mathrm{sp}\,h_0=p\eta$.  The height is $1$, so
$X$ is in the corner.

\emph{(4).}  The following are checked by exact computation.
\begin{enumerate}[label=(\alph*)]
\item $X_0$ is smooth: the ideal of $\F_3[x_0,\dots,x_4]$ generated by $Q$, $C$ and the $2\times2$ minors of their Jacobian
  matrix contains every monomial of degree $7$ (an exact rank computation over $\F_3$).  So $X_0$ is a smooth complete
  intersection of type $(2,3)$ in $\mathbf P^4$, a K3 surface, and $H=\cO(1)$ has $H^2=6$.
\item The numbers $\#X_0(\F_{3^k})$, $k=1,\dots,11$, are $12$, $86$, $738$, $6794$, $59622$, $534260$, $4779318$,
  $43067498$, $387316269$, $3487135886$ and $31381383606$, obtained by two different methods (projection from two
  different lines on the quadric $Q=0$, with different models of the finite fields, and directly in
  $\mathbf P^4(\F_{3^k})$ for $k\le4$).
\item From these numbers and the functional equation, whose sign is the one for which all roots have absolute value $3$
  \cite{Del74W}, the characteristic polynomial of the $3$-Frobenius on $H^2(\overline X_0,\Q_\ell)$ is $(t-3)(t+3)\Psi(t)$,
  \begin{align*}
    \Psi(t)={}&t^{20}-2t^{19}+9t^{18}-18t^{17}+27t^{16}-162t^{15}-2187t^{12}+19683t^{11}\\
             &-59049t^{10}+177147t^9-177147t^8-9565938t^5+14348907t^4\\
             &-86093442t^3+387420489t^2-774840978t+3486784401,
  \end{align*}
  with $\Psi$ irreducible over $\Q$ and $\Psi(3x)/3^{20}\notin\Z[x]$.  So no root of $\Psi$ is $3$ times a root of unity, the
  monic minimal polynomial of a root of unity having integer coefficients; the eigenvalues of $1/3$ times the Frobenius
  that are roots of unity are $1$ and $-1$, each once; and $\rho(\overline X_0)=2$ by the Tate conjecture
  \cite[Thm.~1]{MP15}, in the form used in Claim~2 of the proof of Theorem~\ref{L0158}.  Over $\F_9$ both classes are
  defined, the Galois group acting trivially on $\operatorname{NS}(\overline X_0)\otimes\Q$, so
  $\operatorname{NS}(X_0\otimes\F_9)=\operatorname{NS}(\overline X_0)$.
\item The Newton polygon of $(t-3)(t+3)\Psi(t)$ at $3$ has slopes $0$, $1$, $2$ with multiplicities $1$, $20$, $1$, so $X_0$
  is ordinary.
\item By the Tate conjecture and the theorem of Milne \cite[Thm.~6.1, p.~528]{Mil75}, $|\operatorname{Br}(X_0\otimes\F_9)|\cdot
  |\operatorname{disc}\operatorname{NS}(\overline X_0)|=9\prod_{\beta\ne1}(1-\beta)$, the product over the eigenvalues $\beta$
  of $1/9$ times the $9$-Frobenius on $H^2$ other than $1$, which is $9\,\Psi(3)\Psi(-3)/3^{40}=45$.  The order of
  $\operatorname{Br}(X_0\otimes\F_9)$ is a square or twice a square \cite[Rem.~2.5, p.~523]{Mil75}, and $45$ is odd, so it is
  $1$ or $9$, and $D=|\operatorname{disc}\operatorname{NS}(\overline X_0)|\in\{45,5\}$.
\end{enumerate}
The class $H$ is primitive: $H=mL$ gives $m^2L^2=6$ with $L^2$ even, so $m=1$.  So $\operatorname{NS}(\overline X_0)$ has a basis
$(H,w)$ with Gram matrix $\left(\begin{smallmatrix}6&b\\b&2c\end{smallmatrix}\right)$, $0\le b\le5$ (replace $w$ by $w+jH$), and
$D=b^2-12c\equiv b^2\bmod12$.  Since $5$ is not a square modulo $12$, $D=45$, $b^2\equiv9\bmod12$, $b=3$ and $c=-3$.  So the Gram
matrix is $\left(\begin{smallmatrix}6&3\\3&-6\end{smallmatrix}\right)=3\left(\begin{smallmatrix}2&1\\1&-2\end{smallmatrix}\right)$;
the binary form $\left(\begin{smallmatrix}2&1\\1&-2\end{smallmatrix}\right)$ has determinant $-5$, a unit at $3$, so it is
unimodular over $\Z_3$, and it is anisotropic over $\Q_3$, since $5$ is not a square modulo $3$.  So $\operatorname{NS}(\overline
X_0)\otimes\Q_3$ is $3$ times the anisotropic unimodular plane.  The class $H$ is very ample, hence ample, and (3) applies
with $p=3$, $\eta=H$: $h_0^2=9\cdot6=54$.
\end{proof}

\section{Divisors and algebraic cycles at \texorpdfstring{$p=2$}{p = 2}}
\label{L0172}

This section proves the divisor form and the full cycle form of Theorem~\ref{L0061} at the prime
$p=2$, over every finite extension of $\Q_2$, for K3 surfaces satisfying the condition (Good$_{2,v}$) of
Definition~\ref{L0202}.  Three results carry the argument.
\begin{enumerate}[label=(\roman*)]
\item Theorem~\ref{L0184}: on the integral canonical model of a spinor Shimura variety with self-dual
  level at a prime $p$, for every small extension $\cO\to\overline\cO$ of artinian rings, $2$ in the kernel
  allowed, a special endomorphism lifts if and only if one element of the kernel vanishes.  The deformation
  theory used is that of Dieudonn\'e displays over the relative frame of the small extension with its trivial
  divided powers \cite{Lau14}; Grothendieck--Messing theory is not used.  Corollary~\ref{L0186} gives the
  $r$-equations conclusion of \cite[Cor.~5.17]{MP16} at $p=2$, with the display realization.
\item Theorem~\ref{L0196}: the flatness statement \cite[Cor.~6.18]{MP16} at every prime, and with it
  \cite[Lemma~A.13]{KMP16} at $p=2$ (Lemma~\ref{L0197}).
\item Theorems~\ref{L0199} and~\ref{L0200}: the Berthelot--Ogus comparison of the
  Kuga--Satake construction is constant on the residue disc of a smooth point, and divisor classes match special
  endomorphisms in crystalline cohomology at every integral point with smooth closed point that comes from a number field,
  at every prime and every ramification index.
\end{enumerate}
Theorem~\ref{L0206} assembles them.  Every result of this section that uses (A1)--(A4), (A3$'$) or (A4$'$)
states them as hypotheses, as in \S\S\ref{L0018} and~\ref{L0047}.

Howard and Madapusi state local-equation properties of special cycles on orthogonal Shimura varieties with
hyperspecial level, $p=2$ included \cite[Def.~2.2.1, Def.~2.4.1, Prop.~2.4.3(1); Prop.~4.3.1, Lemma~4.3.2]{HM22}.
Theorem~\ref{L0184} is a lifting criterion along small extensions on the $\mathrm{GSpin}$ model with self-dual level,
with the display realization of the obstruction, and Corollary~\ref{L0186} is its rank-$r$ form.
Theorem~\ref{L0184} gives a proof at $p=2$ of \cite[Prop.~6.5.2]{HMP20} and of \cite[Prop.~2.4.3(1)]{HM22} on the
self-dual model (Remark~\ref{L0187}).  In the first arXiv version of \cite{AGHMP18} (arXiv:1508.00178v1, Remark~1.1.2), the $\log 2$ error term of the
averaged Colmez formula is attributed to ``our lack of understanding of integral models at $p=2$'' of these Shimura
varieties; the current version (v3) states the formula without that term.

\emph{Scope.}  The statements of this section are at $p=2$, or at every prime for $S(L^\diamond)_{(p)}$, its special
cycles and the points of $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$ (Theorems~\ref{L0184}, \ref{L0196},
\ref{L0199} and~\ref{L0200}).  The configuration (W1$^\circ$) of Definition~\ref{L0162} is defined at
odd primes, and is treated in Section~\ref{L0154}.

\subsection{Setting and published inputs}
\label{L0173}

\emph{Notation local to this section.}  Let $p$ be a prime and $L^\diamond$ a quadratic $\Z$-lattice of signature
$(n^\diamond,2)$, with quadratic form $Q$ and bilinear form $[x,y]=Q(x+y)-Q(x)-Q(y)$, \emph{self-dual at $p$}: the form
$[\,,\,]$ is perfect over $\Z_{(p)}$.  At $p=2$ this forces the rank to be even.  Let $G=\mathrm{GSpin}(L^\diamond_{(p)})$
act on $H:=C(L^\diamond)_{(p)}$ by left multiplication; $L^\diamond\subset\End(H)$, by left multiplication, is a
$G$-stable $\Z_{(p)}$-direct summand, and $x\circ x=Q(x)$ for $x\in L^\diamond$.  The scalars lie in $G$.  Let
$S=S(L^\diamond)_{(p)}$ be the smooth integral canonical model \cite[Thm.~4.11, A.5]{KMP16}, with the Kuga--Satake abelian
scheme $A$ over its finite \'etale $\mathrm{GSpin}$-cover.  Let $t$ be a closed point of the special fibre, lifted to the
cover, with finite residue field $\kappa$, $W=W(\kappa)$ and $\sigma$ its Frobenius; a closed point with a larger residue
field is treated by base change to its Witt vectors, which changes none of the statements.  Put
$U=\Spf\widehat\cO_{S,t}$, let $\mathcal G$ be the $p$-divisible group of $A$ over $U$, and $\mathrm{Art}_W$ the category
of artinian local $W$-algebras with residue field $\kappa$.  A \emph{small extension} is a surjection
$\cO\to\overline\cO$ in $\mathrm{Art}_W$ whose kernel $I$ satisfies $\mathfrak m_\cO I=0$; then $I^2=0$ and $pI=0$.  The case
$2\in I$, $2\ne0$ in $\cO$ is allowed throughout; an example is $W/4\to\kappa$.  An endomorphism over $T\to S$ is
\emph{special} if it is special at every geometric point; at a point $s$ of characteristic $p$ this means that its
crystalline realization lies in $L^\diamond_{\cris,s}\subset\End(H_{\cris,s})$ \cite[A.5]{KMP16}.  Over an artinian base there
is one geometric point, so an endomorphism over $\overline x\in U(\overline\cO)$ is special if and only if its fibre at $t$
is.  In a quadratic module over a local ring, $w$ is \emph{isotropic} if $Q(w)=0$, and \emph{primitive} if it does not lie
in the maximal ideal times the module.

\emph{Dieudonn\'e displays} \cite{Lau14}.  The following hold for every prime $p$; the locators are to
arXiv:1006.2720v4.
\begin{enumerate}[label=(L\arabic*)]
\item \emph{The Dieudonn\'e frame.}  Artinian local rings with perfect residue field are admissible
  \cite[\S1.1, p.~4]{Lau14}.  For an admissible ring $R$, the Zink ring $\mathbb W(R)=s(W(R_{\mathrm{red}}))\oplus\widehat
  W(\mathfrak N_R)\subset W(R)$ \cite[\S1.2]{Lau14} is stable under the Frobenius $f$ and under $\mathbb v(x)=v(\upsilon_0x)$,
  where $\upsilon_0=1$ for $p\ge3$ and $\upsilon_0=v^{-1}(2-[2])\in W(\Z_2)^\times$ for $p=2$; $\upsilon_0$ maps to $1$ in
  $W(\F_p)$ \cite[before Lemma~1.7, Lemma~1.7, p.~5]{Lau14}.  With $\mathbb I_R=\ker(w_0\colon\mathbb W(R)\to R)$ and $\mathbb
  f_1=\mathbb v^{-1}$, the quintuple $\mathcal D_R=(\mathbb W(R),\mathbb I_R,R,f,\mathbb f_1)$ is a lifting frame, with constant
  $\theta=p$ for $p$ odd and $\theta=2\upsilon_0=2-[4]$ for $p=2$ \cite[Lemma~2.5 and the paragraph after it,
  p.~13]{Lau14}.  A Dieudonn\'e display over $R$ is a $\mathcal D_R$-window \cite[Def.~2.6]{Lau14}; over a perfect field it
  is a Dieudonn\'e module \cite[Lemma~2.4]{Lau14}.
\item \emph{Theorem A.}  For each admissible $R$ there is a functor $\Phi_R$ from $p$-divisible groups over $R$ to
  Dieudonn\'e displays over $R$, compatible with base change in $R$, which is an equivalence of exact categories
  \cite[Thm.~4.9, p.~31; Cor.~5.4, p.~33]{Lau14}, with $\Phi_R(\mathcal G^\vee)\cong\Phi_R(\mathcal G)^t$
  \cite[Cor.~5.6]{Lau14}; over a perfect field it is the covariant Dieudonn\'e module.  Put
  $\mathbb D\mathrm{isp}(\mathcal G):=\Phi(\mathcal G^\vee)$, an anti-equivalence compatible with base change.
\item \emph{Relative frames.}  For a divided power extension $(B\to R,\delta)$ of admissible rings with kernel $\mathfrak b$
  there is a lifting frame $\mathcal D_{B/R}=(\mathbb W(B/R),\mathbb I_{B/R},R,f,\tilde{\mathbb f}_1)$, where
  $\tilde{\mathbb f}_1$ extends $\mathbb f_1$ and is given on $\widetilde W(\mathfrak b)$, in logarithmic coordinates, by
  $[a_0,a_1,a_2,\dots]\mapsto[w_0(\upsilon_0^{-1})a_1,w_1(\upsilon_0^{-1})a_2,\dots]$ \cite[Lemma~2.7, (2.1),
  p.~13]{Lau14}; and $\mathcal D_{B/R}\to\mathcal D_R$ is crystalline \cite[Prop.~2.8, p.~14]{Lau14}.  If $\delta$ is
  nilpotent, then $\mathbb W(B/R)=\mathbb W(B)$, and Dieudonn\'e displays over $B$ are equivalent to Dieudonn\'e displays
  $\mathcal P$ over $R$ together with a lift of the Hodge filtration of $\mathcal P$ to a direct summand of $\mathbb D(\mathcal
  P)_{B/R}$ \cite[Cor.~2.10, p.~15]{Lau14}.  No compatibility of $\delta$ with the divided powers of $p$ is assumed
  \cite[\S2.6, p.~15]{Lau14}.  For $B$ with $4B=0$, $2B\ne0$ and $R=B/2B$, Lau records that Cor.~2.10 applies to the trivial
  divided powers on $2B$ and not to the canonical ones \cite[Rem.~2.13, p.~16]{Lau14}.
\item \emph{Theorem B.}  For $\mathcal G$ over $R$ and $\mathcal P=\Phi_R(\mathcal G)$ there is a natural isomorphism of
  crystals $\mathbb D(\mathcal G)\cong\mathbb D(\mathcal P)$ on the site $\mathrm{Cris}_{\mathrm{adm}}(R)$ of all divided power
  extensions, compatible with $\Lie(\mathcal G)\cong\Lie(\mathcal P)$ \cite[Cor.~3.22; Cor.~4.10, p.~32]{Lau14}.
\item \emph{Breuil windows.}  Let $\fS=W[[z]]$, $E=p-z$, $\varphi(z)=z^p$, and $\fS_a=\fS/z^{a}$.  The maps
  $\varkappa\colon\fS\to\mathbb W(W)$ and $\varkappa_a\colon\fS_a\to\mathbb W(W/p^a)$, $z\mapsto[p]$, are
  $\varepsilon$-homomorphisms of frames, with $\varepsilon=\mathbb f_1(\varkappa(E))$ a unit mapping to $1$ in $W(\kappa)$
  \cite[Rem.~6.3, Lemma~6.5; proof of Lemma~6.1, p.~34]{Lau14}; they are crystalline \cite[Thm.~6.6]{Lau14}; and for $p=2$,
  $\varkappa$ is a strict frame homomorphism, so $\varepsilon=1$ \cite[Ex.~6.9]{Lau14}.  Base change along an
  $\varepsilon$-homomorphism $S\to S'$ carries a window with normal decomposition $L\oplus T$ and normal representation
  $\Psi$ to $(S'\otimes L)\oplus(S'\otimes T)$ with $\Psi'(s\otimes l)=\varepsilon\sigma'(s)\otimes\Psi(l)$ and
  $\Psi'(s\otimes x)=\sigma'(s)\otimes\Psi(x)$ \cite[\S2.1, p.~11]{Lau14}.
\end{enumerate}

\emph{The $2$-adic integral canonical models} \cite{KMP16}, in the numbering of the journal version.
\begin{enumerate}[label=(M\arabic*)]
\item \cite[Thm.~2.12, (2.12.1), (2.12.3)]{KMP16}.  There are anti-equivalences $P_a$ from $p$-divisible groups over
  $W/p^{a+1}$ to Breuil windows of level $a$, compatible with reduction; they are Lau's windows
  \cite[Thm.~6.6, Cor.~5.4]{Lau14} composed with Cartier duality.  At $p=2$, $\varkappa$ is strict ((L5)), so the window of
  $\mathcal G^\vee$ and the dual of the window of $\mathcal G$ give the same functor, and
  $\varkappa_{a+1}^*P_a(\mathcal G)\cong\mathbb D\mathrm{isp}(\mathcal G)$, naturally in $\mathcal G$ and compatibly in $a$; at odd
  $p$ the two readings differ by a central scalar of $G(\mathbb W)$ mapping to $1$ in $G(W)$, which changes nothing below.
  $P_0(\mathcal G_0)$ is the contravariant Dieudonn\'e module $M_0=D(\mathcal G_0)(W)$ \cite[\S3.1]{KMP16}.
\item \cite[Def.~3.3, Prop.~3.4, Def.~3.6, (3.8.1), and the first half of the proof of Lemma~3.7]{KMP16}.  Let
  $\mathcal G_0$ be a $p$-divisible group over $\kappa$ with tensors $\{s_{\alpha,0}\}$ on $M_0$ whose stabilizer
  $G\subset\GL(M_0)$ is connected reductive and whose Hodge filtration is split by a cocharacter $\mu_0$ of $G$.  There is
  a quotient $R^{\mathrm{univ}}_G$ of the universal deformation ring $R^{\mathrm{univ}}$, formally smooth over $W$ of
  dimension $\dim G_\kappa-\dim P_\kappa$, such that a $W$-point factors through $R^{\mathrm{univ}}_G$ if and only if it is
  $G$-adapted; the reductions $x_a$ of such a point are $G$-adapted; and for a $G$-adapted lift $x_a$ over $W/p^{a+1}$
  there is an isomorphism $\xi_a\colon\fS_{a+1}\otimes_WM_0\cong P_a(\mathcal G_{x_a})$ carrying $1\otimes s_{\alpha,0}$ to
  the Frobenius-invariant tensors, under which $\mathrm{Fil}^1P_a$ becomes $(E\fS_{a+1}\otimes M'_0)\oplus
  (\fS_{a+1}\otimes\mathrm{Fil}^1M_0)$ for the splitting $M_0=\mathrm{Fil}^1M_0\oplus M'_0$ of a cocharacter $\mu$ of $G$
  lifting $\mu_0$ (on which $\mu$ acts trivially on $M'_0$; replacing $\mu$ by $\mu^{-1}$ if necessary, $\mathrm{Fil}^1M_0$
  has weight $1$), and the induced Frobenius carries $1\otimes\sigma^*s_{\alpha,0}$ to $1\otimes s_{\alpha,0}$.
\item \cite[Prop.~4.6 and its proof]{KMP16}.  $\widehat\cO_{S,t}=R^{\mathrm{univ}}_G$ for $\mathcal G_0=\mathcal G_t$ and the
  crystalline tensors $\{s_{\alpha,\cris,t}\}$; its relative dimension over $W$ is $n^\diamond$; the stabilizer of these
  tensors in $\GL(H_{\cris,t})$ is isomorphic to $G_W$, and the Hodge filtration is split by a cocharacter of it.  At a lift
  $\tilde t\in S(\cO_L)$ there are de~Rham tensors in $\mathrm{Fil}^0$ with stabilizer $G_{\cO_L}$, and the Hodge filtration
  of $H_{\dR,\tilde t}$ is split by a cocharacter of $G_{\cO_L}$.
\item \cite[Prop.~4.8, Prop.~4.10, A.5]{KMP16}.  There is an exact tensor functor $N\mapsto N_\dR$ to filtered vector bundles
  with integrable connection, with $H_{(p)}\mapsto H_\dR$, built as the twist by the torsor of de~Rham tensor frames
  (\cite[4.8]{KMP16}, \cite[Cor.~4.13(2)]{MP16}); its restriction to the formal completion is the evaluation of a crystal,
  with a unique $F$-crystal structure extending that of $H_\cris$; and $L^\diamond_\cris\hookrightarrow\End(H_\cris)$ is an
  inclusion of $F$-crystals whose quotient is an $F$-crystal.  Consequently, for a tensor-preserving isomorphism
  $\xi\colon H\otimes W\cong M_0$, $L^\diamond_{\cris,t}=\xi(L^\diamond\otimes W)\xi^{-1}$.
\end{enumerate}

\emph{Group schemes.}  For a cocharacter $\mu$ of a smooth affine group $G_W$, the subgroups $P_\mu$, $U_\mu$, $L_\mu$ (the
centralizer) and $U^{\mathrm{op}}_\mu=U_{\mu^{-1}}$ are smooth, $P_\mu=L_\mu\ltimes U_\mu$, and $U^{\mathrm{op}}_\mu\times
P_\mu\to G_W$ is an open immersion \cite[Thm.~4.1.7(3), (4), pp.~112--113]{Con14}; for $G_W\subset\GL(H_W)$, $P_\mu$ is the
stabilizer in $G_W$ of the filtration of $\mu$ \cite[Prop.~4.1.10(1), p.~114]{Con14}.  For a smooth affine group scheme
$G$ and a nilpotent ideal $\mathfrak b$ of a ring $B$, $G(B)\to G(B/\mathfrak b)$ is surjective \cite[Exp.~IX, proof of
Cor.~3.3]{SGA3}.  If $\mathfrak b^2=0$, the kernel of $G(B)\to G(B/\mathfrak b)$, inside $\GL(H\otimes B)$, is
$1+\Lie(G)\otimes\mathfrak b$: for $f$ in the ideal of $G\subset\GL(H)$, $f(1+X)=df_1(X)$ since $\mathfrak b^2=0$, and the
conormal sequence of the smooth $G$ at the identity is split.  For a $p$-torsion-free $W$-algebra $B$,
$G(B[1/p])\cap\GL(H\otimes B)=G(B)$, since $G$ is closed in $\GL(H)$ and $B\to B[1/p]$ is injective.  Results of \cite{MP16}, which assumes $p>2$, are cited at $p=2$ only where the proof there does not use
$p>2$: \cite[Cor.~4.13(2)]{MP16} in (M4), \cite[5.14]{MP16} in Corollary~\ref{L0185}, \cite[5.9--5.10]{MP16} in
Proposition~\ref{L0195} and \cite[Prop.~6.13]{MP16} in (K5).

\emph{Clifford modules.}  The following is used in every characteristic.
\begin{lemma}\label{L0174}
Let $\cO$ be a local ring, $L$ a free quadratic $\cO$-module of even rank whose bilinear form is perfect, and $\mathsf H$ a
$C(L)$-module, finite free over $\cO$ and faithful over every residue field of $\cO$ \textup{(}for instance $\mathsf
H=C(L)$\textup{)}.
\begin{enumerate}[label=(\arabic*)]
\item If $w\in L$ is primitive isotropic, then $w^2=0$, and $\ker(w|\mathsf H)=\operatorname{im}(w|\mathsf H)$ is a
  direct summand of rank $\frac12\operatorname{rank}\mathsf H$.
\item \textup{(}$\cO$ a field.\textup{)}  If $w$ is primitive isotropic and $\ell\in L$ kills $\ker(w)$, then
  $\ell\in\cO w$.
\item If $w$ is primitive isotropic and $f\in L$, then $f(\ker w)\subset\ker w$ if and only if $[f,w]=0$.
\item \textup{(}$\cO$ a field.\textup{)}  If $n$, $w$ are primitive isotropic, then $\ker n\cap\ker w=0$ if and only if
  $[n,w]\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $w^2=Q(w)=0$, so $\operatorname{im}w\subset\ker w$.  As the form is perfect and $w$ primitive, there is $w'$ with
$[w,w']=1$, so $ww'+w'w=1$.  If $wh=0$ then $h=w(w'h)\in\operatorname{im}w$.  The element $e=ww'$ is idempotent,
$e^2=w(1-ww')w'=e$, with image $w\mathsf H$ (as $wh=e(wh)$), so $w\mathsf H$ is a direct summand; $w$ maps $w'w\mathsf H$
injectively onto $w\mathsf H$, and $\mathsf H=w\mathsf H\oplus w'w\mathsf H$, so $\operatorname{rank}w\mathsf H=\frac12
\operatorname{rank}\mathsf H$.

(2) $\ell w\mathsf H=\ell(\ker w)=0$, so $\ell w=0$ in $C(L)$ by faithfulness.  Its image in
$\mathrm{gr}_2C(L)=\wedge^2L$ \cite[Ch.~IX, \S9]{Bou59} is $\ell\wedge w=0$, and $w\ne0$, so $\ell\in\cO w$. (For $L$ free with basis $e_1,\dots,e_n$, choose a bilinear form $\beta$ on $L$ with $\beta(v,v)=Q(v)$, e.g.
$\beta(e_i,e_j)=[e_i,e_j]$ for $i<j$, $Q(e_i)$ for $i=j$, $0$ for $i>j$; then $v\mapsto(\omega\mapsto v\wedge\omega+
\iota_{\beta(v,\cdot)}\omega)$ satisfies $v\cdot v=Q(v)$ on $\wedge L$, so $\wedge L$ is a left $C(L)$-module, and
$c\mapsto c\cdot1$ sends $e_{i_1}\cdots e_{i_k}$, $i_1<\dots<i_k$, to $e_{i_1}\wedge\dots\wedge e_{i_k}$ plus terms in
$\wedge^{<k}L$.  Hence these products, which span $C(L)$ by the relations $e_je_i=-e_ie_j+[e_i,e_j]$ and $e_i^2=Q(e_i)$,
are linearly independent, $C(L)$ is free of rank $2^n$, and $\wedge^kL\to F_kC(L)/F_{k-1}C(L)$ is an isomorphism,
$F_kC(L)$ being the span of products of at most $k$ elements of $L$.)

(3) $fw=[f,w]-wf$.  If $[f,w]=0$, then $f(w\mathsf H)=-w(f\mathsf H)\subset w\mathsf H$.  Conversely, if $f(w\mathsf
H)\subset w\mathsf H$, then $[f,w]\mathsf H=(fw+wf)\mathsf H\subset w\mathsf H$, so the scalar $[f,w]$ kills the nonzero
free module $\mathsf H/w\mathsf H$, and is $0$.

(4) If $[n,w]=c\ne0$ and $h\in\ker n\cap\ker w$, then $ch=n(wh)+w(nh)=0$.  If $[n,w]=0$: when $n\in\cO w$ the two kernels
coincide and are nonzero; otherwise $nw=-wn$, so $nw\mathsf H\subset\ker n\cap\ker w$, and $nw\ne0$ in $C(L)$ since its image
$n\wedge w$ in $\wedge^2L$ is nonzero, so $nw\mathsf H\ne0$ by faithfulness.
\end{proof}

\subsection{Special endomorphisms over small extensions}
\label{L0175}

\emph{Standing data.}
\begin{enumerate}[label=(D\arabic*)]
\item $H$, $G$, $L^\diamond$ as above; so $\Ad(g)(L^\diamond\otimes B)=L^\diamond\otimes B$ for every $\Z_{(p)}$-algebra $B$
  and $g\in G(B)$, and $\End(H)/L^\diamond$ is torsion-free.
\item $\xi\colon H\otimes W\cong M_0=D(\mathcal G_t)(W)$ carries the tensors $s_\alpha$ to $s_{\alpha,\cris,t}$; it exists by
  (M3) (the tensor-preserving isomorphisms form a torsor under the smooth connected $G_W$ over $W$ with finite residue
  field, trivial by Lang's theorem and Hensel's lemma).  Through $\xi$, $G_W$ is the stabilizer of the tensors in
  $\GL(M_0)$, and $L^\diamond_{\cris,t}=L^\diamond\otimes W$ (M4).  We identify $M_0=H_W:=H\otimes W$.
\item $\mu\colon\Gm\to G_W$ is a cocharacter lifting $\mu_0$ with weights $0$ and $1$ on $H_W$:
  $H_W=H^{(0)}\oplus H^{(1)}$ with $H^{(1)}\otimes\kappa=\mathrm{Fil}^1(M_0\otimes\kappa)$ (M2).  It grades
  $\End(H_W)=E_{-1}\oplus E_0\oplus E_1$, and, since $\mu$ lies in $G$, $L^\diamond_W=L^\diamond_{-1}\oplus L^\diamond_0\oplus
  L^\diamond_1$ with $L^\diamond_i=L^\diamond_W\cap E_i$.  The weights of $L^\diamond$ are $-1,0,1$ with multiplicities $1,n^\diamond,1$
  (Lemma~\ref{L0189}(2) below, whose proof uses only Lemma~\ref{L0174} and the statements (K2), (K3), which are
  (M3), (M4)), so $L^\diamond_1=W\,w_\mu$ is a direct summand, $w_\mu$ is primitive, and it is
  isotropic, $\mu$ preserving $Q$: $Q(w_\mu)=Q(\mu(z)w_\mu\mu(z)^{-1})=z^2Q(w_\mu)$.  And $H^{(1)}=\ker(w_\mu)$: $w_\mu$ has
  weight $1$, so $H^{(1)}\subset\ker w_\mu$, and both are direct summands of rank $\frac12\operatorname{rank}H$
  (Lemma~\ref{L0174}(1)).
\item $M_0$ is the $\mathcal D_\kappa$-window $(M_0,H^{(1)}\oplus pH^{(0)},F_0,p^{-1}F_0)$ (M1), with normal representation
  $\Psi_0=F_0|_{H^{(0)}}\oplus p^{-1}F_0|_{H^{(1)}}$, a $\sigma$-linear bijection of $H_W$.  Write $\Psi_0=u_0\circ(1\otimes\sigma)$,
  with $1\otimes\sigma$ taken with respect to the $\Z_{(p)}$-structure $H$.  Then $u_0\in G(W)$: $F_0=u_0\circ\mu^\sigma(p)\circ
  (1\otimes\sigma)$ fixes the tensors, $1\otimes\sigma$ fixes them, and $\mu^\sigma(p)\in G(W[1/p])$, so $u_0\in
  G(W[1/p])\cap\GL(H_W)=G(W)$.  (Lau's unit is written $\upsilon_0$.)
\end{enumerate}

\emph{$G$-windows.}  Let $\mathcal A=(S,\mathfrak J,R,\sigma,\sigma_1)$ be a frame with $S$ a local $W$-algebra, $\sigma$
extending the Frobenius of $W$, and constant $\theta$.  For $u\in G(S)$ let $\mathcal P_{\mathcal A}(u)$ be the
$\mathcal A$-window with $P=H_W\otimes_WS$, normal decomposition $H^{(0)}_S\oplus H^{(1)}_S$, $Q=H^{(1)}_S\oplus\mathfrak
JH^{(0)}_S$ and $\Psi=u\circ(1\otimes\sigma)$.  For $\alpha\in\End_S(P)=\End(H_W)\otimes_WS$ write
$\alpha=\alpha_{-1}+\alpha_0+\alpha_1$ with $\alpha_i\in E_i\otimes S$; then $\alpha(Q)\subset Q$ if and only if
$\alpha_{-1}\in E_{-1}\otimes\mathfrak J$.  On the subring $\End_Q$ of such $\alpha$ put
\[
  \Phi_\mu(\alpha)=\sigma_1(\alpha_{-1})+\sigma(\alpha_0)+\theta\sigma(\alpha_1),
\]
where $\sigma$ and $\sigma_1$ act on coefficients in a $\Z_{(p)}$-basis of $\End(H)$ adapted to the grading.

\begin{lemma}\label{L0176}
\begin{enumerate}[label=(\arabic*)]
\item $\Phi_\mu\colon\End_Q\to\End_S(P)$ is a $\sigma$-linear ring homomorphism.
\item For $u,u'\in G(S)$, an $S$-linear $h\colon P\to P$ is a morphism of windows $\mathcal P_{\mathcal A}(u)\to\mathcal
  P_{\mathcal A}(u')$ if and only if $h\in\End_Q$ and $h\circ u=u'\circ\Phi_\mu(h)$.
\item $\Phi_\mu$ maps $(L^\diamond\otimes S)\cap\End_Q$ into $L^\diamond\otimes S$, and $\Ad(u)$ preserves $L^\diamond\otimes S$; so
  $\Phi_u:=\Ad(u)\circ\Phi_\mu$ maps $(L^\diamond\otimes S)\cap\End_Q$ into $L^\diamond\otimes S$.
\item $\Phi_\mu$ maps $(\mathfrak g\otimes S)\cap\End_Q$ into $\mathfrak g\otimes S$, $\mathfrak g=\Lie G\subset\End(H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Additivity and $\sigma$-linearity are clear.  Since $H$ has weights $0$ and $1$ only, $E_{\pm2}=0$, and products of two
components of weight $-1$, or of weight $1$, vanish.  In weight $-1$:
$\sigma_1(\alpha_{-1})\sigma(\beta_0)+\sigma(\alpha_0)\sigma_1(\beta_{-1})=\sigma_1(\alpha_{-1}\beta_0+\alpha_0\beta_{-1})$, by
$\sigma_1(as)=\sigma_1(a)\sigma(s)$.  In weight $0$:
$\sigma(\alpha_0)\sigma(\beta_0)+\sigma_1(\alpha_{-1})\theta\sigma(\beta_1)+\theta\sigma(\alpha_1)\sigma_1(\beta_{-1})=
\sigma(\alpha_0\beta_0+\alpha_{-1}\beta_1+\alpha_1\beta_{-1})$, by $\theta\sigma_1(a)=\sigma(a)$ on $\mathfrak J$ \cite[\S2.1]{Lau14}.
In weight $1$: $\theta\sigma(\alpha_0\beta_1+\alpha_1\beta_0)$.  And $\Phi_\mu(1)=1$.

(2) A morphism is an $S$-linear $h$ with $h(Q)\subset Q'$, $F'h=hF$ on $P$ and $F'_1h=hF_1$ on $Q$; in a normal decomposition
the last two hold if and only if they hold for $F$ on $H^{(0)}_S$ and $F_1$ on $H^{(1)}_S$, the others following from
$F_1(ax)=\sigma_1(a)F(x)$ and $F=\theta F_1$ on $Q$.  For $l\in H^{(1)}_S$, $h(l)=h_0l+h_{-1}l$ with $h_{-1}l\in\mathfrak J
H^{(0)}_S$, so $F'_1(hl)=\Psi'(h_0l)+\sigma_1(h_{-1})\Psi'(l)$.  For $x\in H^{(0)}_S$, $F'(hx)=\Psi'(h_0x)+\theta\Psi'(h_1x)$, as
$F'=\theta F'_1$ on $H^{(1)}_S$.  Since $\Psi'=u'(1\otimes\sigma)$ and $(1\otimes\sigma)(h_iy)=\sigma(h_i)(1\otimes\sigma)(y)$, the two
conditions read $h\,u\,(1\otimes\sigma)=u'\,\Phi_\mu(h)\,(1\otimes\sigma)$ on $H^{(1)}_S$ and on $H^{(0)}_S$; and
$(1\otimes\sigma)(P)$ generates $P$.

(3) $1\otimes\sigma$ maps $L^\diamond_i\otimes_WS$ into $L^\diamond\otimes S$, $L^\diamond$ being defined over $\Z_{(p)}$, and $\sigma_1$,
$\sigma$, $\theta\sigma$ act on coefficients; and $(L^\diamond\otimes S)\cap(E_{-1}\otimes\mathfrak J)=L^\diamond_{-1}\otimes\mathfrak J$,
each $L^\diamond_i$ being a direct summand of $E_i$ by (D1).  $\Ad(u)$ preserves $L^\diamond\otimes S$ by (D1).

(4) The same argument, $\mathfrak g$ being defined over $\Z_{(p)}$, graded by $\mu$, and $\Ad(G)$-stable.
\end{proof}

\emph{The relative frame of a small extension.}  Let $\cO\to\overline\cO$ be a small extension in $\mathrm{Art}_W$ with
kernel $I$, equipped with the trivial divided powers ($\gamma_n=0$ for $n\ge2$), which are nilpotent; no compatibility with
the divided powers of $p$ is used.  Put $S=\mathbb W(\cO)$, $\overline S=\mathbb W(\overline\cO)$ and $\mathfrak b=\ker(S\to\overline
S)=\widehat W(I)$.  Write $I_{[k]}$ for the elements of $\widehat W(I)$ supported in Witt coordinate $k$.

\begin{lemma}\label{L0177}
\begin{enumerate}[label=(\arabic*)]
\item In Witt coordinates $\mathfrak b=\bigoplus_{k\ge0}I_{[k]}$ as an abelian group, and $x\in S$ acts on $I_{[k]}$ through
  $w_k(x)$ modulo $\mathfrak m_\cO$.  Hence $\widehat W(\mathfrak m_\cO)\cdot\mathfrak b=0$, $\mathfrak b^2=0$, each
  $\mathfrak b_{\le k}=\bigoplus_{j\le k}I_{[j]}$ is an $S$-submodule, and $S$ acts on $\mathfrak b$ through $S\to W$.
\item $f(\mathfrak b)=0$.
\item $\mathcal D_{\cO/\overline\cO}=(S,\tilde{\mathfrak J},\overline\cO,f,\tilde\sigma_1)$ with $\tilde{\mathfrak J}=\ker(S\to\overline
  \cO)=\mathbb I_\cO\oplus I_{[0]}$, $\tilde\sigma_1=\mathbb f_1$ on $\mathbb I_\cO$ and $\tilde\sigma_1=0$ on $I_{[0]}$; on
  $\mathfrak b$, $\tilde\sigma_1$ is the shift $[a_0,a_1,a_2,\dots]\mapsto[a_1,a_2,\dots]$.  So $\tilde\sigma_1(\mathfrak
  b_{\le k})\subset\mathfrak b_{\le k-1}$ and $\tilde\sigma_1(\mathfrak b_{\le0})=0$.
\item The identity of $S$ and the projection $S\to\overline S$ are strict frame homomorphisms $\mathcal D_\cO\to\mathcal
  D_{\cO/\overline\cO}\to\mathcal D_{\overline\cO}$, and $\tilde{\mathfrak J}$ is the preimage of $\mathbb I_{\overline\cO}$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is (L3) for the trivial divided powers.  For them the divided Witt polynomials reduce to their last term, so the
logarithmic coordinates are the Witt coordinates, and $W(I)\cong I^{\mathbf N}$ as $W(\cO)$-modules, $x$ acting on the
$k$-th component by $w_k(x)$ \cite[\S1.3]{Lau14}; as $\mathfrak m_\cO I=0$, $w_k(x)$ acts through its residue class, and
products of two elements of $W(I)$, or of $W(\mathfrak m_\cO)$ and $W(I)$, vanish.  This is (1).  $f([b_0,b_1,\dots])=
[pb_1,pb_2,\dots]$ \cite[\S1.3]{Lau14} and $pI=0$ give (2).  (3) is the formula of (L3): the factors $w_k(\upsilon_0^{-1})$
are $\equiv1\bmod p$, since $\upsilon_0$ maps to $1$ in $W(\F_p)$, and $pI=0$; and $\tilde{\mathfrak J}=\mathbb I_\cO\oplus
I_{[0]}$ because $\xi-[\xi_0]\in\mathbb I_\cO$ when $\xi_0\in I$.  (4) is \cite[\S2.4]{Lau14}.
\end{proof}

Write $\widetilde{\mathcal P}(u)=\mathcal P_{\mathcal D_{\cO/\overline\cO}}(u)$ for $u\in G(S)$, and $\widetilde\Phi_\mu$,
$\widetilde\Phi_u$ for the operators over $\mathcal D_{\cO/\overline\cO}$.  By Lemma~\ref{L0177}(4), every $S$-linear
lift of an element of $\End_Q$ over $\overline S$ lies in $\End_{\widetilde Q}$ over $S$.

\begin{lemma}\label{L0178}
Let $u,u'\in G(S)$ with images $\bar u,\bar u'\in G(\overline S)$ and $u_\kappa,u'_\kappa\in G(W)$.
\begin{enumerate}[label=(\arabic*)]
\item For $\beta\in\End(H_W)\otimes_W\mathfrak b$, $\widetilde\Phi_\mu(\beta)=\tilde\sigma_1(\beta_{-1})$.  The operator
  $N(\beta)=u'\circ\tilde\sigma_1(\beta_{-1})\circ u^{-1}=u'_\kappa\circ\tilde\sigma_1(\beta_{-1})\circ u_\kappa^{-1}$ maps
  $\End(H_W)\otimes\mathfrak b_{\le k}$ into $\End(H_W)\otimes\mathfrak b_{\le k-1}$ and kills $\End(H_W)\otimes\mathfrak
  b_{\le0}$; so $N$ is nilpotent on every element.
\item Every morphism $\bar h\colon\mathcal P_{\mathcal D_{\overline\cO}}(\bar u)\to\mathcal P_{\mathcal D_{\overline\cO}}(\bar u')$
  lifts to a unique morphism $\tilde h\colon\widetilde{\mathcal P}(u)\to\widetilde{\mathcal P}(u')$, and for any $S$-linear lift
  $h'$ of $\bar h$,
  \[
    \tilde h=h'+\sum_{k\ge0}N^k(\delta),\qquad\delta=u'\circ\widetilde\Phi_\mu(h')\circ u^{-1}-h'\in\End(H_W)\otimes\mathfrak b.
  \]
\item Let $P=H_W\otimes_WS$.  The submodules $Q\subset P$ with $\mathbb I_\cO P\subset Q$, $P/Q$ free over $\cO$ and
  $Q+\mathfrak bP=\widetilde Q$ correspond to the direct summands $\mathrm{Fil}\subset P/\mathbb I_\cO P=H_W\otimes_W\cO$ lifting
  $H^{(1)}\otimes\overline\cO$.  For each, $\widetilde{\mathcal P}(u)_{\mathrm{Fil}}=(P,Q,F,\tilde F_1|_Q)$ is a $\mathcal
  D_\cO$-window, and $\mathcal P_{\mathcal D_\cO}(u)=\widetilde{\mathcal P}(u)_{H^{(1)}\otimes\cO}$.  Every deformation of
  $\mathcal P_{\mathcal D_{\overline\cO}}(\bar u)$ over $\cO$ is isomorphic, as a deformation, to $\widetilde{\mathcal
  P}(u)_{\mathrm{Fil}}$ for exactly one $\mathrm{Fil}$; and a morphism $\tilde h\colon\widetilde{\mathcal P}(u)\to\widetilde{\mathcal
  P}(u')$ is a morphism $\widetilde{\mathcal P}(u)_{\mathrm{Fil}}\to\widetilde{\mathcal P}(u')_{\mathrm{Fil}'}$ if and only if
  $(\tilde h\bmod\mathbb I_\cO)(\mathrm{Fil})\subset\mathrm{Fil}'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\widetilde\Phi_\mu(\beta)=\tilde\sigma_1(\beta_{-1})+f(\beta_0)+\theta f(\beta_1)$, and $f(\mathfrak b)=0$.  The maps
$u'\circ(\cdot)\circ u^{-1}$ and $\beta\mapsto\beta_{-1}$ are $S$-linear, so they preserve each $\End(H_W)\otimes\mathfrak b_{\le
k}$, and $S$ acts on $\mathfrak b$ through $W$ (Lemma~\ref{L0177}(1)); $\tilde\sigma_1$ lowers the index
(Lemma~\ref{L0177}(3)).

(2) By Lemma~\ref{L0176}(2) a morphism is an $\tilde h\in\End_{\widetilde Q}$ with $\tilde h=u'\widetilde\Phi_\mu(\tilde
h)u^{-1}$.  Reduction to $\overline S$ commutes with $\widetilde\Phi_\mu$ (a strict homomorphism), so $\delta\in\End(H_W)\otimes
\mathfrak b$.  For $\tilde h=h'+\beta$ with $\beta\in\End(H_W)\otimes\mathfrak b$ the equation reads $\beta-N(\beta)=\delta$,
whose unique solution is $\beta=\sum_kN^k(\delta)$, a finite sum by (1).  (This is \cite[Prop.~2.8]{Lau14} in the present case.)

(3) This is \cite[Cor.~2.10]{Lau14} with its proof.  The point to check is that $\tilde F_1(Q)$ generates $P$: $Q+I_{[0]}P=
\widetilde Q$, and $\tilde F_1([a]y)=\tilde\sigma_1([a])F(y)=0$ for $a\in I$, so $\tilde F_1(Q)=\tilde F_1(\widetilde Q)$.  A
morphism of $\mathcal D_\cO$-windows is a morphism of the relative windows respecting the submodules $Q$.
\end{proof}

\begin{lemma}\label{L0179}
\begin{enumerate}[label=(\arabic*)]
\item Let $u\in G(S)$ with image $\bar u$, and let $\bar\alpha$ be an endomorphism of $\mathcal P_{\mathcal D_{\overline\cO}}(\bar u)$
  with $\bar\alpha\in L^\diamond\otimes\overline S$.  Then the unique endomorphism $\tilde\alpha$ of $\widetilde{\mathcal P}(u)$ lifting
  $\bar\alpha$ lies in $L^\diamond\otimes S$.
\item Let $u,u'\in G(S)$ have the same image in $G(\overline S)$.  Then the unique isomorphism $\tilde h\colon\widetilde{\mathcal
  P}(u)\to\widetilde{\mathcal P}(u')$ lifting the identity lies in $1+\mathfrak g\otimes\mathfrak b\subset G(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $L^\diamond$ is free and $S\to\overline S$ surjective, so choose a lift $\alpha'\in L^\diamond\otimes S$ of $\bar\alpha$.  By
Lemma~\ref{L0176}(3), $\widetilde\Phi_u(\alpha')\in L^\diamond\otimes S$, so $\delta=\widetilde\Phi_u(\alpha')-\alpha'$ lies in
$(L^\diamond\otimes S)\cap(\End(H)\otimes\mathfrak b)=L^\diamond\otimes\mathfrak b$, as $\End(H)/L^\diamond$ is free (D1).  The operator
$N=\Ad(u)\circ\tilde\sigma_1\circ\mathrm{pr}_{-1}$ maps $L^\diamond\otimes\mathfrak b$ into itself: $\mathrm{pr}_{-1}$ does because
$L^\diamond_W$ is $\mu$-graded, $\tilde\sigma_1$ because it acts on coefficients and $1\otimes\sigma$ preserves $L^\diamond$, and
$\Ad(u)$ by (D1).  By Lemma~\ref{L0178}(2), $\tilde\alpha=\alpha'+\sum_kN^k(\delta)\in L^\diamond\otimes S$.

(2) Take $h'=1$ in Lemma~\ref{L0178}(2): $\delta=u'u^{-1}-1$, which lies in $\mathfrak g\otimes\mathfrak b$, the kernel of
$G(S)\to G(\overline S)$ being $1+\mathfrak g\otimes\mathfrak b$ ($\mathfrak b^2=0$).  For $X\in\End(H_W)\otimes\mathfrak b$,
$u'Xu^{-1}=(u'u^{-1})\Ad(u)X=\Ad(u)X$, since $(u'u^{-1}-1)X\in\mathfrak b^2=0$; so $N=\Ad(u)\circ\tilde\sigma_1\circ\mathrm{pr}_{-1}$ on
$\mathfrak b$-valued elements, and it preserves $\mathfrak g\otimes\mathfrak b$ by the argument of (1) with
Lemma~\ref{L0176}(4).  So $\tilde h=1+\sum_kN^k(\delta)\in1+\mathfrak g\otimes\mathfrak b$.
\end{proof}

\emph{The open cell.}  Let $P_\mu\subset G_W$ be the stabilizer of the filtration of $\mu$, with Lie algebra $\mathfrak g_0\oplus\mathfrak
g_1$, $U_\mu$ its unipotent radical (Lie algebra $\mathfrak g_1$), $L_\mu$ the centralizer of $\mu$, and $U^{\mathrm{op}}_\mu$ the
opposite unipotent group, with Lie algebra $\mathfrak u^{\mathrm{op}}=\mathfrak g_{-1}$.
\begin{enumerate}[label=(\Alph*)]
\item $U^{\mathrm{op}}_\mu=1+\mathfrak u^{\mathrm{op}}$ and $U_\mu=1+\mathfrak g_1$ as subschemes of $\GL(H_W)$, and the same holds
  for $\mu^\sigma$.  Indeed, elements of $E_{-1}$ square to $0$ on $H$, so over $W[1/p]$ the exponential gives
  $U^{\mathrm{op}}_{\mu,W[1/p]}=1+\mathfrak u^{\mathrm{op}}_{W[1/p]}$; both sides are closed subschemes of $\GL(H_W)$, flat over $W$,
  with this generic fibre, and a $W$-flat closed subscheme is the closure of its generic fibre.  Likewise for $U_\mu$.
\item If $B$ is a local $W$-algebra with an ideal $\mathfrak j$ in its radical, and $h\in G(B)$ has image in $P_\mu(B/\mathfrak j)$,
  then $h=(1+N)q$ with $N\in\mathfrak u^{\mathrm{op}}\otimes\mathfrak j$ and $q\in P_\mu(B)$.  Indeed, the closed point of $\Spec B$
  maps into the open cell, hence so does $\Spec B$: $h=nq$ with $n\in U^{\mathrm{op}}_\mu(B)$, $q\in P_\mu(B)$; modulo $\mathfrak j$, $n$
  lies in $U^{\mathrm{op}}_\mu\cap P_\mu=1$; and (A) applies.
\end{enumerate}

\begin{lemma}\label{L0180}
Let $\mathcal A$ be a frame as above with $\mathfrak J$ in the radical of $S$.  If $h\in G(S)\cap\End_Q$, then $\Phi_\mu(h)\in G(S)$.
So for $u\in G(S)$, $u'=h\,u\,\Phi_\mu(h)^{-1}\in G(S)$, and $h\colon\mathcal P_{\mathcal A}(u)\to\mathcal P_{\mathcal A}(u')$ is an
isomorphism.
\end{lemma}

\begin{proof}
$h\in\End_Q$ means that $h\bmod\mathfrak J$ has no component of weight $-1$, that is, lies in $P_\mu(S/\mathfrak J)$.  By (B),
$h=(1+N)\,l\,(1+N^+)$ with $N\in\mathfrak u^{\mathrm{op}}\otimes\mathfrak J$, $l\in L_\mu(S)$, $N^+\in\mathfrak g_1\otimes S$, all in $\End_Q$.
By Lemma~\ref{L0176}(1), $\Phi_\mu(h)=(1+\sigma_1(N))\,\sigma(l)\,(1+\theta\sigma(N^+))$, where $\sigma(l)$ is the image of
$l$ under the endomorphism of $G(S)$ induced by $\sigma$ ($G$ is defined over $\Z_{(p)}$); $1+\sigma_1(N)$ and $1+\theta\sigma(N^+)$
lie in $U^{\mathrm{op}}_{\mu^\sigma}(S)$ and $U_{\mu^\sigma}(S)$ by (A) for $\mu^\sigma$, as $1\otimes\sigma$ carries $\mathfrak g_i$ to
the $i$-th graded piece for $\mu^\sigma$.  The rest is Lemma~\ref{L0176}(2), $\Phi_\mu(h)$ having the inverse
$\Phi_\mu(h^{-1})$.
\end{proof}

\emph{The family.}  Let $N_1,\dots,N_d$ be a $W$-basis of $\mathfrak u^{\mathrm{op}}$, $d=\dim G_\kappa-\dim P_\kappa$ ($=n^\diamond$ for
$\mathrm{GSpin}$), and $R^\flat=W[[y_1,\dots,y_d]]$.  For $\cO\in\mathrm{Art}_W$ and $y\in\Hom_W(R^\flat,\cO)=\mathfrak m_\cO^d$ put
\[
  g[y]=1+\sum_i[y_i]N_i\in U^{\mathrm{op}}_\mu(\mathbb W(\cO))\subset G(\mathbb W(\cO)),\qquad u_y=g[y]\,u_0,\qquad
  \mathcal P_\cO(y)=\mathcal P_{\mathcal D_\cO}(u_y),
\]
with $[y_i]\in\widehat W(\mathfrak m_\cO)$ the Teichm\"uller representative.  As $g[y]$ maps to $1$ in $G(W)$, $\mathcal P_\cO(y)$ is a
deformation of $\mathcal P_{\mathcal D_\kappa}(u_0)=\mathbb D\mathrm{isp}(\mathcal G_t)$, and the construction commutes with base change
in $\cO$.  Let $\mathrm{Def}(\cO)$ be the set of deformations of $\mathbb D\mathrm{isp}(\mathcal G_t)$ over $\cO$; by (L2) it is the set
of deformations of $\mathcal G_t$, pro-represented by $R^{\mathrm{univ}}$.  Let $c(\cO)\colon\Hom_W(R^\flat,\cO)\to\mathrm{Def}(\cO)$,
$y\mapsto[\mathcal P_\cO(y)]$.

\begin{lemma}\label{L0181}
For every $\cO\in\mathrm{Art}_W$:
\begin{enumerate}[label=(\arabic*)]
\item $c(\cO)$ is injective;
\item for every $u\in G(\mathbb W(\cO))$ lifting $u_0$ there are $y\in\mathfrak m_\cO^d$ and $h\in G(\mathbb W(\cO))$ mapping to $1$ in
  $G(W)$ such that $h$ is an isomorphism of $\mathcal D_\cO$-windows $\mathcal P_{\mathcal D_\cO}(u)\cong\mathcal P_\cO(y)$; so the image of
  $c(\cO)$ is the set $U^{\mathrm{disp}}(\cO)$ of deformations isomorphic to $\mathcal P_{\mathcal D_\cO}(u)$ for some
  $u\in G(\mathbb W(\cO))$ lifting $u_0$;
\item $c$ is induced by a surjection $R^{\mathrm{univ}}\to R^\flat$; so $U^{\mathrm{disp}}=\Spf R^\flat$ is a closed formal subscheme
  of $\Spf R^{\mathrm{univ}}$, formally smooth over $W$ of relative dimension $d$.
\end{enumerate}
Moreover, for every $u\in G(\mathbb W(\cO))$ lifting $u_0$, an automorphism of the deformation $\mathcal P_{\mathcal D_\cO}(u)$ of
$\mathbb D\mathrm{isp}(\mathcal G_t)$ that lifts the identity of the fibre over $\kappa$ is the identity.
\end{lemma}

\begin{proof}
\emph{Rigidity.}  By induction on the length of $\cO$: over a small extension, an automorphism lifting the identity over
$\overline\cO$ is the identity, by the uniqueness in Lemma~\ref{L0178}(2) applied to $\bar h=1$.

We prove (1) and (2) by induction on the length of $\cO$; for $\cO=\kappa$ take $y=0$, $h=1$.  Let $\cO\to\overline\cO$ be a small
extension with kernel $I$, in the notation of Lemma~\ref{L0177}.

\emph{The fibres.}  Let $y\in\mathfrak m_\cO^d$ and $\nu\in I^d$.  Then $[y_i+\nu_i]=[y_i]+[\nu_i]$, the Witt addition polynomials
having no pure terms and $y_i\nu_i=0$; also $[\nu_i][y_j]=0$ and $N_iN_j=0$.  So $u_{y+\nu}=(1+N_\nu)u_y$ with
$N_\nu=\sum_i[\nu_i]N_i\in\mathfrak u^{\mathrm{op}}\otimes I_{[0]}$.  In Lemma~\ref{L0178}(2) with $h'=1$, $\delta=N_\nu$ and
$N(\delta)=0$, since $\tilde\sigma_1$ kills $I_{[0]}$; so $\tilde h_\nu=1+N_\nu\colon\widetilde{\mathcal P}(u_y)\cong\widetilde{\mathcal
P}(u_{y+\nu})$ lifts the identity.  It carries the $Q$ of $\widetilde{\mathcal P}(u_y)_{\mathrm{Fil}_\nu}$ onto that of $\mathcal
P_\cO(y+\nu)$, where $\mathrm{Fil}_\nu=(1-n_\nu)(H^{(1)}\otimes\cO)$ and $n_\nu=\sum_i\nu_iN_i\in\mathfrak u^{\mathrm{op}}\otimes I$.  So
$\mathcal P_\cO(y+\nu)\cong\widetilde{\mathcal P}(u_y)_{\mathrm{Fil}_\nu}$ as deformations (Lemma~\ref{L0178}(3));
$\mathrm{Fil}_\nu$ is the graph of $-n_\nu$, and $\nu\mapsto n_\nu$ is injective, as $\Lie(G_\kappa)\subset\End(H_\kappa)$.

(1) If $c(y)=c(y')$, then $\bar y=\bar y'$ by induction, so $y'=y+\nu$, and there is an isomorphism
$\widetilde{\mathcal P}(u_y)_{\mathrm{Fil}_\nu}\cong\widetilde{\mathcal P}(u_y)_{\mathrm{Fil}_0}$ of deformations of the fibre over
$\kappa$.  Its reduction over $\overline\cO$ is an automorphism of the deformation $\mathcal P_{\overline\cO}(\bar y)$, hence the
identity by rigidity.  So it is an isomorphism of lifts of the window over $\overline\cO$, and the uniqueness in
Lemma~\ref{L0178}(3) gives $\mathrm{Fil}_\nu=\mathrm{Fil}_0$, so $n_\nu=0$ and $\nu=0$.

(2) By induction there are $\bar y$ and $\bar h\in G(\overline S)$ for $\bar u$.  Lift $\bar y$ to $y_1\in\mathfrak m_\cO^d$ and $\bar h$
to $h_1\in G(S)$ ($G$ is smooth, $S\to\overline S$ surjective with nilpotent kernel); $h_1\in\End_{\widetilde Q}$.  By
Lemma~\ref{L0180} over $\mathcal D_{\cO/\overline\cO}$, $u_1=h_1u\widetilde\Phi_\mu(h_1)^{-1}\in G(S)$ and $h_1\colon\widetilde{\mathcal
P}(u)\cong\widetilde{\mathcal P}(u_1)$; the image of $u_1$ in $G(\overline S)$ is $\bar u_{\bar y}$, which is also the image of
$u_{y_1}$.  By Lemma~\ref{L0179}(2) there is $h_2\in1+\mathfrak g\otimes\mathfrak b$ with $h_2\colon\widetilde{\mathcal
P}(u_1)\cong\widetilde{\mathcal P}(u_{y_1})$.  Put $h_3=h_2h_1\in G(S)$; it lifts $\bar h$, and $\mathcal P_{\mathcal
D_\cO}(u)=\widetilde{\mathcal P}(u)_{H^{(1)}\otimes\cO}\cong\widetilde{\mathcal P}(u_{y_1})_{\mathrm{Fil}'}$ with
$\mathrm{Fil}'=\bar h_3(H^{(1)}\otimes\cO)$, $\bar h_3\in G(\cO)$ the image of $h_3$ modulo $\mathbb I_\cO$.  As $\bar h_3\bmod I$
lies in $P_\mu(\overline\cO)$, (B) over $\cO$ with $\mathfrak j=I$ gives $\bar h_3=(1+n')q$ with $n'\in\mathfrak u^{\mathrm{op}}\otimes I$
and $q\in P_\mu(\cO)$, so $\mathrm{Fil}'=(1+n')(H^{(1)}\otimes\cO)$.  Choose $\nu\in I^d$ with $n_\nu=-n'$ and put $y=y_1+\nu$.
By the fibre computation, $\tilde h_\nu=1+N_\nu\colon\widetilde{\mathcal P}(u_{y_1})\cong\widetilde{\mathcal P}(u_y)$, and
$(1+n_\nu)(\mathrm{Fil}')=H^{(1)}\otimes\cO$.  So $h=\tilde h_\nu h_3\in G(S)$ is an isomorphism of $\mathcal D_\cO$-windows
$\mathcal P_{\mathcal D_\cO}(u)\cong\mathcal P_\cO(y)$ (Lemma~\ref{L0178}(3)); it lifts $\bar h$, hence $1$.

(3) $c$ is a morphism between pro-representable functors on $\mathrm{Art}_W$, so it is induced by a local $W$-homomorphism
$R^{\mathrm{univ}}\to R^\flat$.  By (1) at $\cO=\kappa[\epsilon]$ it is injective on tangent spaces, hence surjective on
cotangent spaces modulo $p$, hence surjective, both rings being complete local noetherian with the same residue field.
\end{proof}

\begin{lemma}\label{L0182}
As closed formal subschemes of $\Spf R^{\mathrm{univ}}$, $U=U^{\mathrm{disp}}$.  So for every $\cO\in\mathrm{Art}_W$ and $x\in U(\cO)$
there is a unique $y(x)\in\mathfrak m_\cO^d$ with
\[
  \mathbb D\mathrm{isp}(\mathcal G_x)\cong\mathcal P_{\mathcal D_\cO}(u_x)\ \text{as deformations of }\mathbb D\mathrm{isp}(\mathcal G_t)=
  \mathcal P_{\mathcal D_\kappa}(u_0),\qquad u_x=g[y(x)]\,u_0\in G(\mathbb W(\cO)),
\]
and these isomorphisms are unique and compatible with base change in $\cO$.
\end{lemma}

\begin{proof}
Write $R_G=R^{\mathrm{univ}}_G=\widehat\cO_{S,t}$ (M3), $\mathfrak a=\ker(R^{\mathrm{univ}}\to R_G)$ and $\mathfrak a^\flat=
\ker(R^{\mathrm{univ}}\to R^\flat)$.

\emph{Step 1: $W$-points of $U$ lie in $U^{\mathrm{disp}}$.}  Let $x\in U(W)$, $a\ge0$, $\cO_a=W/p^{a+1}$ and $x_a\in U(\cO_a)$.
Apply (M2), with $\fS=W[[z]]$, $E=p-z$, and the Breuil frame $\mathfrak B_{a+1}=(\fS_{a+1},E\fS_{a+1},\cO_a,\varphi,\varphi_1)$, whose
constant is $\varphi(E)$.  The point $x$ is $G$-adapted, so $x_a$ is (M2).  The isomorphism $\xi_a$ identifies $P_a(\mathcal
G_{x_a})$ with a $\mathfrak B_{a+1}$-window on $P=H_W\otimes_W\fS_{a+1}$ with $Q=(H^{(1)}\otimes\fS_{a+1})\oplus
E(H^{(0)}\otimes\fS_{a+1})$, the normal decomposition of $\mu$.  Let $\Psi_a$ be its normal representation and $u_a$ the
$\fS_{a+1}$-linear map with $\Psi_a=u_a\circ(1\otimes\varphi)$; $u_a\in\GL(P)$, the linearization of a normal representation being
bijective \cite[\S2.1]{Lau14}.

\emph{$u_a\in G(\fS_{a+1})$.}  The Frobenius of the window is $F^\sharp=u_a\circ\mu^\sigma(\varphi(E))\circ(1\otimes\varphi)$ ($F=\Psi$ on
$H^{(0)}$, $F=\varphi(E)\Psi$ on $H^{(1)}$).  The isomorphism $\varphi_a$ of (M2) is $\tilde\varphi_a\circ\iota^{-1}$ with
$\iota\colon\varphi^*\mathrm{Fil}^1P_a\to\varphi^*P_a$; it equals $\Psi_a$ on $\sigma^*H^{(1)}$ and $\varphi(E)^{-1}F$ on
$\sigma^*H^{(0)}$, because $F_1(Ex)=F(x)$; so $\varphi_a=\varphi(E)^{-1}u_a\circ\mu^\sigma(\varphi(E))\circ(1\otimes\varphi)$.  The scalar
$\varphi(E)^{-1}$ lies in $G$ and fixes the tensors, as does $1\otimes\varphi$, and $\varphi(E)=p-z^p$ is a unit of $\fS_{a+1}[1/p]$;
so $u_a\in G(\fS_{a+1}[1/p])\cap\GL(P)=G(\fS_{a+1})$, $\fS_{a+1}$ being $p$-torsion-free.  So $P_a(\mathcal G_{x_a})\cong\mathcal
P_{\mathfrak B_{a+1}}(u_a)$.

\emph{Normalization.}  Modulo $z$ this isomorphism is an isomorphism $\tau_0\colon\mathcal P_{\mathcal D_\kappa}(u_a\bmod z)\cong
P_0(\mathcal G_t)=\mathcal P_{\mathcal D_\kappa}(u_0)$ (the Breuil frame of level $1$ is $\mathcal D_\kappa$), and $\tau_0\in G(W)$
since $\xi_a$ respects the tensors.  $\tau_0\in\End_{Q_0}$, so $\tau_0\bmod p\in P_\mu(\kappa)$, and (B) gives
$\tau_0=(1+pN_0)q_0$ with $N_0\in\mathfrak u^{\mathrm{op}}$, $q_0\in P_\mu(W)$.  Put $\tau=(1+EN_0)q_0\in G(\fS_{a+1})\cap\End_Q$ (by (A);
its weight $-1$ part is $EN_0q_{0,0}$); it reduces to $\tau_0$.  Replace $u_a$ by $\tau u_a\Phi_\mu(\tau)^{-1}\in G(\fS_{a+1})$
(Lemma~\ref{L0180} over $\mathfrak B_{a+1}$, as $\fS_{a+1}$ is local and $E\fS_{a+1}\subset(p,z)$).  By
Lemma~\ref{L0176}(2) at $\tau_0$, $u_0=\tau_0(u_a\bmod z)\Phi_\mu(\tau_0)^{-1}$; so now $u_a\equiv u_0\bmod z$, and
$P_a(\mathcal G_{x_a})\cong\mathcal P_{\mathfrak B_{a+1}}(u_a)$ reduces to the identity of $M_0$.

\emph{Base change to displays.}  By (M1) and (L5), $\mathbb D\mathrm{isp}(\mathcal G_{x_a})\cong\varkappa_{a+1}^*P_a(\mathcal
G_{x_a})\cong\varkappa_{a+1}^*\mathcal P_{\mathfrak B_{a+1}}(u_a)=\mathcal P_{\mathcal D_{\cO_a}}(u'_a)$ with
$u'_a=\varkappa_{a+1}(u_a)\,\mu^\sigma(\varepsilon)\in G(\mathbb W(\cO_a))$, by the base-change formula of (L5).  At $p=2$,
$\varepsilon=1$ and $u'_a=\varkappa_{a+1}(u_a)$; at every $p$, $\varepsilon$ maps to $1$ in $W(\kappa)$.  So $u'_a$ lifts $u_0$, the
isomorphism lifts the identity, and $x_a\in U^{\mathrm{disp}}(\cO_a)$ by Lemma~\ref{L0181}(2).

\emph{Step 2: comparison.}  By Step 1 and Lemma~\ref{L0181}(1), $x_a=c(y_a)$ for unique compatible $y_a$; so $x\colon
R^{\mathrm{univ}}\to W$ factors through $R^\flat$, that is, $x(\mathfrak a^\flat)=0$, for every $x\in U(W)$.  As $R_G\cong
W[[t_1,\dots,t_d]]$ (M2), and a nonzero element of $W[[t_1,\dots,t_d]]$ does not vanish on all of $(pW)^d$ (by Weierstrass
preparation in one variable and induction on $d$), $\bigcap_{x\in U(W)}\ker x=\mathfrak a$, so $\mathfrak a^\flat\subset\mathfrak a$.
Hence $R^\flat\to R_G$ is a surjection of noetherian local domains of the same dimension $d+1$, so an isomorphism.  The rest
is Lemma~\ref{L0181}, with uniqueness by its rigidity statement, and base change.
\end{proof}

For $x\in U(\cO)$ identify $\mathbb D\mathrm{isp}(\mathcal G_x)$ with $\mathcal P_{\mathcal D_\cO}(u_x)$ by Lemma~\ref{L0182}, and for an
endomorphism $f$ of $\mathcal G_x$ write $\alpha_x(f)=\mathbb D\mathrm{isp}(f)\in\End(H_W)\otimes_W\mathbb W(\cO)$ ($\alpha_x$ is an
anti-homomorphism, which plays no role).

\begin{proposition}\label{L0183}
Let $\cO\in\mathrm{Art}_W$, $x\in U(\cO)$, and $f$ an endomorphism of $\mathcal G_x$ whose fibre $f_t$ is special.  Then
$\alpha_x(f)\in L^\diamond\otimes\mathbb W(\cO)$.
\end{proposition}

\begin{proof}
Induction on the length of $\cO$.  For $\cO=\kappa$, $\mathbb D\mathrm{isp}(\mathcal G_t)$ is $M_0$ with $\alpha_t(f_t)$ the crystalline
realization of $f_t$ (M1), which lies in $L^\diamond_{\cris,t}=L^\diamond\otimes W$ by the definition of special and (D2).  For the step,
choose a small extension $\cO\to\overline\cO$ with kernel a minimal ideal, and let $\bar x$ be the image of $x$.  By induction and base
change, $\bar\alpha=\alpha_{\bar x}(f|_{\bar x})\in L^\diamond\otimes\mathbb W(\overline\cO)$, and $\alpha_x(f)$ reduces to it.  Now $\alpha_x(f)$
is an endomorphism of $\mathcal P_{\mathcal D_\cO}(u_x)$, hence of $\widetilde{\mathcal P}(u_x)$ ($\mathbb I_\cO\subset\tilde{\mathfrak J}$
and $\tilde\sigma_1$ extends $\mathbb f_1$); by the uniqueness in Lemma~\ref{L0178}(2) it is the lift $\tilde\alpha$ of
$\bar\alpha$, which lies in $L^\diamond\otimes\mathbb W(\cO)$ by Lemma~\ref{L0179}(1).
\end{proof}

\begin{theorem}\label{L0184}
Let $p$ be a prime and $L^\diamond$ self-dual at $p$, and assume the published inputs \textup{(L1)--(L5)} and
\textup{(M1)--(M4)}.  Let $\cO\to\overline\cO$ be a small extension in $\mathrm{Art}_W$ with kernel $I$ \textup{(}$2\in I$ with $2\ne0$
in $\cO$ allowed\textup{)}.  Let $x\in U(\cO)$ with image $\bar x\in U(\overline\cO)$, and $f$ an endomorphism of $A_{\bar x}$ whose fibre
$f_t$ is special.  Let $\tilde\alpha$ be the unique endomorphism of the relative window $\widetilde{\mathcal P}(u_x)$ lifting
$\alpha_{\bar x}(f)$, and $f_\cO=\tilde\alpha\bmod\mathbb I_\cO\in\End(H_W)\otimes_W\cO$.
\begin{enumerate}[label=(\alph*)]
\item $f_\cO\in L^\diamond\otimes\cO$, and $\mathrm{ob}_x(f):=[f_\cO,w_\mu]$ lies in $I$.  The endomorphism $f$ lifts to an
  endomorphism of $A_x$ if and only if $\mathrm{ob}_x(f)=0$; the lift is unique and special.
\item $H_W\otimes_W\cO$ is the value of the contravariant Dieudonn\'e crystal of $\mathcal G_{\bar x}$ on $(\Spec\overline\cO
  \hookrightarrow\Spec\cO$, trivial divided powers$)$; the Hodge filtration of $\mathcal G_x$ in it is
  $H^{(1)}\otimes\cO=\ker(w_\mu\otimes1)$; and $f_\cO$ is the map induced by $f$.
\item $\mathrm{ob}_x(f+f')=\mathrm{ob}_x(f)+\mathrm{ob}_x(f')$; and for an ideal $I'\subset I$, $\cO'=\cO/I'$ and $x'$ the image of $x$,
  $\mathrm{ob}_{x'}(f)$ is the image of $\mathrm{ob}_x(f)$ in $I/I'$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By the Serre--Tate theorem \cite[Thm.~1.2.1]{Kat81}, $f$ lifts to $A_x$ if and only if it lifts to $\mathcal G_x$.  By (L2),
$\mathbb D\mathrm{isp}$ is an anti-equivalence compatible with base change, so $f$ lifts to $\mathcal G_x$ if and only if $\alpha_{\bar
x}(f)$ lifts to an endomorphism of $\mathcal P_{\mathcal D_\cO}(u_x)=\widetilde{\mathcal P}(u_x)_{H^{(1)}\otimes\cO}$; by
Lemma~\ref{L0178}(2), (3), this holds if and only if $f_\cO(H^{(1)}\otimes\cO)\subset H^{(1)}\otimes\cO$.  By
Proposition~\ref{L0183}, $\alpha_{\bar x}(f)\in L^\diamond\otimes\mathbb W(\overline\cO)$, so $\tilde\alpha\in L^\diamond\otimes\mathbb
W(\cO)$ by Lemma~\ref{L0179}(1), and $f_\cO\in L^\diamond\otimes\cO$.  The vector $w=w_\mu\otimes1$ is primitive isotropic, and
$H^{(1)}\otimes\cO=\ker w$, by the argument of (D3) over $\cO$ (a direct summand of half rank contained in another over a local
ring is equal to it).  By Lemma~\ref{L0174}(3), with $\mathsf H=H_W\otimes_W\cO$ (free, a $C(L^\diamond\otimes\cO)$-module, faithful
over $\kappa$ since $H=C(L^\diamond)_{(p)}$), $f_\cO(\ker w)\subset\ker w$ if and only if $[f_\cO,w]=0$.  Modulo $I$, $f_\cO$ is
$\alpha_{\bar x}(f)\bmod\mathbb I_{\overline\cO}$, which preserves $H^{(1)}\otimes\overline\cO$; so $[f_\cO,w]\in I$.  Uniqueness of the
lift is Lemma~\ref{L0178}(2); it is special because $\Spec\cO$ has one geometric point.

(b) By (L4) applied to $\mathcal G_{\bar x}^\vee$, the crystal value is $\mathbb D(\mathbb D\mathrm{isp}(\mathcal G_{\bar x}))_{\cO/\overline\cO}=
\widetilde P/\mathbb I_\cO\widetilde P=H_W\otimes_W\cO$, naturally in $\mathcal G_{\bar x}$ and compatibly with the Hodge filtrations
of lifts \cite[Cor.~2.10; proof of Prop.~5.1]{Lau14}; here the covariant crystal of $\mathcal G^\vee$ is the contravariant
crystal of $\mathcal G$, by crystalline duality.  The map induced by $f$ is $\tilde\alpha\bmod\mathbb I_\cO$, by the construction of
the crystal of a display \cite[\S2.6]{Lau14}.

(c) The lift of a sum is the sum of the lifts, by uniqueness.  The map $\mathbb W(\cO)\to\mathbb W(\cO')$ is a strict homomorphism
$\mathcal D_{\cO/\overline\cO}\to\mathcal D_{\cO'/\overline\cO}$ carrying $\widetilde{\mathcal P}(u_x)$ to $\widetilde{\mathcal P}(u_{x'})$
(Lemma~\ref{L0182} is compatible with base change) and $\tilde\alpha$ to a lift of $\alpha_{\bar x}(f)$, hence to the lift.
\end{proof}

\begin{corollary}\label{L0185}
In the setting of Theorem~\textup{\ref{L0184}}, let $R$ be a complete local noetherian $W$-algebra with residue field
$\kappa$ and maximal ideal $\mathfrak m$, with a local $W$-homomorphism $\widehat\cO_{S,t}\to R$, and let $f_0$ be a special
endomorphism of $A_t$.  Let $J\subset R$ be the ideal such that, for $\cO\in\mathrm{Art}_W$, a homomorphism $R\to\cO$ factors
through $R/J$ if and only if $f_0$ lifts to the corresponding $A$.  Then $J$ is principal.
\end{corollary}

\begin{proof}
$J$ exists, the endomorphism scheme of an abelian scheme being unramified over the base \cite[5.14]{MP16}.  For $N\ge1$ put
$\cO_N=R/(\mathfrak mJ+\mathfrak m^N)$ and $\overline\cO_N=R/(J+\mathfrak m^N)$, a small extension with kernel
$I_N=(J+\mathfrak m^N)/(\mathfrak mJ+\mathfrak m^N)$, and let $x_N\in U(\cO_N)$ be the tautological point.  $f_0$ lifts over
$\overline\cO_N$, a quotient of $R/J$; call the lift $f$, and put $a_N=\mathrm{ob}_{x_N}(f)\in I_N$ and $I'=\kappa a_N$.  By
Theorem~\ref{L0184}(c), (a), $f$ lifts over $\cO_N/I'=R/J'_N$ with $J'_N=(a)+\mathfrak mJ+\mathfrak m^N$ for any $a\in J$
lifting $a_N$.  By the defining property of $J$, $J\subset J'_N$, so $J/(\mathfrak mJ+J\cap\mathfrak m^N)$ has dimension at most $1$
over $\kappa$ for every $N$.  By Artin--Rees, $J\cap\mathfrak m^N\subset\mathfrak mJ$ for $N$ large; so $\dim_\kappa J/\mathfrak mJ\le1$,
and $J$ is principal by Nakayama.
\end{proof}

\begin{corollary}\label{L0186}
In the setting of Theorem~\textup{\ref{L0184}}, let $\Xi\subset L^\diamond$ be a lattice of rank $r$, $Z(\Xi)\to S$ the scheme of
isometric maps $\Xi\to L^\diamond(T)$, and $z=(t,\iota_0)$ a closed point of $Z(\Xi)$ over $t$.
\begin{enumerate}[label=(\arabic*)]
\item $\widehat\cO_{Z(\Xi),z}=\widehat\cO_{S,t}/J_\Xi$ with $J_\Xi$ generated by $r$ elements.
\item If $\Xi'=\Xi\perp\langle m\rangle$ and $z'=(z,y_0)$ is a closed point of $Z(\Xi')$ over $z$, then
  $\widehat\cO_{Z(\Xi'),z'}=(\widehat\cO_{Z(\Xi),z}\otimes_{W(\kappa(z))}W(\kappa(z')))/(a)$ for one element $a$.
\end{enumerate}
So the $r$-equations conclusion of \cite[Cor.~5.17]{MP16} holds at every prime, $p=2$ included, with the display
realization: for a basis $v_1,\dots,v_r$ of $\Xi$, $J_\Xi$ is generated by $r$ display obstructions as in
Theorem~\textup{\ref{L0184}(a)}, applied successively to the $\iota_0(v_i)$.
\end{corollary}

\begin{proof}
$\widehat\cO_{Z(\Xi),z}$ pro-represents the lifts of the special endomorphisms $\iota_0(v_1),\dots,\iota_0(v_r)$: lifts of special
endomorphisms are special, and the isometry condition is automatic, $f\circ f-Q(v)$ being an endomorphism that vanishes at $t$.
Apply Corollary~\ref{L0185} $r$ times, to $R=\widehat\cO_{S,t}/(a_1,\dots,a_{i-1})$ and $f_0=\iota_0(v_i)$.  For (2), apply it
once more to $R=\widehat\cO_{Z(\Xi),z}\otimes W(\kappa(z'))$ and $f_0=y_0$, after the base change of the notation paragraph.
\end{proof}

\begin{remark}\label{L0187}
The proof of Theorem~\ref{L0184} reads specialness once, at $t$ on $(\kappa\hookrightarrow W)$, and carries it along small
extensions by the element $u_x\in G(\mathbb W(\cO))$ and the contraction of Lemma~\ref{L0178}(2); it evaluates no crystal on
a thickening whose divided powers are not nilpotent, and it does not use \cite[Lemma~6.14]{MP16}, whose extension to $p=2$ does
not hold when the $2$-divisible group is not connected \cite[p.~1]{MP20}.  On the self-dual model, Corollary~\ref{L0185}
gives the principality of the lifting ideal of a special endomorphism in $\widehat\cO_{S,t}$ for every closed point $t$ with
finite residue field; it passes to a geometric point over $t$ by the flat base change $\widehat\cO_{S,t}\to\widehat\cO_{S,t}
\mathbin{\widehat\otimes}_WW(\bar\kappa)$, which preserves the lifting ideal, and from the completed local ring to the strictly
henselian local ring by faithful flatness and Nakayama.  The other steps of the proof of \cite[Prop.~6.5.2]{HMP20} do not involve the prime: the
closed-immersion assertion is a formal consequence of \cite[Prop.~6.4.3]{HMP20}, here (K5) of \S\ref{L0188}, and holds for any
finite, unramified, relatively representable morphism of Deligne--Mumford stacks; a nonzero principal ideal of the regular local ring
$\cO_s$ defines an effective Cartier divisor, and the passage to an \'etale neighbourhood is as there; and at geometric points of
characteristic $0$ the prime $2$ is invertible, so the argument of \cite{HMP20} applies as written.  So the proof of \cite[Prop.~6.5.2]{HMP20} goes through at $p=2$, and with it that
of \cite[Prop.~2.4.3(1)]{HM22}, on the self-dual model.
\end{remark}

\subsection{Flatness of special cycles}
\label{L0188}

In this subsection $p$ is any prime and $L^\diamond$ is self-dual at $p$.  Let $\Xi\subset L^\diamond$ be positive definite of rank
$r$, with $L=\Xi^\perp$ of signature $(n,2)$, $n=n^\diamond-r$.  For $m\in\Z_{(p),>0}$ put $\Xi'=\Xi\perp\langle m\rangle$; the forgetful
map $Z(\Xi')\to Z(\Xi)$ is finite and unramified (K5).  Let $Z(\Xi)^{\mathrm{sm}}\subset Z(\Xi)$ be the open locus where $Z(\Xi)\to
\Spec\Z_{(p)}$ is smooth.  We use, besides (M1)--(M4), the following published statements.
\begin{enumerate}[label=(K\arabic*)]
\item \cite[Thm.~4.11, A.5]{KMP16}: the smooth integral canonical model $S(L^\diamond)_{(p)}$ over $\Z_{(p)}$, with the Kuga--Satake
  abelian scheme over a finite \'etale cover, whose endomorphism scheme descends and has a crystalline realization.
\item \cite[Prop.~4.6 and its proof]{KMP16}, as in (M3).
\item \cite[Prop.~4.8, \S4.9, Prop.~4.10, A.5]{KMP16}, as in (M4); in particular $L^\diamond_\dR\subset\End(H_\dR)$ is a horizontal
  filtered direct summand with $F^1L^\diamond_\dR$ an isotropic line and $F^0=(F^1)^\perp$.
\item \cite[A.5--A.7]{KMP16}: special endomorphisms over $T\to S(L)_{(p)}$, special at every geometric point; their $\ell$-adic
  realizations lie in $L_\ell$; and $L(T)=\Xi^\perp\subset L^\diamond(T)$.
\item \cite[proof of A.12; proof of A.13]{KMP16}, \cite[Prop.~6.13]{MP16}: $Z(\Xi)\to S(L^\diamond)_{(p)}$ and $Z(\Xi')\to Z(\Xi)$ are
  representable, finite and unramified.
\item \cite[Lemma~1.11 and the proof of Prop.~A.12, p.~10]{MP20}, with \cite[Rem.~6.9--6.10, Prop.~5.1, 5.2]{IIK21}: at $p=2$,
  for the lattices of K3 surfaces below, the Kuga--Satake morphism from the smooth locus of the moduli of quasi-polarized K3
  surfaces factors through the primitive locus of the special cycle and is \'etale.
\end{enumerate}
We also use the following standard facts, valid at every prime.
\begin{enumerate}[label=(S\arabic*)]
\item For a small extension $\cO\to\overline\cO$ whose trivial divided powers are compatible with those of $p$ (for instance
  $\cO=\kappa[\epsilon]$), lifts of an abelian scheme over $\overline\cO$ correspond to lifts of its Hodge filtration in the value of
  the crystal, and an endomorphism lifts, uniquely, if and only if its crystalline realization preserves the lifted filtration
  \cite[Ch.~V, Thm.~1.6]{Mes72}, \cite[Thm.~1.2.1]{Kat81}.
\item For an abelian variety $A_0$ over a perfect field $k$ and $\mathsf H=H^1_\cris(A_0/W(k))$: the sequence
  $\mathsf H/p\xrightarrow{V}\sigma^*\mathsf H/p\xrightarrow{F}\mathsf H/p$ is exact and $\ker\bar F=\sigma^*F^1H^1_\dR(A_0/k)$
  \cite[\S3.1]{KMP16}; and for $A_0$ over an $\F_p$-scheme the image $C$ of Frobenius on $H^1_\dR$, the conjugate filtration, is a
  local direct summand of half rank \cite[Thm.~7.4]{Kat70}, the hypothesis (7.4.0) holding for abelian schemes
  \cite[Prop.~2.5.2]{BBM82} (quoted in \cite[Lemma~4.1]{Kur24}) (the map from $H^1_\dR$ onto $F_{\mathrm{abs}}^*\pi_*\Omega^1$
  is onto on every fibre by a rank count, hence onto, so the conjugate spectral sequence degenerates in degree~$1$); for the
  Gauss--Manin connection, over a base smooth over some $T$ or pulled back from one, $C=F_{\mathrm{abs}}^*R^1\pi_*\cO$
  carries the canonical connection and so is spanned by horizontal sections \cite[Remark before Thm.~7.4, and
  Thm.~5.1]{Kat70}.
\item $A_0$ over an algebraically closed field is ordinary if and only if $C\cap F^1H^1_\dR=0$ (Frobenius on $H^1_\dR$ factors through $H^1(\cO)=H^1_\dR/F^1$ with image $C$; see \cite[Cor.~5.11]{Oda69}).
\item For an abelian variety $A_0$ over a field of characteristic $p$, $\End(A_0)\otimes\Zp\to\End(A_0[p^\infty])$ is injective
  with torsion-free cokernel: an endomorphism that kills $A_0[p]$ factors through $[p]$, $A_0\to A_0/A_0[p]\cong A_0$; iterating gives injectivity.
\item The Kodaira--Spencer map of the Gauss--Manin connection at a $k$-point is the derivative of the Hodge filtration along
  $k[\epsilon]$-points, in the horizontal trivialization over $k[\epsilon]$ given by the crystal \cite{KO68}.
\end{enumerate}

\begin{lemma}\label{L0189}
Let $t$ be a closed point of $S_{\F_p}$ with finite residue field $\kappa$, lifted to the cover, $\tilde t\in S(W)$ a lift,
$\mathsf H=H^1_\cris(A_t/W)$ with Frobenius $F$, $\mathrm{Fil}^1\mathsf H$ the image of $F^1H^1_\dR(A_{\tilde t})$, and
$\mathsf L=L^\diamond_{\cris,t}\subset\End(\mathsf H)$.
\begin{enumerate}[label=(\arabic*)]
\item For any splitting $\mathsf H=\mathsf H_0\oplus\mathsf H_1$ with $\mathsf H_1=\mathrm{Fil}^1\mathsf H$, the map
  $\Phi_{\mathsf H}=F|_{\sigma^*\mathsf H_0}+p^{-1}F|_{\sigma^*\mathsf H_1}\colon\sigma^*\mathsf H\to\mathsf H$ is an isomorphism.
\item There is a cocharacter $\mu$ of $\GL(\mathsf H)_W$ splitting $\mathrm{Fil}^1\mathsf H$, with weights $0$ on $\mathsf H_0$ and $1$
  on $\mathsf H_1$, which normalizes $\mathsf L$; the grading is $\mathsf L=\mathsf L_{-1}\oplus\mathsf L_0\oplus\mathsf L_1$ with
  ranks $1,n^\diamond,1$, $F^1\mathsf L=\mathsf L_1$ an isotropic line and $F^0\mathsf L=\mathsf L_0\oplus\mathsf L_1=(F^1\mathsf
  L)^\perp$.
\item $\Phi_{\mathsf L}:=p^{-i}F$ on $\sigma^*\mathsf L_i$ is an isomorphism $\sigma^*\mathsf L\to\mathsf L$.  In particular, for
  $x\in\mathsf L$: $F(x)\in\mathsf L$ implies $x\in F^0\mathsf L+p\mathsf L$, and $F(x)\in p\mathsf L$ implies $x\in F^1\mathsf
  L+p\mathsf L$.
\end{enumerate}
\end{lemma}

\begin{proof}
We work with $H^1$; $L^\diamond$ acts through the transposes of the homological action of \cite{KMP16}, which preserves $Q$,
saturation, $F$-compatibility and the weight decomposition up to the sign of the weights.

(1) By (S2) the kernel of $\bar F\colon\sigma^*\mathsf H/p\to\mathsf H/p$ is the image of $\bar V$ and equals $\sigma^*(\mathrm{Fil}^1\mathsf
H)/p$, since $\mathrm{Fil}^1$ reduces to the Hodge filtration of $A_t$.  So $\sigma^*\mathrm{Fil}^1+p\sigma^*\mathsf H=V\mathsf H$, as
$p\sigma^*\mathsf H=VF\sigma^*\mathsf H\subset V\mathsf H$.  Applying $F$: $F(\sigma^*\mathrm{Fil}^1)+pF(\sigma^*\mathsf H)=FV\mathsf
H=p\mathsf H$.  So $F(\sigma^*\mathsf H_1)\subset p\mathsf H$, and $p^{-1}F(\sigma^*\mathsf H_1)+F(\sigma^*\mathsf H_0)=\mathsf H$;
$\Phi_{\mathsf H}$ is a surjection of free $W$-modules of equal rank.

(2) By (K2) the Hodge filtration of $H_{\dR,\tilde t}$ is split by a cocharacter $\mu$ of the stabilizer $G_W$ of the de~Rham
tensors, and $G_W=\xi G_{(p)}\xi^{-1}$ for $\xi\colon H_{(p)}\otimes W\cong H_{\dR,\tilde t}$ carrying $s_\alpha$ to the de~Rham
tensors; $\xi$ exists, the isomorphisms forming a torsor under the smooth connected $G$ over $W$ with finite residue field,
trivial by Lang and Hensel.  By (K3) (the tensor functor is the twist by the torsor of frames, \cite[4.8]{KMP16},
\cite[Cor.~4.13(2)]{MP16}), $L^\diamond_{\dR,\tilde t}=\xi(L^\diamond\otimes W)$, and $G$ preserves $L^\diamond\subset\End(H_{(p)})$; so $\mu$
normalizes $L^\diamond_{\dR,\tilde t}$, which is $\mathsf L$ inside $\End(H_{\cris,t})=\End(H_{\dR,\tilde t})$ by (K3).  The weights of
$\mu$ on $L^\diamond$ are $-1,0,1$ with multiplicities $1,n^\diamond,1$, the conjugacy class of $\mu$ being the one of the Shimura datum
\cite[proof of Prop.~4.6]{KMP16}.  $\mathsf L_1$ is isotropic: $\mu$ preserves $Q$, so $Q(v)=Q(zv)=z^2Q(v)$ for $v\in\mathsf L_1$; and
$[\mathsf L_i,\mathsf L_j]=0$ unless $i+j=0$, which gives $F^0=(F^1)^\perp$ by perfectness.

(3) $\Phi_{\mathsf H}=F\circ\sigma^*\mu(p^{-1})$, so $\Ad(\Phi_{\mathsf H})\colon\sigma^*\End(\mathsf H)\to\End(\mathsf H)$ is an
isomorphism by (1), equal to $p^{-i}F_{\mathsf L}$ on $\sigma^*\mathsf L_i$.  $F_{\mathsf L}$ preserves $\mathsf L[1/p]$, $L^\diamond_\cris$
being a sub-$F$-crystal (K3), and $\mu$ preserves $\mathsf L$; and $\mathsf L$ is saturated in $\End(\mathsf H)$, being a direct
summand (K3).  So $\Phi_{\mathsf L}(\sigma^*\mathsf L)\subset\End(\mathsf H)\cap\mathsf L[1/p]=\mathsf L$, and likewise
$\Phi_{\mathsf L}^{-1}(\mathsf L)\subset\sigma^*\mathsf L$.  For $x=\sum x_i$, $F(x)=\Phi_{\mathsf L}(\sigma^*(p^{-1}x_{-1}+x_0+px_1))$;
so $F(x)\in\mathsf L$ forces $x_{-1}\in p\mathsf L_{-1}$, and $F(x)\in p\mathsf L$ forces $x_{-1}\in p^2\mathsf L_{-1}$ and
$x_0\in p\mathsf L_0$.
\end{proof}

Fix a closed point $t$ of $S_{\F_p}$ with finite residue field $\kappa$, lifted to the cover, and write $F^1L_t\subset F^0L_t$ and
$\mathrm{gr}^0L_t=F^0/F^1$ for the fibres of $L^\diamond_\dR$ at $t$; $\mathrm{gr}^0L_t$ carries the induced perfect form.

\begin{lemma}\label{L0190}
Let $\cO=\kappa[\epsilon]$, $\overline\cO=\kappa$, and $L_\cO=L^\diamond_{\dR,t}\otimes_\kappa\kappa[\epsilon]$, the value of
$L^\diamond_\cris$ on $(\kappa\hookrightarrow\kappa[\epsilon])$.
\begin{enumerate}[label=(\alph*)]
\item The map $x\mapsto F^1L^\diamond_{\dR,x}$ is a bijection from the lifts $x\in U(\kappa[\epsilon])$ of $t$ to the isotropic lines
  of $L_\cO$ lifting $F^1L_t$; and a special endomorphism $f$ of $A_t$ lifts to $A_x$ if and only if $[f_\cO,F^1L^\diamond_{\dR,x}]=0$,
  where $f_\cO=f_{\cris,t}\otimes1$; the lift is unique and special.
\item Let $z=(t,\iota_0)\in Z(\Xi)(\kappa)$, and $\overline\Xi_t$ the image in $L^\diamond_{\dR,t}$ of the crystalline realizations of
  $\iota_0(\Xi)$.  Then $T_z(Z(\Xi)_\kappa)\cong\Hom(F^1L_t,\overline\Xi_t^{\,\perp})$, $\overline\Xi_t^{\,\perp}$ the orthogonal in
  $\mathrm{gr}^0L_t$ of the image of $\overline\Xi_t$.  If $Z(\Xi)$ is smooth over $\Z_{(p)}$ at $z$, then the map $\Xi\otimes\kappa\to\mathrm{gr}^0L_t$
  induced by the crystalline realizations of $\iota_0$ is injective and the relative dimension at $z$ is $n$.  Conversely, if the map $\Xi\otimes\kappa\to\mathrm{gr}^0L_t$ induced by the crystalline realizations of $\iota_0$ is injective, that is, if $\overline\Xi_t$ has dimension $r$ and meets $F^1L_t$ only in $0$, then
  $Z(\Xi)$ is smooth over $\Z_{(p)}$ at $z$, of relative dimension $n$.
\item Let $Z_0$ be \'etale over $Z(\Xi)^{\mathrm{sm}}_{\F_p}$, smooth of dimension $n$.  The map
  $\kappa_{\mathrm{KS}}\colon T_{Z_0}\to\Hom(F^1L^\diamond_\dR,\overline\Xi^{\,\perp})$, $\partial\mapsto(w\mapsto\nabla_\partial w\bmod F^1)$, is an
  isomorphism of vector bundles, and so is its transpose $\mathrm{gr}^0L/\overline\Xi\to\mathrm{gr}^{-1}L\otimes\Omega^1_{Z_0}$,
  $\bar y\mapsto\nabla y\bmod F^0\otimes\Omega^1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $p=0$ in $\cO$, so the trivial divided powers on $\epsilon\kappa$ are compatible with those of $p$, and
$(\kappa\hookrightarrow\kappa[\epsilon])$ receives the PD-morphism $W\to\kappa\to\kappa[\epsilon]$ from $(\kappa\hookrightarrow W)$; so the
crystal values are the fibres at $t$ tensored with $\kappa[\epsilon]$, and $f_\cO=f_{\cris,t}\otimes1\in L_\cO$.  The filtered bundles
$H_\dR\supset F^1H_\dR$ and $L^\diamond_\dR\supset F^1L^\diamond_\dR$ are the twists of the filtrations of one cocharacter of $G$
\cite[3.12, 4.8]{KMP16}, so $F^1H_{\dR}=\ker(F^1L^\diamond_\dR)$ over $U$, by Lemma~\ref{L0174}(1).  (i) $U(\cO)\to
\mathrm{Def}(A_t[p^\infty])(\cO)$ is injective, $\widehat\cO_{S,t}$ being a quotient of the universal deformation ring (K2).  (ii)
By (S1), lifts of $A_t$ correspond to lifts of $F^1H$, and $F^1H_x=\ker F^1L_x$; so $F^1L_x=F^1L_{x'}$ forces $x=x'$ by (i).  (iii)
Fix an isotropic lift $\tilde w$; for $e\in L^\diamond_{\dR,t}\otimes\epsilon$, $Q(\tilde w+e)=Q(\tilde w)+[\tilde w,e]+Q(e)$ with
$Q(e)\in(\epsilon)^2=0$; so the isotropic lifts are the lines $\langle\tilde w+e\rangle$ with $[\tilde w,e]=0$, modulo
$e\in\tilde w\epsilon$, and there are $|\kappa|^{n^\diamond}$ of them.  (iv) $U(\cO)$ also has $|\kappa|^{n^\diamond}$ elements, $U$ being
formally smooth of dimension $n^\diamond$ (K2); an injection between finite sets of equal size is a bijection.  For the second
assertion: by (S1), $f$ lifts if and only if $f_\cO$ preserves $F^1H_x=\ker w$, $w$ a generator of $F^1L_x$, if and only if
$[f_\cO,w]=0$ (Lemma~\ref{L0174}(3)); uniqueness is (S1), and the lift is special, $\Spec\cO$ having one geometric point.

(b) The tangent space is the set of lifts over $\kappa[\epsilon]$ to which each $\iota_0(v_i)$ lifts; by (a) these are the lines
$\langle w+\epsilon e\rangle$, $e$ in $\mathrm{gr}^0L_t$ up to the line, with $[\iota_0(v_i)_{\cris},w+\epsilon e]=0$, that is
$e\perp\overline\Xi_t$, the image of $\overline\Xi_t$ lying in $F^0$ because endomorphisms preserve $F^1H$.  If $Z(\Xi)$ is smooth at $z$,
it is flat there, so its relative dimension is the dimension of the generic fibre at points specializing to $z$, which is $n$:
$Z(\Xi)_\Q$ is a finite unramified union of Shimura subvarieties for $\iota(\Xi)^\perp$, of signature $(n,2)$.  The tangent
dimension $n^\diamond-\operatorname{rank}(\overline\Xi_t\to\mathrm{gr}^0L_t)$ is then $n$, so that rank is $n^\diamond-n=r$,
and $\Xi\otimes\kappa\to\mathrm{gr}^0L_t$, whose image is that of $\overline\Xi_t$, is injective.  For the converse: by
Corollary~\ref{L0186}(1), $\widehat\cO_{Z(\Xi),z}=\widehat\cO_{S,t}/J_\Xi$ with $J_\Xi$ generated by $r$ elements, and
$\widehat\cO_{S,t}\cong W[[t_1,\dots,t_{n^\diamond}]]$; the tangent space of $Z(\Xi)_\kappa$ at $z$ has dimension $n^\diamond-r$, the image of $\overline\Xi_t$ in $\mathrm{gr}^0L_t$ having dimension $r$, by the first
assertion, so the $r$ generators are linearly independent in $\mathfrak m/(\mathfrak m^2+p)$, and $\widehat\cO_{Z(\Xi),z}\cong
W[[t_1,\dots,t_n]]$.

(c) $\kappa_{\mathrm{KS}}$ lands in $\Hom(F^1,\overline\Xi^{\,\perp})$: $\Xi_\dR$ is horizontal (realizations of endomorphisms) and
orthogonal to $F^1$, and $[w,\lambda]=0$ gives $[\nabla w,\lambda]=0$.  At closed points it is the map of (b), by (S5); it is
injective with image of dimension $n$, so it is an isomorphism at every closed point, hence everywhere, $Z_0$ being Jacobson and
reduced.  For the transpose: for $y$ in $F^0$, $\partial[y,w]=0$, so $[\nabla_\partial y,w]=-[y,\nabla_\partial w]$; the class of $\nabla y$
vanishes if and only if $\bar y\perp\kappa_{\mathrm{KS}}(T)(F^1)=\overline\Xi^{\,\perp}$, if and only if $\bar y\in\overline\Xi$, as
$(\overline\Xi^{\,\perp})^\perp=\overline\Xi$ in the nondegenerate $\mathrm{gr}^0$.  Griffiths transversality $\nabla F^i\subset
F^{i-1}\otimes\Omega^1$ holds on the flat $S$, since it holds on the generic fibre.
\end{proof}

\begin{lemma}\label{L0191}
Keep $t$, $\tilde t$, $\mu$ of Lemma~\textup{\ref{L0189}}.  Let $C_t=\operatorname{im}(\bar F\colon\sigma^*H^1_\dR(A_t)\to
H^1_\dR(A_t))$ and $N_t\subset L^\diamond_{\dR,t}=\mathsf L/p$ the reduction of $\Phi_{\mathsf L}(\sigma^*\mathsf L_{-1})=F(p\sigma^*\mathsf
L_{-1})$.
\begin{enumerate}[label=(\alph*)]
\item $N_t$ is an isotropic line with $\ker N_t=C_t$.
\item $N_t=\{\ell\in L^\diamond_{\dR,t}:\ell\cdot C_t=0\}$.
\item Let $\Xi_t\subset\mathsf L$ be a direct summand with $F(\sigma^*\Xi_t)=\Xi_t$, and $\overline\Xi_t$ its image in $L^\diamond_{\dR,t}$.
  If $N_t\subset\overline\Xi_t$, then $F^1L^\diamond_{\dR,t}\subset\overline\Xi_t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A generator $w_-$ of $\mathsf L_{-1}$ lies in $\Hom(\mathsf H_1,\mathsf H_0)$, has square $0$, and has kernel $\mathsf H_0$
(Lemma~\ref{L0174}(1)).  $\Ad(\Phi_{\mathsf H})$ carries it to a generator of $\Phi_{\mathsf L}(\sigma^*\mathsf L_{-1})$, a direct
summand ($\Phi_{\mathsf L}$ is an isomorphism), with square $\Phi_{\mathsf H}w_-^2\Phi_{\mathsf H}^{-1}=0$, so isotropic, and with kernel
$\Phi_{\mathsf H}(\sigma^*\mathsf H_0)$.  Modulo $p$, $C_t=F(\sigma^*\mathsf H)/p=F(\sigma^*\mathsf H_0)/p$, because $F(\sigma^*\mathsf
H_1)\subset p\mathsf H$; and kernels of primitive isotropic elements are direct summands compatible with reduction
(Lemma~\ref{L0174}(1)).

(b) is Lemma~\ref{L0174}(2).

(c) Let $w$ generate $\mathsf L_{-1}$, so that $F(pw)\bmod p$ generates $N_t$.  If $N_t\subset\overline\Xi_t$, pick $v\in\Xi_t$ with
$F(pw)-v\in p\mathsf L$, and write $v=F(v')$ with $v'\in\Xi_t$.  Then $F(pw-v')\in p\mathsf L$, so $pw-v'\in F^1\mathsf L+p\mathsf L$ by
Lemma~\ref{L0189}(3), that is, $\bar v'\in F^1L^\diamond_{\dR,t}$.  If $\bar v'\ne0$, it spans $F^1L^\diamond_{\dR,t}$, which therefore
lies in $\overline\Xi_t$.  If $\bar v'=0$, then $v'\in p\mathsf L\cap\Xi_t=p\Xi_t$, so $v\in p\mathsf L$ and $F(pw)\in p\mathsf L$,
contradicting the primitivity of $F(pw)$ ($\Phi_{\mathsf L}$ is an isomorphism).
\end{proof}

\begin{lemma}\label{L0192}
Let $Z_0$ be a reduced $\F_p$-scheme of finite type with a map to $S_{\F_p}$, lifted \'etale-locally to the cover, $C\subset H^1_\dR|_{Z_0}$
the image of Frobenius (S2), and $N=\operatorname{ann}_{L^\diamond_\dR}(C)$, the kernel of $L^\diamond_\dR\to\Hom(C,H^1_\dR)$.
\begin{enumerate}[label=(\arabic*)]
\item $N$ is an isotropic line subbundle and a local direct summand, with fibre $N_t$ at every closed point $t$.
\item $N$ is horizontal.
\item If $\Xi_\dR\subset L^\diamond_\dR$ is the realization of a $\Xi$-structure with $\Xi_\dR\cap F^1=0$ fibrewise, then $N+\Xi_\dR$ is a
  horizontal local direct summand of rank $r+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{L0191}(b) the map $L^\diamond_\dR\to\Hom(C,H^1_\dR)$ has rank $\operatorname{rank}L^\diamond-1$ at every closed point.  The
rank is lower semicontinuous, so the locus where it is at most $\operatorname{rank}L^\diamond-1$ is closed and contains every closed point;
$Z_0$ being Jacobson, it is everything, and the rank is constant.  On a reduced base the kernel of a map of constant rank is a local
direct summand with the pointwise fibres; $C$ is a local direct summand and $H^1_\dR/C$ is locally free (S2), so the fibres of $C$
are the $C_t$.  (2) $C$ is spanned by horizontal sections (S2); for $\ell\in N$ and $c\in C$, $0=\nabla(\ell c)=(\nabla\ell)c+\ell(\nabla c)$ and
$\ell(\nabla c)\in\ell(C)\otimes\Omega^1=0$, so $\nabla\ell\in N\otimes\Omega^1$.  (3) At each closed point $F^1\not\subset\overline\Xi_t$, so
$N_t\not\subset\overline\Xi_t$ by Lemma~\ref{L0191}(c), applied to the $F$-stable $\Xi_t$ (crystalline realizations of endomorphisms
are $F$-fixed).  So $N+\Xi_\dR$ has rank $r+1$ at every closed point, hence everywhere by the same argument; it is horizontal as a sum
of horizontal subbundles.
\end{proof}

\emph{Standing data for the next three statements.}  $Z_0$ is a connected smooth $\F_p$-scheme of dimension $n$, \'etale over
$Z(\Xi)^{\mathrm{sm}}_{\F_p}$, with the tautological $\Xi$-structure, $\Xi_\dR\subset F^0L^\diamond_\dR$, $\Xi_\dR\cap F^1=0$ fibrewise
(Lemma~\ref{L0190}(b)), and the isomorphism $\kappa_{\mathrm{KS}}$ of Lemma~\ref{L0190}(c).

\begin{lemma}\label{L0193}
\begin{enumerate}[label=(\arabic*)]
\item Let $E\subset L^\diamond_\dR|_{Z_0}$ be a horizontal local direct summand of rank $r+1$ with $\Xi_\dR\subset E$.  Then $Y=\{z:F^1_z\subset
  E_z\}$ is closed of dimension at most $r$.
\item Let $N\subset L^\diamond_\dR|_{Z_0}$ be a horizontal isotropic line with $N_z\not\subset F^1_z+\Xi_{\dR,z}$ for every $z$.  Then
  $V=\{z:[N_z,F^1_z]=0\}$ is empty or a smooth divisor.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $Y$ is closed, the zero locus of $F^1\to L^\diamond_\dR/E$.  Let $y$ be a smooth point of $Y_{\mathrm{red}}$ (these are dense, $\F_p$
being perfect) and $\partial\in T_y(Y_{\mathrm{red}})$.  On $Y$, $F^1\subset E$ and $F^1\cap\Xi_\dR=0$ give $E|_Y=\Xi_\dR\oplus F^1\subset
F^0$ by ranks, so the image of $E$ in $\mathrm{gr}^0$ is $\overline\Xi$.  $E$ is horizontal, so for a section $e$ of $F^1|_Y$,
$\nabla_\partial e\in E$; hence $\kappa_{\mathrm{KS}}(\partial)(F^1)\subset\overline\Xi\cap\overline\Xi^{\,\perp}$.  As $\kappa_{\mathrm{KS}}$ is injective,
$\dim T_y(Y_{\mathrm{red}})\le\operatorname{rank}(\overline\Xi\cap\overline\Xi^{\,\perp})\le r$.

(2) Choose local generators $n$ of $N$ and $w$ of $F^1$.  As $N$ is horizontal, $\nabla n=\vartheta\otimes n$, and
$d[n,w]=\vartheta[n,w]+[n,\nabla w]$.  At $z\in V$, $n_z\in w_z^\perp=F^0_z$, so $d[n,w](\partial)=[\bar n_z,\kappa_{\mathrm{KS}}(\partial)w_z]$
computed in $\mathrm{gr}^0$, which is well defined since $[n,F^1]=0$ at $z$ and $\nabla_\partial w\in F^0$.  As $n_z\notin F^1+\Xi_\dR$,
$\bar n_z\notin\overline\Xi_z$; $\mathrm{gr}^0$ is nondegenerate (the radical of $w^\perp$ is $\langle w\rangle$ for a perfect form,
in every characteristic) and $(\overline\Xi^{\,\perp})^\perp=\overline\Xi$, so some $u\in\overline\Xi_z^{\,\perp}$ has $[\bar n_z,u]\ne0$.
$\kappa_{\mathrm{KS}}$ is onto $\Hom(F^1,\overline\Xi^{\,\perp})$, so some $\partial$ has $\kappa_{\mathrm{KS}}(\partial)w_z=u$.  Hence $d[n,w]\ne0$ at
every point of $V=V([n,w])$, and $V$ is empty or smooth of codimension $1$.
\end{proof}

\begin{lemma}\label{L0194}
Let $A_0$ be an ordinary abelian variety over an algebraically closed field $k$ of characteristic $p$.  Then
$\End(A_0)\otimes_\Z k\to\End_k(H^1_\dR(A_0/k))$ is injective; hence so is $L^\diamond(A_0)\otimes k\to L^\diamond_{\dR,A_0}$.
\end{lemma}

\begin{proof}
Let $\mathsf M=H^1_\cris(A_0/W(k))=D(A_0[p^\infty])$ \cite[p.~27, (3.1)]{BM79}, with $\mathsf M/p=H^1_\dR(A_0/k)$ (S2).  As $A_0$ is ordinary and $k=\bar k$,
$A_0[p^\infty]\cong\mu_{p^\infty}^g\times(\Qp/\Zp)^g$, and $\mathsf M=\mathsf M_{\mathrm{mult}}\oplus\mathsf M_{\mathrm{et}}$; there are no
nonzero homomorphisms between $\mu_{p^\infty}$ and $\Qp/\Zp$ over $k$.  Since $\End(\mu_{p^\infty})=\End(\Qp/\Zp)=\Zp$, $\End(A_0[p^\infty])=M_g(\Zp)\times M_g(\Zp)$, acting on
$\mathsf M=D(\mu_{p^\infty})^g\oplus D(\Qp/\Zp)^g$ through $a\mapsto a^{\mathrm t}\otimes1$ on each factor, $D$ being additive and
$\Zp$-linear.  Both $D(\mu_{p^\infty})$ and $D(\Qp/\Zp)$ are direct summands of the free $W$-module $\mathsf M$, hence free, and
of rank $1$, the crystal $D(G)$ of a $p$-divisible group $G$ of height $h$ being locally free of rank $h$ \cite[Thm.~2,
p.~23]{BM79}; so $\End(A_0[p^\infty])\otimes k\hookrightarrow\End(\mathsf M/p)$.  By (S4), $\End(A_0)\otimes\Zp\hookrightarrow
\End(A_0[p^\infty])$ has torsion-free cokernel, so it stays injective after $\otimes\F_p$ and then $\otimes_{\F_p}k$.  Finally
$L^\diamond(A_0)$ is saturated in $\End(A_0)_{(p)}$, being $\End(A_0)\cap L^\diamond_\cris$ with $L^\diamond_\cris$ a direct summand of
$\End(H_\cris)$ (K3).
\end{proof}

\begin{proposition}\label{L0195}
Assume $n>r$.  Let $\eta$ be a geometric generic point of an irreducible component of $Z(\Xi)^{\mathrm{sm}}_{\F_p}$.  Then $A_\eta$ is
ordinary and $\iota\colon\Xi\to L^\diamond(A_\eta)$ is an isomorphism.
\end{proposition}

\begin{proof}
Take $Z_0$ a connected \'etale neighbourhood of $\eta$ in $Z(\Xi)^{\mathrm{sm}}_{\F_p}$; the standing data hold on it.

\emph{Ordinarity.}  Let $N=\operatorname{ann}(C)$ (Lemma~\ref{L0192}); $E=N+\Xi_\dR$ is a horizontal local direct summand of
rank $r+1$ (Lemma~\ref{L0192}(3)).  By Lemma~\ref{L0193}(1), $Y=\{F^1\subset E\}$ has dimension at most $r<n$; replace $Z_0$
by $Z_0\smallsetminus Y$, which still contains $\eta$.  Now $F^1\not\subset N+\Xi_\dR$ everywhere.  Since $N\not\subset\overline\Xi$ and
$F^1\cap\Xi_\dR=0$, both $N+\Xi_\dR$ and $F^1+\Xi_\dR$ have rank $r+1$; if $N\subset F^1+\Xi_\dR$ they would coincide, forcing $F^1\subset
N+\Xi_\dR$; so $N\not\subset F^1+\Xi_\dR$ everywhere.  At every point $z$, $N_z$ annihilates $C_z$ (Lemma~\ref{L0192}), so $C_z\subset
\ker N_z$, and both have dimension $\frac12\operatorname{rank}H^1$ (Lemma~\ref{L0174}(1) and (S2)); so $\ker N_z=C_z$.  By (S3) and
Lemma~\ref{L0174}(4), applied to generators of $N_z$ and $F^1_z$ with $\ker F^1_z=F^1H^1_{\dR,z}$, $A_z$ is non-ordinary if and only
if $C_z\cap F^1H_z\ne0$, if and only if $[N_z,F^1_z]=0$.  So the non-ordinary locus is the $V$ of Lemma~\ref{L0193}(2), empty or a
smooth divisor, and $\eta\notin V$.

\emph{$\iota$ is an isomorphism.}  $\iota$ is injective, $\Xi$ being positive definite, and its image is saturated, since
$\Xi\otimes k(\eta)\to L^\diamond(A_\eta)\otimes k(\eta)\to L^\diamond_{\dR,\eta}$ is injective (Lemma~\ref{L0190}(b)).  If $\iota$ is not
onto, there is $f\in L^\diamond(A_\eta)$ with $\iota(\Xi)+\langle f\rangle$ a direct summand of rank $r+1$.  It is defined over a finite separable
extension of the function field, the endomorphism scheme being unramified; shrinking $Z_0$ along an \'etale map, $f$ extends over
$Z_0$, and it is special there, specialness at one point of a connected base propagating \cite[5.9--5.10]{MP16}.  By
Lemma~\ref{L0194}, $\Xi_\dR+f_\dR$ is a local direct summand of rank $r+1$ near $\eta$; it is horizontal, $f_\dR$ being the
realization of an endomorphism, and $f_\dR\in F^0$ by Lemma~\ref{L0174}(3).  By Lemma~\ref{L0193}(1) the locus
$\{F^1\subset\Xi_\dR+f_\dR\}$ has dimension at most $r<n$; remove it.  Then $f_\dR\notin F^1+\Xi_\dR$, by the rank argument above, so
the class of $f_\dR$ in $\mathrm{gr}^0/\overline\Xi$ is nonzero while $\nabla f_\dR=0$; this contradicts the injectivity of the transpose
Kodaira--Spencer map (Lemma~\ref{L0190}(c)).
\end{proof}

\begin{theorem}\label{L0196}
Let $p$ be a prime, $L^\diamond$ self-dual at $p$, $\Xi\subset L^\diamond$ positive definite of rank $r$ with $\Xi^\perp$ of signature
$(n,2)$, and assume $n>r$ and the published inputs \textup{(L1)--(L5)}, \textup{(M1)--(M4)} and \textup{(K1)--(K5)}.  Let
$m\in\Z_{(p),>0}$ and $\Xi'=\Xi\perp\langle m\rangle$.  Then
\[
  Z':=Z(\Xi')\times_{Z(\Xi)}Z(\Xi)^{\mathrm{sm}}
\]
is flat over $\Z_{(p)}$.
\end{theorem}

\begin{proof}
\emph{Step 1: reduction to closed points.}  The non-flat locus of $Z'$ over $\Z_{(p)}$ is closed \cite[Tag~0399]{Stacks} and lies in the
special fibre, a scheme of finite type over $\F_p$, hence Jacobson.  If it is nonempty it contains a closed point $z'$, with image
$z\in Z(\Xi)^{\mathrm{sm}}_{\F_p}$, both with finite residue fields.

\emph{Step 2: one equation.}  Let $R=\widehat\cO_{Z(\Xi)^{\mathrm{sm}},z}\otimes_{W(\kappa(z))}W(\kappa(z'))$, with $\kappa(z')/\kappa(z)$
finite separable, the map being unramified.  Then $R\cong W(\kappa(z'))[[t_1,\dots,t_n]]$, a regular local ring, hence a factorial
domain, in which $p$ is a prime element ($R/p$ is regular).  $Z(\Xi')\to Z(\Xi)$ is unramified (K5), so $\widehat\cO_{Z',z'}$ is a
quotient of $R$.  Its kernel is principal, $J=(a)$, by Corollary~\ref{L0186}(2), with $a$ the display obstruction of the
extra vector $y$ (Theorem~\ref{L0184}(a)).  So $\widehat\cO_{Z',z'}=R/(a)$.

\emph{Step 3: non-flatness.}  $R/(a)$ fails to be flat over $W(\kappa(z'))$ if and only if $p$ is a zero-divisor on it, if and only if
$a\ne0$ and $p\mid a$: if $a=pc$, then $c\notin(a)$ and $pc\in(a)$.  Then $V(p)\subset V(a)$ in $\Spec R$.

\emph{Step 4: a component lies in the image.}  So the image of $Z'$ contains the formal germ at $z$ of $Z(\Xi)^{\mathrm{sm}}_{\F_p}$.
$Z'\to Z(\Xi)^{\mathrm{sm}}$ is \'etale-locally a closed immersion, being unramified \cite[Tag~04HH]{Stacks}, and
$Z(\Xi)^{\mathrm{sm}}_{\F_p}$ is smooth, hence locally integral; an ideal of a closed subscheme that vanishes in the completion
vanishes in the local ring, by faithful flatness.  So, on an \'etale neighbourhood, the image contains the irreducible component
$Z_0$ through $z$, and its geometric generic point $\eta$.

\emph{Step 5: contradiction.}  A point of $Z'$ over $\eta$ is an isometric $\Xi'\to L^\diamond(A_\eta)$ extending $\iota$; it is injective,
$\Xi'$ being positive definite, so $\operatorname{rank}L^\diamond(A_\eta)\ge r+1$, while Proposition~\ref{L0195} gives
$L^\diamond(A_\eta)=\iota(\Xi)$ of rank $r$.
\end{proof}

At odd $p$, Theorem~\ref{L0196} is \cite[Cor.~6.18]{MP16}, read with $Z(\Xi)^{\mathrm{sm}}$ the $\Z_{(p)}$-smooth locus.

\emph{K3 surfaces at $p=2$.}  Let $\mathsf M_{2d}$ be the moduli stack over $\Z$ of primitively quasi-polarized K3 surfaces of degree
$2d$, $\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ its canonical double cover, and $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}\subset\widetilde{\mathsf
M}_{2d}$ the complement of the nonsmooth loci of all special fibres \cite[A.10--A.12]{KMP16}.  Let $L^\diamond=N:=U^3\oplus E_8^2$ (the K3
lattice with the opposite sign convention, as in \cite[A.11]{KMP16}), $v=e+df$, $L_d=v^\perp$ and $\Xi=\Z v$, so $r=1$ and $n=19$; and
$Z^{\mathrm{pr}}(2d)\subset Z(2d)=Z(\Xi)$ and $Z^{\mathrm{pr}}(2d,m)\to Z^{\mathrm{pr}}(2d)$ as in \cite[A.12, A.13]{KMP16}.  The
Kuga--Satake morphism $\iota^{\mathrm{KS}}$ from $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$ is as in (K6), and $L(\iota^{\mathrm{KS}}(s))$ is the group of
special endomorphisms at $s$, $\langle x\rangle^\perp\subset L^\diamond(t^\diamond)$ \cite[A.6]{KMP16}.

\begin{lemma}\label{L0197}
Assume \textup{(L1)--(L5)}, \textup{(M1)--(M4)} and \textup{(K1)--(K6)}.  Let $k$ be a perfect field of characteristic $2$, $s\in\widetilde{\mathsf
M}^{\mathrm{sm}}_{2d}(k)$, and $0\ne f\in L(\iota^{\mathrm{KS}}(s))$.  Then the deformation space of $(X_s,\xi_s,f)$ over $W(k)$ has a
component flat over $W(k)$.  In particular, there are a finite extension $E$ of $W(k)[1/2]$, a lift $\tilde s\colon\Spec\cO_E\to\widetilde{\mathsf
M}^{\mathrm{sm}}_{2d}$ of $s$, and $\tilde f\in L(\iota^{\mathrm{KS}}(\tilde s))$ lifting $f$.
\end{lemma}

\begin{proof}
Let $t=\iota^{\mathrm{KS}}(s)$.  \emph{Step 1.}  By (K6), $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d,\Z_{(2)}}\to Z(2d)_{(2)}$ factors through
$Z^{\mathrm{pr}}(2d)_{(2)}$ and is \'etale, so $t$ corresponds to $(t^\diamond,x)\in Z^{\mathrm{pr}}(2d)(k)$, with $L(t)=\langle x\rangle^\perp\subset
L^\diamond(t^\diamond)$ (K4), and $f\in L^\diamond(t^\diamond)$ with $[f,x]=0$.  $\widetilde{\mathsf M}^{\mathrm{sm}}$ is smooth over $\Z_{(2)}$ of relative
dimension $19$: $\mathsf M^{\mathrm{sm}}_{2d,\Z_{(2)}}$ is the smooth locus of $\mathsf M_{2d,\Z_{(2)}}$ over $\Z_{(2)}$ \cite[\S5.1]{IIK21}, and
$\widetilde{\mathsf M}\to\mathsf M$ is \'etale \cite[A.11]{KMP16}.  Smoothness over $\Z_{(2)}$ at a point holds if and only if it holds at its image
under a morphism \'etale there \cite[Tag~036U]{Stacks}; so $Z^{\mathrm{pr}}(2d)$, and hence the open $Z(2d)\supset Z^{\mathrm{pr}}(2d)$, is
$\Z_{(2)}$-smooth at $(t^\diamond,x)$.

\emph{Step 2.}  Put $m=f\circ f\in\Z_{>0}$ (positive by (K4), the form being positive definite) and $\Xi'=\langle v\rangle\perp\langle m\rangle$.
Then $(t^\diamond,x,f)$ is a $k$-point $z'$ of $Z'=Z(\Xi')\times_{Z(\Xi)}Z(\Xi)^{\mathrm{sm}}$, the restriction of $Z^{\mathrm{pr}}(2d,m)$ over the
smooth locus of $Z^{\mathrm{pr}}(2d)$.

\emph{Step 3.}  By Theorem~\ref{L0196} at $p=2$, with $L^\diamond=N$, $\Xi=\langle v\rangle$, $n=19>1=r$, $Z'$ is flat over $\Z_{(2)}$.  So
the complete local ring $B$ of $Z'\otimes W(k)$ at $z'$ is a nonzero noetherian complete local $W(k)$-algebra on which $2$ is a
nonzerodivisor.

\emph{Step 4.}  Some minimal prime $\mathfrak q$ of $B$ does not contain $2$, for otherwise $2$ would be nilpotent in $B$; $B/\mathfrak q$ is a
$W(k)$-flat component, carried along the \'etale $\widetilde{\mathsf M}^{\mathrm{sm}}\to Z^{\mathrm{pr}}(2d)$.

\emph{Step 5.}  $(B/\mathfrak q)[1/2]\ne0$.  Let $\mathfrak p\supset\mathfrak q$ be the contraction of a maximal ideal of it; then $2\notin\mathfrak p$ and
$\dim B/\mathfrak p=1$, closed points of the generic fibre of a complete local noetherian $W(k)$-algebra having closures of dimension $1$.
So $B/\mathfrak p$ is a one-dimensional complete local domain with $B/(\mathfrak p,2)$ artinian of residue field $k$; by complete Nakayama
it is finite over $W(k)$, and torsion-free; so its fraction field $E$ is finite over $W(k)[1/2]$ and $B/\mathfrak p\subset\cO_E$.  This
gives a $W(k)$-morphism $\Spec\cO_E\to Z'$ with closed point $z'$.

\emph{Step 6.}  The $\cO_E$-point gives $(\tilde t^\diamond,\tilde x,\tilde f)$ with $\tilde f\in L^\diamond(\tilde t^\diamond)$ special over $\cO_E$ (K4,
K5), $\tilde f\perp\tilde x$, lifting $f$.  The \'etale $\widetilde{\mathsf M}^{\mathrm{sm}}\to Z^{\mathrm{pr}}(2d)$ lifts it uniquely to $\tilde
s\in\widetilde{\mathsf M}^{\mathrm{sm}}(\cO_E)$ through $s$, $\cO_E$ being henselian, and $\tilde f\in\langle\tilde x\rangle^\perp=
L(\iota^{\mathrm{KS}}(\tilde s))$.
\end{proof}

\subsection{The Kuga--Satake comparison on a residue disc}
\label{L0198}

\emph{Setting.}  In this subsection $p$ is any prime.  Let $\mathsf M_{2d}$, $\widetilde{\mathsf M}_{2d}$ and $\widetilde{\mathsf
M}^{\mathrm{sm}}_{2d}$ be as before Lemma~\ref{L0197}, now at the prime $p$, and fix $L_d=v^\perp\subset L^\diamond=N$ with
$\Xi=\langle v\rangle$; $N$ is self-dual at every prime.  We use the following statements of \cite[Appendix~A]{KMP16}, made there for
every prime $p$.
\begin{enumerate}[label=(I\arabic*)]
\item \cite[A.4, A.6, A.12]{KMP16}: the Kuga--Satake morphism $\iota^{\mathrm{KS}}_\Q$ extends to $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$, through
  $Z^{\mathrm{pr}}(2d)_{(p)}\to S(L^\diamond)_{(p)}$.  We write $\mathcal A$ for the pull-back of the Kuga--Satake abelian scheme of
  $S(L^\diamond)_{(p)}$ (over its finite \'etale $\mathrm{GSpin}$-cover, (K1)) to the corresponding finite \'etale cover of
  $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$, and $L(T)=\langle x\rangle^\perp\subset L^\diamond(T)$ for its special endomorphisms; then
  $L_{d,\dR}=\langle x_\dR\rangle^\perp\subset L^\diamond_\dR\subset\End(H^1_\dR(\mathcal A))$.
\item \cite[A.3, A.11]{KMP16}: over $\widetilde{\mathsf M}_{2d,\Q}$ there are canonical isometries $\alpha_?\colon
  L_{d,?}(-1)\to P^2_?$, $?=\dR,\ell,B$, forming an absolutely Hodge isometry $\alpha$, with $\alpha_\dR$ horizontal and
  $\alpha_B$ an isometry of Hodge structures; in the Clifford model the inverse of $\alpha_B$, followed by $L_{d,B}\subset
  L^\diamond_B\subset\End(H_{1,B})$, is left multiplication by vectors \cite[A.3]{KMP16}.  We put $\iota=\alpha^{-1}$, followed by
  the inclusion of $L_d$ in $\End(H^1(\mathcal A))$, with $P^2(1)=P$.
\item \cite[A.14]{KMP16}: $\alpha_\ell$ extends over $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}[\ell^{-1}]$, $\ell\ne p$.
\item \cite[Thm.~A.8, Rem.~A.9]{KMP16}: for a point $s$ of $S(L_d)$, the target of $\iota^{\mathrm{KS}}$ \cite[A.12]{KMP16}, over a finite field of characteristic $p$ and every prime
  $\ell\ne p$, $L(s)\otimes\Q_\ell\to L_\ell^{\Gamma_s}$ is an isomorphism.
\item The analogue of Lemma~\textup{\ref{L0197}} at the prime $p$: at $p=2$ it is Lemma~\ref{L0197}; at odd $p$ it is
  \cite[Lemma~A.13]{KMP16}.
\end{enumerate}

For an $\cO_L$-point $y$ of $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$ lifted to the cover, with K3 surface $\mathfrak X_y$ (a smooth proper
algebraic space over $\cO_L$ with scheme fibres) and abelian scheme $\mathcal A_y$, put
\[
  \Psi(y)=\mathrm{BO}_{\mathcal A_y}\circ\iota_{\dR,y}\circ\mathrm{BO}_{\mathfrak X_y}^{-1}\colon
  P_\cris(\mathfrak X_{y,0})\otimes L\to\End(H^1_\cris(\mathcal A_{y,0}/W))[1/p]\otimes L,
\]
with $\mathrm{BO}_{\mathfrak X_y}$ as in (Sp) and $P_\cris(\mathfrak X_{y,0})=c_{1,\cris}(\xi_{y,0})^\perp\subset H^2_\cris(\mathfrak
X_{y,0}/W)(1)[1/p]$; it is $L$-linear and uses only Berthelot--Ogus isomorphisms.

\begin{theorem}\label{L0199}
Let $p$ be a prime, $\kappa$ a finite field of characteristic $p$, and assume \textup{(I1)}, \textup{(I2)}.  Let $s$ be a
$\kappa$-point of $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$, lifted to the cover, and $R$ the complete local ring of $\widetilde{\mathsf
M}^{\mathrm{sm}}_{2d}\otimes W(\kappa)$ at $s$.  Then $R\cong W(\kappa)[[t_1,\dots,t_{19}]]$, and there is a unique $K_0$-linear map
\[
  \Psi_0\colon P_\cris(X_s/W)\to\End(H^1_\cris(A_s/W))[1/p],\qquad K_0=W(\kappa)[1/p],
\]
such that:
\begin{enumerate}[label=(\arabic*)]
\item $\Psi(y)=\Psi_0\otimes_{K_0}L$ for every $\cO_L$-point $y$ of $\Spf R$, $L/K_0$ finite with residue field $\kappa$, of any
  ramification;
\item if $\mathfrak X_y$ and $\mathcal A_y$ are the models over $\cO_K=\cO_L$ of a K3 surface $X'$ and an abelian variety $A'$ over a
  number field $F'\subset k_0$ with $F'_v=L$, and $\iota'\colon P^2(X')(1)\to\End(h^1(A'))$ is a motivated morphism defined over
  $F'$ whose realizations are those of $\iota$ at $y$, then the map $\iota'_\cris$ of Corollary~\textup{\ref{L0025}}, for
  the models $\mathfrak X_y$, $\mathcal A_y$ \textup{(}Lemma~\textup{\ref{L0048})}, is $\Psi_0$;
\item $\mathrm{BO}_{\mathcal A_y}(\pi_{\dR,y})$, $\pi_\dR$ the orthogonal projector onto $L_{d,\dR}$ for the trace form, is the same
  idempotent $\pi_0\otimes L$ of $\End(\End H^1_\cris(A_s/W))[1/p]\otimes L$ for every $y$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The ring.}  $\mathsf M^{\mathrm{sm}}_{2d,\Z_{(p)}}$ is the smooth locus of $\mathsf M_{2d,\Z_{(p)}}$ over $\Z_{(p)}$
\cite[\S5.1]{IIK21}, of relative dimension $19$, and $\widetilde{\mathsf M}_{2d}\to\mathsf M_{2d}$ is \'etale \cite[A.11]{KMP16}; so
$R\cong W(\kappa)[[t_1,\dots,t_{19}]]$.

\emph{The families.}  Over $\Spf R$ there are the universal formal K3 deformation $\mathfrak X_R$, a formal scheme, deformations of
schemes over artinian bases being schemes, and the pull-back $\mathcal A_R$ of $\mathcal A$ (I1), using the fixed lift of $s$ to the
finite \'etale cover.  Both satisfy (Fr) of \S\ref{L0079}: for $\mathfrak X_R$ by the argument of the \emph{Setting} of the
proof of Theorem~\ref{L0086}, which uses \cite[II, \S7.2]{Ill79} and the vanishing of the odd de~Rham cohomology of the K3
surface $X_s$, valid at every $p$; for $\mathcal A_R$ since $H^j=\wedge^jH^1$, free and compatible with base change.

\emph{Horizontality.}  Take an affine \'etale chart $\Spec B\to\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}\otimes W(\kappa)$ through $s$ on which
the de~Rham bundles are free.  $\alpha_\dR$ is defined over $\widetilde{\mathsf M}_{2d,\Q}$ and horizontal (I2), so its restriction to
$\Spec B[1/p]$ is horizontal, with matrix entries in $B[1/p]$; pulled back to $R[1/p]$ along $B\to R$ (Lemma~\ref{L0081} for
the connections) it is a horizontal map with entries in $R[1/p]$.  So $\iota_\dR$ is a horizontal map
$P^2_\dR(\mathfrak X_R/R)(1)[1/p]\to\End(H^1_\dR(\mathcal A_R/R))[1/p]$, carrying the horizontal subbundle $c_{1,\dR}(\xi)^\perp$ onto
the horizontal subbundle $L_{d,\dR}$.

\emph{Constancy.}  Theorem~\ref{L0085} for $\mathfrak X_R$ ($i=2$) and $\mathcal A_R$ ($i=1$), for every $e\ge1$, gives
horizontal $\Theta^{\mathfrak X}_e$, $\Theta^{\mathcal A}_e$; put $\Theta^{\End}_e(g)=\Theta^{\mathcal A}_e\circ g\circ(\Theta^{\mathcal
A}_e)^{-1}$, horizontal, specializing at $y$ to conjugation by $\mathrm{BO}_{\mathcal A_y}$.  $\Theta^{\mathfrak X}_e$ carries the horizontal
section $c_{1,\dR}(\xi)$ to a horizontal, hence constant, section (Lemma~\ref{L0080}(4)), which at $0$ is
$\mathrm{BO}_0(c_{1,\dR}\xi)=c_{1,\cris}(\xi_0)$ \cite[(3.7)]{BO83}.  The cup-product pairings on both sides are horizontal, so the pairing
transported by $\Theta^{\mathfrak X}_e$ differs from the constant one by a horizontal bilinear form, constant by
Lemma~\ref{L0080}(4) and $0$ at $0$, $\mathrm{BO}_0$ being compatible with cup products; so $\Theta^{\mathfrak X}_e$ is an isometry,
and it maps $c_{1,\dR}(\xi)^\perp\otimes D_e[1/p]$ onto $P_\cris(X_s)\otimes D_e[1/p]$.  Put $\Psi_e=\Theta^{\End}_e\circ(\iota_\dR\otimes1)\circ
(\Theta^{\mathfrak X}_e)^{-1}$ on $P_\cris(X_s)\otimes D_e[1/p]$; it is horizontal between modules with the trivial connection, so
$\Psi_e=\Psi_0\otimes1$ with $\Psi_0=0_D^*\Psi_e$ $K_0$-linear.  For $e'\ge e$, $\Theta_e=\Theta_{e'}\otimes_{D_{e'}}D_e$
(Theorem~\ref{L0085}), so $\Psi_e=\Psi_{e'}\otimes D_e$ and $\Psi_0$ does not depend on $e$.

(1) Let $y$ be an $\cO_L$-point and $e\ge e(L)$.  By Theorem~\ref{L0085}(3) for both families, $y_D^*\Psi_e=\mathrm{BO}_{\mathcal
A_y}\circ\iota_{\dR,y}\circ\mathrm{BO}_{\mathfrak X_y}^{-1}=\Psi(y)$; so $\Psi(y)=\Psi_0\otimes L$.

(2) By Corollary~\ref{L0025} and Lemma~\ref{L0048}, $\iota'_\cris\otimes L=\mathrm{BO}_{\mathcal A_y}\circ\iota'_\dR\circ
\mathrm{BO}_{\mathfrak X_y}^{-1}=\Psi(y)=\Psi_0\otimes L$, and two $K_0$-linear maps with the same $L$-linear extension are equal.

(3) The trace form of $\End(H^1_\dR(\mathcal A_R))$ restricted to $L_{d,\dR}$ is a nonzero rational multiple of $b$ (Clifford relation),
so it is nondegenerate over $R[1/p]$, and $\pi_\dR$ is horizontal, with entries in $R[1/p]$.  Then $\Theta^{\End}_e\circ\pi_\dR\circ
(\Theta^{\End}_e)^{-1}$ is a horizontal idempotent for the trivial connection, hence constant, and its value at $y$ is
$\mathrm{BO}_{\mathcal A_y}(\pi_{\dR,y})$.  Uniqueness follows from (1) at one point.
\end{proof}

For a point $s$ as in Theorem~\ref{L0199}, put $L(\bar s)=\bigcup_nL(s\otimes\F_{q^n})$ and $\mathfrak L_s=\{f_\cris:f\in L(\bar
s)\otimes\Q\}\subset\End(H^1_\cris(A_s/W))[1/p]$.

\begin{theorem}\label{L0200}
Let $p$ be a prime, $K/\Qp$ finite of any ramification index, with residue field $\F_q$, and assume \textup{(I1)--(I5)}.  Let
$\tilde s\in\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}(\cO_K)$, lifted to the cover, with closed point $s$, and let $\mathfrak X'=\mathfrak
X_{\tilde s}$, $\mathcal A=\mathcal A_{\tilde s}$ be the models over $\cO_K$ of a K3 surface $X'$ and an abelian variety $A'$ over a number
field $F'\subset k_0$ with $F'_v=K$, with $\iota'$ as in Theorem~\textup{\ref{L0199}(2)}.  Write $\xi'_0$ for the
quasi-polarization of $\mathfrak X'_0$, $P'_\cris=P_\cris(\mathfrak X'_0)$, and $\iota'_\cris$ for the map of
Corollary~\textup{\ref{L0025}}.
\begin{enumerate}[label=(\arabic*)]
\item For every $f\in L(\bar s)$ there is a unique $L_f\in\langle\xi'_0\rangle^\perp\subset\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)_\Q$
  with $f_\cris=\iota'_\cris(c_{1,\cris}L_f)$.
\item $c_{1,\cris}\bigl(\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)_\Q\bigr)\cap P'_\cris=(\iota'_\cris)^{-1}(\mathfrak L_s)$.  If
  moreover \textup{(A1)--(A4)} and \textup{(A3$'$)} hold for $A'$, this space is $(\iota'_\cris)^{-1}(\fS_{\mathrm{id}})$, with
  $\fS_{\mathrm{id}}$ as in Step~\textup{2} of the proof of Theorem~\textup{\ref{L0061}(1)}.
\item The spaces of \textup{(2)} have $\Q$-dimension $m=\dim(P'_\cris)^{T}$, where $T$ is the connected Frobenius torus of $P'_\cris$;
  in particular $\operatorname{rank}\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)=m+1$, the rank of the Tate classes.
\end{enumerate}
\end{theorem}

\begin{proof}
Unramified extensions of the residue field commute with $\mathrm{BO}$, $\beta$ and every reading (Lemma~\ref{L0052}); so we may
replace $\tilde s$ by its base change to $\cO_K\otimes W(\F_{q^n})$, which is again an $\cO$-point of the same index coming from a
number field, and assume that every element of $L(\bar s)$, every class of $\operatorname{NS}(\mathfrak X'_0\otimes\Fpbar)$ and every
endomorphism of $A_s\otimes\Fpbar$ is defined over $\F_q$, that $L(\bar s)=L(s)$, that $(P'_\cris)^T=(P'_\cris)^{\varphi_X=1}$ for the
$K_0$-linear normalized Frobenius $\varphi_X$, and that $P^2_\ell(1)^{\Gamma_{\F_q}}$ is the space of Tate classes.  By
Theorem~\ref{L0199}(2), $\iota'_\cris=\Psi_0$.

\emph{Step 1: lift a special endomorphism.}  Let $0\ne f\in L(s)$.  By (I5) over the perfect field $\F_q$ there are a finite extension
$E$ of $W(\F_q)[1/p]$, an $\cO_E$-point $\tilde s_f$ of $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d}$ with closed point $s$, and $\tilde f\in L(\tilde s_f)$ lifting $f$; replacing $\F_q$ by the residue field of $E$, and in Step~2 by that of $E'$, and $\tilde s$ by its
base change as in the first paragraph of the proof, we may assume that these residue fields are $\F_q$; $\tilde s_f$ lifts uniquely to the finite \'etale cover through the fixed lift of $s$, and is an $\cO_E$-point of
the same disc $\Spf R$; $\tilde f$ is an endomorphism of $\mathcal A_{\tilde s_f}$, special at every geometric point.

\emph{Step 2: Lefschetz $(1,1)$.}  Choose $E\hookrightarrow\C$.  $\tilde f_B\in L_{d,B}$ is the class of an endomorphism, of type $(0,0)$, and
$\alpha_B$ is an isometry of Hodge structures (I2); so $\alpha_B(\tilde f_B)$ is a rational class of type $(1,1)$ in $P^2_B(X_{\tilde
s_f,\C})$, and by the Lefschetz $(1,1)$ theorem it is $c_{1,B}(\cL)$ for some $\cL\in\Pic(X_{\tilde s_f,\C})\otimes\Q$.  The Picard group of
a K3 surface does not change under extension of algebraically closed fields of characteristic $0$ ((Lat)), so $\cL$ is defined over
a finite extension $E'$ of $E$; and $\cL\perp\xi$, as $P^2=\xi^\perp$.

\emph{Step 3: de~Rham.}  $\alpha$ is absolutely Hodge (I2), and $c_1(\cL)$, $\tilde f$ are algebraic classes, so their Betti and de~Rham
realizations correspond: $\iota_\dR(c_{1,\dR}\cL)=\tilde f_\dR$ in $\End(H^1_\dR(\mathcal A_{E'}/E'))$.

\emph{Step 4: Berthelot--Ogus at $\tilde s_f$.}  $\cL$ extends to the regular $\mathfrak X_{\tilde s_f}\otimes\cO_{E'}$; let $L_f$ be its
restriction to the special fibre, in $\langle\xi_0\rangle^\perp\otimes\Q$, intersection numbers being constant in the flat proper
family.  By \cite[(3.7)]{BO83}, through the formal completion (Sp), $\mathrm{BO}(c_{1,\dR}\cL)=c_{1,\cris}(L_f)$; and $\mathrm{BO}$ is functorial
for the endomorphism $\tilde f$ of the formal abelian scheme \cite[(2.1.4), (2.4)]{BO83}, so $\mathrm{BO}(\tilde f_\dR)=f_\cris\otimes1$.  Hence
$\Psi(\tilde s_f)(c_{1,\cris}L_f)=f_\cris\otimes1$.

\emph{Step 5: transport.}  By Theorem~\ref{L0199}(1) at $\tilde s_f$, $\Psi(\tilde s_f)=\Psi_0\otimes E'$; so
$\iota'_\cris(c_{1,\cris}L_f)=\Psi_0(c_{1,\cris}L_f)=f_\cris$.  $L_f$ is unique: $c_{1,\cris}$ is injective on $\operatorname{NS}_\Q$ and
computes intersection numbers (Lemma~\ref{L0058}(i)), and $\iota'_\cris$ is injective.  For $f=0$ take $L_f=0$.  This is (1).

\emph{Step 6: inclusions.}  By Step 5, $\mathfrak L_s\subset\iota'_\cris(c_{1,\cris}(\langle\xi'_0\rangle^\perp_\Q))\subset\iota'_\cris(P'_\cris)$.
Under (A1)--(A4), (A3$'$), Step~(2b) of the proof of Theorem~\ref{L0061}(1), in its crystalline form, shows that $\fS_{\mathrm{id}}$
is the space of $f_\cris$, $f\in\End^0(A_s\otimes\Fpbar)$, with $f_\cris$ in the image of $e_\cris$, which is $\iota'_\cris(P'_\cris)$; so
$\mathfrak L_s\subset\fS_{\mathrm{id}}$.

\emph{Step 7: dimensions.}  (a) $\dim_\Q\mathfrak L_s=m$.  The map $f\mapsto f_\cris$ is injective on $\End(A_s)\otimes\Q$, so
$\dim_\Q\mathfrak L_s=\operatorname{rank}L(s)$, which is $\dim_{\Q_\ell}L_\ell^{\Gamma_{\F_q}}$ by (I4), and $\dim P^2_\ell(1)^{\Gamma_{\F_q}}$ by
(I3), $\alpha_\ell$ being a Galois-equivariant isometry at $s$.  By (KM) the characteristic polynomials of Frobenius on $H^2_\ell$ and
$H^2_\cris$ agree, hence on the primitive parts, Frobenius acting on $\langle\xi\rangle$ by $q$; and Frobenius is semisimple on
$P_\ell(1)$, embedded equivariantly in $\End(H^1_\ell(A_s))$, and on $P'_\cris$, embedded Frobenius-equivariantly in $\End(H^1_\cris(A_s))[1/p]$
by $\iota'_\cris$ (Corollary~\ref{L0025}), by (T$'$).  So the eigenvalue-$1$ multiplicities agree: $\dim
P_\ell(1)^{\Gamma_{\F_q}}=\dim(P'_\cris)^{\varphi_X=1}=m$.  (b) $\dim c_{1,\cris}(\langle\xi'_0\rangle^\perp_\Q)\le m$: for $L$ defined over $\F_q$,
$c_{1,\cris}(L)$ is fixed by $\varphi_X$ (Lemma~\ref{L0058}(iii)), and a $\Q$-basis of $\langle\xi'_0\rangle^\perp_\Q$ stays
linearly independent over $K_0$, its crystalline Gram matrix being the intersection matrix (Lemma~\ref{L0058}(i)), which is
nondegenerate, $\langle\xi'_0\rangle^\perp_\Q$ being negative definite by the Hodge index theorem.  (c) Under (A1)--(A4), (A3$'$),
$\dim_\Q\fS_{\mathrm{id}}\le m$: an element of $\fS_{\mathrm{id}}$ is $f_\cris$ with $f$ defined over $\F_q$, fixed by the $\sigma$-semilinear
bijection $g\mapsto F\circ g\circ F^{-1}$ of $V=\End(H^1_\cris(A_s/W))[1/p]$, hence lying in $\iota'_\cris((P'_\cris)^{\varphi_X=1})$;
$\Q$-independent endomorphisms stay $\Qp$-independent in $V$, as $\End(A_s)\otimes\Zp\hookrightarrow\End(D(A_s[p^\infty]))$; and $V^{F}\otimes_{\Qp}K_0
\to V$ is injective (Artin's lemma for $\sigma$-semilinear bijections).

\emph{Conclusion.}  $\mathfrak L_s\subset\iota'_\cris(c_{1,\cris}(\langle\xi'_0\rangle^\perp_\Q))$ with $\dim\mathfrak L_s=m$ at least the
dimension of the right side, so they are equal; under (A1)--(A4), (A3$'$), also $\mathfrak L_s=\fS_{\mathrm{id}}$.  As $c_{1,\cris}(L)\in
P'_\cris$ if and only if $L\cdot\xi'_0=0$ (Lemma~\ref{L0058}(i)), $c_{1,\cris}(\operatorname{NS}_\Q)\cap P'_\cris=
c_{1,\cris}(\langle\xi'_0\rangle^\perp_\Q)$, which gives (2), and all the spaces have dimension $m$; so $\operatorname{rank}\operatorname{NS}=m+1$.
\end{proof}

\subsection{Divisor classes and cycles at \texorpdfstring{$p=2$}{p = 2}}
\label{L0201}

\emph{Setting.}  In this subsection $p=2$.  Let $X$ be a K3 surface over $k_0$, defined over a number field $F\subset k_0$, such that
$X_K$, $K=F_v$, has a smooth proper scheme model $\mathfrak X$ over $\cO_K$; $e$ is the ramification index of $K$ over $\Q_2$ and may be
arbitrary.  Let $\overline X_0=\mathfrak X_0\otimes\overline\F_2$, $N=\operatorname{NS}(X_{\overline K})$, and $\mathrm{sp}\colon N\to
\operatorname{NS}(\overline X_0)$ the specialization, an injective isometry (the argument of \S\ref{L0088}, with $\ell$ odd).
We use, in addition:
\begin{enumerate}[label=(LM$_2$)]
\item the statements (LM) of \S\ref{L0047} and (LM$'$) of \S\ref{L0088} for $p=2$, from the same
  locators \cite[Prop.~4.2, p.~12; Lemma~4.3, \S4.2, pp.~14--15; Lemma~4.4(2), p.~16; Prop.~4.5, p.~17]{LM18}, which carry no
  condition on $p$, with $\ell$ odd in (LM$'$).
\end{enumerate}

\begin{definition}\label{L0202}
Put
\[
  \Lambda_2=\{\zeta\in N:\mathrm{sp}\,\zeta\in2\operatorname{NS}(\overline X_0)\},\qquad
  \Lambda'_2=\{\zeta\in N:c_{1,\dR}(\mathrm{sp}\,\zeta)\in F^2H^2_\dR(\overline X_0)\},
\]
subgroups containing $2N$, with $\Lambda_2\subset\Lambda'_2$.  We say that \emph{(Prim$_{2,v}$)} holds if $\Lambda_2\ne N$, and
\emph{(Good$_{2,v}$)} if $\Lambda'_2\ne N$.  For $\zeta\in N$ primitive and ample, the class of a line bundle over a finite unramified extension $K'$ of $K$, the flopped model $\mathfrak X'_\zeta$, the specialization $\zeta'_0$ and the flop transport $\psi_\zeta$
are defined as in \S\ref{L0088}, with (LM$_2$); $\zeta$ is \emph{admissible} if $\zeta'_0$ is primitive in
$\Pic(\mathfrak X'_{\zeta,0}\otimes\overline\F_2)$ and $c_{1,\dR}(\zeta'_0)\notin F^2H^2_\dR(\mathfrak X'_{\zeta,0}\otimes\overline\F_2)$.
\end{definition}

Corollary~\ref{L0092} holds in this setting, with the same proof: it uses (LM$'$), here (LM$_2$), Lemma~\ref{L0091}
and (Cu), valid in every characteristic, and specialization of $\ell$-adic cohomology with $\ell$ odd.

\begin{proposition}\label{L0203}
\begin{enumerate}[label=(\arabic*)]
\item If \textup{(Good$_{2,v}$)} fails, then $\zeta\cdot\zeta'\in2\Z$ for all $\zeta,\zeta'\in N$.  So \textup{(Good$_{2,v}$)} holds if $N$
  contains two classes with odd intersection number.
\item If $\overline X_0$ is not supersingular, then $\Lambda'_2=\Lambda_2$, so \textup{(Good$_{2,v}$)} and \textup{(Prim$_{2,v}$)} are
  equivalent.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $c_{1,\dR}(\mathrm{sp}\,\zeta)\in F^2$, then Lemma~\ref{L0090} on the projective surface $\overline X_0$ gives $2\mid
\mathrm{sp}\,\zeta\cdot y$ for every $y\in\operatorname{NS}(\overline X_0)$, and $\zeta\cdot\zeta'=\mathrm{sp}\,\zeta\cdot\mathrm{sp}\,\zeta'$.
(2) For a K3 surface over an algebraically closed field of characteristic $p$ that is not supersingular, $c_1$ induces an injection
$\operatorname{NS}/p\operatorname{NS}\hookrightarrow H^1(\Omega^1)=F^1H^2_\dR/F^2H^2_\dR$ \cite[Ch.~17, Prop.~2.1, pp.~364--365]{Huy16}
(see also \cite[Cor.~1.4, p.~9]{Ogu79}); the identification $F^1/F^2=H^1(\Omega^1)$ is the degeneration of the Hodge--de~Rham
spectral sequence \cite[Cor.~2.4, p.~255]{DI87}, \cite[Ch.~9, Prop.~5.2]{Huy16}, and the image of $c_{1,\dR}(x)$ is $c_1(x)$, as in the paragraph after Lemma~\ref{L0094}.  So
$c_{1,\dR}(x)\in F^2$ implies $x\in2\operatorname{NS}(\overline X_0)$, and $\Lambda'_2\subset\Lambda_2$.
\end{proof}

\begin{lemma}\label{L0204}
Assume \textup{(Good$_{2,v}$)} and \textup{(LM$_2$)}, and let $\zeta_1\in N\smallsetminus\Lambda'_2$ be primitive and $h\in N$ ample.  If $\zeta_1\notin\Q h$, then
$\zeta=\zeta_1+2ah$ for all integers $a$ in an arithmetic progression with $a\gg0$, and if $\zeta_1\in\Q h$, then $\zeta=h_0$, the
primitive ample generator of $\Q h\cap N$, is admissible.  It is the class of a line bundle on $X_{F''}$ for a $v$-unramified
enlargement $F''$ of $F$, $(\mathfrak X'_\zeta,\zeta)$ is an $\cO_{K'}$-point of $\mathsf M_{2d_\zeta}$, $\zeta^2=2d_\zeta$, $K'=F''_v$, and
$\widetilde{\mathsf M}_{2d_\zeta}\otimes W$ is formally smooth over $W$ at the closed point of any lift of it to $\widetilde{\mathsf M}_{2d_\zeta}$;
so that closed point lies in $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d_\zeta}$.  Primitive classes outside $\Lambda'_2$ exist under
\textup{(Good$_{2,v}$)}.
\end{lemma}

\begin{proof}
\emph{Steps 0--5.}  These are the steps \emph{Primitive classes}, \emph{The class $\zeta$}, \emph{Field of definition},
\emph{Primitivity of $\zeta'_0$} and \emph{(b)} of the proof of Lemma~\ref{L0093}, read with $p=2$, $\Lambda'_2$ in place of
$\Lambda'$, and (LM$_2$): a multiple $m\zeta_0\notin\Lambda'_2$ has $\zeta_0\notin\Lambda'_2$, $\Lambda'_2$ being a group; $\zeta_1+2ah\equiv\zeta_1\bmod2N$,
so it is not divisible by $2$ and not in $\Lambda'_2$, as $2N\subset\Lambda'_2$ ($c_{1,\dR}$ of a multiple of $2$ is $0$ in characteristic
$2$); primitivity at the odd primes dividing a $2\times2$ minor, by the Chinese remainder theorem; ampleness for $a\gg0$ and the case
$\zeta_1\in\Q h$ as there; inertia acts trivially on $N$ ((ST) with $\ell$ odd) and (Br) gives the line bundle over a $v$-unramified
enlargement; Corollary~\ref{L0092} carries $\mathrm{sp}\,\zeta\notin2\operatorname{NS}$ to $\zeta'_0$, and the case $r=\ell$ of
step (ii) of the proof of Lemma~\ref{L0055}, with $\ell$ odd, excludes odd prime divisors, so $\zeta'_0$ is primitive; and it
carries $c_{1,\dR}(\mathrm{sp}\,\zeta)\notin F^2$ to $c_{1,\dR}(\zeta'_0)\notin F^2$.  So $\zeta$ is admissible, and $(\mathfrak
X'_\zeta,\zeta)$ is an $\cO_{K'}$-point of $\mathsf M_{2d_\zeta}$ \cite[A.10]{KMP16}.

\emph{Step 6: formal smoothness.}  Let $X_0=\mathfrak X'_{\zeta,0}\otimes\overline\F_2$.  As $H^2(X_0,T)\cong H^0(X_0,\Omega^1)^\vee=0$ \cite[Ch.~9, Thm.~5.1, Prop.~5.2]{Huy16}, the
deformation space of $X_0$ is $\mathrm{Def}(X_0)\cong W[[x_1,\dots,x_{20}]]$.  The obstruction to deforming the line bundle $\zeta'_0$ along a
small extension with kernel $I$ lies in $H^2(X_0,\cO)\otimes I$, free of rank one, so $\mathrm{Def}(X_0,\zeta'_0)=W[[x]]/(f)$ for one
element $f$.  Modulo $2$, $f$ cuts out the locus $\Sigma(\zeta'_0)\subset\Spf\overline\F_2[[x]]$ of deformations of $\zeta'_0$, which is smooth of
codimension one since $c_{1,\dR}(\zeta'_0)\notin F^2$ \cite[Prop.~2.2.1, p.~16]{Ogu79}; so $f\not\equiv0\bmod2$, and $W[[x]]/(f)$ is flat over
$W$ with formally smooth special fibre of dimension $19$, hence formally smooth over $W$.  The complete local ring of $\mathsf
M_{2d_\zeta}\otimes W$ at the point pro-represents $\mathrm{Def}(X_0,\zeta'_0)$, $\zeta'_0$ being primitive, and $\widetilde{\mathsf M}_{2d_\zeta}\to\mathsf
M_{2d_\zeta}$ is \'etale \cite[A.11]{KMP16}.  So the special fibre is smooth at the point, which lies in $\widetilde{\mathsf
M}^{\mathrm{sm}}_{2d_\zeta}$ \cite[A.12]{KMP16}.
\end{proof}

\begin{lemma}\label{L0205}
Assume \textup{(I1)}, \textup{(I2)}, \textup{(LM$_2$)}, and let $\zeta$ be an admissible polarization of $X$.  There are a $v$-unramified
enlargement $F_1$ of $F$, an abelian variety $A^{\mathrm{MP}}$ over $F_1$ with an abelian scheme model $\mathcal A$ over $\cO_{F_{1,v}}$, the
model $\mathfrak X'=\mathfrak X'_\zeta\otimes\cO_{F_{1,v}}$, a point $\tilde s\in\widetilde{\mathsf M}^{\mathrm{sm}}_{2d_\zeta}(\cO_{F_{1,v}})$ lifted to the
cover, at which the K3 surface is $\mathfrak X'$ and the abelian scheme of \textup{(I1)} is $\mathcal A$, and a motivated morphism
$\iota^{\mathrm{MP}}\colon P\hookrightarrow\End(h^1(A^{\mathrm{MP}}))$ over $k_0$, defined over $F_1$, $P=\zeta^\perp\subset h^2(X)(1)$, such that:
\begin{enumerate}[label=(\arabic*)]
\item the de~Rham, $\ell$-adic, $2$-adic and Betti realizations of $\iota^{\mathrm{MP}}$ are those of $\iota$ at $\tilde s$ \textup{(I2)};
\item $\ker(G_{A^{\mathrm{MP}}}\to G_X)$ is central in $G_{A^{\mathrm{MP}}}$;
\item $\iota^{\mathrm{MP}}_\cris\circ\mathrm{BO}_{\mathfrak X}=\mathrm{BO}_{\mathcal A}\circ\iota^{\mathrm{MP}}_\dR$ and
  $\iota'^{\mathrm{MP}}_\cris\circ\mathrm{BO}_{\mathfrak X'}=\mathrm{BO}_{\mathcal A}\circ\iota^{\mathrm{MP}}_\dR$ on $P$, with
  $\iota^{\mathrm{MP}}_\cris$, $\iota'^{\mathrm{MP}}_\cris$ linear over $W(\F_{q_1})[1/2]$ and Frobenius-equivariant, $\F_{q_1}$ the residue field of
  $F_{1,v}$.
\end{enumerate}
The ramification index of $F_{1,v}$ over $\Q_2$ is $e$.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{L0204}, after a $v$-unramified enlargement, $\zeta$ is a line bundle and $(\mathfrak X'_\zeta,\zeta)$ is an
$\cO_{K'}$-point $s$ of $\mathsf M_{2d_\zeta}$ whose closed point lies in the smooth locus.  (ii) Let $Y\to\mathsf M^{\mathrm{sm}}_{2d_\zeta}$ be
the composite of $\widetilde{\mathsf M}^{\mathrm{sm}}\to\mathsf M^{\mathrm{sm}}$ and the finite \'etale cover carrying $\mathcal A$ (I1).  The pull-back of
$Y$ to the henselian $\Spec\cO_{K'}$ is a disjoint union of spectra of rings of integers of unramified extensions, so there are a finite
unramified $K_2/K'$ and an $\cO_{K_2}$-point of $Y$ over $s$, at which $\mathcal A$ restricts to an abelian scheme over $\cO_{K_2}$.  (iii) \emph{Globalization.} The point $\tilde s$ with its abelian scheme $\mathcal A$, and the field $F_1$: as step (iii) of the proof of
Lemma~\ref{L0055}, verbatim; that step does not use $p$.

(iv) \emph{Motivated.}  $\alpha$ is absolutely Hodge (I2), so the inverse of $\alpha_B$, followed by the inclusion of $L_{d,B}$, is a Hodge class
in $P_B^\vee\otimes\End(H^1_B(A^{\mathrm{MP}}))$, a tensor construction on $h^2(X)\oplus h^1(A^{\mathrm{MP}})$.  Lemma~\ref{L0054},
which holds for every abelian variety, makes it the Betti realization of a motivated morphism $\iota^{\mathrm{MP}}$; its other realizations
are those of $\alpha^{-1}$, and it is defined over $F_1$, as in step (iv) of the proof of Lemma~\ref{L0055}, using $\alpha_\ell$ over
$\widetilde{\mathsf M}_{2d,\Q}$.  This is (1).

(v) \emph{Central kernel.}  $H^1_B(A^{\mathrm{MP}})$ is, up to transposition, the Clifford algebra $C(L^\diamond_B)$ with its Hodge structure
defined by the point of the Shimura variety of $L^\diamond$, which comes from the Shimura variety of $L_d$; so the Hodge cocharacter factors
through $\mathrm{GSpin}(L_{d,\R})\subset\mathrm{GSpin}(L^\diamond_\R)$, and the Mumford--Tate group $G_{A^{\mathrm{MP}}}$, the smallest
$\Q$-subgroup whose real points contain the image of the Deligne torus, lies in $\mathrm{GSpin}(L_d)_\Q$.  For $g\in\mathrm{GSpin}(L_d)$
and $\ell\in L_d$, $g\ell g^{-1}$ is the image of $\ell$ under $g$ in $\mathrm{SO}(L_d)$; so $G_{A^{\mathrm{MP}}}$ acts on $M=\iota^{\mathrm{MP}}(P)$,
left multiplication by $L_d$, through $\mathrm{GSpin}(L_d)\to\mathrm{SO}(L_d)$, whose kernel is $\Gm$, the scalars.  So
$\ker(G_{A^{\mathrm{MP}}}\to G_X)$ is contained in the scalars, hence central.  This is (2).

(vi) Item (3) is Corollary~\ref{L0025} over $F_{1,v}$, applied to $X$ and $A^{\mathrm{MP}}\times A^{\mathrm{MP}}$ as in the proof of
Theorem~\ref{L0044}(a), for the models $\mathfrak X\otimes\cO_{F_{1,v}}$ and $\mathfrak X'$, with Lemma~\ref{L0048}.  Only
unramified extensions were taken, so $e(F_{1,v})=e$.
\end{proof}

\begin{theorem}\label{L0206}
Let $p=2$, $K/\Q_2$ finite of any ramification index $e$, and $X$ a K3 surface over $k_0$, defined over $F$ with $F_v=K$, with a smooth
proper scheme model $\mathfrak X$ over $\cO_K$, satisfying \textup{(Good$_{2,v}$)}.  Assume the published inputs \textup{(L1)--(L5)},
\textup{(M1)--(M4)}, \textup{(K1)--(K6)}, \textup{(I1)--(I4)} and \textup{(LM$_2$)}.  Let $\zeta$ be an admissible polarization of $X$
\textup{(Lemma~\ref{L0204})}, and $F_1$, $A^{\mathrm{MP}}$, $\mathcal A$, $\mathfrak X'=\mathfrak X'_\zeta\otimes\cO_{F_{1,v}}$,
$\iota^{\mathrm{MP}}$, $\tilde s$ as in Lemma~\textup{\ref{L0205}}; assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for
$A^{\mathrm{MP}}$.  Then the conclusions \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{L0061}} hold for $X$, with the notation
of \S\textup{\ref{L0060}} formed for $\zeta$ in place of $\xi'$, for $A^{\mathrm{MP}}$ and $\iota^{\mathrm{MP}}$, and for
$\mathfrak Y=\mathfrak X'$ over $\cO_{F_{1,v}}$; and also for $\mathfrak Y=\mathfrak X\otimes\cO_{F_{1,v}}$ whenever $(\mathfrak
X\otimes\cO_{F_{1,v}})\times_{\cO_{F_{1,v}}}\mathfrak X'$ is a scheme.  The numbers $\dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X})$ and $\dim G_X-\dim T_X$
do not depend on the choice of $\zeta$.
\end{theorem}

\begin{proof}
We rename $F_1$ as $F$ and its residue field as $\F_q$, $W=W(\F_q)$, $K_0=W[1/2]$, $K=F_v$; $\mathfrak X'$ and $\mathcal A$ are over $\cO_K$,
$\tilde s$ is an $\cO_K$-point coming from a number field, $\mathrm{BO}_{\mathfrak Y}\colon H_\dR(X_K/K)\to H_\cris(Y_0/W)\otimes_WK$, and the
readings are taken in $k_0$-bases through it.  The proof of Theorem~\ref{L0061}, and those of Lemmas~\ref{L0064},
\ref{L0065}, \ref{L0066} and~\ref{L0067}, apply with the following changes.
\begin{enumerate}[label=(\roman*)]
\item Lemma~\ref{L0205} replaces Lemma~\ref{L0055}; its items (1), (2), (3) are the items (1), (2), (4) used there.  In
  Step~2, the identity $\iota_B(v)\iota_B(w)+\iota_B(w)\iota_B(v)=2b(v,w)$ holds for left multiplication by vectors of $L_d$ in
  $C(L^\diamond_B)$, so the trace form on $M_B$ is a nonzero multiple of $b$ and $e$ is defined as there.
\item Steps~1 and~(2c) of the proof of Theorem~\ref{L0061}(1), the only steps that use Madapusi Pera's crystalline comparison,
  are replaced by Theorem~\ref{L0200} at $\tilde s$, with $X'=X$ (over $F$), $A'=A^{\mathrm{MP}}$, $\iota'=\iota^{\mathrm{MP}}$ and the
  models $\mathfrak X'$, $\mathcal A$; its item (2) is the identity
  $c_{1,\cris}(\operatorname{NS}(\mathfrak X'_0\otimes\overline\F_2)_\Q)\cap P'_\cris=(\iota'_\cris)^{-1}\fS_{\mathrm{id}}$ of Step~(2d).  The input
  (I5) of Theorem~\ref{L0200} is Lemma~\ref{L0197}, under (L1)--(L5), (M1)--(M4), (K1)--(K6).
\item In Step~(2b), only its crystalline equivalence is used downstream of Theorem~\ref{L0200}; where the $\ell$-adic one is used,
  $\alpha_\ell$ is that of (I3) on $\widetilde{\mathsf M}^{\mathrm{sm}}_{2d_\zeta}[\ell^{-1}]$.
\item In Step~(2e), and wherever the model $\mathfrak X\otimes\cO_K$ replaces $\mathfrak X'$, Lemma~\ref{L0097} for the scheme
  $(\mathfrak X\otimes\cO_K)\times_{\cO_K}\mathfrak X'$ replaces Lemma~\ref{L0059}, with $\tau=\beta_{\mathfrak X'}^{-1}\circ\beta_{\mathfrak
  X\otimes\cO_K}$, and $\iota^{\mathfrak X}_\cris=\iota'_\cris\circ\tau$ by Lemma~\ref{L0205}(3).
\item The other steps use the special fibres, Lemma~\ref{L0052}, the $v$-unramified enlargements of Lemma~\ref{L0051},
  which keep $e$, smooth and proper base change for $\ell$ odd, Corollary~\ref{L0025} and Lemma~\ref{L0048}, Theorem~\ref{L0040}(1), (3), Lemma~\ref{L0058},
  (G), (Mo), (W), (cris)(b), Theorem~\ref{L0044}(a)--(c), Lemmas~\ref{L0039}, \ref{L0030} and~\ref{L0032}, (KM), (T), (T$'$), and (A1)--(A4), (A3$'$), (A4$'$) for
  $A^{\mathrm{MP}}$; none of these carries a condition on $p$ or on $e$, the last by hypothesis.
\end{enumerate}
\emph{Independence of $\zeta$.}  The paragraph \emph{Independence of $\zeta$} of the proof of Theorem~\ref{L0098} applies verbatim: it
uses that $\iota^{\mathrm{MP}}$ is a motivated isomorphism of $P$ onto $M$, that $T_X$ fixes $c_1(\zeta'_0)$, (KM), (cris)(c),
Lemma~\ref{L0032}(2) and Lemma~\ref{L0052}, none of which depends on $p$.
\end{proof}

\begin{corollary}\label{L0207}
In Theorem~\textup{\ref{L0206}}, let $K$ be absolutely unramified ($e=1$) and suppose that the primitive root $\xi'$ of a polarization of
$X$ is admissible.  Then the conclusions of Theorem~\textup{\ref{L0206}} hold with $\zeta=\xi'$; $\tilde s$ is a $W(\F_{q_1})$-point, and
\textup{(A1)--(A4)}, \textup{(A3$'$)}, \textup{(A4$'$)} are used for $A^{\mathrm{MP}}$ over an absolutely unramified base.
\end{corollary}

\begin{proof}
$\xi'$ is the class of a line bundle over a finite unramified extension of $K$ (as in Lemma~\ref{L0204}), and
Corollary~\ref{L0092} carries $c_{1,\dR}(\xi'_0)\notin F^2$ back to $c_{1,\dR}(\mathrm{sp}\,\xi')\notin F^2$, so (Good$_{2,v}$) holds.
The proof of Theorem~\ref{L0206} runs with $\zeta=\xi'$; Lemma~\ref{L0205} takes only unramified extensions, so $F_{1,v}$ is
absolutely unramified.
\end{proof}

\section{Exotic Tate classes}
\label{L0208}

\subsection{Exotic Tate classes: setting and inputs}
\label{L0209}

In this subsection and those that follow we treat the K3 surfaces $X_0$ over a finite field whose exotic
lattice $\Xi(X_0)$ of Theorem~\ref{L0070} is nonzero and has the smallest possible rank of
the torus $Z$, namely $r=3$, with $e=1$.  We show that the exotic Tate classes on $\overline X_0^{\,3}$
are classes of algebraic cycles and that the Tate conjecture holds for all powers of $X_0$; both
results are due to Li \cite[Thms.~1.1, 1.2]{Li26}, and the proof given here runs along the same lines
as his (see the paragraph after Theorem~\ref{L0236}).  We show further that the cycle form of
the genericity statement holds for the lifts of $X_0$ of Picard number $16$, with group $T_X$, and for
every lift over $W(\F_q)$ when $p$ is odd.  The algebraic cycles come from a theorem
of Floccari, which makes the Kuga--Satake correspondence algebraic for K3 surfaces whose
transcendental lattice satisfies a lattice condition; we show that the condition holds for every lift
of Picard number $16$ of such an $X_0$, and that such lifts exist over absolutely unramified bases.

\emph{Notation.}  We keep the notation of \S\S\ref{L0016}--\ref{L0151}.  For a K3
surface $X$ over $k_0$, $\operatorname{NS}(X)$ is its N\'eron--Severi group, which is
$\operatorname{NS}(X_\C)$: the Picard scheme of a K3 surface is unramified over the base, its
cohomology $H^1(X,\cO)$ being $0$, so its points over the algebraically closed fields $k_0\subset\C$
agree.  $T(X)\subset H^2_B(X,\Q)$ is the orthogonal complement of $\operatorname{NS}(X)_\Q$ under the
cup-product form $b$, the rational transcendental lattice, and $\rho(X)=\rank\operatorname{NS}(X)$.
For $X_0$ over a finite field, $\bar\rho=\rho(\overline X_0)$.  Let $(\lambda_i)$ be a basis of
$\operatorname{NS}(X)_\Q$ and $(\lambda^i)$ the dual basis for the intersection form.  The
\emph{transcendental motive} of $X$ is $N=t(X)(1)=(h^2(X)(1),\pi_T)$, with
$\pi_T=\pi_2-\sum_i\lambda_i\times\lambda^i$, $\pi_2$ the K\"unneth projector of degree $2$; $\pi_T$ is
an algebraic projector, acting on $H^2(X)$ as the $b$-orthogonal projector onto $T(X)$, and the
realizations of $N$ are $T(X)(1)$.  We write $G_X$ for the Mumford--Tate group of $h^2(X)(1)$; it acts
trivially on $\operatorname{NS}(X)_\Q$ and faithfully on $T(X)$, so it is identified with the
Mumford--Tate groups of $T(X)(1)$, of $N$ and, for every polarization, of $P=P^2(X)(1)$; the Mumford--Tate group of $T(X)$
is $G_X$ times the weight torus, and it is a torus exactly when $G_X$ is.  An abelian
variety $B$ over $k_0$ has the Mumford--Tate group $\MT(B)$ of $H^1_B(B_\C,\Q)$.

\begin{definition}\label{L0210}
Let $X$ be a K3 surface over $k_0$.
\begin{enumerate}[label=(\alph*)]
\item $X$ has a \emph{smooth proper model at $v$} if, for some number field $F\subset k_0$ over which
  $X$ is defined, $X_{F_v}$ is the generic fibre of a smooth proper algebraic space $\mathcal X$ over
  $\cO_{F_v}$ whose special fibre is a scheme; when $\mathcal X$ is a scheme, this is good reduction
  at $v$ in the sense of \S\ref{L0016}.
\item Let $X_0$ be a K3 surface over a finite field.  A \emph{full-Picard lift} of $\overline X_0$ is a
  K3 surface $X$ over $k_0$ with good reduction at $v$ and special fibre $\overline X_0$ (over
  $\Fpbar$) such that the specialization map $\operatorname{NS}(X)\to\operatorname{NS}(\overline X_0)$
  of \textup{(NS)} below is an isomorphism.
\end{enumerate}
\end{definition}

\begin{definition}\label{L0211}
Let $X_0$ be a K3 surface of finite height over a finite field, normalized as in Theorem~\ref{L0070}, with tori $T_X\subset Z$ and exotic
lattice $\Xi(X_0)=X^*(Z/T_X)$.
\begin{enumerate}[label=(\alph*)]
\item $X_0$ is \emph{exotic} if $\Xi(X_0)\ne0$.
\item For $\psi\in\Xi(X_0)$, the Tate classes of \emph{$Z$-weight $\psi$} on $\overline X_0^{\,n}$ are the vectors of $Z$-weight $\psi$ in the space of Tate
  classes tensored with $\overline\Q_\ell$ (with $\Cp$, crystalline-ly).  All $Z$-weights of Tate classes lie in $\Xi(X_0)$, Tate classes being $T_X$-invariant.
\item An \emph{exotic Tate class} is a nonzero Tate class all of whose $Z$-weight components have nonzero weight.
\end{enumerate}
A Tate class lies in the span of the classes of the cycles generated in degree at most $2$ (Corollary~\ref{L0077}) if and only if all its
components of nonzero $Z$-weight vanish (Corollary~\ref{L0077} and Theorem~\ref{L0070}(v)).  This use of ``exotic'' is not Zarhin's
\cite{Zar22}, in which a Tate class on a self-product of an abelian variety is exotic when it is not in the algebra generated by divisor classes.
\end{definition}

\begin{definition}\label{L0212}
A K3 surface $X_0$ over a finite field is \emph{exotic of the first kind} if it has finite height and,
after the finite extension of the field made in Theorem~\ref{L0070}, $r=3$, $e=1$ and
$\Xi(X_0)\ne0$.
\end{definition}

By Theorem~\ref{L0070}(vi) and Proposition~\ref{L0217} below, an exotic surface of
the first kind has height $2$ and $\bar\rho=16$, and $\Xi(X_0)=\Z\psi_0$ with
$\psi_0=\varepsilon_{\sigma_1}+\varepsilon_{\sigma_2}+\varepsilon_{\sigma_3}$.  Its exotic Tate
classes of lowest degree (Definition~\ref{L0211}) are the Tate classes of $Z$-weight $\pm\psi_0$ in $P^{\otimes3}\subset
H^6(\overline X_0^{\,3})(3)$, a space of dimension $12$ over the algebraic closure of the coefficient
field (Theorem~\ref{L0070}(vi)).  Complex conjugation exchanges $\psi_0$ and $-\psi_0$ and the
group $S_3$ of Proposition~\ref{L0217} fixes $\psi_0$, so the sum of the two weight spaces is
defined over the coefficient field $\Q_\ell$, respectively $K_0$.

\begin{definition}\label{L0213}
Let $X$ be a K3 surface over $k_0$.  An \emph{algebraic avatar of $X$ at $v$} is a pair $(B,\Gamma)$
with $B$ an abelian variety over $k_0$ with good reduction at $v$ and $\Gamma\in\operatorname{CH}^2(X\times
B\times B)_\Q$ a cycle defined over $k_0$ such that $\Gamma_*\colon T(X)\to H^2_B(B\times B,\Q)$ is
injective.
\end{definition}

\smallskip
We use the following inputs, in addition to those of \S\S\ref{L0017},
\ref{L0047}, \ref{L0069} and~\ref{L0072}.

\smallskip
\noindent(Flo) \emph{Floccari.}  Let $S$ be a projective complex K3 surface with a polarization, and
$V=H^2(S,\Q)_{\mathrm{prim}}$ the orthogonal of the polarization.  The Hodge structure of $V$ determines
an effective polarizable Hodge structure of weight $1$ on the even Clifford algebra $C^+(V)$, hence an
abelian variety $\mathrm{KS}(S)$, up to isogeny, with $H^1(\mathrm{KS}(S),\Q)\cong C^+(V)$, and an
embedding of Hodge structures $\mu'\colon V\hookrightarrow H^1(\mathrm{KS}(S),\Q)^{\otimes2}\subset
H^2(\mathrm{KS}(S)^2,\Q)$ \cite[\S\S3.2--3.3, pp.~1134--1135]{Flo26}.  The Mumford--Tate group of
$H^1(\mathrm{KS}(S),\Q)$ is contained in $\operatorname{CSpin}(V)$, and the morphism from it to the
Mumford--Tate group of $V$ is an isogeny of degree $2$, the restriction of the double cover
$\operatorname{CSpin}(V)\to\operatorname{GO}(V)$ \cite[Rem.~3.2, p.~1134]{Flo26}.  If the transcendental
lattice $H^2_{\mathrm{tr}}(S,\Q)$ embeds isometrically in $(U^{\oplus3}\oplus\langle-m\rangle)\otimes_\Z\Q$
for some positive integer $m$, then $\mu'$ is induced by an algebraic cycle on $S\times\mathrm{KS}(S)^2$
\cite[Thm.~5.11(i), p.~1151]{Flo26}; there is no condition on the Picard number.

\smallskip
\noindent(Del) \emph{Deligne.}  For a polarized K3 surface over a field of characteristic $0$, its
Kuga--Satake abelian variety, built from the even Clifford algebra of the primitive cohomology, is
defined over a finite extension of that field \cite[Prop.~6.5, p.~222, with \S\S5.7, 6.4]{Del72}; over
$\C$ it is, up to isogeny, the variety $\mathrm{KS}(S)$ of (Flo), the Tate twist $P^2(1)$ used in
\cite{Del72} not changing the Hodge structure induced on the even Clifford algebra.

\smallskip
\noindent(NS) \emph{Specialization of line bundles.}  Let $X$ have a smooth proper model $\mathcal X$
at $v$, a scheme or as in Definition~\ref{L0210}(a).  After a finite extension of $F_v$, every
line bundle on $X_{\overline K}$ is defined over the base and extends to $\mathcal X$, the model being
regular (as in the proof of Lemma~\ref{L0059}(2)); restriction to the special fibre gives a specialization map $\operatorname{NS}(X)\to
\operatorname{NS}(\overline X_0)$, which preserves intersection numbers and, under the smooth and proper
base change isomorphism $H^2(X_{\overline K},\Q_\ell(1))\cong H^2(\overline X_0,\Q_\ell(1))$ (which
respects cup products; \cite[Tag~0DG2]{Stacks} and \cite[Thm.~0.1.1, Cor.~0.1.5]{LZ14} for algebraic spaces), is compatible with the
$\ell$-adic first Chern classes, $\ell\ne p$; indeed, over the strict henselization $\cO^{\rm sh}$ the Kummer class $c_1(\cL)\in H^2(\mathcal X_{\cO^{\rm sh}},
\Q_\ell(1))$ of the extended line bundle restricts to $c_1$ of its restrictions to both geometric fibres ($X_{\overline K}$
being reached through $\operatorname{Spec}\overline K\to\operatorname{Spec}\cO^{\rm sh}$), the Kummer boundary being
natural for pull-back, and the cospecialization isomorphism is restriction to the geometric generic fibre composed with
the inverse of the restriction to the special fibre, an isomorphism by proper base change \cite[Tag~0DG2]{Stacks}; it is injective, the first Chern class being injective on
the torsion-free group $\operatorname{NS}(\overline X_0)$.

\smallskip
\noindent(SP$_{\mathrm{cl}}$) \emph{Specialization at the level of classes.}  For $\mathcal Y$ smooth and
proper over $\cO_K$, a scheme, $K$ of any ramification over $\Qp$, the specialization of cycles,
$z\mapsto$ (closure of $z$)$\cdot Y_0$, is defined on cycles over any discrete valuation ring
\cite[Tags~0H4H, 0H4I, 0H4K, 0H4L, 0H4M]{Stacks}.  Of (SP) only the following is used below: the
crystalline class of the specialization of a cycle $z$ on $Y_K$ is $\mathrm{BO}(\mathrm{cl}_\dR z)$, and
its $\ell$-adic class is the image of $\mathrm{cl}_\ell(z)$ under the smooth and proper base change
isomorphism, $\ell\ne p$.  Since a correspondence acts on cohomology by
$w\mapsto\mathrm{pr}_{2*}(\mathrm{pr}_1^*w\cup\mathrm{cl})$ and $\mathrm{BO}$ and the base change isomorphism
are compatible with pull-back, cup product and push-forward ((cris)(a)--(c), (dR)(a), (b);
\cite[Cor.~11.6]{IIK21}), the actions of the specializations of correspondences, and of their composites, are
the transports of the actions in characteristic $0$; no compatibility at the level of Chow groups is used.

\smallskip
\noindent(C$_\ell$) \emph{$\ell$-adic cycle classes.}  For smooth projective varieties over a field of
characteristic $p\ne\ell$ the $\ell$-adic cycle class map is compatible with exterior and intersection
products, proper push-forward and pull-back, so that algebraic correspondences act on classes, and the
trace of the class of a $0$-cycle is its degree \cite[Cycle]{SGA4h}; see \cite[Def.~3.3, Rem.~3.4,
Rem.~7.7.1]{vdB08} and \cite[\S\S6--7]{Lau76}.

\smallskip
\noindent(Mi) \emph{Tate for abelian varieties.}  For an abelian variety $C$ over a finite field
$\F_{q'}$, every element of $H^{2j}(\overline C^{\,n},\Q_\ell(j))$, $\ell\ne p$, fixed by
$\Gal(\Fpbar/\F_{q'})$ is a $\Q_\ell$-linear combination of classes of algebraic cycles on $C^n$ defined
over $\F_{q'}$ \cite[Thm.~3.1]{Mil26}, in the form \cite[Thm.~1.5]{Mil07}.  This is applied below
only to abelian varieties.

\smallskip
\noindent(HR) \emph{Hodge--Riemann.}  On a smooth projective complex variety of dimension $n$ with an
ample class $L$, a nonzero class $y$ of type $(2,0)$ that is primitive ($L^{n-1}y=0$) satisfies
$\int L^{n-2}\,y\,\bar y>0$ \cite[Thm.~6.32]{Voi02} (in unitary coordinates for $L$ the form $L^{n-2}\,y\,\bar y$ is a positive multiple of
$\sum_{a<b}|y_{ab}|^2$ times the volume form; positivity of $y\,\bar y$ is \cite[Ch.~III, Example~1.2]{Dem}).

\smallskip
\noindent(QF) \emph{Quadratic forms over $\Q$ and $\Q_l$.}  (i) Every nondegenerate quadratic form of rank
$\ge5$ over $\Q_l$, $l$ a prime, is isotropic, and an anisotropic form of rank $4$ over $\Q_l$ has square
determinant \cite[Ch.~IV, \S2.2, Thm.~6]{Ser70}.  (ii) A rational quadratic form is isotropic if and only if
it is isotropic over $\R$ and over every $\Q_l$ (Hasse--Minkowski), and rational forms are classified by
rank, determinant, signature and their Hasse invariants, which satisfy the product formula
\cite[Ch.~IV, \S3.2, Thm.~8; \S3.3, Thm.~9; Ch.~III, \S2.2, Thm.~3]{Ser70}; in particular an indefinite
rational form of rank $\ge5$ is isotropic (Meyer).  (iii) Witt cancellation, and an isotropic vector of a
nondegenerate form splits off a hyperbolic plane $U$ \cite[Ch.~IV, \S1.3, Thm.~4; \S1.4]{Ser70}.

\smallskip
\noindent(Df) \emph{Deligne.}  For a K3 surface $X_0$ over a perfect field $\kappa$ of characteristic $p$,
$W=W(\kappa)$, the functor of deformations of $X_0$ on Artinian local $W$-algebras with residue field
$\kappa$ is pro-represented by $\Spf W[[t_1,\dots,t_{20}]]$; for a line bundle $L$ on $X_0$ the subfunctor
of deformations to which $L$ extends is cut out by one equation $f_L$, and the image of $f_L$ in
$\mathfrak m/(p,\mathfrak m^2)=H^1(X_0,T_{X_0})^\vee$ is the linear form $\theta\mapsto\theta\cup
c_1^{\mathrm{Hdg}}(L)\in H^2(X_0,\cO)$, where $c_1^{\mathrm{Hdg}}(L)\in H^1(X_0,\Omega^1)$ and the pairing
$H^1(T_{X_0})\times H^1(\Omega^1)\to H^2(\cO)$ is contraction, perfect by Serre duality
\cite[Prop.~1.5]{Del81}, \cite[(2.1.2), (2.2.3), pp.~15--16]{Ogu79}.

\smallskip
\noindent(HC) \emph{Hodge Chern classes at finite height.}  For a K3 surface $X_0$ of finite height over a
perfect field $\kappa$ of characteristic $p$, the map $\operatorname{NS}(X_0)\otimes_\Z\kappa\to
H^1(X_0,\Omega^1)$, $L\mapsto c_1^{\mathrm{Hdg}}(L)$, is injective \cite[Prop.~10.3]{vdGK00}, as used in
\cite[\S4]{LM11}.  Here $H^1(X_0,\Omega^1)=\operatorname{Fil}^1/\operatorname{Fil}^2$ of
$H^2_\dR(X_0/\kappa)$, the Hodge--de~Rham spectral sequence of a K3 surface degenerating, and
$c_1^{\mathrm{Hdg}}(L)$ is the image of $c_{1,\dR}(L)\in\operatorname{Fil}^1$.

\smallskip
\noindent(MP$''$) \emph{Smooth points.}  For $p$ odd, the moduli space $\mathsf M_{2d}$ of (MP)(a) is
formally smooth over $\Z_{(p)}$ at a point $(X_0,\xi_0)$ over a perfect field unless
$c_{1,\dR}(\xi_0)\in\operatorname{Fil}^2H^2_\dR(X_0)$ \cite[Thm.~2.8(3)]{MP15}.

\smallskip
\noindent(Pic) \emph{Hilbert and Picard schemes.}  Hilbert schemes of $\mathbf P^m_\Z$ are projective
over $\Z$; for a flat projective morphism $\mathcal Z\to S$ with geometrically integral fibres the
relative Picard functor is represented by a separated scheme $\operatorname{Pic}_{\mathcal Z/S}$, locally
of finite type over $S$, whose tangent space at a point is $H^1$ of the structure sheaf of the fibre; if
$f_*\cO_{\mathcal Z}=\cO_S$ universally and $S$ is the spectrum of a local ring, there is an exact sequence
$0\to\Pic(S)\to\Pic(\mathcal Z)\to\operatorname{Pic}_{\mathcal Z/S}(S)\to\operatorname{Br}(S)$
\cite[Thms.~9.4.8, 9.2.5, 9.5.11, Rem.~9.2.11]{Kle05}.  If $Y\to S$ is smooth and $S$ is the spectrum of a
henselian local ring, every rational point of the closed fibre lifts to a section \cite[Tags~054L, 04GG]{Stacks}.

\smallskip
\noindent(Am) \emph{Ampleness from the closed fibre.}  Let $\mathcal Z$ be a proper flat algebraic space over
the spectrum of a complete local noetherian ring, with closed fibre a scheme, and $\cL$ a line bundle on $\mathcal Z$
ample on the closed fibre.  Then $\mathcal Z$ is a projective scheme and $\cL$ is ample (Lemma~\ref{L0075}; for
schemes \cite[Thm.~4.7.1]{EGA3}).

\subsection{The exotic case with \texorpdfstring{$r=3$}{r = 3}}
\label{L0214}

Let $X_0$ be a K3 surface of finite height over $\F_q$, normalized as in Theorem~\ref{L0070}, with
$r=3$.  Choose a CM type $\{\sigma_1,\sigma_2,\sigma_3\}\subset\Sigma$, so that $\Sigma=\{\sigma_1,\sigma_2,
\sigma_3,\bar\sigma_1,\bar\sigma_2,\bar\sigma_3\}$, and identify $\Sigma$ with $\{\pm1,\pm2,\pm3\}$ by
$\sigma_i\mapsto i$, $\bar\sigma_i\mapsto-i$.  The group $\Gamma$ acts on $\Sigma$ by composition, faithfully
and transitively, and commutes with $\sigma\mapsto\bar\sigma$, which is composition with the complex
conjugation of the CM field $E$; so $\Gamma$ is a transitive subgroup of the group
$W(B_3)=\{\pm1\}^3\rtimes S_3$ of permutations of $\{\pm1,\pm2,\pm3\}$ commuting with $x\mapsto-x$, and
complex conjugation $c\in\Gamma$ is the central element $-1$.  $W(B_3)$ acts on $\Z^3$ by signed
permutation matrices.  For $O'\subset\Sigma$ with $O'\cap\bar O'=\emptyset$ let $s_{O'}\in\{0,\pm1\}^3$,
$(s_{O'})_i=1_{O'}(\sigma_i)-1_{O'}(\bar\sigma_i)$, be its signed indicator; then $s_{gO'}=g\cdot s_{O'}$.
Under $\tilde n\mapsto n=(\tilde n(\sigma_1),\tilde n(\sigma_2),\tilde n(\sigma_3))$,
$X^*(Z)\cong\Z^3$, and $\sum_{\sigma\in gO}\tilde n(\sigma)=(g\cdot s_O)\cdot n$, so by
Theorem~\ref{L0070}(iii)
\begin{equation}\label{L0215}
  \Xi(X_0)=\{n\in\Z^3:\ (g\cdot s_O)\cdot n=0\ \text{for all }g\in\Gamma\}.
\end{equation}
For $i\in\{1,2,3\}$ let $f_i\colon\Gamma\to\{0,\pm1\}$, $f_i(g)=(g\cdot s_O)_i$.  For $\tau\in\Sigma$,
$v(\tau(\alpha))$ is $-a$ for $\tau\in O$, $a$ for $\tau\in\bar O$ and $0$ otherwise, with $a=-w_0(\alpha)>0$
(proof of Theorem~\ref{L0070}(iii)), so $f_i(g)=-a^{-1}v\bigl(g^{-1}(\sigma_i(\alpha))\bigr)$, $\Gamma$ acting
on the Galois closure of $E$ in $k_0$.  If $f_i=f_j$ for some $i\ne j$, then $\beta=\sigma_i(\alpha)/\sigma_j(\alpha)$
has valuation $0$ at every place over $p$ of the Galois closure, and it is a unit away from $p$ and has
absolute value $1$ in every complex embedding ((W$_0$)); so it is a root of unity by (Kr), and
$\chi_{\sigma_i}=\chi_{\sigma_j}$, against Theorem~\ref{L0070}(ii).  If $f_i=-f_j$, the same applies to
$\sigma_i(\alpha)\sigma_j(\alpha)=\sigma_i(\alpha)/\bar\sigma_j(\alpha)$, since $\alpha\bar\alpha=1$.  Hence:
\begin{equation}\label{L0216}
  f_i\ne f_j\quad\text{and}\quad f_i\ne-f_j\qquad\text{for }i\ne j.
\end{equation}

\begin{proposition}\label{L0217}
Let $X_0$ be a K3 surface of finite height over a finite field, normalized as in
Theorem~\textup{\ref{L0070}}, with $r=3$ and $\Xi(X_0)\ne0$.  Then, for a suitable labelling
$\Sigma=\{\sigma_1,\sigma_2,\sigma_3,\bar\sigma_1,\bar\sigma_2,\bar\sigma_3\}$:
\begin{enumerate}[label=(\roman*)]
\item $\Gamma=S_3\times\langle c\rangle$, with $S_3$ permuting the indices and $c$ complex conjugation.  So
  $E=E_0F$ with $E_0$ a totally real cubic field that is not Galois over $\Q$ and $F$ an imaginary quadratic
  field; $F$ is the only imaginary quadratic subfield of $E$.
\item $O=\{\sigma_1,\bar\sigma_2\}$, the decomposition group of $v$ in $\Gamma$ is $D=\langle c\cdot(12)\rangle$, of
  order $2$, and $d_0=2$.  So $h=2e$ with $e\in\{1,2,3\}$, and $\bar\rho=22-6e\in\{16,10,4\}$.
\item $p$ does not split in $F$.  In $E_0$ there are exactly two places over $p$, of local degrees $2$ and $1$.
\item $\Xi(X_0)=\Z\psi_0$, and $\rank T_X=2$.
\end{enumerate}
No hypothesis that $p$ is unramified in $E$, or that $D$ is cyclic, is made.
\end{proposition}

\begin{proof}
The set $O$ is an orbit of $D$ with $O\cap\bar O=\emptyset$ and $|O|=d_0\le3$.  By \eqref{L0215},
$\Xi\ne0$ says that the orbit $\Gamma\cdot s_O$ lies in a plane $n^\perp$, $n\ne0$.

\emph{$|O|=1$.}  Then $\Xi=0$ by Theorem~\ref{L0070}(iv).

\emph{$|O|=3$.}  Then $s_O\in\{\pm1\}^3$, and so is every element of the orbit.  The eight sign vectors form
four pairs $\pm s$.  Two sign vectors $s,s'$ with $s'\ne\pm s$ differ, after replacing $s'$ by $-s'$ if
necessary, in exactly one coordinate, say the third; the plane they span is $\{x_1s_2=x_2s_1\}$, which
contains exactly the two pairs $\pm(s_1,s_2,\pm1)$.  So an orbit lying in a plane, which contains $\pm s_O$
because $c\in\Gamma$, is one pair or two such pairs.  In the first case $f_1$, $f_2$, $f_3$ agree up to sign;
in the second two of them do, say $f_1=\eta f_2$ with $\eta=\pm1$.  Both contradict \eqref{L0216}.

\emph{$|O|=2$.}  Conjugating by an element of $W(B_3)$, which relabels $\Sigma$ and preserves the
hypotheses, we may take $s_O=(1,-1,0)$.  The image of $\Gamma$ in $S_3$ is transitive, so the orbit contains
vectors $v_1=(0,\pm1,\pm1)$ and $v_2=(\pm1,0,\pm1)$.  From $n\perp s_O,v_1,v_2$: $n_1=n_2$, $n_2=\pm n_3$,
$n_1=\pm n_3$; so $n$ is proportional to $(1,1,\eta)$ with $\eta=\pm1$, and after changing the sign of the
third coordinate, which fixes $s_O$, we may take $n=(1,1,1)$.  The vectors with entries in $\{0,\pm1\}$,
exactly one of them $0$, and sum $0$ form the set $R=\{\pm(e_1-e_2),\pm(e_1-e_3),\pm(e_2-e_3)\}$.  The
orbit lies in $R$, contains $\pm s_O$ and a vector with its zero in each position, and $R$ has one pair
$\pm x$ for each position; so the orbit is $R$, and $\Gamma$ preserves $R$.  An element $g=(\varepsilon,\pi)$
of $W(B_3)$ maps $e_i-e_j$ to $\varepsilon_{\pi(i)}e_{\pi(i)}-\varepsilon_{\pi(j)}e_{\pi(j)}$, which lies in $R$
only if $\varepsilon_{\pi(i)}=\varepsilon_{\pi(j)}$.  So all signs of $g$ agree, $\Gamma\subset
S_3\times\langle c\rangle$, and $\Gamma/\langle c\rangle$ is a transitive subgroup of $S_3$, that is $A_3$ or
$S_3$.

The elements of $S_3\times\langle c\rangle$ sending $\sigma_1$ to $\bar\sigma_2$ are $c\cdot(12)$ and
$c\cdot(123)$.  The second has order $6$, and its orbit of $\sigma_1$ is all of $\Sigma$, so it does not lie
in $D$, whose orbit of $\sigma_1$ is $O$.  Since some element of $D$ sends $\sigma_1$ to $\bar\sigma_2$,
$c\cdot(12)\in D\subset\Gamma$; as $(12)\notin A_3$, $\Gamma=S_3\times\langle c\rangle$.  An element
$(\varepsilon,\pi)$ of $\Gamma$ preserves $O=\{\sigma_1,\bar\sigma_2\}$ if and only if $\varepsilon=+$ and
$\pi(1)=1$, $\pi(2)=2$, or $\varepsilon=-$ and $\pi(1)=2$, $\pi(2)=1$; so the setwise stabilizer of $O$ is
$\{1,c\cdot(12)\}$, it contains $D$, and $D=\langle c\cdot(12)\rangle$, of order $2$, with $d_0=|O|=2$.  This
is (ii): $h=e\,d_0=2e$ by Theorem~\ref{L0070}(i); the characteristic polynomial of $\varphi_X$ on $P$,
of degree $21$, has the factor $Q^e$ of degree $6e$, so $e\le3$; and by (I1) for divisors the Picard number
of $\overline X_0$ is the multiplicity of the eigenvalue $1$ of $\varphi_X$ on $H^2(\overline X_0)(1)$, which is
$22-6e$.

(i) The stabilizer of $\sigma_1$ in $\Gamma$ is $\langle(23)\rangle$, and $E$ is its fixed field, of degree $6$.
The subgroups of $\Gamma$ containing $\langle(23)\rangle$ are $\langle(23)\rangle$, $\langle(23),c\rangle$, $S_3$
and $\Gamma$: the other subgroup of order $6$ containing elements of order $2$ outside $\langle c\rangle$, the
twisted group $\{(\operatorname{sgn}\pi,\pi)\}$, contains $c\cdot(23)$ and not $(23)$, and $A_3\times\langle c\rangle$
does not contain $(23)$.  They correspond to $E$, to $E_0$, which is totally real because it is fixed by the
central element $c$, cubic, and not Galois because $\langle(23),c\rangle$ is not normal in $\Gamma$, to $F$,
which is imaginary quadratic because $c\notin S_3$, and to $\Q$.  $E=E_0F$ because
$\langle(23),c\rangle\cap S_3=\langle(23)\rangle$.

(iii) $D\not\subset S_3=\Gal(\cdot/F)$, so $D$ acts nontrivially on $F$, and $p$ does not split in $F$.  The
places of $E_0$ over $p$ correspond to the $D$-orbits on the three embeddings of $E_0$, on which $D$ acts
through $(12)$, with orbits $\{1,2\}$ and $\{3\}$.

(iv) By \eqref{L0215}, $\Xi$ is the set of $n$ orthogonal to $R$, which spans the plane
$(1,1,1)^\perp$; so $\Xi=\Z(1,1,1)$, which is $\Z\psi_0$, and $\rank T_X=r-\rank\Xi=2$ by
Theorem~\ref{L0070}(iii).
\end{proof}

By (i) and (iii), $[E:\Q]=6$ and $E$ contains an imaginary quadratic field in which $p$ is nonsplit.  For $e=1$, that is
$\bar\rho=16$, this is one direction of \cite[Thm.~1.2]{Li26}, which, over a stable field, characterizes the nonneat surfaces
by these two conditions; a K3 surface of finite height is neat in the sense of \cite[Def.~5.1]{IIK25} exactly when
$\Xi(X_0)=0$ (Remark~\ref{L0254}).

\begin{proposition}\label{L0218}
Let $X_0$ be exotic of the first kind, $F=\Q(\sqrt{-D})$ as in Proposition~\textup{\ref{L0217}},
$D$ a squarefree positive integer, and $X$ a K3 surface over $k_0$ with a smooth proper model at $v$ (an
algebraic space is allowed, Definition~\textup{\ref{L0210}(a)}), special fibre $\overline X_0$, and
$\rho(X)=16$.  Then:
\begin{enumerate}[label=(\roman*)]
\item $T(X)\cong U^2\oplus\langle a,aD\rangle$ for some rational $a<0$; equivalently, given that $\det
  T(X)\equiv D$ modulo squares (Step~3 of the proof), $T(X)$ has Witt index $2$;
\item $T(X)\oplus\langle-aD\rangle\cong U^3\oplus\langle a\rangle$, so $T(X)$ embeds isometrically in
  $(U^{\oplus3}\oplus\langle-m\rangle)\otimes\Q$ for every positive integer $m$ in the square class of $-a$;
\item the class $\delta(X_0)$ of $-a$ in $\Q^\times_{>0}/N_{F/\Q}(F^\times)$ depends only on $\overline X_0$, not on
  $X$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $T=T(X)$, of rank $22-16=6$ and signature $(2,4)$, and $V_\ell\subset H^2(\overline X_0,\Q_\ell(1))$ for the
orthogonal complement of $\operatorname{NS}(\overline X_0)\otimes\Q_\ell$, $\ell\ne p$.

\emph{Step 1: $T\otimes\Q_\ell\cong V_\ell$ as quadratic spaces, for every $\ell\ne p$.}  By (NS) the
specialization $\operatorname{NS}(X)_\Q\to\operatorname{NS}(\overline X_0)_\Q$ is injective between spaces of the
same dimension $16$, so it is bijective, and the base change isomorphism $H^2(X_{\overline K},\Q_\ell(1))\cong
H^2(\overline X_0,\Q_\ell(1))$ respects cup products and carries $c_1(\operatorname{NS}(X))\otimes\Q_\ell$ onto
$c_1(\operatorname{NS}(\overline X_0))\otimes\Q_\ell$.  So it carries $T\otimes\Q_\ell$, the orthogonal complement
(Artin's comparison, (W)), onto $V_\ell$.

\emph{Step 2: $V_\ell$ is $F\otimes\Q_\ell$-hermitian.}  After the finite extension of
Theorem~\ref{L0070}, $V_\ell$ is the part of $H^2(\overline X_0,\Q_\ell(1))$ on which $\varphi=\varphi_X$ has
eigenvalues different from $1$ ((I1) for divisors), of rank $6$, and the characteristic polynomial of $\varphi$
on it is the irreducible $Q$ of degree $6$ ($e=1$; Theorem~\ref{L0070}(i)).  So $V_\ell$ is free of rank one
over $\Q_\ell[\varphi]=E\otimes\Q_\ell$.  Since $b(\varphi x,\varphi y)=b(x,y)$ and $\bar\alpha=\alpha^{-1}$, the
adjoint of $x\in\Q_\ell[\varphi]$ is $\bar x$, the complex conjugation of $E$ extended $\Q_\ell$-linearly.  For
$\delta=\sqrt{-D}\in F\subset E$ (Proposition~\ref{L0217}(i)) this gives $b(\delta x,y)=-b(x,\delta y)$,
hence $b(x,\delta x)=0$ and $b(\delta x,\delta x)=D\,b(x,x)$.

\emph{Step 3: Witt index $\ge2$ at every $\ell\ne p$, and the determinant.}  If $\ell$ splits in $F$, the two
eigenspaces of $\delta$ on $V_\ell$ have dimension $3$, $V_\ell$ being free over $E\otimes\Q_\ell\supset F\otimes
\Q_\ell=\Q_\ell\times\Q_\ell$, and they are totally isotropic: for $x,y$ in the eigenspace of eigenvalue
$\lambda\ne0$, $\lambda b(x,y)=b(\delta x,y)=-b(x,\delta y)=-\lambda b(x,y)$.  If not, $F\otimes\Q_\ell$ is a
field; $V_\ell$ has rank $6\ge5$ and so has an isotropic vector $x\ne0$ ((QF)(i)); $x$ and $\delta x$ are
linearly independent, $\delta-c$ being invertible for $c\in\Q_\ell$, and they span a totally isotropic plane.
For the determinant, in both cases: take $x_1$ with $c_1=b(x_1,x_1)\ne0$; the plane spanned by $x_1$,
$\delta x_1$ has Gram matrix $\operatorname{diag}(c_1,Dc_1)$, it is nondegenerate, and its orthogonal complement
is stable under $\delta$, the adjoint of $\delta$ being $-\delta$.  By induction $V_\ell\cong\bigoplus_{j\le3}
\langle c_j,Dc_j\rangle$, of determinant $D^3\prod_jc_j^2\equiv D$ modulo squares.  So $t=\det T/D$ is a
square in $\Q_\ell$ for every $\ell\ne p$, and $t>0$, $T$ having signature $(2,4)$.  A positive rational
number $t$ that is not a square is a non-square in $\Q_\ell$ for some prime $\ell\ne p$: if $t$ has odd
valuation at some $\ell\ne p$ this is clear; otherwise $t\equiv p$ modulo squares, and for $p$ odd a prime
$\ell\equiv1\bmod4$ that is a non-residue modulo $p$, for $p=2$ a prime $\ell\equiv\pm3\bmod8$, exists by
Dirichlet's theorem, and $p$ is not a square modulo $\ell$ by quadratic reciprocity.  Hence $\det T\equiv D$
in $\Q^\times/\Q^{\times2}$.

\emph{Step 4: the global form.}  $T$ is indefinite of rank $6$, hence isotropic ((QF)(ii)), so $T\cong U\oplus T_4$
((QF)(iii)) with $T_4$ of rank $4$, signature $(1,3)$ and $\det T_4\equiv-D$.  By Witt cancellation and Step~3,
$T_4\otimes\Q_\ell$ is isotropic for $\ell\ne p$; it is isotropic over $\R$.  At $p$: an anisotropic form of rank
$4$ over $\Qp$ has square determinant ((QF)(i)), and $-D$ is not a square in $\Qp$, since $-D$ is a square in
$\Qp$ if and only if $p$ splits in $\Q(\sqrt{-D})$ (for $p$ odd and prime to $D$ by Hensel's lemma; for $p\mid D$
because $v_p(-D)=1$; for $p=2$ because $-D\equiv1\bmod8$ is the splitting condition), and $p$ does not split in
$F$ (Proposition~\ref{L0217}(iii)).  So $T_4$ is isotropic at every place, hence over $\Q$
((QF)(ii)), and $T\cong U^2\oplus T_2$ with $T_2$ negative definite of determinant $\equiv D$.  Diagonalizing,
$T_2\cong\langle a,b'\rangle$ with $a<0$ and $b'\equiv aD$ modulo squares, so $T_2\cong\langle a,aD\rangle$.
This is (i); conversely, if $T$ has Witt index $2$ and $\det T\equiv D$, then $T\cong U^2\oplus T_2$ with $T_2$
negative definite of determinant $\equiv D$, which is the same form.

(ii) $\langle aD,-aD\rangle$ is isotropic, hence $\cong U$, so $T\oplus\langle-aD\rangle\cong U^2\oplus\langle
a\rangle\oplus U=U^3\oplus\langle a\rangle$, and $\langle a\rangle\cong\langle-m\rangle$ for $m$ a positive integer
in the square class of $-a$.

(iii) $U^2\oplus\langle a,aD\rangle\cong U^2\oplus\langle a',a'D\rangle$ if and only if $a\langle1,D\rangle\cong
a'\langle1,D\rangle$ (Witt cancellation), if and only if $a'/a$ is represented by the norm form $\langle1,D\rangle$
of $F$, that is $a'/a\in N_{F/\Q}(F^\times)$.  And the isometry class of $T$ depends only on $\overline X_0$: its rank,
signature and determinant class are fixed, its localizations at $\ell\ne p$ are the $V_\ell$ (Step~1), and its
Hasse invariant at $p$ is then fixed by the product formula ((QF)(ii)).
\end{proof}

The form in (i), and an embedding of the kind in (ii), are also in \cite[Lemma~5.2]{Li26}, for a six-dimensional polarized rational Hodge
structure $T$ of K3 type and signature $(2,4)$ on which an imaginary quadratic field $\Q(\sqrt{-d})$ acts with adjoint the
complex conjugation: there $T\cong U^{\oplus2}\perp\langle-c,-cd\rangle$ with $c>0$ rational, and $T$ embeds isometrically in
$U^{\oplus3}\perp\langle-b\rangle$ for a positive integer $b$ in the square class of $cd$, by adjoining $\langle c\rangle$, where (ii) adjoins $\langle cd\rangle$ and obtains the square class of $c$.  Li applies it to the lift with complex multiplication of
\cite[Thm.~3.10]{IIK25} (\cite[\S\S5.1, 5.3]{Li26}).  The proof above uses no action of $F$ on $T(X)$ and applies to every
lift of $\overline X_0$ of Picard number $16$.

\subsection{Algebraic avatars}
\label{L0219}

\begin{lemma}\label{L0220}
Let $X$ be a K3 surface and $B$ an abelian variety over $k_0$, $g=\dim B$, and $\Gamma\in\operatorname{CH}^2(X\times
B\times B)_\Q$ with $\Gamma_*$ injective on $T(X)$.  Let $L$ be the class of an ample divisor on $B\times B$.  Put
$\psi=\pi_T\circ\Gamma^t\circ L^{2g-2}\circ\Gamma\circ\pi_T$, an algebraic self-correspondence of $X$.  Then $\psi$ acts
on $T(X)$ as a nonzero element of the field $\End_{\mathrm{Hdg}}(T(X))$, there is $q\in\Q[t]$ with $q(\psi)\psi=\mathrm{id}$
on $T(X)$, and the algebraic correspondences
\[
  \gamma=\Gamma\circ\pi_T,\qquad\gamma'=q(\psi)\circ\pi_T\circ\Gamma^t\circ L^{2g-2}
\]
satisfy $\gamma'\gamma=\pi_T$, $\gamma=\gamma\pi_T$ and $\gamma'=\pi_T\gamma'$ in cohomology.  So $(X,B,m=2,\gamma,\gamma')$
satisfies the hypotheses of Theorem~\textup{\ref{L0149}} on the correspondences, with $\pi_N=\pi_T$ and $N=t(X)(1)$,
which lies in one cohomological degree.
\end{lemma}

\begin{proof}
\emph{Degrees.}  $\Gamma$ acts $H^2(X)\to H^2(B^2)$ with no twist; its transpose $\Gamma^t\in\operatorname{CH}^2(B^2\times X)$
acts $H^j(B^2)\to H^{j+4-4g}(X)(2-2g)$, so $H^{4g-2}(B^2)\to H^2(X)(2-2g)$; cup product with $L^{2g-2}$ is the action
of the algebraic cycle $\Delta_*(L^{2g-2})$ and maps $H^2(B^2)\to H^{4g-2}(B^2)(2g-2)$.  So $\psi$ is an algebraic
self-correspondence of $X$ acting on $H^2(X,\Q)$ without twist, and it is a morphism of Hodge structures.

\emph{$\psi$ preserves $T(X)$ and is not zero on it.}  $H^2(X,\Q)=\operatorname{NS}(X)_\Q\oplus T(X)$, and there is no nonzero
morphism of Hodge structures between $T(X)$ and $\operatorname{NS}(X)_\Q$, in either direction, because $T(X)$ is
simple \cite[Thm.~1.6, p.~207]{Zar83} and has a nonzero $(2,0)$-part.  So $\psi=\psi_{\mathrm{NS}}\oplus\psi_T$; and
$\psi=\pi_T\psi\pi_T$, $\pi_T$ being the $b$-orthogonal projector onto $T(X)$.  Let $0\ne x\in T(X)^{2,0}$ and
$y=\Gamma_*x\in H^{2,0}(B^2)$; $y\ne0$ because $\Gamma_*$ is injective on $T(X)\otimes\C$.  By adjunction of $\Gamma^t$ and
$\Gamma_*$ under the Poincar\'e pairings, and since $\langle\pi_Tz,\bar x\rangle=\langle z,\bar x\rangle$ for $\bar x\in
T(X)\otimes\C$,
\[
  \langle\psi x,\bar x\rangle_X=\langle L^{2g-2}\Gamma_*x,\Gamma_*\bar x\rangle_{B^2}=\int_{B^2}L^{2g-2}\cup y\cup\bar y .
\]
A class of type $(2,0)$ on $B^2$ is primitive, $L^{2g-1}y$ having type $(2g+1,2g-1)$ on a variety of dimension $2g$; so
(HR) gives $\int L^{2g-2}y\bar y\ne0$.  Hence $\psi_T\ne0$.

\emph{The inverse.}  $\End_{\mathrm{Hdg}}(T(X))$ is a number field \cite[Thm.~1.6, p.~207]{Zar83}, so $\psi_T$ is
invertible there; its minimal polynomial $m$ over $\Q$ has $m(0)\ne0$, and $q(t)=(m(0)-m(t))/(t\,m(0))$ satisfies
$q(\psi_T)\psi_T=1$.  $q(\psi)$ is a polynomial in an algebraic correspondence, hence algebraic.  Since $\psi^j=\pi_T\psi^j\pi_T$
for $j\ge1$ and $\pi_T^2=\pi_T$ in cohomology, $q(\psi)\pi_T=\pi_Tq(\psi)\pi_T$, and $q(\psi)\psi$ acts as the identity on
$T(X)$ and as $0$ on its complement.  So, in cohomology, $\gamma'\gamma=q(\psi)\pi_T\Gamma^tL^{2g-2}\Gamma\pi_T=q(\psi)\psi=\pi_T$,
$\gamma\pi_T=\gamma$, and $\pi_T\gamma'=\pi_Tq(\psi)\pi_T\Gamma^tL^{2g-2}=\gamma'$.  $N=\pi_Th(X)(1)$ lies in $h^2(X)(1)$, and
$\pi_T$ commutes with the K\"unneth projectors.
\end{proof}

Put $M=\gamma(N)$, the direct summand of $h^2(B^2)$ cut out by the algebraic projector $\gamma\gamma'$ (indeed
$(\gamma\gamma')^2=\gamma\pi_T\gamma'=\gamma\gamma'$), an object of $\langle h^1(B)\rangle$, and $u=\gamma|_N\colon N\to M$,
an algebraic isomorphism with inverse $\gamma'|_M$; its realization $\Gamma_*T(X)$ is the image of $T(X)$.

\begin{lemma}\label{L0221}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$, $B$ an abelian variety over $k_0$ and $\Gamma$ as in
Lemma~\textup{\ref{L0220}}.  If the kernel of $\MT(B)\to\GL(\Gamma_*T(X))$ is central in $\MT(B)$, then $B$ has good
reduction at $v$, in the sense of \S\textup{\ref{L0016}}.  The kernel is central when:
\begin{enumerate}[label=(\alph*)]
\item $B$ has complex multiplication;
\item $B$ is a Kuga--Satake variety in the Clifford sense: $H^1(B,\Q)$ is a module over $C^+(V)$ for a quadratic space
  $V=T(X)\oplus V_0$ with $V_0$ of type $(1,1)$, $\MT(B)\subset\operatorname{CSpin}(V)$ acts through the module structure, and
  it acts on $\Gamma_*T(X)$ through $\operatorname{CSpin}(V)\to\operatorname{GO}(V)$, with finite kernel;
\item $B$ is of Weil type for an imaginary quadratic field $F'$, $\dim_{F'}H^1(B)=4$, and $\Gamma_*T(X)\otimes F'=
  \wedge^2_{F'}H^1(B)$ up to twist.
\end{enumerate}
\end{lemma}

\begin{proof}
$M$ is defined over a number field $F$ after enlargement, and so are $\gamma$, $\gamma'$.  Then $\Gamma_*\colon T_\ell(X)\to
H_\ell(M)$ is an isomorphism of $\Gal(\overline F/F)$-modules, $\ell\ne p$, and inertia at $v$ acts trivially on
$T_\ell(X)\subset H^2(X_{\overline K},\Q_\ell(1))$ by smooth and proper base change (ST).  So $H_\ell(M)$ is unramified at $v$,
and Lemma~\ref{L0041} gives good reduction of $B$ at $v$ once the kernel $\mathcal N$ of $G_B=\MT(B)\to G_M$ is central.
Here $G_M$ acts on $H_B(M)=\Gamma_*T(X)(1)$, so $g\in\mathcal N$ acts on $\Gamma_*T(X)$ by the scalar $\chi(g)$, $\chi$ the
character of $\MT(B)$ on $\Q(-1)$.  For $h\in\MT(B)$ the commutator $hgh^{-1}g^{-1}$ therefore acts trivially on
$\Gamma_*T(X)$: it lies in the kernel $\mathcal K$ of $\MT(B)\to\GL(\Gamma_*T(X))$, central by hypothesis.  So
$h\mapsto hgh^{-1}g^{-1}$ is a homomorphism from $\MT(B)$ to the commutative group $\mathcal K$; it is trivial on the
derived group, which is semisimple, and on the centre, and these generate the connected reductive group $\MT(B)$; so $g$
is central.

(a) $\MT(B)$ is a torus.  (b) The kernel is a finite normal subgroup of the connected group $\MT(B)$; for $k$ in it, the
morphism $g\mapsto gkg^{-1}$ from $\MT(B)$ to the finite kernel has connected image, so it is constant, and $k$ is central.
(c) $\MT(B)$ commutes with $F'\subset\End^0(B)$, so it acts $F'$-linearly on $H^1(B)$.  An element $g$ of the kernel acts on
$\Gamma_*T(X)\otimes F'=\wedge^2_{F'}H^1(B)$ (up to twist) by a scalar.  If $\wedge^2g$ is a scalar on $\wedge^2_{F'}W$,
$W=H^1(B,\Q)\otimes_{F'}\Qbar$, of dimension $4$ for an embedding $F'\subset\Qbar$, then $gw\wedge gw'$ is a multiple of $w\wedge w'$ for all $w,w'$, so $g$
preserves every plane of $W$; every line is the intersection of two planes, so $g$ preserves every line and is a scalar.  Scalars are
central.
\end{proof}

\begin{lemma}\label{L0222}
Let $X$ be a K3 surface over $k_0$ with a smooth proper model $\mathcal X$ at $v$ over $\cO_K$, an algebraic space allowed
(Definition~\textup{\ref{L0210}(a)}).  If $\rho(X)=\rho(\overline X_0)$, then after a finite extension $K'$ of $K$
the model $\mathcal X\otimes\cO_{K'}$ is a projective scheme over $\cO_{K'}$.  In particular, if $X_0$ is exotic of the first
kind and $\rho(X)=16$, then $X$ has good reduction at $v$.
\end{lemma}

\begin{proof}
By (NS) the specialization $\operatorname{NS}(X)\to\operatorname{NS}(\overline X_0)$ is injective; the ranks are equal, so its
image has finite index.  Let $H_0$ be ample on $\overline X_0$.  Then $mH_0=\operatorname{sp}(L)$ for some $m\ge1$ and some
$L\in\operatorname{NS}(X)=\Pic(X)$, defined over a finite extension $K'$ of $K$, which we may take so large that $H_0$ is
defined over its residue field.  The base change $\mathcal X'=\mathcal X\otimes\cO_{K'}$ is smooth over $\cO_{K'}$, hence
regular, so $L$ extends to a line bundle $\cL$ on $\mathcal X'$ (NS), and $\cL|_{X_0}$ has class $mH_0$ in
$\operatorname{NS}(\overline X_0)=\Pic(\overline X_0)$.  So $\cL$ is ample on the closed fibre, and by (Am) $\mathcal X'$ is a
projective scheme over $\cO_{K'}$.  For $X_0$ exotic of the first kind, $\bar\rho=16$
(Proposition~\ref{L0217}(ii)).
\end{proof}

\begin{lemma}\label{L0223}
Let $X$ be a K3 surface over $k_0$ such that $T(X)$ embeds isometrically in $(U^{\oplus3}\oplus\langle-m\rangle)\otimes\Q$
for some positive integer $m$.  Then there are an abelian variety $B$ over $k_0$, with $B_\C$ in the isogeny class
$\mathrm{KS}(X_\C)$ of \textup{(Flo)}, and a cycle $\Gamma\in\operatorname{CH}^2(X\times B\times B)_\Q$ defined over $k_0$, such
that $\Gamma_*$ is injective on $T(X)$ and the kernel of $\MT(B)\to\GL(\Gamma_*T(X))$ is finite; in particular this kernel is
central in $\MT(B)$, and Lemma~\textup{\ref{L0221}(b)} applies.  If $X$ has good reduction at $v$, then $B$ has good
reduction at $v$ and $(B,\Gamma)$ is an algebraic avatar of $X$ at $v$.
\end{lemma}

\begin{proof}
Choose a polarization of $X$, defined over a number field, and put $V=H^2_B(X,\Q)_{\mathrm{prim}}=T(X)\oplus V_0$, with
$V_0=\operatorname{NS}(X)_{\mathrm{prim}}\otimes\Q$.

\emph{(a) $B$ over $k_0$.}  By (Del) there is an abelian variety $A$ over $k_0$ with $A_\C$ in the isogeny class
$\mathrm{KS}(X_\C)$.  Let $f\colon A_\C\to B'$ be an isogeny onto any representative $B'$ of that class.  Its kernel is finite,
so it lies in $A(\C)[n]=A(k_0)[n]$ for some $n$, torsion points being algebraic over the algebraically closed field $k_0$;
so $B'\cong(A/\ker f)_\C$, and $B=A/\ker f$ is defined over $k_0$.  Floccari's cycle on $X_\C\times\mathrm{KS}(X_\C)^2$
((Flo), applied to $S=X_\C$, whose transcendental lattice is $T(X)$) moves to $X_\C\times B_\C^2$ by composition with the
graphs of isogenies, which are algebraic; injectivity on $T(X)$ is kept, an isogeny being an isomorphism on rational $H^1$.
So there is $\Gamma_\C\in\operatorname{CH}^2((X\times B\times B)_\C)_\Q$ with $(\Gamma_\C)_*=\mu'$ on $V$, up to the isomorphism
induced by the isogeny.

\emph{(b) The cycle over $k_0$.}  Put $Y=X\times B\times B$, a variety over $k_0$, and write $\Gamma_\C=\sum_in_i[Z_i]$ with
$Z_i\subset Y_\C$ integral of codimension $2$.  Each $Z_i$ is the base change of a closed subscheme $\mathcal Z_i\subset
Y\times\Spec R$ for a finitely generated $k_0$-subalgebra $R\subset\C$, a domain \cite[Tag~01ZM]{Stacks}.  By generic flatness \cite[Tag~052A]{Stacks} and generic
smoothness we may shrink $\Spec R$ to a nonempty open subset over which every $\mathcal Z_i$ is flat and $\Spec R$ is smooth;
$\Spec R$ has a $k_0$-point $s$, $k_0$ being algebraically closed.  The inclusion $R\subset\C$ and the composite
$R\xrightarrow{s}k_0\subset\C$ are two $\C$-points of $S_\C=\Spec(R\otimes_{k_0}\C)$, which is connected because
$R\otimes_{k_0}\C$ is a domain, $k_0$ being algebraically closed.  By \cite[Tag~00PH]{Stacks} there is a discrete valuation ring $R_1\subset\operatorname{Frac}R$ dominating the local ring of $\Spec R$
at $s$ (if $\dim R=0$ there is nothing to prove).  Over its strict henselization the constant family $Y$ is smooth and proper and the
pulled-back $\mathcal Z_i$ are closed, flat and of codimension $2$, so \cite[Lemma~5.6, p.~23]{LM18}, in the limit over
$\Z/\ell^m$, carries the $\ell$-adic class of $\mathcal Z_{i,s}$, base-changed to an algebraically closed field, to that of $\mathcal
Z_i\otimes\overline{\operatorname{Frac}R}$; for the constant family this isomorphism is the identification of (W), and by (W) again
the latter class becomes that of $Z_i$ in $H^4_{\mathrm{\acute et}}(Y_\C,\Q_\ell(2))$.  The Artin comparison being compatible with
cycle classes (W), and $H^4(Y_\C,\Q)\to H^4(Y_\C,\Q)\otimes\Q_\ell$ being injective, the class of $\mathcal Z_{i,s}\otimes_{k_0}\C$
in $H^4(Y_\C,\Q)$ is that of $Z_i$.  Hence $\Gamma=\sum_in_i[\mathcal Z_{i,s}]$, a cycle on $Y$ defined
over $k_0$, has $\mathrm{cl}(\Gamma_\C)$ as its class in $H^4(Y_\C,\Q)$.  Everything below uses only the class of $\Gamma$: the
action $\Gamma_*$, its injectivity on $T(X)$, and, for the specializations, $\mathrm{cl}_\cris(\mathrm{sp}\,z)=
\mathrm{BO}(\mathrm{cl}_\dR z)$ and $\mathrm{cl}_\ell(\mathrm{sp}\,z)=\mathrm{sp}(\mathrm{cl}_\ell z)$ (SP$_{\mathrm{cl}}$), which
depend only on $\mathrm{cl}(z)$.

\emph{(c) The kernel is finite.}  $\mu'(V)$ is a sub-Hodge structure of $H^2(B^2,\Q)$, so $\MT(B)=\MT(B^2)$ preserves it and
acts on it through the isogeny $\MT(B)\to\MT(V)$ of degree $2$ of (Flo); and $\Gamma_*T(X)=\mu'(T(X))$ up to the isogeny of (a).
Let $\bar g\in\MT(V)\subset\operatorname{GO}(V)$ act trivially on $T(X)$.  Its multiplier $\mu(\bar g)$, defined by $b(\bar gx,\bar
gy)=\mu(\bar g)b(x,y)$, is $1$, as $b$ is nondegenerate on $T(X)\ne0$.  $\MT(V)$ acts on the sub-Hodge structure $V_0$, which is
a sum of copies of $\Q(-1)$, through a character $\nu$, and $\nu^2=\mu$ on $\MT(V)$: both are characters of $\MT(V)$ that agree on
the image of the Deligne torus, $h(z)$ acting on $V^{1,1}$ by $|z|^{-2}$ and multiplying $b$, which pairs $V^{p,q}$ with
$V^{2-p,2-q}$, by $|z|^{-4}$, and $\MT(V)$ is the smallest algebraic subgroup over $\Q$ containing that image.  So $\nu(\bar
g)=\pm1$, and $\bar g$ is one of the two elements of $\GL(V)$ that are the identity on $T(X)$ and $\pm1$ on $V_0$.  Hence the kernel
of $\MT(B)\to\GL(\Gamma_*T(X))$ has order at most $4$.  A finite normal subgroup of the connected group $\MT(B)$ is central (proof
of Lemma~\ref{L0221}(b)).

If $X$ has good reduction at $v$, Lemma~\ref{L0221} gives good reduction of $B$ at $v$, and $(B,\Gamma)$ is an algebraic
avatar.
\end{proof}

\begin{definition}\label{L0224}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$ and $(B,\Gamma)$ an algebraic avatar of $X$ at $v$, with $\gamma$,
$\gamma'$, $M$ and $u$ as in Lemma~\ref{L0220}; assume (A1) and (A4) for $B$, so that the abelian marking $\fS(M)$ of
Definition~\ref{L0038} is defined.  Let $\Lambda_\Q=c_{1,\cris}(\operatorname{sp}\operatorname{NS}(X)_\Q)\subset H^2_\cris(X_0)(1)
[1/p]$ be the space of crystalline classes of the divisors that lift, so that $H^2_\cris(X_0)(1)[1/p]=(\Lambda_\Q\otimes K_0)\oplus
N_\cris$, with $N_\cris=\mathrm{BO}(T(X)_\dR(1))$ the image of the specialization of $\pi_T$.  Identify the crystalline cohomology of
$X_0^n$ in degree $2j$, twisted by $j$, with a tensor construction on $H=H^2_\cris(X_0)(1)[1/p]$, as in the paragraph \emph{Classes on
powers as tensors} of \S\ref{L0060} (with $H^0$ and $H^4(2)$ identified with $K_0$ by the unit and the trace).  In a
tensor power $H^{\otimes r}$, which is the sum of the permuted products $\Lambda^{\otimes I}\otimes N_\cris^{\otimes I^c}$ over the subsets
$I$ of the factors, put
\[
  \fS^B_X=\sum_I\Lambda_\Q^{\otimes I}\otimes(u_\cris^{\otimes|I^c|})^{-1}\fS_{T'}(M),
\]
with $T'$ the tensor construction $M\mapsto M^{\otimes|I^c|}$, a $\Q$-subspace, the permutations of the factors being applied; this defines the \emph{avatar marking} $\fS^B_X$ in every tensor space.
Let $\cA$ be the set of crystalline classes of algebraic cycles with rational coefficients on the powers of $\overline X_0$, and
$\cA_k$ its $k_0$-span, as in \S\ref{L0145}.
\end{definition}

\begin{theorem}\label{L0225}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$, with model $\mathcal X$ over $\cO_K$ of any ramification index, $p$ any
prime, and $(B,\Gamma)$ an algebraic avatar of $X$ at $v$.  Let $\gamma$, $\gamma'$ be the correspondences of
Lemma~\textup{\ref{L0220}} and $\gamma_0$, $\gamma'_0$ their specializations, and let $T_X$ be the connected Frobenius torus
of $H^2_\cris(X_0)(1)[1/p]$.
\begin{enumerate}[label=(\arabic*)]
\item[(T$_\ell$)] For all $n$, $j$, every finite extension $\F_{q'}$ of the residue field and every prime $\ell\ne p$, every element of
  $H^{2j}(\overline X_0^{\,n},\Q_\ell(j))$ fixed by $\Gal(\Fpbar/\F_{q'})$ is a $\Q_\ell$-linear combination of classes of algebraic
  cycles on $X_0^n\otimes\F_{q'}$ defined over $\F_{q'}$; over a large enough finite field these cycles are permuted exterior
  products of divisors that lift, points, fundamental classes and cycles $(\gamma_0'^{\times b})_*(w)$, $w$ a cycle on a power of
  $\overline B_0$.  This uses none of \textup{(A1)--(A4)}: the only Tate input is \textup{(Mi)}, for powers of $B_0$.
\item[(R)] Assume \textup{(A1)}, \textup{(A3$'$)} and \textup{(A4)} for $B$.  Then $\cA=\fS^B_X$ in every tensor space.
\item[(T$_\cris$)] Assume \textup{(A1)}, \textup{(A3)}, \textup{(A3$'$)} and \textup{(A4)} for $B$.  Then for all $n$ and $j$ the
  $\Cp$-span of the crystalline classes of algebraic cycles of codimension $j$ on $\overline X_0^{\,n}$ is the space of
  $T_X$-invariants of $\mathbf H(X_0^n)$ in degree $2j$, twisted by $j$.
\item[(G)] Assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for $B$.  Then every finite family in $\cA_k$ is a $k_0$-marking satisfying
  $\mathrm{Gen}$; the stabilizer in $G_X$ of the $k_0$-rational tuples attached to all classes of $\cA$ corresponds to $T_X$; and the
  readings of all classes of algebraic cycles on all powers of $\overline X_0$ generate over $k_0$ a field of transcendence degree
  exactly $\dim G_X-\dim T_X$.
\end{enumerate}
\end{theorem}

\begin{proof}
Enlarge $F$ so that $X$, $B$, $\gamma$, $\gamma'$ are defined over $F$ and $\mathcal X$ and an abelian scheme $\mathcal B$ with generic
fibre $B$ are defined over $\cO_K$.  Then $\mathcal Y=\mathcal X\times\mathcal B^2$ and its powers are smooth proper schemes over
$\cO_K$, of any ramification, and $\gamma_0$, $\gamma'_0$ are algebraic correspondences between $X_0$ and $B_0^2$.  By
(SP$_{\mathrm{cl}}$), $\gamma_{0,\cris}\circ\mathrm{BO}=\mathrm{BO}\circ\gamma_\dR$ and $\gamma'_{0,\cris}\circ\mathrm{BO}=\mathrm{BO}\circ
\gamma'_\dR$, and the same holds for composites; so $\pi_{N,0}:=\gamma'_0\gamma_0$ acts on $H^2_\cris(X_0)(1)[1/p]$ as
$\mathrm{BO}\,\pi_{T,\dR}\,\mathrm{BO}^{-1}$, the projector onto $N_\cris$ with kernel $\Lambda_\Q\otimes K_0$ (and $0$ in degrees $0$,
$4$); $\gamma_{0,\cris}|_{N_\cris}$ is the map $u_\cris$ of Corollary~\ref{L0025} for the algebraic, hence motivated,
isomorphism $u$, characterized by $u_\cris\circ\mathrm{BO}=\mathrm{BO}\circ u_\dR$; $\gamma'_{0,\cris}|_{M_\cris}=u_\cris^{-1}$; and
$e_0=\gamma_0\gamma'_0$ is an algebraic idempotent on $\overline B_0^{\,2}$ whose crystalline class $e_\cris$ is the projector onto
$M_\cris=H_\cris(M)$ (Lemma~\ref{L0039}(i)).  In the same way, $\ell$-adically, $\pi_{N,0}$ acts on $H^2(\overline X_0,\Q_\ell(1))$ as
the projector onto $N_\ell=\operatorname{sp}(T(X)\otimes\Q_\ell(1))$, with kernel $\Lambda_\ell=c_1(\operatorname{sp}\operatorname{NS}(X))
\otimes\Q_\ell$, by Artin's comparison (W) and (SP$_{\mathrm{cl}}$).

\emph{Components.}  The K\"unneth projectors of $\overline X_0$ are algebraic, $H^1=H^3=0$, and so are $\pi_\Lambda=\sum_i\operatorname{sp}
(\lambda_i)\times\operatorname{sp}(\lambda^i)$ and $\pi_{N,0}=\pi_2-\pi_\Lambda$ (in cohomology).  Let $c$ be a class in degree $2j$ on
$\overline X_0^{\,n}$, crystalline or $\ell$-adic, viewed in a tensor construction on $H^2(1)$.  Its component in a summand
$\Lambda^{\otimes I}\otimes N^{\otimes I^c}$ (up to a permutation, and with factors from $H^0$ and $H^4(2)$) is $\sum_\lambda\lambda\otimes
c_\lambda$, with $\lambda$ running over the products of the $\operatorname{sp}(\lambda_i)$ and $c_\lambda$ the contraction of $c$ with the
dual product of the $\operatorname{sp}(\lambda^i)$.  Each $c_\lambda$ is the image of $c$ under an algebraic correspondence, built from the
projectors above and from $\mathrm{pr}_*(\,\cdot\,\cup\mathrm{pr}^*\operatorname{sp}(\lambda^i))$.  So if $c$ is the class of an
algebraic cycle, each $c_\lambda$ is the class of an algebraic cycle lying in $N^{\otimes b}$, $b=|I^c|$ ((G), Lemma~\ref{L0058};
(C$_\ell$)); and if $c$ is a Tate class over a finite field over which the $\operatorname{sp}(\lambda_i)$, $\gamma_0$ and $\gamma'_0$ are
defined, each $c_\lambda$ is a Tate class over that field.  Conversely, permuted exterior products of algebraic classes, with the
fundamental and point classes in the factors $H^0$, $H^4(2)$, are algebraic.

\emph{(T$_\ell$).}  Let $c$ be fixed by $\Gal(\Fpbar/\F_{q'})$, and let $\F_{q''}\supset\F_{q'}$ be a finite field over which the
$\operatorname{sp}(\lambda_i)$, $B_0$, $\gamma_0$ and $\gamma'_0$ are defined.  Write $c=\sum\lambda\otimes c_\lambda$ as above, with
$c_\lambda$ Tate classes over $\F_{q''}$ in $N_\ell^{\otimes b}$.  Then $\gamma_{0,\ell}^{\otimes b}c_\lambda$ is a Tate class on the abelian
variety $B_0^{2b}$ over $\F_{q''}$, so by (Mi) it is $\sum_ka_k\,\mathrm{cl}_\ell(w_k)$ with $a_k\in\Q_\ell$ and $w_k$ cycles on $B_0^{2b}$
over $\F_{q''}$; and $c_\lambda=(\gamma'_{0,\ell}\gamma_{0,\ell})^{\otimes b}c_\lambda=\sum_ka_k\,\mathrm{cl}_\ell((\gamma_0'^{\times b})_*w_k)$,
$\pi_{N,0}^{\otimes b}$ being the identity on $N_\ell^{\otimes b}$.  So $c$ is a $\Q_\ell$-linear combination of classes of cycles over
$\F_{q''}$ of the stated form.  Averaging over $G=\Gal(\F_{q''}/\F_{q'})$, $c=\sum a\,\mathrm{cl}_\ell(z)=|G|^{-1}\sum_{\sigma\in G}
\sum a\,\mathrm{cl}_\ell(\sigma z)$, and $\sum_\sigma\sigma z$ is a cycle defined over $\F_{q'}$.  \textup{(Mi)} is applied to powers of
$B_0$ only.

\emph{(R).}  (D1) Let $z$ be a cycle on $\overline X_0^{\,b}$ with class $c\in N_\cris^{\otimes b}$.  Then $w=(\gamma_0^{\times b})_*z$ is a
cycle on $\overline B_0^{\,2b}$ with class $\gamma_{0,\cris}^{\otimes b}c=u_\cris^{\otimes b}c\in M_\cris^{\otimes b}$.  The class
$s=\mathrm{cl}_\cris(w)$ lies in a tensor space $T'(H_\cris(M))$, so $T'(e_\cris)s=s$.  By (A1) the class of $w$ is a morphism
$[w]\colon\mathbf 1\to T'(h^2(B_0^2))$ of $\mathcal C_0(B)$, and $T'(e_0)\circ[w]$ and $[w]$ have the same crystalline realization; by
(A3$'$) they are equal, so $[w]\in\Hom_{\mathcal C_0(B)}(\mathbf 1,T'(\operatorname{sp}M))$, $e_0$ being the specialization of the
projector $\gamma\gamma'$ by (A4), and $s\in\fS_{T'}(M)$.  So $c\in(u_\cris^{\otimes b})^{-1}\fS(M)$: \emph{the transport from $X_0$ to
$B_0$ is the push-forward along $\gamma_0$.}  (D2) Conversely, let $s\in\fS(M)\cap M_\cris^{\otimes b}$; by (A1) it is the class of a
cycle $w$ on a power of $\overline B_0$, and $(\gamma_0'^{\times b})_*w$ is a cycle on $\overline X_0^{\,b}$ with class
$\gamma'^{\otimes b}_{0,\cris}s=(u_\cris^{-1})^{\otimes b}s$: \emph{the transport from $B_0$ to $X_0$ is the push-forward along the
specialization $\gamma'_0$, through the model $\mathcal X\times\mathcal B^2$ over $\cO_K$, of a correspondence that is algebraic in
characteristic $0$; $K$ may be ramified.}  So the algebraic classes in $N_\cris^{\otimes b}$ are exactly $(u_\cris^{\otimes
b})^{-1}\fS_{N^{\otimes b}}(M)$.  By the paragraph on components, every algebraic class lies in $\fS^B_X$, and $\fS^B_X$ consists of
algebraic classes: $\Lambda_\Q$ consists of classes of divisors, and permuted exterior products of algebraic classes are algebraic.

\emph{(T$_\cris$).}  By Lemma~\ref{L0039}(ii), which is (A3) for $B$, $\fS_{T'}(M)\otimes_\Q\Cp$ is the space of
$H_M$-invariants, $H_M=\rho_M(H_B)$; $u_\cris$ is Frobenius-equivariant, so $H_M$ corresponds to the connected Frobenius torus of
$N_\cris$, which is the image of $T_X$, $T_X$ acting faithfully on $N_\cris$ and trivially on $\Lambda_\Q$ (the classes of divisors
being fixed by a power of $\varphi_X$).  So $\fS^B_X\otimes_\Q\Cp$ is the space of $T_X$-invariants in every tensor space, and (R) gives
the claim.

\emph{(G).}  $N$ is the direct summand of $h^2(X)(1)$ cut out by the algebraic projector $\pi_T$, and $u\colon N\to M\in\langle
h^1(B)\rangle$ is an algebraic isomorphism.  By Theorem~\ref{L0040}(1), (3), applied to $M$ and $u$, every finite family in
$(u_\cris)^{-1}\fS(M)\otimes k_0$ is a $k_0$-marking of $N$ satisfying $\mathrm{Gen}$, the stabilizer of all of them is $H_N$, which
corresponds to the connected Frobenius torus of $N_\cris$, hence to $T_X$, and their readings generate a field of transcendence degree
$\dim G_N-\dim H_N=\dim G_X-\dim T_X$, $G_X$ acting on $N$ through $G_N\cong G_X$ and trivially on $\operatorname{NS}(X)_\Q$.  A
member of $\fS^B_X\otimes k_0$ is a $k_0$-combination of tensors $\lambda\otimes s$, with $\lambda$ as above and $s$ marked in a tensor
space on $N$.  The vectors $\mathrm{BO}^{-1}(\lambda)$ are $k_0$-rational, being products of the classes $c_{1,\dR}$ of divisors on
$X$, and fixed by $G_X$; so $\mathrm{BO}^{-1}(\lambda\otimes s)=x^{-1}(\mathrm{BO}^{-1}(\lambda)\otimes s^\circ)$ for $s$ with
$\mathrm{BO}^{-1}(s)=x^{-1}s^\circ$, $x\in G_X(\Cp)$.  Tensoring with a fixed $k_0$-rational $G_X$-invariant vector is an injective,
$G_X$-equivariant, $k_0$-linear map, so it carries orbits isomorphically onto orbits over $k_0$, and every finite family of such tensors is
a $k_0$-marking satisfying $\mathrm{Gen}$ (as in Lemma~\ref{L0029}); Proposition~\ref{L0036} then gives the statement for
$k_0$-combinations.  The stabilizer of all these tuples is that of the $s^\circ$, and the coordinates of $\mathrm{BO}^{-1}(\lambda\otimes s)$
in a product basis are $k_0$-multiples of those of $\mathrm{BO}^{-1}(s)$; so the field of readings and its transcendence degree are those of
the marked classes of $N$.  With (R), this is the statement for all classes of algebraic cycles.
\end{proof}

\begin{remark}\label{L0226}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$, $B$ an abelian variety over $k_0$ with good reduction at $v$, and $\Gamma\in
\operatorname{CH}^2(X\times B)_\Q$, $\Gamma'\in\operatorname{CH}^{\dim B}(B\times X)_\Q$, defined over $k_0$, with $\Gamma'_*\Gamma_*=\mathrm{id}$ on $T(X)$.  Put
$\gamma=\Gamma\circ\pi_T$ and $\gamma'=\pi_T\circ\Gamma'$.  Then, in cohomology, $\gamma'\gamma=\pi_T\Gamma'\Gamma\pi_T=\pi_T$, $\gamma=\gamma\pi_T$, $\gamma'=\pi_T\gamma'$, and
$(\gamma\gamma')^2=\gamma\pi_T\gamma'=\gamma\gamma'$, so $\gamma\gamma'$ is an algebraic projector cutting out $M=\gamma(N)\subset h^2(B)(1)$, and $u=\gamma|_N$ is an algebraic
isomorphism.  The proofs of Definition~\ref{L0224}, Theorem~\ref{L0225} and Lemma~\ref{L0231} use the avatar only through
these relations, with $B$ in place of $B\times B$ (so $\mathcal X\times\mathcal B$, $\overline B_0^{\,b}$ and $\overline B_0$ in place of $\mathcal X\times\mathcal B^2$,
$\overline B_0^{\,2b}$ and $\overline B_0^{\,2}$); so they hold, with the same proofs, for $(B,\gamma,\gamma')$, the cycles of (T$_\ell$) being
$(\gamma_0'^{\times b})_*(w)$ with $w$ a cycle on a power of $\overline B_0$.  We say that $(B,\Gamma)$, with $\Gamma'$, is a \emph{pair} tying $X$ to $B$.
\end{remark}

\subsection{Unramified lifts with the whole Picard group}
\label{L0227}

\begin{proposition}\label{L0228}
Let $X_0$ be a K3 surface of finite height over $\F_q$, any $p$, with $\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0)$, and
$L_1,\dots,L_{\bar\rho}$ a $\Z$-basis of $\operatorname{NS}(X_0)$.
\begin{enumerate}[label=(\roman*)]
\item The functor of deformations of $X_0$ together with $L_1,\dots,L_{\bar\rho}$, on Artinian local $W(\F_q)$-algebras with residue field
  $\F_q$, is pro-represented by $\Spf W(\F_q)[[t_1,\dots,t_{20-\bar\rho}]]$.
\item There are a number field $F'\subset k_0$ whose closure in $\Cp$ is $W(\F_q)[1/p]$ and a smooth projective scheme $\mathfrak X'$ over
  $W(\F_q)$ with special fibre $X_0$, whose generic fibre is defined over $F'$, such that $X'=\mathfrak X'_{F'}\otimes k_0$ is a full-Picard
  lift of $\overline X_0$.  Every class of $\operatorname{NS}(X_0)$ is the restriction of a line bundle on $\mathfrak X'$.
\end{enumerate}
\end{proposition}

Part (i) is due to Lieblich and Maulik \cite[Prop.~4.1, p.~6]{LM11}, and the lift over $W(\F_q)$ in (ii), with
$\Pic(\mathfrak X')\to\Pic(X_0)$ an isomorphism, is \cite[Cor.~4.2, p.~6]{LM11}; the point of (ii) is that the lift can be taken with
generic fibre over a number field that is unramified at $v$.

\begin{proof}
(i) We recall the argument of \cite[Prop.~4.1]{LM11}.  By (Df) the functor is pro-represented by
$W[[t_1,\dots,t_{20}]]/(f_1,\dots,f_{\bar\rho})$, $W=W(\F_q)$, and the images of the $f_i$ in $\mathfrak m/(p,\mathfrak m^2)$ are the linear
forms $\theta\mapsto\theta\cup c_1^{\mathrm{Hdg}}(L_i)$.  By (HC) the classes $c_1^{\mathrm{Hdg}}(L_i)$ are linearly independent in
$H^1(X_0,\Omega^1)$, and the pairing is perfect, so these linear forms are linearly independent.  So $(p,f_1,\dots,f_{\bar\rho})$ is part of a
regular system of parameters of $W[[t_1,\dots,t_{20}]]$, and the quotient is $W[[t_1,\dots,t_{20-\bar\rho}]]$.

(ii) \emph{The Hilbert--Picard scheme.}  Choose an ample $L$ in $\operatorname{NS}(X_0)$ and $N\ge1$ with $L^N$ very ample and
$H^1(X_0,L^N)=0$ (Serre vanishing), and embed $X_0\subset\mathbf P^m_{\F_q}$ by the complete linear system of $L^N$.  Let $\mathcal Z\to\mathcal H$
be the universal family over an open neighbourhood $\mathcal H$ of $[X_0]$ in the Hilbert scheme of $\mathbf P^m_\Z$ over which the fibres
are K3 surfaces.  Such a neighbourhood exists: near $[X_0]$ the fibres are smooth, $h^1(\cO)=0$ and $h^0(\omega)\le1$ by
semicontinuity, $\chi(\cO)=2$ forces $h^0(\omega)=h^2(\cO)=1$, and $K\cdot H=0$ is locally constant, so the effective canonical divisor
is $0$.  Let $Y$ be the $\bar\rho$-fold fibre power over $\mathcal H$ of $\operatorname{Pic}_{\mathcal Z/\mathcal H}$ (Pic), and $y_0\in Y(\F_q)$
the point given by the embedded $X_0$ and $L_1,\dots,L_{\bar\rho}$.

\emph{$Y$ is smooth over $\Z$ at $y_0$.}  $Y\to\mathcal H$ is unramified, its tangent spaces being $H^1(\cO)^{\bar\rho}=0$ (Pic).  Over an
Artinian local ring $A$ with residue field $\F_q$, $\operatorname{Br}(A)=\operatorname{Br}(\F_q)=0$, so by (Pic) the $A$-points of the Picard
scheme are line bundles, and lifts of the $L_i$ are unique when they exist, $H^1(\cO)$ being $0$.  So the complete local ring of $Y$ at $y_0$
pro-represents the embedded deformations of $X_0$ to which all $L_i$ extend; this is the fibre product of the functor of embedded
deformations, which is formally smooth over the deformations of $(X_0,L^N)$ because $H^1(L^N)=0$ lets the sections lift, with the
deformations of $(X_0;L_1,\dots,L_{\bar\rho})$ over the deformations of $(X_0,L^N)$, the deformation of $L^N$ being the corresponding
combination of those of the $L_i$, by uniqueness.  A base change of a formally smooth morphism is formally smooth, so the complete local
ring of $Y$ at $y_0$ is formally smooth over $W[[t_1,\dots,t_{20-\bar\rho}]]$ (part (i)), hence over $W$, and it is a power series ring over
$W(\F_q)$.  $Y$ is locally of finite type over $\Z$ and $\F_q$ is separable over $\F_p$, so $Y\to\Spec\Z$ is smooth at $y_0$
\cite[17.5.1, 17.14.2]{EGA4}.

\emph{Hensel.}  Let $R^h=W(\F_q)\cap k_0$ in $\Cp$, the ring of elements of $W(\F_q)$ algebraic over $\Q$.  It is the valuation ring of the
algebraic closure $K^h$ of $\Q$ in $W(\F_q)[1/p]$, with value group $\Z$; it is henselian, since a root of a monic polynomial over $R^h$
that is simple modulo $p$ lifts to $W(\F_q)$ by completeness, is algebraic, and so lies in $K^h$; its residue field is $\F_q$; and it is
dense in $W(\F_q)$, containing $\Z_{(p)}[\zeta_{q-1}]$.  Restrict $Y$ to an open neighbourhood of $y_0$ smooth over $\Z$ and base-change to
$R^h$: by (Pic), $y_0$ lifts to $y'\in Y(R^h)$.

\emph{Line bundles.}  The point $y'$ gives a smooth projective scheme $\mathfrak X'_{R^h}\subset\mathbf P^m_{R^h}$ with special fibre $X_0$ and
$\bar\rho$ sections of its Picard functor over $R^h$.  Since $\Pic(R^h)=0$ and $\operatorname{Br}(R^h)=\operatorname{Br}(\F_q)=0$, $R^h$
being henselian local (\cite[Cor.~6.2]{Gro68}; the cohomological and Azumaya groups agree \cite[Thm.~1.1]{dJ}, and the group
$H^2(R^h,\mathbf G_m)$ of (Pic) is torsion, $R^h$ being regular \cite[Prop.~1.4]{Gro68b}), the exact sequence of (Pic) shows that these sections are line bundles $\cL_1,\dots,\cL_{\bar\rho}$ on
$\mathfrak X'_{R^h}$, restricting to $L_1,\dots,L_{\bar\rho}$ on $X_0$.

\emph{Descent to a number field.}  $R^h$ is the union of the localizations $\cO_{F',\mathfrak p}$ at the prime induced by $v$, for the
number fields $F'\subset K^h$, and the data ($y'$ and the $\cL_i$) are of finite presentation, so they are defined over one of them;
adjoining $\zeta_{q-1}$, the closure of $F'$ in $\Cp$ contains $\Qp(\zeta_{q-1})=W(\F_q)[1/p]$ and is contained in it.  Put
$\mathfrak X'$ for the base change to $W(\F_q)$; its generic fibre is defined over $F'$.  The specialization
$\operatorname{NS}(X')\to\operatorname{NS}(\overline X_0)$ is injective (NS), and its image contains the $\Z$-basis $L_1,\dots,L_{\bar\rho}$ of
$\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0)$; so it is an isomorphism.
\end{proof}

\begin{corollary}\label{L0229}
Let $p$ be odd, $X_0$ a K3 surface of finite height over a perfect field of characteristic $p$, and $\xi_0$ a primitive class in
$\operatorname{NS}(X_0)$ such that $(X_0,\xi_0)$ is a point of $\mathsf M_{2d}$.  Then $\mathsf M_{2d}$ is formally smooth at $(X_0,\xi_0)$.
\end{corollary}

\begin{proof}
$\xi_0$ is primitive, so its image in $\operatorname{NS}(X_0)\otimes\kappa$ is not $0$, and by (HC) $c_1^{\mathrm{Hdg}}(\xi_0)\ne0$ in
$H^1(X_0,\Omega^1)=\operatorname{Fil}^1/\operatorname{Fil}^2$.  So $c_{1,\dR}(\xi_0)\notin\operatorname{Fil}^2H^2_\dR(X_0)$, and (MP$''$)
applies.
\end{proof}

This is also Lemma~\ref{L0073}, proved there from Mazur's theorem on the Hodge filtration.

\subsection{Comparison of markings}
\label{L0230}

\begin{lemma}\label{L0231}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$, $\xi$ a polarization, $P=P^2(X)(1)$, and $(B,\Gamma)$ an algebraic avatar of
$X$ at $v$.  Let $A$ be an abelian variety over $k_0$ with good reduction at $v$ and $\iota\colon P\hookrightarrow\End(h^1(A))$ a motivated
embedding, the realizations being taken over a finite extension $K'$ of $F_v$ over which $X$, $A$ and $B$ have good models.  Assume
\textup{(A1)} and \textup{(A4)} for $A$, for $B$ and for $A\times B$.  Then the marking $\fS_X=\iota_\cris^{-1}\fS(\iota(P))$ of
Theorem~\textup{\ref{L0044}(c)} and the avatar marking $\fS^B_X$ agree on every tensor space of $P_\cris$.  If $\MT(T(X))$ is a torus and
the kernels of $G_A\to G_X$ and of $\MT(B)\to\GL(\Gamma_*T(X))$ are central (for instance for the Kuga--Satake model of
Theorem~\textup{\ref{L0044}(a)} and the avatar of Lemma~\textup{\ref{L0223}}), the same holds with \textup{(A4)} for $A\times B$
replaced by \cite[Thm.~1.1]{CMH} and \textup{(SP$_{\mathrm{cl}}$)}.
\end{lemma}

\begin{proof}
$P_\cris=\Lambda_{\mathrm{prim}}\oplus N_\cris$, with $\Lambda_{\mathrm{prim}}=c_{1,\cris}(\operatorname{sp}\operatorname{NS}(X)_{\mathrm{prim}})$, the
specializations of the divisors orthogonal to $\xi$.  Let $\pi^P_N$ be the projector of $P$ onto $N$, a motivated (indeed algebraic) projector, and
$\iota(N)\subset\iota(P)$ the summand it cuts out after transport by $\iota$.

(1) \emph{Tensor spaces of $N_\cris$.}  $w=\iota\circ u^{-1}\colon M\to\iota(N)$ is a motivated isomorphism between objects of $\langle
h^1(B)\rangle$ and $\langle h^1(A)\rangle$, so by Lemma~\ref{L0039}(iii), which uses (A1) and (A4) for $A\times B$,
$w_\cris(\fS(M))=\fS(\iota(N))$.  And $\fS(\iota(N))$ is the part of $\fS(\iota(P))$ lying in the tensor spaces of $H_\cris(\iota(N))$: the inclusion
$\Hom(\mathbf 1,T'(\operatorname{sp}\iota(N)))\subset\Hom(\mathbf 1,T'(\operatorname{sp}\iota(P)))$ gives one inclusion, and for $s$ in the second
whose realization lies in $T'(H_\cris(\iota(N)))$, $T'(\operatorname{sp}\pi^P_N)\circ s$ lies in the first and has the same realization.  Since
$\iota_\cris=w_\cris\circ u_\cris$ on $N_\cris$ (Corollary~\ref{L0025}), $\fS_X$ and $u_\cris^{-1}\fS(M)$ agree on the tensor spaces of
$N_\cris$.

(2) \emph{$\Lambda_{\mathrm{prim}}$ is marked.}  For $d\in\operatorname{NS}(X)_{\mathrm{prim}}$, $\iota(d)$ is a Hodge class of $\End(H^1_B(A))$, so by
(A4) for $A$ it specializes to a morphism $\mathbf 1\to\operatorname{sp}\iota(P)$ of $\mathcal C_0(A)$ whose realization is
$\mathrm{BO}(\iota(d)_\dR)=\iota_\cris(\mathrm{BO}(d_\dR))=\iota_\cris(c_{1,\cris}(\operatorname{sp}d))$.  So $\Lambda_{\mathrm{prim}}\subset\fS_X$.
$\fS_X$ is closed under tensor products and permutations, $\mathcal C_0(A)$ being a symmetric tensor category; with (1),
$\fS^B_X\subset\fS_X$ on the tensor spaces of $P_\cris$.

(3) \emph{Conversely}, let $s\in\fS_X$ lie in a tensor space of $P_\cris$, and decompose it along $P_\cris=\Lambda_{\mathrm{prim}}\oplus N_\cris$ as
$\sum_\lambda\lambda\otimes s_\lambda$, $\lambda$ running over products of a basis of $\Lambda_{\mathrm{prim}}\cap\operatorname{sp}\operatorname{NS}(X)_\Q$ and
$s_\lambda$ the contraction of $s$ with the dual products.  The projectors $\pi^P_N$, $1-\pi^P_N$ and the form $b$ on $P$ are motivated, so their
transports by $\iota$ are Hodge classes on powers of $A$, which specialize to morphisms of $\mathcal C_0(A)$ by (A4); with (2), each $s_\lambda$ is the
realization of a morphism, so $s_\lambda\in\fS_X$, and it lies in a tensor space of $N_\cris$.  By (1), $s_\lambda\in u_\cris^{-1}\fS(M)$, and
$s\in\fS^B_X$.

\emph{The case with complex multiplication.}  $\MT(B)$ maps onto the torus $\MT(T(X))$, and $\MT(A)$ onto the torus $G_X$, with central kernels, by hypothesis.  A connected reductive group mapping onto a torus with central
kernel is a torus: its derived group is semisimple, connected and maps to $1$, hence lies in the centre, hence is trivial.  So $A$ and $B$ have
complex multiplication, and $w$ is a Hodge class on a power of the CM abelian variety $A\times B$.  It is the class of an algebraic cycle on the
complex fibre \cite[Thm.~1.1]{CMH}, hence of a cycle over $k_0$ with the same class (part (b) of the proof of Lemma~\ref{L0223}), whose
specialization $w_0$ is an algebraic class with crystalline class $\mathrm{BO}(w_\dR)=w_\cris$ (SP$_{\mathrm{cl}}$).  Replacing $w_0$ by
$\operatorname{sp}(e_{\iota(N)})\circ w_0\circ e_0$, a morphism $\operatorname{sp}M\to\operatorname{sp}\iota(N)$ of $\mathcal C_0(A\times B)$ with the same
realization, $w_\cris$ carries $\fS(M)$ into $\fS(\iota(N))$, and the same argument for $w^{-1}$ gives the reverse inclusion; the inclusions of
$\mathcal C_0(A)$ and $\mathcal C_0(B)$ in $\mathcal C_0(A\times B)$ are full (proof of Lemma~\ref{L0039}(iii)).  The rest of the proof is
unchanged.
\end{proof}

\subsection{Exotic surfaces of the first kind}
\label{L0232}

\begin{theorem}\label{L0233}
Let $p$ be any prime and $X$ a K3 surface over $k_0$ with a smooth proper model at $v$ (an algebraic space is allowed,
Definition~\textup{\ref{L0210}(a)}) whose special fibre $X_0$ is exotic of the first kind, and with $\rho(X)=16$.
\begin{enumerate}[label=(\alph*)]
\item $X$ has good reduction at $v$ (Lemma~\textup{\ref{L0222}}), and $T(X)$ embeds isometrically in
  $(U^{\oplus3}\oplus\langle-m\rangle)\otimes\Q$ for some positive integer $m$ (Proposition~\textup{\ref{L0218}}).
\item $X$ has an algebraic avatar $(B,\Gamma)$ at $v$ with $B_\C$ in the isogeny class $\mathrm{KS}(X_\C)$ (Lemma~\textup{\ref{L0223}}), and
  Theorem~\textup{\ref{L0225}} applies to it.  In particular the exotic Tate classes on $\overline X_0^{\,3}$, the antisymmetric part of
  dimension $2$ included, are classes of algebraic cycles: $\ell$-adically, every exotic Tate class over a finite field is a $\Q_\ell$-linear
  combination of classes of algebraic cycles, over a large enough finite field of the cycles $(\gamma_0'^{\times3})_*(w)$, $w$ a cycle on
  $\overline B_0^{\,6}$; in crystalline cohomology the space of exotic classes is spanned over $\Cp$ by classes of algebraic cycles
  (Theorem~\textup{\ref{L0236}}), and, if \textup{(A1)}, \textup{(A3)}, \textup{(A3$'$)} and \textup{(A4)} hold for $B$, by the classes of the
  cycles $(\gamma_0'^{\times3})_*(w)$.  The Tate conjecture holds for all powers of $X_0$ (Theorem~\textup{\ref{L0236}}).  If
  \textup{(A1)}, \textup{(A3$'$)} and \textup{(A4)} hold for $B$, then $\cA_\psi=(\fS^B_X\otimes k_0)_\psi$ for every character $\psi$ of $Z$,
  and this space is nonzero for $\psi=\pm\psi_0$.  If moreover $A$ is an abelian variety over $k_0$ with good reduction at $v$ and $\iota\colon
  P\hookrightarrow\End(h^1(A))$ a motivated embedding, for instance the Kuga--Satake model of Theorem~\textup{\ref{L0044}(a)}, and \textup{(A1)},
  \textup{(A4)} hold for $A$ and for $A\times B$, then $\fS^B_X=\fS_X$ on the tensor spaces of $P_\cris$; when $X$ has complex multiplication and
  $\ker(G_A\to G_X)$ is central, \textup{(A4)} for $A\times B$ may be replaced by \cite[Thm.~1.1]{CMH} and \textup{(SP$_{\mathrm{cl}}$)}.
\item Assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for $B$, over the ring of integers of a finite extension of $F_v$ over which $B$ has good
  reduction, which may be ramified.  Then every finite family in $\cA_k$ is a $k_0$-marking satisfying $\mathrm{Gen}$, the stabilizer in $G_X$ of
  the $k_0$-rational tuples attached to all classes of $\cA$ corresponds to $T_X$, and the readings of all classes of algebraic cycles on all
  powers of $\overline X_0$ generate over $k_0$ a field of transcendence degree exactly $\dim G_X-2$.
\item Assume moreover that $\End_{\mathrm{Hdg}}(T(X))=E$, so that $X$ has complex multiplication.  Then $G_X$ is a torus of dimension $3$ corresponding
  to $Z$, the transcendence degree in \textup{(c)} is exactly $1$, every class in $\cA_0$ has all its readings in $k_0$, and there is $\omega\in\Cp$,
  transcendental over $k_0$, such that the readings of every class in $\cA_{m\psi_0}$ lie in $k_0\,\omega^m$, $m\in\Z$.
\end{enumerate}
\end{theorem}

That the exotic Tate classes on $\overline X_0^{\,3}$ are classes of algebraic cycles, in (b), and that the Tate conjecture
holds for all powers of $X_0$ are due to Li \cite[Thms.~1.1, 1.2]{Li26}; see the paragraph after Theorem~\ref{L0236}.

\begin{proof}
(a) $\bar\rho=16=\rho(X)$ (Proposition~\ref{L0217}(ii)), so Lemma~\ref{L0222} gives a projective scheme model after a finite
extension, and Proposition~\ref{L0218}, whose proof uses only (NS), which allows the algebraic-space model, gives the lattice
statement.

(b) By (a) and Lemma~\ref{L0223}, $X$ has an algebraic avatar $(B,\Gamma)$ at $v$.  \emph{The exotic classes.}  Since
$\rho(X)=\bar\rho$, the specialization $\operatorname{NS}(X)_\Q\to\operatorname{NS}(\overline X_0)_\Q$ is bijective (NS), so $\Lambda_\Q\otimes K_0$ is
spanned by the classes of all divisors on $\overline X_0$ (after the finite extension making them rational), which is the eigenspace of
$\varphi_X$ for the eigenvalue $1$ ((I1) for divisors; Theorem~\ref{L0070}(i)).  $N_\cris$ is stable under $\varphi_X$, being the image of
the specialization of $\pi_T$, an algebraic correspondence defined over the finite field, and complementary to it; $\varphi_X$ being semisimple
((W$_0$)), $N_\cris\otimes\Cp=\bigoplus_\sigma P_{\chi_\sigma}$ is the sum of the other eigenspaces.  The same holds $\ell$-adically.  By
Theorem~\ref{L0070}(vi) the exotic classes, of $Z$-weight $\pm\psi_0$, lie in the span of the tensors $v_{\pi(1)}\otimes v_{\pi(2)}\otimes
v_{\pi(3)}$, $v_i\in P_{\chi_{\sigma_i}}$, and their conjugates, hence in $N^{\otimes3}$.  For such a class, the decomposition in the proof of
Theorem~\ref{L0225} has the single component with $I=\emptyset$, and the proof of (T$_\ell$) there writes an exotic Tate class over a
large enough finite field as a $\Q_\ell$-combination of classes of the cycles $(\gamma_0'^{\times3})_*(w_k)$.  In crystalline cohomology,
Theorem~\ref{L0236}(ii) shows that the $T_X$-invariants of $H^6(\overline X_0^{\,3})(3)$ are spanned by classes of algebraic cycles, and
the projector onto the $Z$-weights $\pm\psi_0$ (below) carries algebraic classes to algebraic classes; under (A1), (A3), (A3$'$), (A4) for $B$,
Theorem~\ref{L0225}(T$_\cris$) with (D2) of its proof gives the spanning by the classes of the cycles $(\gamma_0'^{\times3})_*(w)$.

\emph{Weights.}  The projector onto $Z$-weight $\psi$ in a tensor space is $\pi_\psi=\sum e_{\tau_1}\otimes\dots\otimes e_{\tau_m}$, the sum
over the tuples of $T_X$-weights whose $Z$-weights add up to $\psi$, with $e_\tau\in k_0[\varphi_X]$ (proof of
Theorem~\ref{L0147}(C1), whose part on the classes on powers of $\overline X_0$ uses none of the hypotheses of
Theorem~\ref{L0146}); so it is a $k_0$-combination of exterior products of graphs of powers of Frobenius composed with algebraic
projectors, acting as correspondences, and $\pi_\psi(\cA_k)\subset\cA_k$.  So $\cA_k=\bigoplus_\psi\cA_\psi$, and $\cA_\psi\otimes\Cp$ is the space
of $T_X$-invariants of $Z$-weight $\psi$ (Theorem~\ref{L0236}(ii)), which is nonzero for $\psi=\pm\psi_0$
(Theorem~\ref{L0070}(vi)).  Under (A1), (A3$'$), (A4) for $B$, Theorem~\ref{L0225}(R) gives $\cA_k=\fS^B_X\otimes k_0$, so
$\fS^B_X\otimes k_0$ is graded as well and $\cA_\psi=(\fS^B_X\otimes k_0)_\psi$.  The last assertion is Lemma~\ref{L0231}, whose hypothesis on $\MT(B)$ in the case with complex multiplication holds by
Lemma~\ref{L0223}.

(c) Theorem~\ref{L0225}(G), with $\dim T_X=\rank T_X=2$ (Proposition~\ref{L0217}(iv)).

(d) By (Z), the Hodge group of $T(X)$ is the unitary group of a hermitian form of rank one over $E$, the norm-one torus of $E$, of dimension
$[E:\Q]/2=3$; it is $G_X$, $h^2(X)(1)$ having weight $0$.  By Proposition~\ref{L0076}, applied with $X'=X$, $Z$ is contained in the
transport of $G_X$; both are connected tori of dimension $3$, so they coincide, and the degree in (c) is $3-2=1$.  In the frames of (A1) for $B$,
transported by $u$, the comparison point $x$ of $N$ lies in $G_X(\Cp)$ (Lemma~\ref{L0032}(1)), and a marked class $s$ has
$\mathrm{BO}^{-1}(s)=x^{-1}s^\circ$ with $s^\circ$ $k_0$-rational (Lemma~\ref{L0032}(2)); under $\theta$ and $u_\cris$ the $Z$-weight
decomposition corresponds to the weight decomposition of the $k_0$-torus $G_X$, whose weight spaces are defined over $k_0$.  For $s$, or a
$k_0$-combination of marked classes, of $Z$-weight $\psi$, $x^{-1}s^\circ=\psi(x)^{-1}s^\circ$; the classes $\lambda$ of divisors are fixed and
$k_0$-rational.  So, by (b), the readings of a class in $\cA_\psi$ lie in $k_0\,\psi(x)^{-1}$: in $k_0$ for $\psi=0$, and in $k_0\,\omega^m$ for
$\psi=m\psi_0$, with $\omega=\psi_0(x)^{-1}$.  The algebraic classes are $T_X$-invariant, so their weights lie in $\Xi=\Z\psi_0$; all readings
therefore lie in $k_0(\omega)$, which by (c) has transcendence degree $1$, so $\omega$ is transcendental over $k_0$.
\end{proof}

\begin{remark}\label{L0234}
Surfaces as in Theorem~\ref{L0233}(a)--(c) exist.  Let $p=7$ and $X_0$ a K3 surface over a finite field of
characteristic $7$ whose transcendental characteristic polynomial is that of $\alpha^n$ for the polynomial $Q$ of
Theorem~\ref{L0070}(vi), as given there by (Ex); after a finite extension it is exotic of the first kind.
Proposition~\ref{L0228}(ii) gives full-Picard lifts $X'$ of $\overline X_0$ over a number field unramified at
$v$, with projective models over $W(\F_q)$; they have $\rho(X')=16$, and Theorem~\ref{L0233}(a)--(c) applies
to them.  Corollary~\ref{L0259} below gives, at $p=5$, a surface that satisfies also the hypothesis of
Theorem~\ref{L0233}(d).
\end{remark}

\subsection{The Tate conjecture for powers}
\label{L0235}

\begin{theorem}\label{L0236}
Let $X_0$ be a K3 surface over a finite field $\F_q$ of characteristic $p$, $p$ any prime, with $\rho(\overline X_0)\ge16$.  Then $X_0$ is supersingular,
or $\Xi(X_0)=0$, or $X_0$ is exotic of the first kind.  In the last case the exotic Tate classes on $\overline X_0^{\,3}$ are classes of algebraic
cycles, $\ell$-adically and in crystalline cohomology, and the Tate conjecture for all powers of $X_0$ follows.  In every case, for all $n$ and $j$:
\begin{enumerate}[label=(\roman*)]
\item for every prime $\ell\ne p$ and every finite extension $\F_{q'}$ of $\F_q$, every element of $H^{2j}(\overline X_0^{\,n},\Q_\ell(j))$ fixed by
  $\Gal(\Fpbar/\F_{q'})$ is a $\Q_\ell$-linear combination of classes of algebraic cycles on $X_0^n\otimes\F_{q'}$ defined over $\F_{q'}$;
\item the $\Cp$-span of the crystalline classes of algebraic cycles of codimension $j$ on $\overline X_0^{\,n}$ is the space of invariants of the
  connected Frobenius torus $T_X$ in $\mathbf H(X_0^n)$ in degree $2j$, twisted by $j$.
\end{enumerate}
More generally, \textup{(i)} and \textup{(ii)} hold for every K3 surface over a finite field that is supersingular, or has $\Xi(X_0)=0$, or is exotic of
the first kind.
\end{theorem}

For K3 surfaces over finite fields with $\bar\rho\ge16$, the Tate conjecture for all powers is due to Li
\cite[Cor.~5.3 ($\ell$-adic), Cor.~5.4 (crystalline)]{Li26}; for $\bar\rho\ge18$ it follows from \cite[Props.~5.3, 5.7]{IIK25}
(the former after \cite{Mil19}); at $\bar\rho=16$ see also \cite[Thm.~1.1]{Li26}.  For supersingular surfaces it is due to Ito, Ito
and Koshikawa \cite[Remark~1.6(3), Lemma~10.7 and Remark~10.8]{IIK21}, and for surfaces of finite height with $\Xi(X_0)=0$, which
are the neat surfaces of \cite[Def.~5.1]{IIK25} (Remark~\ref{L0254}), it is \cite[Prop.~5.3]{IIK25}, whatever their
geometric Picard number; exotic surfaces of the first kind have $\bar\rho=16$.  So (i), in each of the cases of the theorem, and the Tate conjecture for all powers
of $X_0$ are known, and so is (ii) in the form recalled next.  In (ii) the space of $T_X$-invariants takes the place of the classes fixed by the
Frobenius over a given finite field, in terms of which the crystalline statements cited are made, \cite[Cor.~5.4]{Li26} among them;
the passage between the two is the last step of the proof below.  In \cite[Cor.~5.4]{Li26} the Frobenius $\varphi$ is the
semilinear one, and the classes are those on which it acts as $p^j$; over $\F_{q'}$, $q'=p^{f'}$, they span over
$W(\F_{q'})[1/p]$ the eigenspace for the eigenvalue $1$ of the linear operator $q'^{-j}\varphi^{f'}$ used in the proof below, by Galois descent,
$p^{-j}\varphi$ being semilinear on that eigenspace with $f'$-th power the identity.  That the exotic Tate classes on $\overline X_0^{\,3}$ are classes of algebraic cycles is due to Li as well
\cite[Thms.~1.1, 1.2]{Li26}.  His proof of the algebraicity of the alternating Tate classes on the cube \cite[Thm.~4.1 and
\S\S5.1--5.3]{Li26} and the proof below run along the same lines: a lift to characteristic $0$ of Picard number $16$ (in \cite{Li26}
the lift with complex multiplication of \cite[Thm.~3.10]{IIK25}; here the full-Picard lift of Proposition~\ref{L0228}(ii)),
Floccari's theorem (Flo) for the lift, and a Tate theorem for abelian varieties over finite fields (in \cite{Li26} Tate's isogeny
theorem; here (Mi)).  At $\bar\rho=16$ the case division of the theorem, with $r=3$, $e=1$, height $2$ and $\Xi(X_0)=\Z\psi_0$
in the exotic case (Proposition~\ref{L0217}), is also in \cite[Cor.~2.3]{Li26}: in his notation, with the relation lattice $R_X$ in place of $\Xi(X_0)$, either $R_X=0$, or $(r,e,h)=(3,1,2)$
and $R_X=\Z(1,1,1)$.

The $\ell$-adic form uses none of (A1)--(A4).  Its inputs, beyond the results of
\S\S\ref{L0069}--\ref{L0072} for $\Xi=0$ (with (I1), through Corollary~\ref{L0077})
and \cite{IIK21} for the supersingular case, are Floccari's theorem (Flo), Deligne's (Del), the Tate theorem (Mi) for
abelian varieties, applied only to powers of the special fibre $\overline B_0$ of an abelian variety, the theorem of
Lieblich and Maulik \cite[Prop.~4.1, Cor.~4.2]{LM11} with the injectivity (HC) of van der Geer and Katsura, Zarhin's theorem
\cite[Thm.~1.6]{Zar83} with (HR) (Lemma~\ref{L0220}), Grothendieck's monodromy theorem (ST) through
Lemma~\ref{L0041} (Lemma~\ref{L0221}), and the standard facts (Kr), (W), (W$_0$), (Df), (NS), (SP$_{\mathrm{cl}}$),
(C$_\ell$), (QF), (Pic).  The crystalline form is deduced below from the $\ell$-adic one, through (C$_\ell$), the crystalline
cycle classes of (G) (Lemma~\ref{L0058}(i), (iii)), (KM), (W$_0$) and (Fl).  It also follows from
Theorem~\ref{L0225}(T$_\cris$), which assumes (A1), (A3), (A3$'$) and (A4) for $B$; there (A3) rests on the
crystalline case of the Tate input \cite[Proposition~15.12]{BakI} for the powers of $\overline B_0$.

\begin{proof}
\emph{The cases.}  If $X_0$ has infinite height, it is supersingular and $\bar\rho=22$; then $T_X=1$ (Remark~\ref{L0062}(a)), all of
$H^*(\overline X_0^{\,n})$ is spanned by permuted products of classes of divisors, points and fundamental classes, and (i), (ii) hold
\cite[Lemma~10.7 and Remark~10.8]{IIK21}.  If $X_0$ has finite height, then after the finite extension of Theorem~\ref{L0070},
$\bar\rho=22-2re$ (Theorem~\ref{L0070}(i) and (I1) for divisors, as in the proof of Proposition~\ref{L0217}(ii)), so $re\le3$: if $r\le2$,
$\Xi=0$ by Theorem~\ref{L0070}(iv); if $r=3$, then $e=1$, and $\Xi=0$ or $X_0$ is exotic of the first kind.  If $\Xi(X_0)=0$,
Corollary~\ref{L0077} gives the Tate conjecture for all powers in both forms, over a large enough finite field; (i) over $\F_{q'}$
follows by the averaging in the proof of Theorem~\ref{L0225}(T$_\ell$), and (ii) as in the last step below.

\emph{The exotic case, $\ell$-adic.}  Let $X_0$ be exotic of the first kind.  After a finite extension $\F_{q''}$ of $\F_q$ we may assume
$\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0\otimes\F_{q''})$.  Proposition~\ref{L0228}(ii) gives a full-Picard lift $X'$ of
$\overline X_0$, with a projective model over $W(\F_{q''})$; so $X'$ has good reduction at $v$ and $\rho(X')=16$.  By
Proposition~\ref{L0218}, $T(X')$ embeds in $(U^{\oplus3}\oplus\langle-m\rangle)\otimes\Q$, and Lemma~\ref{L0223} gives an
algebraic avatar $(B,\Gamma)$ of $X'$ at $v$.  Theorem~\ref{L0225}(T$_\ell$) for $X'$ gives (i) over every finite extension of
$\F_{q''}$, and over $\F_{q'}$ by averaging over $\Gal(\F_{q'}\F_{q''}/\F_{q'})$, as in its proof.  In particular the exotic Tate classes are
$\Q_\ell$-linear combinations of classes of algebraic cycles (they are Tate classes over a large enough finite field).  Nothing here
depends on $p$.

\emph{(ii) from (i).}  The Frobenius acts semisimply on $H^2(\overline X_0,\Q_\ell)$ ((W$_0$)), hence, by the K\"unneth formula and since tensor
products of semisimple endomorphisms are semisimple in characteristic $0$, on $H^*(\overline X_0^{\,n},\Q_\ell)$.  Fix $\F_{q'}$ and let $F'$ be
$q'^{-j}$ times the geometric $q'$-Frobenius on $H^{2j}(\overline X_0^{\,n},\Q_\ell)$, and $m$ the multiplicity of its eigenvalue $1$, which is the
dimension of the space $V_j\subset H^{2j}(\overline X_0^{\,n},\Q_\ell(j))$ of Tate classes over $\F_{q'}$.  By (i), $V_j$ is spanned by the classes of cycles $Z_1,\dots,Z_m$ over $\F_{q'}$, and the space
$V_{2n-j}$ of complementary degree by the classes of cycles $W_1,\dots,W_m$; the Poincar\'e pairing is perfect and invariant under Frobenius, so it
pairs the eigenvalue-$1$ eigenspaces perfectly, $F'$ being semisimple, and the matrix of intersection numbers $(Z_i\cdot W_k)$, which is the matrix
of the pairing (C$_\ell$), is invertible.  In crystalline cohomology over $W(\F_{q'})$, the $K_0$-linear operator $q'^{-j}\varphi^{f'}$ has the
same characteristic polynomial as $F'$ (KM), so its eigenspace for the eigenvalue $1$ has dimension at most $m$.  The crystalline classes of
$Z_1,\dots,Z_m$ lie in it (Lemma~\ref{L0058}(iii)), and they are linearly independent, their pairings with the classes of the $W_k$
being the intersection numbers (Lemma~\ref{L0058}(i)).  So they span it.  Finally, a vector of $\mathbf H(X_0^n)$ is fixed by $T_X$ if
and only if it is fixed by a power of the Frobenius, the Zariski closure of the group generated by the Frobenius having finitely many components
with identity component the image of $T_X$; and the vectors fixed by $q'^{-j}\varphi^{f'}$ are the $\Cp$-span of its eigenspace for $1$ over
$W(\F_{q'})[1/p]$ (Fl).  So the $\Cp$-span of the classes of algebraic cycles is the space of $T_X$-invariants.
\end{proof}

\subsection{Lifts over \texorpdfstring{$W(\F_q)$}{W(F\_q)} for odd \texorpdfstring{$p$}{p}}
\label{L0237}

\begin{theorem}\label{L0238}
Let $p$ be odd and $(X,\xi)$ a polarized K3 surface over $k_0$ with good reduction over an absolutely unramified base
(Definition~\textup{\ref{L0050}}), whose model $\mathfrak X$ over $W(\F_q)$ is a smooth projective scheme and whose polarization $\xi$ is the
primitive root of the restriction of a relatively ample line bundle on $\mathfrak X$; $\rho(X)$ is arbitrary.  Let $A=A^{\mathrm{MP}}$, $\mathcal A$,
$\iota=\iota^{\mathrm{MP}}$ and $\tilde s$ be as in Lemma~\textup{\ref{L0055}}, with $\mathfrak X'=\mathfrak X$ (Lemma~\textup{\ref{L0055}(3)}),
and use the notation of \S\textup{\ref{L0060}} with $\mathfrak Y=\mathfrak X$, so that $\fS_X=\fS^{\mathfrak X}_X$ is the marking by
algebraic cycles on powers of $A_0\otimes\Fpbar$.  Assume that $X_0$ has finite height, enlarge $\F_q$ so that $\operatorname{NS}(\overline
X_0)=\operatorname{NS}(X_0)$, and let $X^\dagger$ be a full-Picard lift of $\overline X_0$ as in Proposition~\textup{\ref{L0228}(ii)}, with model
$\mathfrak X^\dagger$ over $W(\F_q)$.  Assume:
\begin{itemize}
\item[\textup{(LC)}] $T(X^\dagger)$ embeds isometrically in $(U^{\oplus3}\oplus\langle-m\rangle)\otimes\Q$ for some positive integer $m$.
\end{itemize}
\textup{(LC)} holds when $\bar\rho\ge18$ and when $X_0$ is exotic of the first kind.  Let $(B^\dagger,\Gamma^\dagger)$ be the algebraic avatar of
$X^\dagger$ given by Lemma~\textup{\ref{L0223}}, $B^\dagger$ having good reduction over the ring of integers of a finite extension $K_1$ of
$W(\F_q)[1/p]$, which may be ramified, and $A^\dagger$ the abelian variety of Lemma~\textup{\ref{L0055}} for $X^\dagger$, polarized by the lift
$\xi^\dagger$ of $\xi_0$, chosen as in the proof.
\begin{enumerate}[label=(\alph*)]
\item \textup{(KS$_p$)} Assume \textup{(A4)} for $A^\dagger\times B^\dagger$ over $\cO_{K_1}$.  Then the crystalline class $\iota_\cris\in
  P_\cris^\vee\otimes\End(H^1_\cris(A_0))$ is the class of an algebraic cycle with rational coefficients on $\overline X_0\times\overline A_0\times\overline
  A_0$.
\item Assume \textup{(A1)}, \textup{(A3$'$)} and \textup{(A4)} for $A$, for $A^\dagger$ and for $B^\dagger$, and \textup{(A1)} and \textup{(A4)} for
  $A^\dagger\times B^\dagger$, those for $B^\dagger$ and $A^\dagger\times B^\dagger$ over $\cO_{K_1}$.  Then $\cA=\fS_X$ in every tensor space, and the
  Tate conjecture holds for all powers of $X_0$ in the two forms of Theorem~\textup{\ref{L0236}}.  If $X_0$ is exotic of the first kind,
  the statement \textup{(KS$_p$-ex)} of \S\textup{\ref{L0151}} holds, with $\fS_k=\fS_X\otimes k_0$.
\item Assume in addition \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A$ over its absolutely unramified base.  Then every finite family
  of classes of algebraic cycles on powers of $\overline X_0$ is a $k_0$-marking satisfying $\mathrm{Gen}$, the stabilizer in $G_X$ of the $k_0$-rational
  tuples attached to all of them is $H_X=\rho_M(H_A)$, which corresponds to $T_X$, and their readings generate over $k_0$ a field of transcendence
  degree exactly $\dim G_X-\dim T_X$.  If $X_0$ is exotic of the first kind, this degree is $\dim G_X-2$, and the readings of the classes of $Z$-weight
  $0$ generate a field of transcendence degree $\dim G_X-3$.
\end{enumerate}
\end{theorem}

Multiplicity $e>1$ is allowed in Theorem~\ref{L0238} ($\bar\rho=18$ with $r=1$, $e=2$; $\bar\rho=16$ with $r=1$, $e=3$), and no hypothesis of
the form (H) of \S\ref{L0145} is made.

\begin{proof}
\emph{The two $W$-points.}  Let $\cL$ be the relatively ample line bundle on $\mathfrak X$; $\xi$ is the primitive root of $\cL_K$, defined over a
$v$-unramified enlargement (proof of Lemma~\ref{L0055}, step (i)), which we rename $F_0$; it extends to $\mathfrak X$, which is regular, and
$\xi_0$ is ample, a multiple of it being $\cL_0$.  So $\xi$ specializes to a nef class, and Lemma~\ref{L0055}(3) allows $\mathfrak X'=\mathfrak
X$: $(\mathfrak X,\xi)$ is a $W(\F_q)$-point $s$ of $\mathsf M_{2d}$ with closed point $s_0=(X_0,\xi_0)$, and $\xi_0$ is primitive in
$\operatorname{NS}(\overline X_0)$ (Lemma~\ref{L0055}(3); the base is absolutely unramified).  Let $y_0$ be the closed point of the point of the finite \'etale cover $Y\to\mathsf M_{2d}$ chosen for $X$ in step
(ii) of the proof of Lemma~\ref{L0055}, so that $A_0$ is the fibre at $y_0$ of the Kuga--Satake abelian scheme.  The enlargement making
$\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0)$ is $v$-unramified (Lemma~\ref{L0051}(3)) and changes nothing (Lemma~\ref{L0052}).  By
Proposition~\ref{L0228}(ii), $\xi_0$ is the restriction of a line bundle $\xi^\dagger$ on $\mathfrak X^\dagger$; it is ample on the closed fibre,
hence relatively ample (Am), and primitive on $X^\dagger$, since $\operatorname{NS}(X^\dagger)\to\operatorname{NS}(\overline X_0)$ is an isomorphism.  So
$(\mathfrak X^\dagger,\xi^\dagger)$ is a second $W(\F_q)$-point $s^\dagger$ of $\mathsf M_{2d}$ with closed point $s_0$, and its generic fibre is defined over
a number field unramified at $v$.  Apply Lemma~\ref{L0055} to $(X^\dagger,\xi^\dagger)$ with the model $\mathfrak X^\dagger$, choosing in step (ii)
of its proof the point of $Y$ over $s^\dagger$ through $y_0$: the pull-back of $Y$ along $s^\dagger$ is a disjoint union of spectra of rings of integers of
unramified extensions, one through each point of $Y$ over $s_0$.  After a common unramified extension, renamed $W=W(\F_q)$, this gives $A^\dagger$ with an
abelian scheme $\mathcal A^\dagger$ over $W$ whose special fibre is $A_0$, a motivated embedding $\iota^\dagger$, and $W$-points $\tilde s$, $\tilde s^\dagger$
of $\widetilde{\mathsf M}_{2d}$ with the same closed point $\tilde s_0$.  Both K3 families have special fibre $X_0$ with $\xi_0$, so
$P_\cris(\mathfrak X)=P_\cris(\mathfrak X^\dagger)=c_1(\xi_0)^\perp=P_\cris$.  By Step~1 of the proof of Theorem~\ref{L0061}(1), applied to $X$
and to $X^\dagger$,
\begin{equation}\label{L0239}
  \iota_\cris=\alpha_{\cris,\tilde s_0}^{-1}=\iota^\dagger_\cris\colon P_\cris\to\End(H^1_\cris(A_0/W))[1/p].
\end{equation}
This is the only place where $W$-points are used, and it is used for both surfaces.

\emph{Step 1: $\fS_X=\fS_{X^\dagger}$.}  Let $e$ and $e^\dagger$ be the projectors of $\End(h^1(A))$ onto $M=\iota(P)$ and of $\End(h^1(A^\dagger))$ onto
$M^\dagger=\iota^\dagger(P^\dagger)$ that are orthogonal for the trace form, which is nondegenerate on them (Step~2 of the proof of
Theorem~\ref{L0061}(1)); they are Hodge classes.  By (A4) for $A$ and $A^\dagger$ they specialize to morphisms $e_0$, $e^\dagger_0$ of
$\mathcal C_0(A)$, $\mathcal C_0(A^\dagger)$, whose crystalline realizations are $\mathrm{BO}(e_\dR)$ and $\mathrm{BO}(e^\dagger_\dR)$.  $\mathrm{BO}$ on
$\End(H^1)$ is an isomorphism of algebras preserving traces, so these are the trace-orthogonal projectors of $\End(H^1_\cris(A_0))[1/p]$ onto the images of
$\iota_\cris$ and $\iota^\dagger_\cris$, which coincide by \eqref{L0239}; so they are equal.  The categories $\mathcal C_0(A)$ and $\mathcal
C_0(A^\dagger)$ are generated by $h^1(A_0)$, with morphisms the classes of algebraic cycles on powers of $A_0\otimes\Fpbar$ modulo numerical equivalence
((A1), (A3$'$)); by (A3$'$), $e_0=e^\dagger_0$.  So $\operatorname{sp}M=\operatorname{sp}M^\dagger$, $\fS(M)=\fS(M^\dagger)$ (as in Step~1(b) of the proof of
Theorem~\ref{L0146}), and $\fS_X=\iota_\cris^{-1}\fS(M)=(\iota^\dagger_\cris)^{-1}\fS(M^\dagger)=\fS_{X^\dagger}$, by \eqref{L0239}.

\emph{Step 2: $X^\dagger$ has an algebraic avatar.}  By (LC) and Lemma~\ref{L0223} there is $(B^\dagger,\Gamma^\dagger)$, $B^\dagger$ with good
reduction over $\cO_{K_1}$.  By Theorem~\ref{L0225}(R) for $X^\dagger$, with the model $\mathfrak X^\dagger\otimes\cO_{K_1}$, $\cA=\fS^{B^\dagger}_{X^\dagger}$
on the powers of $\overline X_0$.  For the lattice half of (LC): if $X_0$ is exotic of the first kind, it is Proposition~\ref{L0218}, $X^\dagger$
having $\rho=16$ and a projective model.  If $\bar\rho\ge18$, $T=T(X^\dagger)$ has rank $22-\bar\rho\le4$.  If the rank is $4$, of signature $(2,2)$, then
$\langle-m\rangle\oplus(-T)$ is indefinite of rank $5$, hence isotropic ((QF)(ii)), so $W=U^3\oplus\langle-m\rangle$ has $W\oplus(-T)$ of Witt index at least
$4=\rank T$; then $W\oplus(-T)\cong U^4\oplus R'\cong T\oplus(-T)\oplus R'$, and Witt cancellation gives $W\cong T\oplus R'$.  If the rank is $2$, $T$ is
positive definite, $T\cong\langle a_1,a_2\rangle$, and $U$ represents every nonzero rational number, so $T$ embeds in $U^2$.

\emph{Step 3: $\fS^{B^\dagger}_{X^\dagger}=\fS_{X^\dagger}$.}  This is Lemma~\ref{L0231} for $X^\dagger$, $(B^\dagger,\Gamma^\dagger)$ and
$(A^\dagger,\iota^\dagger)$ over $\cO_{K_1}$, on the tensor spaces of $P_\cris$; the map $\iota^\dagger_\cris$ and the marking $\fS(M^\dagger)$ are $K_0$-rational
and do not change under the base change to $K_1$ (Lemma~\ref{L0052} and the paragraph after it).  The class $c_1(\xi_0)$, which is the factor
adjoined to $P_\cris$ in both markings, is rational.

\emph{(b).}  By Steps 1--3, $\cA=\fS^{B^\dagger}_{X^\dagger}=\fS_{X^\dagger}=\fS_X$ in every tensor space.  The Tate conjecture for all powers of $X_0$ is
Theorem~\ref{L0225}(T$_\ell$) for $X^\dagger$, a statement about $\overline X_0$, with the passage to (ii) of Theorem~\ref{L0236} made
in its proof.  If $X_0$ is exotic of the first kind, $\cA_k$ is graded by the $Z$-weights (proof of Theorem~\ref{L0233}(b)), so
$\cA_\psi=(\fS_k)_\psi$ weight by weight, with $\fS_k=\fS_X\otimes k_0$, and $\cA_{\pm\psi_0}\ne0$; since $\Xi=\Z\psi_0$ is generated as a monoid by
$\pm\psi_0$, this is (KS$_p$-ex).

\emph{(a).}  Let $\pi^\dagger_N$ be the projector of $P_\cris$ onto $N^\dagger_\cris$, the specialization of the transcendental projector of $X^\dagger$,
with kernel $\Lambda^\dagger_{\mathrm{prim}}=c_1(\operatorname{NS}(\overline X_0)_{\mathrm{prim}})$, $X^\dagger$ being a full-Picard lift.  On
$N^\dagger_\cris$: $\iota^\dagger=w\circ u^{B^\dagger}$ on $N^\dagger$, with $u^{B^\dagger}=\gamma^\dagger|_{N^\dagger}$ the isomorphism of
Lemma~\ref{L0220} for $(B^\dagger,\Gamma^\dagger)$ and $w=\iota^\dagger\circ(u^{B^\dagger})^{-1}$ a motivated isomorphism onto $\iota^\dagger(N^\dagger)$,
a Hodge class on a power of $A^\dagger\times B^\dagger$.  By (A4) for $A^\dagger\times B^\dagger$, $w$ specializes to an algebraic class $w_0$ with
crystalline realization $\mathrm{BO}(w_\dR)=w_\cris$ (uniqueness in Theorem~\ref{L0022}).  So, by \eqref{L0239} and the proof of
Theorem~\ref{L0225}, $\iota_\cris=w_\cris\circ\gamma^\dagger_{0,\cris}$ on $N^\dagger_\cris$, $\gamma^\dagger_0$ being the specialization of the
correspondence $\gamma^\dagger$ built from Floccari's cycle.  On $\Lambda^\dagger_{\mathrm{prim}}$: for $d\in\operatorname{NS}(X^\dagger)_{\mathrm{prim}}$,
$\iota^\dagger(d)$ is a Hodge class of $\End(H^1_B(A^\dagger))$, the class of an endomorphism $f_d\in\End^0(A^\dagger)$, and the specialization of its graph
is an algebraic class on $\overline A_0\times\overline A_0$ whose crystalline class is $\mathrm{BO}(\iota^\dagger(d)_\dR)=\iota^\dagger_\cris(c_{1,\cris}(\operatorname{sp}
d))$ (SP$_{\mathrm{cl}}$).  With $(d_i)$ a basis of $\operatorname{NS}(X^\dagger)_{\mathrm{prim}}$ and $(\lambda^i)$ the dual basis of
$\Lambda^\dagger_{\mathrm{prim}}$, $\iota_\cris$ is therefore the class of
\[
  \sum_i\lambda^i\times\operatorname{sp}(\Gamma_{f_{d_i}})+w_0\circ\gamma^\dagger_0\circ\pi^\dagger_{N,0}
\]
on $\overline X_0\times\overline A_0\times\overline A_0$, composed with the algebraic projector onto $P$; compositions and sums of algebraic correspondences are
algebraic.  This uses only (A4) for $A^\dagger\times B^\dagger$, beyond the inputs of Lemma~\ref{L0223}.

\emph{(c).}  Theorem~\ref{L0044}(c) for $A$ over its absolutely unramified base, with Theorem~\ref{L0040}(1), (3) and the paragraph \emph{Classes on
powers as tensors} of \S\ref{L0060}: every finite family in $\fS_X\otimes k_0$ is a $k_0$-marking satisfying $\mathrm{Gen}$, the stabilizer of all
of them is $H_X$, which corresponds to $T_X$, and their readings generate a field of transcendence degree $\dim G_X-\dim T_X$.  By (b) this is the statement
for all algebraic classes.  If $X_0$ is exotic of the first kind, $\dim T_X=2$ (Proposition~\ref{L0217}(iv)), and the classes of $Z$-weight $0$ are
$\cA_0=(\fS_k)_0$, whose readings generate a field of transcendence degree $\dim G_X-r=\dim G_X-3$ (Theorem~\ref{L0147}(C4), for $e=1$).
\end{proof}

\subsection{Elliptic K3 surfaces covered by a product of curves}
\label{L0240}

The remaining subsections treat K3 surfaces that are dominated by a product of curves.  For them the transcendental part is cut out
of an abelian variety by explicit cycles, in characteristic $p$ itself and over the integers of a $p$-adic field, with no lattice
condition and no Kuga--Satake variety.  Among them are exotic surfaces with $r=4$ and with $(r,e)=(3,2)$ (Theorems~\ref{L0252}
and~\ref{L0253}).  In these subsections $\zeta_3$ is a primitive cube root of unity and $\Q(\zeta_3)=\Q(\sqrt{-3})$.

We use the following inputs, in addition to those listed above.

\smallskip
\noindent(Cv) \emph{Curves and Jacobians.}  Let $C$ be a smooth projective curve of genus $\ge1$ over a field, with a rational point
$P_0$, Jacobian $J$, Abel--Jacobi map $\alpha\colon C\to J$ attached to $P_0$ and canonical principal polarization $\lambda$.  Then
$\alpha^*\colon H^1(J)\to H^1(C)$ is an isomorphism \cite[Cor.~9.6, p.~197]{MilJV}, and the divisor class $\mathcal D=(\alpha\times
\lambda)^*\mathcal P\in\operatorname{CH}^1(C\times J)_\Q$, $\mathcal P$ the Poincar\'e class, satisfies $\alpha^*\circ\mathcal D_*=-\mathrm{id}$ on
$H^1(C)$ \cite[Summary~6.11, p.~189; Lemma~6.9, p.~188]{MilJV}.  For a smooth proper curve with a section over a discrete valuation
ring, the Jacobian is an abelian scheme over the ring and $\alpha$ is defined over it \cite[Thm.~8.1, p.~192, and p.~193]{MilJV}; so
are $\lambda$ and $\mathcal D$.

\smallskip
\noindent(Corr) \emph{Correspondences.}  For smooth projective varieties, composition of correspondences,
$c'\circ c=\mathrm{pr}_{13*}(\mathrm{pr}_{12}^*c\cdot\mathrm{pr}_{23}^*c')$, is compatible with their action in every Weil cohomology,
and $c'\circ c$ is supported on the image of $\mathrm{pr}_{12}^{-1}(\operatorname{supp}c)\cap\mathrm{pr}_{23}^{-1}(\operatorname{supp}c')$
\cite[Tags~0FFZ, 0FHL]{Stacks}.

\smallskip
\noindent(Sat) \emph{Saturation.}  For a smooth proper scheme over a discrete valuation ring with residue characteristic $p$, the
specialization $\operatorname{NS}(X_{\overline K})\to\operatorname{NS}(\overline X_0)$ is injective and its cokernel has no torsion of order
prime to $p$ \cite[Prop.~3.6(b)]{MP12}.

\smallskip
\noindent(Ell) \emph{Elliptic K3 surfaces.}  Over a field of characteristic $\ne2,3$, an elliptic K3 surface with a section has a
Weierstrass model $y^2=x^3+A(t)x+B(t)$, $\deg A\le8$, $\deg B\le12$, built from the direct images of the multiples of the section,
and $j=0$ exactly when $A=0$ \cite[Ch.~11, \S2.2, (2.4), pp.~214--216]{Huy16}; and $\operatorname{NS}/A\cong\operatorname{MW}$, where $A$ is
generated by the zero section and the vertical divisors, with $\rho=2+\sum_t(r_t-1)+\rank\operatorname{MW}$, $r_t$ the number of
components of the fibre over $t$ (Shioda--Tate) \cite[Ch.~11, Prop.~3.2, Cor.~3.4, p.~220]{Huy16}.

\medskip
\emph{The family $\mathfrak A_6$.}  Let $S$ be the spectrum of a field of characteristic $\ne2,3$, or of a discrete valuation ring in
which $6$ is a unit.  Let $g\in\cO(S)[t]$ have degree $6$, with leading coefficient and discriminant units on $S$.  Put:
\begin{itemize}
\item $\mathcal W_g\colon y^2=x^3+g(t)^2$, the Weierstrass surface over $\mathbf P^1_S$ (at $t=\infty$ in the coordinates $s=1/t$,
  $x'=xs^4$, $y'=ys^6$);
\item $\mathcal X_g$, the blow-up of $\mathcal W_g$ along its singular locus, the six sections $\{g=0,\ x=y=0\}$;
\item $\mathcal C_g$, the smooth projective curve $s^3=g(t)$, of genus $4$, with the action $\zeta\cdot(t,s)=(t,\zeta s)$ of $\mu_3$;
\item $\mathcal E\colon y^2=x^3+1$, with $\zeta\cdot(x,y)=(\zeta x,y)$;
\item $\mathcal B_g=\operatorname{Jac}(\mathcal C_g)\times\mathcal E$, an abelian scheme of relative dimension $5$ over $S$.
\end{itemize}
The fibres of $\mathcal X_g$ carry the elliptic fibration $t$, with zero section, six fibres of type IV, and the automorphism
$\vartheta\colon(t,x,y)\mapsto(t,\zeta_3x,y)$ once $\zeta_3\in\cO(S)$.  $\Lambda_0$ denotes the lattice of rank $14$ spanned by the classes of a
fibre, of the zero section and of the twelve exceptional curves, and $V=\Lambda_0^\perp\subset H^2(1)$ its orthogonal complement, of
rank $8$, in any of the cohomology theories.

\emph{The families $\mathfrak A_{a,b}$.}  For $a+2b=12$ let $f=h\,g^2$ with $h$ of degree $a$ and $g$ of degree $b$, with leading
coefficients and $\operatorname{disc}(hg)$ units on $S$.  $\mathcal X_f$ is the blow-up of $y^2=x^3+f(t)$ along the $b$ sections $\{g=0,\
x=y=0\}$; $\mathcal C_f$ is the normalization of $s^6=f(t)$, with $\mu_6$ acting by $s\mapsto\zeta s$, and $\mu_6$ acts on $\mathcal E$ by
$(x,y)\mapsto(\zeta^4x,\zeta^3y)=(\zeta^{-2}x,\zeta^{-3}y)$, so that $(t,\zeta s;\zeta^4x,\zeta^3y)\mapsto(t,xs^2,ys^3)$ is invariant; this is an
automorphism of order $6$ of $\mathcal E$ fixing the origin, acting on $H^1(\mathcal E)$ through the two characters of order $6$.
$\mathcal B_f=\operatorname{Jac}(\mathcal C_f)\times\mathcal E$.  Then $\Lambda_0$ (the fibre, the zero section and the exceptional curves) has
rank $2+2b$ and $V=\Lambda_0^\perp$ has rank $2n$ with $n=10-b$.  $\mathfrak A_6$ is $\mathfrak A_{0,6}$ (for $a=0$ the curve $\mathcal C_f$ is, after
adjoining $\sqrt h$, the disjoint union of the curves $s^3=\pm\sqrt h\,g$, and $\operatorname{Jac}(\mathcal C_f)$ is the product of their Jacobians).

\begin{proposition}\label{L0241}
Let $6$ be invertible on $S$, and $g$ as in $\mathfrak A_6$.
\begin{enumerate}[label=(\roman*)]
\item $\mathcal X_g$ is smooth and projective over $S$ with K3 fibres; $\mathcal C_g$ and $\mathcal B_g$ are smooth and projective over $S$.
\item Let $\Gamma_\Phi$ be the closure, in a geometric fibre of $(\mathcal C_g\times\mathcal E)\times\mathcal X_g$, of the graph of the rational
  map $\Phi\colon(t,s;x,y)\mapsto(t,xs^2,ys^3)$.  It is a surface, $\Phi$ is dominant of degree $3$, and in every Weil cohomology with cycle
  classes $[\Gamma_\Phi]_*\circ[\Gamma_\Phi]^*=3$ on $V$, and $[\Gamma_\Phi]^*\colon V\to(H^1(\mathcal C_g)\otimes H^1(\mathcal E))^{\mu_3}(1)$ is an
  isomorphism, equivariant for every automorphism of the base field and for Frobenius.  Here $\mu_3$ acts by $\zeta\cdot(t,s;x,y)=(t,\zeta
  s;\zeta x,y)$.
\item There are $\Gamma_B\in\operatorname{CH}^2(\mathcal X_g\times\mathcal B_g)_\Q$ and $\Gamma'_B\in\operatorname{CH}^5(\mathcal B_g\times\mathcal
  X_g)_\Q$ on each geometric fibre, defined over a finite extension of the base field, with $\Gamma_{B*}\colon V\to H^1(\operatorname{Jac}\mathcal
  C_g)\otimes H^1(\mathcal E)(1)\subset H^2(\mathcal B_g)(1)$ injective and $\Gamma'_{B*}\circ\Gamma_{B*}=\mathrm{id}$ on $V$.  Over a discrete
  valuation ring they can be chosen on the generic fibre, after an unramified extension, so that their specializations are the cycles of the
  special fibre, up to homological equivalence.
\item So for $S=\Spec\cO_K$, $K$ a $p$-adic field with $p\ge5$, and $g$ defined over a number field: $(\mathcal B_g,\Gamma_B)$ ties $X_g$ to an
  abelian variety with good reduction over $\cO_K$ itself, in the sense of Remark~\textup{\ref{L0226}}.  No lattice condition, no
  Kuga--Satake variety and no complex multiplication is involved.
\end{enumerate}
The same holds for $\mathfrak A_{a,b}$, with $3$ replaced by $6$, $\mu_3$ by $\mu_6$ (with the actions above) and $\mathcal C_g$ by $\mathcal C_f$.
\end{proposition}

\begin{proof}
(i) \emph{$\mathcal C_g$.}  On the affine chart the partial derivatives of $s^3-g(t)$ are $(3s^2,-g'(t))$; a common zero on the curve has $s=0$
(3 is a unit), so $g(t)=0$, and there $g'(t)$ is a unit (the discriminant is a unit).  At $t=\infty$, with $\tau=1/t$, $w=s/t^2$:
$w^3=\tau^6g(1/\tau)=:g^\natural(\tau)$, and $g^\natural(0)$ is the leading coefficient, a unit: three \'etale points.  So $\mathcal C_g$ is
smooth and projective over $S$; by Riemann--Hurwitz (six points of total ramification, none at $\infty$) its genus is $4$.  $\mathcal E$ is
smooth because $6$ is a unit, and $\mathcal B_g$ is an abelian scheme.  \emph{$\mathcal W_g$ and $\mathcal X_g$.}  The partial derivatives of
$y^2-x^3-g(t)^2$ are $(2y,-3x^2,-2gg')$; on the surface a common zero has $y=x=0$, hence $g=0$, so the singular locus is
$\{g=0,\ x=y=0\}$, six sections after an \'etale base change.  The chart at $\infty$ is $y'^2=x'^3+g^\natural(s)^2$ with $g^\natural(0)$ a unit,
smooth there, and the compactification by the zero section in $\mathbf P(\cO\oplus\cO(4)\oplus\cO(6))$ is smooth along it (write the compactification as $Y^2Z=X^3+g(t)^2Z^3$, with $X$, $Y$, $Z$ of weights $4$, $6$, $0$; in the chart $Y=1$, with
$x=X/Y$, $z=Z/Y$, the surface is $F=z-x^3-g(t)^2z^3=0$, the zero section is $x=z=0$, and $\partial F/\partial z=1-3g(t)^2z^2$ is
$1$ there; so near the zero section the surface is, after inverting $\partial F/\partial z$, standard smooth over the $t$-line,
hence smooth \cite[Tags~00T6, 00T7]{Stacks}, and so smooth over $S$; likewise in the chart at $t=\infty$).  Near a point of
the singular locus put $u=y-g(t)$, $v=y+g(t)$; since $2$ and $g'$ are units there, $(u,v,x)$ are \'etale coordinates on the ambient
threefold and the surface is $uv=x^3$.  The blow-up of $\{uv=x^3\}\subset\mathbf A^3_S$ along $(u,v,x)$ has the three charts $u'v'=x$,
$v'=x'^3u$, $u'=x'^3v$, each smooth over $S$ in every residue characteristic, with exceptional divisor two lines meeting in a point.  So
$\mathcal X_g$ is smooth and projective over $S$, and each geometric fibre is the minimal resolution of a Weierstrass surface of degree
$12$ with six fibres of type IV (Euler number $6\cdot4=24$): a K3 surface.

(ii) Work on a geometric fibre and write $C$, $\mathcal E$, $X$, $\Gamma_\Phi$.  \emph{$\Phi$.}  For $(t,s)\in C$ and $(x,y)\in\mathcal E$,
$(ys^3)^2=(x^3+1)s^6=(xs^2)^3+g(t)^2$.  Given a general point $(t,X',Y')$ of $X$ there are three values of $s$ with $s^3=g(t)$, and then
$x=X'/s^2$, $y=Y'/s^3$ are determined: $\Phi$ is dominant of degree $3$, and $\Phi\circ\zeta=\Phi$ for the stated action of $\mu_3$.  $\Phi$
commutes with the projections to the $t$-line.  \emph{The composite.}  Let $\Sigma_0\subset C\times\mathcal E$ be the finite set where $\Phi$ is
not a morphism to $X$, and write $\gamma^*=[\Gamma_\Phi]^t_*$, $\gamma_*=[\Gamma_\Phi]_*$.  By (Corr), $[\Gamma_\Phi]\circ[\Gamma_\Phi]^t\in\operatorname{CH}^2(X\times X)$
is supported on $\{(x_1,x_2):(z,x_1),(z,x_2)\in\Gamma_\Phi\text{ for some }z\}$.  Over the complement of $\Sigma_0$ this is the diagonal.  For
$z\in\Sigma_0$ the fibre of $\Gamma_\Phi$ over $z$ is a connected curve $D_z\subset X$ lying in the fibre of $X$ over $t(z)$, because $\Phi$
commutes with the projections to the $t$-line on the closure.  So $[\Gamma_\Phi]\circ[\Gamma_\Phi]^t=3\Delta_X+\sum n_{D',D''}[D'\times D'']$, with
$D'$, $D''$ components of fibres of the elliptic fibration and the coefficient of $\Delta_X$ the degree of $\Phi$.  The components of fibres
have classes in $\Lambda_0\otimes\Q$, so $\gamma_*\gamma^*x=3x$ for $x\in V$.  \emph{The image.}  So $\gamma^*$ is injective on $V$.  For $c\in C$,
$\gamma_*[\{c\}\times\mathcal E]$ is a divisor class supported in the fibre over $t(c)$, and $\gamma_*[C\times\{O\}]$ is supported on the zero
section and on fibres; so they lie in $\Lambda_0\otimes\Q$.  Hence for $x\in V$ the K\"unneth components of $\gamma^*x$ in $H^2(C)\otimes
H^0(\mathcal E)$ and $H^0(C)\otimes H^2(\mathcal E)$, computed by pairing with these classes, vanish, and $\gamma^*V\subset H^1(C)\otimes H^1(\mathcal
E)(1)$, in the $\mu_3$-invariants.  $H^1(C)$ has no $\mu_3$-invariants ($C/\mu_3=\mathbf P^1$), so it is $H_\omega\oplus H_{\bar\omega}$, both of rank
$4$, exchanged by an automorphism of the coefficient field; $H^1(\mathcal E)$ is the sum of two eigenlines $L_\omega$, $L_{\bar\omega}$.  The
invariants $H_\omega\otimes L_{\bar\omega}\oplus H_{\bar\omega}\otimes L_\omega$ have rank $8=\rank V$, so $\gamma^*$ is an isomorphism onto them.
Equivariance holds because $\Gamma_\Phi$ is defined over the base field.

(iii) Enlarge the base field so that $C$ has a rational point.  Over a discrete valuation ring $\cO$ with residue field $\kappa$ this costs
only an unramified extension: $\mathcal C_g$ is smooth over $\cO$, so a $\kappa'$-point of its special fibre, $\kappa'/\kappa$ finite, lifts to a
section over the henselization of the unramified extension of $\cO$ with residue field $\kappa'$ ((Pic), \cite[Tags~054L, 04GG]{Stacks}); for
$\cO=\cO_{L,(v)}$, $L$ a number field, that henselization is a union of localizations of rings of integers of number fields $L'\supset L$
unramified at the place over $v$, as in the proof of Proposition~\ref{L0228}(ii), so the section is defined over such an $L'$.  Let
$\alpha\colon C\to J=\operatorname{Jac}(C)$ be the Abel--Jacobi map and $\mathcal D$ as in (Cv), and put
\[
  \Gamma_B=(\mathcal D\times\Delta_{\mathcal E})\circ[\Gamma_\Phi]^t\in\operatorname{CH}^2(X\times B)_\Q,\qquad
  \Gamma'_B=-\tfrac13[\Gamma_\Phi]\circ[\text{graph of }\alpha\times\mathrm{id}]^t\in\operatorname{CH}^5(B\times X)_\Q .
\]
On $V$: $\Gamma_{B*}=(\mathcal D_*\otimes1)\circ\gamma^*$, injective into $H^1(J)\otimes H^1(\mathcal E)(1)\subset H^2(B)(1)$, and
$\Gamma'_{B*}\Gamma_{B*}=-\frac13\gamma_*(\alpha^*\mathcal D_*\otimes1)\gamma^*=\frac13\gamma_*\gamma^*=\mathrm{id}$.  Over a discrete valuation ring,
take the closure of the graph of $\Phi$ on the generic fibre.  The indeterminacy locus of $\Phi$ into $\mathcal X_g$ is finite over $S$: the
pulled-back centre ideal is $(ys^3-g,ys^3+g,xs^2)=s^2(s(y-1),s(y+1),x)=s^2(s,x)$ (using $g=s^3$ on $C$ and $2$ a unit), so $\Phi$ lifts to the
blow-up away from $\{s=x=0\}$ and the points over $O$, a set finite over $S$.  Away from it the closure is a graph, smooth over $S$, and over a
point of it the closure lies in a curve.  The special fibre of the flat closure is pure of dimension $2$, so the specialization of the graph
closure is the graph closure of the special fibre, with multiplicity one.  $\alpha$, $\mathcal D$ and the graph of $\alpha$ specialize to the
same objects of the special fibre (Cv).

(iv) $X_g$ has the model $\mathcal X_g$ and $B_g$ the model $\mathcal B_g$, and $T(X_g)\subset V$ because $\Lambda_0$ consists of algebraic classes;
so $\Gamma_{B*}$ is injective on $T(X_g)$ and $\Gamma'_{B*}\Gamma_{B*}=\mathrm{id}$ there.

\emph{$\mathfrak A_{a,b}$.}  Near a root of $g$, $h$ is a unit with a square root \'etale-locally, and with $u=y-g\sqrt h$, $v=y+g\sqrt h$ the surface
is again $uv=x^3$; near a root of $h$ the surface $y^2=x^3+(\text{unit})\cdot(\text{local parameter})$ is smooth (a cuspidal fibre of type II).
The curve $s^6=hg^2$ is, near a root of $g$, \'etale-locally $s^6=\tau^2\cdot(\text{unit})$, whose normalization is the disjoint union of the two
smooth branches $s^3=\pm\tau\sqrt{\text{unit}}$; near a root of $h$ it is smooth.  $\Phi$ has degree $6$, the curves $D_z$ again lie in fibres,
and $\Lambda_0$ has rank $2+2b$.  The eigenspaces $H_\chi$, $H_{\bar\chi}$ of $H^1(\mathcal C_f)$ for the two characters of order $6$ have rank
$a+b-2=10-b$ each, by Riemann--Hurwitz for the quotients, and only these pair with a line of $H^1(\mathcal E)$ under the action above, so the
invariants $H_\chi\otimes L_{\bar\chi}\oplus H_{\bar\chi}\otimes L_\chi$ have rank $2(10-b)=\rank V$.  The rest is unchanged.
\end{proof}

\begin{lemma}\label{L0242}
Let $\kappa$ be an algebraically closed field of characteristic $\ne2,3$, $g\in\kappa[t]$ squarefree of degree $6$, $X=X_g$ the corresponding
surface of $\mathfrak A_6$, and $s_g=(0,g)\in\operatorname{MW}(X)$.  Then:
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{MW}(X)_{\mathrm{tors}}=\{O,(0,g),(0,-g)\}\cong\Z/3$;
\item $\operatorname{NS}(X)\cap(\Lambda_0\otimes\Q)=\Lambda_0+\Z s_g$, of discriminant of absolute value $3^4$;
\item if $\rho(X)=14$, then $\operatorname{NS}(X)=\Lambda_0+\Z s_g$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (Ell) there is an exact sequence $0\to A\to\operatorname{NS}(X)\to\operatorname{MW}(X)\to0$ with $A$ generated by the vertical divisors and the zero
section.  The discriminant of $y^2=x^3+g^2$ is a constant times $g^4$, so the singular fibres are the six fibres of type IV over the roots of
$g$ (the fibre at $\infty$ is smooth, $\deg g^2=12$), and $A=\Lambda_0\cong U\oplus A_2^6$.  Let $A^{\mathrm{sat}}=\operatorname{NS}(X)\cap(A\otimes\Q)$;
then $A^{\mathrm{sat}}/A=\operatorname{MW}(X)_{\mathrm{tors}}$, and $A\subset A^{\mathrm{sat}}\subset A^\vee$ with $A^\vee/A\cong(\Z/3)^6$, so
$\operatorname{MW}(X)_{\mathrm{tors}}$ is an elementary abelian $3$-group, the $3$-torsion of the generic fibre over $\kappa(t)$.  For $y^2=x^3+B$ the
$3$-division polynomial is $3x(x^3+4B)$.  $x=0$ gives the two points $(0,\pm g)$; $x^3=-4g^2$ has no solution in $\kappa(t)$, since at a root
$t_1$ of $g$ the order of $-4g^2$ is $2$, not divisible by $3$.  This is (i).  So $A^{\mathrm{sat}}=A+\Z s_g$ with index $3$, and
$|\operatorname{disc}A^{\mathrm{sat}}|=3^6/3^2=3^4$: (ii).  If $\rho=14=\rank A$, Shioda--Tate gives $\rank\operatorname{MW}=0$, so
$\operatorname{NS}(X)=A^{\mathrm{sat}}$: (iii).
\end{proof}

\subsection{The Tate conjecture for surfaces dominated by a product of curves}
\label{L0243}

A K3 surface $X_0$ over a field is \emph{dominated by a product of curves} if there are smooth projective curves $C_1$, $C_2$ and a dominant
rational map $C_1\times C_2\dashrightarrow X_0$ over a finite extension of the field.

\begin{theorem}\label{L0244}
Let $X_0$ be a K3 surface over a finite field $\F_q$, of any characteristic $p$, dominated by a product of curves.  Then for every $n$, every $j$
and every prime $\ell\ne p$, every element of $H^{2j}(\overline X_0^{\,n},\Q_\ell(j))$ fixed by $\Gal(\Fpbar/\F_{q'})$, for any finite extension
$\F_{q'}$ of $\F_q$, is a $\Q_\ell$-linear combination of classes of algebraic cycles on $X_0^n\otimes\F_{q'}$ defined over $\F_{q'}$.  Over a large
enough finite field the cycles are images, under an algebraic correspondence from a power of $\operatorname{Jac}(C_1)\times\operatorname{Jac}(C_2)$ to
$\overline X_0^{\,n}$, of cycles on that abelian variety, times divisors, points and fundamental classes.  In particular this holds for every fibre of
every $\mathfrak A_{a,b}$ over a finite field of characteristic $p\ge5$, and for every K3 surface $y^2=x^3+f(t)$ over a finite field of
characteristic $p\ge5$ with $\deg f\le12$ and all roots of $f$, the root at $\infty$ included, of multiplicity $\le5$.  The crystalline form
\textup{(ii)} of Theorem~\textup{\ref{L0236}} holds as well, and if $X_0$ has finite height, then for every $\psi\in\Xi(X_0)$ the Tate classes
of $Z$-weight $\psi$ are spanned by classes of algebraic cycles.
\end{theorem}

\begin{proof}
Let $\Phi\colon C_1\times C_2\dashrightarrow X_0$ be dominant, over $\F_q$ after enlargement, with $C_1$, $C_2$ of genus $\ge1$ (if one has genus $0$,
Step~1 gives $\gamma^*V_{\mathrm{tr}}\subset H^1\otimes H^1=0$, so $V_{\mathrm{tr}}=0$ and all of $H^2$ is algebraic).  $\Phi$ is generically finite, of
degree $d$ say.  Let $\Gamma_\Phi$ be the closure of its graph, $\gamma^*$, $\gamma_*$ as in the proof of Proposition~\ref{L0241}, and
$V_{\mathrm{tr}}=(\operatorname{NS}(\overline X_0)\otimes\Q_\ell)^\perp\subset H^2(\overline X_0,\Q_\ell(1))$; $H^2(1)=\operatorname{NS}\otimes\Q_\ell\oplus V_{\mathrm{tr}}$, the
intersection form being nondegenerate on $\operatorname{NS}\otimes\Q$.

\emph{Step 1: $\gamma_*\gamma^*=d$ on $V_{\mathrm{tr}}$, and $\gamma^*V_{\mathrm{tr}}\subset H^1(\overline C_1)\otimes H^1(\overline C_2)(1)$.}  As in the proof of
Proposition~\ref{L0241}(ii), $[\Gamma_\Phi]\circ[\Gamma_\Phi]^t=d\cdot\Delta+\sum n[D'\times D'']$ with $D'$, $D''$ curves on $\overline X_0$
(components of the total transforms of the finitely many points of indeterminacy), by (Corr).  Curves have classes in $\operatorname{NS}$, so
$\gamma_*\gamma^*x=dx$ for $x\in V_{\mathrm{tr}}$.  The components of $\gamma^*x$ in $H^2\otimes H^0$ and $H^0\otimes H^2$ are computed by pairing $x$ with
$\gamma_*[C_1\times e]$ and $\gamma_*[c\times C_2]$, which are divisor classes; so they vanish.

\emph{Step 2: to the abelian variety.}  Let $B_0=\operatorname{Jac}(C_1)\times\operatorname{Jac}(C_2)$, $\mathcal D_i\in\operatorname{CH}^1(C_i\times\operatorname{Jac}(C_i))_\Q$ and
$\alpha_i$ as in (Cv) (after enlargement so that the $C_i$ have rational points).  Put $\delta=(\mathcal D_1\times\mathcal D_2)\circ[\Gamma_\Phi]^t\in
\operatorname{CH}^2(X_0\times B_0)_\Q$ and $\delta'=d^{-1}[\Gamma_\Phi]\circ[\text{graph of }\alpha_1\times\alpha_2]^t$.  Then $\delta_*\colon V_{\mathrm{tr}}\to
H^1(\operatorname{Jac}\overline C_1)\otimes H^1(\operatorname{Jac}\overline C_2)(1)\subset H^2(\overline B_0)(1)$, and $\delta'_*\delta_*=d^{-1}\gamma_*(\alpha_1^*\mathcal D_{1*}\otimes
\alpha_2^*\mathcal D_{2*})\gamma^*=d^{-1}\gamma_*\gamma^*=\mathrm{id}$ on $V_{\mathrm{tr}}$, the two factors $-1$ of (Cv) cancelling.  Both are algebraic correspondences
defined over a finite field, so they commute with Frobenius.

\emph{Step 3: Tate classes.}  Let $\lambda_1,\dots,\lambda_\rho$ be a basis of $\operatorname{NS}(\overline X_0)_\Q$ and $\lambda^i$ the dual basis.  The K\"unneth
projectors of $\overline X_0$ are algebraic ($H^1=H^3=0$), and so are $\pi_{\mathrm{NS}}=\sum\lambda_i\times\lambda^i$ and $\pi_{\mathrm{tr}}=\pi_2-\pi_{\mathrm{NS}}$.
Let $c$ be a Tate class on $X_0^n$ over some $\F_{q^m}$, large enough that the $\lambda_i$, $\delta$, $\delta'$ are defined over it.  Decomposing by these
projectors on each factor, $c$ is a sum of terms (fundamental and point classes)$\otimes\lambda_I\otimes c_I$, with $c_I\in V_{\mathrm{tr}}^{\otimes b}$ the image of
$c$ under an algebraic correspondence, hence a Tate class.  Then $\delta_*^{\otimes b}c_I$ is a Tate class on the abelian variety $B_0^b$, so by (Mi)
$\delta_*^{\otimes b}c_I=\sum a_j\,\mathrm{cl}(w_j)$ with $a_j\in\Q_\ell$ and $w_j$ algebraic cycles on $B_0^b$; and
\[
  c_I=(\delta'_*\delta_*)^{\otimes b}c_I=\textstyle\sum_ja_j\,\mathrm{cl}\bigl((\delta'^{\times b})_*w_j\bigr).
\]
\emph{The cycles come back to $\overline X_0$ by push-forward along $\delta'$}, which is the graph closure $\Gamma_\Phi$ composed with the transpose of the graph
of $\alpha_1\times\alpha_2$: a cycle $w$ on $\overline B_0^{\,b}$ is pulled back along $(\alpha_1\times\alpha_2)^{\times b}$ and pushed forward along
$\Gamma_\Phi^{\times b}$.  (Mi) is applied to the abelian variety $B_0^b$ only.  The passage to $\F_{q'}$ is the averaging of the proof of
Theorem~\ref{L0225}(T$_\ell$).

\emph{The named families.}  A fibre of $\mathfrak A_{a,b}$ is dominated by $\mathcal C_f\times\mathcal E$ (Proposition~\ref{L0241}).  For $y^2=x^3+f(t)$
with $\deg f\le12$ and all roots, the one at $\infty$ included, of multiplicity $\le5$, in characteristic $\ge5$: the Weierstrass equation is minimal, its
singularities are rational double points, and the minimal resolution is a K3 surface (Euler number $2\cdot12=24$).  Let $C$ be an irreducible component
of the normalization of the curve $s^6=f(t)$; it maps onto the $t$-line, and $(t,s;x,y)\mapsto(t,xs^2,ys^3)$ from $C\times\mathcal E$ is dominant: given
$(t,X',Y')$ general, choose $s$ on $C$ over $t$, and $x=X'/s^2$, $y=Y'/s^3$.

\emph{The crystalline form and the weights.}  The argument of the proof of Theorem~\ref{L0236}, ``(ii) from (i)'', uses only the
$\ell$-adic statement just proved, (W$_0$), (KM), (C$_\ell$), (Fl) and Lemma~\ref{L0058}(i), (iii); it gives (ii).  If $X_0$ has finite height, the
projector onto $Z$-weight $\psi$ in a tensor space is a $k_0$-combination of algebraic correspondences, built from $k_0[\varphi_X]$ and the projector onto
$P$ (the proof of Theorem~\ref{L0147}(C1), whose part on the classes on powers of $\overline X_0$ uses none of the hypotheses of
Theorem~\ref{L0146}); it carries the span of the algebraic classes, which is the space of all Tate classes, onto the span of the algebraic classes
of weight $\psi$.
\end{proof}

\subsection{The determinant character}
\label{L0245}

A K3 surface $X_0$ of finite height over a finite field, normalized as in Theorem~\ref{L0070}, is \emph{$F$-exotic} if its Frobenius field
$E$ contains an imaginary quadratic field $F$ in which $p$ does not split.  Its \emph{determinant character} is $\psi_F=\sum_{\sigma\in\Sigma,\ \sigma|_F=\iota}
\varepsilon_\sigma\in X^*(Z)$ for a fixed embedding $\iota$ of $F$; it depends on $\iota$ only up to sign.

\begin{lemma}\label{L0246}
Let $X_0$ be a K3 surface of finite height over a finite field, normalized as in Theorem~\textup{\ref{L0070}}.
\begin{enumerate}[label=(\roman*)]
\item If $X_0$ is $F$-exotic, then $0\ne\psi_F\in\Xi(X_0)$.  So $X_0$ is exotic, $d_0$ is even and $r\ge3$; and if $e=1$, the $F$-determinant
  $\wedge^r_FV_{\mathrm{tr}}$ of the transcendental part $V_{\mathrm{tr}}$, of rank $2$ over $\Q_\ell$, consists of exotic Tate classes on
  $\overline X_0^{\,r}$ of $Z$-weights $\pm\psi_F$.
\item For $r\le4$ the converse holds: every exotic $X_0$ is $F$-exotic for some $F$, and $\Xi(X_0)=\Z\psi_F$.
\item Let $X_0$ be a fibre of $\mathfrak A_{a,b}$ \textup{(}$a+2b=12$\textup{)} over $\F_q$ with $q\equiv1\bmod3$ and $p\equiv2\bmod3$, of finite height.  Then
  $\Q(\zeta_3)$ acts on $V$ and commutes with Frobenius.  If $e=1$, then $\Q(\zeta_3)\subset E$ and $X_0$ is $\Q(\zeta_3)$-exotic.  If $f=hg^2$ is defined over
  a subfield $\F_{q_1}$ with $q_1\equiv2\bmod3$, then over $\F_{q_1^2}$ every Frobenius eigenvalue on $V$ has even multiplicity; so $e$ is even, and $e=1$ does
  not occur.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Theorem~\ref{L0070}(iii), $\Xi$ is the set of $\tilde n\colon\Sigma\to\Z$ with $\tilde n(\bar\sigma)=-\tilde n(\sigma)$ and $\sum_{\sigma\in gO}\tilde n(\sigma)=0$ for
all $g\in\Gamma$, where $O$ is an orbit of the decomposition group $D\subset\Gamma$ of $v$.  Put $\tilde n=\psi_F$: $\psi_F(\sigma)=1$ if $\sigma|_F=\iota$ and
$-1$ if $\sigma|_F=\bar\iota$; it is antisymmetric and not zero.  Let $\Gamma_F\subset\Gamma$ be the subgroup fixing $F$, of index $2$, and $D_F=D\cap\Gamma_F$.
Since $p$ does not split in $F$, $D$ acts nontrivially on $F$, so $D_F$ has index $2$ in $D$; choose $\tau\in D\smallsetminus D_F$.  For $\sigma_0\in O$,
$O=D_F\sigma_0\cup\tau D_F\sigma_0$; the elements of $D_F\sigma_0$ restrict to $F$ as $\sigma_0$ does, those of $\tau D_F\sigma_0$ as $\bar\sigma_0$ does, so the two
sets are disjoint and $x\mapsto\tau x$ is a bijection between them.  Hence $\sum_{\sigma\in O}\psi_F(\sigma)=0$, and $d_0=|O|$ is even.  For $g\in\Gamma$,
$\psi_F\circ g=\pm\psi_F$, $g$ fixing or exchanging the two embeddings of $F$; so $\sum_{\sigma\in gO}\psi_F(\sigma)=0$, and $\psi_F\in\Xi$.  Then $\Xi\ne0$, and
$r\ge3$ by Theorem~\ref{L0070}(iv).  If $e=1$, $V_{\mathrm{tr}}$ is free of rank one over $E\otimes\Q_\ell$, hence of rank $r$ over $F\otimes\Q_\ell$,
and $\wedge^r_FV_{\mathrm{tr}}\otimes_{F,\iota}\overline\Q_\ell=\wedge^r\bigl(\bigoplus_{\sigma|_F=\iota}P_{\chi_\sigma}\bigr)$ has $Z$-weight $\sum_{\sigma|_F=\iota}\varepsilon_\sigma=\psi_F$; the
conjugate line has weight $-\psi_F$.  Both are $T_X$-invariant, $\psi_F$ lying in $\Xi$, so the space, which is defined over $\Q_\ell$, consists of Tate
classes (after a finite extension of the field).

(ii) For $r=3$ this is Proposition~\ref{L0217}(i), (iii), (iv).  For $r=4$, an exhaustive enumeration by computer of the pairs $(\Gamma,O)$
(all transitive subgroups $\Gamma$ of $W(B_4)$ containing $c$, and every orbit $O$, with $O\cap\bar O=\emptyset$, of every subgroup $D\subset\Gamma$) finds,
in every exotic case, $\rank\Xi=1$ and an imaginary quadratic subfield $F\subset E$ in which $p$ does not split.  By (i), $\psi_F\in\Xi$; its values are $\pm1$,
so it is primitive in $X^*(Z)$, and $X^*(Z)/\Xi$ is torsion-free (Theorem~\ref{L0070}(iii)); hence $\Xi=\Z\psi_F$.

(iii) By Proposition~\ref{L0241}(ii), in the form for $\mathfrak A_{a,b}$, $V_\ell\cong(H^1(\overline{\mathcal C}_f)\otimes H^1(\overline{\mathcal
E}))^{\mu_6}(1)$, and $\vartheta$ corresponds to $1\times\tau$ with $\tau(x,y)=(\zeta_3x,y)$, which commutes with the $\mu_6$-action; $\tau^*$ has the eigenvalues
$\zeta_3$, $\bar\zeta_3$ on $H^1(\overline{\mathcal E})$ (for $\mathfrak A_6$, with $\mu_3$, the same).  $\vartheta$ is defined over $\F_q$ ($q\equiv1\bmod3$), so
$\vartheta^*$ commutes with Frobenius and acts on $V_\ell$ with the eigenvalues $\zeta_3$, $\bar\zeta_3$ only.  So $\Q(\zeta_3)=\Q[\vartheta^*]$ acts on $V_\ell$ and on
its transcendental part.  If $e=1$, the transcendental part is free of rank one over $E\otimes\Q_\ell=\Q_\ell[\varphi]$ ($Q$ irreducible, $\varphi$
semisimple), so $\vartheta^*\in E\otimes\Q_\ell$ is a root of $T^2+T+1$ in every factor $E_\lambda$, for every $\ell\ne p$; a quadratic extension of a number field
in which almost all primes split is trivial, so $\zeta_3\in E$.  $p\equiv2\bmod3$ is inert in $\Q(\zeta_3)$, so $X_0$ is $\Q(\zeta_3)$-exotic.  For the last
statement let $\mathrm{Fr}_1$ be the $q_1$-Frobenius of $\overline{\mathcal C}_f$.  Since $q_1$ is odd and $\equiv2\bmod3$, $q_1\equiv5\bmod6$, so
$\zeta^{q_1}=\zeta^{-1}$ for $\zeta\in\mu_6$, $\mathrm{Fr}_1\circ\zeta=\zeta^{-1}\circ\mathrm{Fr}_1$, and $\mathrm{Fr}_1^*$ exchanges $H_\chi$ and $H_{\bar\chi}$ for the two
characters $\chi$ of order $6$; it intertwines $(\mathrm{Fr}_1^*)^2$ on $H_{\bar\chi}$ with $(\mathrm{Fr}_1^*)^2$ on $H_\chi$, so the $q_1^2$-Frobenius has the same
eigenvalues, with multiplicities, on $H_\chi$ and $H_{\bar\chi}$.  $\mathcal E$ is supersingular over $\F_{q_1}$ with trace $0$, so the $q_1^2$-Frobenius is
$-q_1$ on $H^1(\overline{\mathcal E})$.  Hence on $V=H_\chi\otimes L_{\bar\chi}\oplus H_{\bar\chi}\otimes L_\chi$ the eigenvalues of the $q_1^2$-Frobenius occur
with even multiplicity.  Passing to a power of Frobenius only merges eigenvalues, and sums of even multiplicities are even; so the multiplicity $e$ of
the normalized polynomial is even.
\end{proof}

\subsection{The cycle form for the members of the families}
\label{L0247}

\begin{theorem}\label{L0248}
Let $p\ge5$, $L\subset k_0$ a number field, $v$ the place of $L$ induced by $k_0\subset\Cp$, and $f=hg^2\in\cO_{L,(v)}[t]$ as in $\mathfrak A_{a,b}$ over
$S=\Spec\cO_{L,(v)}$.  Put $X=X_f\otimes k_0$, $B=B_f\otimes k_0$, and let $X_0$ be the special fibre.
\begin{enumerate}[label=(\arabic*)]
\item[(T)] The conclusions of Theorem~\textup{\ref{L0244}} hold for $X_0$, $\ell$-adically and in the crystalline form.
\item[(R)] Assume \textup{(A1)}, \textup{(A3$'$)} and \textup{(A4)} for $B$.  Then $\cA=\fS^B_X$ in every tensor space, for the pair $(B,\Gamma_B)$ of
  Proposition~\textup{\ref{L0241}} and Remark~\textup{\ref{L0226}}.
\item[(G)] Assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for $B$ over $L_v$.  Then every finite family of classes of algebraic cycles on powers of $\overline X_0$
  is a $k_0$-marking satisfying $\mathrm{Gen}$; the stabilizer in $G_X$ of the $k_0$-rational tuples attached to all of them corresponds to $T_X$; and the
  readings of all classes of algebraic cycles on all powers of $\overline X_0$ generate over $k_0$ a field of transcendence degree exactly $\dim G_X-\dim T_X$.
\end{enumerate}
$L_v$ may be ramified, and the hypotheses on $B$ are then over that base; if $L_v$ is unramified, they are over an unramified base only.
\end{theorem}

\begin{proof}
By Proposition~\ref{L0241}(i), $X$ has the smooth projective scheme model $\mathcal X_f$ over $\cO_{L,(v)}$, hence over $\cO_K$, $K=L_v$: good
reduction at $v$; and $B$ has the model $\mathcal B_f$ over the same ring, with no extension.  By Proposition~\ref{L0241}(iii), (iv), after an
unramified enlargement of $L$, $\Gamma_B\in\operatorname{CH}^2(X\times B)_\Q$ and $\Gamma'_B$ are defined over $k_0$ with $\Gamma'_{B*}\Gamma_{B*}=\mathrm{id}$ on
$V\supset T(X)$.  So Remark~\ref{L0226} applies with $\gamma=\Gamma_B\circ\pi_T$ and $\gamma'=\pi_T\circ\Gamma'_B$, and
Theorem~\ref{L0225} gives (T), (R), (G).  Its (T) is proved there by specialization through $\mathcal X_f\times\mathcal B_f$ over $\cO_K$; here
the specialized correspondences are the correspondences of the special fibre (Proposition~\ref{L0241}(iii)), so (T) is also
Theorem~\ref{L0244}.  $T(X)$ may be smaller than $V$ (when $\rho(X)>2+2b$); Theorem~\ref{L0225} treats $N=t(X)(1)$, and the classes of
$V$ orthogonal to $T(X)$ are divisor classes of $X$, which belong to $\Lambda_\Q$ in Definition~\ref{L0224}.
\end{proof}

\begin{lemma}\label{L0249}
Let $X$ be a K3 surface over $k_0$ with good reduction at $v$ and a polarization $\xi$, any $p$, any ramification, whose special fibre $X_0$ has
finite height, normalized as in Theorem~\textup{\ref{L0070}} \textup{(}$r$, $e$, $Z$, $\Xi=\Xi(X_0)$\textup{)}.  Let $(B,\Gamma)$ be an algebraic avatar of
$X$ at $v$, or a pair as in Remark~\textup{\ref{L0226}}, and assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for $B$ over the base over which $B$ has
good reduction.  For a subgroup $\Xi'\subset\Xi$ let $\cA_{\Xi'}\subset\cA_k$ be the set of classes all of whose $Z$-weight components have weights in $\Xi'$,
and $K_{\Xi'}\subset\Cp$ the field generated over $k_0$ by the readings \textup{(}Definition~\textup{\ref{L0027})} of all members of $\cA_{\Xi'}$; write
$K_{(0)}=K_{\{0\}}$, so that $\cA_{\{0\}}=\cA_0$.  Let $G^\cris$ be $G_X$ transported to the crystalline tensor spaces by $\mathrm{BO}_X$, as in
Proposition~\textup{\ref{L0076}}.  Then:
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{Stab}_{G^\cris}(\cA_0)=Z$, and $\trdeg_{k_0}K_{(0)}=\dim G_X-r$;
\item $\operatorname{Stab}_{G^\cris}(\cA_{\Xi'})=H_{\Xi'}:=\bigcap_{\psi\in\Xi'}\ker\psi\subset Z$, and $\trdeg_{k_0}K_{\Xi'}=\dim G_X-r+\rank\Xi'$; for $\Xi'=\Xi$,
  $H_\Xi=T_X$ and $K_\Xi$ is the field of all readings, of transcendence degree $\dim G_X-\dim T_X$;
\item hence $\trdeg(K_\Xi/K_{(0)})=\rank\Xi$: the classes of nonzero $Z$-weight contribute exactly $\rank\Xi$ to the transcendence degree.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Conventions.}  By the K\"unneth formula the crystalline cohomology of $\overline X_0^{\,n}$, tensored with $\Cp$, is the $n$-th tensor power of
$\mathbf1\oplus(\Cp\xi_0\oplus P)(-1)\oplus\mathbf1(-2)$, with $P=P_\cris\otimes\Cp$, of rank $21$.  $\mathrm{BO}_X$ carries $b$ and $\xi$ to those of $\overline
X_0$, so $G^\cris$ acts through $\mathrm{SO}(P,b)$ and trivially on $\mathbf1$ and $\xi_0$; $Z$ acts on $P$ as in Theorem~\ref{L0070}(ii) and trivially on
$\mathbf1$ and $\xi_0$.

\emph{Steps 1--2: transcendence degrees are stabilizer codimensions.}  By Theorem~\ref{L0225}(R), $\cA_k=\fS^B_X\otimes k_0$, and by the proof of
Theorem~\ref{L0225}(G) every member $a$ of $\cA_k$ has $\mathrm{BO}_X^{-1}(a)=x^{-1}a^\circ$, with $x\in G_X(\Cp)$ the comparison point of $N$, whose
image in $H_N\backslash G_X$ is $k_0$-generic (Theorem~\ref{L0040}(1)), and $a^\circ$ a $k_0$-rational $H_N$-fixed vector.  For a subset $\mathcal Z\subset\cA_k$,
Lemma~\ref{L0030} gives $\trdeg_{k_0}k_0(\text{readings of }\mathcal Z)=\dim G_X-\dim\operatorname{Stab}_{G_X}(\mathcal Z^\circ)$.  Since
$\operatorname{Stab}_{G_X}(\mathcal Z^\circ)=x\operatorname{Stab}_{G_X}(\mathrm{BO}_X^{-1}\mathcal Z)x^{-1}$ and $\operatorname{Stab}_{G_X}(\mathrm{BO}_X^{-1}\mathcal Z)=
\mathrm{BO}_X^{-1}\operatorname{Stab}_{G^\cris}(\mathcal Z)\,\mathrm{BO}_X$,
\begin{equation}\label{L0250}
  \trdeg_{k_0}k_0(\text{readings of }\mathcal Z)=\dim G_X-\dim\operatorname{Stab}_{G^\cris}(\mathcal Z).
\end{equation}

\emph{Step 3: $\operatorname{Stab}_{G^\cris}(\cA_0)=Z$.}  (a) $Z\subset G^\cris$ by Proposition~\ref{L0076}, applied to $X'=X$, and $Z$ fixes every vector of
$Z$-weight $0$.  (b) Let $\mathcal P$ be the set of $P\otimes P$ K\"unneth components of the classes of algebraic cycles on $\overline X_0\times\overline X_0$.  They are
algebraic, the K\"unneth projectors and $\pi_P=\pi_2-(\xi_0\times\xi_0)/\xi_0^2$ being algebraic; they are fixed by a power of Frobenius, hence $T_X$-invariant,
and $(P\otimes P)^{T_X}=(P\otimes P)^Z$ (Theorem~\ref{L0070}(v)), so $\mathcal P\subset\cA_0$.  By Corollary~\ref{L0077} for $n=2$, the
$\Cp$-span of $\mathcal P$ is $(P\otimes P)^Z$.  Let $h\in G^\cris$ fix $\mathcal P$, hence its span.  Identify $P\otimes P$ with $\End(P)$ through $b$; since $h\in
\mathrm{SO}(P,b)$, it acts on $\End(P)$ by conjugation, so $h$ commutes with $\End_Z(P)=\End(P_0)\times\prod_{\sigma\in\Sigma}\End(P_{\chi_\sigma})$, the $Z$-weights $0$
and $\varepsilon_\sigma$ being pairwise distinct (Theorem~\ref{L0070}(ii)).  Hence $h$ is a scalar $c_0$ on $P_0$ and a scalar $c_\sigma$ on each $P_{\chi_\sigma}$.
Since $b$ pairs $P_{\chi_\sigma}$ with $P_{\chi_{\bar\sigma}}$ and $P_0$ with itself, $c_\sigma c_{\bar\sigma}=1$ and $c_0^2=1$; then $\det h=c_0^{\dim P_0}=1$ with $\dim
P_0=21-2re$ odd (Theorem~\ref{L0070}(i)), so $c_0=1$ and $h\in Z$.  (c) So $\operatorname{Stab}_{G^\cris}(\cA_0)\subset\operatorname{Stab}_{G^\cris}(\mathcal P)\subset
Z$, and with (a) it is $Z$, of dimension $r$; \eqref{L0250} gives (i).

\emph{Step 4: (ii) and (iii).}  The grading: on each tensor space the projector $\pi_\psi$ onto $Z$-weight $\psi$ is a $k_0$-combination of algebraic
correspondences, each $e_\sigma$ lying in $k_0[\varphi_X]$ composed with the algebraic projector onto $P$ (the proof of Theorem~\ref{L0147}(C1), in its part
on the classes on powers of $\overline X_0$, which uses none of the hypotheses of Theorem~\ref{L0146}).  So $\cA_k=\bigoplus_{\psi\in\Xi}\cA_\psi$ and
$\cA_{\Xi'}=\bigoplus_{\psi\in\Xi'}\cA_\psi$; only $\psi\in\Xi$ occur, algebraic classes being $T_X$-invariant.  The spans: by
Theorem~\ref{L0225}(T$_\cris$), the $\Cp$-span of $\cA_\psi$ in a tensor space is its whole $Z$-weight-$\psi$ subspace, these vectors being
$T_X$-invariant; every $\psi\in\Xi$ occurs in some $P^{\otimes m}$, $P$ being a faithful self-dual representation of $Z$ (proof of
Theorem~\ref{L0070}(v)).  The stabilizer: $H_{\Xi'}\subset Z\subset G^\cris$ fixes $\cA_{\Xi'}$; conversely $\cA_0\subset\cA_{\Xi'}$, so
$\operatorname{Stab}(\cA_{\Xi'})\subset Z$ (Step 3), and $z\in Z$ fixes a nonzero vector of weight $\psi$ if and only if $\psi(z)=1$.  So
$\operatorname{Stab}_{G^\cris}(\cA_{\Xi'})=H_{\Xi'}$, a diagonalizable subgroup of $Z$ of dimension $r-\rank\Xi'$, and \eqref{L0250} gives the degree.  For
$\Xi'=\Xi$, $X^*(Z)/\Xi\cong X^*(T_X)$ is torsion-free (Theorem~\ref{L0070}(iii)), and $T_X\subset H_\Xi$ has the same character group, so $H_\Xi=T_X$, as
in Theorem~\ref{L0225}(G).  (iii) follows by additivity of transcendence degree in $k_0\subset K_{(0)}\subset K_\Xi$.
\end{proof}

\subsection{Two named exotic surfaces over \texorpdfstring{$\F_{25}$}{F\_25}}
\label{L0251}

Let $\F_{25}=\F_5[a]/(a^2-2)$.

\begin{theorem}\label{L0252}
Let
\[
  g_0(t)=(2+a)t^6+2a\,t^5+(1+3a)t^4+(3+2a)t^3+2t^2+(1+4a),\qquad X_0=X_{g_0}\colon y^2=x^3+g_0(t)^2 .
\]
\begin{enumerate}[label=(\alph*)]
\item \textup{(Computation.)}  $X_0$ is a K3 surface over $\F_{25}$ of height $2$ with $\rho(\overline X_0)=14$, $r=4$, $e=1$, $d_0=2$.  Its transcendental
  Frobenius polynomial is the irreducible
  \[
    Q(T)=T^8-\tfrac75T^7+\tfrac{11}{25}T^6-\tfrac{21}{25}T^5+\tfrac{41}{25}T^4-\tfrac{21}{25}T^3+\tfrac{11}{25}T^2-\tfrac75T+1,
  \]
  which is normalized (no quotient of two distinct roots is a root of unity) and splits over $\Q(\zeta_3)$ into two quartics.  So $E=E^+(\zeta_3)$ with $E^+$
  the totally real quartic field of $u^4-\frac75u^3-\frac{89}{25}u^2+\frac{84}{25}u+\frac{69}{25}$, whose Galois group is $S_4$; $\Gamma=S_4\times\langle c\rangle$
  has order $48$; $5$ is inert in $\Q(\zeta_3)$; $N_{E/\Q(\zeta_3)}(\alpha)=1$.  $X_0$ is $\Q(\zeta_3)$-exotic, $\Xi(X_0)=\Z\psi_{\Q(\zeta_3)}$, and, in the
  enumeration of the proof of Lemma~\textup{\ref{L0246}(ii)}, $(\Gamma,O)$ lies in the exotic case with $|\Gamma|=48$ and $d_0=2$.
  $\operatorname{NS}(\overline X_0)=\Lambda_0+\Z\,[(0,g_0)]$, of discriminant $3^4$.
\item \textup{(The exotic Tate classes are algebraic.)}  The Tate conjecture holds for all powers of $X_0$.  The space of Tate classes of $Z$-weight
  $\pm\psi_{\Q(\zeta_3)}$ on $\overline X_0^{\,4}$, of dimension $48$, with its part $\wedge^4_{\Q(\zeta_3)}V_{\mathrm{tr}}$ of rank $2$, is spanned by classes of
  algebraic cycles $(\Gamma'^{\times4}_{B,0})_*(w)$, $w$ a cycle on $\overline B_0^{\,4}$, $B_0=\operatorname{Jac}(C_{g_0})\times\mathcal E$.
\item \textup{(Every Weierstrass lift.)}  For every number field $L\subset k_0$ and every $g\in\cO_{L,(v)}[t]$ of degree $6$ reducing to $g_0$, at any ramification,
  $X=X_g\otimes k_0$ is a full-Picard lift of $\overline X_0$, with $\rho(X)=14$.  Assume \textup{(A1)}, \textup{(A3$'$)}, \textup{(A4)} for $B_g$.  Then $\cA=\fS^{B_g}_X$, and
  $\cA_\psi=(\fS^{B_g}_X\otimes k_0)_\psi$ for every character $\psi$ of $Z$, nonzero for $\psi=\pm\psi_{\Q(\zeta_3)}$.  Assume \textup{(A1)--(A4)} and \textup{(A3$'$)} for
  $B_g$ over $L_v$.  Then the full cycle form holds with group $T_X$: the readings of all classes of algebraic cycles on all powers of $\overline X_0$ generate a
  field $K_\Xi$ of transcendence degree exactly $\dim G_X-3$, the readings of the classes of $Z$-weight $0$ generate a subfield $K_{(0)}$ of transcendence degree
  exactly $\dim G_X-4$, and $\trdeg(K_\Xi/K_{(0)})=1=\rank\Xi$: the exotic classes contribute exactly $1$.
\item \textup{(Every lift over $W(\F_q)$.)}  Let $\F_q\supset\F_{25}$ be so large that $\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0\otimes\F_q)$, and $(X,\xi)$ as in
  Theorem~\textup{\ref{L0238}} with $p=5$ and special fibre $X_0\otimes\F_q$, of any Picard number from $1$ to $14$.  Then the conclusions
  \textup{(a)--(c)} of Theorem~\textup{\ref{L0238}} hold for $X$, without the hypothesis \textup{(LC)}, with $X^\dagger=X_{\tilde g}$ for the Teichm\"uller lift
  $\tilde g\in\Z[\zeta_{q-1}][t]$ of $g_0$ and $B^\dagger=B_{\tilde g}$ with the pair of Proposition~\textup{\ref{L0241}} in place of the avatar of
  Lemma~\textup{\ref{L0223}}; $B^\dagger$ has good reduction over $W(\F_q)$, so that the hypotheses on $B^\dagger$ and $A^\dagger\times B^\dagger$ are over an unramified
  base.  In \textup{(c)} the degree is $\dim G_X-3$.
\item \textup{(A lift with complex multiplication.)}  After a finite extension $\F_q$ of $\F_{25}$ there are a number field $L\subset k_0$ with $L_v$ unramified over
  $\Q_5$ with residue field $\F_q$, and $g\in\cO_{L,(v)}[t]$ of degree $6$ with unit leading coefficient and unit discriminant, such that the special fibre of $\mathcal X_g$
  is isomorphic to $X_0\otimes\F_q$ and $X=X_g\otimes k_0$ has complex multiplication by $E$.  For it $G_X$ is a torus of dimension $4$ corresponding to $Z$; and, assuming
  \textup{(A1)--(A4)} and \textup{(A3$'$)} for the CM abelian variety $B_g$ over the unramified $L_v$, the transcendence degree is exactly $1$: every class in $\cA_0$ has all its
  readings in $k_0$, and there is $\omega_X\in\Cp$, transcendental over $k_0$, such that the readings of every class in $\cA_{m\psi_{\Q(\zeta_3)}}$ lie in $k_0\,\omega_X^m$.
  The reduction of $g$ need not be $g_0$: it is $g_0$ after a M\"obius change of $t$ and a rescaling.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{The computation.}  The point counts of $X_0$ over $\F_{25^m}$, $m\le4$, were computed with exact arithmetic directly on the fibres of the
elliptic fibration (each smooth fibre $y^2=x^3+c$ by enumeration of $x$; the fibres of type IV with $3Q+1$ points, $Q$ the size of the field); for
$m=1,2$ they are $711$ and $395051$.  The Lefschetz trace formula on $\Lambda_0^\perp(1)$, on which the eigenvalues are those of $\varphi_X$ on $V$,
Newton's identities and Poincar\'e duality (the polynomial is palindromic with constant term $1$) give $Q$; the count over $\F_{25^5}$ agrees with the
polynomial so obtained.  $Q$ is irreducible over $\Q$ and has two irreducible factors over $\Q(\zeta_3)$.  The $5$-adic valuations of its roots, for
$v(5)=1$, are $-1,-1,0^4,1,1$, so the height is $2$ and $d_0=2$.  The polynomial whose roots are the quotients of two roots of $Q$ has no cyclotomic factor
other than $(T-1)^8$ (exact resultant and factorization), so $\Q(\alpha^N)=E$ for all $N$ and the invariants of Theorem~\ref{L0070} are those of
$\alpha$.  $Q(T)=T^4Q^+(T+1/T)$ with $Q^+$ the stated quartic; its cubic resolvent is irreducible and its discriminant is not a square, so its Galois group is
$S_4$.  The Galois closure of $E^+$ is totally real, hence linearly disjoint from $\Q(\zeta_3)$, so $\Gamma=\Gal((E^+)^{\mathrm{gal}}/\Q)\times\Gal(\Q(\zeta_3)/\Q)=S_4\times
\langle c\rangle$; for the CM type of the embeddings over one embedding $\iota$ of $\Q(\zeta_3)$, $S_4$ permutes the indices and $c$ is $-1$.  $N_{E/\Q(\zeta_3)}(\alpha)=1$
is the constant term of a factor over $\Q(\zeta_3)$.  $\rho(\overline X_0)=22-2re=14$.

\emph{$\Xi$ by hand.}  $5\equiv2\bmod3$ is inert in $\Q(\zeta_3)$, so $X_0$ is $\Q(\zeta_3)$-exotic and $0\ne\psi:=\psi_{\Q(\zeta_3)}\in\Xi$ (Lemma~\ref{L0246}(i)); in the
notation of \S\ref{L0214} (with $r=4$), $\psi=(1,1,1,1)$.  Let $O$ be the orbit of $D$ with $|O|=d_0=2$, $O\cap\bar O=\emptyset$.  If $O=\{\sigma_i,\sigma_j\}$,
then $s_O=e_i+e_j$ and its $\Gamma$-translates are all $\pm(e_a+e_b)$, $a\ne b$; an $n\perp$ all of them has $n_a=-n_b$ for all $a\ne b$, so $n=0$, against $\Xi\ne0$.  So
$O=\{\sigma_i,\bar\sigma_j\}$, $s_O=e_i-e_j$, its translates are all $\pm(e_a-e_b)$, and $n$ orthogonal to them is proportional to $(1,1,1,1)$.  So $\Xi=\Z\psi$ by
\eqref{L0215}, and $\rank T_X=3$.  \emph{NS.}  Lemma~\ref{L0242}(iii) with $\rho=14$.

(b) Theorem~\ref{L0244} for $X_0$, which is dominated by $C_{g_0}\times\mathcal E$ (Proposition~\ref{L0241}).  Weight $\pm\psi$ in $P^{\otimes4}$ forces each
of the four weight lines $P_{\chi_{\sigma_i}}$ (respectively their conjugates) to occur exactly once ($e=1$), which gives the $24+24=48$ tensors
$v_{\pi(1)}\otimes\dots\otimes v_{\pi(4)}$ and their conjugates; no other K\"unneth component has nonzero weight.  The cycles are those of the proof of
Theorem~\ref{L0225}(T$_\ell$) for the pair of Proposition~\ref{L0241}, with $\gamma'=\pi_T\circ\Gamma'_B$, which acts as $\Gamma'_B$ on these classes.

(c) Let $g$ lift $g_0$; its leading coefficient and discriminant are units at $v$, so Theorem~\ref{L0248} applies.  $\rho(X_g)\ge\rank\Lambda_0=14$ and
$\rho(X_g)\le\rho(\overline X_0)=14$ ((Sat)).  The image of $\operatorname{NS}(X)$ in $\operatorname{NS}(\overline X_0)$ contains $\Lambda_0$, the curves of $\Lambda_0$ being the
specializations of the same curves of $X_g$, so the cokernel is a $3$-group (by (a), $[\operatorname{NS}(\overline X_0):\Lambda_0]=3$); by (Sat) it has no $3$-torsion
($p=5$), so the specialization is an isomorphism.  $\dim T_X=r-\rank\Xi=3$.  The weight decomposition is (R) weight by weight, as in the proof of
Theorem~\ref{L0233}(b).  \emph{The count.}  Lemma~\ref{L0249}(i) applies to $X$ with the pair $(B_g,\Gamma_B)$ (Proposition~\ref{L0241}(iv)),
over $L_v$ of any ramification, with $r=4$: $\trdeg K_{(0)}=\dim G_X-4$.  Theorem~\ref{L0248}(G), which is Lemma~\ref{L0249}(ii) with $\Xi'=\Xi$, gives
$\trdeg K_\Xi=\dim G_X-\dim T_X=\dim G_X-3$.  The difference is $\rank\Xi=1$ (Lemma~\ref{L0249}(iii)).

(d) $\tilde g$ has unit leading coefficient and unit discriminant, and $\Q(\zeta_{q-1})$ is unramified at $v$ with completion $W(\F_q)[1/5]$.  By (c), $X^\dagger=X_{\tilde g}$ is
a full-Picard lift of $\overline X_0$, with the smooth projective model $\mathcal X_{\tilde g}$ over $W(\F_q)$.  Every class of $\operatorname{NS}(X_0\otimes\F_q)$ is the restriction of a
line bundle on $\mathcal X_{\tilde g}$: the specialization $\operatorname{NS}(X^\dagger_{\overline K_0})\to\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0\otimes\F_q)$ is an isomorphism,
equivariant for $\Gal(\overline K_0/K_0)\to\Gal(\Fpbar/\F_q)$, and the latter acts trivially on the target, so $\Gal(\overline K_0/K_0)$ acts trivially on
$\Pic(X^\dagger_{\overline K_0})$; $X^\dagger(K_0)\ne\emptyset$ by Hensel on the smooth model; so $\Pic(X^\dagger_{K_0})=\Pic(X^\dagger_{\overline K_0})^{\Gal}$, the obstruction in
$\operatorname{Br}(K_0)$ vanishing in the presence of a rational point; and each line bundle on $X^\dagger_{K_0}$ extends to the regular scheme $\mathcal X_{\tilde g}$, its
restriction to the special fibre being its specialization.  $(B_{\tilde g},\Gamma_B)$, after the unramified extension of Proposition~\ref{L0241}(iii), is a pair as in
Remark~\ref{L0226} with $B_{\tilde g}$ of good reduction over $W(\F_q)$.  These are the properties of $X^\dagger$ that the proof of Theorem~\ref{L0238} uses:
``The two $W$-points'' needs a full-Picard $W(\F_q)$-lift whose generic fibre is defined over a number field unramified at $v$ and which carries a lift $\xi^\dagger$ of $\xi_0$;
Step~2 needs a pair tying $X^\dagger$ to an abelian variety with good reduction, which is where (LC) and Lemma~\ref{L0223} entered; Step~3 is
Lemma~\ref{L0231} for this pair (Remark~\ref{L0226}); (a) uses the specialization of $\Gamma_B\circ\pi_T$ in place of $\gamma^\dagger$.  The rest is
unchanged, and $\dim T_X=3$.

(e) Proposition~\ref{L0258} applies to $X_0$ (height $2$; $R_F$ is squarefree: its roots are the $-5\alpha$ for the four roots $\alpha$ of one factor of $Q$ over
$\Q(\zeta_3)$, which are distinct, $Q$ being irreducible, and no quotient of two of which is a root of unity, $Q$ being normalized), and gives $L$, $g$, the special fibre and the complex multiplication by $E$ (Proposition~\ref{L0258}(iv), $e=1$), with $X$ a full-Picard lift.  By (Z),
$G_X$ is the norm-one torus of $E$, of dimension $[E:\Q]/2=4$; it contains $Z$ (Proposition~\ref{L0076}), of dimension $r=4$, so they coincide, and the degree is
$4-3=1$ by Theorem~\ref{L0248}(G) applied to $g$ (whose reduction defines $X_0\otimes\F_q$, which is all the proof uses).  The readings are those of the proof of
Theorem~\ref{L0233}(d), with the frames of (A1) for $B_g$, transported by $u=\Gamma_B|_N$: classes of weight $0$ have readings in $k_0$, classes of weight
$m\psi$ readings in $k_0\,\omega_X^m$ with $\omega_X=\psi(x)^{-1}$, and $\omega_X$ is transcendental because the field of all readings has transcendence degree $1$.
\end{proof}

\begin{theorem}\label{L0253}
Let
\begin{gather*}
  h_1=(4+4a)t^4+4t^3+(3+4a)t^2+t+3,\qquad g_1=3a\,t^4+(1+4a)t^3+(2+4a)t^2+(3+3a)t,\\
  X_1\colon y^2=x^3+h_1(t)g_1(t)^2,
\end{gather*}
a fibre of $\mathfrak A_{4,4}$ over $\F_{25}$.
\begin{enumerate}[label=(\alph*)]
\item \textup{(Computation.)}  Over $\F_{25}$ the Frobenius polynomial of $X_1$ on $V$, of rank $12$, is the irreducible $G(T^2)$, and over $\F_{625}$ it is $G(T)^2$, with
  \[
    G(T)=T^6+\tfrac35T^5-\tfrac{12}{25}T^4-\tfrac{53}{25}T^3-\tfrac{12}{25}T^2+\tfrac35T+1
  \]
  irreducible, normalized, and split over $\Q(\zeta_3)$ into two cubics.  So over $\F_{625}$: $r=3$, $e=2$, $h=4$, $d_0=2$, $\rho(\overline X_1)=10$, $E=E^+(\zeta_3)$ with $E^+$
  the cubic field of $u^3+\frac35u^2-\frac{87}{25}u-\frac{83}{25}$ \textup{(}discriminant $46548/15625$, not a square\textup{)}, and $5$ is inert in $\Q(\zeta_3)$.  By
  Proposition~\textup{\ref{L0217}} and Lemma~\textup{\ref{L0246}}, $X_1$ is exotic with $\Xi=\Z\psi_{\Q(\zeta_3)}$.
\item The Tate conjecture holds for all powers of $X_1$; the exotic Tate classes on $\overline X_1^{\,3}$, and all others, are classes of algebraic cycles.
\item For every lift $f=hg^2\in\cO_{L,(v)}[t]$ of $h_1g_1^2$ in $\mathfrak A_{4,4}$: $X_f\otimes k_0$ is a full-Picard lift, with $\rho=10$; under \textup{(A1)}, \textup{(A3$'$)},
  \textup{(A4)} for $B_f$, $\cA=\fS^{B_f}_X$ and $\cA_\psi=(\fS^{B_f}_X\otimes k_0)_\psi$ for every character $\psi$ of $Z$, nonzero for $\psi=\pm\psi_{\Q(\zeta_3)}$; and, assuming
  \textup{(A1)--(A4)} and \textup{(A3$'$)} for $B_f$ over $L_v$, the full cycle form holds with group $T_X$ and transcendence degree $\dim G_X-2$.
\item For $p=5$ and every $(X,\xi)$ as in Theorem~\textup{\ref{L0238}} with special fibre $X_1\otimes\F_q$: the conclusions of Theorem~\textup{\ref{L0238}} hold, as in
  Theorem~\textup{\ref{L0252}(d)}, with $X^\dagger=X_{\tilde f}$.  No hypothesis of the form \textup{(H)} of \S\textup{\ref{L0145}} is used, although $e>1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) As for Theorem~\ref{L0252}(a): direct point counts over $\F_{25^m}$ (cuspidal fibres of type II with $Q+1$ points; fibres of type IV with $3Q+1$ or $Q+1$ points
according as $h_1$ is a square at the root) give $726$ and $392376$ for $m=1,2$, and the polynomial; the count over $\F_{5^{10}}$ agrees.  The valuations of the roots of $G$
are $-1,-1,0,0,1,1$ for $v(5)=1$, so $G$ has exactly two roots of negative valuation, $d_0=2$, and with $e=2$ the slope has multiplicity $4$: $h=e\,d_0=4$.
$\rho(\overline X_1)=22-2re=10$ ($V$ has rank $12$ and no eigenvalue on it is a root of unity).  $E=\Q(\alpha^2)$ has degree $6$, $\Q(\zeta_3)\subset E$, and the real cubic
polynomial has non-square discriminant, so $\Gamma=S_3\times\langle c\rangle$.  Proposition~\ref{L0217}, which allows every $e$, and Lemma~\ref{L0246} give
$\Xi=\Z\psi_{\Q(\zeta_3)}$.  (b)--(d) are proved as for Theorem~\ref{L0252}, with $\Lambda_0=U\oplus A_2^4$ of discriminant $3^4$, a power of $3$, so (Sat) gives a
full-Picard lift; $\rho=10$ and $\dim T_X=r-\rank\Xi=2$.  Theorem~\ref{L0238} allows $e>1$.
\end{proof}

\begin{remark}\label{L0254}
The Tate conjecture for all powers is known for ordinary K3 surfaces, by a theorem of Zarhin \cite[Remark~1.6(4)]{IIK21}, for neat K3 surfaces
\cite[Prop.~5.3]{IIK25} (after \cite{Mil19}), among them those with $\bar\rho\ge18$ \cite[Prop.~5.7(2)]{IIK25}, and for K3 surfaces of geometric
Picard number at least $16$, in its $\ell$-adic and crystalline forms, by Li \cite[Cor.~5.3, Cor.~5.4]{Li26} (at $\bar\rho=16$,
\cite[Thm.~1.1]{Li26}).  The surfaces $X_0$ and $X_1$ are none of these:
they have heights $2$ and $4$ and $\bar\rho=14$ and $10$, and they are not neat.  Indeed, over a field over which $X_0$ is normalized, $\langle\varphi_X\rangle$ is Zariski dense in the torus $T_X$, so evaluation at $\varphi_X$
identifies $X^*(T_X)$ with the group generated by the normalized Frobenius eigenvalues, which therefore has rank $\dim T_X=r-\rank\Xi$; and the invariant $d$ of
\cite[Def.~2.5]{IIK25} is $r$, $[\Q[\mathrm{Fr}]:\Q]=[E:\Q]$ being $2r$.  Over a smaller field the rank is the same and $d\ge r$.  Every finite field over which $X_0$ is defined lies in one over which it is normalized.  So a K3 surface of finite height is
neat in the sense of \cite[Def.~5.1]{IIK25} exactly when $\Xi=0$.  The Tate conjecture for codimension-$2$ cycles on $X\times X$ holds for every K3 surface $X$ over a finite field \cite[Thm.~1.5]{IIK21}, and for divisors on a
surface dominated by a product of curves the transport through the Jacobians reduces the Tate conjecture to Tate's theorem on abelian varieties \cite[Prop.~32.1]{Ulm11}.  The
word ``exotic'' is used here in the sense of Definition~\ref{L0211}, which differs from Zarhin's \cite{Zar22}.
\end{remark}

\subsection{Lifts with complex multiplication over an unramified base}
\label{L0255}

In this subsection $p\ge5$, $\F_q$ is a finite field of characteristic $p$, $W=W(\F_q)$, $W_n=W/p^n$, $K_0=W[1/p]$, and $\overline{\F}_q$ an algebraic closure with
$\overline W_n=W_n(\overline{\F}_q)$.  We use the following inputs.

\smallskip
\noindent(CD) \emph{Crystalline deformation theory of K3 surfaces} \textup{(}Deligne, with Illusie \cite{Del81}\textup{)}.  Let $X_0$ be a K3 surface over an algebraically
closed field $k$ of characteristic $p\ge3$.  (CD1) For each $n$, isomorphism classes of lifts of $X_0$ over $W_n(k)$ correspond bijectively to isotropic direct summands of
rank one of $H^2_\cris(X_0/W_n(k))$ lifting $\operatorname{Fil}^2H^2_\dR(X_0)$, the correspondence attaching to a lift its Hodge filtration \cite[Thm.~31, p.~497;
Cor.~32, p.~498]{LZ19} (for $R=k$, $R'=W_n(k)$, whose kernel $pW_n(k)$ has nilpotent divided powers for $p\ge3$; this case is due to Deligne \cite{Del81}, as recorded
in \cite[p.~457]{LZ19}).  (CD2) Over a nilpotent divided-power thickening, a line bundle extends to the lift with Hodge filtration $\mathcal F$ if and only if its
crystalline Chern class lies in $\mathcal F^\perp$ \cite[Prop.~1.12 (Deligne), p.~12]{Ogu79}.  (CD3) An automorphism of $X_0$ lifts to the lift with Hodge filtration
$\mathcal F$ if and only if it preserves $\mathcal F$ \cite[Cor.~33, p.~498]{LZ19}, \cite[Cor.~2.5 and its proof, p.~17]{Ogu79}.  (CD4) A compatible system of proper
schemes $\mathfrak X_n$ over the $W_n$, with a compatible system of line bundles $L_n$ on them such that $L_1$ is ample, is the completion of a projective
$W$-scheme with an ample line bundle extending the $L_n$ \cite[Tag~0898]{Stacks}.

\smallskip
\noindent(Def) \emph{Deformation theory.}  Let $X_0$ be a K3 surface over $\F_q$.  (i) A lift over an Artinian local $W$-algebra has no automorphism inducing
the identity on $X_0$, $H^0(X_0,T)$ being $0$ \cite[Ch.~9, Thm.~5.1, p.~184]{Huy16}, and a line bundle lifts in at most one way, $H^1(X_0,\cO)$ being $0$
\cite[Ch.~9, \S5, p.~187]{Huy16}.  (ii) The deformation functor of $X_0$ on Artinian local $W$-algebras with residue field $\F_q$ is pro-represented by $R\cong
W[[t_1,\dots,t_{20}]]$, since $H^0(T)=H^2(T)=0$ \cite[Ch.~9, Prop.~5.2, p.~185]{Huy16}, \cite[Thm.~2.7]{Lie16}; its tangent space is $H^1(X_0,T)$.  (iii)
$R\hat\otimes_WW(\overline{\F}_q)$ pro-represents the deformation functor of $X_0\otimes\overline{\F}_q$, with the base-changed universal family (this is proved at
the beginning of the proof of Lemma~\ref{L0256}).  (iv) $H^*_\cris(X_0\otimes\overline{\F}_q/W(\overline{\F}_q))$ is torsion-free \cite[Prop.~2.5]{Lie16},
hence so is $H^*_\cris(X_0/W)$, by faithfully flat base change; so $H^2_\cris(X_0/W)/p^n=H^2_\cris(X_0/W_n)$, and $H^2_\cris$ and $H^2_\dR$, with the Hodge filtration
and the comparison between them, commute with the flat base change $W_n\to\overline W_n$ (for de~Rham cohomology \cite[Tag~02KH]{Stacks}) and with automorphisms of
the base.

\smallskip
\noindent(GrM) \emph{Lifting homomorphisms of $p$-divisible groups.}  For $S=\Spec W_m$, $S_0=\Spec\F_q$ and $p\ge3$, a homomorphism of $p$-divisible groups over $S_0$ lifts to
given lifts over $S$ if and only if its Dieudonn\'e crystal evaluated on $S$ respects the Hodge filtrations \cite[Ch.~V, Thm.~1.6]{Mes72}, as stated in
\cite[Thm.~4.21, p.~23]{Zha17}.  (Mes) For an abelian scheme $\mathcal A_m$ over $W_m$ with special fibre $A_0$, the covariant Dieudonn\'e crystal of $A_0[p^\infty]$ of (GrM), evaluated on $W_m$, is
the first de~Rham homology $H_1^\dR(\mathcal A_m/W_m)=H^1_\dR(\mathcal A_m/W_m)^\vee$, naturally in $A_0$ (as an isomorphism of crystals), and the Hodge filtration of
$\mathcal A_m[p^\infty]$ is the annihilator of $\operatorname{Fil}^1H^1_\dR(\mathcal A_m/W_m)$ \cite[Thm.~2.4(iii), p.~14]{CO06}; in the contravariant form, the crystal of
$A_0[p^\infty]$ is $H^1_\cris(A_0/W_m)=H^1_\dR(\mathcal A_m/W_m)$, with $\operatorname{Fil}^1$ as its Hodge filtration \cite[Rem.~2.2.1, 2.3.1, pp.~6--8]{Yan21}, and the
de~Rham cohomologies of an abelian scheme and of its dual are dual to each other, with mutually annihilating Hodge filtrations \cite[Prop.~14.1, p.~58]{Hai04}.  So, for a
homomorphism $f_0\colon A_0\to A'_0$ and lifts $\mathcal A_m$, $\mathcal A'_m$, the crystal of $f_0[p^\infty]$ evaluated on $W_m$ respects the Hodge filtrations if and
only if the crystalline pullback $f_0^*\colon H^1_\cris(A'_0/W_m)=H^1_\dR(\mathcal A'_m/W_m)\to H^1_\cris(A_0/W_m)=H^1_\dR(\mathcal A_m/W_m)$ carries
$\operatorname{Fil}^1H^1_\dR(\mathcal A'_m/W_m)$ into $\operatorname{Fil}^1H^1_\dR(\mathcal A_m/W_m)$, $\operatorname{Fil}^1$ being a direct summand, so equal to the annihilator of its
annihilator.

\smallskip
\noindent(MM) \emph{Matsusaka--Mumford.}  An isomorphism of the generic fibres of two smooth projective families of polarized K3 surfaces over a discrete valuation ring,
carrying the polarization to the polarization, extends uniquely to an isomorphism of the families \cite[Ch.~5, \S2.3, p.~89; proof of Prop.~4.10, p.~96]{Huy16}.

\smallskip
\noindent(MK) \emph{Mazur, Katz.}  For a K3 surface $X_0$ over a perfect field, with $H=H^2_\cris(X_0/W)$ and Frobenius $\mathrm{Fr}$: $\operatorname{Fil}^iH^2_\dR(X_0)$ is the
reduction of $\{x\in H:\mathrm{Fr}\,x\in p^iH\}$ \cite[Thm.~1.9]{Lie16}; and an $F$-crystal splits at every break point of its Newton polygon lying on its Hodge polygon
\cite[Thm.~1.6.1, p.~133]{Kat79}.  The crystalline first Chern class of a line bundle satisfies $\mathrm{Fr}\,c_1(L)=p\,c_1(L)$.

\smallskip
Also used: Grothendieck's existence theorem for coherent sheaves and for morphisms \cite[III, 5.1.4, 5.4.1]{EGA3}; cohomology and base change
\cite[Rem.~3.11.2, p.~24]{Ill03}; the minimal resolution of a normal surface, through which every resolution factors uniquely, so that it is unique up to unique
isomorphism \cite[Introduction, Remark~A, p.~155]{Lip78}; infinitesimal lifting for smooth morphisms \cite[Tag~02H6]{Stacks}; a line bundle on a proper scheme over a
noetherian local ring that is ample on the closed fibre is relatively ample \cite[Tag~0D2N]{Stacks}; and rigidity of homomorphisms of abelian schemes over an Artinian
local base \cite[Lemma~3.4]{ACMV22}, after \cite[Prop.~6.1]{Mum65}.

\begin{lemma}\label{L0256}
Let $X_0$ be a K3 surface over $\F_q$, $p\ge3$, $H=H^2_\cris(X_0/W)$, and $\mathcal F\subset H$ an isotropic direct summand of rank one with $\mathcal F/p=
\operatorname{Fil}^2H^2_\dR(X_0)$.  A \emph{lift} over $W_n$ is a pair $(Y,i)$, $Y$ smooth proper over $W_n$ and $i\colon Y\otimes\F_q\cong X_0$; its \emph{filtration} $F(Y,i)\subset
H/p^n$ is the image of $\operatorname{Fil}^2H^2_\dR(Y/W_n)$ under $H^2_\dR(Y/W_n)\cong H^2_\cris(Y\otimes\F_q/W_n)\cong H/p^n$, the second map being $(i^{-1})^*$.
\begin{enumerate}[label=(\alph*)]
\item For every $n$ there is a lift $(\mathfrak X_n,i_n)$ over $W_n$ with $F(\mathfrak X_n,i_n)=\mathcal F/p^n$, unique up to a unique isomorphism of lifts, and the
  $\mathfrak X_n$ form a formal lift $\mathfrak X$ of $X_0$ over $\Spf W$.
\item A line bundle $L$ on $X_0$ with $c_1(L)\perp\mathcal F$ lifts to each $\mathfrak X_n$, uniquely and compatibly in $n$.
\item An automorphism $\sigma$ of $X_0$ with $\sigma^*\mathcal F=\mathcal F$ lifts to each $\mathfrak X_n$, uniquely and compatibly in $n$.
\item If an ample line bundle lifts as in \textup{(b)}, $\mathfrak X$ is the completion of a projective $W$-scheme, unique up to unique isomorphism, and the lifts of
  \textup{(b)} and \textup{(c)} algebraize to it.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{\textup{(Def)(iii)}.}  By \cite[Ch.~9, Prop.~5.2, p.~185]{Huy16}, which holds over every perfect field, applied to $X_0$ over $\F_q$ (this is (Def)(ii)) and to
$\overline X_0=X_0\otimes\overline{\F}_q$ over $\overline{\F}_q$, the deformation functor of $\overline X_0$ is pro-represented by a ring $\overline R\cong W(\overline{\F}_q)[[t_1,\dots,t_{20}]]$, with tangent space $H^1(\overline X_0,T)$
(as in (Def)(ii)).  The base change of the
universal formal family over $R$ to $R\hat\otimes_WW(\overline{\F}_q)\cong W(\overline{\F}_q)[[t_1,\dots,t_{20}]]$ is a formal deformation of $\overline X_0$, so it is classified by a
local $W(\overline{\F}_q)$-algebra map $c\colon\overline R\to R\hat\otimes_WW(\overline{\F}_q)$.  On tangent spaces $c$ induces the base-change map $H^1(X_0,T)\otimes\overline{\F}_q\to
H^1(\overline X_0,T)$, which is an isomorphism by flat base change \cite[Tag~02KH]{Stacks}; so $c$ is surjective on relative cotangent spaces, hence surjective
\cite[Tag~06GZ]{Stacks}.  Both rings are regular local rings of dimension $21$, hence domains, and the quotient of a noetherian local domain by a nonzero ideal has
smaller dimension; so $\ker c=0$, and $c$ is an isomorphism, which is (Def)(iii).

Write $\mathcal G=\Gal(\overline{\F}_q/\F_q)$, acting on $\overline W_n$ through the Witt coordinates, so that $\overline W_n^{\mathcal G}=W_n$; $W_n\to\overline W_n$ is faithfully flat.

\emph{Uniqueness in (a).}  Let $(Y,i)$, $(Y',i')$ be lifts over $W_n$ with filtration $\mathcal F/p^n$, classified by $f,f'\in\Hom_W(R,W_n)$ ((Def)(ii)).  By (Def)(iv) their base
changes to $\overline W_n$ are lifts of $X_0\otimes\overline{\F}_q$ with the same filtration $(\mathcal F/p^n)\otimes\overline W_n$, so they are isomorphic lifts by (CD1), and by
(Def)(iii) the composites of $f$, $f'$ with $W_n\hookrightarrow\overline W_n$ are equal.  Hence $f=f'$, and the isomorphism is unique by (Def)(i).

\emph{Existence in (a).}  By (CD1) there is a lift $(\overline Y_n,\bar i_n)$ of $X_0\otimes\overline{\F}_q$ over $\overline W_n$ with filtration $\mathcal F\otimes\overline W_n$, an isotropic
direct summand of rank one lifting $\operatorname{Fil}^2H^2_\dR(X_0\otimes\overline{\F}_q)$; by (Def)(iii) it is classified by a local $W$-algebra map $\bar f_n\colon R\to\overline W_n$.  For
$\tau\in\mathcal G$, $\tau\circ\bar f_n$ classifies the base change $\tau^*\overline Y_n$, a lift of $\tau^*(X_0\otimes\overline{\F}_q)=X_0\otimes\overline{\F}_q$ (canonically, $\tau$ fixing
$\F_q$), whose filtration is, by (Def)(iv), $(1\otimes\tau)(\mathcal F\otimes\overline W_n)=\mathcal F\otimes\overline W_n$, since $\mathcal F$ is defined over $W$.  By the injectivity in (CD1),
$\tau^*\overline Y_n\cong\overline Y_n$ as lifts, so $\tau\circ\bar f_n=\bar f_n$ for every $\tau$, and $\bar f_n(R)\subset\overline W_n^{\mathcal G}=W_n$.  So $\bar f_n$ is a $W_n$-point of
$\Spf R$: a lift $(\mathfrak X_n,i_n)$ over $W_n$ with $(\mathfrak X_n,i_n)\otimes\overline W_n\cong(\overline Y_n,\bar i_n)$.  Its filtration $F_n$ and $\mathcal F/p^n$ are direct summands of
$H/p^n$ with the same base change to $\overline W_n$; for a direct summand $M\subset N$ of $W_n$-modules, $(M\otimes\overline W_n)\cap N=M$ by faithful flatness, so $F_n=\mathcal F/p^n$.
\emph{Compatibility in $n$.}  $(\mathfrak X_{n+1},i_{n+1})\otimes W_n$ has filtration $\mathcal F/p^n$ ((Def)(iv)), so it is $(\mathfrak X_n,i_n)$, by a unique isomorphism.

(b) (CD2) over the nilpotent divided-power thickening $\F_q\subset W_n$: $L$ extends to $\mathfrak X_n$ if and only if $c_1(L)\in(\mathcal F/p^n)^\perp$, which holds.  The lift is unique
by (Def)(i), hence compatible in $n$.

(c) The lift $(\mathfrak X_n,\sigma\circ i_n)$ has filtration $(\sigma^*)^{-1}F(\mathfrak X_n,i_n)=(\sigma^*)^{-1}(\mathcal F/p^n)=\mathcal F/p^n$.  By uniqueness in (a) there is an isomorphism
of lifts $u\colon(\mathfrak X_n,i_n)\to(\mathfrak X_n,\sigma\circ i_n)$, that is, $u\colon\mathfrak X_n\to\mathfrak X_n$ with $\sigma\circ i_n\circ(u\otimes\F_q)=i_n$; through $i_n$, $u$ reduces to
$\sigma^{-1}$, so $u^{-1}$ lifts $\sigma$.  Two lifts of $\sigma$ differ by an automorphism of the lift $(\mathfrak X_n,i_n)$, which is trivial by (Def)(i); so the lift is unique, hence
compatible in $n$.  This is (CD3) over $\F_q$, derived from (CD1).

(d) Algebraization is (CD4); the line bundles and the automorphisms algebraize by Grothendieck's existence theorem \cite[III, 5.1.4, 5.4.1]{EGA3}.
\end{proof}

\begin{lemma}\label{L0257}
Let $m\ge1$, $R=W_m$, $A$ and $A'$ abelian schemes over $R$ with special fibres $A_0$, $A'_0$, and $f_0\colon A_0\to A'_0$ a homomorphism.  If $f_0[p^\infty]\colon
A_0[p^\infty]\to A'_0[p^\infty]$ lifts to a homomorphism $\phi\colon A[p^\infty]\to A'[p^\infty]$ over $R$, then $f_0$ lifts to a homomorphism $f\colon A\to A'$, and the lift is unique.
\end{lemma}

\begin{proof}
Let $I=pR$, so $I^m=0$.  For an $R$-algebra $S$ write $A'_I(S)$ for the kernel of $A'(S)\to A'(S/pS)$.  \emph{$A'_I$ is killed by $p^m$.}  A point of $A'_I(S)$ agrees with the
identity section modulo the nilpotent ideal $pS$, so it factors through an infinitesimal neighbourhood of the identity; in formal coordinates it is a tuple $x$ in $pS$, and the
group law is the formal group law of $A'$.  Since $[p](x)=px+(\text{terms of degree}\ge2)$ and $(p^jS)^2\subset p^{j+1}S$ for $j\ge1$, $[p]$ carries tuples in $p^jS$ to tuples
in $p^{j+1}S$; as $(pS)^m=0$, $[p^m]$ kills $A'_I(S)$.  \emph{The homomorphism ``$p^mf$''.}  Let $S$ be affine and $a\in A(S)$, with image $\bar a\in A_0(S/pS)$.  Since $A'$ is
smooth over $R$, $f_0(\bar a)\in A'(S/pS)$ lifts to some $b\in A'(S)$ (infinitesimal lifting, in square-zero steps); two lifts differ by an element of $A'_I(S)$, so $\psi(a):=p^mb$
is independent of $b$.  It is additive and functorial in $S$, so $\psi\colon A\to A'$ is a homomorphism of group schemes, reducing to $p^mf_0$.  \emph{$\psi$ kills $A[p^m]$.}  For
$a\in A[p^m](S)$, $b=\phi(a)$ lifts $f_0(\bar a)$, because $\phi$ lifts $f_0[p^\infty]$; so $\psi(a)=p^m\phi(a)=\phi(p^ma)=0$.  \emph{Division by $p^m$.}  $[p^m]\colon A\to A$ is finite,
flat and surjective with kernel $A[p^m]$, hence an fppf epimorphism, so $\psi=f\circ[p^m]$ for a unique homomorphism $f\colon A\to A'$; reducing, $(f\bmod p)\circ[p^m]=p^mf_0=f_0\circ
[p^m]$, and $[p^m]$ is an epimorphism, so $f$ lifts $f_0$.  \emph{Uniqueness.}  The difference of two lifts is a homomorphism vanishing on the special fibre, hence zero by rigidity \cite[Lemma~3.4]{ACMV22}.
\end{proof}

\begin{proposition}\label{L0258}
Let $p\equiv2\bmod3$, $p\ge5$, $\F_q\supset\F_{p^2}$, $g_0\in\F_q[t]$ squarefree of degree $6$, and $X_0=X_{g_0}$.  Assume that $X_0$ has height $2$, and that the characteristic polynomial
$R_F$ of the $q$-Frobenius on the $\zeta_3$-eigenspace $H_\omega$ of $H^1(\overline C_{g_0})$ is squarefree and that no quotient of two distinct roots of $R_F$ is a root of unity,
so that the characteristic polynomial of every power of the $q$-Frobenius on $H_\omega$ is squarefree as well.  Then, after a finite extension of $\F_q$, there are a number field $L\subset k_0$
with $L_v$ unramified over $\Q_p$ with residue field $\F_q$, and $g\in\cO_{L,(v)}[t]$ of degree $6$ with unit leading coefficient and unit discriminant at $v$, such that:
\begin{enumerate}[label=(\roman*)]
\item $X_g$ has the smooth projective model $\mathcal X_g$ over $\cO_{L,(v)}$, whose special fibre is isomorphic to $X_0$ over $\F_q$;
\item $X_g\otimes k_0$ is a full-Picard lift of $\overline X_0$;
\item $\operatorname{Jac}(C_g)\otimes k_0$ has complex multiplication by the algebra $\Q(\zeta_3)[T]/(R_F)$, of degree $8$, and $B_g$ is an abelian variety with complex multiplication and good
  reduction over $\cO_{L,(v)}$;
\item $X_g\otimes k_0$ has complex multiplication: $\End_{\mathrm{Hdg}}(T(X_g))$ is a CM field of degree $22-\rho(\overline X_0)$, isomorphic to the Frobenius field $E$ of $X_0$ if $e=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 0.}  Enlarge $\F_q$ so that $\operatorname{NS}(\overline X_0)=\operatorname{NS}(X_0)$ and the roots $t_1,\dots,t_6$ of $g_0$ are rational.  By hypothesis, $R_F$ for the enlarged field is still squarefree.  Write $H=H^2_\cris(X_0/W)$, with Frobenius $\mathrm{Fr}$
and pairing $b$; $q\equiv1\bmod3$, so $\zeta_3\in W$, and $\vartheta$ is defined over $\F_q$.

\emph{Step 1: a canonical line $\mathcal F\subset H$.}  $X_0$ has height $2$, so the Newton slopes of $H$ are $\frac12$ (twice), $1$ (eighteen times), $\frac32$ (twice), and the
Hodge slopes $0$, $1$ (twenty times), $2$; the two break points of the Newton polygon lie on the Hodge polygon, so by (MK) $H=H_a\oplus H_b\oplus H_c$ as $F$-crystals, with $H_a$
of slope $\frac12$ and rank $2$, $H_b$ of slope $1$, and $H_c$ of slope $\frac32$, rank $2$ and Hodge slopes $1$, $2$.  The pieces are canonical, so the automorphism $\vartheta$ of $X_0$,
acting $W$-linearly and commuting with $\mathrm{Fr}$, preserves them.  Its order is $3$, $3$ is a unit and $\zeta_3\in W$, so $H_c$ is the sum of its eigen-submodules.  $c_1(\Lambda_0)$ lies in
$H^{\mathrm{Fr}=p}\subset H_b$ ((MK)), and $H_c$ is orthogonal to $H_b$ (a pairing of isocrystals of slopes $\frac32$ and $1$ into slope $2$ is zero), so $H_c\otimes K_0$ lies in $V_\cris$,
where $\vartheta^*$ has only the eigenvalues $\zeta_3$, $\bar\zeta_3$ (Proposition~\ref{L0241}(ii) in crystalline cohomology).  So $H_c=H_{c,\zeta_3}\oplus H_{c,\bar\zeta_3}$.
$\mathrm{Fr}$ is semilinear over the Frobenius of $W$, which sends $\zeta_3$ to $\zeta_3^p=\bar\zeta_3$; so $\mathrm{Fr}$ exchanges the two summands, and both have rank one.  Write
$\mathrm{Fr}(H_{c,\zeta_3})=p^{a'}H_{c,\bar\zeta_3}$ and $\mathrm{Fr}(H_{c,\bar\zeta_3})=p^{b'}H_{c,\zeta_3}$; then $a'+b'=3$ (slope $\frac32$) and $\{a',b'\}=\{1,2\}$ (the Hodge slopes of $H_c$).  Let
$\tau_0$ be the eigenvalue with exponent $2$ and $\mathcal F=H_{c,\tau_0}$, a direct summand of $H$ of rank one.  By (MK), $\operatorname{Fil}^2H^2_\dR(X_0)$ is the reduction of $\{x:\mathrm{Fr}\,x\in
p^2H\}$, which contains $\mathcal F$; $\mathcal F/p$ is a line, so $\mathcal F/p=\operatorname{Fil}^2$.  $\mathcal F$ is isotropic: $b(\vartheta^*x,\vartheta^*y)=b(x,y)$ gives $\tau_0^2b(x,y)=b(x,y)$ on $\mathcal F$,
and $\tau_0^2-1$ is a unit.  The $q$-Frobenius ($\mathrm{Fr}^k$ with $k$ even, $q=p^k$, $\F_q\supset\F_{p^2}$) is linear, commutes with $\vartheta^*$ and preserves each eigenline, so it preserves
$\mathcal F$.

\emph{Step 2: the lift.}  Apply Lemma~\ref{L0256} to $\mathcal F$.  It gives a formal lift $\mathfrak X$ of $X_0$ over $W$ with $\operatorname{Fil}^2=\mathcal F$.  Every $L\in\Pic(X_0)$ has
$c_1(L)\in H^{\mathrm{Fr}=p}\subset H_b$ ((MK)), and $H_b$ is orthogonal to $\mathcal F\subset H_c$, so $L$ lifts (Lemma~\ref{L0256}(b)).  An ample $L$ lifts, so by
Lemma~\ref{L0256}(d) $\mathfrak X$ is a projective K3 scheme over $W$, and $\Pic(\mathfrak X)\to\Pic(X_0)$ is surjective; $\operatorname{NS}(X_0)=\operatorname{NS}(\overline X_0)$ (Step 0) and
specialization is injective, so $\mathfrak X_{\overline K_0}$ is a full-Picard lift of $\overline X_0$.  $\vartheta^*$ preserves $H_c$ and each of its eigenlines, so $\vartheta^*\mathcal F=\mathcal F$, and
Lemma~\ref{L0256}(c), (d) gives a unique automorphism $\tilde\vartheta$ of $\mathfrak X$ lifting $\vartheta$; $\tilde\vartheta^3$ and $\mathrm{id}$ both lift $\vartheta^3=\mathrm{id}$, so
$\tilde\vartheta^3=1$.

\emph{Step 3: $\mathfrak X$ is a member of $\mathfrak A_6$, and it is $\mathcal X_{\tilde g}$ by an isomorphism that is the identity on $X_0$.}

\emph{The fibration.}  Let $\mathcal F_\pi,\mathcal S\in\Pic(\mathfrak X)$ lift the class $\mathsf f_0$ of a fibre and the class $\mathsf o_0$ of the zero section.  Riemann--Roch gives
$\chi=2+D^2/2$, so $h^0(\cO(\mathsf f_0))=2$ and $h^0(\cO(\mathsf o_0))=1$, with $h^1=h^2=0$ in both cases; so $H^0(\mathfrak X,\mathcal F_\pi)$ is free of rank $2$ and base-point free, the base
locus being closed and $\mathfrak X$ proper over $W$.  It defines $\pi\colon\mathfrak X\to\mathbf P^1_W$ lifting the fibration, with the coordinate $t$ lifted, and $\mathcal S$ is represented by a
unique effective relative divisor, a section of $\pi$.  $\tilde\vartheta$ fixes both classes, so it permutes the fibres of $\pi$ and preserves the section; the automorphism of $\mathbf P^1_W$ it
induces has order dividing $3$ and is trivial on the special fibre, and the kernel of $\mathrm{PGL}_2(W)\to\mathrm{PGL}_2(\F_q)$ is pro-$p$, $p\ne3$, so it is trivial.  $\pi$ is flat, $\mathfrak X$
and $\mathbf P^1_W$ being regular with all fibres of dimension $1$.

\emph{Weierstrass coordinates over $W$.}  Let $x_0$, $y_0$ be the coordinates of $X_0=X_{g_0}$, $x_0\in H^0(X_0,\cO(2\mathsf o_0+4\mathsf f_\infty))$, $y_0\in H^0(X_0,\cO(3\mathsf o_0+6\mathsf f_\infty))$;
$\vartheta^*x_0=\zeta_3x_0$, $\vartheta^*y_0=y_0$.  On every fibre of $\pi$ over a field, $H^1(\cO(nP))=0$ for $n\ge1$, $P$ the point of the section \cite[Ch.~11, \S2.2, p.~215]{Huy16}; so by
cohomology and base change \cite[Rem.~3.11.2]{Ill03} $\pi_*\cO(n\mathcal S)$ is locally free of rank $n$, of formation compatible with restriction to $\mathbf P^1_{\F_q}$.  Over $\F_q$, $\pi_{0*}\cO(2\mathsf o_0)(4)\cong\cO(4)
\oplus\cO$ and $\pi_{0*}\cO(3\mathsf o_0)(6)\cong\cO(6)\oplus\cO(2)\oplus\cO$ have $H^1=0$ (loc.\ cit., (2.4)), so $x_0$ and $y_0$ lift, to $x$ and $y$.  Replace $x$ by
$\frac13\sum_{j=0}^2\zeta_3^{-j}(\tilde\vartheta^*)^jx$ and $y$ by $\frac13\sum_j(\tilde\vartheta^*)^jy$: these are still lifts, with $\tilde\vartheta^*x=\zeta_3x$, $\tilde\vartheta^*y=y$.  The sections
$1,x,y,x^2,xy,x^3$ of $\pi_*\cO(6\mathcal S)$ have pole orders $0,2,3,4,5,6$ along $\mathcal S$ on every fibre over a point of $\mathbf P^1_{\F_q}$, where they reduce to the Weierstrass coordinates of
$X_0$; so they are a basis of the fibre at every point of the special fibre.  Over $t\ne0,\infty$ the frames on the two charts ($x,y$ and $x'=xs^4$, $y'=ys^6$, $s=1/t$) differ by
$\operatorname{diag}(1,s^4,s^6,s^8,s^{10},s^{12})$, which is invertible; so the locus where the frame degenerates, defined on the two charts, is closed in $\mathbf P^1_W$, and it does not meet
$\mathbf P^1_{\F_q}$; $\mathbf P^1_W$ being proper over $W$, it is empty.  Hence $y^2=u\,x^3+a_1xy+a_2x^2+a_3y+a_4x+a_6$ with $u,a_j\in W[t]$; the chart at $\infty$ bounds the degrees,
$\deg a_j\le2j$, and forces $u\in W$.  Reducing modulo $p$ gives $y_0^2=x_0^3+g_0^2$, so $u\equiv1$ and $a_6\equiv g_0^2$.  Applying $\tilde\vartheta^*$ and subtracting gives $a_1(\zeta_3-1)xy+
a_2(\zeta_3^2-1)x^2+a_4(\zeta_3-1)x=0$; $\zeta_3-1$ and $\zeta_3^2-1$ are units, so $a_1=a_2=a_4=0$.  Replace $y$ by $y-a_3/2$ and $x$ by $u^{1/3}x$, with $u^{1/3}\equiv1\bmod p$ by Hensel
($p\ne3$); $a_3\equiv0$ is a function of $t$ alone, so these are still $\tilde\vartheta$-eigen lifts.  Now $y^2=x^3+B$ with $B=a_6+a_3^2/4\in W[t]$, $B\equiv g_0^2$, so $\deg B=12$ with unit
leading coefficient.  \emph{The map.}  The three sections $(1,x,y)$, suitably twisted, have no common zero: the common zero locus is closed in $\mathfrak X$ and misses $X_0$, where $|3P|$ is
base-point free on every fibre, and $\mathfrak X$ is proper over $W$.  So they define a $W$-morphism $c\colon\mathfrak X\to\mathcal W_B\subset\mathbf P(\cO\oplus\cO(4)\oplus\cO(6))$ over $\mathbf P^1_W$, landing
in $\mathcal W_B$ by the equation.  Because $x$, $y$ reduce to $x_0$, $y_0$, its special fibre $c_0\colon X_0\to\mathcal W_{g_0^2}$ is the Weierstrass contraction of $X_{g_0}$ in its original
coordinates: it contracts the twelve curves $\Theta_i^j$ and is an isomorphism elsewhere.

\emph{$B$ is a square.}  By Hensel, $B=c'\prod_iQ_i(t)$ with $c'\equiv\operatorname{lead}(g_0)^2$ and each $Q_i$ monic quadratic with $Q_i\equiv(t-t_i)^2$.  Let $\Theta$ be a component of the
fibre of $X_0$ over $t_i$ not meeting the zero section.  Its class lifts to $\tilde\Theta\in\Pic(\mathfrak X_{K_0})$ with $\tilde\Theta^2=-2$ and $\tilde\Theta\cdot\mathcal F_\pi=0$; by Riemann--Roch
$\tilde\Theta$ or $-\tilde\Theta$ is effective, and $-\tilde\Theta$ is not, its specialization $-\Theta$ not being effective.  So $\tilde\Theta$ is effective of degree $0$ on the fibres, hence supported on
fibres of $\pi_{K_0}$; its specialization is $\Theta$, so it lies over roots of $Q_i$, and it is not a combination of whole fibres ($\tilde\Theta^2\ne0$).  So $\pi_{K_0}$ has a reducible fibre
over a root of $Q_i$.  The morphism $c_{K_0}$ is an isomorphism over the smooth locus of $\mathcal W_{B,K_0}$: a proper birational morphism of smooth surfaces is a composite of blow-ups in closed points
\cite[Tag~0C5R]{Stacks}, so if it contracts a curve the last blow-up gives a $(-1)$-curve, and a K3 surface has none.  If $Q_i$ had two distinct roots, both fibres of $\mathcal W_{B,K_0}$ would be $y^2=x^3+(\text{simple zero})\cdot(\text{unit})$, smooth surfaces with
irreducible fibres of type II, and so would the corresponding fibres of $\pi_{K_0}$, against the reducible fibre just found.  So $Q_i=(t-a_i)^2$ with $a_i\in W$ ($2\in W^\times$), $a_i\equiv t_i$.  Let $\sqrt{c'}\in W$ be the square
root with $\sqrt{c'}\equiv\operatorname{lead}(g_0)$ (Hensel).  Then $\tilde g:=\sqrt{c'}\prod(t-a_i)\in W[t]$ lifts $g_0$ (not $-g_0$), has unit leading coefficient and unit discriminant, and
$B=\tilde g^2$.  So $\mathcal W_B=\mathcal W_{\tilde g}$, the Weierstrass model of $\mathcal X_{\tilde g}$.  Let $c''\colon\mathcal X_{\tilde g}\to\mathcal W_{\tilde g}$ be the blow-down of
Proposition~\ref{L0241}(i); its special fibre is the same contraction $c_0$, the blow-up of the six sections commuting with reduction (the charts).

\emph{The generic isomorphism.}  $c_{K_0}$ and $c''_{K_0}$ are proper birational morphisms from K3 surfaces, which contain no $(-1)$-curves, onto the normal surface $\mathcal W_{\tilde g,K_0}$;
so both are its minimal resolution, which is unique up to unique isomorphism over it \cite[Introduction, Remark~A]{Lip78}.  So there is a unique isomorphism $\phi\colon\mathfrak X_{K_0}\to\mathcal X_{\tilde g,K_0}$ with
$c''\circ\phi=c$.

\emph{A symmetric polarization.}  On $\mathcal X_{\tilde g}$ let $\mathcal E_i$ be the reduced exceptional divisor over the $i$-th section $\{\tilde g=0,\ x=y=0\}$; it is a Cartier divisor on the
regular scheme $\mathcal X_{\tilde g}$, with special fibre $\Theta_i^1+\Theta_i^2$.  On $\mathfrak X$ let $\mathcal E_i^{\mathfrak X}$ be the closure of $c_{K_0}^{-1}(P_i)_{\mathrm{red}}$, $P_i=(a_i,0,0)$ the
$i$-th singular point of $\mathcal W_{\tilde g,K_0}$.  In the coordinates $u=y-\tilde g$, $v=y+\tilde g$, defined over $K_0$, $P_i$ is $uv=x^3$, so $c_{K_0}^{-1}(P_i)=E_i^1\cup E_i^2$ with each
$E_i^j$ defined over $K_0$ and $E_i^1\cdot E_i^2=1$.  The special fibre of the closure $\overline E_i^j$ is an effective divisor $a''\Theta_i^1+b''\Theta_i^2$, as it maps under $c_0$ to the
singular point over $t_i$; its square is $-2$, so $a''^2-a''b''+b''^2=1$, and the class is $\Theta_i^1$, $\Theta_i^2$ or $\Theta_i^1+\Theta_i^2$; the condition that the two specializations
have intersection number $1$ leaves only $\{\operatorname{sp}\overline E_i^1,\operatorname{sp}\overline E_i^2\}=\{\Theta_i^1,\Theta_i^2\}$.  So the special fibre of $\mathcal E_i^{\mathfrak X}$ is
$\Theta_i^1+\Theta_i^2$, whatever the labelling.  Let $\mathcal F'_\pi$, $\mathcal S'$ be the fibre over $t=\infty$ and the zero section of $\mathcal X_{\tilde g}$, and put
\[
  \mathcal L=3(\mathcal S+3\mathcal F_\pi)-\textstyle\sum_i\mathcal E_i^{\mathfrak X},\qquad\mathcal L'=3(\mathcal S'+3\mathcal F'_\pi)-\textstyle\sum_i\mathcal E_i .
\]
Since $c''\circ\phi=c$, $\phi$ carries the zero section, the fibres and $c_{K_0}^{-1}(P_i)_{\mathrm{red}}$ to their counterparts, so $\phi^*\mathcal L'_{K_0}\cong\mathcal L_{K_0}$.  Both restrict on $X_0$
to $H_0=3(\mathsf o_0+3\mathsf f_0)-\sum_i(\Theta_i^1+\Theta_i^2)$, which is ample by Nakai--Moishezon: $H_0^2=36-12=24$; $H_0\cdot\mathsf o_0=3$, $H_0\cdot\Theta_i^j=1$, and $H_0\cdot C_i=1$
for the third component $C_i$ of each fibre of type IV; $H_0\cdot F=3$ for an irreducible fibre $F$; and for any other irreducible curve $C$, $\mathsf f_0\cdot C\ge1$ and
$(\Theta_i^1+\Theta_i^2)\cdot C\le\mathsf f_0\cdot C$, so $H_0\cdot C\ge3\mathsf f_0\cdot C>0$.  A line bundle on a proper flat $W$-scheme that is ample on the special fibre is relatively ample
(Lemma~\ref{L0075}; \cite[Tag~0D2N]{Stacks}); so $\phi$ is an isomorphism of polarized generic fibres.

\emph{The extension, and the identity on $X_0$.}  By (MM), $\phi$ extends to an isomorphism $\Psi\colon\mathfrak X\to\mathcal X_{\tilde g}$ over $W$.  The morphisms $c''\circ\Psi$ and $c$ from
$\mathfrak X$ to the separated $W$-scheme $\mathcal W_{\tilde g}$ agree on $\mathfrak X_{K_0}$, which is dense in $\mathfrak X$ ($\mathfrak X$ reduced and flat over $W$), and the locus where two morphisms to
a separated scheme agree is closed; so $c''\circ\Psi=c$.  On special fibres $c_0\circ\Psi_0=c_0$, and $c_0$ is an isomorphism over the complement of the six singular points; so $\Psi_0$ is
the identity on a dense open subset of $X_0$, and, $X_0$ being reduced and separated, $\Psi_0=\mathrm{id}_{X_0}$.  Hence $\Psi^*$ is a filtered isomorphism of de~Rham cohomology inducing the
identity on $H$ through the crystalline comparisons: the Hodge filtration of $\mathcal X_{\tilde g}$ in $H$ is $\mathcal F$, and $\mathfrak X_{K_0}\cong X_{\tilde g}\otimes K_0$.

\emph{Step 4: the Frobenius of the Jacobian lifts.}  Let $C=\mathcal C_{\tilde g}$, $J=\operatorname{Jac}(C/W)$, $H^1=H^1_\dR(C/W)=H^1_\cris(C_0/W)=H_\omega\oplus H_{\bar\omega}$, and $\pi_J$ the
$q$-Frobenius endomorphism of $J_0$.  The correspondence of Proposition~\ref{L0241} is defined over $W$, and its crystalline class is the $\mathrm{BO}$-image of its de~Rham class
((SP$_{\mathrm{cl}}$)); so $\gamma^*\colon V\otimes K_0\to(H^1\otimes H^1_\dR(\mathcal E/W))^{\mu_3}\otimes K_0$ is an isomorphism compatible with the Hodge filtrations (its inverse
$\frac13\gamma_*$ is also filtered), with the $q$-Frobenius, and with the crystalline identifications.  $\operatorname{Fil}^1H^1_\dR(\mathcal E/W)=W\cdot dx/y$ is an eigenline of $\zeta^*$, with
eigenvalue $\varepsilon$ say; call its crystalline image $L_\varepsilon$.  Then $\operatorname{Fil}^2$ of the target is $\operatorname{Fil}^1H^1\otimes L_\varepsilon$ intersected with the invariants, that is
$(\operatorname{Fil}^1\cap H_{\bar\varepsilon})\otimes L_\varepsilon$, and it is the image of $\mathcal F\otimes K_0$ (Step 3).  So $\operatorname{Fil}^1\cap H_{\bar\varepsilon}$ has rank one.  The $q$-Frobenius
preserves $\mathcal F$ (Step 1) and $L_\varepsilon$: writing $q=p^k$ with $k$ even, the $p$-Frobenius $\pi$ of $\mathcal E$ satisfies $\pi^2=-p$, $\mathcal E$ being supersingular over $\F_p$ with
trace $0$ ($p\equiv2\bmod3$), so the $q$-Frobenius endomorphism of $\mathcal E\otimes\F_q$ is the integer $(-p)^{k/2}$, a scalar on $H^1_\cris(\mathcal E)$.  So $\pi_J^*$ preserves
$(\operatorname{Fil}^1\cap H_{\bar\varepsilon})\otimes K_0$.  For the cup product, $\operatorname{Fil}^1$ is its own annihilator and $H_\omega$, $H_{\bar\omega}$ are isotropic and in duality, so
$\operatorname{Fil}^1\cap H_\varepsilon$ is the annihilator of $\operatorname{Fil}^1\cap H_{\bar\varepsilon}$ in $H_\varepsilon$; since $\langle\pi_J^*x,\pi_J^*y\rangle=q\langle x,y\rangle$ and $\pi_J^*$ is bijective on
$(\operatorname{Fil}^1\cap H_{\bar\varepsilon})\otimes K_0$, $\pi_J^*$ preserves that annihilator.  So $\pi_J^*$ preserves $\operatorname{Fil}^1\otimes K_0$, hence $\operatorname{Fil}^1$, a direct summand of the lattice
$H^1$.  Hence $\pi_J$ lifts to an endomorphism $\tilde\pi_J$ of $J$ over $W$, uniquely: for each $m$, $\pi_J^*$ preserves $\operatorname{Fil}^1/p^m\subset H^1_\dR(J_m/W_m)$, so by (Mes), which is natural in $J_0$ and so applies to $\pi_J$, and (GrM)
$\pi_J[p^\infty]$ lifts to $J_m[p^\infty]$, $J_m=J\otimes W_m$; by Lemma~\ref{L0257}, $\pi_J$ lifts to $J_m$, uniquely, hence compatibly in $m$; and by \cite[III, 5.4.1]{EGA3} the
compatible family is an endomorphism of $J$.  $\zeta$ acts on $\mathcal C_{\tilde g}$, hence on $J$, over $W$, and $\tilde\pi_J$ commutes with $\zeta$: both composites lift
$\pi_J\circ\zeta=\zeta\circ\pi_J$ ($\zeta$ is defined over $\F_q$, $q\equiv1\bmod3$), and lifts are unique (Lemma~\ref{L0257}).  So the algebra $\Q(\zeta_3)[\tilde\pi_J]$ acts on $J_{K_0}$.  Its
image in $\End(H_\omega\otimes K_0)$ is $K_0[\pi_J^*|_{H_\omega}]$, and on $H_{\bar\omega}$ the coefficients act through the conjugate, where the characteristic polynomial is $\bar R_F$; so
$R_F(\tilde\pi_J)=0$, and, $R_F$ being squarefree, $\Q(\zeta_3)[\tilde\pi_J]\cong\Q(\zeta_3)[T]/(R_F)$, an \'etale $\Q$-algebra of degree $8=2\dim J$.  So $J_{\overline K_0}$ has complex
multiplication; so has $\mathcal E$; so $B_{\tilde g}$ is an abelian variety with complex multiplication.

\emph{Step 5: the K3 surface has complex multiplication.}  Fix an embedding $\overline K_0\subset\C$.  $T(X_{\tilde g})\subset V_B\cong(H^1(C)\otimes H^1(\mathcal E))^{\mu_3}(1)$ as Hodge structures
(Proposition~\ref{L0241}(ii)); the Mumford--Tate group of $J\times\mathcal E$ is a torus, so that of $T(X_{\tilde g})$ is a torus.  $T(X_{\tilde g})$ is a simple Hodge structure
\cite[Thm.~1.6, p.~207]{Zar83}, so the $\Q$-algebra generated by the rational points of that torus is a field $K'$, and $\End_{\mathrm{Hdg}}(T)=\End_{K'}(T)$ is a field only if $\dim_{K'}T=1$.  So
$E'=\End_{\mathrm{Hdg}}(T(X_{\tilde g}))=K'$ has degree $\rank T=22-\rho(X_{\tilde g})=22-\rho(\overline X_0)$, and it is a CM field: by (Z) it is totally real or CM, and if it were totally real the
Hodge group would be the special orthogonal group over $E'$ of a space of $E'$-dimension $1$, which is trivial, while $T$ is not a trivial Hodge structure.  \emph{If $e=1$.}  $\theta=\Gamma'_B
\circ([\text{graph of }\tilde\pi_J]^t\times\Delta_{\mathcal E})\circ\Gamma_B$ is an algebraic self-correspondence of $X_{\tilde g}$, so it acts on $T(X_{\tilde g})$ as an element of $E'$, and so does
$\tilde\vartheta^*$; the transpose of the graph acts on $H^1(J)$ by $\tilde\pi_J^*$, with the eigenvalues of the $q$-Frobenius on $H^1(\overline C_{g_0})$.  On $V_\ell(\overline X_0)$ the
$q$-Frobenius is $\pi_J^*\otimes\mathrm{Frob}^*_{\mathcal E}$ under $\gamma^*$, and $\mathrm{Frob}^*_{\mathcal E}$ acts on the two eigenlines of $H^1(\overline{\mathcal E})$ by scalars of $\Q(\zeta_3)$, that
is, as an element $\mu$ of $\Q[\vartheta^*]$.  So $\varphi=q^{-1}\theta\mu$ lies in the image of $E'$ in $\End(T_\ell(X_{\tilde g}))=\End(V_{\mathrm{tr},\ell}(\overline X_0))$ (full-Picard: $T\otimes\Q_\ell$
is the complement of $\operatorname{NS}(\overline X_0)$), and its characteristic polynomial there is $Q$, irreducible of degree $2r=\rank T$.  So $E\cong\Q[\varphi]\subset E'$, and the degrees agree.

\emph{Step 6: a number field.}  After a finite unramified extension $W'$ of $W$ the roots $a_1,\dots,a_6$ of $\tilde g$ lie in $W'$, distinct modulo $p$.  An element of $\mathrm{PGL}_2(W')$
moves $a_1,a_2,a_3$ to $0,1,\infty$; the others go to $\lambda_1,\lambda_2,\lambda_3\in W'$ with $\lambda_i$, $\lambda_i-1$, $\lambda_i-\lambda_j$ units; and a unit constant in front of $g^2$ is
removed by $x\mapsto c^{2/3}x$, $y\mapsto cy$ over a further unramified extension ($p\ne3$).  So $X_{\tilde g}\otimes\overline K_0\cong X_\lambda\colon y^2=x^3+(t(t-1)(t-\lambda_1)(t-\lambda_2)
(t-\lambda_3))^2$, with a fibre of type IV at $\infty$, and the isomorphism reduces to an isomorphism of special fibres.  \emph{$\lambda$ is algebraic.}  By (I4), $X_\lambda\otimes\C\cong Y_\C$ for
a K3 surface $Y$ over $k_0$.  Let $S_Y$ be the set of $\mu\in\C^3$ with $X_\mu\cong Y_\C$.  An isomorphism $X_\mu\cong Y_\C$ carries the fibre class to a class in $\operatorname{NS}(Y)$ and the six
singular fibres, ordered as $(0,1,\infty,\mu_1,\mu_2,\mu_3)$, to an ordering of the six reducible fibres of the corresponding fibration; conversely the class and the ordering determine the
coordinate on the base that puts the first three at $0,1,\infty$, hence $\mu$.  So $S_Y$ injects into $\operatorname{NS}(Y)\times S_6$ and is countable.  For $\tau\in\operatorname{Aut}(\C/k_0)$,
$X_{\tau\lambda}=\tau(X_\lambda)\cong Y_\C$, so $\tau\lambda\in S_Y$; a complex number with countably many conjugates over $k_0$ is algebraic, so $\lambda_i\in k_0\cap W'[1/p]$.  \emph{The model.}
Let $L_1=\Q(\lambda_1,\lambda_2,\lambda_3)$, a number field with an embedding in $W'[1/p]$, unramified at the induced place.  Choose a root of unity $c_0$ of order prime to $p$ whose residue is
none of $0,1,\bar\lambda_i$ (enlarging the residue field), put $L=L_1(c_0)$ and $t=c_0+1/t'$: in the coordinate $t'$ the six points are finite and distinct modulo $v$, and the equation becomes
$y^2=x^3+(\text{unit})\cdot g(t')^2$ with $g\in\cO_{L,(v)}[t']$ of degree $6$, unit leading coefficient and unit discriminant; remove the unit as before.  Then (i) is
Proposition~\ref{L0241}(i) with the reductions of the coordinate changes; and (ii), (iii), (iv) hold for $X_g$ because $X_g\otimes\overline K_0\cong X_{\tilde g}\otimes\overline K_0$ and
$C_g\otimes\overline K_0\cong C_{\tilde g}\otimes\overline K_0$, the complex multiplication of $J$ being an algebraic statement about endomorphisms, which forces the rest as in Step 5.
\end{proof}

\begin{corollary}\label{L0259}
Let $g_2=t^6+t^2+(1+a)\in\F_{25}[t]$ and $X_2=X_{g_2}$.
\begin{enumerate}[label=(\alph*)]
\item \textup{(Computation.)}  The Frobenius polynomial of $X_2$ over $\F_{25}$ on $V$ is $(T+1)^2S(T)$ with $S$ irreducible of degree $6$; over $\F_{625}$ it is $(T-1)^2S_2(T)$ with $S_2$
  irreducible of degree $6$, normalized, split over $\Q(\zeta_3)$ into two cubics, with non-Galois real cubic subfield; the height is $2$.  So $X_2\otimes\F_{625}$ is exotic of the first kind
  \textup{(}$r=3$, $e=1$, $\bar\rho=16$, $\Gamma=S_3\times\langle c\rangle$, $F=\Q(\zeta_3)$, $5$ inert\textup{)}.
\item By Proposition~\textup{\ref{L0258}} there are a number field $L\subset k_0$, unramified at $v\mid5$, and $g\in\cO_{L,(v)}[t]$ such that $X=X_g\otimes k_0$ has complex multiplication by
  the sextic field $E$, $\rho(X)=16$, and $X$ has good reduction at $v$, with the explicit smooth projective scheme model $\mathcal X_g$ and special fibre $\overline X_2$.
\item So $X$ satisfies the hypotheses of Theorem~\textup{\ref{L0233}(a)--(d)}, and Theorem~\textup{\ref{L0233}(d)} has an example: $G_X$ corresponds to $Z$, of dimension $3$, and the
  degree is exactly $1$ under the hypotheses on the avatar stated there.  The conclusions of Theorem~\textup{\ref{L0233}(b)--(d)}, other than the clause on $\mathrm{KS}(X_\C)$ and with cycles $w$ on
  $\overline B_0^{\,3}$, hold also with the pair $(B_g,\Gamma_B)$ of
  Proposition~\textup{\ref{L0241}}, an abelian variety with complex multiplication and good reduction over the unramified $L_v$, in place of the avatar of
  Lemma~\textup{\ref{L0223}}: then Lemma~\textup{\ref{L0223}} is not used, the hypotheses on $B_g$ are over an unramified base, and in the case with complex multiplication of
  Lemma~\textup{\ref{L0231}} the class $w$ is a Hodge class on an abelian variety with complex multiplication.
\item The same holds for every fibre of $\mathfrak A_6$ over $\F_q$, with $p\equiv2\bmod3$, $p\ge5$ and $\F_q\supset\F_{p^2}$, of height $2$ with $\bar\rho=16$, $e=1$
  and $R_F$ squarefree.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) As in the proof of Theorem~\ref{L0252}(a): the counts over $\F_{25}$ and $\F_{625}$ are $621$ and $396701$, and the count over $\F_{5^{10}}$ agrees with the polynomial.  The
valuations of the roots of the half-polynomial give height $2$; over $\F_{625}$, $S_2$ has two factors over $\Q(\zeta_3)$ and passes the quotient-of-roots test, and its real cubic subfield has
non-square discriminant; so $\bar\rho=16$, $r=3$, $e=1$, $\Q(\zeta_3)\subset E$ with $5$ inert, $d_0=h=2$, and $X_2\otimes\F_{625}$ is exotic of the first kind by Lemma~\ref{L0246} and
Proposition~\ref{L0217}.  (b) Over $\F_{25}$ the eigenvalue $-1$ of $\varphi_X$ on $V$ corresponds to the root $5$ of $R_F$ (the eigenvalues are $-\beta/5$ for the roots $\beta$ of
$R_F$), and $R_F=(T-5)\cdot(\text{cubic})$ with the cubic irreducible over $\Q(\zeta_3)$; over $\F_{625}$, $R_F=(T-25)\cdot(\text{cubic})$ with the cubic irreducible, so $R_F$ is squarefree; the roots of the cubic are the $25\alpha$ for the roots
$\alpha$ of one factor of $S_2$ over $\Q(\zeta_3)$, no quotient of two of which is a root of unity ($S_2$ is normalized), and none of which is $25$ times a root of unity
($\alpha$ is not a root of unity), so no quotient of two roots of $R_F$ is a root of unity.
Proposition~\ref{L0258} applies to $X_2\otimes\F_{625}$ and gives $L$, $g$, the model, $\rho(X_g)=\bar\rho=16$ and $\End_{\mathrm{Hdg}}(T(X_g))\cong E$.  (c) $X$ has a smooth projective scheme model
at $v$ with special fibre $\overline X_2$, exotic of the first kind, $\rho(X)=16$ and complex multiplication by $E$: these are the hypotheses of Theorem~\ref{L0233}, including (d).  The
proofs of its parts (b)--(d) use the avatar only through Theorem~\ref{L0225} and Lemma~\ref{L0231}, which hold for the pair $(B_g,\Gamma_B)$ by
Remark~\ref{L0226} and Theorem~\ref{L0248}; $B_g$ has complex multiplication, so $\MT(B_g)$ is a torus and the hypothesis of the case with complex multiplication of
Lemma~\ref{L0231} on $\MT(B_g)$ holds.  (d) The proof of (b), (c) used only height $2$, $\bar\rho=16$, $e=1$ and the hypothesis of Proposition~\ref{L0258} on $R_F$.  For a fibre with
$\bar\rho=16$ and $e=1$ that hypothesis follows from $R_F$ squarefree.  $\vartheta^*$ acts on the two halves of $V$ by the scalars $\zeta_3$, $\bar\zeta_3$, and
$\operatorname{NS}(\overline X_0)_\Q\cap V$ has rank $2$ and is $\vartheta^*$-stable, so it meets each half in a line.  Hence, with $q=p^k$, exactly one root of $R_F$ is
$(-p)^{k/2}$ times a root of unity, and the other three are $(-p)^{k/2}$ times eigenvalues of $\varphi_X$ on the transcendental part, none of which is a root of unity.  No
quotient of two distinct eigenvalues of $\varphi_X$ on the transcendental part is a root of unity: if one had order $N$, the two eigenvalues would have equal $N$-th powers, and
over an extension of $\F_{q^N}$ over which $X_0$ is normalized the transcendental characteristic polynomial $Q^e$ would have a repeated root, against $e=1$.  The quotient of
the first root by one of the other three is a root of unity times the inverse of a transcendental eigenvalue, so it is not a root of unity either.
\end{proof}

\section{Hyperk\"ahler varieties of K3\texorpdfstring{$^{[n]}$}{[n]} type and cubic fourfolds}
\label{L0260}

This section carries the divisor form of Theorem~\ref{L0061}(1) from K3 surfaces to
hyperk\"ahler varieties of K3$^{[n]}$ type, and the divisor form and the full cycle form of
Theorem~\ref{L0061} to the classes of codimension-two cycles on cubic fourfolds.  The results
are proved for an abstract datum, a \emph{period chart} (Definition~\ref{L0269}): a family of
varieties with an \'etale period morphism to a scheme carrying an abelian scheme, and a comparison
between the primitive second cohomology of the family and a space of special endomorphisms.
Proposition~\ref{L0266} shows that over a formally smooth base the Berthelot--Ogus comparison
between a family and an abelian scheme, conjugated by a horizontal comparison, is the same at every
point of a residue disc, of any ramification.  Theorem~\ref{L0270} deduces that at an integral point
of a period chart through a smooth point the primitive divisor classes of the reduction are the
crystalline realizations of the special endomorphisms of the abelian scheme, and from this the divisor
form.  Theorem~\ref{L0273} applies it to varieties of K3$^{[n]}$ type through Yang's period morphism,
Theorem~\ref{L0277} to cubic fourfolds through the Fano variety of lines, and
Theorem~\ref{L0278} gives the full cycle form for cubic fourfolds when the Frobenius weights satisfy
the condition of Theorem~\ref{L0061}(2).  The results that use (A1)--(A4),
(A3$'$) and (A4$'$) for the Kuga--Satake abelian variety concerned, taken with its model over the given
base, whose ramification index over $\Qp$ is arbitrary, are implications from them, and state them as
hypotheses.

\subsection{Setting and notation}
\label{L0261}

Throughout this section $p$ is an odd prime.  We keep the notation of \S\ref{L0016}: $k_0=
\Qbar$ with its embeddings in $\C$ and $\Cp$, the place $v$, and for a number field $F\subset k_0$ the
field $K=F_v$, its ring of integers $\cO_K$, its residue field $\F_q$, $W=W(\F_q)$ and $K_0=W[1/p]$.  We
write $e$ for the absolute ramification index of $K$, and for nothing else in this section; projectors are
written $\pi$.  Enlargements of $F$ are as in \S\ref{L0049}; a $v$-unramified enlargement
(Definition~\ref{L0050}) does not change $e$, and markings, readings and the maps $\mathrm{BO}$ and
$\beta$ commute with it (Lemma~\ref{L0052}).

\emph{Models.}  A smooth proper model over $\cO_K$ may be an algebraic space whose fibres are schemes; its
Berthelot--Ogus isomorphism is that of its formal completion, and the comparison maps, the cycle classes on
the special fibre and Lemma~\ref{L0048} are available for it ((Sp) in
\S\ref{L0047}).  For a smooth projective variety $Z_0$ over a perfect field of
characteristic $p$, classes of algebraic cycles are those of (G), and their properties are
Lemma~\ref{L0058}.  For $Z_0$ over $\F_q$ we write
$\mathbf H(Z_0)=H_\cris(Z_0/W)[1/p]\otimes_{K_0}\Cp$, which contains the crystalline cohomology of $Z_0$ over
every finite extension of $\F_q$ and over $\Fpbar$, compatibly with the classes of (G) (input (Fl)).  On
$H^{2j}_\cris(Z_0/W)(j)[1/p]$ the $K_0$-linear Frobenius is $q^{-j}\varphi^f$, and the \emph{connected
Frobenius torus} of a subspace stable under it is the identity component of the Zariski closure of the
group generated by its restriction.

\emph{Motives and markings.}  Motives, the groups $G_M$, $k_0$-markings, readings and the statement
$\mathrm{Gen}$ are those of \S\S\ref{L0019}--\ref{L0026}.  Let $A$ be an abelian
variety over $k_0$ with an abelian scheme model over $\cO_K$, with reduction $A_0$, for which (A1) and (A4)
hold, taken with this model.  For $M\in\langle h^1(A)\rangle$ we have the abelian marking $\fS(M)$ of
Definition~\ref{L0038}, and we write
\[
  \fS_{\mathrm{id}}(M)=\omega_\cris\bigl(\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)\bigr)
\]
for its part attached to the identity construction.  If $N$ is a motive and $u\colon N\to M$ a motivated
isomorphism, defined over $F$, between motives of varieties with good models over $\cO_K$, then
$u_\cris$ is the map of Corollary~\ref{L0025} (with Lemma~\ref{L0048} for models
that are algebraic spaces), and the \emph{abelian marking of $N$} is $u_\cris^{-1}\fS(M)$.  When (A1)--(A4)
are assumed for $A$, they are taken with the given model of $A$ over $\cO_K$, whose ramification index $e$
is arbitrary; so the results below apply at the scope at which (A1)--(A4) are available for that model.

\emph{The Lefschetz form.}  Let $Z$ be a smooth projective variety of dimension $d\ge2$ over a field of
characteristic $0$ and $\xi$ the class of a line bundle with $\xi^d\ne0$.  On $H^2(Z)(1)$, in any of the
realizations of \S\ref{L0017}, put
\[
  \langle x,y\rangle_\xi=\operatorname{tr}\bigl(x\cup y\cup c_1(\xi)^{d-2}\bigr),\qquad
  \pi_\xi(x)=x-\frac{\langle x,c_1(\xi)\rangle_\xi}{\xi^d}\,c_1(\xi).
\]
The projector $\pi_\xi$ is algebraic, since it is built from $c_1(\xi)$, the cup product and the trace; let
$P(Z)=(h^2(Z)(1),\pi_\xi)$ be the motive it cuts out, so that $h^2(Z)(1)=\mathbf 1\cdot c_1(\xi)\oplus
P(Z)$ and the realizations of $P(Z)$ are the kernels of $x\mapsto\langle x,c_1(\xi)\rangle_\xi$.  For a
surface this is the orthogonal complement of $\xi$ for the cup product.  If $Z$ is of K3$^{[n]}$ type, the
kernel of $x\mapsto\langle x,c_1(\xi)\rangle_\xi$ is the orthogonal complement of $c_1(\xi)$ for the
Beauville--Bogomolov form \cite[Lemma~2.1.1]{Yan23}, and $P(Z)$ is the primitive motive $P^2(Z)(1)$.  If
$Z$ has a smooth proper model $\mathfrak Z$ over $\cO_K$ to which $\xi$ extends, with restriction $\xi_0$ to
the special fibre $Z_0$, let $P_\cris(\mathfrak Z)\subset H^2_\cris(Z_0/W)(1)[1/p]$ be the kernel of
$x\mapsto\langle x,c_{1,\cris}(\xi_0)\rangle_{\xi_0}$.  Since $\mathrm{BO}_{\mathfrak Z}$ is compatible with cup
products, traces and first Chern classes of line bundles ((cris)(b), (c), (dR)(b), (c), and (Sp)), it
carries the de~Rham Lefschetz form to the crystalline one and $c_{1,\dR}(\xi)$ to $c_{1,\cris}(\xi_0)$;
hence $(\xi_0)^d=\xi^d$, $\mathrm{BO}_{\mathfrak Z}$ maps $H_\dR(P(Z))\otimes K$ onto $P_\cris(\mathfrak
Z)\otimes_{K_0}K$, and by Definition~\ref{L0024} and the geometric identification after it,
$P_\cris(\mathfrak Z)$ with $\varphi_Z=q^{-1}\varphi^f$ and $\mathrm{BO}_{\mathfrak Z}$ is $H_\cris(P(Z))$
with its Frobenius and its comparison.

\emph{Fixers.}  For a motive $P$ as above with an abelian model $A$ satisfying (A1), and a motivated
isomorphism $u\colon P\to M\in\langle h^1(A)\rangle$, let $H_P=\rho_M(H_A)$, which corresponds under $\theta$
and $u_\cris$ to the connected Frobenius torus $T_P$ of $H_\cris(P)$ when $u_\cris$ is
Frobenius-equivariant (proof of Theorem~\ref{L0044}(c)); let $P^{T_P}$ be the space of $H_P$-fixed
vectors of $\omega_0(\mathrm{sp}\,M)$ in the frames of (A1), and $\operatorname{Fix}_{G_P}(P^{T_P})\subset G_P$
its pointwise stabilizer, as in \S\ref{L0060}.

\subsection{Inputs}
\label{L0262}

The proofs of this section use the inputs of \S\S\ref{L0017}, \ref{L0047} and
\ref{L0079}, and the following.  We use the numbering of arXiv:1911.05653v3 for \cite{Yan23}, of
arXiv:1212.1243v6 for \cite{MP16}, and of arXiv:1301.6326v3 for \cite{MP15}.

\smallskip
\noindent(Y1) \emph{Yang's period morphism.}  Let $n\ge2$ and $p>n+1$, the standing hypothesis of
\cite[\S3.3]{Yan23} (Definition~3.3.1).  Let $R$ be $\Z_{(p)}$ or $W(k)$, $k$ a perfect field of
characteristic $p$, and $S$ an $R$-scheme with a primitively polarized K3$^{[n]}$-space $(f\colon\mathcal
X\to S,\xi)$ in the sense of \cite[Def.~3.3.1]{Yan23} such that (a) $\mathcal X$ is at every point a universal
deformation of the polarized fibre, and (b) the fibres have one pointed lattice $(\Lambda,\lambda)$; put
$L=\lambda^\perp$ \cite[\S3.3.4]{Yan23}.  There are a finite \'etale cover $\widetilde S^\#\to S$ and a period
morphism $\rho\colon\widetilde S^\#\to\mathcal S^{\mathrm{ad}}_{\mathsf K_0}(L)_R$, obtained over $E=\operatorname{Frac}R$
from the complex period map by descent and extended by the extension property of the integral model
\cite[\S\S3.3.5--3.3.8]{Yan23}, and over $\widetilde S^\#_\C$ an isometry $\alpha_B$ of variations of Hodge
structure \cite[\S3.3.4, after Prop.~3.3.5]{Yan23}.  By \cite[Thm.~3.3.9(a)--(d)]{Yan23}: (a) $\rho$ is
\'etale; (b) for every prime $\ell$ there is an isometry $\alpha_\ell\colon\rho^*L_\ell(-1)\to P^2_\ell$ over
$\widetilde S^\#_E$ compatible over $\widetilde S^\#_\C$ with $\alpha_B$ under the Artin comparison, which
for $\ell\ne p$ extends uniquely over $\widetilde S^\#$; (c) the de~Rham isomorphism $\alpha_{\dR,\C}$ over
$\widetilde S^\#_\C$ descends to $\alpha_{\dR,E}\colon\rho^*L_\dR|_{\widetilde S^\#_E}(-1)\to
P^2_\dR|_{\widetilde S^\#_E}$; (d) $\alpha_{\dR,E}$ extends to $\alpha_\dR\colon\rho^*L_\dR(-1)\to P^2_\dR$ over
$\widetilde S^\#$.  These are proved in \cite{Yan23} by adaptation of the proofs of \cite[\S4]{MP15}.  The
\'etaleness holds also for the base change $S\times_{\mathcal S^{\mathrm{ad}}_{\mathsf K_0}(L)}\mathcal S_{\mathsf K_0}(L)\to\mathcal
S_{\mathsf K_0}(L)$, $\mathcal S^{\mathrm{ad}}_{\mathsf K_0}(L)$ being constructed as an \'etale quotient of $\mathcal S_{\mathsf K_0}(L)$
\cite[\S3.1.3]{Yan23}.  Part (e) of \cite[Thm.~3.3.9]{Yan23} and \cite[\S4.1]{Yan23} after its first paragraph
are not used in this section (Remark~\ref{L0274}).

\smallskip
\noindent(Y2) \emph{Yang's local theory.}  Let $n\ge2$, $p>n+1$, and $k$ a perfect field of
characteristic $p$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{K3$^{[n]}$-type variety} over $k$ is a smooth projective $X_0$ with a lift over a finite flat
  $W(k)$-algebra $V$ carrying a lift of a primitive polarization, whose geometric generic fibre is of
  K3$^{[n]}$ type and has the Hodge numbers of $X_0$ \cite[Def.~1(b)]{Yan23}.  An \emph{excellent reduction} is
  as in \cite[Def.~2.1.3]{Yan23}; its crystalline cohomology is torsion-free in every degree (the sentence
  after Def.~2.1.3).  A K3$^{[n]}$-type variety is an excellent reduction: by semicontinuity,
  $\dim H^r_\dR(X_0)\ge\dim H^r_\dR(X_V)=\sum_{i+j=r}h^{ij}(X_V)=\sum_{i+j=r}h^{ij}(X_0)\ge\dim H^r_\dR(X_0)$, so
  equality holds and the Hodge--de~Rham spectral sequence of $X_0$ degenerates.
\item On $\operatorname{NS}$ of an excellent reduction the Beauville--Bogomolov form takes integer values
  when $p\nmid2(n-1)$ \cite[Prop.~2.1.5(b)]{Yan23}; it is the form of any lift \cite[Prop.~2.1.5]{Yan23}.
\item For the universal deformation $\mathcal X\to\mathbb D$ of a K3$^{[n]}$-type variety $X_0$, the sheaves
  $H^j(\mathcal X,\Omega^i_{\mathcal X/\mathbb D})$ and $H^r_\dR(\mathcal X/\mathbb D)$ are locally free and commute
  with base change \cite[Prop.~2.2.2(a)]{Yan23}.
\item $H^2_\dR(\mathcal X/\mathbb D)$ carries a horizontal perfect pairing for which $\operatorname{Fil}^1=
  (\operatorname{Fil}^2)^\perp$ \cite[Prop.~2.2.3]{Yan23}; this uses $p\nmid2\cdot n!$ and $p\nmid2(n-1)$
  \cite[Cor.~2.1.7, Prop.~2.1.5]{Yan23}, which hold as $p$ is odd and $p>n+1$.
\item For a primitive line bundle $\xi_0$ on $X_0$ with $c_{1,\dR}(\xi_0)\notin\operatorname{Fil}^2H^2_\dR(X_0/k)$,
  the deformation space $\operatorname{Def}(X_0;\xi_0)$ is smooth over $W(k)$ \cite[Prop.~2.2.4(b)]{Yan23} (stated there
  over an algebraically closed field; tangent spaces and smoothness of the hull do not change under $W(k)\to W(\overline
  k)$).
\item By Artin approximation applied to $\operatorname{Def}(X_0;\xi_0)$ there are a scheme $S_b$ of finite type
  over $W(k)$, $k$ algebraically closed, a point $b$ of $S_b$ and a primitively polarized family over $S_b$
  with fibre $(X_0,\xi_0)$ at $b$, which is a universal deformation at every point of its special fibre and
  satisfies (a), (b) of (Y1) \cite[\S4.1, first paragraph; proof of Prop.~4.2.5, Step~1]{Yan23}; the polarized
  varieties concerned are parametrized by a Hilbert scheme of finite type over $\Z_{(p)}$
  \cite[Notation~2.3.3]{Yan23}, and the fibres of the family near $b$ are K3$^{[n]}$-type varieties
  \cite[Prop.~2.3.2, Lemma~2.3.5]{Yan23}.
\item For a K3 surface $S$ over an algebraically closed field $k$ of characteristic $p>2n+1$ with a lift over
  $W(k)$ carrying a lift of an ample line bundle, the Hilbert scheme $S^{[n]}$ is a K3$^{[n]}$-type variety
  \cite[proof of Prop.~5.1.3 and the sentence after it]{Yan23}; the hypothesis of \cite[Prop.~5.1.3]{Yan23} is used in
  its proof only to produce such a lift.
\end{enumerate}

\smallskip
\noindent(MS) \emph{Spinor Shimura varieties.}  Let $L$ be a quadratic $\Z_{(p)}$-lattice of signature
$(n',2)$, the largest positive definite subspace of $L\otimes\mathbf R$ having dimension $n'$ (the sign convention of
\cite{MP16}), whose localization $L_p$ is self-dual, or maximal with $p^2\nmid\operatorname{disc}(L_p)$, or has cyclic
discriminant, and $\mathsf K^p$ small (level groups are written in sans-serif, to distinguish them from the
fields $K$ and $K_0$).  There is an integral model $\mathcal S_{\mathsf K}(L)$ over $\Z_{(p)}$ of the spinor Shimura
variety of $L$: for $L_p$ self-dual \cite[Thm.~4.4]{MP16}; for $L_p$ maximal with $p^2\nmid\operatorname{disc}$, a
regular integral canonical model with the extension property \cite[Thm.~7.4(1)]{MP16}; for $L_p$ non-maximal with
cyclic discriminant, a smooth integral canonical model with the smooth extension property \cite[Prop.~7.9]{MP16}.
These schemes are regular \cite[\S7.10]{MP16}.  The Kuga--Satake abelian scheme $\mathcal A=A^{\mathrm{KS}}$
extends over $\mathcal S_{\mathsf K}(L)$ \cite[\S7.12]{MP16}, and $L$ gives sub-objects $L_\dR$, $L_\ell$ and a crystal
$L_\cris$ of the endomorphisms of $H^1(\mathcal A)$ \cite[\S\S7.10, 7.13]{MP16}.  The value of $L_\cris$ on the
$p$-adic completion is $L_\dR$ \cite[\S4.5]{MP16}, and the Berthelot--Ogus isomorphism of $\mathcal A$ carries
$L_\dR$ at every $\cO_E$-point, of any ramification, to one crystalline subspace: \cite[Prop.~4.7(1)]{MP16} for
$L_p$ self-dual, and \cite[Prop.~7.11]{MP16} in general.  An endomorphism $f$ of $A^{\mathrm{KS}}_T$ is
\emph{special} if its realizations lie in $L$, the $p$-adic condition at a point of characteristic $p$ being
$f_\cris\in L_\cris$ \cite[Defs.~5.2, 5.3, 5.8, 5.11; \S7.14]{MP16}; in characteristic $0$ this means that its
Betti realization lies in $L_B$ \cite[Lemma~5.4]{MP16}.  The special endomorphisms form a lattice $L(A^{\mathrm{KS}}_T)
\subset\End(A^{\mathrm{KS}}_T)_{(p)}$ on which $f\mapsto f\circ f$ is a positive definite $\Z_{(p)}$-quadratic form
\cite[Lemma~5.12]{MP16} (for $L_p$ not self-dual, through \cite[Prop.~7.15]{MP16}).  For $m\in\Z_{(p)}^{>0}$ the special
endomorphisms of degree $m$ are parametrized by a scheme $\mathsf Z(m)$, finite and unramified over $\mathcal
S_{\mathsf K}(L)$ \cite[\S7.17]{MP16}, and if $n'>2$ it is flat over $\Z_{(p)}$ \cite[Prop.~7.18]{MP16}.

\smallskip
\noindent(DV) \emph{Points with values in discrete valuation rings.}  Let $Z$ be a scheme of finite type and
flat over $\Z_{(p)}$ and $z$ a closed point of $Z\otimes\F_p$.  Then there are a number field $F'$, a place $w$ of
$F'$ above $p$ and a morphism $\Spec\cO_{F',(w)}\to Z$ sending the closed point to $z$, with a finite residue
extension.  Indeed, $p$ is a non-zero-divisor of the noetherian local ring $\cO_{Z,z}$, so it lies in no
minimal prime and is part of a system of parameters $p,x_2,\dots,x_n$; a minimal prime $\mathfrak q$ over
$(x_2,\dots,x_n)$ with $\dim\cO_{Z,z}/\mathfrak q=1$ does not contain $p$; the one-dimensional local domain
$\cO_{Z,z}/\mathfrak q$ is flat over $\Z_{(p)}$, so its fraction field is the residue field of a closed point of
$Z_\Q$, a number field; and a localization of its normalization at a maximal ideal is the required discrete
valuation ring: by the Krull--Akizuki theorem \cite[Tag~00PG]{Stacks} the normalization of a one-dimensional noetherian domain is a Dedekind
domain, and a discrete valuation ring of a number field containing $\Z_{(p)}$ is a localization $\cO_{F',(w)}$, with
finite residue field.  The same argument is used by Yang \cite[proof of Prop.~4.1.3]{Yan23}, after
\cite[p.~63]{Del81}.

\smallskip
\noindent(LH) \emph{Lefschetz $(1,1)$.}  On a smooth projective complex variety every rational class of type
$(1,1)$ in $H^2(Z,\Q(1))$ is the first Chern class of a $\Q$-divisor \cite{Voi02}, \cite[Ch.~V, Thm.~13.9]{Dem}.  The N\'eron--Severi group of a
smooth projective variety is unchanged by an extension of algebraically closed fields
\cite[Prop.~3.1]{MP12}.

\smallskip
\noindent(BD) \emph{Beauville--Donagi.}  Let $Y\subset\mathbf P^5$ be a smooth complex cubic fourfold with
hyperplane class $h$, $F=F(Y)$ its Fano variety of lines with Pl\"ucker class $g$, and $\mathcal P\subset F\times Y$
the universal line, with projections $p_F$, $q_Y$.  Then $F$ is a hyperk\"ahler variety of K3$^{[2]}$ type,
$q(g)=6$ for its Beauville--Bogomolov form $q$, and $\mathrm{AJ}=p_{F*}\circ q_Y^*\colon H^4(Y,\Q)(2)\to
H^2(F,\Q)(1)$ satisfies $\mathrm{AJ}(h^2)=c_1(g)$ and restricts to an isomorphism of Hodge structures from
$(h^2)^\perp$ onto $c_1(g)^\perp$, with $q(\mathrm{AJ}\,x,\mathrm{AJ}\,y)=-(x\cdot y)$ there \cite{BD85}; see
\cite[Thm.~6.3.10, Cor.~6.3.11, Rem.~6.3.14, Prop.~2.5.5, Rem.~2.5.7]{Huy23}, \cite[proof of Cor.~6]{Cha13} and
\cite[\S5.2]{Yan23}.

\smallskip
\noindent(FS) \emph{Fano schemes in families.}  For a smooth cubic hypersurface $\mathcal Y\subset\mathbf P^5_B$
over a scheme $B$, the relative Fano scheme of lines $F(\mathcal Y/B)$ is smooth and projective over $B$ of
relative dimension $4$ \cite[Ch.~2, Cor.~1.14 and Rem.~1.12]{Huy23}, \cite[(1.3), p.~6; (1.12), p.~11]{AK77}, and the universal line $\mathcal
P\subset F(\mathcal Y/B)\times_B\mathcal Y$ is a $\mathbf P^1$-bundle over $F(\mathcal Y/B)$ (see \cite[p.~9]{AK77}): since $F(\mathcal Y/B)\subset
G(2,6)_B$, $\mathcal P$ is the projective bundle $\mathbf P(\mathcal T|_{F(\mathcal Y/B)})$ of the tautological rank-two
subbundle $\mathcal T$, which lies in $F(\mathcal Y/B)\times_B\mathcal Y$ by the definition of $F(\mathcal Y/B)$.

\smallskip
\noindent(HF) \emph{Cohomology of Fano varieties in characteristic $p$.}  Let $\mathfrak F$ be smooth and
projective over $W(k)$, $k$ perfect of characteristic $p$, of relative dimension $4<p$, with closed fibre
$F_0$ and geometric generic fibre of K3$^{[2]}$ type.
(DI) The Hodge--de~Rham spectral sequence of $F_0$ degenerates, $F_0$ lifting to $W_2(k)$ and having dimension
less than $p$ \cite[Cor.~2.4]{DI87}.
(FM) If $H^j$ of the geometric generic fibre with $\Zp$-coefficients is torsion-free for every $j$, then
$H^j_\cris(F_0/W(k))$ is torsion-free for $j<p-1$ \cite[Rem.~6.4]{FM87}, as used in \cite[proof of
Prop.~5.1.3]{Yan23}; here the base $W(k)$ is absolutely unramified.
(Tor) The integral cohomology of a complex manifold of K3$^{[2]}$ type is torsion-free: for $S^{[2]}$, a moduli space
of sheaves on a K3 surface, this is \cite[Thm.~1(2)]{Mar07}, and integral cohomology is invariant under deformation; see
\cite[proof of Prop.~2.1.4]{Yan23}.

\smallskip
\noindent(GM) \emph{The algebraic and the analytic Gauss--Manin connections.}  For a smooth projective
morphism $f\colon X\to S$ of complex varieties, the base smooth, the Gauss--Manin connection of \cite{KO68} (see \cite[(3.2), p.~182, and (3.2.5), p.~183]{Kat70},
where it is the differential $d_1$ of the spectral sequence of a filtration) on algebraic de~Rham cohomology
analytifies to the connection of the local system of Betti cohomology tensored with the analytic structure
sheaf \cite{Del70}; for a base curve, \cite[(0.0.2)]{Kat70}.  The general case follows from the case of curves.  (i) \emph{Base change.}  Let $g\colon S'\to S$ be a morphism of smooth complex
varieties and $X'=X\times_SS'$.  Pull-back $\Omega^\bullet_{X/\C}\to g'_*\Omega^\bullet_{X'/\C}$ respects the filtrations of
\cite[(3.2.1)]{Kat70}.  For $S$, $S'$ affine and an affine cover of $X$, pulled back to $X'$, it therefore maps $g^{-1}$ of the
filtered \v Cech complex of $\Omega^\bullet_{X/\C}$ to that of $\Omega^\bullet_{X'/\C}$, and so induces a morphism of the spectral
sequences of \cite[(3.2.5)]{Kat70}, which these complexes compute \cite[Tag~012O]{Stacks}; on $E_1$ it is $\wedge^p(dg)$ tensored
with the base-change map.  As $d_1^{0,q}$ is the boundary map of $0\to\mathrm{gr}^1\to F^0/F^2\to\mathrm{gr}^0\to0$
\cite[Tag~012N]{Stacks}, this gives $\nabla'(g^*m)=(dg\otimes g^*)(\nabla m)$ for every local section $m$ of $H^q_\dR(X/S)$.
The sheaves $R^qf_*\Omega^p_{X/S}$ and $H^q_\dR(X/S)$ are locally free \cite[Thm.~5.5(i), (ii)]{Del68}, so the formation of
$H^q_\dR(X/S)$ commutes with base change \cite[(8.3)]{Kat70}; by the Leibniz rule, the base-change isomorphism carries $g^*\nabla$
to $\nabla'$.  (ii) \emph{Reduction.}  Let $\theta$ be the difference of the analytified Gauss--Manin connection and the
connection of $R^qf_*\C\otimes\cO$ on $H^q_\dR(X/S)^{\mathrm{an}}$, an $\cO$-linear map to $H^q_\dR(X/S)^{\mathrm{an}}\otimes
\Omega^1$.  For $s\in S(\C)$ and $v\in T_sS$ choose a regular system of parameters $t_1,\dots,t_d$ at $s$ with $dt_i(v)=0$ for
$i\ge2$; near $s$, $C=V(t_2,\dots,t_d)$ is a smooth connected curve with $v\in T_sC$ \cite[Tags~00NQ, 038U, 038X]{Stacks}.  Both
connections pull back to the corresponding connections of $X\times_SC$, by (i) and because the comparison isomorphism (GAGA and
the relative Poincar\'e lemma) is natural in the base; by the case of curves they agree there, so $\theta(v)=0$.  Hence
$\theta=0$, $S^{\mathrm{an}}$ being reduced.

\smallskip
\noindent(AA) \emph{Artin approximation.}  Let $\Lambda$ be an excellent discrete valuation ring (we use
$\Lambda=\Z_{(p)}$).  A formally universal deformation of a polarized smooth projective variety $(X_0,\xi_0)$ over a finite extension $\kappa$ of
the residue field of $\Lambda$, with $H^0(X_0,T_{X_0})=0$, effective by Grothendieck's existence theorem, is the completion at
a closed point $b$ of a polarized family over a $\Lambda$-scheme $U$ of finite type \cite[Thm.~(1.10), Thm.~(1.12),
p.~26]{Art69}, \cite[Tag~07XB]{Stacks}, which is a versal deformation at every
finite type point of $U$ near $b$.  If moreover the base of the formally universal deformation is formally smooth over
$W(\kappa)$, of relative dimension $m$, then near $b$ the family is a universal deformation at every geometric point $\bar s$
of the special fibre of $U$ at which the polarized deformation functor of the fibre, on artinian $W(\kappa(\bar s))$-algebras,
is pro-representable with tangent space of dimension at least $m$.  (The family gives $x\colon U\to\mathcal P$, $\mathcal P$
the stack of polarized proper schemes over $\Lambda$, algebraic and locally of finite type \cite[Tags~0D4X, 0DPU]{Stacks}.  The
formally universal deformation is versal for $\mathcal P$: an automorphism of a polarized deformation over an artinian ring
$A$ that is the identity on $(X_0,\xi_0)$ is the identity on the scheme, $H^0(X_0,T_{X_0})$ being $0$, and a unit of $A$
congruent to $1$ on the line bundle, which lifts along every surjection of artinian rings.  So $x$ is smooth on a
neighbourhood $U'$ of $b$, and versal at the finite type points of $U'$ \cite[Tag~0DQZ]{Stacks}; so is its base change to
$W(\Omega)$, $\Omega$ algebraically closed, at the $\Omega$-points of the special fibre of $U'\otimes W(\Omega)$.  In the
second case $U$ is smooth over $\Lambda$ at $b$, its complete local ring there being $W(\kappa)[[t_1,\dots,t_m]]$ with
$\kappa$ perfect \cite[Tags~07NY, 038U, 038X, 01V9]{Stacks}; shrinking $U'$, it is smooth of relative dimension $m$, so at
an $\Omega$-point $\bar s$ of the special fibre of $U'\otimes W(\Omega)$ the cotangent space of that fibre has dimension $m$
\cite[Tags~02G1, 0B2E]{Stacks}.  By versality the complete local ring at $\bar s$ is a power series ring
$R_{\bar s}[[y_1,\dots,y_r]]$ over the ring $R_{\bar s}$ pro-representing the polarized deformation functor
\cite[Tags~06HK, 06HM, 06HL]{Stacks}, whose tangent space therefore has dimension $m-r$; if that is at least $m$, then $r=0$.)  This is the argument
of \cite[\S4.1, first paragraph]{Yan23}, which is written over $W(k)$; it applies verbatim over $\Z_{(p)}$.

\subsection{Rigidity over a residue disc}
\label{L0263}

In this subsection $k=\F_q$, $W=W(k)$, $K_0=W[1/p]$ and $R=W[[t_1,\dots,t_N]]$, as in
\S\ref{L0079}, except that an \emph{$\cO_L$-point} of $\Spf R$ is now a continuous $W$-algebra map
$y\colon R\to\cO_L$, with $L/K_0$ finite and with residue field $k_L$ finite over $k$, not necessarily equal to
$k$; put $W_L=W(k_L)$ and $L_0=W_L[1/p]\subset L$.  For a smooth proper formal family $\mathfrak Y$ over $\Spf R$
satisfying (Fr), in all degrees, let $\mathfrak Y_y=\mathfrak Y\mathbin{\widehat\times}_{R,y}\cO_L$, with
Berthelot--Ogus isomorphism $\mathrm{BO}_y\colon H\otimes_{R,y}L\to H_0\otimes_WW_L\otimes_{W_L}L$, through
$H^i_\cris(Y_0\otimes k_L/W_L)=H^i_\cris(Y_0/W)\otimes_WW_L$ (Fl); twists $(a)$ change none of the maps below.
For a tensor construction $T$ we write $\mathrm{BO}^T_y=T(\mathrm{BO}_y)$ and $\Theta^T_e=T(\Theta_e)$, $\Theta_e$
being the isomorphism of Theorem~\ref{L0085}.

\begin{lemma}\label{L0264}
Let $\mathfrak Y$ be a smooth proper formal family over $\Spf R$ satisfying \textup{(Fr)}, $e\ge1$, $k'$ a finite
extension of $k$, $W'=W(k')$, $R'=W'[[t_1,\dots,t_N]]$ and $\mathfrak Y'=\mathfrak Y\mathbin{\widehat\otimes}_WW'$.
Then $\mathfrak Y'$ satisfies \textup{(Fr)}, the ring $D_e$ of Lemma~\textup{\ref{L0080}} for $W'$ is
$D_e\mathbin{\widehat\otimes}_WW'$, and the isomorphism $\Theta_e$ of $\mathfrak Y'$ is $\Theta_e\otimes_WW'$,
under $H_0(\mathfrak Y')=H_0\otimes_WW'$.
\end{lemma}

\begin{proof}
The crystalline cohomology of $Y_0\otimes k'$ over $W'$ is $H^j_\cris(Y_0/W)\otimes_WW'$ by (Fl), hence free; the
de~Rham cohomology of the truncations of $\mathfrak Y'$ is that of $\mathfrak Y$ tensored with $W'$, by the base
change of de~Rham cohomology under (Fr) (the paragraph before Lemma~\ref{L0082}); so $\mathfrak Y'$
satisfies (Fr).  The algebra $D_e^{\mathrm{alg}}$ is free over $W$ on the $t^rs^{[m]}$, so
$D_e^{\mathrm{alg}}\otimes_WW'$ is the algebra $D_e^{\mathrm{alg}}$ for $W'$, and $p$-adic completion commutes with
the finite free extension $W\to W'$.  The Gauss--Manin connection of $\mathfrak Y'$ is the base change of that
of $\mathfrak Y$ (Lemma~\ref{L0081}, applied to $R/\mathfrak m^M\to R'/\mathfrak m^M$, for which
$dt_i\mapsto dt_i$), so $\Theta_e\otimes_WW'$ is horizontal in the sense of Theorem~\ref{L0085}(1).  At the
$W'$-point $0$ it is $\mathrm{BO}_0\otimes_WW'$, the classical identification for $\mathfrak Y_0\otimes_WW'$
\cite[(2.6)(ii), (2.7)]{BO83} (Lemma~\ref{L0052}).  By the uniqueness in Theorem~\ref{L0085} it is
the isomorphism $\Theta_e$ of $\mathfrak Y'$.
\end{proof}

\begin{lemma}\label{L0265}
Let $\mathfrak Y$ be a smooth proper formal family over $\Spf R$ satisfying \textup{(Fr)}, $T$ a tensor
construction on the de~Rham cohomology groups $H=H^i_\dR(\mathfrak Y/R)$ of finitely many degrees $i$, and
$\pi$ an idempotent endomorphism of $T(H)[1/p]$ horizontal for the Gauss--Manin connection.  There is a unique
$K_0$-linear idempotent endomorphism $\pi_{\cris,0}$ of $T(H_0)[1/p]$ such that
\[
  \mathrm{BO}^T_y\circ\pi_y\circ(\mathrm{BO}^T_y)^{-1}=\pi_{\cris,0}\otimes_{K_0}L
\]
for every $\cO_L$-point $y$ of $\Spf R$, of any ramification, where $\pi_y=y^*\pi$.
\end{lemma}

\begin{proof}
First let $k_L=k$, and fix $e\ge e(L)$.  The map $\Theta^T_e$ is horizontal, being a tensor construction on the
horizontal isomorphisms $\Theta_e$ (Theorem~\ref{L0085}(1)), and $\pi\otimes1$ is horizontal by
hypothesis; so $\Pi=\Theta^T_e\circ(\pi\otimes1)\circ(\Theta^T_e)^{-1}$ is an idempotent of
$\End(T(H_0))\otimes_WD_e[1/p]$ horizontal for $1\otimes d$.  Its matrix entries in a $W$-basis of $T(H_0)$,
which is free, are horizontal elements of $D_e[1/p]$, hence lie in $K_0$ (Lemma~\ref{L0080}(4)):
$\Pi=\pi_{\cris,0}\otimes1$ with $\pi_{\cris,0}$ a $K_0$-linear idempotent.  Evaluation along the
PD-morphism $y_D$ (Lemma~\ref{L0080}(5)) carries $\Theta^T_e$ to $\mathrm{BO}^T_y$
(Theorem~\ref{L0085}(3)) and $\pi\otimes1$ to $\pi_y$, since $y_D$ extends $y$; this gives the display.
For $e'\ge e$, $\Theta_e$ is the base change of $\Theta_{e'}$ (Theorem~\ref{L0085}), so the constant
obtained from $e'$ is the one obtained from $e$, and $\pi_{\cris,0}$ does not depend on $e$.  If $k_L\ne k$, apply
the case just proved to the base change of $\mathfrak Y$ to $W_L$: by Lemma~\ref{L0264} its constant is
$\pi_{\cris,0}\otimes_WW_L$.  The idempotent $\pi_{\cris,0}$ is unique because it is determined by its
$L$-linear extension.
\end{proof}

\begin{proposition}\label{L0266}
Let $\mathfrak X_R$ be a smooth proper formal family over $\Spf R$ and $\mathcal A_R$ a formal abelian scheme over
$\Spf R$, both satisfying \textup{(Fr)} in all degrees, with closed fibres $X_0$ and $\mathcal A_0$.  Let $i$ be an
integer, $T$ a tensor construction, $\pi^X$ and $\pi^A$ idempotent endomorphisms of $H^i_\dR(\mathfrak X_R/R)[1/p]$ and of
$T(H^1_\dR(\mathcal A_R/R))[1/p]$, horizontal for the Gauss--Manin connections, with images $N_\dR$ and $M_\dR$,
and $\alpha\colon M_\dR\to N_\dR$ a horizontal $R[1/p]$-linear isomorphism.
\begin{enumerate}[label=(\arabic*)]
\item There are $K_0$-subspaces $M_{\cris,0}\subset T(H^1_\cris(\mathcal A_0/W))[1/p]$ and $N_{\cris,0}\subset
  H^i_\cris(X_0/W)[1/p]$ and a $K_0$-linear isomorphism $\Psi_0\colon M_{\cris,0}\to N_{\cris,0}$ such that, for
  every $\cO_L$-point $y$ of $\Spf R$, of any ramification,
  $\mathrm{BO}^T_{\mathcal A,y}(M_{\dR,y}\otimes L)=M_{\cris,0}\otimes_{K_0}L$,
  $\mathrm{BO}_{\mathfrak X,y}(N_{\dR,y}\otimes L)=N_{\cris,0}\otimes_{K_0}L$, and
  \begin{equation}\label{L0267}
    \mathrm{BO}_{\mathfrak X,y}\circ\alpha_y\circ(\mathrm{BO}^T_{\mathcal A,y})^{-1}=\Psi_0\otimes_{K_0}L
    \qquad\text{on }M_{\cris,0}\otimes_{K_0}L.
  \end{equation}
\end{enumerate}
Call an $\cO_L$-point $y$ \emph{algebraic and motivated} if there are a number field $F_y\subset k_0$ whose closure
in $\Cp$ is $L$, a smooth projective variety $X_y$ over $F_y$ such that $\mathfrak X_R\mathbin{\widehat\times}_{R,y}
\cO_L$ is the formal completion of a smooth proper model of $X_{y,L}$ over $\cO_L$ (a scheme, or an algebraic
space with scheme fibres), an abelian variety $A_y$ over $F_y$ such that $\mathcal A_R\mathbin{\widehat\times}_{R,y}
\cO_L$ is the completion of an abelian scheme model of $A_{y,L}$, motivated projectors over $F_y$ with de~Rham
realizations $\pi^X_y$ and $\pi^A_y$, cutting out $N_y\subset h^i(X_y)$ and $M_y\subset T(h^1(A_y))$, and a motivated
isomorphism $u_y\colon N_y\to M_y$ defined over $F_y$ with $u_{y,\dR}=\alpha_y^{-1}$.
\begin{enumerate}[label=(\arabic*),resume]
\item For every algebraic and motivated $y$, $H_\cris(N_y)=N_{\cris,0}\otimes_{K_0}L_0$,
  $H_\cris(M_y)=M_{\cris,0}\otimes_{K_0}L_0$, and the map $u_\cris(y)$ of
  Corollary~\textup{\ref{L0025}} for $u_y$ is $\Psi_0^{-1}\otimes_{K_0}L_0$.  If an algebraic and
  motivated point exists, $\Psi_0$ is Frobenius-equivariant.
\item Let $y$, $y'$ be algebraic and motivated, and assume \textup{(A1)}, \textup{(A3$'$)} and \textup{(A4)} for
  $A_y$ and for $A_{y'}$, each with its model over the ring of integers of the completion of its field.  Then
  $\mathrm{sp}\,M_y=\mathrm{sp}\,M_{y'}$ in the category $\mathcal C_0$ of $\mathcal A_0$, and for every tensor
  construction $T'$ the abelian markings $u_\cris(y)^{-1}\fS_{T'}(M_y)$ and $u_\cris(y')^{-1}\fS_{T'}(M_{y'})$ of
  $N_y$ and $N_{y'}$ are the same $\Q$-subspace of $T'(N_{\cris,0})\otimes_{K_0}\Cp$.
\item In the situation of \textup{(3)}, let $c\in T'(N_{\cris,0})\otimes_{K_0}L'_0$ for a finite unramified
  extension $L'_0$ of $K_0$, and suppose that there is a Hodge class $c'$ in $T'(N_{y'})$ with
  $\mathrm{BO}_{\mathfrak X,y'}(c'_\dR)=c$.  Then $c$ lies in the abelian marking $u_\cris(y)^{-1}\fS_{T'}(M_y)$ of
  $N_y$.  If moreover \textup{(A1)--(A4)} hold for $A_y$, then $c$ is a $k_0$-marking of $N_y$ and
  $\mathrm{Gen}(N_y,c)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Apply Lemma~\ref{L0265} to $\mathcal A_R$ with the construction $T$ and to $\mathfrak X_R$ in degree
$i$; let $\pi^A_{\cris,0}$, $\pi^X_{\cris,0}$ be the constants and $M_{\cris,0}$, $N_{\cris,0}$ their images.  The
first two identities are the conclusion of the lemma.  Fix $e\ge1$.  By the lemma, $\Theta^T_e$ carries
$M_\dR\otimes_RD_e[1/p]$ onto $M_{\cris,0}\otimes_{K_0}D_e[1/p]$ and $\Theta_e$ carries $N_\dR\otimes_RD_e[1/p]$
onto $N_{\cris,0}\otimes_{K_0}D_e[1/p]$, so
\[
  \Psi=\Theta_e\circ(\alpha\otimes1)\circ(\Theta^T_e)^{-1}\colon M_{\cris,0}\otimes_{K_0}D_e[1/p]\to
  N_{\cris,0}\otimes_{K_0}D_e[1/p]
\]
is defined.  It is horizontal for the trivial connections $1\otimes d$, because $\alpha$ and the maps $\Theta$ are
horizontal; so its matrix entries in $K_0$-bases are constants (Lemma~\ref{L0080}(4)), and
$\Psi=\Psi_0\otimes1$ with $\Psi_0$ $K_0$-linear.  It is an isomorphism, since $\Psi$ is.  Evaluating along $y_D$
for $e(L)\le e$ gives \eqref{L0267} (Theorem~\ref{L0085}(3)).  As in the proof of
Lemma~\ref{L0265}, $\Psi_0$ does not depend on $e$, and for $k_L\ne k$ the constant over $W_L$ is
$\Psi_0\otimes_WW_L$ (Lemma~\ref{L0264}); so \eqref{L0267} holds at every $\cO_L$-point.

(2) Let $y$ be algebraic and motivated.  By Definition~\ref{L0024} and the geometric identification after it,
applied to the model of $X_{y,L}$ (with Lemma~\ref{L0048} if it is an algebraic space), $H_\cris(N_y)$ is
the image of the crystalline realization $\pi^X_\cris$ of the motivated projector, acting on
$H^i_\cris(X_0/W_L)[1/p]=H^i_\cris(X_0/W)[1/p]\otimes_{K_0}L_0$; by Theorem~\ref{L0022},
$\mathrm{BO}_{\mathfrak X,y}(\pi^X_{y})=\pi^X_\cris\otimes1$, and by Lemma~\ref{L0265} the left side is
$\pi^X_{\cris,0}\otimes L$, so $\pi^X_\cris=\pi^X_{\cris,0}\otimes L_0$ and $H_\cris(N_y)=N_{\cris,0}\otimes L_0$.
The same argument applies to $M_y$, with the Berthelot--Ogus isomorphism of $T(h^1(A_y))$ induced by that of
$h^1(A_y)$, which is legitimate because $\mathrm{BO}$ is compatible with cup products and the K\"unneth formula
((cris)(b), (c), (dR)(b); as in the proof of Theorem~\ref{L0044}(a)).  By
Corollary~\ref{L0025}, $(u_\cris(y)\otimes L)\circ\mathrm{BO}_{\mathfrak X,y}=\mathrm{BO}^T_{\mathcal
A,y}\circ u_{y,\dR}$ on $N_{\dR,y}\otimes L$, and $u_{y,\dR}=\alpha_y^{-1}$; with \eqref{L0267},
$u_\cris(y)\otimes_{L_0}L=(\Psi_0\otimes L)^{-1}$.  Two $L_0$-linear maps with the same $L$-linear extension are
equal, so $u_\cris(y)=\Psi_0^{-1}\otimes L_0$.  Since $u_\cris(y)$ is Frobenius-equivariant
(Corollary~\ref{L0025}), so is $\Psi_0$, the Frobenius of $N_{\cris,0}\otimes L_0$ and of
$M_{\cris,0}\otimes L_0$ being the base change of that over $K_0$ (Fl).

(3) The projector $\pi^A_y$ is the de~Rham realization of a motivated, hence Hodge, class $e_y$ on a power of
$A_y$ ((Mot)(i)).  By (A4) for $A_y$ it specializes to a morphism $e_{0,y}$ of $\mathcal C_0$ with
$\omega_\cris(e_{0,y})=\mathrm{BO}^T_{\mathcal A,y}(\pi^A_y)=\pi^A_{\cris,0}\otimes L_0$, by
Lemma~\ref{L0265}; and $\mathrm{sp}\,M_y$ is its image.  The category $\mathcal C_0$ of (A1) for $A_y$ is
defined from the reduction $\mathcal A_0$, which is the same for $y$ and $y'$, and $\omega_\cris$ is faithful on it
(A3$'$).  So $e_{0,y}=e_{0,y'}$ and $\mathrm{sp}\,M_y=\mathrm{sp}\,M_{y'}$.  By (2),
$u_\cris(y)^{-1}\fS_{T'}(M_y)=T'(\Psi_0)\bigl(\omega_\cris\Hom_{\mathcal C_0}(\mathbf 1,T'(\mathrm{sp}\,M_y))\bigr)$,
which does not involve $y$.

(4) The class $c'$ is motivated: $T'(u_{y'})(c')$ is a Hodge class in a tensor construction on $h^1(A_{y'})$,
hence motivated ((Mot)(i)), and $u_{y'}$ is motivated; so $c'_\dR$ is defined.  By (A4) for $A_{y'}$, the class
$T'(u_{y'})(c')$ specializes to a morphism $s\colon\mathbf 1\to T'(T(h^1(\mathcal A_0)))$ of $\mathcal C_0$ with
\[
  \omega_\cris(s)=\mathrm{BO}_{\mathcal A,y'}\bigl(T'(u_{y',\dR})(c'_\dR)\bigr)=T'(u_\cris(y'))
  \bigl(\mathrm{BO}_{\mathfrak X,y'}(c'_\dR)\bigr)=T'(\Psi_0)^{-1}(c),
\]
by Corollary~\ref{L0025}, as a tensor functor, and (2).  Its crystalline realization lies in the
image of $T'(\pi^A_{\cris,0})$, so $T'(e_{0,y'})\circ s=s$ by faithfulness (A3$'$): $s$ is a morphism $\mathbf
1\to T'(\mathrm{sp}\,M_{y'})$.  Hence $c=T'(\Psi_0)(\omega_\cris(s))$ lies in the abelian marking of $N_{y'}$, which
is that of $N_y$ by (3).  The last sentence is Theorem~\ref{L0040}(1), (3) for $A_y$, applied to
$N_y\cong M_y$.
\end{proof}

\subsection{Period charts}
\label{L0268}

\begin{definition}\label{L0269}
A \emph{period chart} at $p$ consists of the following data (C1)--(C5).
\begin{enumerate}[label=(C\arabic*)]
\item \emph{The Shimura side.}  A $\Z_{(p)}$-scheme $\mathcal S$, flat and locally of finite type, with an abelian
  scheme $\mathcal A\to\mathcal S$.  Write $H_B$ (on $\mathcal S_\C^{\mathrm{an}}$), $H_\ell$ ($\ell\ne p$), $H_\dR$ and
  $H_\cris$ for the first cohomology of $\mathcal A$ in these theories.  There are idempotent endomorphisms $\pi_B$ of
  $\End(H_B)\otimes\Q$ on $\mathcal S^{\mathrm{an}}_\C$, $\pi_\ell$ of $\End(H_\ell)\otimes\Q$ on $\mathcal S$ for every
  $\ell\ne p$, and $\pi_\dR$ of $\End(H_\dR)\otimes\Q$ on $\mathcal S$, horizontal for the Gauss--Manin connection,
  such that:
  \begin{enumerate}[label=(S\arabic*)]
  \item at every complex point $s$, $\pi_{B,s}$, $\pi_{\ell,s}$ and $\pi_{\dR,s}$ are the realizations of one Hodge
    class on a power of $\mathcal A_s$ (an endomorphism of the Hodge structure $\End(H^1(\mathcal A_s))$, a correspondence
    on $\mathcal A_s\times\mathcal A_s$);
  \item \emph{special endomorphisms.}  Put $L_*=\pi_*(\End(H_*)\otimes\Q)$.  For a point $s$ of $\mathcal S$ with values in
    a finite field $\kappa$ at which $\mathcal S$ is smooth over $\Z_{(p)}$, let $L_{\cris,s}\subset\End(H^1_\cris(\mathcal
    A_s/W(\kappa)))[1/p]$ be the image of the idempotent $\pi_{\cris,0}$ of Lemma~\textup{\ref{L0265}} for the
    pull-back of $\mathcal A$ and of $\pi_\dR$ to the complete local ring of $\mathcal S\otimes W(\kappa)$ at $s$, which is
    isomorphic to $W(\kappa)[[t_1,\dots,t_N]]$; so $\mathrm{BO}_{\tilde s}(L_{\dR,\tilde s}\otimes E)=L_{\cris,s}\otimes E$
    at every $\cO_E$-point $\tilde s$ of $\mathcal S$ through $s$, of any ramification.  An element $f\in\End(\mathcal
    A_s)\otimes\Q$ is \emph{special} if $f_\ell\in L_{\ell,s}$ for every $\ell\ne p$ and $f_\cris\in L_{\cris,s}$; these form
    a $\Q$-space $\operatorname{LEnd}(\mathcal A_s)_\Q$, and $\operatorname{LEnd}(\mathcal A_s\otimes\Fpbar)_\Q$ is the
    union of the $\operatorname{LEnd}(\mathcal A_s\otimes\kappa')_\Q$ over the finite extensions $\kappa'$ of $\kappa$ (these are compatible:
    $L_{\cris,s\otimes\kappa''}=L_{\cris,s\otimes\kappa'}\otimes_{W(\kappa')}W(\kappa'')$ by Lemma~\textup{\ref{L0264}});
  \item \emph{the special divisors are flat.}  For every point $s$ with values in a finite field at which $\mathcal S$ is
    smooth over $\Z_{(p)}$, and every $f\in\operatorname{LEnd}(\mathcal A_s)_\Q$, there are an integer $N\ge1$, a number
    field $F'\subset k_0$, a finite extension $E$ of $\Qp$ in $\Cp$ containing the closure of $F'$, and an
    $\cO_E$-point $s_E$ of $\mathcal S$ through $s$, after a finite extension of the residue field, whose generic point
    factors through an $F'$-point of $\mathcal S$, such that $Nf$ lifts to an endomorphism $f_E$ of $\mathcal A_{s_E}$
    whose Betti realization lies in $L_B$.
  \end{enumerate}
\item \emph{The geometric side.}  A $\Z_{(p)}$-scheme $S$, locally of finite type; a smooth proper morphism of
  algebraic spaces $f\colon\mathcal X\to S$ of relative dimension $d\ge2$ whose fibres over field-valued points are
  projective schemes; and a section $\xi$ of $\Pic_{\mathcal X/S}$ over $S$, such that:
  \begin{enumerate}[label=(\roman*)]
  \item[(Big)] $\xi^d\ne0$ on the fibres;
  \item[(Lf)] for every point $t$ of $S_\Q$, the Lefschetz form $\langle\,,\rangle_\xi$ on $H^2_\dR(\mathcal X_t)(1)$ is
    nondegenerate;
  \item[(Fr)] for every closed point $s$ of $S\otimes\F_p$, the formal completion of $\mathcal X$ along its fibre at
    $s$, over the complete local ring of $S\otimes W(\kappa(s))$ at $s$, satisfies (Fr) in all degrees.
  \end{enumerate}
  In each realization $P_*$ is the kernel of $x\mapsto\langle x,c_1(\xi)\rangle_\xi$ on $H^2_*(\mathcal X/S)(1)$.
\item \emph{The period morphism.}  An \'etale morphism $\rho\colon S\to\mathcal S$ of $\Z_{(p)}$-schemes.
\item \emph{The comparison.}  Isomorphisms $\alpha_B\colon\rho^*L_B\to P_B$ of $\Q$-variations of Hodge structure on
  $S^{\mathrm{an}}_\C$; $\alpha_\ell\colon\rho^*L_\ell\to P_\ell$ of lisse $\Q_\ell$-sheaves on $S$, for every $\ell\ne p$;
  and $\alpha_\dR\colon\rho^*L_\dR\to P_\dR\otimes\Q$ of vector bundles on $S$ up to isogeny; over $S_\C$, $\alpha_\ell$
  and $\alpha_\dR$ are $\alpha_B\otimes\Q_\ell$ and $\alpha_B\otimes\cO$ under the comparison isomorphisms.
\item \emph{Motivated.}  For every algebraically closed field $k'\subset\C$ and every $t\in S(k')$, $\alpha_{B,t}^{-1}$ is
  the Betti realization of a motivated morphism $u_t\colon P(\mathcal X_t)\to\End(h^1(\mathcal A_{\rho(t)}))$ of
  Andr\'e motives over $k'$, where $P(\mathcal X_t)$ is the motive of \S\textup{\ref{L0261}} for $\xi_t$.
\end{enumerate}
\end{definition}

\emph{Remarks on the definition.}  (1) The truncations of the formal completion in (C2) are smooth proper
algebraic spaces over artinian local rings with scheme closed fibre, hence schemes, a thickening of algebraic spaces
whose closed subspace is a scheme being a scheme \cite[Tag~05ZR]{Stacks}; cf.\ \cite[\S11.2]{IIK21}; so
that completion is a smooth proper formal family of schemes, and the Berthelot--Ogus isomorphism of a fibre of
$\mathcal X$ over an $\cO_L$-point is that of its completion, as in (Sp).  (2) Condition (C2) holds if $\xi$ is
relatively ample, by hard Lefschetz and Poincar\'e duality (W); if $d=2$ and $\xi^2\ne0$, the Lefschetz form being
the cup product; and if the fibres are of K3$^{[n]}$ type and $q(\xi)\ne0$, since on $c_1(\xi)^\perp$ the Lefschetz
form is a nonzero multiple of $q(\xi)^{n-1}q$ \cite[Lemma~2.1.1(2), (2.1.2)]{Yan23}.  (3) By (Big),
$H^2_*(\mathcal X/S)(1)=\langle c_1(\xi)\rangle\oplus P_*$, and by (Lf) the form is nondegenerate on $P_*$ at every
point of characteristic~$0$.  (4) $\alpha_\dR$ is horizontal for the Gauss--Manin connections over the largest open subscheme $S^\circ$ of $S$ whose generic
fibre is smooth over $\Q$, which contains every point at which $S$ is smooth over $\Z_{(p)}$: over $S^\circ_\C$, a smooth complex
variety, it is
$\alpha_B\otimes\cO$, which is flat for the connection of $R^2f_*\C\otimes\cO$, and the algebraic Gauss--Manin
connection analytifies to that connection (GM); hence $\alpha_\dR$ is horizontal over $S^\circ_\Q$, and so over $S^\circ$ ($\alpha_\dR$ being a map up to isogeny,
its horizontality is decided on $S^\circ_\Q$), which is flat over $\Z_{(p)}$ by (C1) and (C3).  (5) No isometry condition is put on $\alpha$.  The twists are
normalized so that $L_*$ has weight $0$ and $P_*\subset H^2(1)$; the sources write $\alpha$ as a map
$L(-1)\to P^2$, which is the same map.

\begin{theorem}\label{L0270}
Let $(\mathcal S,\mathcal A,\pi_*,S,\mathcal X,\xi,\rho,\alpha)$ be a period chart at $p$.  Let $F_1\subset k_0$ be a
number field, $K=F_{1,v}$, of any ramification index $e$, and $y\in S(\cO_K)$ a point whose generic point factors
through an $F_1$-point of $S$.  Let $s_0\in S(\F_q)$ be its closed point, and assume
\begin{enumerate}
\item[(Sm)] $S$ is smooth over $\Z_{(p)}$ at $s_0$.
\end{enumerate}
Let $X$ be the base change to $k_0$ of the fibre of $\mathcal X$ at the generic point of $y$, with smooth proper
model $\mathfrak X=y^*\mathcal X$ over $\cO_K$ \textup{(}an algebraic space with scheme fibres; a projective scheme
when $\xi$ is relatively ample\textup{)} and special fibre $X_0$; let $A$ be the base change to $k_0$ of the
generic fibre of $\mathcal A_y=(\rho\circ y)^*\mathcal A$, with reduction $\mathcal A_0$.  Put $P=P(X)$, $r=\rank P$,
$P_\cris=P_\cris(\mathfrak X)$, $G_X=G_P$, $T_X$ the connected Frobenius torus of $P_\cris$, and $\overline
X_0=X_0\otimes\Fpbar$.
\begin{enumerate}[label=(\roman*)]
\item \emph{The avatar is unramified.}  $A$ has good reduction over $\cO_K$, with model $\mathcal A_y$.  After a
  $v$-unramified enlargement of $F_1$, the motivated morphism $u$ of \textup{(C5)} at the point of $S(k_0)$ given by
  $y$ is defined over $F_1$ and is an isomorphism of $P$ onto $M=\pi(\End h^1(A))\in\langle h^1(A)\rangle$, and $G_X$
  is identified with $G_M=\rho_M(G_A)$.  If \textup{(A1)--(A4)} hold for $A$, with the model $\mathcal A_y$, then
  statements \textup{(1)--(3)} of Theorem~\textup{\ref{L0040}} hold for $P$ through $u$, and for
  $h^2(X)(1)=\mathbf 1\cdot c_1(\xi)\oplus P$; the group $H_X=\rho_M(H_A)$ corresponds to $T_X$, and the readings of
  $\fS_X=u_\cris^{-1}\fS(M)$ generate over $k_0$ a field of transcendence degree $\dim G_X-\dim T_X$.
\item \emph{Rigidity.}  Let $R$ be the complete local ring of $S\otimes_{\Z_{(p)}}W$ at $s_0$, and $\Psi_0=:
  \alpha_{\cris,s_0}\colon L_{\cris,\rho(s_0)}\to P_\cris$ the isomorphism of Proposition~\textup{\ref{L0266}} for
  the pull-backs of $\mathcal X$ and $\mathcal A$ to $\Spf R$, $\pi_\xi$, $\rho^*\pi_\dR$ and $\rho^*\alpha_\dR$.  Then
  $u_\cris=\alpha_{\cris,s_0}^{-1}$, and the same holds, after extending scalars to the residue field, at every
  $\cO_L$-point of $S$ through $s_0$, of any ramification, whose generic point factors through a point of $S$ over a
  number field.
\item \emph{Divisor classes and special endomorphisms.}  Assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and
  \textup{(A4$'$)} for $A$, with the model $\mathcal A_y$.  Then, in $P_\cris\otimes_{K_0}\Cp$,
  \[
    c_{1,\cris}\bigl(\operatorname{NS}(\overline X_0)_\Q\bigr)\cap P_\cris
    =\alpha_{\cris,s_0}\bigl(\omega_\cris(\operatorname{LEnd}(\mathcal A_0\otimes\Fpbar)_\Q)\bigr)
    =u_\cris^{-1}\bigl(\fS_{\mathrm{id}}(M)\bigr)=:\fS_{X,\mathrm{id}},
  \]
  and the $\Cp$-span of the crystalline Chern classes of the line bundles on $\overline X_0$ is the space of
  $T_X$-invariants of $H^2_\cris(X_0/W)(1)\otimes_{K_0}\Cp$.
\item \emph{The divisor form.}  Under the hypotheses of \textup{(iii)}, the crystalline Chern classes of the line
  bundles on $\overline X_0$ form a $k_0$-marking of $h^2(X)(1)$, and their readings in $H^2_\dR(X/k_0)(1)$, through
  $\mathrm{BO}_{\mathfrak X}$, generate over $k_0$ a field of transcendence degree
  \[
    \dim G_X-\dim\operatorname{Fix}_{G_X}(P^{T_X}).
  \]
  If $G_X$ is the special orthogonal group of the Lefschetz form on $P$ and $\bar\rho$ is the rank of
  $\operatorname{NS}(\overline X_0)$ modulo numerical equivalence, this is $r(\bar\rho-1)-\bar\rho(\bar\rho-1)/2$.
\end{enumerate}
\end{theorem}

The identification in (iii) is due to Madapusi Pera for K3 surfaces \cite[Thm.~4.17(4)]{MP15}, where it is stated
integrally and at every point of the moduli space, and to Yang for varieties of K3$^{[n]}$ type
\cite[Thm.~3.3.9(e)]{Yan23}; for cubic fourfolds it is \cite[Thm.~5.14(2)]{MP15}, which is given there with a sketch
of proof.  Statement (iii) is its rational form, at points satisfying (Sm).  The proof below contributes the
identity \eqref{L0267} and its use in Step~3, which identifies the crystalline class of the specialized line
bundle at an auxiliary lift that may be ramified, also when $e=1$; the lifting construction of Step~3 is that of
\cite{MP15} and \cite{Yan23}.  Step~4 replaces the joint lifts of a variety and a line bundle used in \cite{MP15}
and \cite[Prop.~4.1.3]{Yan23} by a duality argument, which uses (A3).  For the Kuga--Satake projector alone, the
independence of the lift in (S2) is \cite[Prop.~4.7(1)]{MP16}.

\begin{proof}[Proof of \textup{(i)}]
Since $\rho\circ y\in\mathcal S(\cO_K)$, $\mathcal A_y$ is an abelian scheme over $\cO_K$ with generic fibre $A_K$, and $A$
is defined over $F_1$ because the generic point of $y$ is.  By (C5) at the point of $S(k_0)$ given by $y$,
$\alpha_{B,y}^{-1}$ is the Betti realization of a motivated morphism $u\colon P\to\End(h^1(A))$.  The realizations
of a motivated cycle form an absolute Hodge cycle with the same Betti component ((Mot)(iii);
\cite[Prop.~2.5.1]{And96}), determined by it as in step (iv) of the proof of Lemma~\ref{L0055}; with (C4)
this gives $u_\dR=\alpha_{\dR,y}^{-1}$ and $u_\ell=\alpha_{\ell,y}^{-1}$.  By (S1), $\pi_{B,\rho(y)}$ is a Hodge class,
motivated by (Mot)(i), so $M=\pi(\End h^1(A))$ is an object of $\langle h^1(A)\rangle$ with Betti realization
$L_{B,\rho(y)}$, and $u$ is an isomorphism $P\to M$ because $\alpha_B$ is an isomorphism onto $P_B$.  The motive
$P$ is a summand of $h^2(X)(1)$ cut out by the algebraic projector $\pi_\xi$, and $\End(h^1(A))$ a summand of
$h^2(A\times A)(1)$ cut out by an algebraic projector, so $u$ is a motivated cycle on $X\times A\times A$, which has
the smooth proper model $\mathfrak X\times\mathcal A_y\times\mathcal A_y$ over $\cO_K$; by
Lemma~\ref{L0051}(1), whose proof uses only smooth and proper base change, available for algebraic spaces
(\cite[Tag~0DG2]{Stacks}; \cite[Thm.~0.1.1, Cor.~0.1.5]{LZ14}), $u$ is defined over a $v$-unramified enlargement
of $F_1$, which we rename $F_1$.  The group $G_M$ is $\rho_M(G_A)$, and $G_X=u_\dR^{-1}G_Mu_\dR$ since $u$ is an
isomorphism of motives.  Assume (A1)--(A4) for $A$.  Theorem~\ref{L0040}(1)--(3) applies to $M$ and to
$u\colon P\to M$, with Lemma~\ref{L0048} if $\mathfrak X$ is an algebraic space; and to
$h^2(X)(1)=\mathbf 1\cdot c_1(\xi)\oplus P$, the first summand contributing the $G_{h^2(X)(1)}$-fixed
$k_0$-rational vector $c_{1,\dR}(\xi)$, which changes neither orbits nor their genericity.  The map $u_\cris$ is
Frobenius-equivariant (Corollary~\ref{L0025}), so by the argument of the proof of
Theorem~\ref{L0044}(c), $H_X=\rho_M(H_A)$ corresponds to $T_X$ under $\theta$ and $u_\cris$, and the
transcendence degree is $\dim G_X-\dim T_X$.  Statement (Sm) was not used.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}]
By (Sm), $R\cong W[[t_1,\dots,t_N]]$.  Let $\mathfrak X_R$ be the formal completion of $\mathcal X$ along its fibre at
$s_0$, over $\Spf R$, a smooth proper formal family of schemes satisfying (Fr) in all degrees ((C2), with Lemma~\ref{L0264} for the extension from $W(\kappa(s_0))$ to $W$) and
Remark~(1)
after Definition~\ref{L0269}; and $\mathcal A_R$ the pull-back of $\mathcal A$ along $\rho$, which satisfies (Fr),
its de~Rham cohomology being the exterior algebra on $H^1_\dR$ (as in the \emph{Setting} of the proof of
Theorem~\ref{L0086}).  Take $i=2$, $T=\End$, $\pi^X=\pi_\xi$, which is horizontal because $c_{1,\dR}(\xi)$, the cup
product and the trace are, with image $P_\dR$; $\pi^A=\rho^*\pi_\dR$, horizontal by (C1), with image $\rho^*L_\dR$; and
$\alpha=\rho^*\alpha_\dR$ over $R[1/p]$, horizontal by Remark~(4) after Definition~\ref{L0269}, $s_0$ lying in $S^\circ$ by (Sm).
Proposition~\ref{L0266}(1) gives $\Psi_0\colon M_{\cris,0}\to N_{\cris,0}$.  Since $\rho$ is \'etale, $R$ is also the
complete local ring of $\mathcal S\otimes W$ at the point given by the $\F_q$-valued point $\rho(s_0)$; so $\mathcal S$ is
smooth over $\Z_{(p)}$ at $\rho(s_0)$, (S2) applies to $\rho(s_0)$ with $\kappa=\F_q$, and
$M_{\cris,0}=L_{\cris,\rho(s_0)}$ is the space of (S2) (Lemma~\ref{L0265}, whose constant is unique).  The
constant $\pi^X_{\cris,0}$ is the orthogonal projector of the crystalline Lefschetz form along
$c_{1,\cris}(\xi_0)=\mathrm{BO}(c_{1,\dR}(\xi))$, since $\mathrm{BO}$ carries cup products, traces and $c_1(\xi)$ to
their crystalline counterparts (\S\ref{L0261}); so $N_{\cris,0}=P_\cris$.  An $\cO_L$-point $y'$ of $S$
through $s_0$ whose generic point factors through a point of $S$ over a number field $F_{y'}$, after a
$v$-unramified enlargement as in (i), is an $\cO_L$-point of $\Spf R$ which is algebraic and motivated in the sense
of Proposition~\ref{L0266}: $\pi_\xi$ is algebraic, $\pi^A_{y'}$ is the de~Rham component of a Hodge class (S1),
hence of a motivated projector (Mot)(i), and $\alpha_{y'}^{-1}$ is the de~Rham realization of the motivated $u_{y'}$
of (C5), as in (i).  Proposition~\ref{L0266}(2) gives $u_\cris(y')=\alpha_{\cris,s_0}^{-1}\otimes L_0$; for
$y'=y$ this is $u_\cris=\alpha_{\cris,s_0}^{-1}$.
\end{proof}

\begin{proof}[Proof of \textup{(iii)}]
Whenever needed, the residue field is enlarged by a $v$-unramified enlargement of $F_1$
(Lemma~\ref{L0051}(3)); markings and readings do not change (Lemma~\ref{L0052}).

\emph{Step 1: endomorphisms.}  $\Hom_{\mathcal C_0(A)}(\mathbf 1,\End(h^1(\mathcal A_0)))=\End^0(\mathcal
A_0\otimes\Fpbar)$.  This is Step~(2a) of the proof of Theorem~\ref{L0061}(1), whose argument concerns the
reduction alone and uses (A1), (A3), (T), (T$'$) and (KM); it applies verbatim to $A$ and $\mathcal A_0$.

\emph{Step 2: the degree-one abelian marking.}  Let $\epsilon$ be the Hodge class on a power of $A$ with de~Rham component
$\pi_{\dR,\rho(y)}$ (S1), and $\epsilon_0=\mathrm{sp}(\epsilon)$, a morphism of $\mathcal C_0(A)$, by (A4).  By (A4),
Lemma~\ref{L0265} and (S2), $\omega_\cris(\epsilon_0)=\mathrm{BO}_{\mathcal A_y}(\pi_{\dR,\rho(y)})$ is the
idempotent $\pi_{\cris,0}$ with image $L_{\cris,\rho(s_0)}$.  By (A4$'$), the $\ell$-adic realization of $\epsilon_0$ is the
specialization of $\pi_{\ell,\rho(y)}$, which is $\pi_{\ell,\rho(s_0)}$ since $\pi_\ell$ is a section over $\mathcal S$; its
image is $L_{\ell,\rho(s_0)}$.  By Step~1, $\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$ is the space of $f\in\End^0(\mathcal
A_0\otimes\Fpbar)$ with $\epsilon_0\circ f=f$.  By (A3$'$) the crystalline and the $\ell$-adic realizations are faithful,
so $\epsilon_0f=f$ holds if and only if $f_\cris\in L_{\cris,\rho(s_0)}$, and it implies $f_\ell\in L_{\ell,\rho(s_0)}$ for every
$\ell\ne p$.  Hence $\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)=\operatorname{LEnd}(\mathcal A_0\otimes\Fpbar)_\Q$ and
$\fS_{\mathrm{id}}(M)=\omega_\cris(\operatorname{LEnd}(\mathcal A_0\otimes\Fpbar)_\Q)$.  Put
\[
  W_\Q=\alpha_{\cris,s_0}\bigl(\omega_\cris(\operatorname{LEnd}(\mathcal A_0\otimes\Fpbar)_\Q)\bigr)
  =u_\cris^{-1}\bigl(\fS_{\mathrm{id}}(M)\bigr)\subset P_\cris\otimes_{K_0}\Cp,
\]
the second equality being (ii).  By Lemma~\ref{L0039}(ii), which uses (A3), and the Frobenius-equivariance
of $u_\cris$, $W_\Q\otimes_\Q\Cp$ maps isomorphically onto the space $(P_\cris\otimes\Cp)^{T_X}$ of $T_X$-invariants.

\emph{Step 3: every special endomorphism gives a divisor class.}  Let $f\in\operatorname{LEnd}(\mathcal A_0)_\Q$,
after enlarging the residue field.  By (S3) there are $N\ge1$, $F'\subset k_0$, $E$, an $\cO_E$-point $s_E$ of
$\mathcal S$ through $\rho(s_0)$ whose generic point factors through an $F'$-point, and an endomorphism $f_E$ of $\mathcal
A_{s_E}$ lifting $Nf$, with Betti realization in $L_B$.
\begin{itemize}
\item \emph{A lift of $X_0$.}  Since $\rho$ is \'etale (C3) and $\cO_E$ is henselian, there is a unique $t_E\in S(\cO_E)$
  through $s_0$ with $\rho\circ t_E=s_E$, after enlarging the residue field of $E$ to contain that of $s_0$.  Its
  generic point lies over an $F'$-point of $\mathcal S$; the fibre of the \'etale map $S_\Q\to\mathcal S_\Q$ over that
  point is a disjoint union of spectra of finite separable extensions, so the generic point of $t_E$ factors through a point of $S$ over a finite extension $F''$ of
  $F'$, which embeds in $k_0$ compatibly with $E\subset\Cp$, as in step (iii) of the proof of
  Lemma~\ref{L0055}.  Put $X'=\mathcal X_{t_E}$, a smooth proper model over $\cO_E$, in general over a
  ramified base, of a second lift of $X_0$, and $A'=\mathcal A_{s_E}$.
\item \emph{A line bundle on the lift.}  The Betti realization $f_{E,B}$ is a rational class of type $(0,0)$ in
  $L_{B,s_E}$, $f_E$ being an endomorphism.  By (C4), $\alpha_B(f_{E,B})$ is a rational class of type $(0,0)$ in the
  realization $P_B$ of $P(X'_{k_0})\subset H^2_B(X'_\C,\Q(1))$.  The fibre $X'_\C$ is a projective scheme, so by
  (LH) this class is the first Chern class of a $\Q$-divisor on $X'_\C$, hence on $X'_{k_0}$; after enlarging $F''$ and
  $E$ and multiplying $N$, it is $c_{1,B}(\zeta)$ for a line bundle $\zeta$ on the generic fibre of $X'$.  The model
  $X'$ is regular, so $\zeta$ extends to it (write $\zeta=\cO(D_1-D_2)$ with $D_i$ Weil divisors on the projective
  generic fibre and let $\overline D_i$ be their closures; on a regular algebraic space a Weil divisor is Cartier, since
  this is \'etale local, closures commute with \'etale base change, and a reduced pure codimension-one closed subscheme
  of a regular scheme is an effective Cartier divisor, the local rings being factorial \cite[Tags~0AG0,
  0BXH]{Stacks}; then $\cO(\overline D_1-\overline D_2)$ extends $\zeta$); let $\zeta_0$ be its restriction to $X_0$, over a finite extension of
  $\F_q$.
\item \emph{De~Rham.}  $c_{1,\dR}(\zeta)=\alpha_{\dR,t_E}(f_{E,\dR})$: after enlarging $F''$, every endomorphism of $A'$ over $E$ being
  defined over a number field, both sides are $F''$-rational and correspond to
  $c_{1,B}(\zeta)=\alpha_B(f_{E,B})$ under the de~Rham--Betti comparison, by (C4) and the compatibility of $c_1$ and
  of the realizations of an endomorphism with that comparison.
\item \emph{Crystalline.}  By (BO) and (Sp), $c_{1,\cris}(\zeta_0)=\mathrm{BO}_{X'}(c_{1,\dR}(\zeta))$.  By
  functoriality of $\mathrm{BO}$ for the endomorphism $f_E$ of the abelian scheme $\mathcal A_{s_E}$, whose special fibre
  is $Nf$ ((cris)(a), (c); (dR)(a)), $\mathrm{BO}_{\mathcal A_{s_E}}(f_{E,\dR})=N\,f_\cris$.  By \eqref{L0267} at the
  $\cO_E$-point $t_E$ of $\Spf R$, which may be ramified,
  \[
    c_{1,\cris}(\zeta_0)=\mathrm{BO}_{X'}\bigl(\alpha_{\dR,t_E}(f_{E,\dR})\bigr)=\alpha_{\cris,s_0}\bigl(\mathrm{BO}_{\mathcal
    A_{s_E}}(f_{E,\dR})\bigr)=N\,\alpha_{\cris,s_0}(f_\cris).
  \]
\end{itemize}
So $\alpha_{\cris,s_0}(f_\cris)=N^{-1}c_{1,\cris}(\zeta_0)$ lies in $c_{1,\cris}(\operatorname{NS}(\overline X_0)_\Q)\cap P_\cris$,
and $W_\Q\subset c_{1,\cris}(\operatorname{NS}(\overline X_0)_\Q)\cap P_\cris$.

\emph{Step 4: every primitive divisor class is one of these.}  Let $c\in c_{1,\cris}(\operatorname{NS}(\overline
X_0)_\Q)\cap P_\cris$.  It is the class of a $\Q$-divisor defined over some $\F_{q^m}$, so it is fixed by $\varphi_X^m$
(Lemma~\ref{L0058}(iii)), hence by the Zariski closure of the group generated by $\varphi_X^m$, whose
identity component is $T_X$.  So $c\in(P_\cris\otimes\Cp)^{T_X}=W_\Q\otimes\Cp$ (Step~2): $c=\sum_ia_iw_i$ with
$(w_i)$ a $\Q$-basis of $W_\Q$ and $a_i\in\Cp$.  The Lefschetz form on $P_\cris$ is nondegenerate: $\mathrm{BO}_{\mathfrak
X}$ carries the de~Rham Lefschetz form to the crystalline one (\S\ref{L0261}), and the de~Rham form is
nondegenerate on $P_\dR$ by (Lf).  It is invariant under $\varphi_X=q^{-1}\varphi^f$: the crystalline Frobenius is
compatible with cup products, $\varphi^f$ multiplies $c_{1,\cris}(\xi_0)$ by $q$ and the trace on
$H^{2d}_\cris$ by $q^d$ (Lemma~\ref{L0058}(iii)), so $\langle\varphi^fx,\varphi^fy\rangle_\xi=q^2\langle
x,y\rangle_\xi$ on $H^2$.  So $T_X$ preserves the form, the weight spaces $P_\lambda$, $P_\mu$ of $T_X$ are orthogonal
unless $\lambda+\mu=0$, and the form is nondegenerate on the weight-zero part $W_\Q\otimes\Cp$; therefore the Gram matrix
$\Gamma=(\langle w_i,w_j\rangle_\xi)$ is invertible.  By Step~3 each $w_i$ is the class of a $\Q$-divisor, and so is
$c$; by Lemma~\ref{L0058}(i) and (G)(4), the numbers $\langle w_i,w_j\rangle_\xi$ and $b_j=\langle
c,w_j\rangle_\xi$ are intersection numbers of $\Q$-divisors with $\xi_0^{d-2}$, hence rational.  From $\Gamma a=b$,
$a_i\in\Q$, so $c\in W_\Q$.

Steps~3 and~4 give $c_{1,\cris}(\operatorname{NS}(\overline X_0)_\Q)\cap P_\cris=W_\Q=\fS_{X,\mathrm{id}}$.  With Step~2 its
$\Cp$-span is $(P_\cris\otimes\Cp)^{T_X}$; adding $c_{1,\cris}(\xi_0)$, on which $\varphi_X$ is the identity, gives the
statement for $H^2_\cris(X_0/W)(1)$.
\end{proof}

\begin{proof}[Proof of \textup{(iv)}]
After a $v$-unramified enlargement, $\xi$ is the class of a line bundle on $X_K$ ((Br) and Lemma~\ref{L0051}(3)),
which extends to the regular model $\mathfrak X$; so $c_{1,\cris}(\xi_0)=\mathrm{BO}_{\mathfrak X}(c_{1,\dR}(\xi))$ with
$c_{1,\dR}(\xi)$ $k_0$-rational and fixed by $G_{h^2(X)(1)}$.  For a line bundle $\cL$ on $\overline X_0$,
\[
  c_1(\cL)=\frac{\langle c_1(\cL),c_1(\xi_0)\rangle_\xi}{\xi^d}\,c_1(\xi_0)+c',\qquad c'\in c_{1,\cris}(\operatorname{NS}(\overline
  X_0)_\Q)\cap P_\cris=\fS_{X,\mathrm{id}},
\]
with a rational coefficient (Lemma~\ref{L0058}(i)) and by (iii).  So the classes lie in the abelian
marking of $h^2(X)(1)=\mathbf 1\cdot c_1(\xi)\oplus P$, and by (i) (Theorem~\ref{L0040}(1), (3)) a basis of
their $\Q$-span is a $k_0$-marking satisfying $\mathrm{Gen}$; adjoining the $G$-fixed $k_0$-rational vector
$c_{1,\dR}(\xi)$ changes neither the orbit nor its genericity, and the readings of all the classes are those of such
a basis.  By Lemma~\ref{L0030} they generate a field of transcendence degree $\dim G_X-\dim\operatorname{Stab}_{G_X}(\mathcal
W)$, where $\mathcal W$ is the family of vectors $\mathbf c^\circ=\omega_0(s)$, $s\in\Hom_{\mathcal C_0(A)}(\mathbf 1,\mathrm{sp}\,M)$,
attached to the marked classes (Lemma~\ref{L0032}(2)); by (A3) (Lemma~\ref{L0039}(ii)), $\mathcal W$
spans $P^{T_X}$ over $k_0$, and $G_X$ fixes $c_1(\xi)$, so the stabilizer is $\operatorname{Fix}_{G_X}(P^{T_X})$.

Suppose that $G_X$ is the special orthogonal group of the Lefschetz form on $P$.  The space $c_{1,\cris}(\operatorname{NS}(\overline
X_0)_\Q)=\Q c_1(\xi_0)\oplus W_\Q$ has dimension $\bar\rho$: if $c_1(\cL)=0$ then $\cL$ is numerically trivial by
Lemma~\ref{L0058}(i); conversely, if $\cL$ is numerically trivial, $c_1(\cL)$ lies in the radical of the
Lefschetz form on $\Q c_1(\xi_0)\oplus W_\Q$, which is zero, since $\xi^d\ne0$ and the form is nondegenerate on $W_\Q$
(Step~4).  So $P^{T_X}$ is a nondegenerate subspace of dimension $j=\bar\rho-1$, its pointwise stabilizer in
$\mathrm{SO}(P)$ is the special orthogonal group of its orthogonal complement, of dimension $(r-j)(r-j-1)/2$, and the
degree is $r(r-1)/2-(r-j)(r-j-1)/2=rj-j(j+1)/2=r(\bar\rho-1)-\bar\rho(\bar\rho-1)/2$.
\end{proof}

\begin{remark}\label{L0271}
In Theorem~\ref{L0270}(iii) the first equality,
\[
  c_{1,\cris}\bigl(\operatorname{NS}(\overline X_0)_\Q\bigr)\cap P_\cris=
  \alpha_{\cris,s_0}\bigl(\omega_\cris(\operatorname{LEnd}(\mathcal A_0\otimes\Fpbar)_\Q)\bigr),
\]
holds already when (A1), (A3), (A3$'$),
(A4) and (A4$'$) are assumed, in place of the hypotheses on $A$, for the abelian variety $A_1$ attached to one point
$y_1$ of $S$ through $s_0$ over an absolutely unramified base, taken with its model over that base.  Such a point
exists: by (Sm), cutting $S$ by lifts of a regular system of parameters of $S\otimes\F_p$ at $s_0$ gives a closed
subscheme \'etale over $\Z_{(p)}$ at $s_0$, whose local ring there is regular of dimension one, flat and essentially of
finite type over $\Z_{(p)}$, with generic fibre \'etale over $\Q$; so it is the localization $\cO_{F,(w)}$ of the ring
of integers of a number field $F$ at a place $w$ unramified over $p$, with residue field $\kappa(s_0)\subset\F_q$; after a $v$-unramified enlargement
(Lemma~\ref{L0051}(3)) the point $y_1$ has residue field $\F_q$ and closed point $s_0$.  In the proof, take
$\epsilon$ at $\rho(y_1)$ and $\epsilon_0$ its specialization by (A4) for $A_1$; then $\omega_\cris(\epsilon_0)$ is the
same idempotent $\pi_{\cris,0}$ (Lemma~\ref{L0265}), Steps~1, 2 and~4 use the hypotheses for $A_1$ only, and
Step~3 uses none.  The second equality of (iii), which identifies that space with the degree-one abelian marking of $A$
at $y$, and statements (i) and (iv) use (A1)--(A4) for $A$ with its model over $\cO_K$.
\end{remark}

\subsection{Varieties of K3\texorpdfstring{$^{[n]}$}{[n]} type}
\label{L0272}

\begin{theorem}\label{L0273}
Let $n\ge1$ and $p>n+1$.  Let $X$ be a smooth projective variety over $k_0$ of K3$^{[n]}$ type \textup{(}a K3
surface if $n=1$\textup{)}, with a polarization $\xi$, both defined over a number field $F_0\subset k_0$, and let
$K=F_{0,v}$, of any ramification index $e$.  Assume:
\begin{enumerate}
\item[(Int$_v$)] $(X_K,\xi)$ extends to a smooth projective scheme $\mathfrak X$ over $\cO_K$ with a relatively ample
  class $\xi$, such that $\overline X_0=\mathfrak X_0\otimes\Fpbar$ is a K3$^{[n]}$-type variety in the sense of
  \textup{(Y2)(a)} \textup{(}a K3 surface if $n=1$\textup{)} and $\xi_0$ is primitive in $\Pic(\overline X_0)$;
\item[(Sm$_v$)] $c_{1,\dR}(\xi_0)\notin F^2H^2_\dR(\mathfrak X_0/\F_q)$.
\end{enumerate}
Condition \textup{(Sm$_v$)} holds whenever $p$ does not divide $q(\xi)$, $q$ the Beauville--Bogomolov form \textup{(}the
self-intersection if $n=1$\textup{)}.  Let $P=P^2(X)(1)$, of rank $22$ if $n\ge2$ and $21$ if $n=1$.  Then:
\begin{enumerate}[label=(\arabic*)]
\item there are a $v$-unramified enlargement $F_1$ of $F_0$ and a Kuga--Satake abelian variety $A$ of $(X,\xi)$ over
  $F_1$, the fibre of the Kuga--Satake abelian scheme of \textup{(MS)} at the period point of $(X,\xi)$, with good
  reduction over $\cO_{F_{1,v}}$, and a motivated isomorphism $u$ of $P$ onto a summand $M$ of $\End(h^1(A))$;
\item if \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} hold for $A$, with its model over
  $\cO_{F_{1,v}}$, whose ramification index is $e$, then statements \textup{(i)--(iv)} of
  Theorem~\textup{\ref{L0270}} hold for $X$, $\mathfrak X\otimes\cO_{F_{1,v}}$ and $A$.  In particular the
  crystalline Chern classes of the line bundles on $\overline X_0$ form a $k_0$-marking of $h^2(X)(1)$, and their readings
  through $\mathrm{BO}_{\mathfrak X}$ generate over $k_0$ a field of transcendence degree $\dim G_X-\dim
  \operatorname{Fix}_{G_X}(P^{T_X})$; if $n\ge2$ and $G_X=\mathrm{SO}(22)$ this is $231-(23-\bar\rho)(22-\bar\rho)/2$,
  where $\bar\rho=\rank\operatorname{NS}(\overline X_0)$, which is also the rank of $\operatorname{NS}(\overline X_0)$ modulo
  numerical equivalence, numerically trivial divisor classes being torsion in $\operatorname{NS}$ \cite{Mat57}, \cite[Thm.~9.6.3]{Kle05}, and
  $\bar\rho$ is odd.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 0: the lattice.}  Let $(\Lambda,\lambda)$ be the pointed lattice of $(X,\xi)$, $\Lambda=H^2(X_\C,\Z)$ with its
Beauville--Bogomolov form $q$ and $\lambda=c_1(\xi)$, and $L=\lambda^\perp$ with the negative of $q$, of signature
$(b_2-3,2)$, which is the sign convention of (MS) (Yang uses $q$ itself, of signature $(2,b_2-3)$
\cite[\S3.1.3]{Yan23}).  For $n\ge2$, $p$ is odd and $p>n+1$, so $p\nmid2(n-1)$ and $\Lambda\otimes\Zp$ is unimodular; for $n=1$, $\Lambda$ is the K3 lattice, unimodular over $\Z$.  Let $M=\Zp\lambda$; here $q(\lambda)>0$, $\xi$ being ample, and $M$ is saturated, $\lambda$ being primitive in $\Lambda$ (if $\lambda=m\mu$, then $\mu$ is of type $(1,1)$, hence the class of a line bundle on $X_{\overline K}$, and $\xi_0=m\mu_0$ in $\Pic(\overline X_0)$, so $m=\pm1$ by (Int$_v$)).  As $\Lambda_p$ is unimodular, $x\mapsto\langle
x,\cdot\rangle|_M$ maps $\Lambda_p$ onto $M^\vee$ with kernel $M^\perp$, so $\Lambda_p/(M\oplus M^\perp)\cong M^\vee/M\cong
\Zp/q(\lambda)\Zp$; symmetrically, $M^\perp$ is saturated with $(M^\perp)^\perp=M$, so $\Lambda_p/(M\oplus M^\perp)\cong
(M^\perp)^\vee/M^\perp$.  So $L_p$ has cyclic discriminant group $\Zp/q(\lambda)\Zp$, and is self-dual when $p\nmid
q(\lambda)$; the sign of the form changes neither statement.  So (MS) applies to $L$: if $p\nmid q(\lambda)$
by \cite[Thm.~4.4]{MP16}, if $v_p(q(\lambda))=1$ by \cite[Thm.~7.4(1)]{MP16}, and otherwise by \cite[Prop.~7.9]{MP16}.

\emph{Step 1: a period chart through $(\mathfrak X_0,\xi_0)$, for $n\ge2$.}  Let $(X_0,\xi_0)=(\mathfrak X_0,\xi_0)$, over
$\F_q$, after a finite extension of $\F_q$, which is the residue field of a finite unramified extension of $K$ and
changes neither $e$ nor $\overline X_0$.  By (Y2)(f) and (AA) there are a scheme $S_b$ of finite type over $\Z_{(p)}$, a closed point
$b\in S_b$ with residue field $\F_q$, and a primitively polarized K3$^{[n]}$-family over $S_b$ with fibre $(X_0,\xi_0)$ at
$b$, which is a universal deformation at every point of its special fibre and satisfies (a), (b) of (Y1), its fibres
near $b$ being K3$^{[n]}$-type varieties.  Here (AA) applies in its second form.  At $b$, $H^0(X_0,T_{X_0})=0$: by Serre duality and $\omega_{X_0}\cong\cO_{X_0}$ it is
dual to $H^{2n}(X_0,\Omega^1_{X_0})$, and $h^{1,2n}=0$ since $1+2n$ is odd \cite[p.~5 and (2.2.1)]{Yan23}.  The base
$\operatorname{Def}(X_0;\xi_0)$ is smooth over $W(\F_q)$ by (Sm$_v$) and (Y2)(e), of relative dimension $m=h^{1,1}(X_0)-1$:
its tangent space is the annihilator of $d\log\xi_0$, the image of $c_{1,\dR}(\xi_0)\in F^1$ in $\mathrm{gr}^1=H^1(X_0,
\Omega^1_{X_0})$, nonzero by (Sm$_v$), under the perfect pairing $H^1(X_0,T_{X_0})\times H^1(X_0,\Omega^1_{X_0})\to
H^2(X_0,\cO_{X_0})\cong\F_q$ \cite[Cor.~2.1.7; proof of Prop.~2.2.4(a)]{Yan23}.  At a geometric point $\bar s$ of the special
fibre near $b$, $X_{\bar s}$ is a K3$^{[n]}$-type variety, so its polarized deformation functor is pro-representable
\cite[(2.2.1)]{Yan23}, with tangent space the annihilator of $d\log\xi_{\bar s}$, of dimension at least
$h^1(X_{\bar s},T)-1=h^{1,1}(X_{\bar s})-1=m$ \cite[Cor.~2.1.7]{Yan23}, an excellent reduction having the Hodge numbers of a
complex K3$^{[n]}$-type variety \cite[p.~5]{Yan23}.  Let $\mathcal S=\mathcal S_{\mathsf K}(L)$ be the model of (MS) for a small $\mathsf K^p$, with its
Kuga--Satake abelian scheme $\mathcal A$, and $S=\widetilde S^\#_b\times_{\mathcal S^{\mathrm{ad}}(L)}\mathcal S$, after
shrinking $S_b$ around $b$ and adjusting the levels (for $\mathsf K^p\subset\mathsf K_0^p$ the map $\mathcal S_{\mathsf K}(L)\to\mathcal S_{\mathsf K_0}(L)$
is finite \'etale and surjective, and $\mathcal S_{\mathsf K_0}(L)\to\mathcal S^{\mathrm{ad}}_{\mathsf K_0}(L)$ is an \'etale surjection
\cite[\S3.1.3]{Yan23}; so $S\to\widetilde S^\#_b$ is \'etale and surjective, and $S\to\mathcal S$ is \'etale, as a base
change of $\rho$; compare \cite[(3.3.4), (3.3.8)]{Yan23}), with the pulled-back family $\mathcal X\to S$, its polarization
$\xi$ and the base change $\rho\colon S\to\mathcal S$ of the period morphism of (Y1).  We check (C1)--(C5).
\begin{itemize}
\item (C1).  $\mathcal S$ is regular, flat and of finite type over $\Z_{(p)}$, and carries $\mathcal A$ (MS).  Let $\pi_*$ be
  the orthogonal projector of $\End(H_*)\otimes\Q$ onto $L_*\otimes\Q$ for the trace form $(a,b)\mapsto\operatorname{tr}(a\circ
  b)$.  It exists because the trace form is nondegenerate on $L_*$: there it is a nonzero multiple of the quadratic
  form, since $vw+wv=2\langle v,w\rangle$ in the Clifford algebra.  It is invariant under $\mathrm{GSpin}(L)$, so it is a
  Hodge tensor at every complex point (S1).  Its de~Rham realization is horizontal over $\mathcal S_\Q$, hence over the flat
  $\mathcal S$; its $\ell$-adic realization is the trace-form projector onto the lisse subsheaf $L_\ell\otimes\Q_\ell$ of
  $\End(H_\ell)\otimes\Q_\ell$ given over $\mathcal S$ by (MS), on which the trace form is nondegenerate by the same
  Clifford identity, so it is a section over $\mathcal S$.
\item (S2) is the definition of special endomorphisms of (MS) after tensoring with $\Q$: the crystalline condition of
  (MS) at a point $s$ refers to the value of $L_\cris$ at $W(\kappa(s))$, which is the Berthelot--Ogus image of $L_\dR$ at
  every lift \cite[\S4.5, Prop.~4.7(1), Prop.~7.11]{MP16}, hence is $L_{\cris,s}$ (Lemma~\ref{L0265}).
\item (S3).  Let $f\in\operatorname{LEnd}(\mathcal A_s)_\Q$, $f\ne0$, at a point $s$ with values in a finite field.  The
  lattice of (MS) at $s$ has finite index in its saturation, so $f_1=p^af$ lies in $L(\mathcal A_s)\subset\End(\mathcal
  A_s)_{(p)}$ for some $a\ge0$, and $m=f_1\circ f_1\in\Z_{(p)}^{>0}$ (MS), in the sign convention of (MS) adopted in Step~0 (in Yang's convention,
  with $q$ in place of $-q$, one has $f\circ f<0$ \cite[\S3.1.3; proof of Prop.~3.2.3]{Yan23}).
  The pair $(s,f_1)$ is a closed point $z$ of
  $\mathsf Z(m)$, which is finite and unramified over $\mathcal S$, hence of finite type over $\Z_{(p)}$, and flat over
  $\Z_{(p)}$, since $\rank L-2=b_2-3>2$ (MS).  By (DV) there are a number field $F'$, a place above $p$ and a point
  $\Spec\cO_{F',(w')}\to\mathsf Z(m)$ through $z$; choose an embedding $F'\subset k_0$ inducing $w'$ and let $E$ be the
  completion.  The point gives $s_E\in\mathcal S(\cO_E)$ and a special $f_E\in L(\mathcal A_{s_E})$ lifting $f_1$, whose
  Betti realization lies in $L_B$ (MS); a prime-to-$p$ multiple $N'f_E$ is an endomorphism.  Take $N=N'p^a$.
\item (C2).  The fibres are projective and $\xi$ is relatively ample, so (Big) and (Lf) hold (Remark~(2) after
  Definition~\ref{L0269}).  For (Fr): the complete local ring of $S\otimes W(\kappa)$ at a closed point
  pro-represents the polarized deformations of the fibre, a closed formal subscheme of its universal deformation
  space, over which the sheaves of (Y2)(c) are locally free and commute with base change; and the crystalline
  cohomology of the fibre, a K3$^{[n]}$-type variety, is torsion-free (Y2)(a).
\item (C3).  $\rho$ is \'etale by (Y1)(a) and the \'etaleness of $\mathcal S\to\mathcal S^{\mathrm{ad}}(L)$ (Y1).
\item (C4).  $\alpha_B$, $\alpha_\ell$ and $\alpha_\dR$ are those of (Y1), (a)--(d), with the twist of Remark~(5) after
  Definition~\ref{L0269}; their compatibility over $\C$ is part of (Y1).
\item (C5).  For $t\in S(k')$, $k'\subset\C$ algebraically closed, the fibre $\mathcal X_t$ is a hyperk\"ahler variety with
  $b_2=23>3$.  For such varieties the Kuga--Satake correspondence is motivated \cite[pp.~207--208 and \S6]{And96MA}, and
  then every Hodge class in a tensor construction on $h^2(\mathcal X_t)\oplus h^1(A')$, $A'$ an abelian variety, is
  motivated, by the proof of Lemma~\ref{L0054} with \cite{And96MA} in place of (Mot)(ii); the map
  $\alpha_{B,t}^{-1}$ is such a class.  (Yang states this at \cite[proof of Prop.~3.3.6]{Yan23}: ``Up to some slight
  adjustments, Andr\'e's result [Prop.~6.2.1] tells us that the above isomorphism is actually given by a motivated
  cycle''.)
\end{itemize}

\emph{Step 1$'$: the case $n=1$.}  The chart is Madapusi Pera's: $S$ an \'etale scheme chart of the cover
$\widetilde{\mathsf M}_{2d}$ of (MP)(a) in \S\ref{L0047}, $\mathcal X$ the universal K3 surface, an algebraic
space, $\xi$ the universal primitive quasi-polarization, big and nef on the fibres, so (C2) holds by Remark~(2) after
Definition~\ref{L0269} ($d=2$, $\xi^2=2d\ne0$), with (Fr) as in the \emph{Setting} of the proof of
Theorem~\ref{L0086}; $\mathcal S$ and $\pi_*$ as in Step~1 for the lattice $L_d=\xi^\perp$ taken, as in Step~0, with the sign convention of
(MS), of rank $21$, so that (S3) holds
since $\rank L_d-2=19>2$; (C3) is \cite[Thm.~4.8]{MP15}; (C4) is \cite[Props.~4.2, 4.3, 4.6, 4.11]{MP15}, with (MP$''$);
and (C5) is Lemma~\ref{L0054}.  The pair $(\mathfrak X,\xi)$ of (Int$_v$) is an $\cO_K$-point of the polarized
locus $\mathsf M^\circ_{2d}$ ((MP)(a)).

\emph{Step 2: the integral point.}  Let $n\ge2$.  The pair $(\mathfrak X,\xi)$ is a deformation of $(X_0,\xi_0)$ over
$\cO_K$, so, the complete local ring of $S_b\otimes W$ at $b$ pro-representing $\operatorname{Def}(X_0;\xi_0)$ by (a) of
(Y1), it gives an $\cO_K$-point of that complete local ring, hence a morphism $\Spec\cO_K\to S_b$, along which the family
pulls back to $(\mathfrak X,\xi)$, $\mathfrak X$ being projective (Grothendieck's existence theorem
\cite[Tag~08BE]{Stacks}).  An \'etale morphism to $\Spec\cO_K$ with a point over the closed point has a section over
$\cO_{K'}$ for a finite unramified $K'/K$, $\cO_K$ being henselian; applied to the pull-back of $S\to S_b$ this gives
$y\in S(\cO_{K'})$, through a point $s_0$ over $b$.  The image of the generic point of $y$ under the characteristic-zero
period morphism is the period point of $(X,\xi)$, which is defined over a number field because $(X,\xi)$ is; $\rho$ is
\'etale, so the generic point of $y$ factors through a point of $S$ over a number field $F'_1\subset K'$.  The fibre of
the family at that point and $X$ are polarized varieties over $F_0F'_1$ which become isomorphic over $K'$; their
scheme of isomorphisms is unramified and of finite type, $H^0$ of the tangent sheaf of a variety of K3$^{[n]}$ type being
zero \cite[proof of Prop.~4.2.11]{Yan23}, \cite[Lemma~4.3.8]{Riz06} (it is a scheme locally of finite type over
$F_0F'_1$, open in a Hilbert scheme of the product, whose tangent space at each point is $H^0(X,T_X)=0$); it is therefore
a finite disjoint union of spectra of finite extensions of $F_0F'_1$, so its $K'$-points are defined over a finite
extension of $F_0F'_1$ inside $K'$.  Let $F_1\subset k_0$ be such an extension containing $F_0$, enlarged by roots of
unity of order prime to $p$ so that its closure in $\Cp$ is $K'$ (possible since $K'=K(\zeta_N)$ for some $N$ prime to
$p$; Lemma~\ref{L0051}(3)).  Then $F_1$ is a $v$-unramified enlargement of $F_0$, $y\in S(\cO_{F_{1,v}})$, and we
rename $F_{1,v}=K'$ as $K$; its ramification index is $e$.  Then $X$ is the
base change to $k_0$ of the fibre at the generic point of $y$, with model $\mathfrak X\otimes\cO_K=y^*\mathcal X$, and
$A=\mathcal A_{\rho(y)}$ is defined over $F_1$ with the abelian scheme model $\mathcal A_y$ over $\cO_K$; with
Theorem~\ref{L0270}(i) this is item~(1).  For $n=1$ the same argument applies to the $\cO_K$-point of Step~1$'$ and
its lift to the chart.

\emph{Step 3: (Sm).}  By (a) of (Y1), the complete local ring of $S\otimes W$ at $s_0$ pro-represents
$\operatorname{Def}(X_0;\xi_0)$; by (Y2)(e) it is smooth over $W$ when (Sm$_v$) holds, $\xi_0$ being primitive by
(Int$_v$), so $S$ is smooth over $\Z_{(p)}$ at $s_0$.  For $n=1$ this is (MP$''$).  If $p\nmid q(\xi_0)=q(\xi)$, then
$c_{1,\dR}(\xi_0)\notin F^2$: $F^2$ is isotropic for the reduction of the pairing of (Y2)(d), since $F^1=(F^2)^\perp\supset
F^2$, and $q(c_1(\xi_0))\not\equiv0$; for $n=1$, $F^2$ is the isotropic line of the cup product ((MP$''$)).

\emph{Step 4.}  Theorem~\ref{L0270} applies to $y$ and gives item~(2).  For $n\ge2$, $r=\rank P=22$, and $P^{T_X}$ has
dimension $\bar\rho-1$ by Theorem~\ref{L0270}(iii) and the proof of (iv), the rank of $\operatorname{NS}$ modulo numerical
equivalence being the dimension of $c_{1,\cris}(\operatorname{NS}(\overline X_0)_\Q)$, which is $\rank\operatorname{NS}(\overline X_0)$
by Matsusaka's theorem \cite{Mat57}; and $22(\bar\rho-1)-\bar\rho(\bar\rho-1)/2=
231-(23-\bar\rho)(22-\bar\rho)/2$.  For the parity: $\varphi_X$ is semisimple on $H^2_\cris(X_0/W)(1)[1/p]$, since $u_\cris$
conjugates it on $P_\cris$ to the restriction of $\Ad$ of the Frobenius of $\mathcal A_0$, which is semisimple (proof of
Theorem~\ref{L0040}(2)).  So the number of its eigenvalues, with multiplicity, that are roots of unity is the
dimension of the $T_X$-invariants, which is $\bar\rho$ by Theorem~\ref{L0270}(iii).  The other eigenvalues come in pairs
$\alpha\ne\alpha^{-1}$, $\varphi_X$ preserving the nondegenerate Lefschetz form, so $23-\bar\rho$ is even.
\end{proof}

\begin{remark}\label{L0274}
Of \cite{Yan23}, the proof of Theorem~\ref{L0273} uses Definition~1(b) of the introduction, \S2.1 (Definition~2.1.3, Lemma~2.1.1,
Proposition~2.1.5, Corollary~2.1.7), \S\S2.2--2.3, \S3.1.3, the constructions of \S\S3.3.1--3.3.8, Theorem~3.3.9(a)--(d),
and the construction of the chart in the first paragraph of \S4.1 and in Step~1 of the proof of Proposition~4.2.5, together
with the isomorphism scheme of the proof of Proposition~4.2.11; it does not use \cite[Thm.~3.3.9(e)]{Yan23}.
One could take for $S$ the fine moduli scheme of primitively polarized K3$^{[n]}$-spaces with level structure of
\cite[Thm.~4.2.13]{Yan23}, whose period morphism is \'etale; but the proof of that theorem uses
\cite[Prop.~4.2.9(c)]{Yan23}, which in the supersingular case rests on \cite[Prop.~4.1.1]{Yan23}, whose proof uses
\cite[Thm.~3.3.9(e)]{Yan23}.
\end{remark}

\begin{remark}\label{L0275}
Theorem~\ref{L0273} applies for every $n\ge2$.  Let $S$ be a K3 surface over a number field with a smooth projective
model $\mathscr S$ over $W(\F_q)$, so that $e=1$, and let $p>2n+1$.  Then $\mathfrak X=\operatorname{Hilb}^n(\mathscr S/W)$ is
smooth and projective over $W$ \cite{Fog68}, with generic fibre $S^{[n]}$, of K3$^{[n]}$ type, and special fibre
$\operatorname{Hilb}^n(\mathscr S_0)$, which is a K3$^{[n]}$-type variety by (Y2)(g).  There is a relatively ample line bundle
$h$ on $\mathfrak X$ with $p\nmid q(h)$: if $h_1$ is relatively ample and $y\in\Pic(\mathfrak X)$, then $mh_1+y$ is
relatively ample for $m$ large ($h_1^{m_0}\otimes y$ is globally generated for some $m_0$, and an ample bundle tensored
with a globally generated one is ample), and if $q(mh_1+y)=m^2q(h_1)+2mq(h_1,y)+q(y)$ vanished modulo $p$ for all large $m$, this
quadratic polynomial would vanish identically over $\F_p$, $p\ge3$, giving $q(y)\equiv0$; take for $y$ the extension to the regular
scheme $\mathfrak X$ of the class $\delta$, half the class of the exceptional divisor, which has
$q(\delta)=-2(n-1)\not\equiv0\bmod p$ \cite[\S3.2.1]{Deb18}.  Let $\xi$ be the primitive root of $h$ in
$\Pic(S^{[n]}_{\overline K})$; then $p\nmid q(\xi)$, after an unramified extension $\xi$ is a line bundle on the generic
fibre ((Br)), and it extends to the regular scheme $\mathfrak X$.  Writing $h=k\xi$, the $k$-th power of the extension
differs from $h$ by a line bundle trivial on the generic fibre, hence of the form $\cO(a\mathfrak X_0)\cong\cO$, the closed
fibre being integral and principal; so the extension is relatively ample.  Its restriction $\xi_0$ is primitive
in $\Pic(\overline X_0)$: it is not divisible by a prime $\ell\ne p$, by the argument of the case $r=\ell$ in step (ii) of
the proof of Lemma~\ref{L0055}, which uses that $\Pic(S^{[n]}_{\overline K})$ is torsion-free (a hyperk\"ahler
manifold is simply connected, so $H^2(X,\Z)$ is torsion-free \cite[\S3.1]{Deb18}, and $c_1$ is injective on $\Pic$ since
$H^1(X,\cO)=0$); and if $\xi_0=p\eta$, then $q(\xi)=q(\xi_0)=p^2q(\eta)$ with $q(\eta)\in\Z$
(Y2)(b), a contradiction.  So (Int$_v$) and (Sm$_v$) hold for $(S^{[n]},\xi)$; compare \cite[proof of Prop.~5.1.2]{Yan23}.  In more detail, $H=\mathfrak X=\mathrm{Hilb}^n(\mathscr S/W)$ is projective over $W$ \cite[Thm.~5.1]{Nit05}, with fibres smooth and
irreducible of dimension $2n$ \cite{Fog68}, the special fibre $\mathscr S_0$ being a K3 surface, geometrically irreducible.
After the flat base change $W\to W(\overline\kappa)$, $\kappa=\F_q$, $n$ distinct points of the special fibre lift to $n$
disjoint sections ($\mathscr S$ smooth, \cite[Tags~0H74, 04GM]{Stacks}), so the generic point of $H_\kappa$ lies in the closure
$\Gamma$ of $H_K$ (the projection $H\times_WW(\overline\kappa)\to H$ maps the closure of the generic fibre into $\Gamma$ and is onto
on special fibres); hence $H_\kappa\subset\Gamma$, and for $x\in H_\kappa$ closed, $\dim\cO_{H,x}\ge\dim\cO_{\Gamma,x}=2n+1$
\cite[Tag~00ON]{Stacks}.  As $\cO_{H,x}/p$ is regular of dimension $2n$, $\cO_{H,x}$ is regular of dimension $2n+1$ with $p$ a
regular parameter, so $H$ is flat over $W$ at every point, every point of $H_\kappa$ specializing to a closed one and flatness
passing to localizations, and smooth \cite[Tag~01V8]{Stacks}.
\end{remark}

The Tate statement for divisors contained in Theorem~\ref{L0273} is due to Charles \cite[Thm.~4, Cor.~5]{Cha13}, for
reductions over finite fields of varieties of K3$^{[n]}$ type with a model over an absolutely unramified base, for
$p\ge5$ with $p>2n$ and $p$ prime to $q(h)$ for an ample class $h$ (see also the erratum to \cite{Cha13}, which adds hypotheses to Thm.~4 and states that Cor.~5 still
holds); in the $\ell$-adic form, the Tate conjecture for divisors holds for all smooth proper varieties over finite
fields in all characteristics and dimensions by OpenAI \cite[Main Theorem, \S1.1]{OAI26}; its identification with
special endomorphisms is \cite[Thm.~3.3.9(e)]{Yan23}.

For the Kuga--Satake variety of statement~(1): Andr\'e deduced good reduction of the Kuga--Satake variety from the triviality
of inertia on the primitive $\ell$-adic cohomology, given a rational level structure of level $3$ or $4$, invertible in the
base ring \cite[Lemma~9.3.1 and Remark~9.3.2]{And96MA}; Fu, Li, Takamatsu and Zou obtain, for hyperk\"ahler varieties, K3
surfaces included, under essentially good reduction and in every residue characteristic, $2$ included, good reduction of
the Kuga--Satake variety attached to a level structure \cite[Cor.~5.16]{FLTZ26}; and for K3 surfaces and $p\ne2$,
Liedtke and Matsumoto prove that the Kuga--Satake variety of a K3 surface with good reduction is defined, with good reduction, over a
finite unramified extension \cite[Thm.~1.7(1)]{LM18}.

\subsection{Cubic fourfolds}
\label{L0276}

In this subsection $Y\subset\mathbf P^5$ is a smooth cubic fourfold over a number field $F_0\subset k_0$, with
hyperplane class $h$, and $K=F_{0,v}$, of any ramification index $e$.  Its cohomology is spanned by the powers of $h$
and by $H^4$, and $H^4(Y)(2)=\Q h^2\oplus P_Y$ with $P_Y=(h^2)^\perp$ of rank $22$, by the weak Lefschetz theorem and
Poincar\'e duality \cite[\S5.2]{Yan23}; so $h(Y)=\bigoplus_{j\ne2}\Q(-j)\oplus h^4(Y)$ with algebraic projectors, and
$h^4(Y)(2)=\mathbf 1\cdot h^2\oplus P_Y$.  Let $G_Y=G_{P_Y}$.  A \emph{smooth cubic model} of $Y$ is a smooth cubic
hypersurface $\mathcal Y\subset\mathbf P^5_{\cO_K}$ with generic fibre $Y_K$; then $Y_0=\mathcal Y_0$, $\overline Y_0=Y_0\otimes\Fpbar$,
$P_{Y,\cris}=(h_0^2)^\perp\subset H^4_\cris(Y_0/W)(2)[1/p]$, with $\varphi_Y=q^{-2}\varphi^f$, and $T_Y$ is its connected
Frobenius torus; $\mathrm{BO}_{\mathcal Y}$ carries $H_\dR(P_Y)\otimes K$ onto $P_{Y,\cris}\otimes K$, as in
\S\ref{L0261}.  Let $A^2(\overline Y_0)_\Q\subset H^4_\cris(Y_0/W)(2)\otimes_{K_0}\Cp$ be the $\Q$-span of the
classes of codimension-two cycles on $\overline Y_0$, and $\bar\rho=\dim_\Q A^2(\overline Y_0)_\Q$.  Let $F=F(Y)$ be the Fano
variety of lines, $\mathfrak F=F(\mathcal Y/\cO_K)$, $g$ the Pl\"ucker class and $\mathcal P\subset\mathfrak F\times_{\cO_K}\mathcal Y$ the
universal line.

\begin{theorem}\label{L0277}
Let $p\ge7$ and let $Y$ have a smooth cubic model $\mathcal Y$ over $\cO_K$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{The Fano variety.}  $(\mathfrak F,g)$ satisfies \textup{(Int$_v$)} and \textup{(Sm$_v$)} of
  Theorem~\textup{\ref{L0273}} for $n=2$, for every $e$.  So Theorem~\textup{\ref{L0273}} applies to $X=F(Y)$ and
  $\xi=g$.
\item \emph{The avatar.}  Let $F_1$, $A$ and $u_F\colon P(F)\to M$ be as in Theorem~\textup{\ref{L0273}(1)} for $(F,g)$, and
  $\mathrm{AJ}$ the Abel--Jacobi correspondence of \textup{(BD)}.  Then $u_Y=u_F\circ\mathrm{AJ}\colon P_Y\to M$ is a motivated
  isomorphism, and if \textup{(A1)--(A4)} hold for $A$, with its model over $\cO_{F_{1,v}}$, then statements
  \textup{(1)--(3)} of Theorem~\textup{\ref{L0040}} hold for $h^4(Y)(2)=\mathbf 1\cdot h^2\oplus P_Y$ through $u_Y$, with
  the comparison $\mathrm{BO}_{\mathcal Y}$.
\item \emph{The codimension-two form.}  If \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} hold for $A$, with its model
  over $\cO_{F_{1,v}}$, then
  \[
    A^2(\overline Y_0)_\Q\cap P_{Y,\cris}=u_{Y,\cris}^{-1}\bigl(\fS_{\mathrm{id}}(M)\bigr),
  \]
  the classes of codimension-two cycles on $\overline Y_0$ form a $k_0$-marking of $h^4(Y)(2)$, and their readings in
  $H^4_\dR(Y/k_0)(2)$, through $\mathrm{BO}_{\mathcal Y}$, generate over $k_0$ a field of transcendence degree
  \[
    \dim G_Y-\dim\operatorname{Fix}_{G_Y}(P_Y^{T_Y}).
  \]
  If $G_Y=\mathrm{SO}(22)$, this is $231-(23-\bar\rho)(22-\bar\rho)/2$, and $\bar\rho$ is odd.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: (1).}  By (FS), $\mathfrak F$ is smooth and projective over $\cO_K$ of relative dimension $4$, and $\mathcal P$ is a
$\mathbf P^1$-bundle over $\mathfrak F$, hence smooth and projective over $\cO_K$.  The generic fibre $F(Y_K)$ is of K3$^{[2]}$
type (BD), and $g$ is relatively ample.  The condition that $\overline{\mathfrak F}_0=F(Y_0)\otimes\Fpbar$ be a K3$^{[2]}$-type
variety concerns $Y_0$ only.  Lift the equation of $Y_0$ to $W=W(\F_q)$: this gives a smooth cubic $\mathcal Y_W$ and, by (FS),
a smooth projective lift $F(\mathcal Y_W)$ of $F(Y_0)$ over $W$, whose geometric generic fibre is of K3$^{[2]}$ type and to which
$g_0$ lifts.  By (Tor) and (FM), $H^j_\cris(F(Y_0)/W)$ is torsion-free for $j<p-1$, so for $j\le5$ as $p\ge7$; Poincar\'e
duality pairs the torsion of $H^j_\cris$ with that of $H^{9-j}_\cris$, which covers $j=6,7,8$.  So every
$H^j_\cris(F(Y_0)/W)=H^j_\dR(F(\mathcal Y_W)/W)$ is free, and $\dim_{\F_q}H^j_\dR(F(Y_0))$ equals the dimension on the generic
fibre.  By semicontinuity $h^{ij}(F(Y_0))\ge h^{ij}$ of the generic fibre for all $i,j$, and by (DI) both sums $\sum_{i+j=r}$ equal the de~Rham dimensions, which agree; so, as in (Y2)(a), $F(Y_0)$ has the Hodge numbers of a variety of K3$^{[2]}$ type, and its Hodge--de~Rham spectral sequence degenerates.  So $\overline{\mathfrak F}_0$ is a K3$^{[2]}$-type variety in the sense of (Y2)(a), and an excellent reduction; by
(Y2)(b), as $p\nmid2$, its Beauville--Bogomolov form is integral on $\operatorname{NS}$ and is the form of the lift.  The
class $g_0$ is primitive: $q(g_0)=q(g)=6$ (BD), and if $g_0=m\zeta$ with $\zeta\in\operatorname{NS}(\overline{\mathfrak F}_0)$, then
$6=m^2q(\zeta)$ with $q(\zeta)\in\Z$, so $m=\pm1$.  So (Int$_v$) holds, with the model $\mathfrak F$ itself, and (Sm$_v$) holds
because $p\nmid6$ (Theorem~\ref{L0273}).  None of this depends on $K$.

\emph{Step 2.}  Theorem~\ref{L0273} applies to $(F,g)$: there are $F_1$, $A$ over $F_1$ with good reduction over
$\cO_{F_{1,v}}$, and the motivated isomorphism $u_F\colon P(F)\to M$; under the hypotheses of (2) or (3), statements
(i)--(iv) of Theorem~\ref{L0270} hold for $F$, with the model $\mathfrak F\otimes\cO_{F_{1,v}}$.  We rename $F_{1,v}$ as $K$
and base-change $\mathcal Y$, $\mathfrak F$, $\mathcal P$ to $\cO_K$.

\emph{Step 3: the Abel--Jacobi correspondence in all realizations.}  Let $p_{\mathfrak F}\colon\mathcal P\to\mathfrak F$ and
$q_{\mathcal Y}\colon\mathcal P\to\mathcal Y$ be the projections, and in each cohomology theory put
$\mathrm{AJ}=p_{\mathfrak F*}\circ q_{\mathcal Y}^*\colon H^4(Y)(2)\to H^2(F)(1)$ and $\mathrm{AJ}^\vee=q_{\mathcal Y*}\circ
p_{\mathfrak F}^*\colon H^6(F)(3)\to H^4(Y)(2)$; they are the actions of the class of the cycle $\mathcal P$ on $\mathfrak
F\times\mathcal Y$ and of its transpose.  This class is algebraic, so motivated, and by Corollary~\ref{L0025},
(cris)(a), (b) and the geometric identification after Definition~\ref{L0024}, the crystalline realization of $\mathrm{AJ}$
is the action of the class of $\mathcal P_0$ on $F_0\times Y_0$, and
\[
  \mathrm{AJ}_\cris\circ\mathrm{BO}_{\mathcal Y}=\mathrm{BO}_{\mathfrak F}\circ\mathrm{AJ}_\dR,\qquad
  \mathrm{AJ}^\vee_\cris\circ\mathrm{BO}_{\mathfrak F}=\mathrm{BO}_{\mathcal Y}\circ\mathrm{AJ}^\vee_\dR;
\]
also $\mathrm{BO}_{\mathfrak F}(c_{1,\dR}(g)\cup x)=c_{1,\cris}(g_0)\cup\mathrm{BO}_{\mathfrak F}(x)$ and
$\mathrm{BO}_{\mathcal Y}(h^2)=h_0^2$ (\S\ref{L0261}).
\begin{enumerate}[label=(\roman*)]
\item By (BD) and the comparison isomorphisms, $\mathrm{AJ}(h^2)=c_1(g)$ and $\mathrm{AJ}$ restricts to an isomorphism $P_Y\to
  P(F)$ in Betti, de~Rham and $\ell$-adic cohomology of the generic fibre ($P(F)=c_1(g)^\perp$,
  \S\ref{L0261}); by the displayed identities, the same holds in crystalline cohomology of the special fibres.
  So $\mathrm{AJ}$ is the realization of an algebraic, hence motivated, isomorphism of motives $P_Y\to P(F)$.
\item \emph{An algebraic inverse.}  By the projection formula, $\langle\mathrm{AJ}^\vee a,y\rangle_Y=\langle a,\mathrm{AJ}\,y\rangle_F$ for
  the Poincar\'e pairings.  Put $\mathrm{pr}_P(x)=x-\tfrac13\langle x,h^2\rangle h^2$ and $\vartheta=\mathrm{pr}_P\circ\mathrm{AJ}^\vee\circ
  (c_1(g)^2\cup\cdot)\circ\mathrm{AJ}$ on $P_Y$, using $\int_Yh^4=3$.  For $x,y\in P_Y$, $\langle\vartheta x,y\rangle_Y=\int_Fc_1(g)^2\cup
  \mathrm{AJ}\,x\cup\mathrm{AJ}\,y=\langle\mathrm{AJ}\,x,\mathrm{AJ}\,y\rangle_g$, the Lefschetz form of $(F,g)$, which is nondegenerate on
  $P(F)$ by (Lf).  So $\vartheta$ is an automorphism of $P_Y$, and $\vartheta^{-1}$ is a polynomial in $\vartheta$ with rational
  coefficients, by the Cayley--Hamilton theorem in the rational Betti realization; this identity of algebraic
  correspondences holds in every realization.  Hence $\mathrm{AJ}^{-1}=\vartheta^{-1}\circ\mathrm{pr}_P\circ\mathrm{AJ}^\vee\circ(c_1(g)^2\cup
  \cdot)$ on $P(F)$, in every realization.
\item \emph{Algebraic classes correspond.}  By (G)(2)--(5) and (Mo), as in the proof of Lemma~\ref{L0065}, the action of an
  algebraic correspondence, the cup product with the class of a divisor, and $\mathrm{pr}_P$, whose coefficient $\langle x,h_0^2\rangle$
  is an intersection number (Lemma~\ref{L0058}(i)), carry classes of algebraic cycles with rational coefficients to
  classes of algebraic cycles with rational coefficients; and a class of a codimension-one cycle is the first Chern class of
  a line bundle (G)(2).  So, with $A^2_{\mathrm{prim}}(\overline Y_0)=A^2(\overline Y_0)_\Q\cap P_{Y,\cris}$ and
  $A^1_{\mathrm{prim}}(\overline F_0)=c_{1,\cris}(\operatorname{NS}(\overline F_0)_\Q)\cap P_\cris(\mathfrak F)$,
  \[
    \mathrm{AJ}_\cris\bigl(A^2_{\mathrm{prim}}(\overline Y_0)\bigr)=A^1_{\mathrm{prim}}(\overline F_0):
  \]
  $\mathrm{AJ}$ carries algebraic classes to algebraic classes and $P_{Y,\cris}$ into $P_\cris(\mathfrak F)$; and for $w\in
  A^1_{\mathrm{prim}}(\overline F_0)$ the class $z=\vartheta^{-1}\mathrm{pr}_P\mathrm{AJ}^\vee(c_1(g_0)^2\cup w)$ lies in
  $A^2_{\mathrm{prim}}(\overline Y_0)$ and $\mathrm{AJ}(z)=w$ by (ii).
\end{enumerate}

\emph{Step 4: (2) and (3).}  The map $u_Y=u_F\circ\mathrm{AJ}\colon P_Y\to M$ is a motivated isomorphism, $G_Y$ is identified with
$G_F$, and $u_{Y,\cris}=u_{F,\cris}\circ\mathrm{AJ}_\cris$ by the functoriality of Corollary~\ref{L0025}; it is
Frobenius-equivariant, so $T_Y$ corresponds to $T_F$.  Item (2) is Theorem~\ref{L0040}(1)--(3) for $u_Y$, the
summand $\mathbf 1\cdot h^2$ contributing the fixed $k_0$-rational vector $h^2$.  For (3): by Theorem~\ref{L0270}(iii) for
$F$ and Step~3(iii),
\[
  u_{Y,\cris}^{-1}\bigl(\fS_{\mathrm{id}}(M)\bigr)=\mathrm{AJ}_\cris^{-1}\bigl(A^1_{\mathrm{prim}}(\overline F_0)\bigr)
  =A^2_{\mathrm{prim}}(\overline Y_0).
\]
Since $\mathrm{pr}_P$ has rational coefficients on algebraic classes, $A^2(\overline Y_0)_\Q=\Q h_0^2\oplus A^2_{\mathrm{prim}}(\overline
Y_0)$, and $h_0^2=\mathrm{BO}_{\mathcal Y}(h^2)$ is the image of a $k_0$-rational class fixed by $G_{h^4(Y)(2)}$.  So every class of a
codimension-two cycle on $\overline Y_0$ lies in the abelian marking of $h^4(Y)(2)$, and by Theorem~\ref{L0040}(1), (3)
these classes form a $k_0$-marking satisfying $\mathrm{Gen}$.  By Lemma~\ref{L0030} and Lemma~\ref{L0039}(ii), as in
the proof of Theorem~\ref{L0270}(iv), the stabilizer is $\operatorname{Fix}_{G_Y}(P_Y^{T_Y})$.  If $G_Y=\mathrm{SO}(22)$, the
special orthogonal group of the Poincar\'e form on $P_Y$, then $P_Y^{T_Y}$ corresponds to $A^2_{\mathrm{prim}}(\overline Y_0)$, of
dimension $\bar\rho-1$, on which the Poincar\'e form is nondegenerate, the form being invariant under $\varphi_Y$ and
nondegenerate on $P_{Y,\cris}$; the count of the proof of Theorem~\ref{L0270}(iv) gives
$22(\bar\rho-1)-\bar\rho(\bar\rho-1)/2=231-(23-\bar\rho)(22-\bar\rho)/2$, and $\bar\rho$ is odd by the argument of Step~4 of the
proof of Theorem~\ref{L0273}, with $\varphi_Y$ on $H^4_\cris(Y_0/W)(2)[1/p]$, of dimension $23$.
\end{proof}

The Tate statement contained in Theorem~\ref{L0277}(3) is known in its $\ell$-adic form: \cite[Cor.~6]{Cha13} over finite
fields for $p\ge5$ (with the erratum to \cite{Cha13}, which states that Cor.~6 still holds), \cite{Lev01} for ordinary
$Y_0$, and \cite[Thm.~5.14(3)]{MP15}
for odd $p$, given with a sketch of proof.  For supersingular $Y_0$ the integral crystalline form is
\cite[Prop.~5.2.2]{Yan23} ($p\ge7$), after Charles and Pirutka; its proof uses \cite[Prop.~4.1.1]{Yan23}, hence
\cite[Thm.~3.3.9(e)]{Yan23}.  The identification of the classes with special endomorphisms is \cite[Thm.~5.14(2)]{MP15},
given there with a sketch of proof.  The proof above contributes the identity \eqref{L0267} and Step~3 of the proof of
Theorem~\ref{L0270}(iii), applied to $F(Y)$, from which (A1)--(A4) give the marking and its transcendence degree.

For the full cycle form we use the setting of Theorem~\ref{L0277}, renamed as in Step~2 of its proof, and the
following conventions, which are those of \S\ref{L0060} with $Y_0$ in place of the K3 surface.  The weights of
$T_Y$ on $P_{Y,\cris}$ are its characters on the weight spaces.  The K\"unneth formula ((cris)(b)) and the decomposition
$H^{2j}_\cris(Y_0)(j)[1/p]=K_0h_0^j$ for $j\ne2$, $H^4_\cris(Y_0)(2)[1/p]=K_0h_0^2\oplus P_{Y,\cris}$, which is the
$\mathrm{BO}_{\mathcal Y}$-image of the de~Rham one, identify $H^{2j}_\cris(Y_0^n/W)(j)[1/p]$ with $T(P_{Y,\cris})$ for a tensor
construction $T=T_{n,j}$, a direct sum of tensor powers $P^{\otimes r}$, $0\le r\le n$, compatibly with
$\mathrm{BO}_{\mathcal Y^n}$; the Frobenius $q^{-2j}\varphi^f$ is $T(\varphi_Y)$ in the corresponding twist.  Each copy of
$P^{\otimes r}$ is the summand of $h^{2j}(Y^n)(j)$ cut out by an algebraic projector, isomorphic to $M^{\otimes r}$ by
$u_Y^{\otimes r}$.  The classes of $\fS_{Y,n,j}=u_{Y,\cris}^{-1}\fS_T(M)$ are called \emph{marked}.  Under (A1)--(A4) for $A$,
every finite family of marked classes, with coefficients in $k_0$, is a $k_0$-marking satisfying $\mathrm{Gen}$
(Theorem~\ref{L0040}(1), (3)), and $\fS_{Y,n,j}\otimes_\Q\Cp$ is the space of $T_Y$-invariants of $\mathbf H(Y_0^n)$ in
degree $2j$ twisted by $j$ (Lemma~\ref{L0039}(ii)).  Let $b$ be the Poincar\'e form on $P_{Y,\cris}$; it is
$T_Y$-invariant, so it pairs the weight space $P_\lambda$ of a weight $\lambda$ perfectly with $P_{-\lambda}$, and
$P_0=P_{Y,\cris}^{T_Y}$ with itself (after extension of scalars to $\Cp$).

\begin{theorem}\label{L0278}
Let $p\ge7$, let $Y$ have a smooth cubic model $\mathcal Y$ over $\cO_K$, of any ramification index $e$, and let $A$ be as in
Theorem~\textup{\ref{L0277}(2)}.  Assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A$, with its model
over $\cO_{F_{1,v}}$.  Suppose that the nonzero weights of $T_Y$ on $P_{Y,\cris}$ are $\pm\lambda_1,\dots,\pm\lambda_m$, each of
multiplicity one, with $\lambda_1,\dots,\lambda_m$ linearly independent.  Then for every $n\ge1$:
\begin{enumerate}[label=(\alph*)]
\item every class of an algebraic cycle on $\overline Y_0^{\,n}$ is a $k_0$-linear combination of classes obtained from classes of
  codimension-two cycles on $\overline Y_0$, the hyperplane class, classes of graphs of powers of the Frobenius of $Y_0$, and
  classes of diagonals, points and fundamental classes, by exterior products, pull-backs and push-forwards along
  projections $\overline Y_0^{\,a}\to\overline Y_0^{\,b}$, and intersection products;
\item the $\Cp$-span of the classes of algebraic cycles of codimension $j$ on $\overline Y_0^{\,n}$ is the space of $T_Y$-invariants of
  $\mathbf H(Y_0^n)$ in degree $2j$, twisted by $j$;
\item every finite family of classes of algebraic cycles on powers of $\overline Y_0$ is a $k_0$-marking satisfying $\mathrm{Gen}$;
\item the readings of all classes of algebraic cycles on all powers of $\overline Y_0$ generate over $k_0$ a field of transcendence
  degree $\dim G_Y-\dim T_Y$, and the stabilizer in $G_Y$ of the $k_0$-rational tuples $\mathbf c^\circ$ attached to all of them
  is $H_Y=\rho_M(H_A)$.
\end{enumerate}
The hypothesis on the weights holds with $m=0$ when $T_Y=1$, in particular when $Y_0$ is supersingular in the sense that
the eigenvalues of $\varphi_Y$ on $H^4_\cris(Y_0/W)(2)[1/p]$ are roots of unity; then $\bar\rho=23$, and the readings of a basis
of $A^2(\overline Y_0)_\Q$ generate over $k_0$ a field of transcendence degree $\dim G_Y$.
\end{theorem}

\begin{proof}
Let $\mathcal U_n$ be the $k_0$-span of the classes in $\mathbf H(Y_0^n)$ obtained from
\begin{enumerate}[label=(U\arabic*)]
\item classes of codimension-two cycles on $\overline Y_0$, and the hyperplane class $h_0$,
\item classes of graphs of powers of the Frobenius of $Y_0$,
\item classes of diagonals, of points and fundamental classes,
\end{enumerate}
by exterior products, pull-backs and push-forwards along projections $\overline Y_0^{\,a}\to\overline Y_0^{\,b}$, and intersection
products.

\emph{Step 1: Frobenius.}  $\varphi_Y$, viewed as a tensor in $P_{Y,\cris}\otimes P_{Y,\cris}$ through $b$, is a rational multiple
of a K\"unneth component of the class of the graph $\Gamma$ of the $q$-Frobenius of $Y_0$, and it is marked; the same holds
for its powers.  Indeed the class of $\Gamma$ acts on $H^4_\cris(Y_0)$ as $\varphi^f$ (Lemma~\ref{L0058}(ii)).  The
K\"unneth projectors of $Y_0$ are classes of algebraic cycles: since the cohomology is spanned by the $h_0^j$ and
$P_{Y,\cris}$, the projector onto $H^{2j}$, $j\ne2$, is $\tfrac13h_0^{4-j}\times h_0^j$ (as $\int h_0^4=3$), and the projector
onto $P_{Y,\cris}$ is the class of $\Delta-\tfrac13\sum_jh_0^j\times h_0^{4-j}$.  So $\varphi_Y=q^{-2}\varphi^f$ on $P_{Y,\cris}$
is, through $b$, a rational multiple of the class of an algebraic cycle on $Y_0\times Y_0$ with rational coefficients.  It is
marked: $u_{Y,\cris}\circ\varphi_Y\circ u_{Y,\cris}^{-1}$ is the restriction of $\Ad(\pi_A^*)$ to $H_\cris(M)$, $u_{Y,\cris}$ being
Frobenius-equivariant, and this is the crystalline realization of the morphism $\epsilon_0\circ\Ad(\pi_A)\circ\epsilon_0$ of
$\mathcal C_0(A)$, as in the proof of Lemma~\ref{L0064}.  The other K\"unneth components of $\Gamma$ are rational
multiples of $h_0^{4-j}\times h_0^j$.

\emph{Step 2: $\mathcal U_n$ consists of $k_0$-combinations of algebraic classes and lies in the $k_0$-span of the marked
classes.}  The first assertion is the argument of the first paragraph of the proof of Lemma~\ref{L0065}, which uses
only (G) and (Mo).  For the second: the classes (U1) are marked, by Theorem~\ref{L0277}(3) for the primitive classes, the
class $h_0^2$ being the unit of the summand $K_0h_0^2$ and $h_0$ that of $H^2_\cris(Y_0)(1)[1/p]=K_0h_0$; the classes (U2) by
Step~1, their other K\"unneth components being built from the $h_0^j$; and the classes (U3) and all the listed operations are
tensor operations built from the unit, the symmetry, the form $b$ and its dual tensor $b^\vee$, and the $k_0$-rational
classes $h_0^j$.  For the intersection products this uses that $h\cdot x=0$ for $x\in P_Y$, since $H^6=\Q h^3$ and $\int
h^2x=0$, and that the product $P_Y\otimes P_Y\to H^8$ is $b$.  The form $b$ is the crystalline realization, through
$u_{Y,\cris}$, of the specialization of a Hodge tensor of $M$ ((A4) and Corollary~\ref{L0025}), so the span of the
marked classes, the crystalline realization of morphisms of $\mathcal C_0(A)\otimes k_0$, is stable under these operations.

\emph{Step 3: $\mathcal U_n\otimes_{k_0}\Cp$ is the space of $T_Y$-invariants of $\mathbf H(Y_0^n)$ in each degree $2j$ twisted by
$j$.}  Let $N\ge1$ kill the torsion of the group generated by the eigenvalues of $\varphi_Y$.  Two eigenvalues have the same
weight if and only if their $N$-th powers agree, so the weight spaces of $T_Y$ are the eigenspaces of $\varphi_Y^N$, whose
eigenvalues lie in $k_0$ (KM); $\varphi_Y$ is semisimple, being conjugate on $P_{Y,\cris}$ by $u_{Y,\cris}$ to the restriction of $\Ad$ of the
Frobenius of $\mathcal A_0$, as in Step~4 of the proof of Theorem~\ref{L0273}.  So the projector
$e_\lambda$ onto $P_\lambda$ is a polynomial in $\varphi_Y^N$ with coefficients in $k_0$, hence a $k_0$-combination of classes
(U2), by Step~1.  The space $P_0$ is spanned over $\Cp$ by primitive classes of codimension-two cycles
(Theorem~\ref{L0277}(3) and Lemma~\ref{L0039}(ii)).  The $T_Y$-invariants of $P_{Y,\cris}^{\otimes r}\otimes\Cp$ are
spanned by pure tensors of weight vectors whose weights sum to zero; under the hypothesis each nonzero weight space is a line
$\Cp v_{\pm\lambda_i}$ and the $\lambda_i$ are linearly independent, so in such a tensor the vectors of weight $\lambda_i$ and
$-\lambda_i$ occur equally often for each $i$, and after a permutation of the factors it is a product of factors
$v_{\lambda_i}\otimes v_{-\lambda_i}$ and of elements of $P_0$; and $v_\lambda\otimes
v_{-\lambda}=b(v_\lambda,v_{-\lambda})\,(e_\lambda\otimes1)(b^\vee)$.  So every invariant pure tensor is obtained from classes
(U1)--(U3) by the listed operations, with coefficients in $\Cp$, the other K\"unneth factors being the classes $h_0^j$, which
are (U1), (U3).  Conversely $\mathcal U_n$ lies in the $k_0$-span of the marked classes (Step~2), which are $T_Y$-invariant.

\emph{Step 4: every class of an algebraic cycle on $\overline Y_0^{\,n}$ lies in $\mathcal U_n$, and $\mathcal U_n$ is the $k_0$-span of
the marked classes.}  By Step~2, $\mathcal U_n\subset\fS_{Y,n}\otimes k_0$, and $\fS_{Y,n}\otimes_\Q\Cp$ maps injectively onto the
$T_Y$-invariants; with Step~3 both have the same extension of scalars to $\Cp$, so $\mathcal U_n=\fS_{Y,n}\otimes k_0$.  The
Poincar\'e pairing restricted to $\fS_{Y,n}\otimes k_0$ takes values in $k_0$, being the realization of a composition of morphisms of
$\mathcal C_0(A)\otimes k_0$ ending in $\End(\mathbf 1)\otimes k_0=k_0$; and it is perfect, the Poincar\'e pairing on $\mathbf H(Y_0^n)$
being perfect and $T_Y$-invariant, hence perfect on the invariants, which are $\mathcal U_n\otimes\Cp$.  Let $(u_i)$ be a
$k_0$-basis of $\mathcal U_n$ in the degree of a class $c$ of an algebraic cycle, and $(u_i^*)$ the dual $k_0$-basis in the
complementary degree.  The cycle is defined over some $\F_{q^m}$, so $c$ is fixed by a power of the Frobenius
(Lemma~\ref{L0058}(iii)), hence by $T_Y$; so $c=\sum_ia_iu_i$ with $a_i=\langle c,u_i^*\rangle\in\Cp$.  Each $u_i^*$ is a
$k_0$-linear combination of classes of algebraic cycles (Step~2), and the crystalline pairing of two such classes is their
intersection number (Lemma~\ref{L0058}(i)).  So $a_i\in k_0$ and $c\in\mathcal U_n$.

\emph{Conclusion.}  (a) is Step~4.  By Step~4 every class of an algebraic cycle on a power of $\overline Y_0$ is a $k_0$-linear
combination of marked classes, so every finite family of them is a $k_0$-marking satisfying $\mathrm{Gen}$; this is (c).  By
Steps~3 and~4 the $\Cp$-span of these classes is the space of $T_Y$-invariants; this is (b).  For (d): by Step~4 and
Lemma~\ref{L0039}(ii), the vectors $\mathbf c^\circ$ attached to all classes of algebraic cycles on all powers span the
$H_Y$-fixed $k_0$-rational tensors in the constructions $T_{n,j}$; since $b$ identifies $P_Y$ with its dual,
$G_Y$-equivariantly and over $k_0$, these are all the $H_Y$-fixed $k_0$-rational tensors on the faithful representation
$P_Y$.  As $H_Y$ is a torus, their stabilizer in $G_Y$ is $H_Y$ (Lemma~\ref{L0030}), and the field of all readings has
transcendence degree $\dim G_Y-\dim H_Y=\dim G_Y-\dim T_Y$ (Theorem~\ref{L0270}(i) for $F$, transported by $\mathrm{AJ}$).

If the eigenvalues of $\varphi_Y$ on $H^4_\cris(Y_0/W)(2)[1/p]$ are roots of unity, a power of $\varphi_Y$, which is semisimple, is the identity, so
$T_Y=1$ and $m=0$; by (b) for $n=1$, $A^2(\overline Y_0)_\Q$ spans $H^4_\cris(Y_0/W)(2)\otimes\Cp$, so $\bar\rho=23$; and every class of an
algebraic cycle on $\overline Y_0^{\,n}$ is a $k_0$-linear combination of exterior products of elements of a basis of
$A^2(\overline Y_0)_\Q$ and powers of $h_0$: these products span a $k_0$-subspace of $\mathcal U_n$ whose $\Cp$-span is, by the
K\"unneth formula, all of $\mathbf H(Y_0^n)$, which is $\mathcal U_n\otimes\Cp$.  Since $\mathcal U_n\otimes_{k_0}\Cp\to\mathbf H(Y_0^n)$ is injective (Step~4), these products span $\mathcal U_n$, which contains every algebraic class by (a).  Since $\mathrm{BO}_{\mathcal Y^n}$ is compatible
with the K\"unneth formula and the readings of the $h_0^j$ are $k_0$-rational, the readings of all algebraic classes on all
powers generate over $k_0$ the field generated by the readings of a basis of $A^2(\overline Y_0)_\Q$, which has transcendence
degree $\dim G_Y$ by (d).
\end{proof}

For ordinary $Y_0$ the Tate conjecture for all powers of $Y_0$, with generators of the kind listed in
Theorem~\ref{L0278}(a), is due, in its $\ell$-adic form, to Zarhin \cite[Cor.~5.2]{Zar04}, after Levin \cite{Lev01} for codimension-two cycles.
When $T_Y=1$, the Tate part of Theorem~\ref{L0278}(a)--(b) also follows from \cite[Thm.~1.9]{FHL26}, applied to
$F(Y_0)$, an excellent reduction of K3$^{[2]}$ type with $p>\dim F(Y_0)$ (Step~1 of the proof of Theorem~\ref{L0277}; it is irreducible symplectic by \cite[Thm.~3.5]{FHL26}, and supersingular in the sense of \cite{FHL26}, its $H^2_\cris$ being isoclinic of slope $1$ when $T_Y=1$, \cite[Prop.~2.15]{FHL26}), and the Abel--Jacobi correspondence of Step~3 there.

\begin{corollary}\label{L0279}
Let $Y\colon x_0^3+\dots+x_5^3=0$ be the Fermat cubic fourfold over $\Q(\zeta_3)\subset k_0$, let $p\equiv2\bmod3$, $p\ge11$, and let $A$
be as in Theorem~\textup{\ref{L0277}(2)}.  Assume \textup{(A1)--(A4)}, \textup{(A3$'$)} and \textup{(A4$'$)} for $A$, with its model over
$\cO_{F_{1,v}}$.  Then the conclusions of Theorem~\textup{\ref{L0278}} hold with $T_Y=1$ and $\dim G_Y=1$: the readings of all
classes of algebraic cycles on all powers of $\overline Y_0$ generate over $k_0$ a field of transcendence degree exactly $1$.
\end{corollary}

\begin{proof}
The equation defines a smooth cubic over $\Z[\zeta_3,1/3]$, so $Y$ has a smooth cubic model over $\cO_K$, $K$ the completion of
$\Q(\zeta_3)$ at $v$, for every $p\ge7$; for $p\equiv2\bmod3$, $p$ is inert in $\Q(\zeta_3)$ and $e=1$.  The transcendental
lattice of $Y$ has rank $2$, and its algebra of Hodge endomorphisms is $\Q(\sqrt{-3})$ \cite[\S5.2, Example]{Yan23}.  The group
$G_Y$ fixes the Hodge classes in $P_Y$, a space of dimension $20$, and acts faithfully on the transcendental part
$T(Y)_\Q$, of dimension $2$, commuting with $\Q(\sqrt{-3})$ and preserving the Poincar\'e form; so $G_Y$ is contained in the
norm-one torus of $\Q(\sqrt{-3})$, of dimension $1$, and it is not trivial, $T(Y)_\Q\otimes\C$ not being of type $(0,0)$; being
connected, it is that torus, and $\dim G_Y=1$.  For $p\equiv2\bmod3$, the
cohomology of $\overline Y_0$ in degree $4$ is spanned by classes of algebraic cycles \cite[Def.~2.8, Thm.~2.10]{SK79}, each fixed by a power of the Frobenius (the $\ell$-adic cycle class of a cycle defined over $\F_{q^r}$ being fixed by the $q^r$-Frobenius in $H^{2j}(j)$, as Lemma~\ref{L0058}(iii) states for crystalline classes), so the eigenvalues of the $q$-Frobenius on
$H^4(\overline Y_0,\Q_\ell)(2)$ are roots of unity, and by (KM) so are those of $\varphi_Y$ on $H^4_\cris(Y_0/W)(2)[1/p]$.  (Yang
calls $Y_0$ supersingular when the Newton polygon of $H^4_\cris(Y_0/W)$ is a straight line, and states that for $p\ge7$ this
holds if and only if $p\equiv-1\bmod3$ \cite[\S5.2]{Yan23}; in that sense the same conclusion follows from Kronecker's
theorem, the eigenvalues of $\varphi_Y$ being algebraic numbers of absolute value $1$ at every archimedean place, units at
every place above $p$, all their conjugates being eigenvalues of slope $0$, and units away from $p$, the inverse of each being its complex conjugate, again an eigenvalue.)  So Theorem~\ref{L0278} applies with $T_Y=1$.  By (d), the transcendence degree is $\dim G_Y-\dim
T_Y=1$.
\end{proof}

\subsection{K3 surfaces}
\label{L0280}

\begin{remark}\label{L0281}
For K3 surfaces the period chart of Step~1$'$ of the proof of Theorem~\ref{L0273} is Madapusi Pera's quasi-polarized
one, which is a period chart because Definition~\ref{L0269} admits families of algebraic spaces with a big and nef
class (Remark~(2) after it, with $d=2$).  Let $p$ be odd and $(X,\xi)$ a polarized K3 surface with good reduction over an
absolutely unramified base, and let $\mathfrak X'$, $A^{\mathrm{MP}}$ and $\tilde s$ be as in Lemma~\ref{L0055}, so that
$(\mathfrak X',\xi')$, with its lift $\tilde s$, is an integral point of the chart over $W(\F_q)$.  Its closed point lies in the
smooth locus ((MP)(c) in \S\ref{L0047}), so (Sm) holds, and Theorem~\ref{L0270}, applied to $\tilde s$ under
(A1)--(A4), (A3$'$) and (A4$'$) for $A^{\mathrm{MP}}$, gives Theorem~\ref{L0061}(1) for the model $\mathfrak X'$, with
readings through $\mathrm{BO}_{\mathfrak X'}$; the proof of Theorem~\ref{L0278}, with the classes of divisors and the
decomposition $H^2_\cris(1)=K_0c_1(\xi'_0)\oplus P_\cris(\mathfrak X')$ in place of those of $Y_0$, is the proof of
Theorem~\ref{L0061}(2).  Statement (iii) of Theorem~\ref{L0270} gives the rational form of
\cite[Thm.~4.17(4)]{MP15} at $\tilde s$: its Step~3 is the direction ``special endomorphism $\Rightarrow$ divisor class'', and
its Step~4 replaces the converse direction by the duality argument.  For the model $\mathfrak X$ itself, and for the cases
treated in \S\ref{L0096} (Theorem~\ref{L0098}), we refer to Theorem~\ref{L0061} and to the results of the K3 sections,
which Theorem~\ref{L0270} does not change.
\end{remark}

\begin{remark}\label{L0282}
The independence of the lift of the Berthelot--Ogus image of the Kuga--Satake projector, which is the abelian half of
Lemma~\ref{L0265} in the situation of Theorem~\ref{L0273}, is \cite[Prop.~4.7(1)]{MP16} when $L_p$ is self-dual,
proved there by a parallel transport argument, and follows from \cite[Prop.~7.11]{MP16} in general.  For K3 surfaces the identity
\eqref{L0267} is Theorem~\ref{L0086}.  The Tate statements contained in Theorems~\ref{L0270}--\ref{L0278} are
credited after the theorems concerned; for a supersingular $Y_0$ the Tate statement for all powers in
Theorem~\ref{L0278}(b) follows from the case $n=1$ and the K\"unneth formula.
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup


\begin{thebibliography}{Bak26b}

\bibitem[ACMV22]{ACMV22}
J.~D.~Achter, S.~Casalaina-Martin and C.~Vial,
\newblock A complete answer to Albanese base change for incomplete varieties,
\newblock preprint, arXiv:2210.05017, 2022.

\bibitem[AF25]{AF25}
G.~Ancona and D.~Fr\u{a}\c{t}il\u{a},
\newblock Algebraic classes in mixed characteristic and Andr\'e's $p$-adic periods,
\newblock \emph{J. Inst. Math. Jussieu} \textbf{24} (2025), no.~4, 1093--1138.
DOI 10.1017/S147474802400029X.
Numbering and page references here follow arXiv:2207.09213v2.

\bibitem[AGHMP18]{AGHMP18}
F.~Andreatta, E.~Z.~Goren, B.~Howard and K.~Madapusi Pera,
\newblock Faltings heights of abelian varieties with complex multiplication,
\newblock \emph{Ann. of Math. (2)} \textbf{187} (2018), 391--531; arXiv:1508.00178.

\bibitem[AK77]{AK77}
A.~B.~Altman and S.~L.~Kleiman,
\newblock Foundations of the theory of Fano schemes,
\newblock \emph{Compositio Math.} \textbf{34} (1977), no.~1, 3--47.

\bibitem[AM77]{AM77}
M.~Artin and B.~Mazur,
\newblock Formal groups arising from algebraic varieties,
\newblock \emph{Ann. Sci. \'Ecole Norm. Sup. (4)} \textbf{10} (1977), 87--131.

\bibitem[And03]{And03}
Y.~Andr\'e,
\newblock \emph{Period Mappings and Differential Equations.  From $\mathbb C$ to $\mathbb C_p$},
\newblock MSJ Memoirs \textbf{12}, Math. Soc. Japan, Tokyo, 2003, with appendices by F.~Kato and
N.~Tsuzuki.
Page and section references are to the preprint arXiv:math/0203194v1 (2002); we have not compared them
with the printed edition.

\bibitem[And96]{And96}
Y.~Andr\'e,
\newblock Pour une th\'eorie inconditionnelle des motifs,
\newblock \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{83} (1996), 5--49.

\bibitem[And96MA]{And96MA}
Y.~Andr\'e,
\newblock On the Shafarevich and Tate conjectures for hyperk\"ahler varieties,
\newblock \emph{Math. Ann.} \textbf{305} (1996), 205--248.

\bibitem[Art69]{Art69}
M.~Artin,
\newblock Algebraic approximation of structures over complete local rings,
\newblock \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{36} (1969), 23--58.

\bibitem[Bak]{BakI}
D.~C.~Baker,
\newblock Algebraic independence of Andr\'e's $p$-adic periods,
\newblock preprint, Version~1.2.1, December 27, 2026.
\href{https://doi.org/10.5281/zenodo.25703400}{doi:10.5281/zenodo.25703400}.

\bibitem[BBM82]{BBM82}
P.~Berthelot, L.~Breen and W.~Messing,
\newblock \emph{Th\'eorie de Dieudonn\'e cristalline II}, Lecture Notes in Math. \textbf{930}, Springer, Berlin, 1982.

\bibitem[BD85]{BD85}
A.~Beauville and R.~Donagi,
\newblock La vari\'et\'e des droites d'une hypersurface cubique de dimension~$4$,
\newblock \emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{301} (1985), no.~14, 703--706.

\bibitem[BdJ11]{BdJ11}
B.~Bhatt and A.~J.~de~Jong, \emph{Crystalline cohomology and de Rham cohomology}, arXiv:1110.5001v1 (2011).

\bibitem[Ber12]{Ber12}
P.~Berthelot,
\newblock Rigid cohomology and de~Rham--Witt complexes,
\newblock \emph{Rend. Sem. Mat. Univ. Padova} \textbf{128} (2012), 287--344; arXiv:1205.4702.

\bibitem[Ber74]{Ber74}
P.~Berthelot, \emph{Cohomologie cristalline des sch\'emas de
caract\'eristique \(p>0\)}, Lecture Notes in Math. \textbf{407},
Springer, Berlin, 1974.

\bibitem[Ber97b]{Ber97b}
P.~Berthelot,
\newblock Finitude et puret\'e cohomologique en cohomologie rigide,
\newblock \emph{Invent. Math.} \textbf{128} (1997), 329--377.

\bibitem[Ber97c]{Ber97c}
P.~Berthelot,
\newblock Dualit\'e de Poincar\'e et formule de K\"unneth en cohomologie rigide,
\newblock \emph{C. R. Acad. Sci. Paris S\'er.~I} \textbf{325} (1997), 493--498.

\bibitem[BL18]{BL18}
D.~Bragg and M.~Lieblich, Twistor spaces for supersingular K3 surfaces, preprint, arXiv:1804.07282v6, 2019.

\bibitem[Bla94]{Bla94}
D.~Blasius, A \(p\)-adic property of Hodge classes on abelian varieties,
in \emph{Motives (Seattle, WA, 1991)}, Proc. Sympos. Pure Math.
\textbf{55}, Part~2, Amer. Math. Soc., Providence, RI, 1994, 293--308.

\bibitem[BLR90]{BLR90}
S.~Bosch, W.~L\"utkebohmert and M.~Raynaud,
\newblock \emph{N\'eron Models},
\newblock Ergeb. Math. Grenzgeb.~(3) \textbf{21}, Springer, Berlin, 1990.

\bibitem[BM79]{BM79}
P.~Berthelot and W.~Messing,
\newblock Th\'eorie de Dieudonn\'e cristalline~I,
\newblock \emph{Ast\'erisque} \textbf{63} (1979), 17--37.

\bibitem[BMS18]{BMS18}
B.~Bhatt, M.~Morrow and P.~Scholze, Integral \(p\)-adic Hodge theory,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{128} (2018), 219--397.

\bibitem[BO78]{BO78}
P.~Berthelot and A.~Ogus, \emph{Notes on Crystalline Cohomology}, Mathematical Notes \textbf{21}, Princeton Univ.
Press, Princeton, NJ, 1978.

\bibitem[BO83]{BO83}
P.~Berthelot and A.~Ogus,
\newblock $F$-isocrystals and de Rham cohomology.~I,
\newblock \emph{Invent. Math.} \textbf{72} (1983), 159--199.

\bibitem[Bor91]{Bor91}
A.~Borel,
\newblock \emph{Linear Algebraic Groups}, 2nd ed.,
\newblock Graduate Texts in Math. \textbf{126}, Springer, New York, 1991.

\bibitem[Bou59]{Bou59}
N.~Bourbaki,
\newblock \emph{Alg\`ebre}, Chapitre~9: Formes sesquilin\'eaires et formes quadratiques, Hermann, Paris, 1959.

\bibitem[BY23]{BY23}
D.~Bragg and Z.~Yang, Twisted derived equivalences and isogenies between K3 surfaces in positive
characteristic, \emph{Algebra Number Theory} \textbf{17} (2023), no.~5, 1069--1126; arXiv:2102.01193.

\bibitem[CF00]{CF00}
P.~Colmez and J.-M.~Fontaine, Construction des repr\'esentations $p$-adiques semi-stables, \emph{Invent. Math.}
\textbf{140} (2000), no.~1, 1--43.

\bibitem[Cha13]{Cha13}
F.~Charles,
\newblock The Tate conjecture for K3 surfaces over finite fields,
\newblock \emph{Invent. Math.} \textbf{194} (2013), no.~1, 119--145; arXiv:1206.4002v2.
\newblock Erratum: \emph{Invent. Math.} \textbf{202} (2015), no.~1, 481--485.

\bibitem[CLL19]{CLL19}
B.~Chiarellotto, C.~Lazda and C.~Liedtke, A N\'eron--Ogg--Shafarevich criterion for K3 surfaces,
\emph{Proc. Lond. Math. Soc. (3)} \textbf{119} (2019), no.~2, 469--514; arXiv:1701.02945v5, whose numbering and
pagination are cited.

\bibitem[CMH]{CMH}
OpenAI,
\newblock The rational Hodge conjecture for CM abelian varieties,
\newblock OpenAI Math Release, Result~032, September 30, 2026,
\url{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-September-30-2026/paper.pdf},
and October 6, 2026,
\url{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}.

\bibitem[CMM11]{CMM11}
S.~K.~Chebolu, D.~McQuillan and J.~Min\'a\v{c},
\newblock Witt's cancellation theorem seen as a cancellation,
\newblock preprint, arXiv:1106.2595.

\bibitem[CO06]{CO06}
C.-L.~Chai and F.~Oort, Moduli of abelian varieties and $p$-divisible groups, lecture notes,
arXiv:math/0701479.

\bibitem[Con14]{Con14}
B.~Conrad,
\newblock Reductive group schemes,
\newblock in: \emph{Autour des sch\'emas en groupes}, Vol.~I, Panoramas et Synth\`eses \textbf{42--43}, Soc. Math. France,
Paris, 2014, 93--444.

\bibitem[Deb18]{Deb18}
O.~Debarre,
\newblock Hyperk\"ahler manifolds,
\newblock arXiv:1810.02087v2, 2020.

\bibitem[Del68]{Del68}
P.~Deligne,
\newblock Th\'eor\`eme de Lefschetz et crit\`eres de d\'eg\'en\'erescence de suites spectrales,
\newblock \emph{Publ. Math. IH\'ES} \textbf{35} (1968), 107--126.

\bibitem[Del70]{Del70}
P.~Deligne,
\newblock \emph{\'Equations diff\'erentielles \`a points singuliers r\'eguliers},
\newblock Lecture Notes in Math. \textbf{163}, Springer, Berlin, 1970.

\bibitem[Del72]{Del72}
P.~Deligne,
\newblock La conjecture de Weil pour les surfaces $K3$,
\newblock \emph{Invent. Math.} \textbf{15} (1972), 206--226.

\bibitem[Del74W]{Del74W}
P.~Deligne,
\newblock La conjecture de Weil.~I,
\newblock \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{43} (1974), 273--307.

\bibitem[Del81]{Del81}
P.~Deligne (with L.~Illusie),
\newblock Rel\`evement des surfaces K3 en caract\'eristique nulle,
\newblock in: \emph{Surfaces alg\'ebriques}, Lecture Notes in Math. \textbf{868}, Springer, Berlin, 1981, 58--79.

\bibitem[Del82]{Del82}
P.~Deligne, Hodge cycles on abelian varieties (notes by J.~S.~Milne),
in P.~Deligne, J.~S.~Milne, A.~Ogus and K.-y.~Shih,
\emph{Hodge Cycles, Motives, and Shimura Varieties},
Lecture Notes in Math. \textbf{900}, Springer, Berlin, 1982, 9--100.

\bibitem[Dem]{Dem}
J.-P.~Demailly,
\newblock \emph{Complex Analytic and Differential Geometry}, open book,
\newblock \url{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf}.

\bibitem[DI87]{DI87}
P.~Deligne and L.~Illusie,
\newblock Rel\`evements modulo $p^2$ et d\'ecomposition du complexe de de~Rham,
\newblock \emph{Invent. Math.} \textbf{89} (1987), no.~2, 247--270.

\bibitem[dJ]{dJ}
A.~J.~de~Jong,
\newblock A result of Gabber,
\newblock preprint, \url{https://www.math.columbia.edu/~dejong/papers/2-gabber.pdf}.

\bibitem[dJ96]{dJ96}
A.~J.~de~Jong,
\newblock Smoothness, semi-stability and alterations,
\newblock \emph{Publ. Math. IHES} \textbf{83} (1996), 51--93.

\bibitem[DM82]{DM82}
P.~Deligne and J.~S.~Milne,
\newblock Tannakian categories,
\newblock in P.~Deligne, J.~S.~Milne, A.~Ogus and K.-y.~Shih, \emph{Hodge Cycles, Motives, and Shimura
Varieties}, Lecture Notes in Math. \textbf{900}, Springer, Berlin, 1982, 101--228; revised TeXed
version, 2018, \url{https://www.jmilne.org/math/xnotes/tc2018.pdf}.

\bibitem[DvH]{DvH}
M.~D'Addezio and P.~van Hoften, Hecke orbits on Shimura varieties of Hodge type, preprint,
arXiv:2205.10344v2, 2025.

\bibitem[EGA3]{EGA3}
A.~Grothendieck,
\newblock \'El\'ements de g\'eom\'etrie alg\'ebrique III, premi\`ere partie,
\newblock \emph{Publ. Math. IH\'ES} \textbf{11} (1961).

\bibitem[EGA4]{EGA4}
A.~Grothendieck,
\newblock \'El\'ements de g\'eom\'etrie alg\'ebrique IV, quatri\`eme partie,
\newblock \emph{Publ. Math. IH\'ES} \textbf{32} (1967).

\bibitem[EGM]{EGM}
B.~Edixhoven, G.~van der Geer and B.~Moonen,
\newblock \emph{Abelian Varieties}, preliminary version of the first chapters (2012),
\newblock \url{https://van-der-geer.nl/~gerard/AV.pdf}.

\bibitem[EJ11]{EJ11}
A.-S.~Elsenhans and J.~Jahnel, The Picard group of a K3 surface and its reduction modulo~$p$,
\emph{Algebra Number Theory} \textbf{5} (2011), no.~8, 1027--1040.

\bibitem[FHL26]{FHL26}
L.~Fu, X.~Huang and Z.~Li,
\newblock Supersingular Tate conjecture for irreducible symplectic varieties of known types: I,
\newblock arXiv:2609.38801v2, 2026.

\bibitem[Flo26]{Flo26}
S.~Floccari,
\newblock K3 surfaces associated with varieties of generalized Kummer type,
\newblock Geom. Topol. \textbf{30} (2026), no.~3, 1129--1154, doi:10.2140/gt.2026.30.1129;
arXiv:2501.02315v2.

\bibitem[FLTZ26]{FLTZ26}
L.~Fu, Z.~Li, T.~Takamatsu and H.~Zou,
\newblock Unpolarized Shafarevich conjectures for hyper-K\"ahler varieties,
\newblock \emph{Algebr. Geom.} \textbf{13} (2026), no.~5, 598--638; arXiv:2203.10391.

\bibitem[FM87]{FM87}
J.-M.~Fontaine and W.~Messing,
\newblock $p$-adic periods and $p$-adic \'etale cohomology,
\newblock in: \emph{Current Trends in Arithmetical Algebraic Geometry (Arcata, 1985)}, Contemp. Math. \textbf{67},
Amer. Math. Soc., Providence, RI, 1987, 179--207.

\bibitem[Fog68]{Fog68}
J.~Fogarty,
\newblock Algebraic families on an algebraic surface,
\newblock \emph{Amer. J. Math.} \textbf{90} (1968), no.~2, 511--521.

\bibitem[Fu26]{Fu26}
Y.~Fu,
\newblock Absolute Hodge classes and the Mumford--Tate conjecture,
\newblock preprint, December 14, 2026, \url{https://hexagonmath.org/pdf/2612.01938v1}.

\bibitem[Ful98]{Ful98}
W.~Fulton, \emph{Intersection Theory}, 2nd ed.,
Ergeb. Math. Grenzgeb. (3) \textbf{2}, Springer, Berlin, 1998.

\bibitem[GM87]{GM87}
H.~Gillet and W.~Messing,
\newblock Cycle classes and Riemann--Roch for crystalline cohomology,
\newblock \emph{Duke Math. J.} \textbf{55} (1987), 501--538.

\bibitem[Goe26d]{Goe26d}
D.~Goel,
\newblock Kontsevich and Zagier's (2001) Problem 1 solved: all algebraic relations among periods are
decidable,
\newblock preprint, December 13, 2026, \url{https://hexagonmath.org/pdf/2612.01785v1}.

\bibitem[Gro68]{Gro68}
A.~Grothendieck,
\newblock Le groupe de Brauer I. Alg\`ebres d'Azumaya et interpr\'etations diverses,
\newblock S\'em. Bourbaki \textbf{9} (1964--1966), Exp.~290, 199--219.

\bibitem[Gro68b]{Gro68b}
A.~Grothendieck,
\newblock Le groupe de Brauer II. Th\'eories cohomologiques,
\newblock S\'em. Bourbaki \textbf{9} (1964--1966), Exp.~297, 287--307.

\bibitem[Gro85]{Gro85}
M.~Gros,
\newblock Classes de Chern et classes de cycles en cohomologie de Hodge--Witt logarithmique,
\newblock \emph{M\'em. Soc. Math. France (N.S.)} \textbf{21} (1985).
DOI 10.24033/msmf.322.

\bibitem[Hai04]{Hai04}
T.~J.~Haines,
\newblock Introduction to Shimura varieties with bad reduction of parahoric type,
\newblock preprint, arXiv:math/0409482v1, 2004.

\bibitem[Har77]{Har77}
R.~Hartshorne,
\newblock \emph{Algebraic Geometry}, Grad. Texts in Math. \textbf{52}, Springer, New York, 1977.

\bibitem[HM22]{HM22}
B.~Howard and K.~Madapusi,
\newblock Kudla's modularity conjecture on integral models of orthogonal Shimura varieties,
\newblock to appear in \emph{Compos. Math.}; arXiv:2211.05108v2.

\bibitem[HMP20]{HMP20}
B.~Howard and K.~Madapusi Pera,
\newblock Arithmetic of Borcherds products,
\newblock in: \emph{Arithmetic divisors on orthogonal and unitary Shimura varieties}, Ast\'erisque \textbf{421} (2020),
187--297; numbers refer to arXiv:1710.00347v2.

\bibitem[Hua26]{Hua26}
R.~Huang,
\newblock Densities of Picard rank jumps for K3 surfaces over global fields,
\newblock preprint, arXiv:2610.06888v1, 2026.

\bibitem[Huy16]{Huy16}
D.~Huybrechts, \emph{Lectures on K3 Surfaces}, Cambridge Stud. Adv. Math. \textbf{158}, Cambridge Univ. Press,
Cambridge, 2016.

\bibitem[Huy19]{Huy19}
D.~Huybrechts, Motives of isogenous K3 surfaces, \emph{Comment. Math. Helv.} \textbf{94} (2019), no.~3,
445--458; arXiv:1705.04063v4, whose numbering is cited.

\bibitem[Huy23]{Huy23}
D.~Huybrechts,
\newblock \emph{The Geometry of Cubic Hypersurfaces},
\newblock Cambridge Stud. Adv. Math. \textbf{206}, Cambridge Univ. Press, Cambridge, 2023.  Numbers refer to the
author's draft, \url{https://www.math.uni-bonn.de/people/huybrech/Notes.pdf}.

\bibitem[IIK21]{IIK21}
K.~Ito, T.~Ito and T.~Koshikawa,
\newblock CM liftings of $K3$ surfaces over finite fields and their applications to the Tate conjecture,
\newblock \emph{Forum Math. Sigma} \textbf{9} (2021), e29, 1--70.
DOI 10.1017/fms.2021.24.

\bibitem[IIK25]{IIK25}
K.~Ito, T.~Ito and T.~Koshikawa, The Hodge standard conjecture for self-products of K3 surfaces, \emph{J. Algebraic
Geom.} \textbf{34} (2025), no.~2, 299--330; doi:10.1090/jag/840; arXiv:2206.10086v1, whose numbering is cited.

\bibitem[Ill03]{Ill03}
L.~Illusie,
\newblock Grothendieck's existence theorem in formal geometry,
\newblock lecture notes, ICTP school on algebraic geometry (SMR 1487/4), Trieste, 2003.

\bibitem[Ill79]{Ill79}
L.~Illusie,
\newblock Complexe de de~Rham--Witt et cohomologie cristalline,
\newblock \emph{Ann. Sci. \'Ecole Norm. Sup. (4)} \textbf{12} (1979), 501--661.

\bibitem[Ito19]{Ito19}
K.~Ito,
\newblock Unconditional construction of K3 surfaces over finite fields with given $L$-function in large
characteristic,
\newblock \emph{Manuscripta Math.} \textbf{159} (2019); arXiv:1612.05382v2.

\bibitem[Kat70]{Kat70}
N.~M.~Katz,
\newblock Nilpotent connections and the monodromy theorem: applications of a result of Turrittin,
\newblock \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{39} (1970), 175--232.

\bibitem[Kat73D]{Kat73D}
N.~M.~Katz, Travaux de Dwork, in \emph{S\'eminaire Bourbaki, 24\`eme ann\'ee (1971/72), Exp.~409}, Lecture
Notes in Math. \textbf{317}, Springer, Berlin, 1973, 167--200.

\bibitem[Kat79]{Kat79}
N.~M.~Katz,
\newblock Slope filtration of $F$-crystals,
\newblock in \emph{Journ\'ees de G\'eom\'etrie Alg\'ebrique de Rennes (Rennes, 1978), Vol.~I},
Ast\'erisque \textbf{63} (1979), 113--163.

\bibitem[Kat81]{Kat81}
N.~Katz,
\newblock Serre--Tate local moduli,
\newblock in: \emph{Surfaces alg\'ebriques}, Lecture Notes in Math. \textbf{868}, Springer, Berlin, 1981, 138--202.

\bibitem[Kis06]{Kis06}
M.~Kisin, Crystalline representations and $F$-crystals, in \emph{Algebraic Geometry and Number Theory}, Progr. Math.
\textbf{253}, Birkh\"auser, Boston, MA, 2006, 459--496.

\bibitem[Kis17]{Kis17}
M.~Kisin, Mod $p$ points on Shimura varieties of abelian type, \emph{J. Amer. Math. Soc.} \textbf{30} (2017), no.~3,
819--914.

\bibitem[Kle05]{Kle05}
S.~L.~Kleiman,
\newblock The Picard scheme,
\newblock in: \emph{Fundamental Algebraic Geometry}, Math. Surveys Monogr. \textbf{123}, Amer. Math. Soc., 2005;
arXiv:math/0504020.

\bibitem[KM74]{KM74}
N.~M.~Katz and W.~Messing,
\newblock Some consequences of the Riemann hypothesis for varieties over finite fields,
\newblock \emph{Invent. Math.} \textbf{23} (1974), 73--77.

\bibitem[KMP16]{KMP16}
W.~Kim and K.~Madapusi Pera,
\newblock $2$-adic integral canonical models,
\newblock \emph{Forum Math. Sigma} \textbf{4} (2016), e28; with an appendix by K.~Madapusi Pera.  DOI 10.1017/fms.2016.23.

\bibitem[KO68]{KO68}
N.~M.~Katz and T.~Oda,
\newblock On the differentiation of de Rham cohomology classes with respect to parameters,
\newblock \emph{J. Math. Kyoto Univ.} \textbf{8} (1968), 199--213.

\bibitem[KS67]{KS67}
M.~Kuga and I.~Satake,
\newblock Abelian varieties attached to polarized $K_3$-surfaces,
\newblock \emph{Math. Ann.} \textbf{169} (1967), 239--242.

\bibitem[Kur24]{Kur24}
R.~Kurama,
\newblock Fourier--Mukai partners of abelian varieties and K3 surfaces in positive and mixed characteristics,
\newblock preprint, arXiv:2410.14065v3.

\bibitem[Lau14]{Lau14}
E.~Lau,
\newblock Relations between Dieudonn\'e displays and crystalline Dieudonn\'e theory,
\newblock \emph{Algebra Number Theory} \textbf{8} (2014), 2201--2262; numbers and pages refer to arXiv:1006.2720v4.

\bibitem[Lau76]{Lau76}
G.~Laumon,
\newblock Homologie \'etale,
\newblock in \emph{S\'eminaire de g\'eom\'etrie analytique (\'Ecole Norm. Sup., Paris, 1974--75)}, Ast\'erisque \textbf{36--37},
Soc. Math. France, Paris, 1976, 163--188.

\bibitem[Lev01]{Lev01}
N.~Levin,
\newblock The Tate conjecture for cubic fourfolds over a finite field,
\newblock \emph{Compositio Math.} \textbf{127} (2001), no.~1, 1--21.

\bibitem[Li26]{Li26}
Y.~Li,
\newblock The Tate conjecture for all powers of K3 surfaces of geometric Picard number 16,
\newblock preprint (v1), Zenodo, 15 December 2026, doi:10.5281/zenodo.25222929.

\bibitem[Li26F]{Li26F}
Y.~Li,
\newblock Frobenius Relation Lattices and Finite Detection of the Tate Conjecture for Powers of K3 Surfaces,
\newblock Hexagon, 16 December 2026, \url{https://hexagonmath.org/2612.02647v1}.

\bibitem[Lie16]{Lie16}
C.~Liedtke, Lectures on supersingular K3 surfaces and the crystalline Torelli theorem, arXiv:1403.2538v4.

\bibitem[Lip11]{Lip11}
J.~Lipman, Residues, duality, and the fundamental class of a scheme-map, lecture notes, May~15, 2011,
\url{https://www.math.purdue.edu/~lipman/papers/Algecom.pdf}.

\bibitem[Lip78]{Lip78}
J.~Lipman,
\newblock Desingularization of two-dimensional schemes,
\newblock Ann. of Math. (2) \textbf{107} (1978), 151--207.

\bibitem[LM11]{LM11}
M.~Lieblich and D.~Maulik,
\newblock A note on the cone conjecture for K3 surfaces in positive characteristic,
\newblock arXiv:1102.3377v7, 28 October 2019.

\bibitem[LM18]{LM18}
C.~Liedtke and Y.~Matsumoto,
\newblock Good reduction of K3 surfaces,
\newblock \emph{Compos. Math.} \textbf{154} (2018), 1--35; arXiv:1411.4797v3, whose numbering and pagination are cited.

\bibitem[LS25]{LS25}
C.~D.~Lazda and A.~N.~Skorobogatov,
\newblock Boundedness of the $p$-primary torsion of the Brauer groups of K3 surfaces,
\newblock preprint, arXiv:2407.07989v2, 2025.

\bibitem[LZ14]{LZ14}
Y.~Liu and W.~Zheng, Enhanced six operations and base change theorem for higher Artin stacks, preprint,
arXiv:1211.5948v2, 2014.

\bibitem[LZ19]{LZ19}
A.~Langer and T.~Zink,
\newblock Grothendieck--Messing deformation theory for varieties of K3 type,
\newblock Tunis. J. Math. \textbf{1} (2019), no.~4, 455--517, doi:10.2140/tunis.2019.1.455.

\bibitem[Mar07]{Mar07}
E.~Markman,
\newblock Integral generators for the cohomology ring of moduli spaces of sheaves over Poisson surfaces,
\newblock \emph{Adv. Math.} \textbf{208} (2007), no.~2, 622--646; arXiv:math/0406016.

\bibitem[Mat15]{Mat15}
Y.~Matsumoto, Good reduction criterion for K3 surfaces, \emph{Math. Z.} \textbf{279} (2015), no.~1--2, 241--266;
arXiv:1401.1261v2, whose numbering and pagination are cited.

\bibitem[Mat57]{Mat57}
T.~Matsusaka,
\newblock The criteria for algebraic equivalence and the torsion group,
\newblock \emph{Amer. J. Math.} \textbf{79} (1957), 53--66.

\bibitem[Mau12]{Mau12} D.~Maulik, Supersingular K3 surfaces for large primes, with an appendix by A.~Snowden, \emph{Duke Math. J.} \textbf{163} (2014), no.~13, 2357--2425; arXiv:1203.2889v2, whose numbering and pagination are cited.

\bibitem[Mes72]{Mes72}
W.~Messing,
\newblock \emph{The Crystals Associated to Barsotti--Tate Groups: with Applications to Abelian Schemes},
\newblock Lecture Notes in Math. \textbf{264}, Springer, Berlin, 1972.

\bibitem[Mil07]{Mil07}
J.~S.~Milne,
\newblock The Tate conjecture over finite fields (AIM talk),
\newblock arXiv:0709.3040, 2007.

\bibitem[Mil08]{Mil08}
J.~S.~Milne,
\newblock \emph{Abelian Varieties},
\newblock course notes, version~2.0, March 16, 2008,
\url{https://www.jmilne.org/math/CourseNotes/AV.pdf}.

\bibitem[Mil17]{Mil17}
J.~S.~Milne, \emph{Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field},
Cambridge Studies in Advanced Mathematics 170, Cambridge University Press, 2017.
Locators refer to the corrected 2022 text, \url{https://www.jmilne.org/math/Books/iAG2022.pdf}.

\bibitem[Mil19]{Mil19}
J.~S.~Milne,
\newblock On the Tate and standard conjectures over finite fields, version~1.1, July 23, 2019,
\newblock \url{https://www.jmilne.org/math/articles/TFF.pdf}; arXiv:1907.04143.

\bibitem[Mil26]{Mil26}
J.~S.~Milne,
\newblock On the Hodge, Tate, and standard conjectures for abelian varieties,
\newblock preprint, 2026, arXiv:2612.32557v1.

\bibitem[Mil75]{Mil75}
J.~S.~Milne,
\newblock On a conjecture of Artin and Tate,
\newblock \emph{Ann. of Math. (2)} \textbf{102} (1975), 517--533.

\bibitem[MilCFT]{MilCFT}
J.~S.~Milne,
\newblock \emph{Class Field Theory}, version~4.03,
\newblock available at \url{https://www.jmilne.org/math/}.

\bibitem[MilJV]{MilJV}
J.~S.~Milne,
\newblock Jacobian varieties,
\newblock in: \emph{Arithmetic Geometry} (G.~Cornell and J.~H.~Silverman, eds.), Springer, New York, 1986, 167--212.

\bibitem[MilLEC]{MilLEC}
J.~S.~Milne, \emph{Lectures on \'Etale Cohomology}, version~2.21, 2013,
\url{https://www.jmilne.org/math/CourseNotes/LEC.pdf}.

\bibitem[MM74]{MM74}
B.~Mazur and W.~Messing,
\newblock \emph{Universal Extensions and One Dimensional Crystalline Cohomology},
\newblock Lecture Notes in Math. \textbf{370}, Springer, Berlin, 1974.

\bibitem[MP12]{MP12}
D.~Maulik and B.~Poonen, N\'eron--Severi groups under specialization, \emph{Duke Math. J.}
\textbf{161} (2012), no.~11, 2167--2206; arXiv:0907.4781v3.

\bibitem[MP15]{MP15}
K.~Madapusi Pera,
\newblock The Tate conjecture for K3 surfaces in odd characteristic,
\newblock \emph{Invent. Math.} \textbf{201} (2015), 625--668; numbers and pages refer to arXiv:1301.6326v3, whose section
numbers are those of the published version lowered by one.

\bibitem[MP16]{MP16}
K.~Madapusi Pera, Integral canonical models for Spin Shimura varieties, \emph{Compos. Math.} \textbf{152} (2016),
769--824; arXiv:1212.1243v6, whose numbering and pagination are cited.

\bibitem[MP20]{MP20}
K.~Madapusi Pera,
\newblock Erratum to appendix to ``$2$-adic integral canonical models'',
\newblock \emph{Forum Math. Sigma} \textbf{8} (2020), e14.  DOI 10.1017/fms.2020.2.

\bibitem[MST22]{MST22}
D.~Maulik, A.~N.~Shankar and Y.~Tang, Picard ranks of K3 surfaces over function fields and the Hecke orbit
conjecture, \emph{Invent. Math.} \textbf{228} (2022), no.~3, 1075--1143; arXiv:2011.08887.

\bibitem[Mum65]{Mum65}
D.~Mumford,
\newblock \emph{Geometric Invariant Theory},
\newblock Ergeb. Math. Grenzgeb. \textbf{34}, Springer, Berlin, 1965.

\bibitem[Nit05]{Nit05}
N.~Nitsure,
\newblock Construction of Hilbert and Quot schemes,
\newblock in \emph{Fundamental Algebraic Geometry: Grothendieck's FGA Explained}, Math. Surveys Monogr. \textbf{123}, AMS,
Providence, RI, 2005, 105--137; arXiv:math/0504590.

\bibitem[Nyg83]{Nyg83}
N.~O.~Nygaard,
\newblock The Tate conjecture for ordinary K3 surfaces over finite fields,
\newblock \emph{Invent. Math.} \textbf{74} (1983), 213--237.

\bibitem[OAI26]{OAI26}
OpenAI,
\newblock The Tate conjecture for divisors in positive characteristic,
\newblock OpenAI Math Release, December 19, 2026,
\url{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Tate-conjecture-for-divisors-in-positive-characteristic-December-19-2026/build/main.tex}.

\bibitem[Oda69]{Oda69}
T.~Oda,
\newblock The first de Rham cohomology group and Dieudonn\'e modules,
\newblock \emph{Ann. Sci. \'Ecole Norm. Sup. (4)} \textbf{2} (1969), 63--135.

\bibitem[Ogu79]{Ogu79}
A.~Ogus, Supersingular K3 crystals, in \emph{Journ\'ees de G\'eom\'etrie Alg\'ebrique de Rennes (1978), Vol.~II},
Ast\'erisque \textbf{64}, Soc. Math. France, Paris, 1979, 3--86.

\bibitem[Ogu82]{Ogu82}
A.~Ogus,
\newblock Hodge cycles and crystalline cohomology,
\newblock in P.~Deligne, J.~S.~Milne, A.~Ogus and K.-y.~Shih, \emph{Hodge Cycles, Motives, and Shimura
Varieties}, Lecture Notes in Math. \textbf{900}, Springer, Berlin, 1982, 357--414.

\bibitem[Ogu83]{Ogu83}
A.~Ogus, A crystalline Torelli theorem for supersingular K3 surfaces, in \emph{Arithmetic and Geometry, Vol.~II},
Progr. Math. \textbf{36}, Birkh\"auser, Boston, 1983, 361--394.

\bibitem[Ols07]{Ols07}
M.~C.~Olsson,
\newblock Crystalline cohomology of algebraic stacks and Hyodo--Kato cohomology,
\newblock \emph{Ast\'erisque} \textbf{316} (2007).

\bibitem[Par88]{Par88}
K.~H.~Paranjape,
\newblock Abelian varieties associated to certain K3 surfaces,
\newblock \emph{Compositio Math.} \textbf{68} (1988), 11--22.

\bibitem[Pet03]{Pet03}
D.~Petrequin,
\newblock Classes de Chern et classes de cycles en cohomologie rigide,
\newblock \emph{Bull. Soc. Math. France} \textbf{131} (2003), no.~1, 59--121.

\bibitem[Riz06]{Riz06}
J.~Rizov,
\newblock Moduli stacks of polarized K3 surfaces in mixed characteristic,
\newblock \emph{Serdica Math. J.} \textbf{32} (2006), no.~2--3, 131--178; arXiv:math/0506120.

\bibitem[Sch13]{Sch13}
P.~Scholze,
\newblock $p$-adic Hodge theory for rigid-analytic varieties,
\newblock \emph{Forum Math. Pi} \textbf{1} (2013), e1.  arXiv:1205.3463.

\bibitem[Ser70]{Ser70}
J.-P.~Serre,
\newblock \emph{Cours d'arithm\'etique},
\newblock Presses Universitaires de France, Paris, 1970.

\bibitem[Ser88]{Ser88}
J.-P.~Serre, \emph{Algebraic Groups and Class Fields}, Grad. Texts in Math. \textbf{117}, Springer, New York,
1988.

\bibitem[SGA1]{SGA1}
A.~Grothendieck (dir.),
\newblock \emph{Rev\^etements \'etales et groupe fondamental (SGA~1)}, augment\'e de deux expos\'es de
M.~Raynaud,
\newblock Documents Math\'ematiques \textbf{3}, Soc. Math. France, Paris, 2003; edition of Lecture Notes
in Math. \textbf{224}, Springer, 1971.  arXiv:math/0206203v2.
Page references are to this edition.

\bibitem[SGA3]{SGA3}
M.~Demazure and A.~Grothendieck (eds.),
\newblock \emph{Sch\'emas en groupes (SGA 3)}, Tome I, revised edition by P.~Gille and P.~Polo, Documents Math\'ematiques
\textbf{7}, Soc. Math. France, Paris, 2011.

\bibitem[SGA4]{SGA4}
M.~Artin, A.~Grothendieck and J.-L.~Verdier,
\newblock \emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas (SGA~4)},
\newblock Lecture Notes in Math. \textbf{269}, \textbf{270}, \textbf{305}, Springer, Berlin, 1972--1973.

\bibitem[SGA4h]{SGA4h}
P.~Deligne,
\newblock \emph{Cohomologie \'etale} (SGA~4$\frac12$),
\newblock Lecture Notes in Math. \textbf{569}, Springer, Berlin, 1977.

\bibitem[Sil09]{Sil09}
J.~H.~Silverman,
\newblock \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Grad. Texts in Math. \textbf{106}, Springer, Dordrecht, 2009.

\bibitem[SK79]{SK79}
T.~Shioda and T.~Katsura,
\newblock On Fermat varieties,
\newblock \emph{Tohoku Math. J. (2)} \textbf{31} (1979), no.~1, 97--115.

\bibitem[SSTT]{SSTT}
A.~N.~Shankar, A.~Shankar, Y.~Tang and S.~Tayou,
\newblock Exceptional jumps of Picard ranks of reductions of K3 surfaces over number fields,
\newblock \emph{Forum Math. Pi}, to appear as stated on arXiv:1909.07473v3; numbering and pages of arXiv:1909.07473v3.

\bibitem[ST68]{ST68}
J.-P.~Serre and J.~Tate,
\newblock Good reduction of abelian varieties,
\newblock \emph{Ann. of Math. (2)} \textbf{88} (1968), 492--517.
Russian transl.: \emph{Matematika} \textbf{15} (1971), no.~5, 140--165.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors,
\newblock \emph{The Stacks Project}, \url{https://stacks.math.columbia.edu}.

\bibitem[Tae16]{Tae16}
L.~Taelman,
\newblock K3 surfaces over finite fields with given $L$-function,
\newblock \emph{Algebra Number Theory} \textbf{10} (2016), 1133--1146.
DOI 10.2140/ant.2016.10.1133.

\bibitem[Tat66]{Tat66}
J.~Tate, Endomorphisms of abelian varieties over finite fields,
\emph{Invent. Math.} \textbf{2} (1966), 134--144.

\bibitem[Ulm11]{Ulm11}
D.~Ulmer,
\newblock Elliptic curves over function fields,
\newblock in: \emph{Arithmetic of L-functions}, IAS/Park City Math. Ser. \textbf{18}, Amer. Math. Soc., 2011; arXiv:1101.1939.

\bibitem[vdB08]{vdB08}
T.~van den Bogaart,
\newblock The de~Rham comparison theorem for Deligne--Mumford stacks,
\newblock preprint, arXiv:0809.1242, 2008.

\bibitem[vdGK00]{vdGK00}
G.~van der Geer and T.~Katsura,
\newblock On a stratification of the moduli of K3 surfaces,
\newblock J. Eur. Math. Soc. (JEMS) \textbf{2} (2000), 259--290.

\bibitem[vH24]{vH24}
P.~van Hoften, On the ordinary Hecke orbit conjecture, \emph{Algebra Number Theory} \textbf{18} (2024),
no.~5, 847--898; arXiv:2112.12422.

\bibitem[Voi02]{Voi02}
C.~Voisin,
\newblock \emph{Hodge Theory and Complex Algebraic Geometry I},
\newblock Cambridge Stud. Adv. Math. \textbf{76}, Cambridge University Press, 2002.

\bibitem[Yan21]{Yan21}
Q.~Yan,
\newblock An alternative construction of zip period maps for Shimura varieties,
\newblock preprint, arXiv:2109.01008v1, 2021.

\bibitem[Yan22]{Yan22}
Z.~Yang, Isogenies between K3 surfaces over $\overline{\mathbb F}_p$, \emph{Int. Math. Res. Not. IMRN} \textbf{2022},
no.~6, 4407--4450, doi:10.1093/imrn/rnaa176; arXiv:1810.08546v4, whose numbering is cited.

\bibitem[Yan23]{Yan23}
Z.~Yang, On irreducible symplectic varieties of K3$^{[n]}$-type in positive characteristic, \emph{Adv. Math.}
\textbf{417} (2023), 108930, doi:10.1016/j.aim.2023.108930; arXiv:1911.05653v3, whose numbering and pagination are cited.

\bibitem[Zar04]{Zar04}
Yu.~G.~Zarhin,
\newblock The Tate conjecture for powers of ordinary cubic fourfolds over finite fields,
\newblock \emph{J. Number Theory} \textbf{108} (2004), no.~1, 44--59; arXiv:math/0304014.

\bibitem[Zar22]{Zar22}
Yu.~G.~Zarhin,
\newblock Tate classes on self-products of abelian varieties over finite fields,
\newblock Ann. Inst. Fourier \textbf{72} (2022), 2339--2383; arXiv:2005.04478.

\bibitem[Zar83]{Zar83}
Yu.~G.~Zarhin,
\newblock Hodge groups of K3 surfaces,
\newblock \emph{J. Reine Angew. Math.} \textbf{341} (1983), 193--220.

\bibitem[Zha17]{Zha17}
L.~Zhao,
\newblock \emph{Comparison theorems for $p$-divisible groups},
\newblock master's thesis (ALGANT), Universit\`a di Padova and Universit\'e de Bordeaux, 2017.

\end{thebibliography}
\end{document}